\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=25mm,top=27mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{array,booktabs,tabularx,longtable}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{caption}
\usepackage{verbatim}
\usepackage{hyperref}
\usepackage{cleveref}

\definecolor{ink}{HTML}{172E43}
\definecolor{teal}{HTML}{006A69}
\definecolor{pale}{HTML}{EBF5F4}
\definecolor{rust}{HTML}{A14B1A}
\hypersetup{
  pdftitle={The Full 3D Theory: the energy cost of curvature in two- and three-dimensional crystals},
  pdfauthor={Daniel O'Keeffe},
  pdfsubject={Grain boundaries, holonomy, Riesz energy and the shape of convex bodies},
  pdfkeywords={crystallization, curved crystals, grain boundaries, defects, curvature, holonomy, Riesz energy, generalized Thomson problem, functions of bounded variation, convex polytopes, sphere packing, Kepler conjecture},
  colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered=true}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\renewcommand{\subsectionmark}[1]{}

\titleformat{\part}[display]{\centering\sffamily\bfseries\color{teal}\Large}{Part \thepart}{6pt}{\LARGE\color{ink}}
\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\color{teal}\thesection}{.7em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{ink}}{\color{teal}\thesubsection}{.6em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0em}{}[.]
\titlespacing*{\section}{0pt}{16pt}{8pt}
\titlespacing*{\subsection}{0pt}{12pt}{5pt}
\titlespacing*{\paragraph}{0pt}{7pt}{.5em}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{inputP}{Particle inputs}
\numberwithin{equation}{section}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\crefname{problem}{Problem}{Problems}
\crefname{section}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{equation}{}{}

\makeatletter\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{2.9em}}\makeatother
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt,parsep=1pt}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Sph}{\mathbb S}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\FF}{\mathfrak F}
\newcommand{\Fbar}{\overline{\mathfrak F}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cO}{\mathcal O}
\newcommand{\cK}{\mathcal K}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cI}{\mathcal I}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}
\newcommand{\cV}{\mathcal V}
\newcommand{\PG}{\mathsf P}
\newcommand{\dG}{d_G}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\res}{\mathbin{\llcorner}}
\newcommand{\ang}{\angle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Stab}{Stab}

\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Rm}{Rm}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\supp}{supp}
\newcommand{\statusbox}[1]{\par\medskip\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\parbox{\dimexpr\linewidth-18pt\relax}{#1}}\par\endgroup\medskip}

\newcommand{\stR}{\textsf{\footnotesize\color{teal}[R]}}
\newcommand{\checked}[1]{\par\smallskip\noindent{\small\textsf{\bfseries\color{ink}Checked.}\enspace #1\par}\smallskip}
\newcommand{\flux}{\mathsf F}
\newcommand{\ind}{\mathbf 1}

\def\paperdoi{10.5281/zenodo.25718421}
\def\authororcid{0009-0003-1160-8898}
\begin{document}
\color{ink}
\thispagestyle{empty}
\begin{center}
{\sffamily\bfseries\small\color{teal} MATHEMATICAL PHYSICS\quad/\quad GEOMETRIC ANALYSIS\quad/\quad CONVEX GEOMETRY\par}
\vspace{12mm}
{\sffamily\bfseries\fontsize{30}{34}\selectfont The Full 3D Theory\par}
\vspace{4mm}
{\sffamily\bfseries\fontsize{21}{26}\selectfont\color{teal} The energy cost of curvature\\ in two- and three-dimensional crystals\par}
\vspace{8mm}
{\Large Daniel O'Keeffe\par}
\ifx\authororcid\empty\else\vspace{1mm}{\small ORCID \href{https://orcid.org/\authororcid}{\authororcid}\par}\fi
\vspace{2mm}
{\small Definitive edition, second version\quad$\cdot$\quad 28 December 2026\ifx\paperdoi\empty\else\quad$\cdot$\quad\doi{\paperdoi}\fi\par}
{\small Consolidated, re-proved and audited with AI assistance\quad$\cdot$\quad not peer reviewed\par}
\end{center}
\vspace{4mm}
{\color{teal}\rule{\linewidth}{1pt}}

\begin{abstract}
\noindent A crystal on a curved surface or in a curved space must in general break into grains, and the grain boundaries cost energy. We determine when this cost vanishes, how large it is near a curved point, and which convex shapes can avoid it. A crystal on a Riemannian $d$-manifold (triangular for $d=2$, cubic for $d=3$) is modelled by a field of frames, modulo the point group $G$ of the lattice, that is parallel away from its jumps; a jump of misorientation angle $t$ costs $t\log(e\pi/t)$, the Read--Shockley profile. We prove that the least cost vanishes exactly when the Levi-Civita holonomy lies in one conjugate of $G$, and that near a point where the curvature has size $k>0$ the cost of a ball of radius $r$ is comparable to $kr^{d+1}\log(e\pi/(kr^2))$. Under an area constraint and a volume floor, smooth convex surfaces in $\R^3$ can shed the cost in the limit exactly at the polytopes whose vertex deficits are multiples of $\pi/3$, and smooth convex hypersurfaces in $\R^4$ exactly at three explicit families: the orthogonal boxes, one right simplex, and the prisms over one disphenoid. For $N$ particles with the Riesz energy $\sum|x-y|^{-s}$ on a fixed smooth compact manifold (on the sphere, the generalized Thomson problem) this cost gives, up to constant factors, the first geometry-dependent term of the minimal energy: on surfaces for $s>3$, given sharp Gaussian minorants for the triangular lattice, and on three-manifolds for all $s$ above an absolute threshold, which is not computed, given six statements from Hales' proof of the Kepler conjecture. Given the same minorants, ground states on a curved surface have defects of both signs, each of order $\sqrt N$ ($s>2$, chord distance). For convex shells in $\R^4$ that may vary with $N$ we compare relaxed quantities, for the same $s$ and given the same six statements: the relaxed excess energies of the particles lie between zero and the relaxed fixed-manifold limit, this limit is comparable to the relaxed geometric cost, and all of them vanish exactly at the three families; at positive values no lower bound of the relaxed particle energies by the geometric cost is proved. If the volume floor admits one of these polytopes, minimisers over shells and particles exist, their scaled excess energy tends to zero, and every limit of the minimising shells is such a polytope; at the largest such floor it is the regular four-cube. The three-dimensional particle argument develops a scheme of D.~Goel for flat space. The proofs were written and checked with AI tools and have not been peer reviewed.
\end{abstract}

{\small\noindent\textbf{Keywords.} Crystallization, curved crystals, grain boundaries, defects, curvature, holonomy, Riesz energy, generalized Thomson problem, functions of bounded variation, convex polytopes, sphere packing, Kepler conjecture.\par
\par}

\subsection*{Overview of the results}
A radial pair interaction prescribes no axes, yet at the scale of interfaces it can constrain the shape of the space that carries the particles. This manuscript isolates the geometric mechanism, the \emph{common frame principle}, and proves it in full. An orientation of a crystal with point group $G$ on a Riemannian $d$-manifold (triangular for $d=2$, cubic for $d=3$) is a section of the frame bundle modulo $G$. The admissible fields are those of bounded variation whose covariant derivative consists only of jumps, and the cost $\FF_d$ is the infimum of the integral of $\omega(\theta)=\theta\log(e\pi/\theta)$ over the interfaces, $\theta$ being the misorientation. We prove: (i) $\FF_d$ vanishes exactly when the Levi-Civita holonomy lies in one conjugate of $G$; (ii) an ordered loop law, which bounds the misorientation met by almost every loop of a sweep from below by the distance of its holonomy to the stabiliser of the orientation at its base point; (iii) at a point where the curvature has size $\kappa>0$ the cost of the ball of radius $r$ is comparable to $\kappa r^{d+1}\log(e\pi/\kappa r^2)$, although every admissible field has interfaces of infinite area there; (iv) under an area constraint and a volume floor, smooth convex surfaces in $\R^3$ can shed the cost in the limit exactly at the polytopes whose vertex deficits are multiples of $\pi/3$, and smooth convex hypersurfaces in $\R^4$ exactly at the polytopes whose regular part carries one cubic frame class, so that every other limit shape has a positive relaxed cost, whatever its regularity; (v) the latter polytopes are, up to similarity, the orthogonal boxes, the right simplex and the orthogonal prisms over one disphenoid, and the regular four-cube alone attains the largest ratio $1/16$ of volume to area${}^{4/3}$. The proof of (iv) in four dimensions shows that fields of vanishing cost leave on the limit body a parallel field of cubic frame classes, that such a field makes the boundary intrinsically flat away from the points whose normal cone has dimension at least three, and that intrinsically flat pieces of a convex hypersurface carry no second curvature measure, without any smoothness; convexity then leaves only polytopes. These proofs are complete modulo standard theorems on functions of bounded variation and on convex bodies, and the finite enumerations were reproduced by independent programs.

The particle theorem of the programme concerns the Riesz energy $\sum r^{-s}$. On a fixed smooth compact manifold the cost $\FF_d$ gives, up to constant factors, the first geometry-dependent term of the minimal energy. For convex shells in $\R^4$ that may vary with the number of particles the theorem compares relaxed quantities: it proves a chain of inequalities between them, determines when they vanish, and describes the shells that minimise the energy together with their particles; it gives no lower bound of the relaxed particle energies by the relaxed geometric cost at positive values (\cref{rem:notasserted}). It is stated as Theorem~B and reduced, by a complete argument, to three inputs: assertions about particles on surfaces, on three-manifolds, and on converging convex shells in $\R^4$. Parts~VI and~VII prove the three inputs, each from statements that are quoted from the literature and displayed as hypotheses (Theorem~C). \emph{Three-manifolds.} For all exponents above an absolute threshold the input is proved from six statements which are quoted from the published proof of the Kepler conjecture. A weighted comparison theorem, whose scheme comes from a preprint of Goel on periodic configurations in flat space, bounds the excess energy below by nonnegative charges, and the charges control the recognition of lattice patches; the orientation fields measured from a configuration are compact, and their jumps have a logarithmic cost; and the scaled excess energy converges to the minimum of an interface energy, by a recovery construction at every number of particles and a matching lower bound. \emph{Moving shells.} The input is proved from the same six statements. The lattice orientations of configurations whose scaled excess tends to zero converge to a parallel field of cubic frame classes on the limit body, and the last part of the proof of (iv) applies to this field: the limit body is a compatible polytope. \emph{Surfaces.} For every exponent $s>3$ the input is proved from one hypothesis, the existence of sharp Gaussian minorants for the triangular lattice, which was announced in 2026 with a formal proof that was not examined here; for chord distances the expansion is carried to all $s>2$, with a corrected leading term for $s\le3$. The ground states have defects of both signs, each of the order $\sqrt N$ in every curved region (\cref{cor:p2-defects,cor:p2-defectsall}). The threshold in three dimensions is computable in principle; no numerical value is given. \Cref{sec:audit,sec:p3-register,sec:p2-register} record what was and what was not verified. Part~V consolidates the gravitational notes of the programme: a six-particle probe that reads the scalar curvature and, in a supplied spacetime, the Einstein tensor, together with theorems showing that equilibrium of the particles cannot select the lapse or the field equations.

\statusbox{\textbf{\sffamily Status of the results.}\par\smallskip
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}X@{}}
Parts I--III, Theorem A & Complete proofs in this manuscript, without hypotheses. External ingredients are textbook results, cited where used, and the finite enumeration of \cref{app:comp}. The zero set of the relaxed cost is determined for all convex bodies in $\R^3$ and in $\R^4$ (\cref{thm:facet2,thm:closure}).\\[2pt]
Part IV, Theorem B & A complete reduction to the particle inputs \textup{(P2)}, \textup{(P3)}, \textup{(P3$'$)} of \cref{sec:particles}. The inputs are proved in Parts~VI and~VII from quoted external statements; Theorem~C in \cref{sec:intro} says exactly from which.\\[2pt]
Part V & Complete proofs. The results concern probes in a supplied geometry; no law of motion is derived.\\[2pt]
Part VI & The three-dimensional particle argument of the source, written out in full. Every statement is proved; external hypotheses are named in the heading of the statement. Quoted, and not verified here: the six statements \textup{(K1)--(K6)} of \cite{Hal}, on which the comparison theorem (\cref{thm:p3-W}) and all that follows from it rest. Results: \textup{(P3)} with one threshold for all manifolds (\cref{prop:p3-P3}), and \textup{(P3$'$)} (\cref{prop:p3-P3prime}). Register: \cref{sec:p3-register}.\\[2pt]
Part VII & The two-dimensional particle argument of the planar paper \cite{OKP}, written out in full. Quoted, and not verified here: the hypothesis \textup{(GM)} on Gaussian minorants (\cref{sec:p2-GM}). Results: \textup{(P2)} for every $s>3$ (\cref{prop:p2-P2}), and the expansion of the energy for chord distances and every $s>2$ (\cref{thm:p2-chord}). Register: \cref{sec:p2-table}.\\[2pt]
Review & The text was prepared with AI assistance and has not been refereed. \Cref{sec:audit} describes how the proofs were checked, and what was not checked.
\end{tabularx}}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}
Let $N$ particles repel one another through the pair law $r^{-s}$ on a space of finite volume. To leading order in $N$ the minimal energy is that of a lattice at the corresponding density, and it does not see the geometry of the space beyond its volume. The first term that does is produced by interfaces: a crystal cannot continue one lattice across a curved space, so it breaks into grains, and each interface between grains of different orientation costs energy per unit area. The programme summarised here asks what this term is, when it can vanish, and what its vanishing says about the shape of the space when the shape is allowed to change.

The interaction is radial and prescribes no axes. What it prescribes is a lattice, and hence a finite rotation group $G$, the proper point group of the lattice. The object that survives at the scale of interfaces is therefore a \emph{class} of local frames modulo $G$, and the decisive geometric question is whether parallel transport can continue one such class consistently. We call the answer the common frame principle: \emph{the interface cost vanishes exactly when the holonomy of the space preserves one frame class}, where ``one'' means that a single conjugate of $G$ must contain the transport around every loop. On a smooth space this is a condition on the Levi-Civita connection. On the boundary of a convex polytope it becomes a rigid combinatorial condition, and in three tangent dimensions it leaves exactly three families of shapes.

The manuscript has two layers, and it keeps them apart. The geometric layer (Parts I--III) is proved completely. It concerns orientation fields of bounded variation and involves no particles. The particle layer asserts that on a fixed smooth compact manifold the geometric cost is, up to two-sided constants, the coefficient of the first geometry-dependent term of the Riesz energy; for convex shells that vary with the number of particles it compares relaxed quantities and determines when they vanish. Part IV formulates this as a theorem on three precisely stated inputs and proves the passage from the inputs to the theorem. Part VI proves the two inputs in three dimensions, and Part VII the input in two dimensions; each proof is complete except for statements that are quoted from the literature, and these are displayed as hypotheses wherever they are used. Part V treats the gravitational notes that accompany the programme. Part VI also contains the side results of the source that the first five parts do not need.

\subsection{Orientation fields and the geometric cost}\label{sec:intro-def}
Throughout, $d\in\{2,3\}$. The reference lattices of covolume one are
\begin{align*}
 L_2&=b_\triangle^{-1/2}\big(\Z(1,0)+\Z(\tfrac12,\tfrac{\sqrt3}2)\big), & b_\triangle&=\tfrac{\sqrt3}{2},\\
 L_3&=2^{-1/3}D_3, & D_3&=\{k\in\Z^3:k_1+k_2+k_3\in2\Z\},
\end{align*}
the triangular and the face-centred cubic lattice. Their proper rotation groups are
\begin{align*}
 G_2&=\{\text{rotations by multiples of }\pi/3\}\subset\SO(2),\\
 G_3&=\{\text{signed permutation matrices of determinant one}\}\subset\SO(3),
\end{align*}
of orders $6$ and $24$. On an oriented Riemannian $d$-manifold $M$ an \emph{orientation} at $x$ is an oriented linear isometry $Q\colon\R^d\to T_xM$ modulo right multiplication by $G_d$; the distance $\dG$ between two orientations at the same point is the least rotation angle between representatives. An orientation is recorded faithfully by a tensor $T_d(Q)$ (the sixth power of a unit vector for $d=2$, the quartic $\sum_j(Qe_j)^{\otimes4}$ for $d=3$; \cref{sec:classes}). The class $\cA_d(O)$ of \emph{admissible fields} on an open set $O\subset M$ consists of the measurable orientation fields $U$ whose tensor has bounded variation and whose covariant derivative is a pure jump measure (\cref{def:admissible}). On the jump set $J_U$, with traces $U^\pm$, the \emph{misorientation} is $\theta_U=\dG(U^-,U^+)$. With
\begin{equation}\label{eq:omega}
 \omega(t)=t\log\frac{e\pi}{t}\quad(0<t\le\pi),\qquad\omega(0)=0,
\end{equation}
the geometric cost of a field and of a region are
\begin{equation}\label{eq:F}
 J_\omega(U;O)=\int_{J_U\cap O}\omega(\theta_U)\,\dd\HH^{d-1},\qquad
 \FF_d(O)=\inf_{U\in\cA_d(O)}J_\omega(U;O),\qquad\inf\emptyset=+\infty.
\end{equation}
No boundary values are prescribed and no interaction exponent enters. The weight $\omega$ is the Read--Shockley profile \cite{RS}; its role in Parts I--III is that of a fixed concave gauge, and \cref{prop:concave} shows what changes for other gauges.

For a base point $o\in M$ and a piecewise smooth loop $\gamma$ at $o$ let $H_\gamma\in\SO(T_oM)$ be the Levi-Civita parallel transport around $\gamma$. For a finite group $G\subset\SO(d)$ we say that $M$ has the \emph{common frame property} if
\begin{equation}\label{eq:PG}
 \PG_G(M)\colon\qquad\exists\,Q\colon\R^d\to T_oM\ \text{oriented isometry}\quad\forall\gamma\qquad Q^{-1}H_\gamma Q\in G .
\end{equation}
The isometry $Q$ is chosen once, for all loops. The property does not depend on $o$ when $M$ is connected. For a convex polytope $P\subset\R^{d+1}$ the property is understood for the flat manifold $(\partial P)_{\rm reg}$, the boundary with all faces of dimension at most $d-2$ removed, on which one passes from one facet to the next by unfolding (\cref{sec:poly}); we then call $P$ \emph{compatible}. For $d=2$ compatibility means that every vertex deficit is a multiple of $\pi/3$ (\cref{lem:compat2}).

To let the shape vary, fix $A>0$ and $v_0>0$ and write $\cK_{A,v_0}$ for the convex bodies $K\subset\R^{d+1}$ with $\HH^d(\partial K)=A$ and $|K|\ge v_0$, and $\cK^\infty_{A,v_0}$ for those with $C^\infty$ boundary. The \emph{relaxed geometric cost} of a convex body $K$ is
\begin{equation}\label{eq:Fbar}
 \Fbar_d(K)=\inf\Big\{\liminf_{j\to\infty}\FF_d(\partial K_j)\ :\ K_j\in\cK^\infty_{A,v_0},\ K_j\to K\ \text{in the Hausdorff distance}\Big\},
\end{equation}
with $\inf\emptyset=+\infty$. The same floor $v_0$ is used even if $|K|=v_0$.

\subsection{Theorem A: the geometric form}
\begin{theoremA}[Common frame principle, geometric form]
Let $d\in\{2,3\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Criterion.)} Let $M$ be a connected smooth oriented Riemannian $d$-manifold without boundary. Then
\[\FF_d(M)=0\quad\Longleftrightarrow\quad\PG_{G_d}(M).\]
If $M$ is compact, then $\FF_d(M)<\infty$.
\item \textup{(Loop law.)} Let $U\in\cA_d(O)$ and let $(\gamma_p)_{p\in P}$ be a sweep of $O$ by embedded loops \textup{(\cref{def:sweep})}. For almost every $p$ the loop $\gamma_p$ meets $J_U$ in a countable set, and for every point $x_0$ of $\gamma_p$ outside it
\[
 \dist\big(H_{\gamma_p},\Stab U(x_0)\big)\ \le\ \sum_{x\in\gamma_p\cap J_U}\theta_U(x),
\]
where $H_{\gamma_p}$ is the holonomy based at $x_0$, $U(x_0)$ is the value at $x_0$ of the representative of $U$ along the loop that has one-sided limits everywhere when it is read in a parallel frame, $\Stab U(x_0)\subset\SO(T_{x_0}M)$ is the conjugate of $G_d$ fixing this class, and the distance is the rotation angle.
\item \textup{(Local cost of curvature.)} Let $p\in M$ and let $\kappa>0$ be the largest angular norm of $\Rm_p(e_1,e_2)$ over orthonormal pairs. There are constants $0<c\le C$ depending only on $d$ and a radius $r_0>0$ such that for $0<r\le r_0$
\[
 c\,\kappa r^{d+1}\log\frac{e\pi}{\kappa r^2}\ \le\ \FF_d(B_r(p))\ \le\ C\,\kappa r^{d+1}\log\frac{e\pi}{\kappa r^2}.
\]
Every $U\in\cA_d(B_r(p))$ has $\HH^{d-1}(J_U)=\infty$ and jumps of arbitrarily small positive misorientation.
\item \textup{(Faceting.)} Let $K\in\cK_{A,v_0}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $d=2$: $\Fbar_2(K)=0$ if and only if $K$ is a polytope all of whose vertex deficits are positive multiples of $\pi/3$. Such a polytope has at most twelve vertices.
\item For $d=3$: $\Fbar_3(K)=0$ if and only if $K$ is a compatible polytope.
\end{enumerate}
In both cases, if the cost vanishes there are $K_\rho\in\cK^\infty_{A,v_0}$ with $K_\rho\to K$ and $\FF_d(\partial K_\rho)\le C_K\rho$.
\item \textup{(Classification and selection.)} A convex polytope $P\subset\R^4$ with nonempty interior is compatible if and only if it is similar to an orthogonal box $\prod_{i=1}^4[0,l_i]$, to the right simplex $\conv\{0,e_1,e_2,e_3,e_4\}$, or to an orthogonal prism $T\times[0,L]$ over the disphenoid $T=\{(x,y,z)\in\R^3:|y|\le x\le\min(z,1-z)\}$. On compatible polytopes $|P|/\HH^3(\partial P)^{4/3}\le1/16$, with equality exactly for the regular four-cube.
\end{enumerate}
\end{theoremA}

The five parts are \cref{thm:criterion,prop:finite} (i), \cref{thm:loop} (ii), \cref{thm:local} (iii), \cref{thm:facet2,thm:closure} with \cref{prop:recovery} (iv) and \cref{thm:families,prop:ratios} (v). With (v), the zero set of $\Fbar_3$ consists of the members of three explicit families; by compactness, a smooth shell of small cost is close to one of them (\cref{cor:cheapshells}). In (iv)(a) the regular tetrahedron, octahedron and icosahedron qualify, with the deficits $\pi$, $2\pi/3$ and $\pi/3$; the cube and the regular dodecahedron, with the deficits $\pi/2$ and $\pi/5$, do not. Three features deserve emphasis. In (i), the order of the quantifiers in \eqref{eq:PG} matters: on the boundary of a product of two equilateral triangles the holonomy around every edge is conjugate to a cubic rotation, yet no common frame exists (\cref{ex:triangles}). In (iii), the cost is finite although the interfaces have infinite area, because small misorientations are cheap; a concave gauge $f$ gives a finite cost exactly if $\int_0f(t)\,t^{-3/2}\,\dd t<\infty$ (\cref{prop:concave}). In (iv) and (v), the curvature of a compatible polytope has not disappeared; it is concentrated on a set of dimension $d-2$, which carries no interface measure but decides which interface-free fields exist.

Part (iv)(b) is proved in full generality in \cref{sec:zeroset} to \cref{sec:p3-straight}. Two shorter arguments precede it, which are independent of it and show the mechanism in special cases. If the limit is already known to be a polytope, the frame class can be followed across each rounded ridge (\cref{thm:facet3}). And for an arbitrary convex body the loop law itself survives in the limit, as a statement about the normals of $K$ along almost every loop (\cref{thm:limitloop}); it shows for concrete bodies, for instance for all bodies with a boundary of class $C^{1,1}$, which loops force the cost (\cref{thm:necessary,cor:smoothpositive}).

\subsection{Theorem B: the particle form}
For $N$ distinct points on a compact $M$ of volume $A$ let $h=(A/N)^{1/d}$ and
\begin{equation}\label{eq:D}
 \cM_{d,s}(M,N)=\min_{\#X=N}\sum_{x\ne y\in X}\dist(x,y)^{-s},\qquad
 D_{d,s,N}(M)=h^{d-1}\big(h^s\cM_{d,s}(M,N)-NZ_{d,s}\big),
\end{equation}
where $Z_{d,s}=\sum_{v\in L_d\setminus\{0\}}|v|^{-s}$ and $\dist$ is the geodesic distance or the chord of a fixed smooth isometric embedding. For convex bodies in $\R^4$ we use chords and write $D_N(K)=D_{3,s,N}(\partial K)$. Two particle relaxations and one continuum relaxation accompany \eqref{eq:Fbar}:
\begin{equation}\label{eq:relax}
\begin{aligned}
 \cR_s(K)&=\inf_{\cK_{A,v_0}\ni K_N\to K}\ \liminf_{N}D_N(K_N), &
 \cR_s^{\infty,+}(K)&=\inf_{\cK^\infty_{A,v_0}\ni K_N\to K}\ \limsup_{N}D_N(K_N),\\
 \overline{\cI}_s(K)&=\inf_{\cK^\infty_{A,v_0}\ni K_j\to K}\ \liminf_{j}\cI_{3,s}(\partial K_j), &
 \cI_{d,s}(M)&=\lim_{N\to\infty}D_{d,s,N}(M).
\end{aligned}
\end{equation}
Again $\inf\emptyset=+\infty$. The particle inputs \textup{(P2)}, \textup{(P3)} and \textup{(P3$'$)} are stated in \cref{sec:particles}. In brief, \textup{(P$d$)} asserts that on every smooth compact $M$ the limit $\cI_{d,s}(M)$ exists and equals the minimum over $\cA_d(M)$ of an interface integral with a density $\tau_{d,s}$ satisfying $c_{d,s}\omega(\theta)\le\tau_{d,s}\le C_{d,s}\omega(\theta)$, for $s>3$ when $d=2$ and for all sufficiently large $s$ when $d=3$; and \textup{(P3$'$)} asserts that on converging convex shells in $\R^4$ the scaled excess is asymptotically nonnegative and can tend to zero only if the limit is a compatible polytope.

\begin{theoremB}[Common frame principle, particle form, given the inputs]
Let $d\in\{2,3\}$ and let $s$ be in the range of the inputs named in each part.
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item Assume \textup{(P$d$)}. For every smooth compact connected oriented Riemannian $d$-manifold $M$,
\[
 c_{d,s}\,\FF_d(M)\le\cI_{d,s}(M)\le C_{d,s}\,\FF_d(M),\qquad
 \cI_{d,s}(M)=0\iff\FF_d(M)=0\iff\PG_{G_d}(M),
\]
and $\cM_{d,s}(M,N)=NZ_{d,s}h^{-s}+h^{-(s+d-1)}\big(\cI_{d,s}(M)+o(1)\big)$.
\item Assume \textup{(P$d$)}. At a point of curvature $\kappa>0$ the infimum of $\int_{J_U}\tau_{d,s}$ over $\cA_d(B_r(p))$ is comparable to $\kappa r^{d+1}\log(e\pi/\kappa r^2)$ for small $r$.
\item Assume \textup{(P3)} and \textup{(P3$'$)}. For every convex body $K\subset\R^4$,
\[
 0\le\cR_s(K)\le\cR_s^{\infty,+}(K)\le\overline{\cI}_s(K),\qquad
 c_{3,s}\Fbar_3(K)\le\overline{\cI}_s(K)\le C_{3,s}\Fbar_3(K),
\]
and each of the four quantities $\cR_s(K)$, $\cR_s^{\infty,+}(K)$, $\overline{\cI}_s(K)$, $\Fbar_3(K)$ vanishes if and only if $K\in\cK_{A,v_0}$ is a compatible polytope, that is, a member of one of the three families of \textup{Theorem A(v)}.
\item Assume \textup{(P3)} and \textup{(P3$'$)} and let $v_0\le A^{4/3}/16$. Minimisers of the energy over shells in $\cK_{A,v_0}$ and sites on them exist, their scaled excess tends to zero, and every Hausdorff limit of translates of the minimising shells is a compatible polytope. If $v_0=A^{4/3}/16$ the shells converge, modulo rigid motions, to the regular four-cube.
\end{enumerate}
\end{theoremB}
\begin{theoremC}[The particle inputs]
\begin{enumerate}[label=\textup{(\alph*)}]
\item Assume \textup{(GM)}, the existence of sharp Gaussian minorants for the triangular lattice \textup{(\cref{sec:p2-GM})}. Then \textup{(P2)} holds: for every $s>3$.
\item Assume the statements \textup{(K1)--(K6)} from the proof of the Kepler conjecture \textup{(\cref{sec:p3-hales})}. Then \textup{(P3)} and \textup{(P3$'$)} hold, with one threshold $s_0$ that is an absolute constant.
\end{enumerate}
Consequently \textup{(B1)} and \textup{(B2)} hold for $d=2$ and all $s>3$, given \textup{(GM)}, and \textup{(B1)--(B4)} hold for $d=3$ and all $s\ge s_0$, given \textup{(K1)--(K6)}.
\end{theoremC}
Theorem B is proved in \cref{sec:thmB}; Theorem~C collects \cref{prop:p2-P2,prop:p3-P3,prop:p3-P3prime}. The two hypotheses have different standing. \textup{(K1)--(K6)} belong to a published and much examined proof, which uses extensive computer calculations; \textup{(GM)} is announced in a preprint. Neither was verified for this edition. In the notation of the Unified edition \cite{OKU}, Theorem~A there is the conjunction of Theorem A(i), (iii)--(v) and Theorem B here; \cref{app:concordance} gives the concordance. No equality between positive values of the four relaxed quantities is asserted, and no rate of convergence uniform in the shape is used.

\paragraph{Defects on curved surfaces} On surfaces the proof also counts the defects. Let $N$ particles with the energy $r^{-s}$ minimise their energy on a closed surface that is not flat, for the chord distance and $s>2$. Given \textup{(GM)}, in every open set in which the Gaussian curvature does not vanish identically the number of the sites with fewer than six neighbours in a Delaunay triangulation and the number of those with more than six are each bounded below and above by constant multiples of $\sqrt N$ (\cref{cor:p2-defects,cor:p2-defectsall}). The Coulomb and the logarithmic interactions, and so the classical Thomson problem, are not covered.

\subsection{The main ideas}\label{sec:ideas}
This subsection describes the argument without proofs; every assertion in it is made precise and proved at the places that are cited.

\emph{A crystal is a field of frames that can jump but not bend.} At the scale of interfaces what is left of a lattice is its frame modulo the finite group $G_d$. A slow rotation of the frame would strain the lattice over a whole region, which costs far more than an interface. So the admissible fields are parallel between their jumps, and all the change of orientation is concentrated on interfaces. Follow such a field around a loop: between the jumps it is transported by the connection, and after one turn it must return to itself modulo $G_d$. The jumps along the loop therefore make up for the holonomy (\cref{thm:loop}). This is the mechanism of the whole theory. It turns the cost of interfaces into a statement about curvature, and it says when the cost vanishes: exactly when one frame class survives the transport around every loop (\cref{thm:criterion}).

\emph{The price of curvature is finite, at every scale at once.} Around a small disc of radius $r$ at curvature $\kappa$ the holonomy is of order $\kappa r^2$, so interfaces are unavoidable in every disc, however small. For small $\theta$ the gauge $\omega(\theta)=\theta\log(e\pi/\theta)$ is only a little larger than $\theta$ itself, so that small misorientations are cheap, and this decides the outcome: a hierarchy of ever finer grains, with misorientations of order $\kappa r^24^{-k}$ at the scale $2^{-k}r$, has infinite area but finite cost, of order $\kappa r^{d+1}\log(1/\kappa r^2)$, and no field does better by more than a constant factor (\cref{thm:local}).

\emph{How a shell escapes the price.} If the shape is free, curvature need not vanish. It is enough that it retreats to a set which carries no interfaces and whose holonomy lies in the group. For convex surfaces in $\R^3$ this means finitely many cone points with deficits in $\frac\pi3\Z$ (\cref{thm:facet2}). For convex bodies in $\R^4$ the flat facets must be glued so that one cubic frame class passes through all two-dimensional faces (\cref{thm:facet3}). This condition is rigid: it makes the directions of the edges at a vertex crystallographic, reduces the possibilities to a finite list of integral Gram matrices, and leaves three families, the boxes, one simplex and the prisms over one disphenoid (\cref{thm:families}). Among them the regular cube has the largest volume for its area (\cref{prop:ratios}). In this sense a radial interaction, which knows nothing of axes, can select the cube: it does so when the prescribed volume is as large as the class permits (Theorem~B(B4)).

\emph{Why nothing but polytopes remains.} Let smooth shells with ever cheaper fields converge to a convex body $K$ in $\R^4$ about which nothing is known. The second derivatives of the shells do not converge, and neither do their connections. But if the fields are read in frames that depend on the normal alone, they converge, and the limit is a field of frame classes on $\partial K$ which varies no more than $K$ bends, and not at all as long as the normal moves along one great circle (\cref{prop:limitfield}). Such a field can be integrated: near every boundary point whose normal cone has dimension at most two it develops $\partial K$ isometrically into $\R^3$ (\cref{thm:p3-flatchart}). So $\partial K$ is intrinsically flat outside a set of dimension one. For a smooth hypersurface the Gauss equation would now say that the second symmetric function of the curvatures vanishes; in an integrated form this is true for every convex hypersurface (\cref{prop:flatsigma}). Hence the curvature that is left sits on the set of dimension one, where it takes finitely many densities. It obeys a balance law, like the tensions in a system of strings, and convexity does not allow the strings to bend. So the set consists of straight edges with finitely many vertices, and $K$ is a polytope (\cref{thm:closure}).

\emph{From particles to frames.} The energy of $N$ particles exceeds the lattice value by a sum of local terms without a sign. Two facts make the excess readable. First, the pressure, that is, the response of the lattice energy to a change of density, cancels the first variation of every shell of the interaction exactly (\cref{lem:pressure}, \cref{lem:p3-cancel}); after this cancellation the excess is quadratic in the strain. Secondly, the lattice is optimal locally, not only on average. In three dimensions this is taken from the local theorems in the proof of the Kepler conjecture, which survive for steep power laws (\cref{thm:p3-W}); in two dimensions it comes from sharp Gaussian minorants (\cref{prop:p2-strain}). The result is that the squared strain, summed over the bonds, is bounded by the excess, which has the order of an interface area. The labels of the lattice then give a frame field whose circulation is quantised, because a closed chain of contacts develops into a lattice vector. Quantised circulation can only be accommodated by dislocations, whose fields are logarithmic; this produces the gauge $\omega$ from below and excludes a diffuse rotation (\cref{thm:p3-coframe}).

\emph{The limit is an interface energy.} The cost of an interface between two half-lattices is defined by a cell problem in which nothing is prescribed near the interface. The upper bound builds a configuration with exactly $N$ particles for every admissible field, grains down to a small scale included (\cref{prop:p3-upper,thm:p2-recovery}); the lower bound cuts a given configuration into boxes at an intermediate scale, on which space is flat to the accuracy that is needed, and compares each box with the cell problem (\cref{prop:p3-lower,thm:p2-lower}). For shells that move with $N$, the lattice orientations of configurations of vanishing excess have a limit of the same kind as the cheap fields above, a parallel field of frame classes on the limit body (\cref{prop:p3-shelltensor}), and the limit body is a compatible polytope for the same reason.

\subsection{Architecture, status and verification}
\Cref{fig:architecture} shows the logical structure. Solid arrows are implications proved in this manuscript without external hypotheses beyond textbook results. The dashed boxes are the particle inputs; they are proved in Parts~VI and~VII from the quoted statements that are named in them.
\begin{figure}[ht]
\centering
\includegraphics[width=.98\linewidth]{figures/architecture.pdf}
\caption{Dependencies. Parts I--III and V are self-contained modulo textbook results. Theorem B uses the particle inputs only through their statements. The proofs of the inputs use the quoted statements named in the dashed boxes (Theorem C).}
\label{fig:architecture}
\end{figure}

\noindent Parts~VI and~VII lie behind the dashed boxes. In Part~VI, \cref{sec:p3-conv} to \cref{sec:p3-assembly} contain the derivation of \textup{(P3)} and \textup{(P3$'$)}, \cref{sec:p3-exponent} to \cref{sec:p3-finite} the complements, and \cref{sec:p3-register} the register. In Part~VII, \cref{sec:p2-setting} states the theorems and explains the plan of the proof, \cref{sec:p2-rigidity} to \cref{sec:p2-long} contain the derivation of \textup{(P2)}, \cref{sec:p2-complements} contains complements, and \cref{sec:p2-register} the consequences and the register. The planar argument uses one theorem of Part~VI, the compactness theorem for orientation fields (\cref{thm:p3-coframe}), which involves no particles.

\paragraph{What is used from outside}
Parts I--III use the following standard results, cited at the point of use: the structure, slicing, gluing and compactness theorems for functions of bounded variation \cite{AFP} and a counting inequality for Lipschitz maps \cite{Fed}; the chain rule for functions of bounded variation and the theorem of Federer and Vol'pert on their jumps \cite{AFP}; Alexandrov's theorem on the second derivatives of concave functions and the area formula for Lipschitz maps \cite{EG}; the coarea formula for rectifiable sets \cite{Fed}; the Blaschke selection theorem, the continuity of volume and surface area, the local Steiner formula, the weak continuity of curvature measures, the approximation by smooth bodies and the fact that almost every direction is normal to a convex body at a single point \cite{Sch}; the Gauss equation and the second variation of the energy of curves \cite{dC}; the uniqueness of Gromov--Hausdorff limits \cite{BBI}; the covering-space fact that a proper local homeomorphism onto a connected surface is a finite covering \cite{For}; and the elementary fact that the face angles at a vertex of a convex polyhedral angle sum to less than $2\pi$ \cite{Ale}. Part~V uses the Gauss equation for hypersurfaces \cite{Gou} and the first variation of the Einstein--Hilbert action \cite{Wald}. Parts~VI and~VII use further textbook results and the rigidity theorem of Friesecke, James and M\"uller \cite{FJM}, and they rest on the hypotheses \textup{(K1)--(K6)} and \textup{(GM)} of Theorem~C; every statement that depends on one of these says so in its heading. The classification uses a finite enumeration of $55\,341$ integer matrices. It was run with the two programs of the source edition and with an independent third implementation; the three agree (\cref{app:comp}).

\paragraph{What changed relative to the earlier editions}
The Unified edition \cite{OKU} states one Theorem~A that combines the geometric and the particle assertions under standing hypotheses. It proves the geometric assertions in condensed form, and it obtains the zero set of the relaxed geometric cost on convex bodies in $\R^4$ through the particle limit. Here the two layers are separated. Every geometric statement is proved in full, with all intermediate lemmas (the gluing, path and slicing lemmas for admissible fields; the uniform geometry of a rounded polytope; charts and frames on converging convex surfaces), and Theorem~A is free of particle inputs. In particular the faceting statements, Theorem~A(iv), are proved for the geometric cost itself and for all convex bodies, with the volume floor: in $\R^3$ by quantisation of the curvature measure (\cref{sec:facet2}), and in $\R^4$ by the closure theorem (\cref{thm:closure}). The source has the second statement for the particle limit only. Two steps of the present proof are new: the limit of fields of small cost is taken directly, without particles (\cref{prop:limitfield,prop:atlas0}), and the curvature measure of a convex hypersurface is shown to vanish on its intrinsically flat pieces by an elementary argument (\cref{prop:flatsigma}), where the source quotes a statement on limits of Riemannian manifolds. The second step also removes that quotation from the particle argument. For polytopes there is a shorter proof, by following the frame class across each rounded ridge (\cref{sec:facet3}), and for arbitrary convex bodies a loop law for the limit body (\cref{sec:closure}). The infimum in the definition of $\FF_d(M)$ is shown to be attained on compact manifolds (\cref{prop:existence}). The classification was re-derived and its finite parts recomputed, and an exhaustive search over the polytopes spanned by vertices of the four-cube found no further compatible shape (\cref{app:comp}). The particle chapters of the Unified edition for $d=3$ are written out in Part~VI, and the planar paper which it reproduces as a supplement is written out in Part~VII; the outcome of the audit is \cref{sec:audit}. The closure theorem of the source for particle configurations is divided into a statement about configurations (\cref{prop:p3-shelltensor,prop:p3-atlas}) and a theorem of convex geometry (\cref{thm:p3-polytope}), which serves Theorem~A as well and is extended to arbitrary finite rotation groups (\cref{thm:p3-finite}); the threshold of the comparison theorem is shown to be the same for all spaces (\cref{lem:p3-counting}) and computable in principle (\cref{thm:p3-effective}); the faceting theorems are extended to prescribed area \emph{and} volume (\cref{thm:p3-exactvol}); and the constant of the source for the round three-sphere is proved (\cref{prop:p3-sphere}).

This second version corrects the abstract of the first, of the same date (\doi{10.5281/zenodo.25718422}), which stated the two-sided comparison with the energy for convex shells in $\R^4$ too broadly. The abstract, the overview and \cref{sec:intro} now state it for fixed smooth manifolds, and the results on shells separately, as in Theorem~B(B3) and~(B4). Three references were added in \cref{sec:credits}. No theorem and no proof was changed.

\subsection{Earlier work, and what is taken from it}\label{sec:credits}
The programme builds on work of others. This subsection records it, starting from the references of the source documents \cite{OKU,OKP}.

\paragraph{Curved crystals} In the physical theory the curvature of a crystalline surface is screened by defects; see Bowick, Nelson and Travesset \cite{BNT} and, for the sphere, \cite{BCNT}. Grain boundary scars were observed on spherical colloidal crystals by Bausch et al.\ \cite{Bau}; the number of the excess defects in a scar grows there linearly with the radius of the sphere in units of the lattice spacing, that is, like $\sqrt N$. For the energies $\sum r^{-s}$ with $s>2$ the order $\sqrt N$ is proved in Part~VII, given \textup{(GM)}, as a lower and an upper bound (\cref{cor:p2-defects,cor:p2-defectsall}). Pleats were observed on surfaces of negative curvature by Irvine, Vitelli and Chaikin \cite{IVC}. Azadi and Grason \cite{AzG} found within continuum elasticity that the number of scars grows without bound as the lattice spacing decreases. Travesset \cite{Tra1,Tra2} proposed ground states that are made of grain boundaries, and concluded that the correction to the energy $\sum r^{-s}$ on a surface has the order $N^{(s+1)/2}$, which is the order of the interface term of Theorem~B for $d=2$. Crystals in curved three-dimensional space were considered by Straley \cite{Str}.

\paragraph{Shapes that shed curvature} That a crystalline shell can lower its energy by becoming faceted, so that its curvature gathers at points, is known in physics. Lidmar, Mirny and Nelson \cite{LMN} explained the faceted shape of large viruses in this way, by the elasticity of thin shells. Zaanen, Balm and Beekman \cite{ZBB} described how a crystal that fills a curved space can confine the curvature to defects: for a square lattice the curvature of a sphere to the eight corners of a cube, and for a cubic lattice that of a three-sphere to the edges of a four-dimensional cube. The metrics of the polytopes in Theorem~A(iv)(a), flat with at most twelve cone points whose deficits are multiples of $\pi/3$, belong to those studied by Thurston \cite{Thu}, who described the space of the shapes of polyhedra with given cone angles and used it for the triangulations of the sphere with at most six triangles at a vertex. The criterion (i), the size law (iii), the statements (iv) on limits of smooth shells and the list of families (v) of Theorem~A were not found in these works.

\paragraph{The energy of many points} For $s>d$ the minimal Riesz energy of $N$ points has the order $N^{1+s/d}$, with a coefficient that depends on the manifold through its volume only; this is due to Kuijlaars and Saff \cite{KuS} for spheres and to Hardin and Saff \cite{HS} in general. In dimension two the coefficient is that of the triangular lattice if this lattice is universally optimal, as Cohn and Kumar conjectured \cite{CK}; a proof was announced in \cite{OAI}, and the consequence for surfaces was drawn by Kriebel \cite{Kri} and, for homogeneous submanifolds, by Goel \cite{Goe2}. In dimension three the value of the coefficient for sufficiently large exponents is announced by Goel \cite[Thm.~1.3]{Goel}. So the leading term in Theorem~B is not claimed here to be new; the subject of this manuscript is the next term. For interactions of longer range the next term is a property of the flat space; see Sandier and Serfaty \cite{SaS}, Petrache and Serfaty \cite{PeS}, B\'etermin and Sandier \cite{BeS}, the conjectures of Brauchart, Hardin and Saff \cite{BrHS}, and, on homogeneous manifolds, \cite{BGHM,Goe3}. Calef et al.\ \cite{Cal} compare the further terms on the sphere with the defects in numerical experiments.

\paragraph{Crystallisation} In the plane it was proved for the sticky disc by Heitmann and Radin \cite{HeR} and for potentials of Lennard-Jones type by Theil \cite{The}, and in space by Flatley and Theil \cite{FlT} for a class of potentials with a three-body term; see the review of Blanc and Lewin \cite{BlL}. For steep pair potentials in space, among periodic configurations, it is announced by Goel \cite{Goel}. The analogous questions in dimensions $8$ and $24$ are settled in \cite{CKMRV}; partial results on the triangular lattice are in \cite{Mon,HaT,Leb}. Gruber \cite{Gru} proved that the minimisers of sums of moments on a surface are asymptotically regular hexagonal patterns.

\paragraph{Interfaces} The law $\theta\log(1/\theta)$ is due to Read and Shockley \cite{RS}. Lauteri and Luckhaus \cite{LaL} proved it up to constants for a planar model with dislocation cores, and identified the limits of fields of low energy as rotations that only jump. Fortuna, Garroni and Spadaro \cite{FGS} obtained the full variational limit for a model of this kind: a functional on fields of rotations that only jump, with a density which is defined by a cell problem and bounded above and below by the Read--Shockley law. The interface integrals of Theorem~B have this form. Corica and Spadaro \cite{CoS} treat interfaces between crystals of different spacing, Grabner and Theil \cite{GrT} the leading constant of the law for free dislocations, and Giuliani and Theil \cite{GiT} a lattice model. Limits of particle systems with grains were derived for brittle interactions by Friedrich, Kreutz and Schmidt \cite{FKS} and by Kreutz and Ziereis \cite{KrZ}. De Luca and Friesecke \cite{dLF} use a discrete Gauss--Bonnet theorem in a proof of crystallisation, and Badal and Cicalese \cite{BaC} study vortices joined by line defects on closed surfaces.

\paragraph{Methods taken from others} The proofs are written out here in full, but the following methods are not original to the programme.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{The weighted comparison} (\cref{sec:p3-W,sec:p3-W2,sec:p3-W3}). The scheme of the proof comes from Goel's preprint \cite{Goel}, to whose Lemmas~2.1--2.4, estimate (G1) and Sections~5.1 and~5.2 the source refers. These treat periodic configurations in flat space, and the following steps have their counterparts there: the recognition of a Barlow packing from the contacts by a compactness argument (\cref{lem:p3-inference}); the edge lengths as coordinates of the cells (\cref{lem:p3-distorted}); the comparison of a Voronoi cell with the shares of the cells at its site (\cref{lem:p3-devcells}); the expression of a long distance by the errors of the contacts, with coefficients of total size $O(D^2)$ and a quadratic remainder (\cref{lem:p3-patch,prop:p3-band}); the completion of the configuration to a saturated packing (\cref{lem:p3-reduction,lem:p3-credit}); and the transfers of volume that are obtained from the decomposition stars of Hales (\cref{lem:p3-credit}). The result there is one inequality for a whole periodic configuration \cite[Thm.~6.1]{Goel}; finite clusters in flat space are reduced to it by periodic repetition \cite[Thm.~1.2]{Goel}, and grain boundaries and curved spaces are not treated. The source and this manuscript need the comparison in a stronger form, with an arbitrary cut-off weight and with charges that do not depend on the weight, and for windows in curved spaces; the passage to interfaces and to curved manifolds rests on this. The inputs from the proof of the Kepler conjecture are of the same kind \cite{Hal,HalRev,HalFT}.
\item \emph{The logarithmic lower bound for the jumps} (\cref{sec:p3-coframe,sec:p2-orientation}) rests on a ball construction. It goes back to Jerrard \cite{Jer} and Sandier \cite{San} for the Ginzburg--Landau energy. Lauteri and Luckhaus \cite{LaL} introduced it for dislocations, and the source follows them, its use in \cite{FGS} and its abstract form in \cite[Sect.~4, 5]{CoS}.
\item \emph{The bound for the energy from Gaussian minorants} (\cref{sec:p2-rigidity}) is the linear programming bound of Cohn and Kumar \cite{CK}, and the rigidity estimate used in \cref{sec:p2-orientation} is that of Friesecke, James and M\"uller \cite{FJM}.
\item \emph{The closure argument.} The plan of \cref{sec:p3-singular,sec:p3-straight} is that of \cite{OKU}, which uses a result of Lebedeva and Petrunin \cite{LP} at the place of \cref{prop:flatsigma}.
\end{enumerate}

\subsection{Conventions}
Manifolds are smooth, oriented and without boundary; $B_r(p)$ is the open geodesic ball. $\HH^k$ is the $k$-dimensional Hausdorff measure of the relevant distance, $\LL^k$ Lebesgue measure and $|E|$ the Lebesgue measure of $E\subset\R^n$. A \emph{convex body} is a compact convex set with nonempty interior. The rotation angle of $R\in\SO(d)$ is $\ang R\in[0,\pi]$, and $d_{\SO}(R,R')=\ang(R^{-1}R')$ is the bi-invariant geodesic distance on $\SO(d)$, normalised so that a rotation by $t\in[0,\pi]$ about a fixed axis is at distance $t$ from the identity. For a skew endomorphism $B$ we write $\|B\|=(-\tr B^2/2)^{1/2}$, so that $\ang\exp B=\|B\|$ when $\|B\|\le\pi$; in dimension two $\|\Rm_p(e_1,e_2)\|$ is the absolute Gaussian curvature. Constants $c,C$ may change from line to line; their dependence is indicated when it matters. The symbol $a\asymp b$ means $cb\le a\le Cb$.

\clearpage
\part{Orientation fields on a fixed manifold}\label{part:fields}

\section{Orientation classes}\label{sec:classes}
Let $d\in\{2,3\}$ and $G=G_d$. We record orientations by tensors. For $d=2$ let $V_2=\C$, $\rho_2(R_\varphi)z=e^{6i\varphi}z$ for the rotation $R_\varphi$ by $\varphi$, and $\tau_2=1$. For $d=3$ let $V_3=\Sym^4(\R^3)\subset(\R^3)^{\otimes4}$ with the induced inner product, $\rho_3(R)=R^{\otimes4}$ and $\tau_3=\sum_{j=1}^3e_j^{\otimes4}$. In both cases $\rho_d$ is an orthogonal representation of $\SO(d)$ and we put
\[
 T_d(Q)=\rho_d(Q)\tau_d,\qquad \cO_d=T_d(\SO(d))\subset V_d .
\]
\begin{lemma}[Faithfulness]\label{lem:stab}
For $Q,Q'\in\SO(d)$, $T_d(Q)=T_d(Q')$ if and only if $Q'\in QG_d$.
\end{lemma}
\begin{proof}
It suffices to show that the stabiliser of $\tau_d$ is $G_d$. For $d=2$, $e^{6i\varphi}=1$ exactly when $\varphi\in(\pi/3)\Z$. For $d=3$ the quartic form $x\mapsto\langle\tau_3,x^{\otimes4}\rangle=\sum_jx_j^4$ satisfies $\sum_jx_j^4\le(\sum_jx_j^2)^2$ on the unit sphere, with equality exactly at the six points $\pm e_j$. A rotation fixing $\tau_3$ permutes these points, hence is a signed permutation matrix of determinant one. Conversely such matrices fix $\tau_3$.
\end{proof}
Thus $T_d$ identifies $\SO(d)/G_d$ with the compact orbit $\cO_d$. For classes $c=QG$ and $c'=Q'G$ put
\[
 \dG(c,c')=\min_{g\in G}d_{\SO}(Q,Q'g)=\min_{g\in G}\ang(Q^{-1}Q'g).
\]
This is a metric on $\SO(d)/G$, invariant under left multiplication of both classes by the same rotation.

\begin{lemma}[Comparison of distances]\label{lem:compare}
There are constants $0<c_d\le C_d$ with
\[
 c_d\,\dG(QG,Q'G)\le|T_d(Q)-T_d(Q')|\le C_d\,\dG(QG,Q'G)\qquad(Q,Q'\in\SO(d)).
\]
\end{lemma}
\begin{proof}
$T_d$ is smooth on the compact group $\SO(d)$, hence Lipschitz for $d_{\SO}$ with some constant $C_d$; since $T_d(Q'g)=T_d(Q')$, the upper bound follows by minimising over $g$. For the lower bound note first that the differential of $T_d$ is injective at every point: if $\rho_{d*}(B)T_d(Q)=0$ for a skew $B$, then $\exp(tB)$ fixes $T_d(Q)$ for all $t$, so the one-parameter group $\exp(tB)$ lies in the finite group $QGQ^{-1}$ and $B=0$. Suppose the lower bound fails. Then there are $Q_n,Q'_n$ with $|T_d(Q_n)-T_d(Q'_n)|<\dG(Q_nG,Q'_nG)/n\le\pi/n$. Replacing $Q'_n$ by $Q'_ng_n$ we may assume $d_{\SO}(Q_n,Q'_n)=\dG(Q_nG,Q'_nG)$. Along a subsequence $Q_n\to Q$ and $Q'_n\to Q'$ with $T_d(Q)=T_d(Q')$, so $Q'=Qg$ by \cref{lem:stab}. Then $Q''_n=Q'_ng^{-1}\to Q$, $T_d(Q''_n)=T_d(Q'_n)$ and $d_{\SO}(Q_n,Q''_n)\ge\dG(Q_nG,Q'_nG)$. As $T_d$ is an immersion, it is bi-Lipschitz onto its image near $Q$, so $|T_d(Q_n)-T_d(Q''_n)|\ge c\,d_{\SO}(Q_n,Q''_n)\ge c\,\dG(Q_nG,Q'_nG)$ for large $n$, a contradiction.
\end{proof}
\begin{lemma}[Connecting rotations and the angular gap]\label{lem:gap}
Let $\theta_2^*=\pi/3$ and $\theta_3^*=\pi/2$ be the smallest positive rotation angles in $G_2$ and $G_3$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For classes $c,c'\in\SO(d)/G$ there is $W\in\SO(d)$ with $Wc=c'$ and $\ang W=\dG(c,c')$.
\item For $R\in\SO(d)$ and every conjugate $G'=QGQ^{-1}$, $\dist(R,G')\ge\min(\ang R,\theta^*_d-\ang R)$. In particular $\dist(R,G')=\ang R$ whenever $\ang R\le\theta_d^*/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Choose representatives with $d_{\SO}(Q,Q')=\dG(c,c')$ and let $W=Q'Q^{-1}$; then $WQ=Q'$ and $\ang W=\ang(Q^{-1}Q')$ by invariance of the angle under conjugation. (b) For $g\in G'$ the triangle inequality gives $d_{\SO}(R,g)\ge|\ang g-\ang R|$, and $\ang g\in\{0\}\cup[\theta^*_d,\pi]$.
\end{proof}
The same notions apply to frames at a point $x$ of an oriented Riemannian manifold: a class is a coset $QG$ of oriented isometries $Q\colon\R^d\to T_xM$, the group $\SO(T_xM)$ acts on classes from the left, and the stabiliser of $c=QG$ is $\Stab c=QG_dQ^{-1}$.

\section{Admissible fields}\label{sec:fields}
Let $(M,g)$ be an oriented Riemannian $d$-manifold, $\mathrm{Fr}(M)$ its bundle of oriented orthonormal frames and $E_d=\mathrm{Fr}(M)\times_{\rho_d}V_d$ the associated tensor bundle ($E_3=\Sym^4TM$, and $E_2$ is the sixth tensor power of the tangent bundle regarded as a complex line bundle). The map $T_d$ embeds the bundle $\cQ=\mathrm{Fr}(M)/G_d$ of orientations fibrewise into $E_d$, with image the orbit bundle $\cO(M)$. An \emph{orientation field} on an open set $O$ is a measurable section $U$ of $\cQ$ over $O$; equivalently a measurable section $T=T_d(U)$ of $\cO(M)$.

A \emph{frame chart} $(\Omega,x,e)$ consists of an open set $\Omega\subset M$, coordinates $x\colon\Omega\to\R^d$ and a smooth oriented orthonormal frame $e=(e_1,\dots,e_d)$ on $\Omega$. A section $T$ of $E_d$ has components $T_e\colon\Omega\to V_d$, and for another frame $e'=e\cdot h$, $h\colon\Omega\to\SO(d)$ smooth, $T_{e'}=\rho_d(h)^{-1}T_e$. Let $A=A_e$ be the $\so(d)$-valued connection form of $e$, $\nabla e_b=\sum_aA^a{}_b\,e_a$. A frame $f=e\cdot q$ is parallel along a curve exactly when $\dot q+A(\dot\gamma)q=0$, and then $T_d(f)_e=\rho_d(q)\tau_d$ satisfies $\frac{\dd}{\dd t}T_d(f)_e=-\rho_{d*}(A(\dot\gamma))T_d(f)_e$.

We use the following standard facts about a function $u\in BV(\Omega;\R^m)$ on an open set $\Omega\subset\R^d$; see \cite[Ch.~3]{AFP}.
\begin{enumerate}[label=\textup{(BV\arabic*)},leftmargin=3.2em]
\item\label{bv:structure} $Du=D^au+D^cu+D^ju$ with $D^au=\nabla u\,\LL^d$, $D^ju=(u^+-u^-)\otimes\nu_u\,\HH^{d-1}\llcorner J_u$ and $J_u$ countably $\HH^{d-1}$-rectifiable. The Cantor part $D^cu$ vanishes on every Borel set that is $\sigma$-finite for $\HH^{d-1}$ \cite[Prop.~3.92]{AFP}.
\item\label{bv:compact} Bounded sequences in $BV(\Omega)$ are precompact in $L^1_{\rm loc}(\Omega)$, the total variation is lower semicontinuous, and on a cube or ball $B$, $\|u-\bar u\|_{L^1(B)}\le C\diam(B)\,|Du|(B)$ \cite[Thm.~3.23, Rem.~3.5, Thm.~3.44]{AFP}.
\item\label{bv:leibniz} If $\psi\in C^1(\Omega;\R^{k\times m})$ then $\psi u\in BV_{\rm loc}$ and $D(\psi u)=\psi\,Du+(D\psi)u\,\LL^d$; the decomposition \ref{bv:structure} is preserved by $C^1$ diffeomorphisms.
\item\label{bv:slice} (Slicing.) For a unit vector $\nu$ and $\LL^{d-1}$-almost every line $\ell$ parallel to $\nu$, the restriction $u_\ell$ is $BV$ on $\ell\cap\Omega$, $D^au_\ell$, $D^cu_\ell$, $D^ju_\ell$ are the slices of $\langle D^au,\nu\rangle$, $\langle D^cu,\nu\rangle$, $\langle D^ju,\nu\rangle$, the jump set of $u_\ell$ is $J_u\cap\ell$, and the one-sided limits of $u_\ell$ are the traces $u^\pm$, all this for almost every line \cite[Thms.~3.107, 3.108]{AFP}, applied to the components of $u$. The jump set of $u$ is the union of those of its components up to an $\HH^{d-1}$-null set, which almost every line avoids.
\item\label{bv:glue} (Gluing.) If $E\subset\Omega$ has finite perimeter and $u,v\in BV(\Omega)\cap L^\infty$, then $w=u\mathbf 1_E+v\mathbf 1_{\Omega\setminus E}\in BV(\Omega)$ and $Dw=Du\llcorner E^{(1)}+(u^+_E-v^-_E)\otimes\nu_E\HH^{d-1}\llcorner\partial^*E+Dv\llcorner E^{(0)}$, where $E^{(1)},E^{(0)}$ are the sets of density one and zero \cite[Thm.~3.84]{AFP}. A set whose topological boundary has finite $\HH^{d-1}$ measure has finite perimeter \cite[Prop.~3.62]{AFP}, and $\partial^*E\subset\partial E$; the reference treats open sets, and $E$ differs from its interior by a subset of the null set $\partial E$.
\item\label{bv:area} (Counting inequality.) If $\Sigma$ is a Borel subset of a complete separable metric space and $\pi\colon\Sigma\to\R^{k}$ is Lipschitz with constant $\Lambda$, then for Borel $g\ge0$, $\int_{\R^{k}}\sum_{x\in\Sigma\cap\pi^{-1}(p)}g(x)\,\dd p\le\Lambda^k\int_\Sigma g\,\dd\HH^{k}$ \cite[2.10.25]{Fed}; for rectifiable sets in Euclidean space this is part of the area formula \cite[Thm.~2.91]{AFP}.
\end{enumerate}

\begin{definition}[Covariant derivative measure]\label{def:nabla}
A measurable section $T$ of $E_d$ over an open set $O$ is of \emph{bounded variation} if $T_e\in BV_{\rm loc}(\Omega;V_d)$ in every frame chart $\Omega\subset O$ and the measure
\[
 \nabla T:=\sqrt{\det g}\,\big(DT_e+\rho_{d*}(A_e)T_e\,\LL^d\big),
\]
where $\det g$ is the determinant of the metric in the coordinates of the chart, has finite total variation $|\nabla T|(O)$, measured with the metric $g$.
\end{definition}
By \ref{bv:leibniz}, $\nabla T_{e'}=\rho_d(h)^{-1}\nabla T_e$ for $e'=e\cdot h$, and under a change of coordinates the factor $\sqrt{\det g}$ compensates the Jacobian. So $\nabla T$ is a well-defined $E_d\otimes T^*M$-valued Radon measure, equal to the covariant derivative times the Riemannian volume when $T$ is smooth, and $|\nabla T|$ is a well-defined positive measure. Its decomposition reads $\nabla T=(\nabla T)^a+\sqrt{\det g}\,(D^cT_e+D^jT_e)$, where $(\nabla T)^a=\sqrt{\det g}\,(D^aT_e+\rho_{d*}(A_e)T_e\LL^d)$, and the jump part is $(T^+-T^-)\otimes\nu\,\HH^{d-1}\llcorner J_T$ with the unit conormal $\nu$ and the Hausdorff measure of the metric $g$.

\begin{definition}[Admissible fields]\label{def:admissible}
An orientation field $U$ on $O$ is \emph{admissible}, $U\in\cA_d(O)$, if $T=T_d(U)$ is of bounded variation on $O$ and its covariant derivative is a pure jump measure:
\[
 \nabla T=(T^+-T^-)\otimes\nu\,\HH^{d-1}\llcorner J_T ,
\]
that is, in every frame chart $D^aT_e=-\rho_{d*}(A_e)T_e\,\LL^d$ and $D^cT_e=0$. The jump set is $J_U=J_T$; the traces $T^\pm$ lie in the closed orbit bundle and define classes $U^\pm$; the misorientation is $\theta_U=\dG(U^-,U^+)$, defined $\HH^{d-1}$-almost everywhere on $J_U$. For a Borel $f\colon[0,\pi]\to[0,\infty]$ we put $J_f(U;O)=\int_{J_U\cap O}f(\theta_U)\,\dd\HH^{d-1}$.
\end{definition}
The absolutely continuous part of the derivative of an admissible field cancels the connection, so that the field is parallel away from its interfaces, and no Cantor part is allowed. A smooth parallel field is admissible with empty jump set. By \cref{lem:compare},
\begin{equation}\label{eq:var-theta}
 c_d\int_{J_U\cap B}\theta_U\,\dd\HH^{d-1}\le|\nabla T|(B)\le C_d\int_{J_U\cap B}\theta_U\,\dd\HH^{d-1}
\end{equation}
for Borel $B\subset O$; in particular $\int_{J_U}\theta_U<\infty$, and since $t\le\omega(t)$ on $[0,\pi]$ this integral is at most $J_\omega(U;O)$. The class $\cA_d$ and the angles are unchanged by a homothety $g\mapsto\lambda^2g$, which leaves the connection unchanged, so that
\begin{equation}\label{eq:scaling}
 \FF_d(M,\lambda^2g)=\lambda^{d-1}\,\FF_d(M,g).
\end{equation}

\begin{lemma}[Gluing]\label{lem:glue}
Let $O_0,\dots,O_m\subset O$ be open, $U_i\in\cA_d(O_i)$, and let $E_0,\dots,E_m$ be pairwise disjoint Borel sets with union $O$ such that the closure of $E_i$ relative to $O$ lies in $O_i$ and $\HH^{d-1}(O\cap\partial E_i)<\infty$. Then the field $U$ equal to $U_i$ on $E_i$ belongs to $\cA_d(O)$, and for every bounded Borel $f$
\[
 J_f(U;O)\le\sum_{i}J_f(U_i;O_i)+\sup f\cdot\HH^{d-1}\Big(O\cap\bigcup_i\partial E_i\Big).
\]
\end{lemma}
\begin{proof}
Work in a frame chart $\Omega\Subset O$ and let $T_i$ be the components of $T_d(U_i)$. By \ref{bv:glue}, applied in $O_i\cap\Omega$ with $v=0$, the function $w_i=T_i\mathbf 1_{E_i}$ is $BV$ there; it vanishes near $\Omega\setminus O_i$, so $w_i\in BV_{\rm loc}(\Omega)$ and $Dw_i=DT_i\llcorner E_i^{(1)}+\mu_i$ with $\mu_i$ absolutely continuous with respect to $\HH^{d-1}\llcorner\partial^*E_i$. The components of $T_d(U)$ are $T_e=\sum_iw_i$. Almost every point lies in exactly one $E_i^{(1)}$, so the absolutely continuous part of $DT_e$ is $-\rho_{d*}(A_e)T_e$. The singular part is concentrated on $\Sigma=\bigcup_i(J_{T_i}\cap E_i^{(1)})\cup\bigcup_i\partial^*E_i$, which is $\sigma$-finite for $\HH^{d-1}$; by \ref{bv:structure} the Cantor part vanishes and $J_{T_e}\subset\Sigma$ up to an $\HH^{d-1}$-null set. On $J_{T_i}\cap E_i^{(1)}$ the traces of $T_e$ are those of $T_i$, and on $\partial^*E_i$ we bound $f$ by its supremum. The total variation is finite: $|\nabla T|(O)\le\sum_i|\nabla T_i|(O_i)+2|\tau_d|\sum_i\HH^{d-1}(O\cap\partial E_i)$, because the tensors have norm $|\tau_d|$.
\end{proof}

\begin{lemma}[Pure jump paths]\label{lem:path}
Let $I\subset\R$ be an open interval and $F\in BV_{\rm loc}(I;V_d)$ with values in $\cO_d$ and purely atomic derivative, with atoms $t_k$. Let $c(t)\in\SO(d)/G$ be the class with $T_d(c(t))=F(t)$ for $t$ not an atom, $c(t_k\pm)$ its one-sided limits and $\theta_k=\dG(c(t_k-),c(t_k+))$. Let $a<b$ be points of $I$ that are not atoms, with $|DF|((a,b))<\infty$, and choose $W_k\in\SO(d)$ with $W_kc(t_k-)=c(t_k+)$ and $\ang W_k=\theta_k$ \textup{(\cref{lem:gap})}. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_{a<t_k<b}\theta_k<\infty$, and the products $\Pi_K$ of the $W_k$, $k\in K$, over finite sets $K$ of atoms in $(a,b)$, taken in the order of the points $t_k$ with later factors on the left, converge as $K$ increases to a rotation $\Pi(a,b)$ with $\ang\Pi(a,b)\le\sum_{a<t_k<b}\theta_k$;
\item $\Pi(a,b)\,c(a)=c(b)$;
\item $\dG(c(a),c(b))\le\sum_{a<t_k<b}\theta_k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\Delta_k=F(t_k+)-F(t_k-)$. As $DF$ is purely atomic, $F(t)-F(s)=\sum_{s<t_k<t}\Delta_k$ for non-atoms $s<t$, and $\sum\theta_k\le c_d^{-1}\sum|\Delta_k|<\infty$ by \cref{lem:compare}.

\emph{Step 1: \textup{(c)}.} Let $\eps>0$ and let $K$ be a finite set of atoms in $(a,b)$ with $\sum_{k\notin K}|\Delta_k|\le\eps$. The points of $K$ divide $(a,b)$ into finitely many intervals; on the $l$-th one $F$ oscillates by at most $\eps_l$, the sum of the $|\Delta_k|$, $k\notin K$, in it, so the classes at its two ends are at $\dG$-distance at most $\eps_l/c_d$. The triangle inequality gives $\dG(c(a),c(b))\le\sum_{k\in K}\theta_k+\eps/c_d$.

\emph{Step 2: \textup{(a)}.} Since $d_{\SO}(XWY,XY)=\ang(Y^{-1}WY)=\ang W$, inserting factors one at a time gives $d_{\SO}(\Pi_K,\Pi_{K'})\le\sum_{k\in K'\setminus K}\theta_k$ for $K\subset K'$. The net $(\Pi_K)$ is therefore Cauchy, and $\ang\Pi_K\le\sum_{k\in K}\theta_k$ by subadditivity of the angle.

\emph{Step 3: \textup{(b)}.} Fix $K$ and put $c_K(t)=\Pi_{K\cap(a,t)}^{-1}c(t)$. Its tensor $\rho_d(\Pi_{K\cap(a,t)})^{-1}F(t)$ is again $BV$ with purely atomic derivative. At an atom $t_k$ with $k\in K$ it has no jump, because $\Pi_{K\cap(a,t_k]}^{-1}c(t_k+)=\Pi_{K\cap(a,t_k)}^{-1}W_k^{-1}c(t_k+)=\Pi_{K\cap(a,t_k)}^{-1}c(t_k-)$; at the other atoms its jump has $\dG$-size $\theta_k$ by left invariance. Step 1 gives $\dG(c(a),\Pi_K^{-1}c(b))\le\sum_{k\notin K}\theta_k$, which tends to zero as $K$ increases. Hence $\Pi(a,b)^{-1}c(b)=c(a)$.
\end{proof}

\section{The common frame criterion}\label{sec:zero}
\begin{theorem}[Criterion]\label{thm:criterion}
Let $M$ be a connected oriented Riemannian $d$-manifold. Then $\FF_d(M)=0$ if and only if $\PG_{G_d}(M)$ holds. More precisely, if $U_j\in\cA_d(M)$ and $\int_{J_{U_j}}\theta_{U_j}\dd\HH^{d-1}\to0$, then a subsequence converges in $L^1_{\rm loc}$ to a smooth parallel orientation field.
\end{theorem}
\begin{proof}
\emph{Sufficiency.} Assume \eqref{eq:PG} with base point $o$ and class $c_o=QG$. For $x\in M$ and a piecewise smooth path $\sigma$ from $o$ to $x$ let $U(x)$ be the parallel transport of $c_o$ along $\sigma$. If $\sigma'$ is another such path, the transports differ by the holonomy of the loop $\sigma'^{-1}\sigma$, which lies in $QGQ^{-1}=\Stab c_o$; hence $U(x)$ is well defined. In a normal neighbourhood $U$ is represented by the frame obtained from a frame at the centre by parallel transport along the radial geodesics, so $U$ is smooth. By construction $U$ is invariant under parallel transport along every path; hence $\nabla T_d(U)=0$ and $J_\omega(U;M)=0$.

\emph{Necessity.} Let $U_j\in\cA_d(M)$ with $\int_{J_{U_j}}\theta_{U_j}\,\dd\HH^{d-1}\to0$; since $t\le\omega(t)$, such fields exist if $\FF_d(M)=0$. Let $T_j=T_d(U_j)$. By \eqref{eq:var-theta}, $|\nabla T_j|(M)\to0$. In a frame chart $\Omega$ with relatively compact closure in a larger chart, $D(T_j)_e=(\det g)^{-1/2}\nabla T_j-\rho_{d*}(A_e)(T_j)_e\LL^d$ and $|(T_j)_e|=|\tau_d|$, so $(T_j)_e$ is bounded in $BV(\Omega)$. By \ref{bv:compact} and a diagonal argument over a countable cover by such charts, a subsequence converges in $L^1_{\rm loc}$ and almost everywhere to a section $T$ with values in the closed bundle $\cO(M)$. Passing to the limit in $\int(T_j)_e\partial_i\phi\,\dd x=-\int\phi\,(\det g)^{-1/2}\,\dd(\nabla T_j)_i+\int\phi\,\rho_{d*}(A_i)(T_j)_e\,\dd x$ for test functions $\phi$ gives the distributional identity
\[
 \partial_iT_e=-\rho_{d*}(A_i)T_e .
\]
Thus $T_e\in W^{1,\infty}_{\rm loc}$, and differentiating the equation repeatedly shows that $T_e$ is smooth. The section $T$ is therefore smooth, parallel and, by continuity, everywhere in the orbit bundle; let $U$ be the corresponding orientation field. Parallel sections are invariant under parallel transport, so for every loop $\gamma$ at $o$ the holonomy fixes $T(o)$, that is $H_\gamma\in\Stab U(o)=QG_dQ^{-1}$ for any representative $Q$ of $U(o)$. This is \eqref{eq:PG}.
\end{proof}
The proof uses neither attainment of the infimum nor a global lift of the class to a frame. On a simply connected manifold the criterion says that $\FF_d(M)=0$ exactly when $M$ is flat: the holonomy group is then connected, and a connected subgroup of a finite group is trivial.

\section{The loop law}\label{sec:loop}
\begin{definition}[Sweep]\label{def:sweep}
A \emph{sweep} of an open set $O\subset M$ is a smooth embedding $\Phi\colon(\R/L\Z)\times P\to O$ onto an open set $W$, where $P\subset\R^{d-1}$ is open and bounded, such that $\pi_\Phi=\mathrm{pr}_P\circ\Phi^{-1}\colon W\to P$ is Lipschitz for the Riemannian distance, with constant $\Lambda_\Phi$. Its loops are $\gamma_p=\Phi(\cdot,p)$.
\end{definition}
\begin{theorem}[Loop law]\label{thm:loop}
Let $U\in\cA_d(O)$ and let $\Phi$ be a sweep of $O$. For $\LL^{d-1}$-almost every $p\in P$ the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The set $\gamma_p^{-1}(J_U)$ is countable, the traces of $U$ exist at its points, and $\sum_{x\in\gamma_p\cap J_U}\theta_U(x)<\infty$. Regard $\gamma_p$ as an $L$-periodic curve on $\R$. In a frame that is parallel along this curve, and which in general is not periodic, the field $U\circ\gamma_p$ agrees almost everywhere with a class-valued pure jump function $c_p$ on $\R$: its tensor has bounded variation and a purely atomic derivative, the atoms are the points of $\gamma_p^{-1}(J_U)$, and the one-sided limits there are the traces of $U$.
\item For every $t_0\notin\gamma_p^{-1}(J_U)$, with $x_0=\gamma_p(t_0)$ and $H$ the holonomy of $\gamma_p$ based at $x_0$, there is a rotation $\Pi\in\SO(T_{x_0}M)$, the ordered product of the transported connecting rotations of \cref{lem:path}, with
\begin{equation}\label{eq:looplaw}
 H\,\Pi\in\Stab c_p(t_0),\qquad \dist\big(H,\Stab c_p(t_0)\big)\le\ang\Pi\le\sum_{x\in\gamma_p\cap J_U}\theta_U(x).
\end{equation}
\end{enumerate}
Moreover, for every Borel $g\ge0$ on $J_U$,
\begin{equation}\label{eq:coarea}
 \int_P\ \sum_{x\in\gamma_p\cap J_U}g(x)\ \dd p\ \le\ \Lambda_\Phi^{\,d-1}\int_{J_U\cap W}g\,\dd\HH^{d-1}.
\end{equation}
\end{theorem}
\begin{proof}
Assertions (a) and (b) concern almost every $p$ and each loop separately, so we may cover $P$ by countably many discs and assume that $P$ is a disc. Let $\tilde\Phi(t,p)=\Phi(t\bmod L,p)$ on $\R\times P$, a local diffeomorphism. Choose a smooth frame along $\{0\}\times P$ and extend it by parallel transport along the curves $t\mapsto\tilde\Phi(t,p)$ to a smooth frame $\tilde e$ on $\R\times P$. Since $\tilde e(t+L,p)$ and $\tilde e(t,p)$ are frames at the same point, both parallel in $t$,
\[
 \tilde e(t+L,p)=\tilde e(t,p)\cdot h_p
\]
for a matrix $h_p\in\SO(d)$ independent of $t$; it is the matrix, in the frame $\tilde e(t,p)$, of the holonomy of $\gamma_p$ based at $\gamma_p(t)$. Let $F(t,p)$ be the components of $T=T_d(U)$ at $\tilde\Phi(t,p)$ in the frame $\tilde e$. Then $F\in BV_{\rm loc}(\R\times P;V_d)$ by \ref{bv:leibniz}, and $F(t+L,p)=\rho_d(h_p)^{-1}F(t,p)$ almost everywhere. Because $A_{\tilde e}(\partial_t)=0$ and $U$ is admissible, the $t$-component of $DF$ has no absolutely continuous part and no Cantor part: $D_tF=(F^+-F^-)\nu_t\,\HH^{d-1}\llcorner J_F$.

By \ref{bv:slice}, for almost every $p$ the slice $F_p=F(\cdot,p)$ belongs to $BV_{\rm loc}(\R;V_d)$, its derivative is purely atomic with atoms exactly at $\{t:\tilde\Phi(t,p)\in J_U\}$, and its one-sided limits there are the traces of $T$. This proves (a), with $c_p$ the class of $F_p$; the sum in (a) is finite by \cref{lem:compare}, because $|DF_p|([0,L))<\infty$ for almost every $p$.

For (b) fix such a $p$ and a non-atom $t_0$. The periodicity relation holds at all non-atoms, so $c_p(t_0+L)=h_p^{-1}c_p(t_0)$. By \cref{lem:path} on $(t_0,t_0+L)$ there is $\Pi$ with $\ang\Pi\le\sum\theta_k$ and $\Pi c_p(t_0)=c_p(t_0+L)=h_p^{-1}c_p(t_0)$. Hence $h_p\Pi$ fixes $c_p(t_0)$, and $d_{\SO}(h_p,h_p\Pi)=\ang\Pi$. Read in the frame $\tilde e(t_0,p)$ this is \eqref{eq:looplaw}.

Finally \eqref{eq:coarea} is \ref{bv:area} for the set $J_U\cap W$ and the map $\pi_\Phi$, with $k=d-1$.
\end{proof}
The law is a relation between rotations, $H\,\Pi\in\Stab c_p(t_0)$; the inequality between angles is a consequence. For $d=2$ the group is abelian, and the relation reduces to a signed sum: the holonomy angle plus the signed jumps is a multiple of $\pi/3$. For $d=3$ the order of the factors matters. If $W_1$, $W_2$ are rotations by a small angle $\eps$ about two orthogonal axes and $H=(W_2W_1)^{-1}$, then $HW_2W_1=I$, whereas $HW_1W_2$ is a rotation by an angle of the order $\eps^2$, which preserves no cubic class. And rotations that preserve a cubic class each need not preserve a common one: two quarter-turns about axes at angle $\pi/4$ have a product of trace $\tfrac12-\sqrt2$, which is not the trace of a signed permutation matrix.

\section{The local cost of curvature}\label{sec:local}
For $p\in M$ let
\[
 \kappa(p)=\max\big\{\|\Rm_p(e_1,e_2)\|:e_1,e_2\in T_pM\ \text{orthonormal}\big\},
\]
the largest angular norm of the curvature endomorphism of a two-plane; for $d=2$ this is $|K(p)|$.

\subsection{Holonomy of small loops}
In a frame chart $(\Omega,x,e)$ write $A=\sum_iA_i\dd x^i$ and $F_{ij}=\partial_iA_j-\partial_jA_i+[A_i,A_j]$, so that $F_{ij}(y)$ is the matrix of $\Rm_y(\partial_i,\partial_j)$ in the frame $e$ up to the sign convention. Lengths and norms of coordinate vectors are Euclidean, and $|A|_\infty$, $|F|_\infty$ denote suprema of operator norms over unit coordinate vectors.
\begin{lemma}\label{lem:hol}
Let $\Omega$ be convex in the coordinates.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a piecewise $C^1$ closed curve $\gamma$ in $\Omega$ of length $\ell$, the matrix $h_\gamma$ of its holonomy satisfies $|h_\gamma-I|\le e^{a\ell}-1$ with $a=\sup_\gamma|A|$.
\item If $e$ arises from its value at $c\in\Omega$ by parallel transport along the coordinate segments from $c$, then $A(y)[y-c]=0$ and $|A(y)|\le\tfrac12|F|_\infty|y-c|$.
\item Let $\mathcal C$ be the coordinate circle of radius $u$ about $x_0$ in the plane $x_0+\spn(\partial_1,\partial_2)$, with its disc in $\Omega$. Then $\big|\ang h_{\mathcal C}-\pi u^2\|\Rm_{x_0}(\partial_1,\partial_2)\|\big|\le Cu^3$, where $C$ depends only on bounds for $A$ and its first two derivatives.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Parallel frames along $\gamma$ are $e\cdot q$ with $\dot q=-A(\dot\gamma)q$, $q(0)=I$, and $h_\gamma=q(\ell)$; Gr\"onwall's inequality gives the bound. (b) The first identity is the transport equation along rays. Put $c=0$. Differentiating $x^iA_i(x)=0$ gives $A_j+x^i\partial_jA_i=0$, whence $x^iF_{ij}(x)=x^i\partial_iA_j+A_j$ and $\frac{\dd}{\dd t}\big(tA_j(tx)\big)=t\,x^iF_{ij}(tx)$. Integration over $[0,1]$ gives $A_j(x)=\int_0^1t\,x^iF_{ij}(tx)\,\dd t$. (c) The frame $e'=e\cdot k$ with $k(x)=\exp(-A_i(x_0)(x-x_0)^i)$ has connection form $A'=k^{-1}Ak+k^{-1}\dd k$ vanishing at $x_0$, so $|A'|\le Cu$ on the disc $D$, and its holonomy matrix is conjugate to $h_{\mathcal C}$. The Dyson expansion gives $h'=I-\oint_{\mathcal C}A'+O(u^4)$, Stokes' theorem gives $\oint_{\mathcal C}A'=\int_D(F'_{12}-[A'_1,A'_2])=\pi u^2F'_{12}(x_0)+O(u^3)$, and $\ang h'=\|\tfrac12(h'^{\top}-h')\|+O(|h'-I|^3)$. Finally $F'_{12}(x_0)$ is conjugate to $F_{12}(x_0)$.
\end{proof}

\subsection{The lower bound at one scale}
\begin{lemma}\label{lem:onescale}
Let $p\in M$ with $\kappa=\kappa(p)>0$. There are $r_0>0$, depending on $(M,g,p)$, and $c_0>0$, depending only on $d$, such that for all $x\in B_{r_0}(p)$, $0<\rho\le r_0$, every open $O\supset B_\rho(x)$, every $U\in\cA_d(O)$ and every continuous concave nondecreasing $f\colon[0,\pi]\to[0,\infty)$ with $f(0)=0$,
\[
 J_f\big(U;B_\rho(x)\big)\ \ge\ c_0\,\rho^{d-1}f\big(c_0\kappa\rho^2\big).
\]
\end{lemma}
\begin{proof}
Take normal coordinates at $p$ in which $\partial_1,\partial_2$ at $p$ is a maximising pair, and a smooth frame $e$. Choose $r_0$ so small that on the coordinate ball of radius $4r_0$ the metric lies between $\frac12$ and $2$ times the Euclidean one as a quadratic form, $\|\Rm_y(\partial_1,\partial_2)\|\ge\kappa/2$, and the constant $C$ of \cref{lem:hol}(c) is uniform. For $x$ and $\rho$ as stated consider
\[
 \Phi(\psi,(u,z))=x+(u\cos\psi,u\sin\psi,z),\qquad (u,z)\in P=(\rho/8,\rho/4)\times\{z\in\R^{d-2}:|z|<\rho/8\}.
\]
This is a sweep with image in the coordinate ball of radius $\rho/2$ about $x$, hence in $B_\rho(x)$, and $\LL^{d-1}(P)=c\rho^{d-1}$. Moreover $\Lambda_\Phi\le2$: the map to $(u,z)$ is $1$-Lipschitz for the coordinate distance, and a curve of $M$ joining two points of the image has length at least $2^{-1/2}$ times their coordinate distance, because it either stays in the coordinate ball of radius $4r_0$ or has length at least $r_0\ge\rho$. By \cref{lem:hol}(c) every loop has holonomy angle $\alpha$ with
\[
 \tfrac{\pi}{128}\kappa\rho^2-C\rho^3\le\alpha\le C'\rho^2 .
\]
Decreasing $r_0$ we obtain $c_1\kappa\rho^2\le\alpha\le\theta_d^*/2$ with $c_1=\pi/256$. By \cref{lem:gap}(b) the distance of the holonomy to every conjugate of $G_d$ is then $\alpha$, and \cref{thm:loop} shows that the sum of $\theta_U$ over the points of $J_U$ on the loop is at least $c_1\kappa\rho^2$, for almost every loop. The function $\bar f(t)=f(\min(t,\pi))$ is concave and nondecreasing on $[0,\infty)$ with $\bar f(0)=0$, hence subadditive, and continuous; therefore $\sum f(\theta_k)\ge\bar f(\sum\theta_k)\ge f(c_1\kappa\rho^2)$ on almost every loop. Integrating over $P$ and using \eqref{eq:coarea} with $g=f\circ\theta_U$ gives $c\rho^{d-1}f(c_1\kappa\rho^2)\le2^{d-1}J_f(U;B_\rho(x))$.
\end{proof}

\subsection{The dyadic transport field}
\begin{lemma}\label{lem:dyadic}
Let $(\Omega,x,e)$ be a frame chart, convex in the coordinates, on which the metric lies between $\frac12$ and $2$ times the Euclidean one, and let $Q_0$ be an open coordinate cube of side $\ell_0$ whose closure lies in $\Omega$, with $d\,|F|_\infty\ell_0^2\le1$. Put $K=|F|_\infty$. There are a field $U\in\cA_d(Q_0)$ and a constant $C$ depending only on $d$ such that for every nondecreasing $f\colon[0,\pi]\to[0,\infty)$
\begin{equation}\label{eq:dyadic}
 J_f(U;Q_0)\ \le\ C\,\ell_0^{\,d-1}\sum_{k\ge0}2^k f\big(\min\{\pi,\,CK\ell_0^24^{-k}\}\big).
\end{equation}
\end{lemma}
\begin{proof}
For $k\ge0$ divide $Q_0$ into $2^{kd}$ open cubes of side $\ell_k=2^{-k}\ell_0$, the cubes of generation $k$. For a cube $Q$ with centre $c_Q$ and a frame $\mathsf b$ at $c_Q$ let $R_Q[\mathsf b]$ be the frame field on $\overline Q$ obtained by parallel transport of $\mathsf b$ along the coordinate segments from $c_Q$; it is smooth. Define frame fields $\mathsf f_k$, smooth on each cube of generation $k$, by $\mathsf f_0=R_{Q_0}[e(c_{Q_0})]$ and, for a child $Q'$ of $Q$,
\[
 \mathsf f_{k+1}|_{Q'}=R_{Q'}\big[\mathsf f_k(c_{Q'})\big].
\]
Let $U_k$ be the class of $\mathsf f_k$ and $T_k=T_d(U_k)$.

\emph{Estimates.} In its own gauge the frame $R_Q[\mathsf b]$ has connection form bounded by $\frac12K\sqrt d\,\ell$ on a cube of side $\ell$, by \cref{lem:hol}(b), and the components of $T_d(R_Q[\mathsf b])$ in that gauge are the constant $\tau_d$. Hence, in each cube of generation $k$,
\begin{equation}\label{eq:dy1}
 |\nabla T_k|\le CK\ell_k\qquad\text{pointwise.}
\end{equation}
Let $y\in Q'\subset Q$. Both $\mathsf f_{k+1}(y)$ and $\mathsf f_k(y)$ arise from $\mathsf f_k(c_Q)$ by parallel transport, along $[c_Q,c_{Q'}]\cup[c_{Q'},y]$ and along $[c_Q,y]$. They differ by the holonomy of the triangle $y,c_Q,c_{Q'}$. In the gauge of $R_Q$ the connection form is at most $\frac14K\sqrt d\,\ell_k$ on $Q$, by \cref{lem:hol}(b), and the triangle has a perimeter of at most $\sqrt d\,\ell_k$. By \cref{lem:hol}(a) and $dK\ell_0^2\le1$ the holonomy is within $CK\ell_k^2$ of the identity. Summing the geometric series,
\begin{equation}\label{eq:dy2}
 \dG(U_m,U_k)\le CK\ell_k^2,\qquad|T_m-T_k|\le CK\ell_k^2\qquad(m\ge k)
\end{equation}
on $Q_0$ minus the faces of the cubes. Thus $T_k$ converges uniformly, off the union $S_\infty$ of all faces, to a section $T$ of the orbit bundle; let $U$ be its class.

\emph{Structure of the limit.} Call a face \emph{born at generation $j\ge1$} if it lies in a mid-hyperplane of a cube of generation $j-1$; these faces have total Euclidean area $d\,\ell_0^{d-1}2^{j-1}$. Across such a face $T_{j-1}$ is smooth, so by \eqref{eq:dy2} the jump of $T_k$, $k\ge j$, across it is at most $CK\ell_{j-1}^2$. Each $T_k$ is piecewise smooth, so in the chart frame
\[
 D(T_k)_e=\big((\nabla T_k)_e-\rho_{d*}(A_e)(T_k)_e\big)\LL^d+\mathcal J_k ,
\]
where $(\nabla T_k)_e$ denotes the components of the pointwise covariant derivative of \eqref{eq:dy1} and $\mathcal J_k$ is the jump part, carried by the faces born up to generation $k$, with $|\mathcal J_k|(Q_0)\le\sum_{j\le k}C\ell_0^{d-1}2^jK\ell_{j-1}^2\le CK\ell_0^{d+1}$. For $k<m$ the measures $\mathcal J_k$ and $\mathcal J_m$ differ by at most $2\sup|T_k-T_m|$ times the area of the faces born up to generation $k$, plus the mass of $\mathcal J_m$ on the faces born later; both are at most $CK\ell_0^d\ell_k$. Hence $\mathcal J_k$ converges in total variation to a measure $\mathcal J$ that is concentrated on $S_\infty$ and absolutely continuous with respect to $\HH^{d-1}\llcorner S_\infty$. By \eqref{eq:dy1}, \eqref{eq:dy2} and \ref{bv:compact}, $T_e\in BV(Q_0)$ and
\[
 DT_e=-\rho_{d*}(A_e)T_e\,\LL^d+\mathcal J .
\]
The singular part is carried by the $\sigma$-finite set $S_\infty$, so the Cantor part vanishes by \ref{bv:structure}, and $U\in\cA_d(Q_0)$ with $J_U\subset S_\infty$ up to a null set. At $\HH^{d-1}$-almost every point of a face born at generation $j$, the two traces of $T$ lie within $CK\ell_{j-1}^2$ of the value of the continuous section $T_{j-1}$; so $\theta_U\le\min\{\pi,CK\ell_{j-1}^2\}$ there by \cref{lem:compare}. Summing over $j$ and comparing Riemannian with Euclidean areas gives \eqref{eq:dyadic}.
\end{proof}

\subsection{The local theorem}
\begin{theorem}[Local cost of curvature]\label{thm:local}
Let $p\in M$ with $\kappa=\kappa(p)>0$. There are constants $0<c\le C$ depending only on $d$ and $r_0>0$ depending on $(M,g,p)$ such that for $0<r\le r_0$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $c\,\kappa r^{d+1}\log\dfrac{e\pi}{\kappa r^2}\le\FF_d(B_r(p))\le C\,\kappa r^{d+1}\log\dfrac{e\pi}{\kappa r^2}$;
\item every $U\in\cA_d(B_r(p))$ satisfies $\HH^{d-1}(J_U)=\infty$ and $\HH^{d-1}(J_U\cap\{\theta_U<t\})=\infty$ for every $t>0$.
\end{enumerate}
\end{theorem}
\begin{proof}
The function $\omega$ of \eqref{eq:omega} is continuous, increasing and concave on $[0,\pi]$, since $\omega'(t)=\log(\pi/t)\ge0$ and $\omega''=-1/t$. Concavity and $\omega(0)=0$ give
\begin{equation}\label{eq:omega-scale}
 \omega(\lambda t)\ge\lambda\,\omega(t)\quad(0\le\lambda\le1),\qquad\omega(\lambda t)\le\lambda\,\omega(t)\quad(\lambda\ge1,\ \lambda t\le\pi).
\end{equation}
\emph{Lower bound.} \Cref{lem:onescale} with $x=p$, $\rho=r$, $f=\omega$ gives $J_\omega(U;B_r(p))\ge c_0r^{d-1}\omega(c_0\kappa r^2)\ge c_0^2\,r^{d-1}\omega(\kappa r^2)$ for every admissible $U$, by \eqref{eq:omega-scale}, since $c_0\le1$ and $\kappa r^2\le\pi$ for small $r$.

\emph{Upper bound.} Use normal coordinates at $p$ and a frame chart as in \cref{lem:dyadic}, and the coordinate cube $Q_0$ centred at $p$ of side $\ell_0=4r$; for small $r$ it contains $B_r(p)$ and $|F|_\infty\le4\kappa$ on it. \Cref{lem:dyadic} provides $U\in\cA_d(Q_0)$ with, writing $q'=C\kappa r^2\le\pi$,
\[
 J_\omega(U;Q_0)\le Cr^{d-1}\sum_{k\ge0}2^k\omega(q'4^{-k})=Cr^{d-1}q'\sum_{k\ge0}2^{-k}\Big(\log\frac{e\pi}{q'}+k\log4\Big)\le C'r^{d-1}\omega(q'),
\]
because $\log(e\pi/q')\ge1$. By \eqref{eq:omega-scale}, $\omega(q')\le C\omega(\kappa r^2)$. Restricting $U$ to $B_r(p)$ proves (a).

\emph{Infinite area.} Let $U\in\cA_d(B_r(p))$ and $0<\rho<r/8$. The ball $B_r(p)$ contains at least $c(r/\rho)^d$ disjoint balls $B_\rho(x_i)$. Apply \cref{lem:onescale} on each with $f_\eps(t)=\min(1,t/\eps)$ and $\eps=c_0\kappa\rho^2$: since $f_\eps\le1$ and $f_\eps(\eps)=1$, $\HH^{d-1}(J_U\cap B_\rho(x_i))\ge c_0\rho^{d-1}$. Hence $\HH^{d-1}(J_U)\ge c\,r^d/\rho$ for all small $\rho$, so it is infinite. By \eqref{eq:var-theta}, $\HH^{d-1}(J_U\cap\{\theta_U\ge t\})\le t^{-1}\int_{J_U}\theta_U<\infty$, which gives the second assertion.
\end{proof}

\begin{proposition}[Finiteness]\label{prop:finite}
If $M$ is compact, then $\FF_d(M)<\infty$.
\end{proposition}
\begin{proof}
Cover $M$ by finitely many open coordinate cubes $Q^{(i)}$, $0\le i\le m$, satisfying the hypotheses of \cref{lem:dyadic}, such that the concentric closed cubes $\hat Q^{(i)}$ of half the side still cover $M$. Let $U_i\in\cA_d(Q^{(i)})$ be the fields of \cref{lem:dyadic}; $J_\omega(U_i;Q^{(i)})<\infty$ by \eqref{eq:dyadic}, because for every number $q$ the series $\sum_k2^k\omega(\min\{\pi,q4^{-k}\})$ converges: all but finitely many of its terms are equal to $2^{-k}q\big(\log\frac{e\pi}q+k\log4\big)$. Apply \cref{lem:glue} with $E_i=\hat Q^{(i)}\setminus\bigcup_{i'<i}\hat Q^{(i')}$, whose boundaries have finite area, and $\sup\omega=\pi$.
\end{proof}

\subsection{Other gauges}
Apart from the evaluation of the series in the proof of \cref{thm:local}(a), the proofs above did not use the special form of $\omega$. The following statement shows which property of the gauge decides whether curvature can be accommodated at finite cost.
\begin{proposition}[Concave gauges]\label{prop:concave}
Let $f\colon[0,\pi]\to[0,\infty)$ be continuous, concave and nondecreasing with $f(0)=0$. Under the hypotheses of \cref{thm:local}, with $q=\kappa r^2$,
\[
 \inf_{U\in\cA_d(B_r(p))}J_f(U;B_r(p))\ \asymp\ r^{d-1}\sum_{k\ge0}2^kf(q4^{-k}),
\]
with constants depending only on $d$ and for the same radii, independently of $f$; both sides may be infinite. In particular the infimum is finite if and only if $\int_0f(t)t^{-3/2}\dd t<\infty$; for $f(t)=t^\beta$ with $0<\beta\le1$ this means $\beta>\tfrac12$.
\end{proposition}
\begin{proof}
The upper bound is \cref{lem:dyadic} together with $f(\lambda t)\le\lambda f(t)$ for $\lambda\ge1$. For the lower bound consider first $f_t(v)=\min(v,t)$, $0<t\le\pi$. Packing $c(r/\rho)^d$ disjoint balls of radius $\rho\le r/8$ and applying \cref{lem:onescale} gives $J_{f_t}(U;B_r(p))\ge c\,r^d\rho^{-1}\min(c_0\kappa\rho^2,t)$. With $\rho=\min\{r/8,(t/c_0\kappa)^{1/2}\}$ this is at least $c\,r^{d-1}\min(q,\sqrt{qt})$, which is comparable to $r^{d-1}\sum_k2^k\min(q4^{-k},t)$: the series equals $2q$ for $t\ge q$, and for $t<q$ its two parts, split at the last $k$ with $q4^{-k}\ge t$, are each comparable to $\sqrt{qt}$. A concave $f$ as in the statement is a positive mixture $f(v)=f'(\pi-)v+\int_{(0,\pi)}\min(v,t)\,\dd\mu(t)$ with $\mu=-f''$; applying the bound to each $f_t$ for a fixed $U$ and integrating gives the claim. The integral criterion follows by comparing $f$ on $[q4^{-k-1},q4^{-k}]$ with its value at the right end.
\end{proof}

\subsection{Existence of minimisers}\label{sec:existence}
On a compact manifold the infimum $\FF_d(M)$ is attained. The property of the gauge on which this rests is the infinite slope of $\omega$ at zero; it excludes that many small jumps merge into a diffuse variation in the limit. For the gauge $f(t)=t$ this happens: on a flat torus fields with many small jumps approximate any smooth field at bounded cost. The statement is not used in the proofs of the theorems.
\begin{proposition}[Existence of minimisers]\label{prop:existence}
Let $M$ be a compact oriented Riemannian $d$-manifold without boundary, and let $f\colon[0,\pi]\to[0,\infty)$ be continuous, concave and nondecreasing with $f(0)=0$ and $f(t)/t\to\infty$ as $t\to0$. Let $U_n\in\cA_d(M)$ with $L=\liminf_nJ_f(U_n;M)<\infty$. Then a subsequence of $U_n$ converges almost everywhere to a field $U\in\cA_d(M)$, and $J_f(U;M)\le L$. Consequently, with $J_f=+\infty$ for the measurable orientation fields that are not admissible, $J_f(\,\cdot\,;M)$ is lower semicontinuous with respect to convergence in measure, its sublevel sets are compact, and its infimum is attained if it is finite. In particular $\FF_d(M)=J_\omega(U;M)$ for some $U\in\cA_d(M)$.
\end{proposition}
\begin{proof}
The quotient $f(t)/t$ is nonincreasing, because $f$ is concave and $f(0)=0$. So $f(t)\ge f(\pi)t/\pi$ with $f(\pi)>0$, and $\delta(\eps):=\sup_{0<t\le\eps}t/f(t)=\eps/f(\eps)$ tends to zero with $\eps$. Put $f(t)=f(\pi)$ for $t>\pi$. The extended function is concave, nondecreasing and continuous on $[0,\infty)$ and vanishes at zero, hence $f(\sum_kt_k)\le\sum_kf(t_k)$ for all finite or countable sums. After passing to a subsequence, $J_f(U_n;M)\to L$.

\emph{Step 1: functions of one variable.} Let $I\subset\R$ be a bounded open interval and $c\colon I\to\SO(d)/G$ measurable. Let $\mathrm V_f(c;I)$ be the supremum of the sums $\sum_{i=1}^nf\big(\dG(c(t_{i-1}),c(t_i))\big)$ over all points $t_0<\dots<t_n$ of a set $D\subset I$ of full measure at each point of which $c$ is approximately continuous. The supremum does not depend on the choice of $D$: if $D'$ is another such set and $t\in D$, there are points $t'\in D'$ arbitrarily close to $t$ with $c(t')$ arbitrarily close to $c(t)$, and $f\circ\dG$ is continuous. For a bounded open set $I\subset\R$ let $\mathrm V_f(c;I)$ be the sum of the numbers $\mathrm V_f(c;I')$ over the components $I'$ of $I$.

(a) \emph{If $c_n\to c$ almost everywhere on $I$, then $\mathrm V_f(c;I)\le\liminf_n\mathrm V_f(c_n;I)$.} On an interval take for $D$ the set of the points of approximate continuity of $c$ and of all $c_n$ at which $c_n(t)\to c(t)$; every sum for $c$ is the limit of the sums for $c_n$. For open sets use Fatou's lemma for the sum over the components.

(b) \emph{If the tensor $F=T_d(c)$ belongs to $BV(I;V_d)$ and has a purely atomic derivative, with jumps of size $\theta_k$, then $\mathrm V_f(c;I)=\sum_kf(\theta_k)$.} The inequality ``$\le$'' follows on each component from \cref{lem:path}(c) and the subadditivity of $f$. For ``$\ge$'' take finitely many atoms and, on both sides of each of them, points of $D$ that converge to it.

(c) \emph{If $\mathrm V_f(c;I)<\infty$, then $F=T_d(c)$ belongs to $BV(I;V_d)$ and its derivative is purely atomic.} We may assume that $I$ is an interval, since the bounds below add up over the components. By \cref{lem:compare} and $t\le\pi f(t)/f(\pi)$ the sums $\sum_i|F(t_i)-F(t_{i-1})|$ over points of $D$ are at most $C\,\mathrm V_f(c;I)$; so $F$ is of bounded variation \cite[Sect.~3.2]{AFP}. Let $\eps>0$. There is a finite set $K\subset I$ such that $|DF|(P)\le c_d\eps$ for every component $P$ of $I\setminus K$. By \cref{lem:compare} the values of $c$ at two points of $D\cap P$ have a distance $t\le\eps$, and $t\le\delta(\eps)f(t)$. Hence $|DF|(P)\le C_d\,\delta(\eps)\,\mathrm V_f(c;P)$, and the sum over $P$ gives $|DF|(I\setminus K)\le C_d\,\delta(\eps)\,\mathrm V_f(c;I)$. The part of $DF$ without atoms does not charge $K$; so its mass is at most $C_d\,\delta(\eps)\,\mathrm V_f(c;I)$ for every $\eps>0$, and it vanishes.

\emph{Step 2: slicing.} Let $B$ be a small ball of $M$ with normal coordinates at its centre, $\nu\in\R^d$ a unit vector, and $e$ a smooth oriented orthonormal frame on $B$ that is parallel along the lines in the direction $\nu$; it is obtained by parallel transport from the section of $B$ with the hyperplane $\nu^\perp$. Let $A\subset B$ be open. For $y\in\nu^\perp$ let $A_y$ be the set of the numbers $t$ with $y+t\nu\in A$ in the coordinates. For an orientation field $U$ on $B$ let $c_y$ be its class in the frame $e$ as a function of $t\in A_y$. The connection form of $e$ vanishes in the direction $\nu$. So if $U\in\cA_d(B)$, then as in the proof of \cref{thm:loop}, by \ref{bv:slice}, the tensor of $c_y$ has for almost every $y$ a purely atomic derivative, its atoms are the points of $J_U$ on the line, and the jumps there have the size $\theta_U$. By (b) and the area formula for the projection of the rectifiable set $J_U$ along $\nu$ \cite[Thm.~2.91]{AFP},
\begin{equation}\label{eq:ex-slice}
 \int_{\nu^\perp}\mathrm V_f(c_y;A_y)\,\dd y=\int_{J_U\cap A}f(\theta_U)\,|n_U\cdot\nu|\,\dd\HH^{d-1}_{\rm e},
\end{equation}
where $\HH^{d-1}_{\rm e}$ and $n_U$ are the Hausdorff measure and the unit normal of $J_U$ for the Euclidean metric of the coordinates. Conversely, let $T_d(U)$ be of bounded variation on $B$, and for each vector $\nu$ of a basis of $\R^d$ let $\mathrm V_f(c_y;B_y)<\infty$ for almost every $y$. Then $U\in\cA_d(B)$. For by (c) almost all slices of the components of $T_d(U)$ in the frame $e$ have purely atomic derivatives, so by \ref{bv:slice} the absolutely continuous part and the Cantor part of the derivative of these components vanish in the direction $\nu$; since the connection form of $e$ vanishes in this direction, the same holds for $\nabla T_d(U)$, and this for each vector of the basis.

\emph{Step 3: the limit is admissible.} By \eqref{eq:var-theta} and $\theta\le\pi f(\theta)/f(\pi)$ the total variations $|\nabla T_d(U_n)|(M)$ are bounded. As in the proof of \cref{thm:criterion}, a subsequence of the tensors $T_d(U_n)$ converges almost everywhere to a section $T_d(U)$ of the orbit bundle; by \ref{bv:compact} and the lower semicontinuity of the total variation $T_d(U)$ is of bounded variation on $M$. Let $B$, $\nu$, $e$, $A$ be as in Step~2, and let $c_{n,y}$ be the classes of $U_n$. By Fubini's theorem $c_{n,y}\to c_y$ almost everywhere on $A_y$, for almost every $y$. Hence by (a), \eqref{eq:ex-slice} for $U_n$ and Fatou's lemma, $\mathrm V_f(c_y;A_y)$ is at most the function $\liminf_n\mathrm V_f(c_{n,y};A_y)$ of $y$, for which
\[
 \int_{\nu^\perp}\liminf_n\mathrm V_f(c_{n,y};A_y)\,\dd y\ \le\ \liminf_n\int_{J_{U_n}\cap A}f(\theta_{U_n})\,|n_{U_n}\cdot\nu|\,\dd\HH^{d-1}_{\rm e}\ \le\ C\,L .
\]
For $A=B$ this shows that $U\in\cA_d(B)$. Finitely many balls $B$ cover $M$, so $U\in\cA_d(M)$, and \eqref{eq:ex-slice} holds for $U$ as well:
\[
 \int_{J_U\cap A}f(\theta_U)\,|n_U\cdot\nu|\,\dd\HH^{d-1}_{\rm e}\ \le\ \liminf_n\int_{J_{U_n}\cap A}f(\theta_{U_n})\,|n_{U_n}\cdot\nu|\,\dd\HH^{d-1}_{\rm e}.
\]
We integrate over all unit vectors $\nu$. The integral of $|n\cdot\nu|$ over the unit sphere is the same positive number for every unit vector $n$; so with Fatou's lemma
\begin{equation}\label{eq:ex-local}
 \int_{J_U\cap A}f(\theta_U)\,\dd\HH^{d-1}_{\rm e}\ \le\ \liminf_n\int_{J_{U_n}\cap A}f(\theta_{U_n})\,\dd\HH^{d-1}_{\rm e}.
\end{equation}

\emph{Step 4: the global inequality.} By \eqref{eq:ex-local} for finitely many balls that cover $M$, $J_f(U;M)$ is finite. Let $\eps>0$ be small. In a ball of radius at most $\eps$ the metric differs from the Euclidean metric of its normal coordinates by a relative error of at most $C\eps^2$, and the same holds for the $(d-1)$-dimensional Hausdorff measures. Choose balls $B_i=B(x_i,\varrho_i)$, $1\le i\le m$, with $\frac\eps2<\varrho_i<\eps$, that cover $M$ and whose boundaries carry no mass of the finite measure $f(\theta_U)\,\HH^{d-1}\res J_U$; all but countably many radii have this property. The open sets $A_i=B_i\setminus\bigcup_{j<i}\overline{B_j}$ are disjoint, and they cover $M$ up to a null set of this measure. By \eqref{eq:ex-local} for the sets $A_i$,
\[
 J_f(U;M)=\sum_iJ_f(U;A_i)\le(1+C\eps^2)\sum_i\liminf_nJ_f(U_n;A_i)\le(1+C\eps^2)\,L .
\]
Let $\eps\to0$.

\emph{Conclusion.} The set of all measurable orientation fields is a metric space with the distance $\int_M\dG(U,V)\,\dd\Vol$, whose convergence is the convergence in measure because $\dG\le\pi$. If $U_n\to U$ in measure and $\liminf_nJ_f(U_n;M)<\infty$, the first part, applied to a subsequence that realises the lower limit, gives $J_f(U;M)\le\liminf_nJ_f(U_n;M)$. The other statements follow, the last one with $f=\omega$ and \cref{prop:finite}.
\end{proof}

\section{Examples}\label{sec:examples}
\begin{example}[Zero cost]\label{ex:flat}
A flat torus has trivial holonomy, so $\FF_d=0$. More generally $\FF_d(M)=0$ for every flat $M$ whose holonomy group is conjugate into $G_d$.
\end{example}
\begin{example}[A global obstruction without local curvature]\label{ex:screw}
Let $L\subset\R^2$ be a lattice, $R$ a rotation with $RL=L$, and let $M_R$ be the quotient of $(\R^2/L)\times\R$ by the free isometry $(x,z)\mapsto(Rx,z+1)$. Then $M_R$ is a closed oriented flat three-manifold whose holonomy group is the cyclic group generated by $R\oplus1$: the lattice translations have trivial linear part. The cubic group $G_3$ is isomorphic to the symmetric group on the four body diagonals and contains no element of order six, while it contains rotations of orders $2,3,4$ about suitable axes. By \cref{thm:criterion}, $\FF_3(M_R)=0$ when $R$ has order $1,2,3$ or $4$, and $\FF_3(M_R)>0$ when $L$ is triangular and $R$ is the rotation by $\pi/3$. In the latter case every sufficiently small ball carries a parallel field of zero cost: the obstruction is invisible to local curvature.
\end{example}
\begin{example}[The round three-sphere]\label{ex:sphere}
By \eqref{eq:scaling} and \cref{prop:finite}, $\FF_3(\Sph^3_R)=\mathfrak f\,R^2$ with $\mathfrak f=\FF_3(\Sph^3_1)<\infty$. We show
\[
 \mathfrak f\ \ge\ 2\pi\int_0^1\varrho\,\omega\big(\delta(\varrho)\big)\,\dd\varrho\ =\ 2.9559\ldots,
\]
where $\delta(\varrho)$ is the distance from $\min\{2\pi\varrho,2\pi(1-\varrho)\}$ to the set $\{0,\pi/2,2\pi/3,\pi\}$ of rotation angles of $G_3$. Let $R=1$, $\Sph^3\subset\R^4$, and consider the circles $\mathcal C_{a,b}=\{x\in\Sph^3:x_3=a,\ x_4=b\}$, $0<a^2+b^2<1$. They form a sweep of the complement of two great circles with parameter $(a,b)$, and the map $x\mapsto(x_3,x_4)$ is $1$-Lipschitz. The circle $\mathcal C_{a,b}$ is a circle of latitude in the totally geodesic two-sphere $\Sph^3\cap\spn(e_1,e_2,ae_3+be_4)$, at colatitude $\phi$ with $\cos\phi=\varrho=(a^2+b^2)^{1/2}$. Its holonomy fixes the normal of that two-sphere and rotates its tangent planes by the enclosed area $2\pi(1-\varrho)$. A rotation by angle $\alpha$ is at distance $\dist(\alpha,\{0,\pi/2,2\pi/3,\pi\})$ from the union of the conjugates of $G_3$, by \cref{lem:gap}(b) and its proof. \Cref{thm:loop} and the subadditivity of $t\mapsto\omega(\min\{t,\pi\})$ give $\sum_{\mathcal C_{a,b}\cap J_U}\omega(\theta_U)\ge\omega(\delta(\varrho))$ for almost every $(a,b)$, and integration over the disc with \eqref{eq:coarea} gives the bound. The source edition \cite{OKU} states the larger constant $(4\pi^2/\sqrt{15})\log(4e)=24.32\ldots$, obtained by averaging over all rotated copies of the single circle with $\varrho=7/8$, whose holonomy angle $\pi/4$ is at the largest possible distance from the cubic angles, with the Poincar\'e formula of integral geometry \cite[3.2.48]{Fed} in place of \eqref{eq:coarea}. That refinement is not used in Parts~I--V; it is proved in \cref{prop:p3-sphere}.
\end{example}

\clearpage
\part{Polytopes: compatibility and classification}\label{part:polytopes}

\section{Polyhedral boundaries}\label{sec:poly}
Let $n=d+1\in\{3,4\}$ and let $P\subset\R^n$ be a convex polytope with nonempty interior. Its \emph{facets} are its $(n-1)$-faces and its \emph{ridges} its $(n-2)$-faces. For a facet $F$ let $n_F$ be the outer unit normal and $V_F=n_F^\perp$, oriented so that a positive basis of $V_F$ followed by $n_F$ is positive in $\R^n$. Let $S(P)$ be the union of the faces of dimension at most $n-3$ (the vertices if $n=3$, the edges if $n=4$) and
\[
 (\partial P)_{\rm reg}=\partial P\setminus S(P).
\]
\paragraph{Flat structure and unfolding}
The interior of each facet is an open subset of an affine copy of $V_F$. If $F$ and $F'$ share a ridge $R$, let $u_{F'F}$ be the rotation of $\R^n$ in the plane $\spn(n_F,n_{F'})$ that takes $n_F$ to $n_{F'}$; it maps $V_F$ to $V_{F'}$ preserving orientations and fixes the direction space of $R$. Rotating $F'$ about $R$ by $u_{FF'}=u_{F'F}^{-1}$ places it in the affine hull of $F$, on the other side of $R$, and the intrinsic length metric of $\partial P$ near the relative interior of $R$ is the Euclidean metric of this \emph{unfolding}. Hence $(\partial P)_{\rm reg}$ is a flat oriented Riemannian $d$-manifold; it is connected, because $\partial P$ is a topological sphere and $S(P)$ has codimension two in it. Parallel transport along a path that crosses ridges is the composition of the corresponding maps $u_{F'F}$.

\begin{definition}\label{def:compatible}
$P$ is \emph{compatible} if $\PG_{G_d}\big((\partial P)_{\rm reg}\big)$ holds.
\end{definition}
\begin{lemma}[Facet classes]\label{lem:facetclasses}
$P$ is compatible if and only if there are classes $c_F$ of oriented isometries $\R^d\to V_F$ modulo $G_d$, one for each facet, with $u_{F'F}\,c_F=c_{F'}$ whenever $F$ and $F'$ share a ridge.
\end{lemma}
\begin{proof}
If $P$ is compatible, the parallel field constructed in the proof of \cref{thm:criterion} is constant on each facet interior, which is simply connected and flat, and its values on adjacent facets are related by the unfolding. Conversely classes $c_F$ with this property define a parallel field on $(\partial P)_{\rm reg}$, which is preserved by every holonomy.
\end{proof}
For $d=3$ we describe classes by axes. A \emph{triad} in an oriented Euclidean three-space $V$ is an unordered triple of mutually orthogonal lines. The class $QG_3$ determines the triad $\{\R\,Qe_j\}$, and every triad arises from exactly one class, because the $48$ orthonormal frames along a triad form two cosets of $G_3$, one of each orientation. Orientation-preserving isometries map classes to classes and triads to triads compatibly. The nonidentity rotations preserving a triad $\{\ell_1,\ell_2,\ell_3\}$ are: the rotations by $\pm\pi/2$ and $\pi$ about the lines $\ell_j$ (\emph{fourfold axes}); the rotations by $\pi$ about the six bisectors of pairs of lines (\emph{twofold axes}); the rotations by $\pm2\pi/3$ about the four lines equally inclined to $\ell_1,\ell_2,\ell_3$ (\emph{threefold axes}). In coordinates adapted to the triad the axes are spanned by the vectors of
\[
 \cV=\{-1,0,1\}^3\setminus\{0\},
\]
of squared length $1$, $2$ and $3$ respectively. Two distinct fourfold axes are orthogonal; a fourfold and a threefold axis make the angle $\alpha$ or $\pi-\alpha$; two distinct threefold axes make the angle $\gamma$ or $\pi-\gamma$, where
\begin{equation}\label{eq:alphagamma}
 \alpha=\arccos\frac1{\sqrt3},\qquad\gamma=\arccos\frac13=\pi-2\alpha .
\end{equation}

\paragraph{Faces of codimension two in the boundary}
Let $E$ be a face of dimension $n-3$ (a vertex if $n=3$, an edge if $n=4$) and $x$ a point of its relative interior. The tangent cone of $P$ at $x$ is $\mathrm{lin}(E)\oplus C_E$, where $\mathrm{lin}(E)$ is the direction space of $E$ ($\{0\}$ for a vertex), with $C_E\subset\mathrm{lin}(E)^\perp\cong\R^3$ a pointed polyhedral cone with nonempty interior. The two-faces of $C_E$ correspond to the facets containing $E$. Let $\Theta_E$ be the sum of their angles at the apex; for $n=4$ these are the dihedral angles at $E$ of the facets containing $E$. The \emph{deficit} of $E$ is
\[
 \beta_E=2\pi-\Theta_E\in(0,2\pi),
\]
positive by the classical fact that the face angles of a convex polyhedral angle sum to less than $2\pi$ \cite{Ale}.
\begin{lemma}[Meridians]\label{lem:meridian}
The holonomy of a small loop of $(\partial P)_{\rm reg}$ around the relative interior of $E$, based in a facet $F\supset E$, is the rotation of $V_F$ by the angle $\beta_E$ that fixes $\mathrm{lin}(E)$.
\end{lemma}
\begin{proof}
Unfold the facets $F=F_1,\dots,F_m$ around $E$ successively into the affine hull of $F$. Their tangent cones are wedges about $\mathrm{lin}(E)$ of total angle $\Theta_E$, laid side by side. Closing the loop identifies the last wedge with the first by the rotation by $2\pi-\Theta_E$ about $\mathrm{lin}(E)$, up to orientation of the loop.
\end{proof}
\begin{lemma}[Compatibility in $\R^3$]\label{lem:compat2}
A convex polytope $P\subset\R^3$ is compatible if and only if every vertex deficit is a multiple of $\pi/3$. Such a polytope has at most twelve vertices.
\end{lemma}
\begin{proof}
$(\partial P)_{\rm reg}$ is a sphere with the vertices removed; its fundamental group is generated by conjugates of meridians, and $\SO(2)$ is abelian, so the holonomy group is generated by the rotations by the deficits. The deficits sum to $4\pi$ by Descartes' theorem and each is at least $\pi/3$.
\end{proof}
\begin{lemma}[Edges of a compatible polytope in $\R^4$]\label{lem:edges}
Let $P\subset\R^4$ be compatible with triads $c_F$, and let $E$ be an edge. In every facet $F\supset E$ the direction of $E$ is an axis of $c_F$, of the same kind for all $F\supset E$. If it is fourfold, then $\beta_E\in\{\pi/2,\pi,3\pi/2\}$; if twofold, $\beta_E=\pi$; if threefold, $\beta_E\in\{2\pi/3,4\pi/3\}$.
\end{lemma}
\begin{proof}
By \cref{lem:meridian} the meridian holonomy based in $F$ is a nontrivial rotation about the direction of $E$ by $\beta_E$. It preserves $c_F$, so it is one of the rotations listed above. The unfoldings around $E$ fix the direction of $E$ and carry $c_F$ to $c_{F'}$, hence the kind of axis does not depend on $F$.
\end{proof}
We call the squared length $d_E\in\{1,2,3\}$ of the primitive vector of $\cV$ along $E$ the \emph{type} of $E$. Edges with $\beta_E=\pi/2$, $\pi$, $2\pi/3$ will be labelled $\mathsf A$, $\mathsf B$, $\mathsf C$.

\paragraph{Vertex links}
Let $P\subset\R^4$ be compatible and $v$ a vertex, with edges $E_1,\dots,E_k$ ($k\ge4$), unit edge directions $r_i$ pointing away from $v$ (the \emph{rays}), deficits $\beta_i$ and types $d_i$. The \emph{link} $L_v$ is the intersection of the boundary of the tangent cone at $v$ with the unit sphere $\Sph^3$, with its intrinsic metric. It is a topological two-sphere made of convex spherical polygons $\hat F$, one for each facet $F\ni v$, glued along arcs; it is locally isometric to $\Sph^2$ except at the points $r_i$, where the total angle is $2\pi-\beta_i$. The \emph{vertex figure} is the convex three-polytope cut from the tangent cone by a transverse hyperplane; its vertices, edges and faces correspond to the edges, two-faces and facets of $P$ at $v$. Two rays are \emph{cofacial} if they lie in a common facet.

Let $\mathsf S=\Sph^2/G_3$. It is a sphere carrying a spherical metric of area $4\pi/24=\pi/6$ with three cone points $y_4,y_3,y_2$ of angles $\pi/2,2\pi/3,\pi$, the images of the fourfold, threefold and twofold axis directions. For each facet $F\ni v$ choose an oriented isometry $\phi_F\colon V_F\to\R^3$ whose inverse represents $c_F$; it is unique up to left multiplication by $G_3$.
\begin{lemma}[Degree of the link]\label{lem:degree}
The maps $\phi_F|_{\hat F}$ induce a continuous map $q\colon L_v\to\mathsf S$ that is a local isometry away from $q^{-1}\{y_2,y_3,y_4\}$ and sends a ray of type $1,2,3$ to $y_4,y_2,y_3$. It is a branched covering of degree
\begin{equation}\label{eq:degree}
 \deg_v=24-\frac6\pi\sum_{i=1}^k\beta_i\ \ge1 .
\end{equation}
For $m\in\{2,3,4\}$ and $x\in q^{-1}(y_m)$ the total angle of $L_v$ at $x$ is $k_x\cdot2\pi/m$ with an integer $k_x\ge1$, and $\sum_{x\in q^{-1}(y_m)}k_x=\deg_v$.
\end{lemma}
\begin{proof}
On the arc common to $\hat F$ and $\hat F'$, which lies in the direction space of the ridge, where $u_{F'F}$ is the identity, we have $\phi_{F'}=g\,\phi_F\circ u_{F'F}^{-1}=g\,\phi_F$ for some $g\in G_3$ by \cref{lem:facetclasses}; so $q$ is well defined and continuous. On each polygon $\hat F$, and near a point of $L_v$ that is not a ray, $q$ is the composition of a local isometry into $\Sph^2$ with the quotient map $\Sph^2\to\mathsf S$; in particular it is a local isometry wherever the image is not a cone point. A ray is an axis direction in each incident facet (\cref{lem:edges}), so it is mapped to a cone point. The preimage of the cone points in $\Sph^2$ is the finite set of axis directions; hence every point of $Z=q^{-1}\{y_2,y_3,y_4\}$, ray or not, has a neighbourhood in $L_v$ containing no other point of $Z$, and the closed set $Z$ is finite by compactness. The restriction $q\colon L_v\setminus Z\to\mathsf S\setminus\{y_2,y_3,y_4\}$ is a local isometry of surfaces and is proper, since $L_v$ is compact; its image is open and closed, hence all of the connected target, and a proper local homeomorphism onto a connected surface is a finite covering \cite{For}. The surface $L_v\setminus Z$ is connected, being a sphere without finitely many points. Let $\deg_v$ be its degree. Then $\Area(L_v)=\deg_v\,\pi/6$, and the Gauss--Bonnet theorem for the spherical cone metric on the sphere $L_v$ gives $\Area(L_v)=4\pi-\sum_i\beta_i$; this is \eqref{eq:degree}. Near $x\in q^{-1}(y_m)$ the map is a local isometry from a punctured cone of angle $\Theta_x$ onto a punctured cone of angle $2\pi/m$, hence a covering of some degree $k_x$ with $\Theta_x=2\pi k_x/m$, and a point close to $y_m$ has exactly $\sum_xk_x$ preimages.
\end{proof}

\section{The three families}\label{sec:families}
Let $T\subset\R^3$ be the tetrahedron
\begin{equation}\label{eq:T}
 T=\{(x,y,z):|y|\le x\le\min(z,1-z)\}=\conv\{(0,0,0),(0,0,1),(\tfrac12,\tfrac12,\tfrac12),(\tfrac12,-\tfrac12,\tfrac12)\}.
\end{equation}
It is a disphenoid (\cref{fig:T}): two opposite edges have length $1$ and dihedral angle $\pi/2$, the other four have length $\sqrt3/2$ and dihedral angle $\pi/3$; its faces have unit outer normals $(-1,\pm1,0)/\sqrt2$ and $(1,0,\pm1)/\sqrt2$, its volume is $1/12$ and its surface area is $\sqrt2$.
\begin{figure}[ht]
\centering
\includegraphics[width=.6\linewidth]{figures/disphenoid.pdf}
\caption{The disphenoid $T$ of \eqref{eq:T}, the base of the third family of compatible polytopes.}
\label{fig:T}
\end{figure}
\begin{proposition}\label{prop:models}
The following polytopes in $\R^4$ are compatible:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item the orthogonal boxes $\prod_{i=1}^4[0,l_i]$, $l_i>0$;
\item the right simplex $\conv\{0,e_1,e_2,e_3,e_4\}$;
\item the orthogonal prisms $T\times[0,L]$, $L>0$.
\end{enumerate}
Their numbers of vertices, edges, ridges and facets are $(16,32,24,8)$, $(5,10,10,5)$ and $(8,16,14,6)$. All edges of a box are $\mathsf A$-edges. The simplex has four $\mathsf A$-edges at the vertex $0$ and six $\mathsf B$-edges. The prism has four $\mathsf A$-edges (the edges of length $1$ of the two copies of $T$), eight $\mathsf C$-edges (their edges of length $\sqrt3/2$) and four $\mathsf B$-edges (the lateral ones).
\end{proposition}
\begin{proof}
By \cref{lem:facetclasses} it suffices to give a triad on each facet such that the triads of adjacent facets correspond under unfolding.

(1) Take the coordinate lines in each facet. Adjacent facets have normals $\pm e_i,\pm e_j$ with $i\ne j$, and the unfolding is a quarter-turn in the plane $\spn(e_i,e_j)$, which permutes coordinate lines. Around each edge three right angles meet, so $\beta=\pi/2$.

(2) On the facet $\{x_i=0\}$ take the lines $\R e_j$, $j\ne i$; on the facet $\{\sum x_j=1\}$, with normal $m=\frac12(1,1,1,1)$, take the three lines spanned by $e_i+e_j-e_k-e_l$ for the three partitions $\{i,j\}\cup\{k,l\}$ of the indices. The unfolding from $\{x_i=0\}$ to $\{x_j=0\}$ is the quarter-turn taking $-e_i$ to $-e_j$; it maps $e_j$ to $-e_i$ and fixes the other two axes. The rotation taking $-e_i$ to $m$ maps $w\perp e_i$ to $w-2(m\cdot w)(m-e_i)$, hence $e_j$ to $e_j+e_i-m=\frac12(e_i+e_j-e_k-e_l)$. So all triads correspond. The edges $[0,e_i]$ have transverse cone an octant, so $\beta=\pi/2$. At an edge $[e_i,e_j]$ the two coordinate facets contribute the dihedral angle $\alpha$ each and the regular tetrahedron contributes $\gamma$; by \eqref{eq:alphagamma} $\Theta=\pi$ and $\beta=\pi$.

(3) On the two end facets $T\times\{0\}$, $T\times\{L\}$ take the coordinate lines of $\R^3$. A lateral facet has normal $n\in\R^3$, one of the four normals of $T$; let $\iota_n\colon\R^3\to n^\perp\subset\R^4$, $\iota_n(w)=w-(w\cdot n)n+(w\cdot n)e_4$, and take the triad $\{\iota_n(\R e_j)\}$. The unfolding from $T\times\{0\}$, with normal $-e_4$, to the lateral facet is the rotation taking $-e_4$ to $n$, which restricted to $\R^3$ is $\iota_n$. The unfolding from $T\times\{L\}$ is $\iota_n\circ\sigma_n$ with $\sigma_n$ the reflection of $\R^3$ in $n^\perp$; for the four normals $\sigma_n$ exchanges two coordinates up to sign, so it preserves the coordinate triad. For two lateral facets with normals $n,n'$ the unfolding is $\iota_{n'}\circ\varrho\circ\iota_n^{-1}$ with $\varrho\in\SO(3)$ the rotation in $\spn(n,n')$ taking $n$ to $n'$. If $n\cdot n'=0$, $\varrho$ is a quarter-turn about a coordinate axis ($\pm e_3$ or $\pm e_2$). If $n\cdot n'=-\frac12$, $\varrho$ is a rotation by $2\pi/3$ about $n\times n'$, which is a multiple of $(\pm1,\pm1,\pm1)$. In all cases $\varrho$ is a signed permutation matrix and the triads correspond.

At an edge $e\times\{0\}$ or $e\times\{L\}$, $e$ an edge of $T$, the transverse cone is the product of a half-line with a wedge of angle $\delta_e$, the dihedral angle of $T$ at $e$; thus $\Theta=\delta_e+\pi$ and $\beta=\pi-\delta_e$, equal to $\pi/2$ for the two long edges and $2\pi/3$ for the four short ones. At a lateral edge the transverse cone is the tangent cone of $T$ at a vertex, with face angles $\alpha,\alpha,\gamma$, so $\beta=\pi$. The face counts are immediate.
\end{proof}
\begin{example}[Every edge can pass while the shape fails]\label{ex:triangles}
Let $P=\Delta\times\Delta\subset\R^2\times\R^2$ with $\Delta$ an equilateral triangle. Every edge is the product of a vertex with a side; its transverse cone is a half-line times a wedge of angle $\pi/3$, so $\beta=2\pi/3$, the angle of a cubic rotation. But $P$ is not compatible. In the facet $\Delta\times e$, a triangular prism, the six edges $s\times\{\text{endpoint of }e\}$ have $\beta=2\pi/3$, so by \cref{lem:edges} their three directions, the directions of the sides $s$ of $\Delta$, would be threefold axes of one triad. Distinct threefold axes make an angle with cosine $\pm\frac13$, whereas the sides of $\Delta$ make angles with cosine $\pm\frac12$.
\end{example}
\begin{remark}[Reflection groups]\label{rem:coxeter}
The three families consist of fundamental domains of affine reflection groups. An orthogonal box is one for a group of type $\tilde A_1^4$. The four coordinate facets of the right simplex are mutually orthogonal and make the angle $\pi/3$ with the fifth facet, so it is a fundamental domain of type $\tilde D_4$. The four faces of $T$ make the angle $\pi/3$ along a cycle of four edges and are orthogonal along the other two, so $T$ is of type $\tilde A_3$ and $T\times[0,L]$ of type $\tilde A_3\times\tilde A_1$. Being a fundamental domain of a reflection group is not sufficient: those of types $\tilde A_2\times\tilde A_2$ (\cref{ex:triangles}), $\tilde A_2\times\tilde A_1^2$, $\tilde A_4$, $\tilde B_4$ and $\tilde C_4$ are among the control polytopes of \cref{app:comp} and are not compatible. For type $\tilde A_4$ every edge deficit is $\pi$ or $2\pi/3$, as allowed by \cref{lem:edges}; but at every vertex of a compatible polytope some edge has the deficit $\frac\pi2$ (\cref{prop:census,prop:five}).
\end{remark}

\section{Classification}\label{sec:classification}
\begin{theorem}[Three families]\label{thm:families}
A convex polytope $P\subset\R^4$ with nonempty interior is compatible if and only if it is similar to a polytope of one of the families \textup{(1)}--\textup{(3)} of \cref{prop:models}.
\end{theorem}
Sufficiency is \cref{prop:models}, because compatibility is invariant under similarities: a similarity carries the facets, normals and unfoldings of $P$ to those of its image, and classes to classes, after composition with $-\mathrm{id}$ if it reverses the orientation. The proof of necessity occupies this section. Throughout, $P$ is compatible and the notation of \cref{sec:poly} is in force.

\subsection{Valence}
\begin{proposition}\label{prop:valence}
Every vertex of $P$ has four or five edges. A vertex with five edges has two edges of type $1$ with $\beta=\pi/2$ and three of type $3$ with $\beta=2\pi/3$, and $\deg_v=6$.
\end{proposition}
\begin{proof}
Let $b_i=6\beta_i/\pi\in\{3,4,6,8,9\}$, so that $\deg_v=24-\sum b_i$ by \eqref{eq:degree}. A ray with $b_i=3$ has type $1$ and total angle $3\pi/2=3\cdot\pi/2$, so it contributes $3$ to the fibre over $y_4$; a ray with $b_i=4$ has type $3$ and angle $4\pi/3=2\cdot2\pi/3$ and contributes $2$ to the fibre over $y_3$. Let $a$ be the number of rays with $b_i=3$. By \cref{lem:degree}, $3a\le\deg_v$, and
\[
 \deg_v\le24-3a-4(k-a)=24-4k+a\le24-4k+\tfrac13\deg_v .
\]
Hence $0<\frac23\deg_v\le24-4k$ and $k\le5$. Let $k=5$. Then $\deg_v\le6$, $a\le2$ and $\sum b_i\ge18$. If $a=2$ and the other three rays have $b_i=4$, then $\deg_v=6$ and the fibres over $y_4$ and $y_3$ are exhausted by the rays; this is the stated case. Otherwise: if $a=2$, then $\sum b_i\ge20$ and $\deg_v\le4<3a$; if $a=1$, then $\sum b_i\in\{19,21\}$ (the value $20$ is not a sum of $3$ and four elements of $\{4,6,8,9\}$) with $b=(3,4,4,4,4)$, $\deg_v=5$ or $b=(3,4,4,4,6)$, $\deg_v=3$, and the rays with $b_i=4$ contribute $8$ or $6$ to the fibre over $y_3$, more than $\deg_v$; if $a=0$, then $\sum b_i\in\{20,22\}$ with $b=(4,4,4,4,4)$, $\deg_v=4$ or $b=(4,4,4,4,6)$, $\deg_v=2$, and the fibre over $y_3$ would contain $10$ or $8$. An enumeration of all tuples with five to eight rays confirms that $(3,3,4,4,4)$ is the only one (\cref{app:comp}).
\end{proof}

\subsection{Vertices with four edges}
At a vertex with four edges the vertex figure is a tetrahedron: every three rays span the tangent cone of a facet and every two rays are cofacial. Let $\rho_i=\sqrt{d_i}\,r_i$ and let $M=(\rho_i\cdot\rho_j)$ be the Gram matrix of the scaled rays, with diagonal $(d_1,\dots,d_4)$.
\begin{proposition}[Census of simple vertices]\label{prop:census}
Up to a permutation of the rays, $M$ is one of
\[
 M_{\mathsf a}=I_4,\qquad
 M_{\mathsf b}=\begin{pmatrix}1&1&1&1\\1&2&1&1\\1&1&2&1\\1&1&1&2\end{pmatrix},\qquad
 M_{\mathsf c}=\begin{pmatrix}1&0&1&1\\0&2&0&0\\1&0&3&1\\1&0&1&3\end{pmatrix},
\]
with deficits $(\frac\pi2,\frac\pi2,\frac\pi2,\frac\pi2)$, $(\frac\pi2,\pi,\pi,\pi)$ and $(\frac\pi2,\pi,\frac{2\pi}3,\frac{2\pi}3)$ respectively.
\end{proposition}
\begin{proof}
We list necessary conditions. Let $\{i,j,k\}$ be three rays and $F$ the facet they span. In the coordinates $\phi_F$ each scaled ray is the vector of $\cV$ along its axis, so
\begin{enumerate}[label=\textup{(N\arabic*)},leftmargin=3.2em]
\item every principal $3\times3$ submatrix of $M$ is the Gram matrix of a linearly independent triple in $\cV$.
\end{enumerate}
In particular the entries of $M$ are integers, and since two rays of a pointed cone are neither equal nor opposite, the strict Cauchy--Schwarz inequality gives
\begin{enumerate}[label=\textup{(N\arabic*)},leftmargin=3.2em,start=2]
\item $|M_{ij}|\le\lfloor(d_id_j-1)^{1/2}\rfloor$ for $i\ne j$, and $\det M>0$ because the rays are linearly independent.
\end{enumerate}
The dihedral angle at $E_i$ of the facet spanned by the rays $i,j,k$ is the angle between the projections of $\rho_j,\rho_k$ to $\rho_i^\perp$. With $X_{jk}=d_iM_{jk}-M_{ij}M_{ik}$ and $Y_{jk}=(\det M_{\{i,j,k\}})^{1/2}$ it is the argument of $X_{jk}+\sqrt{-d_i}\,Y_{jk}$, by the identity $X_{jj}X_{kk}-X_{jk}^2=d_i\det M_{\{i,j,k\}}$; by (N1), $Y_{jk}$ is a positive integer. The total angle $\Theta_i\in(0,2\pi)$ is the argument of the product of the three such numbers, and by \cref{lem:edges}
\begin{enumerate}[label=\textup{(N\arabic*)},leftmargin=3.2em,start=3]
\item $2\pi-\Theta_i\in\{\frac\pi2,\pi,\frac{3\pi}2\}$ if $d_i=1$, $\ =\pi$ if $d_i=2$, $\ \in\{\frac{2\pi}3,\frac{4\pi}3\}$ if $d_i=3$.
\end{enumerate}
All three conditions are statements about integers, and the remainder of the proof is a finite enumeration carried out by computer. There are $240$ Gram matrices of independent ordered triples in $\cV$ and $55\,341$ symmetric integer matrices with nondecreasing diagonal in $\{1,2,3\}$ satisfying the bounds in (N2). Of these, $105$ satisfy (N1) and (N2), and exactly the three displayed matrices satisfy (N3) as well. The enumeration is described in \cref{app:comp}; the log of the program lists the $105$ matrices with the total angles at their four rays, so that (N3) can be checked by inspection.
\end{proof}
We name the vertex types $\mathsf a$, $\mathsf b$, $\mathsf c$ after the matrices. Dividing the entries of $M$ by $\sqrt{d_id_j}$ gives the angles between the edges, which are the corner angles of the two-faces at the vertex:
\begin{equation}\label{eq:corners}
\begin{array}{lll}
\text{type }\mathsf a & \text{edges }\mathsf{AAAA} & \mathsf{AA}=\pi/2\\
\text{type }\mathsf b & \text{edges }\mathsf{ABBB} & \mathsf{AB}=\pi/4,\quad\mathsf{BB}=\pi/3\\
\text{type }\mathsf c & \text{edges }\mathsf{ABCC} & \mathsf{AB}=\mathsf{BC}=\pi/2,\quad\mathsf{AC}=\alpha,\quad\mathsf{CC}=\gamma .
\end{array}
\end{equation}
The corner of the simplex at $0$ is of type $\mathsf a$ and its other corners of type $\mathsf b$; the corners of the prism are of type $\mathsf c$.

\subsection{Vertices with five edges}
\begin{proposition}\label{prop:five}
At a vertex $v$ with five edges the vertex figure is a triangular bipyramid whose apices are the two $\mathsf A$-rays. Cofacial rays make the angles $\mathsf{AC}=\alpha$ and $\mathsf{CC}=\gamma$.
\end{proposition}
\begin{proof}
By \cref{prop:valence} the map $q$ has degree $6$; over $y_4$ lie the two $\mathsf A$-rays, each with local degree $3$; over $y_3$ the three $\mathsf C$-rays, each with local degree $2$; over $y_2$ three regular points of $L_v$ with local degree $2$.

\emph{The link is determined.} Connected coverings of degree $6$ of the thrice-punctured sphere $\mathsf S\setminus\{y_2,y_3,y_4\}$ correspond to triples $(\sigma_2,\sigma_3,\sigma_4)$ of permutations of six sheets, with $\sigma_2\sigma_3\sigma_4=1$ and transitive action, up to simultaneous conjugation; the cycle type of $\sigma_m$ records the local degrees over $y_m$. Here $\sigma_2,\sigma_3$ are fixed-point-free involutions and $\sigma_2\sigma_3$ has cycle type $(3,3)$. The union of two perfect matchings is a disjoint union of even cycles, and their product has two cycles of length $l$ for each cycle of length $2l$ of the union; so the union is a single hexagon, and any two such pairs are conjugate. (Of the $15\cdot15$ ordered pairs of fixed-point-free involutions, $120$ have a product of type $(3,3)$, and they form one conjugacy class; \cref{app:comp}.) The metric of $L_v$ is the pull-back of that of $\mathsf S$, so $L_v$ is determined up to isometry. A model is the bipyramid $B$ obtained by gluing six copies of the spherical triangle with vertices $e_1$, $(1,1,1)/\sqrt3$, $(1,1,-1)/\sqrt3$, which has angles $\frac\pi2,\frac\pi3,\frac\pi3$ and sides $\alpha,\alpha,\gamma$ and is a fundamental domain of $G_3$ on $\Sph^2$: three copies around each of two poles, where the right angles meet, and four around each of three equatorial points. Its total angles are $3\pi/2$ at the poles and $4\pi/3$ at the equatorial points, and it covers $\mathsf S$ with the required branching: adjacent copies are related by the quarter-turn about $e_1$, which takes $(1,1,-1)$ to $(1,1,1)$, or by the half-turn about $(1,1,0)$, which exchanges these two vectors; both belong to $G_3$, so the maps of the six triangles to $\mathsf S$ fit together, and the points over $y_2$ are the midpoints of the three equatorial sides. Hence $L_v$ is isometric to $B$, the $\mathsf A$-rays being the poles and the $\mathsf C$-rays the equatorial points, and
\[
 d_{L_v}(\mathsf A,\mathsf C)\le\alpha,\qquad d_{L_v}(\mathsf C,\mathsf C')\le\gamma .
\]
\emph{Cofacial rays.} If two rays lie in a facet $F$, the great arc between them lies in the convex polygon $\hat F$, and no path in $L_v\subset\Sph^3$ is shorter than the spherical distance; so their distance in $L_v$ is the angle between them. That angle is the angle between two axes of the triad $c_F$: $\frac\pi2$ for $\mathsf{AA}$, $\alpha$ or $\pi-\alpha$ for $\mathsf{AC}$, $\gamma$ or $\pi-\gamma$ for $\mathsf{CC}$. By the bounds just proved the cofacial angles are $\mathsf{AC}=\alpha$ and $\mathsf{CC}=\gamma$.

\emph{The vertex figure.} A convex three-polytope with five vertices is a pyramid over a quadrilateral, in which all pairs of vertices lie on a common face, or a triangular bipyramid, in which all pairs do except the two apices: a face that is not a triangle has exactly four vertices, and the polytope is the pyramid over it; if all faces are triangles, Euler's formula gives nine edges, the complete graph minus one edge. Suppose the two $\mathsf A$-rays $u_1,u_2$ are cofacial, and let $w_1,w_2$ be two $\mathsf C$-rays such that the four rays are pairwise cofacial. Then $u_1\cdot u_2=0$, $u_i\cdot w_j=1/\sqrt3$, $w_1\cdot w_2=1/3$, so the vectors $u_1+u_2$ and $\frac{\sqrt3}2(w_1+w_2)$ both have squared length $2$ and scalar product $2$; hence
\[
 u_1+u_2=\tfrac{\sqrt3}{2}(w_1+w_2).
\]
In a pyramid this holds for every pair of $\mathsf C$-rays, which forces two of them to coincide. In a bipyramid with cofacial $\mathsf A$-rays one can choose $w_1,w_2$ so that the four rays are the three equatorial vertices and one apex; these are linearly independent, a contradiction. Therefore the figure is a bipyramid and the $\mathsf A$-rays are its apices.
\end{proof}
This vertex cone exists: in $\R^4$ there are unit vectors $w_1,w_2,w_3$ with $w_i\cdot w_j=\frac13$ and $u_1,u_2$ with $u_i\cdot w_j=\frac1{\sqrt3}$ and $u_1\cdot u_2=\frac15$, and the cone generated by the five vectors has the link $B$ and the deficits $\frac\pi2$ at $u_1,u_2$ and $\frac{2\pi}3$ at $w_1,w_2,w_3$. So the exclusion of vertices with five edges, in Step~1 of the proof of \cref{thm:families}, cannot be replaced by a local argument.

\subsection{Two-faces}
\begin{lemma}\label{lem:twofaces}
Every two-face of $P$ is a rectangle or a triangle with angles $(\frac\pi4,\frac\pi4,\frac\pi2)$, $(\frac\pi3,\frac\pi3,\frac\pi3)$ or $(\alpha,\alpha,\gamma)$. In a triangle $(\alpha,\alpha,\gamma)$ the corner $\gamma$ is a $\mathsf{CC}$ corner, the side opposite to it is an $\mathsf A$-edge of length $2c/\sqrt3$ and the other two sides are $\mathsf C$-edges of equal length $c$.
\end{lemma}
\begin{proof}
By \eqref{eq:corners} and \cref{prop:five} all corner angles lie in $\{\frac\pi2,\frac\pi4,\frac\pi3,\alpha,\gamma\}$ and are at most $\pi/2$. The exterior angles of a convex polygon sum to $2\pi$, so a two-face has at most four corners, and four only if all are right angles. For a triangle, let it have $x$ corners $\alpha$ and $y$ corners $\gamma=\pi-2\alpha$. The number $\alpha/\pi$ is irrational, since otherwise $2\cos2\alpha=-\frac23$ would be an algebraic integer. Hence $x=2y$, which leaves $(\alpha,\alpha,\gamma)$ and the triangles with angles in $\{\frac\pi4,\frac\pi3,\frac\pi2\}$, namely $(\frac\pi4,\frac\pi4,\frac\pi2)$ and $(\frac\pi3,\frac\pi3,\frac\pi3)$. A corner $\gamma$ is a $\mathsf{CC}$ corner and a corner $\alpha$ an $\mathsf{AC}$ corner, which gives the labels of the sides; the lengths follow from $2\sin(\gamma/2)=2/\sqrt3$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:families}}{the classification}}
The number of two-faces containing an edge equals the degree of the corresponding vertex of the vertex figure at either endpoint. It is $3$ at a vertex with four edges, and at a vertex with five edges it is $3$ for the $\mathsf A$-rays and $4$ for the $\mathsf C$-rays.

\paragraph{Step 1: no vertex has five edges}
Suppose $v$ has five edges, with $\mathsf A$-neighbours $u,x$ and $\mathsf C$-neighbours $y,z,w$. Each $\mathsf C$-edge at $v$ lies in four two-faces, so $y,z,w$ have five edges as well. Every two $\mathsf C$-rays at $v$ are adjacent in the bipyramid and span a two-face with corner $\gamma$ at $v$; by \cref{lem:twofaces} it is a triangle $(\alpha,\alpha,\gamma)$, so $y,z,w$ are pairwise joined by $\mathsf A$-edges of length $2c/\sqrt3$, where $c$ is the common length of the $\mathsf C$-edges at $v$. An $\mathsf A$-ray and a $\mathsf C$-ray at $v$ span a two-face with corner $\alpha$ at $v$, again a triangle $(\alpha,\alpha,\gamma)$ whose $\mathsf A$-side is the edge from $v$; so $u$ and $x$ are joined to each of $y,z,w$ by $\mathsf C$-edges of length $c$, and $|vu|=|vx|=2c/\sqrt3$. Thus $u$ and $x$ have three $\mathsf C$-edges and therefore five edges. At $y$ the $\mathsf C$-rays point to $v,u,x$, and the $\mathsf{CC}$ corner between the rays to $u$ and $x$ shows that $u,x$ are joined by an $\mathsf A$-edge of length $2c/\sqrt3$.

So $\{v,u,x\}$ and $\{y,z,w\}$ are equilateral triangles of side $2c/\sqrt3$ in $\R^4$ with all nine cross distances equal to $c$. Subtracting the equations $|p-q|^2=c^2$ shows $(p-p')\cdot(q-q')=0$ for $p,p'$ in the first and $q,q'$ in the second triple: the two direction planes are orthogonal complements of each other. Each point of one triple is equidistant from the points of the other, so it projects to its circumcentre; it follows that both circumcentres lie in both affine planes, which meet in one point $o$. Then $c^2=|p-o|^2+|q-o|^2=2\cdot\frac13(2c/\sqrt3)^2=\frac89c^2$, a contradiction.

\paragraph{Step 2: a vertex of type $\mathsf b$ forces the right simplex}
Let $v$ be of type $\mathsf b$ with $\mathsf B$-neighbours $b_1,b_2,b_3$ and $\mathsf A$-neighbour $a$. The two-face spanned by the rays to $b_i,b_j$ has corner $\pi/3$ at $v$, so it is an equilateral triangle; its corners are $\mathsf{BB}$ corners, which occur only at type $\mathsf b$. Hence $v,b_1,b_2,b_3$ are of type $\mathsf b$ and pairwise joined by $\mathsf B$-edges of one length $\ell$. The two-face spanned by the rays from $v$ to $a$ and to $b_i$ has corner $\pi/4$ at $v$, so it is a triangle $(\frac\pi4,\frac\pi4,\frac\pi2)$ with vertices $v,a,b_i$. Its corner at $b_i$ is not a right angle, as type $\mathsf b$ has no right corners; so it is $\pi/4$, an $\mathsf{AB}$ corner, the side $b_ia$ is the $\mathsf A$-edge of $b_i$, and the right angle is at $a$. The same argument applies at $b_i$, which is of type $\mathsf b$ with $\mathsf B$-neighbours $v,b_j,b_k$, to the rays to $a$ and to $b_j$. Thus the $\mathsf A$-edges of $v,b_1,b_2,b_3$ all end at $a$, have length $\ell/\sqrt2$ and are pairwise orthogonal at $a$; the corners at $a$ are $\mathsf{AA}$ corners, so $a$ is of type $\mathsf a$ and has no further edge. All edges of the five vertices $a,v,b_1,b_2,b_3$ join two of them. The edge graph of a polytope is connected, so $P$ has no other vertex and $P=\conv\{a,v,b_1,b_2,b_3\}$ is similar to the right simplex.

\paragraph{Step 3: a vertex of type $\mathsf c$, in the absence of type $\mathsf b$, forces a prism}
Let $v$ be of type $\mathsf c$ with $\mathsf A$-neighbour $u$, $\mathsf C$-neighbours $w,x$ and $\mathsf B$-neighbour $t$. As in Step 1, the $\mathsf{CC}$ corner at $v$ gives an $\mathsf A$-edge $wx$ of length $2c/\sqrt3$ with $|vw|=|vx|=c$, and the two $\mathsf{AC}$ corners give $\mathsf C$-edges $uw$, $ux$ of length $c$ with $|vu|=2c/\sqrt3$. The vertices $v,u,w,x$ carry $\mathsf C$-edges and, by Step 1, have four edges; so they are of type $\mathsf c$, and their mutual distances are those of the tetrahedron $\frac{2c}{\sqrt3}T$; they span a nondegenerate tetrahedron $T'$ in a hyperplane with unit normal $\mathbf n$. At each of the four vertices the three edges other than the $\mathsf B$-edge lie in $T'$, and by \eqref{eq:corners} the $\mathsf B$-edge is orthogonal to them, hence parallel to $\mathbf n$. Consider the two-face spanned at $v$ by the $\mathsf B$-ray and the ray to a neighbour $p\in\{u,w,x\}$. Its corner at $v$ is a right angle; it is not a triangle $(\frac\pi4,\frac\pi4,\frac\pi2)$, since corners $\pi/4$ occur only at type $\mathsf b$; so it is a rectangle. Its side at $p$ orthogonal to $pv$ is the $\mathsf B$-edge of $p$, because the only right corners at $p$ involve its $\mathsf B$-edge. The same holds with $v$ replaced by $u$, $w$ or $x$. Hence the $\mathsf B$-edges at $v,u,w,x$ are equal as vectors, say $h\mathbf n$, and their endpoints $v',u',w',x'$ are pairwise joined by the opposite sides of the six rectangles. These endpoints carry $\mathsf B$-edges, so they are of type $\mathsf c$ and have no further edges. All edges of the eight vertices join two of them; by connectedness $P=T'\times[0,h]$, which is similar to $T\times[0,L]$ with $L=\sqrt3h/(2c)$.

\paragraph{Step 4: only type $\mathsf a$}
Then all corners are right angles and all two-faces are rectangles. Along an edge $vv'$ the three other edge directions at $v$ recur at $v'$, through the three rectangles containing the edge; by connectedness all edges are parallel to four fixed orthogonal lines. Each facet contains three of these directions at each of its vertices, so its normal is the fourth. $P$ is a bounded intersection of half-spaces with normals among $\pm e_1,\dots,\pm e_4$, that is, a box. \qed

\begin{remark}
In all three families the holonomy group of $(\partial P)_{\rm reg}$ is the full group $G_3$ of order $24$. Indeed some facet $F$ contains two $\mathsf A$-edges with orthogonal directions and with the deficit $\frac\pi2$: any two adjacent edges of a facet of a box, the edges $[0,e_1]$ and $[0,e_2]$ of the facet $\{x_4=0\}$ of the simplex, the two edges of length one of the facet $T\times\{0\}$ of a prism. By \cref{lem:meridian} the small loops around these edges that are based in $F$ have as holonomies quarter-turns of $V_F$ about two orthogonal axes of the triad, and two such quarter-turns generate the rotation group of the cube. The order was also verified numerically for members of the families, together with the incompatibility of a list of control polytopes (\cref{app:comp}). The source edition mentions, as an alternative check of the possible vertex links, the classification of singular vertices of nonnegatively curved integral polyhedral three-manifolds in \cite{Sha}; that paper was not examined for the present edition.
\end{remark}

\section{Volume selection}\label{sec:selection}
For a convex body $K\subset\R^4$ let $\eta(K)=|K|/\HH^3(\partial K)^{4/3}$, a similarity invariant. A similarity class contains a member of $\cK_{A,v_0}$ exactly when $\eta\ge v_0/A^{4/3}$.
\begin{proposition}[Volume ratios]\label{prop:ratios}
On the three families,
\[
 \sup_{\rm boxes}\eta=\frac1{16},\qquad
 \sup_{L>0}\eta\big(T\times[0,L]\big)=\frac{(3/2)^{1/3}}{16\sqrt2}=0.0505\ldots,\qquad
 \eta(\text{right simplex})=\frac1{24}.
\]
The first supremum is attained exactly by the regular four-cubes and the second exactly at $L=1/(2\sqrt2)$. Consequently $\eta(P)\le1/16$ for every compatible polytope, with equality only for the regular four-cube.
\end{proposition}
\begin{proof}
For a box with sides $l_i$ and volume $V$, the inequality of arithmetic and geometric means gives $\HH^3(\partial P)=2V\sum_il_i^{-1}\ge8V^{3/4}$ with equality only for equal sides. The right simplex has four facets of volume $\frac16$ and one of volume $\frac13$, and volume $\frac1{24}$. For the prism, $\eta=R(L)=\frac{L}{12}\big(\frac16+\sqrt2L\big)^{-4/3}$, whose logarithmic derivative $\frac1L-\frac{4\sqrt2}{3}\big(\frac16+\sqrt2L\big)^{-1}$ is positive for $L<1/(2\sqrt2)$ and negative beyond. The last assertion follows from \cref{thm:families}.
\end{proof}
Thus for $(3/2)^{1/3}/(16\sqrt2)<v_0/A^{4/3}<1/16$ the compatible members of $\cK_{A,v_0}$ are boxes; for $v_0/A^{4/3}=1/16$ only the regular four-cube of side $(A/8)^{1/3}$ remains; and for $v_0/A^{4/3}>1/16$ there is none. At or below the first threshold prisms are admitted as well, and for $v_0/A^{4/3}\le1/24$ also the right simplex. So compatibility singles out one shape only at the value $1/16$.

\clearpage
\part{Faceting}\label{part:faceting}
In this part the surface is allowed to change. We determine when smooth convex surfaces of fixed area, with volume bounded below, can shed the geometric cost in a Hausdorff limit, that is, when $\Fbar_d(K)=0$ in the sense of \eqref{eq:Fbar}. The answer is complete: for convex bodies in $\R^3$ it is \cref{thm:facet2}, for polytopes in $\R^4$ it is \cref{thm:facet3}, and for arbitrary convex bodies in $\R^4$ it is \cref{thm:closure}, which contains the preceding theorem but needs a longer argument. No particles are involved.

\section{Rounding a compatible polytope}\label{sec:smoothing}
Let $n=d+1\in\{3,4\}$ and let $P\subset\R^n$ be a convex polytope with nonempty interior, with facets $F_1,\dots,F_m$ and outer unit normals $n_1,\dots,n_m$. Write
\[
 \ell_k(x)=n_k\cdot x-h_k,\qquad P=\{x:\ell_k(x)\le0\ \text{for all }k\},\qquad f=\max_k\ell_k .
\]
The function $f$ is convex and $1$-Lipschitz, and $P=\{f\le0\}$. Fix a point $x_{\rm in}$ and a number $r_{\rm in}>0$ with $\ell_k(x_{\rm in})\le-r_{\rm in}$ for all $k$, and let $D_P=\diam P$. Let $\Sigma_i$ be the union of the faces of $P$ of dimension at most $i$. Fix a radial function $\chi\in C_c^\infty(\R^n)$, $\chi\ge0$, positive exactly on the open unit ball, with $\int\chi=1$, and put $\chi_\rho(y)=\rho^{-n}\chi(y/\rho)$,
\[
 f_\rho=f*\chi_\rho,\qquad P_\rho=\{f_\rho\le0\},\qquad M_\rho=\{f_\rho=0\}.
\]
For $x\in\R^n$ let $I_\rho(x)$ be the set of indices $k$ such that $\ell_k(y)=f(y)$ for some $y$ in the closed ball $\overline B_\rho(x)$. The sets $\{x:k\in I_\rho(x)\}$ are closed, so $I_\rho(x')\subset I_\rho(x)$ for $x'$ near $x$. Finally let
\[
 \Psi(t)=\int_{\R^n}|t-y_1|\,\chi(y)\,\dd y .
\]
This function is smooth, even and convex, with $\Psi''=2\bar\chi$ for the marginal $\bar\chi$ of $\chi$; it satisfies $\Psi(t)=|t|$ for $|t|\ge1$, $|\Psi'|<1$ on $(-1,1)$ and $\Psi\ge\Psi(0)=:m_1>0$.
For unit vectors $a\ne-b$ let $R(a\to b)\in\SO(n)$ be the rotation that is the identity on $\{a,b\}^\perp$ and takes $a$ to $b$. If $a,b,c$ lie on an open half of a great circle, in any order, then $R(b\to c)R(a\to b)=R(a\to c)$, because the three rotations turn the plane of the circle by the oriented angles between the points and fix its orthogonal complement. In this notation the unfolding of \cref{sec:poly} is $u_{F'F}=R(n_F\to n_{F'})$.

\begin{lemma}[The mollified polytope]\label{lem:mollify}
Let $0<\rho\le r_{\rm in}/2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f_\rho$ is smooth and convex, $f\le f_\rho\le f+\rho$, and $\nabla f_\rho(x)=\sum_kw_k(x)n_k$ with $w_k\ge0$, $\sum_kw_k=1$ and $w_k(x)=0$ for $k\notin I_\rho(x)$. For $j\ge2$, $|D^jf_\rho|\le C_j\rho^{1-j}$ with $C_j$ depending only on $\chi$.
\item $P_\rho$ is a convex body with $\{f\le-\rho\}\subset P_\rho\subset P$, and $|\nabla f_\rho|\ge c_P:=r_{\rm in}/(2D_P)$ on $M_\rho$. Hence $M_\rho=\partial P_\rho$ is a smooth compact hypersurface with outer unit normal $\nu=\nabla f_\rho/|\nabla f_\rho|$.
\item If $I_\rho(x)=\{i\}$, then $f_\rho=\ell_i$ near $x$. If $I_\rho(x)=\{i,j\}$ with $i\ne j$, then near $x$, with $a=|n_i-n_j|$,
\begin{equation}\label{eq:twoplanes}
 f_\rho=\tfrac12(\ell_i+\ell_j)+\frac{a\rho}{2}\,\Psi\Big(\frac{\ell_i-\ell_j}{a\rho}\Big).
\end{equation}
The right-hand side equals $\max(\ell_i,\ell_j)*\chi_\rho$ on all of $\R^n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $f_\rho$ is an average of translates of $f$, hence convex. As $\chi_\rho$ is even with unit mass, Jensen's inequality gives $f_\rho\ge f$, and the Lipschitz bound gives $f_\rho\le f+\rho$. The open sets $\Omega_k=\{\ell_k>\ell_l\text{ for all }l\ne k\}$ are disjoint and cover $\R^n$ up to finitely many hyperplanes, because distinct facets have distinct normals; and $\nabla f=n_k$ on $\Omega_k$. Thus $\nabla f_\rho=(\nabla f)*\chi_\rho=\sum_kw_kn_k$ with $w_k(x)=\int_{x-\Omega_k}\chi_\rho$, and $w_k(x)>0$ only if $\Omega_k$ meets $B_\rho(x)$. Finally $D^jf_\rho=(\nabla f)*D^{j-1}\chi_\rho$ and $\|D^{j-1}\chi_\rho\|_{L^1}=\rho^{1-j}\|D^{j-1}\chi\|_{L^1}$.

(b) The inclusions follow from (a), and $f_\rho(x_{\rm in})\le-r_{\rm in}+\rho<0$. For $x\in M_\rho$ convexity gives $f_\rho(x_{\rm in})\ge\nabla f_\rho(x)\cdot(x_{\rm in}-x)$, so $\nabla f_\rho(x)\cdot(x-x_{\rm in})\ge r_{\rm in}/2$ while $|x-x_{\rm in}|\le D_P$.

(c) Let $x'$ be near $x$. If $I_\rho(x)=\{i\}$, then $f=\ell_i$ on $\overline B_\rho(x')$ and $f_\rho(x')=\ell_i(x')$ since $\int y\chi_\rho=0$. If $I_\rho(x)=\{i,j\}$, then $f=\max(\ell_i,\ell_j)=\frac12(\ell_i+\ell_j)+\frac12|\ell_i-\ell_j|$ on $\overline B_\rho(x')$, and with $\hat e=(n_i-n_j)/a$
\[
 \int|(\ell_i-\ell_j)(x'-y)|\chi_\rho(y)\,\dd y=a\rho\int\Big|\frac{(\ell_i-\ell_j)(x')}{a\rho}-z\cdot\hat e\Big|\chi(z)\,\dd z=a\rho\,\Psi\Big(\frac{(\ell_i-\ell_j)(x')}{a\rho}\Big).\qedhere
\]
\end{proof}

\begin{lemma}[Locality]\label{lem:locality}
There are $C_0\ge1$ and $\rho_0\in(0,r_{\rm in}/2]$, depending only on $P$, such that for $0<\rho\le\rho_0$ and every $x\in P$ with $f_\rho(x)\ge0$ the face $F_{[x]}=\bigcap_{k\in I_\rho(x)}F_k$ is nonempty and $\dist(x,F_{[x]})\le C_0\rho$. In particular:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $I_\rho(x)$ has at least two elements, then $\dist(x,\Sigma_{n-2})\le C_0\rho$;
\item if $\dist(x,\Sigma_{n-3})>C_0\rho$, then either $I_\rho(x)=\{i\}$, or $I_\rho(x)=\{i,j\}$ and $F_i\cap F_j$ is a ridge.
\end{enumerate}
\end{lemma}
\begin{proof}
For a nonempty set $I$ of indices the affine function $s_I=-\sum_{k\in I}\ell_k$ is nonnegative on $P$ and vanishes there exactly on $F_I=\bigcap_{k\in I}F_k$. Let $m_I>0$ be its minimum over the vertices of $P$ outside $F_I$. Write $x\in P$ as a convex combination $\sum_v\lambda_vv$ of vertices and let $\lambda^c$ be the total weight of the vertices outside $F_I$. Then $s_I(x)\ge m_I\lambda^c$. If $F_I=\emptyset$ this says $s_I\ge m_I$ on $P$. Otherwise, moving the weight $\lambda^c$ to one vertex of $F_I$ produces a point of $F_I$ at distance at most $\lambda^cD_P\le D_Ps_I(x)/m_I$ from $x$.

Now let $x\in P$, $f_\rho(x)\ge0$ and $k\in I_\rho(x)$. There is $y\in\overline B_\rho(x)$ with $\ell_k(y)=f(y)\ge f(x)-\rho\ge f_\rho(x)-2\rho\ge-2\rho$, hence $\ell_k(x)\ge-3\rho$ and $s_{I_\rho(x)}(x)\le3m\rho$. The first assertion follows with $3m\rho_0<\min_Im_I$ and $C_0=\max\{1,3mD_P/\min_Im_I\}$. Two distinct facets meet in a face of dimension at most $n-2$, and three distinct facets in a face of dimension at most $n-3$, because a ridge lies in exactly two facets. This gives (a) and (b); note that $I_\rho(x)\ne\emptyset$.
\end{proof}

\begin{lemma}[The flat part]\label{lem:cylinder}
Let $0<\rho\le\rho_0$ and $O_\rho=\{x\in M_\rho:\dist(x,\Sigma_{n-3})>C_0\rho\}$, an open subset of $M_\rho$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Near a point $x\in O_\rho$ with $I_\rho(x)=\{i\}$, $M_\rho$ is a piece of the hyperplane of $F_i$. Near a point with $I_\rho(x)=\{i,j\}$, $M_\rho$ is a piece of a cylinder $\Gamma\times L_{ij}$, where $L_{ij}=\{n_i,n_j\}^\perp$ and $\Gamma$ is a smooth convex curve in a plane parallel to $\spn(n_i,n_j)$; there $\nu$ takes values in the shorter great arc from $n_i$ to $n_j$, and the Levi-Civita parallel transport of $M_\rho$ along a curve in this piece from $x'$ to $x''$ is the restriction of $R(\nu(x')\to\nu(x''))$. In particular the metric of $M_\rho$ is flat on $O_\rho$.
\item If $P$ is compatible with facet classes $(c_F)$ as in \cref{lem:facetclasses}, then
\[
 U^0_\rho(x)=R(n_k\to\nu(x))\,c_{F_k},\qquad k\in I_\rho(x),
\]
is a well-defined smooth parallel orientation field on $O_\rho$. Thus $U^0_\rho\in\cA_d(O_\rho)$ and $J_{U^0_\rho}=\emptyset$.
\end{enumerate}
\end{lemma}
Here $T_xM_\rho=\nu(x)^\perp$ is oriented like the spaces $V_F$: a positive basis followed by the outer normal is positive in $\R^n$. The rotation $R(n_k\to\nu(x))$ maps $V_{F_k}$ onto $T_xM_\rho$ and preserves these orientations.
\begin{proof}
(a) By \cref{lem:locality}(b) and \cref{lem:mollify}(c) only the two cases occur, and in the second $f_\rho$ is given near $x$ by \eqref{eq:twoplanes}. It depends only on $\ell_i,\ell_j$, so $M_\rho$ is invariant near $x$ under translations in $L_{ij}$, and $\nabla f_\rho=\frac12(1+\Psi')n_i+\frac12(1-\Psi')n_j$ is a convex combination of $n_i$ and $n_j$. Let $\gamma$ be a curve in the piece starting at $x'$ and $w_0\in T_{x'}M_\rho$. Write $w_0=l+a\tau_0$ with $l\in L_{ij}$ and $\tau_0$ the unit vector of $\spn(n_i,n_j)$ orthogonal to $\nu(x')$. Then $w(t)=R(\nu(x')\to\nu(\gamma(t)))w_0=l+a\tau(t)$, where $\tau(t)$ is a unit vector of $\spn(n_i,n_j)$ orthogonal to $\nu(\gamma(t))$. Its derivative is orthogonal to $\tau(t)$ in that plane, hence parallel to $\nu(\gamma(t))$. So $w'$ is normal to $M_\rho$, which means that $w$ is parallel.

(b) If $I_\rho(x)=\{i,j\}$, then $F_i\cap F_j$ is a ridge, $\nu(x)$ lies on the arc from $n_i$ to $n_j$, and
\[
 R(n_i\to\nu(x))\,c_{F_i}=R(n_j\to\nu(x))R(n_i\to n_j)\,c_{F_i}=R(n_j\to\nu(x))\,u_{F_jF_i}c_{F_i}=R(n_j\to\nu(x))\,c_{F_j}.
\]
So the definition does not depend on $k$. For $x'$ near $x$ we have $I_\rho(x')\subset I_\rho(x)$, hence $U^0_\rho(x')=R(n_i\to\nu(x'))c_{F_i}$ with a fixed $i$, which is smooth in $x'$. By (a) parallel transport from $x'$ to $x''$ in the piece takes $U^0_\rho(x')$ to $R(\nu(x')\to\nu(x''))R(n_i\to\nu(x'))c_{F_i}=U^0_\rho(x'')$; where $I_\rho=\{i\}$ the field is the constant $c_{F_i}$ on a flat piece. A smooth field that is invariant under parallel transport has $\nabla T_d(U^0_\rho)=0$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=.86\linewidth]{figures/rounding.pdf}
\caption{Section of the rounded polytope $P_\rho$ transverse to a ridge. Away from the faces of dimension at most $n-3$ the surface $M_\rho$ consists of flat pieces and of developable strips, which have the width $2\rho$ in the direction of $n_i-n_j$, and the facet classes of a compatible polytope extend across the strips as a parallel field (\cref{lem:cylinder}).}
\label{fig:rounding}
\end{figure}
\begin{lemma}[Uniform geometry at scale $\rho$]\label{lem:scale}
There are $l_0\in(0,1]$ and $C_1$, depending only on $P$ and $\chi$, with the following property. For $0<\rho\le\rho_0$ and $x_0\in M_\rho$ there are an open set $Q(x_0)\subset M_\rho$ and a closed set $\hat Q(x_0)\subset Q(x_0)$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M_\rho\cap B(x_0,l_0\rho/4)$ lies in the interior of $\hat Q(x_0)$ relative to $M_\rho$, and $\HH^{d-1}(\partial\hat Q(x_0))\le C_1\rho^{d-1}$;
\item there is $U\in\cA_d(Q(x_0))$ with $J_\omega(U;Q(x_0))\le C_1\rho^{d-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\phi(y)=\rho^{-1}f_\rho(x_0+\rho y)$. By \cref{lem:mollify}, $|\nabla \phi(0)|\ge c_P$, $|\nabla \phi|\le1$ and $|D^j\phi|\le C_j$ for $j=2,3$. Use coordinates $y=(z,t)\in\R^d\times\R$ with $\nabla \phi(0)=|\nabla \phi(0)|\partial_t$ and put $r_2=c_P/(4C_2)$, $r_1=r_2/2$. On $B(0,r_2)$, $\partial_t\phi\ge\frac34c_P$ and $|\partial_z\phi|\le\frac14c_P$. For $|z|<r_1$ the function $t\mapsto \phi(z,t)$ is therefore increasing on $(-r_1,r_1)$, with $|\phi(z,0)|<\frac14c_Pr_1$ and $|\phi(z,\pm r_1/2)-\phi(z,0)|\ge\frac38c_Pr_1$. Hence $\{\phi=0\}\cap\{|z|<r_1,|t|<r_1\}$ is the graph of a function $u$ with $|u|<r_1/2$; by the implicit function theorem $u$ is smooth, $|\nabla u|=|\partial_z\phi|/\partial_t\phi\le\frac13$, and $D^2u$, $D^3u$ are bounded in terms of $c_P,C_2,C_3$. In the coordinates $z$ the metric of the rescaled surface is $\delta_{ab}+\partial_au\,\partial_bu$, between $\delta$ and $\frac{10}9\delta$. The Gram--Schmidt frame of $\partial_1,\dots,\partial_d$ has connection form and curvature bounded by a constant $K_1=K_1(c_P,C_2,C_3)$. Let $l_0=\min\{1,r_1/\sqrt d,(dK_1)^{-1/2}\}$. The cube $\{|z|_\infty<l_0/2\}$ satisfies the hypotheses of \cref{lem:dyadic}, which gives an admissible field on its graph with $J_\omega\le Cl_0^{d-1}\sum_k2^k\omega(\min\{\pi,CK_14^{-k}\})<\infty$. Let $Q(x_0)$ and $\hat Q(x_0)$ be the images in $M_\rho$ of the graphs over $\{|z|_\infty<l_0/2\}$ and $\{|z|_\infty\le l_0/4\}$. Scaling back by \eqref{eq:scaling} gives (ii) and the bound in (i). A point of the rescaled surface with $|y|<l_0/4$ lies in the cylinder, hence on the graph, over a point with $|z|_\infty<l_0/4$; this is the first part of (i).
\end{proof}

\begin{lemma}[Area and volume]\label{lem:areavol}
There are $c_P'>0$, $C_P'$ and $\rho_1\in(0,\rho_0]$ such that for $0<\rho\le\rho_1$
\[
 |P|-C_P'\rho^2\le|P_\rho|\le|P|,\qquad
 \Big(1-\frac{\rho}{r_{\rm in}}\Big)^{d}\HH^d(\partial P)\le\HH^d(M_\rho)\le\HH^d(\partial P)-c_P'\rho .
\]
\end{lemma}
\begin{proof}
We use that surface area is monotone on nested convex bodies: if $K'\subset K$, the nearest point map onto $K'$ is $1$-Lipschitz and maps $\partial K$ onto $\partial K'$, so $\HH^{n-1}(\partial K')\le\HH^{n-1}(\partial K)$.

\emph{Lower bounds.} $P_\rho$ contains $\{f\le-\rho\}$, which contains $x_{\rm in}+(1-\rho/r_{\rm in})(P-x_{\rm in})$; this gives the lower area bound. If $x\in P\setminus P_\rho$, then $f(x)\le0<f_\rho(x)$, so $I_\rho(x)$ has at least two elements by \cref{lem:mollify}(c), and $\dist(x,\Sigma_{n-2})\le C_0\rho$ by \cref{lem:locality}. The $C_0\rho$-neighbourhood of the $(n-2)$-dimensional polyhedral set $\Sigma_{n-2}$ has volume at most $C\rho^2$.

\emph{Upper area bound.} Fix a ridge $F_i\cap F_j$, let $a=|n_i-n_j|$, $e=(n_i+n_j)/|n_i+n_j|$ and $\cos(\vartheta/2)=n_i\cdot e\in(0,1)$. Since $f\ge\max(\ell_i,\ell_j)$ and $\Psi\ge m_1$, \cref{lem:mollify}(c) gives $f_\rho\ge\frac12(\ell_i+\ell_j)+\frac12am_1\rho$ everywhere. Hence $P_\rho\subset P'=P\cap H$ with the half-space $H=\{\ell_i+\ell_j\le-am_1\rho\}$, whose outer normal is $e$, and $\HH^d(M_\rho)\le\HH^d(\partial P')$. Now $\partial P'\subset(\partial P\cap\interior H)\cup(P\cap\partial H)$. Every $y\in P\cap\partial H$ is the orthogonal projection to $\partial H$ of the point where the ray $y+te$, $t\ge0$, leaves $P$, which lies in $\partial P\setminus\interior H$. The projection multiplies the $d$-measure of a piece of $F_k$ by $|n_k\cdot e|\le1$, and by $\cos(\vartheta/2)$ for $k=i$. Therefore
\[
 \HH^d(\partial P')\le\HH^d(\partial P)-\big(1-\cos(\vartheta/2)\big)\,\HH^d(F_i\setminus\interior H).
\]
Finally $F_i\setminus\interior H=\{x\in F_i:\ell_j(x)\ge-am_1\rho\}$. If $w\in V_{F_i}$ is the unit vector orthogonal to the ridge pointing into $F_i$ and $B$ is a small $(d-1)$-ball in the relative interior of the ridge, then $B+[0,t_0]w\subset F_i$ for some $t_0>0$ and $\ell_j(x+tw)=t\,n_j\cdot w\ge-t$. So $F_i\setminus\interior H\supset B+[0,am_1\rho]w$ for small $\rho$, a set of measure $am_1\rho\,\HH^{d-1}(B)$.
\end{proof}

\begin{proposition}[Recovery]\label{prop:recovery}
Let $d\in\{2,3\}$ and let $P\in\cK_{A,v_0}$ be a compatible polytope in $\R^{d+1}$. There are $\rho_2>0$ and $C_P$ such that for $0<\rho\le\rho_2$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\FF_d(M_\rho)\le C_P\rho$;
\item with $\lambda_\rho=(A/\HH^d(M_\rho))^{1/d}$ the body $K_\rho=x_{\rm in}+\lambda_\rho(P_\rho-x_{\rm in})$ belongs to $\cK^\infty_{A,v_0}$, $K_\rho\to P$ in the Hausdorff distance as $\rho\to0$, and $\FF_d(\partial K_\rho)\le C_P\rho$.
\end{enumerate}
Consequently $\Fbar_d(P)=0$.
\end{proposition}
\begin{proof}
(a) The set $Z_\rho=M_\rho\setminus O_\rho$ is compact. Choose a maximal family $x_1,\dots,x_N\in Z_\rho$ with mutual distances at least $l_0\rho/4$. The balls $B(x_i,l_0\rho/4)$ cover $Z_\rho$, and the balls $B(x_i,l_0\rho/8)$ are disjoint and lie in the $(C_0+1)\rho$-neighbourhood of $\Sigma_{n-3}$, whose volume is at most $C\rho^3$. Hence $N\le C\rho^{3-n}=C\rho^{2-d}$. Let $Q_i=Q(x_i)$, $\hat Q_i=\hat Q(x_i)$ and $U_i$ be given by \cref{lem:scale}, and let $U_0=U^0_\rho$ on $O_0=O_\rho$ (\cref{lem:cylinder}). Apply \cref{lem:glue} on $M_\rho$ with
\[
 E_i=\hat Q_i\setminus\bigcup_{i'<i}\hat Q_{i'}\quad(1\le i\le N),\qquad E_0=M_\rho\setminus\bigcup_{i\ge1}\hat Q_i .
\]
The closure of $E_i$ lies in $\hat Q_i\subset Q_i$. The closure of $E_0$ avoids the interiors of the $\hat Q_i$, which cover $Z_\rho$ by \cref{lem:scale}(i); so it lies in $O_\rho$. All boundaries lie in $\bigcup_i\partial\hat Q_i$, of measure at most $NC_1\rho^{d-1}$. Therefore the glued field $U_\rho\in\cA_d(M_\rho)$ satisfies
\[
 J_\omega(U_\rho;M_\rho)\le0+NC_1\rho^{d-1}+\pi NC_1\rho^{d-1}\le C_P\rho .
\]
(b) By \cref{lem:areavol}, $1+c\rho\le\lambda_\rho^d\le(1-\rho/r_{\rm in})^{-d}$, so $\lambda_\rho\to1$ and $K_\rho\to P$. The boundary of $K_\rho$ is smooth and has area $\lambda_\rho^d\HH^d(M_\rho)=A$. Its volume is
\[
 \lambda_\rho^{d+1}|P_\rho|\ge\Big(1+\frac{c_P'\rho}{A}\Big)^{\frac{d+1}{d}}\big(|P|-C_P'\rho^2\big)\ge|P|\ge v_0
\]
for small $\rho$; this holds also when $|P|=v_0$. Finally $\FF_d(\partial K_\rho)=\lambda_\rho^{d-1}\FF_d(M_\rho)$ by \eqref{eq:scaling}.
\end{proof}
The rounding removes volume of order $\rho^2$ near the ridges and shortens the surface by an amount of order $\rho$. The gain in area is what allows the similarity that restores the area to respect the volume floor, even when the floor is attained. The cost of the rounded surface is carried entirely by the neighbourhood of the faces of codimension two of the boundary: by \cref{lem:cylinder} the rounded ridges are developable and carry a parallel field.

\section{Converging convex hypersurfaces}\label{sec:converging}
For a convex body $K\subset\R^n$ and $x\in\partial K$ let $N(K,x)$ be the cone of outer normals at $x$. For a unit vector $e$ let $\pi_e$ be the orthogonal projection onto $e^\perp$ and, for $z\in\pi_e(K)$,
\[
 g_K(z)=\max\{t:z+te\in K\},\qquad\psi_K(z)=z+g_K(z)e\in\partial K .
\]
The function $g_K$ is concave. Hausdorff convergence is denoted by $K_j\to K$; we use that a compact subset of the interior of $K$ lies in $K_j$ for large $j$ \cite[Sect.~1.8]{Sch}.
\begin{lemma}[Normals]\label{lem:normals}
Let $K_j\to K$ be convex bodies, $x_j\in\partial K_j$ with $x_j\to x$, and $n_j\in N(K_j,x_j)$ unit vectors with $n_j\to n$. Then $x\in\partial K$ and $n\in N(K,x)$.
\end{lemma}
\begin{proof}
$x\in K$ because $\dist(x_j,K)\to0$. Every $y\in K$ is a limit of points $y_j\in K_j$, and $n_j\cdot(y_j-x_j)\le0$; hence $n\cdot(y-x)\le0$ for all $y\in K$.
\end{proof}
\begin{lemma}[Graph charts]\label{lem:charts}
Let $K_j\to K$ be convex bodies in $\R^n$, the $K_j$ with $C^\infty$ boundary and outer unit normal $\nu_j$. Let $e$ be a unit vector, $\overline D_1\subset e^\perp$ a closed ball in the interior of $\pi_e(K)$ and $D$ the concentric open ball of half the radius. Then
\[
 \kappa_0:=\min\{n\cdot e:\ n\in N(K,\psi_K(z)),\ |n|=1,\ z\in\overline D_1\}>0 .
\]
Write $g_j=g_{K_j}$, $\psi_j=\psi_{K_j}$. Then for all large $j$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g_j$ is defined, concave and smooth on the interior of $\overline D_1$, $|\nabla g_j|\le2/\kappa_0$ there, and $g_j\to g_K$ uniformly on $\overline D_1$;
\item $\psi_j$ maps $D$ diffeomorphically onto an open subset of $\partial K_j$, and the Hessians satisfy $\int_D|D^2g_j|\,\dd z\le(2/\kappa_0)\,\HH^{n-2}(\partial D)$;
\item for every closed set $D'\subset\overline D$, $\ \sup_{z\in D'}\dist\big(\nu_j(\psi_j(z)),N_{D'}\big)\to0$, where $N_{D'}$ is the set of unit vectors in $\bigcup_{z\in D'}N(K,\psi_K(z))$;
\item for every compact $Z\subset\psi_K(D)$ there is $\delta>0$ with $\partial K_j\cap B_\delta(Z)\subset\psi_j(D)$ for large $j$; and $\liminf_j\HH^{n-1}(\partial K_j\cap W)>0$ for every open $W\subset\R^n$ meeting $\psi_K(D)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $g^-_K(z)=\min\{t:z+te\in K\}$. On the interior of $\pi_e(K)$ the concave function $g_K-g_K^-$ is positive, since $K$ has interior points, and the points $z+te$ with $g_K^-(z)<t<g_K(z)$ are interior to $K$. So a unit normal $n$ of $K$ at $\psi_K(z)$, $z\in\overline D_1$, has $n\cdot e>0$; as the set of these pairs $(z,n)$ is compact, by \cref{lem:normals} and the continuity of $g_K$, $\kappa_0$ is positive. For small $\eps>0$ the compact set $\{z+(g_K(z)-\eps)e:z\in\overline D_1\}$ is interior to $K$, hence contained in $K_j$ for large $j$; so $g_j\ge g_K-\eps$ on $\overline D_1$. If $g_j(z_j)\ge g_K(z_j)+\eps$ along a subsequence with $z_j\to z$, the points $\psi_j(z_j)$ accumulate at a point $z+te\in K$ with $t\ge g_K(z)+\eps$, which is impossible. Thus $g_j\to g_K$ uniformly on $\overline D_1$, and similarly $g_j^-\to g_K^-$.

(c) holds for closed $D'\subset\overline D_1$: if $z_j\in D'$ and $\dist(\nu_j(\psi_j(z_j)),N_{D'})\ge\eps$ along a subsequence, pass to limits $z_j\to z\in D'$, $\psi_j(z_j)\to\psi_K(z)$, $\nu_j\to n$; by \cref{lem:normals}, $n\in N_{D'}$, a contradiction. In particular $\nu_j\cdot e\ge\kappa_0/2$ on $\psi_j(\overline D_1)$ for large $j$. By the implicit function theorem $\partial K_j$ is, near each point $\psi_j(z)$ with $z$ interior to $\overline D_1$, the graph over $e^\perp$ of a smooth function, which coincides with $g_j$. From $\nu_j=(-\nabla g_j,1)/(1+|\nabla g_j|^2)^{1/2}$ in the splitting $e^\perp\oplus\R e$ we get $|\nabla g_j|\le1/(\nu_j\cdot e)$. This proves (a), and the first part of (b). Since $D^2g_j$ is negative semidefinite, $|D^2g_j|\le-\Delta g_j$ for the Hilbert--Schmidt norm, and $\int_D(-\Delta g_j)=-\int_{\partial D}\partial_ng_j\le(2/\kappa_0)\HH^{n-2}(\partial D)$.

(d) Suppose $x_j\in\partial K_j\setminus\psi_j(D)$ and $\dist(x_j,Z)\to0$. Along a subsequence $x_j\to\psi_K(z)$ with $z\in D$, so $z_j=\pi_e(x_j)\in D$ for large $j$. A boundary point of $K_j$ over $z_j$ other than $\psi_j(z_j)$ is $z_j+g_j^-(z_j)e$. But $g_j^-(z_j)\to g_K^-(z)<g_K(z)$, a contradiction. For the last assertion choose a small ball $D''\subset D$ with $\psi_K(\overline{D''})\subset W$; then $\psi_j(D'')\subset W$ for large $j$ and $\HH^{n-1}(\psi_j(D''))\ge\LL^{n-1}(D'')$.
\end{proof}
\begin{lemma}[Gauss frames]\label{lem:gaussframe}
Let $C\subset\Sph^{n-1}$ be an oriented great circle, $n_0\in C$, and $\mathcal N_C=\{n\in\Sph^{n-1}:\dist(n,C)<\pi/2\}$. For $n\in\mathcal N_C$ let $p(n)\in C$ be the nearest point of $C$ and
\[
 \Gamma_C(n)=R\big(p(n)\to n\big)\,R_C\big(n_0\to p(n)\big)\in\SO(n),
\]
where $R_C(n_0\to p)$ is the rotation in the plane of $C$, by the oriented angle from $n_0$ to $p$, which fixes the orthogonal complement of that plane.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Gamma_C$ is smooth, $\Gamma_C(n)n_0=n$, and $\Gamma_C(n)=R_C(n_0\to n)$ for $n\in C$; in particular $\Gamma_C(n_0)=I$.
\item For $n\in C$ and $w\in T_n\Sph^{n-1}$, $\ D\Gamma_C(n)[w]\,\Gamma_C(n)^{-1}=w\,n^{\top}-n\,w^{\top}$.
\item Let $M\subset\R^n$ be a smooth oriented hypersurface with Gauss map $\nu\colon M\to\mathcal N_C$ and $\mathsf b=(\mathsf b_1,\dots,\mathsf b_{n-1})$ a positive orthonormal basis of $n_0^\perp$. Then $e_a=\Gamma_C(\nu)\mathsf b_a$ is a smooth positive orthonormal frame of $TM$, and its connection form is $A(w)=\mathfrak a_{\nu}(D\nu\,w)$, where $\mathfrak a_n(v)$ is the compression of $\Gamma_C(n)^{-1}D\Gamma_C(n)[v]$ to $n_0^\perp$. Moreover $\mathfrak a_n=0$ for $n\in C$, so that on every compact subset of $\mathcal N_C$
\[
 |A(w)|\le C_\Gamma\,\dist(\nu,C)\,|D\nu\,w| .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is clear from the definitions; $p$ and $R(p\to n)$ are smooth on $\mathcal N_C$. (b) Let $n\in C$ and $n_s=n+sw+O(s^2)$ on the sphere. Split $w=w_\parallel+w_\perp$ into the parts tangent and orthogonal to the plane of $C$. Then $p(n_s)=n+sw_\parallel+O(s^2)$, so $n_s-p(n_s)=sw_\perp+O(s^2)$. From $R(a\to b)=I+(ba^{\top}-ab^{\top})+O(|b-a|^2)$ we get $\frac{\dd}{\dd s}R(p(n_s)\to n_s)|_{s=0}=w_\perp n^{\top}-nw_\perp^{\top}$, and $\frac{\dd}{\dd s}R_C(n_0\to p(n_s))|_{s=0}=(w_\parallel n^{\top}-nw_\parallel^{\top})R_C(n_0\to n)$. Adding the two contributions gives (b). (c) The frame is orthonormal and positive because $\Gamma_C(\nu)\in\SO(n)$ maps $n_0$ to $\nu$. The Levi-Civita derivative is the tangential part of the ambient one, so
\[
 A^b{}_a(w)=\langle e_b,D_w(\Gamma_C(\nu)\mathsf b_a)\rangle=\big\langle\mathsf b_b,\Gamma_C(\nu)^{-1}D\Gamma_C(\nu)[D\nu\,w]\,\mathsf b_a\big\rangle .
\]
For $n\in C$, (b) gives $\langle\Gamma\mathsf b_b,(vn^{\top}-nv^{\top})\Gamma\mathsf b_a\rangle=0$, since $\Gamma\mathsf b_a$ and $\Gamma\mathsf b_b$ are orthogonal to $n$. The estimate follows because $n\mapsto\mathfrak a_n$ is smooth and vanishes on $C$.
\end{proof}
On a surface whose normals stay close to a great circle, the frame $\Gamma_C(\nu)\mathsf b$ is therefore almost parallel, however sharply the surface bends along the circle. This is what allows a frame class to be followed across a rounded ridge.

\section{Faceting in \texorpdfstring{$\R^3$}{R3}}\label{sec:facet2}
For a convex body $K\subset\R^3$ and a Borel set $\beta\subset\partial K$ let $\gamma_K(\beta)$ be the $\HH^2$-measure of the set of unit vectors that are outer normals at some point of $\beta$. We use the following facts \cite[Sect.~4.2 and Thm.~2.2.11]{Sch}: $\gamma_K$ is a Borel measure on $\partial K$ of total mass $4\pi$, the curvature measure $C_0(K,\cdot)$; if $K_j\to K$, then $\gamma_{K_j}\to\gamma_K$ weakly as measures on $\R^3$; and if $\partial K$ is smooth, $\gamma_K$ is the Gauss curvature times $\HH^2$, by the area formula for the Gauss map together with the fact that almost every direction is normal at exactly one point. We also use that on an oriented Riemannian surface the holonomy of the positively oriented boundary of an embedded closed disc $\Omega$ is the rotation by $\int_\Omega K\,\dd\HH^2$: in an orthonormal frame on $\Omega$ the connection form $a$ satisfies $\dd a=-K\,\dd\HH^2$, and Stokes' theorem applies.

\begin{theorem}[Faceting of convex surfaces]\label{thm:facet2}
Let $K\in\cK_{A,v_0}$ be a convex body in $\R^3$. Then $\Fbar_2(K)=0$ if and only if $K$ is a polytope all of whose vertex deficits are integer multiples of $\pi/3$. Such a polytope has at most twelve vertices, and for it there are $K_\rho\in\cK^\infty_{A,v_0}$ with $K_\rho\to K$ and $\FF_2(\partial K_\rho)\le C_K\rho$.
\end{theorem}
\begin{proof}
\emph{Sufficiency} and the rate follow from \cref{lem:compat2} and \cref{prop:recovery}.

\emph{Necessity.} Let $\Fbar_2(K)=0$. By a diagonal choice there are $K_j\in\cK^\infty_{A,v_0}$ with $K_j\to K$ and $U_j\in\cA_2(\partial K_j)$ with $J_\omega(U_j;\partial K_j)\to0$. Translate so that $\overline B(0,2r)$ is interior to $K$. For large $j$, $\overline B(0,r)\subset K_j\subset B(0,R)$. Then $x\cdot\nu_j(x)\ge r$ on $M_j=\partial K_j$, and the radial projection $\varpi(x)=x/|x|$ restricts to a diffeomorphism of $M_j$ onto $\Sph^2$. Its differential has norm $1/|x|\le1/r$ on $M_j$, so $\varpi$ is $(1/r)$-Lipschitz from $M_j$ with its Riemannian distance to $\Sph^2$ with the spherical distance.

\emph{Step 1: quantisation on caps.} Fix $q\in\Sph^2$ and let $B_t(q)$ be the open spherical cap of radius $t$. The map $\Phi_j(\psi,t)$ which sends $(\psi,t)\in(\R/2\pi\Z)\times(0,\pi)$ to the point of $M_j$ over the point of $\Sph^2$ with polar coordinates $(t,\psi)$ about $q$ is a sweep of $M_j$ in the sense of \cref{def:sweep}, onto the complement of the two points over $\pm q$, with $\Lambda_{\Phi_j}\le1/r$, because the spherical distance from $q$ is a $1$-Lipschitz function on $\Sph^2$. Its loop $\gamma_t$ bounds the disc $\varpi^{-1}(B_t(q))\cap M_j$, so its holonomy is the rotation by
\[
 \mu_j(B_t(q)),\qquad\mu_j:=\varpi_\#\gamma_{K_j}.
\]
In $\SO(2)$ every conjugate of $G_2$ is $G_2$, and the distance of the rotation by $\alpha$ to $G_2$ is $\dist(\alpha,\frac\pi3\Z)$. By \cref{thm:loop} and \eqref{eq:coarea},
\[
 \int_0^\pi\dist\big(\mu_j(B_t(q)),\tfrac\pi3\Z\big)\,\dd t\le\frac1r\int_{J_{U_j}}\theta_{U_j}\,\dd\HH^1\le\frac1rJ_\omega(U_j;M_j)\longrightarrow0 .
\]
\emph{Step 2: the limit measure.} The measures $\mu_j$ converge weakly on $\Sph^2$ to $\mu=\varpi_\#\gamma_K$, of mass $4\pi$. For fixed $q$ the function $m(t)=\mu(B_t(q))$ is nondecreasing and left-continuous, and $\mu_j(B_t(q))\to m(t)$ for all but countably many $t$. By dominated convergence $\int_0^\pi\dist(m(t),\frac\pi3\Z)\,\dd t=0$. Hence $m(t)\in\frac\pi3\Z$ for almost every $t$, and for every $t$ by left-continuity. As $t\downarrow0$, $m(t)$ decreases to $\mu(\{q\})$ through values in a discrete set; so there is $t_q>0$ with
\[
 \mu\big(B_{t_q}(q)\setminus\{q\}\big)=0,\qquad\mu(\{q\})\in\tfrac\pi3\Z .
\]
Finitely many caps $B_{t_q}(q)$ cover $\Sph^2$. Therefore $\mu$ is a finite sum of atoms with weights in $\frac\pi3\N$, at most twelve in number.

\emph{Step 3: the body is a polytope.} Let $x_1,\dots,x_m\in\partial K$ be the points over the atoms. Then $\gamma_K(\partial K\setminus\{x_1,\dots,x_m\})=0$: almost every unit vector $n$ is normal only at points $x_i$, so the support function satisfies $h_K(n)=\max_in\cdot x_i$ for almost every $n$, and by continuity for all $n$. Thus $K=\conv\{x_1,\dots,x_m\}$. At a vertex $v$ of a polytope the unit normals form a spherical polygon whose angles are the supplements of the face angles $\alpha_1,\dots,\alpha_k$ at $v$; its area is $\sum(\pi-\alpha_i)-(k-2)\pi=2\pi-\sum\alpha_i$, the deficit. At a point that is not a vertex the unit normals form a point or an arc. Hence the $x_i$ are exactly the vertices of $K$, and each deficit is $\mu$ of the corresponding atom.
\end{proof}
\begin{remark}
The theorem holds for every convex body: a body with curved parts, or with vertices of other deficits, has $\Fbar_2>0$. The proof used that rotations of the plane commute, so that the holonomy of a loop is a measure of the enclosed region. In three tangent dimensions this is no longer so. The corresponding statement is proved below when the limit is already known to be polyhedral (\cref{thm:facet3}); for general limits we prove necessary conditions (\cref{thm:necessary}).
\end{remark}

\section{Faceting in \texorpdfstring{$\R^4$}{R4}: polytopes}\label{sec:facet3}
\begin{theorem}[Faceting of polytopes]\label{thm:facet3}
Let $P\in\cK_{A,v_0}$ be a convex polytope in $\R^4$. Then $\Fbar_3(P)=0$ if and only if $P$ is compatible. In that case there are $K_\rho\in\cK^\infty_{A,v_0}$ with $K_\rho\to P$ and $\FF_3(\partial K_\rho)\le C_P\rho$.
\end{theorem}
For a class $c=QG_3$ of oriented isometries $Q$ of $\R^3$ onto an oriented three-dimensional subspace $V\subset\R^4$ put
\[
 \mathbb T(c)=\sum_{k=1}^3(Qe_k)^{\otimes4}\in\Sym^4(\R^4).
\]
By \cref{lem:stab}, $\mathbb T$ is injective on the classes of a fixed $V$, and $\mathbb T(Rc)=R^{\otimes4}\mathbb T(c)$ for $R\in\SO(4)$. If $c$ is the class of $e\cdot q$ for a positive orthonormal basis $e$ of $V$ and $q\in\SO(3)$, then $\mathbb T(c)=e^{\otimes4}T_3(q)$, where $e^{\otimes4}\colon\Sym^4(\R^3)\to\Sym^4(\R^4)$ is induced by $e\colon\R^3\to V$.
\begin{proof}[Proof of \cref{thm:facet3}]
Sufficiency and the rate are \cref{prop:recovery}. For necessity let $K_j\in\cK^\infty_{A,v_0}$, $K_j\to P$, and $U_j\in\cA_3(M_j)$, $M_j=\partial K_j$, with $J_\omega(U_j;M_j)\to0$; such sequences exist by a diagonal choice. For an open set $W\subset\R^4$ and a tensor $\mathbb T^*$ we say that \emph{$U_j$ tends to $\mathbb T^*$ on $W$} if $\int_{M_j\cap W}|\mathbb T(U_j)-\mathbb T^*|\,\dd\HH^3\to0$. If $U_j$ tends to $\mathbb T^*$ and to $\mathbb T^{**}$ on $W$ and $\liminf_j\HH^3(M_j\cap W)>0$, then $\mathbb T^*=\mathbb T^{**}$.

\emph{Step 1: charts.} We use two kinds of charts in the sense of \cref{lem:charts}. For a facet $F$ and $x\in\relint F$: $e=n_F$, and $\overline D_1$ a closed ball about $\pi_e(x)$ with $\psi_P(\overline D_1)\subset\relint F$; then $N_{\overline D_1}=\{n_F\}$ and $\kappa_0=1$. For a ridge $F\cap F'$ and a point $x$ of its relative interior: $e=(n_F+n_{F'})/|n_F+n_{F'}|$ and $e'=(n_F-n_{F'})/|n_F-n_{F'}|$. Near $x$ the polytope is the wedge $\{\ell_F\le0,\ell_{F'}\le0\}$, the hyperplane with normal $e$ through $x$ supports $P$ exactly along the ridge, and for a small closed ball $\overline D_1$ about $z_0=\pi_e(x)$
\[
 g_P(z)=g_P(z_0)-\tan(\vartheta/2)\,|(z-z_0)\cdot e'|,\qquad\cos\vartheta=n_F\cdot n_{F'},
\]
so that $\psi_P(z)$ lies in $\relint F$, in the ridge or in $\relint F'$ according as $(z-z_0)\cdot e'$ is positive, zero or negative. Here $N_{\overline D_1}$ is the great arc from $n_F$ to $n_{F'}$ and $\kappa_0=\cos(\vartheta/2)>0$. In both cases let $C$ be an oriented great circle through $n_0=n_F$, in the second case the one through $n_F$ and $n_{F'}$, oriented from $n_F$ to $n_{F'}$ along the short arc; then $N_{\overline D_1}\subset C$. Fix a positive orthonormal basis $\mathsf b$ of $V_F$.

\emph{Step 2: convergence to a constant in a chart.} Consider one chart, with $D$, $g_j$, $\psi_j$ as in \cref{lem:charts}, and $j$ large. By \cref{lem:charts}(c) the normals $\nu_j\circ\psi_j$ on $\overline D$ lie in a fixed compact subset of $\mathcal N_C$ and $\eps_j:=\sup_D\dist(\nu_j\circ\psi_j,C)\to0$. Use on $\psi_j(D)$ the coordinates $z$ and the frame $e_j=\Gamma_C(\nu_j)\mathsf b$ of \cref{lem:gaussframe}. The coordinate metric lies between $\delta$ and $(1+4/\kappa_0^2)\delta$, and $|\partial_a(\nu_j\circ\psi_j)|\le|D^2g_j|$. By \cref{lem:gaussframe}(c) and \cref{lem:charts}(b) the connection form $A_j$ of $e_j$ satisfies
\[
 \int_D|A_j|\,\dd z\le C\,\eps_j\int_D|D^2g_j|\,\dd z\le C'\eps_j\longrightarrow0 .
\]
Let $F_j\colon D\to\cO_3$ be the components of $T_3(U_j)$ in this frame chart. By admissibility $DF_j=-\rho_{3*}(A_j)F_j\,\LL^3+(F_j^+-F_j^-)\otimes\nu\,\HH^2\llcorner J_{F_j}$, and by \cref{lem:compare}
\[
 |DF_j|(D)\le C\int_D|A_j|\,\dd z+C\int_{J_{U_j}}\theta_{U_j}\,\dd\HH^2\longrightarrow0 .
\]
By \ref{bv:compact}, $\|F_j-\bar F_j\|_{L^1(D)}\to0$ for the mean values $\bar F_j$. Along a subsequence $F_j\to\tau^*$ in $L^1(D)$ and almost everywhere, with a constant $\tau^*=T_3(q^*)\in\cO_3$. By the remark preceding the proof,
\begin{equation}\label{eq:ambient}
 \mathbb T\big(U_j(\psi_j(z))\big)=\big(\Gamma_C(\nu_j(\psi_j(z)))\,\mathsf b\big)^{\otimes4}F_j(z).
\end{equation}
\emph{Step 3: facet classes.} For $x\in\relint F$ consider the facet chart at $x$ and choose $\delta_x>0$, smaller than the radius of $D$, with $M_j\cap B(x,\delta_x)\subset\psi_j(D)$ for large $j$ (\cref{lem:charts}(d)); this choice does not involve subsequences. Countably many of the balls $B(x,\delta_x)$ cover $\relint F$. Apply Step 2 to the corresponding charts, for all facets, and to one ridge chart for every ridge, and pass to a diagonal subsequence along which $F_j$ converges in $L^1(D)$ in each of these countably many charts. In a facet chart $\Gamma_C(\nu_j\circ\psi_j)\to\Gamma_C(n_F)=I$ uniformly on $\overline D$. By \eqref{eq:ambient}, $\mathbb T(U_j\circ\psi_j)\to\mathsf b^{\otimes4}\tau^*=\mathbb T(c_x)$ in $L^1(D)$, where $c_x$ is the class of $\mathsf b\cdot q^*$, a class of isometries onto $V_F$. The Jacobian of $\psi_j$ is bounded, so $U_j$ tends to $\mathbb T(c_x)$ on $B(x,\delta_x)$. If two of the balls meet in $\relint F$, their intersection $W$ meets $\psi_P(D)$, hence $\liminf_j\HH^3(M_j\cap W)>0$ by \cref{lem:charts}(d), and the two classes agree. Since $\relint F$ is connected, all $c_x$ are equal to one class $c_F$.

\emph{Step 4: ridges.} Consider the chart of a ridge $F\cap F'$ and let $D_\pm=\{z\in D:\pm(z-z_0)\cdot e'>\delta'\}$ for a small $\delta'>0$. On $\overline{D_+}$ the normals tend uniformly to $n_F$, so $\Gamma_C(\nu_j\circ\psi_j)\to I$; on $\overline{D_-}$ they tend uniformly to $n_{F'}$, so $\Gamma_C(\nu_j\circ\psi_j)\to\Gamma_C(n_{F'})=R_C(n_F\to n_{F'})=u_{F'F}$. By \eqref{eq:ambient} and Step 2,
\[
 \mathbb T(U_j\circ\psi_j)\to\mathsf b^{\otimes4}\tau^*\ \text{ in }L^1(D_+),\qquad
 \mathbb T(U_j\circ\psi_j)\to u_{F'F}^{\otimes4}\,\mathsf b^{\otimes4}\tau^*\ \text{ in }L^1(D_-).
\]
A point $y\in\psi_P(D_+)\subset\relint F$ has a neighbourhood $W$ on which $U_j$ tends to $\mathbb T(c_F)$, by Step 3, and, if $W$ is small, with $M_j\cap W\subset\psi_j(D_+)$ for large $j$: by \cref{lem:charts}(d) we have $M_j\cap W\subset\psi_j(D)$, and $\pi_e(W)\subset D_+$ because $D_+$ is open. Hence $\mathbb T(c_F)=\mathsf b^{\otimes4}\tau^*$. In the same way $\mathbb T(c_{F'})=u_{F'F}^{\otimes4}\mathsf b^{\otimes4}\tau^*=\mathbb T(u_{F'F}c_F)$, and injectivity of $\mathbb T$ gives $c_{F'}=u_{F'F}c_F$. By \cref{lem:facetclasses}, $P$ is compatible.
\end{proof}
\begin{corollary}[Zero set among polytopes]\label{cor:zeroset}
For a polytope $P\in\cK_{A,v_0}$ in $\R^4$, $\Fbar_3(P)=0$ if and only if $P$ is similar to an orthogonal box, to the right simplex or to a prism $T\times[0,L]$. If $v_0=A^{4/3}/16$, the only such $P$ are the regular four-cubes of side $(A/8)^{1/3}$; if $v_0>A^{4/3}/16$ there is none.
\end{corollary}
\begin{proof}
\Cref{thm:facet3,thm:families} and \cref{prop:ratios}.
\end{proof}

\section{General convex bodies in \texorpdfstring{$\R^4$}{R4}: the loop law in the limit}\label{sec:closure}
\Cref{thm:facet3} presupposes that the limit is a polytope. In this section and in the following ones the limit is an arbitrary convex body in $\R^4$. Here we show that the loop law survives in the limit, as a statement about the normals of the body along almost every loop, and we derive two necessary conditions for the vanishing of the relaxed cost: almost everywhere the boundary has at most one nonzero principal curvature, and the flat faces carry classes that are compatible across the ridges. These arguments are direct, and they show for concrete bodies which loop forces the cost. The complete answer, that the limit is a compatible polytope, is \cref{thm:closure}; its proof, in \cref{sec:zeroset} to \cref{sec:p3-straight}, is independent of this section.

\subsection{Transport along the Gauss image}
On a hypersurface the Levi-Civita transport along a curve is determined by the unit normal along the curve. This removes the induced metric from the comparison of holonomies on different surfaces.
\begin{lemma}[Spherical transport]\label{lem:spherical}
For a Lipschitz curve $n\colon[0,T]\to\Sph^3\subset\R^4$ let $R_n\colon[0,T]\to\R^{4\times4}$ be the solution of
\begin{equation}\label{eq:spherical}
 R'=\big(n'n^{\top}-n\,n'^{\top}\big)R,\qquad R(0)=I .
\end{equation}
Norms of matrices are operator norms.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $R_n(t)\in\SO(4)$ and $R_n(t)n(0)=n(t)$. If $M\subset\R^4$ is a smooth hypersurface with unit normal $\nu$, $\gamma\colon[0,T]\to M$ is piecewise $C^1$ and $n=\nu\circ\gamma$, then $R_n(t)$ restricts to the Levi-Civita parallel transport $T_{\gamma(0)}M\to T_{\gamma(t)}M$ along $\gamma$. If $n$ is closed, then $R_n(T)$ fixes $n(0)$ and is a rotation of $n(0)^\perp$ by an angle $\alpha\in[0,\pi]$ with $|R_n(T)-I|=2\sin\frac\alpha2$, the \emph{angle of $n$}; it does not depend on the choice of the initial point on the closed curve. If $n=\nu\circ\gamma$ for a closed curve $\gamma$, this is the angle of the holonomy of $\gamma$.
\item Let $n_1,n_2\colon[0,T]\to\Sph^3$ be closed Lipschitz curves of lengths $L_1,L_2$ with $\sup|n_1-n_2|\le\eps\le\frac14$. Then
\[
 \big|R_{n_1}(T)-R_{n_2}(T)\big|\le32\,\eps\,(L_1+L_2).
\]
\item If $n$ is of class $C^1$ and $t\colon[0,1]\to[0,T]$ is Lipschitz and nondecreasing with $t(0)=0$, then $R_{n\circ t}=R_n\circ t$.
\item If $n$ takes values in an arc of length less than $2\pi$ of a great circle, then $R_n(T)$ is the rotation in the plane of that circle which takes $n(0)$ to $n(T)$ along the arc; it fixes the orthogonal complement of the plane.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The coefficient $a=n'n^{\top}-n\,n'^{\top}$ is bounded, measurable and skew, so \eqref{eq:spherical} has a unique Lipschitz solution, with values in $\SO(4)$. Since $|n|=1$ we have $n\cdot n'=0$ almost everywhere, hence $an=n'$; thus $n$ and $R_nn(0)$ solve the same linear equation with the same initial value, and they coincide. For $w_0\perp n(0)$ the field $w=R_nw_0$ is orthogonal to $n=R_nn(0)$, so it is tangent to $M$ along $\gamma$, and $w'=aw=-(n'\cdot w)\,n$ is normal to $M$. The Levi-Civita derivative is the tangential part of the ambient derivative, so $w$ is parallel. If $n$ is closed, $R_n(T)$ fixes $n(0)$, and a rotation of a three-dimensional space by the angle $\alpha$ has distance $2\sin(\alpha/2)$ from the identity. Starting the closed curve at the parameter $t_1$ instead of $0$ replaces $R_n(T)$ by $R_n(t_1)R_n(T)R_n(t_1)^{-1}$.

(b) Write $c_i=n_i$, $R_i=R_{n_i}$, $a_i=c_i'c_i^{\top}-c_ic_i'^{\top}$ and $E=c_2-c_1$. Then $|a_i|=|c_i'|$, $|R_i'|=|c_i'|$ and $|R_1(T)-I|\le L_1$. The matrix $S=R_1^{-1}R_2$ satisfies $S'=R_1^{-1}(a_2-a_1)R_1S$, so $|S'|\le|c_1'|+|c_2'|$. Expanding $a_2$ in terms of $c_1$ and $E$ gives
\[
 a_2-a_1=X'+Y,\qquad X=Ec_1^{\top}-c_1E^{\top},\qquad Y=2\big(c_1'E^{\top}-Ec_1'^{\top}\big)+\big(E'E^{\top}-EE'^{\top}\big),
\]
with $|X|\le2\eps$ and $|Y|\le\eps\,(6|c_1'|+2|c_2'|)$. Integrating by parts,
\[
 S(T)-I=\Big[R_1^{-1}XR_1S\Big]_0^T-\int_0^T\Big((R_1^{-1})'XR_1S+R_1^{-1}XR_1'S+R_1^{-1}XR_1S'\Big)\dd t+\int_0^TR_1^{-1}YR_1S\,\dd t .
\]
The two integrals are bounded by $2\eps(3L_1+L_2)$ and $\eps(6L_1+2L_2)$. The curves are closed, so $X(T)=X(0)=:X_0$ and the boundary term equals
\[
 R_1(T)^{-1}X_0R_1(T)\big(S(T)-I\big)+\big(R_1(T)^{-1}X_0R_1(T)-X_0\big),
\]
of norm at most $2\eps|S(T)-I|+4\eps L_1$. Altogether $|S(T)-I|\le2\eps|S(T)-I|+\eps(16L_1+4L_2)$, and $\eps\le\frac14$ gives $|R_2(T)-R_1(T)|=|S(T)-I|\le32\eps(L_1+L_2)$.

(c) Both sides are Lipschitz. By the chain rule $(n\circ t)'=(n'\circ t)\,t'$ and $(R_n\circ t)'=t'\,(a\circ t)(R_n\circ t)$ almost everywhere, and $t'(a\circ t)$ is the coefficient of \eqref{eq:spherical} for $n\circ t$. (d) Write $n=\cos\vartheta\,c_1+\sin\vartheta\,c_2$ with orthonormal $c_1,c_2$ and a Lipschitz function $\vartheta$ with values in an interval of length less than $2\pi$. Then $a=\vartheta'(c_2c_1^{\top}-c_1c_2^{\top})$ and $R_n(t)=\exp\big((\vartheta(t)-\vartheta(0))(c_2c_1^{\top}-c_1c_2^{\top})\big)$.
\end{proof}

\subsection{The loop law in the limit}
A \emph{graph chart} of a convex body $K\subset\R^4$ consists of a unit vector $e$, a closed ball $\overline D_1\subset e^\perp$ in the interior of $\pi_e(K)$ with $\kappa_0>0$ as in \cref{lem:charts}, and the concentric open ball $D$ of half the radius. The sets $\psi_K(D)$ of graph charts cover $\partial K$: for $x\in\partial K$ and an interior point $o$ of $K$ take $e=(x-o)/|x-o|$; then $x=\psi_K(\pi_e(o))$, every unit normal $n$ at $x$ has $n\cdot e>0$, and by \cref{lem:normals} this persists with a uniform bound over a small ball about $\pi_e(o)$. On the interior of $\overline D_1$ the function $g_K$ is concave, so that $\mu_K=-\Delta g_K$ is a nonnegative Radon measure there, and $\psi_K$ is bi-Lipschitz. A \emph{chart sweep} is a smooth embedding $Z$ of a neighbourhood of $(\R/2\pi\Z)\times\overline P$ into $D$, where $P\subset\R^2$ is open and bounded; its loops are $\zeta_p=Z(\cdot,p)$, and we put
\[
 C_Z=\frac{\sup|\partial_\psi Z|}{\inf|\det DZ|},
\]
the supremum and the infimum being taken over $(\R/2\pi\Z)\times P$.
\begin{theorem}[Loop law in the limit]\label{thm:limitloop}
Let $K\subset\R^4$ be a convex body with $\Fbar_3(K)=0$, and let $Z$ be a chart sweep in a graph chart of $K$. There is a measurable function $\bar L\colon P\to[0,\infty]$ with
\[
 \int_P\bar L\,\dd p\ \le\ C_Z\,\mu_K\big(Z((\R/2\pi\Z)\times\overline P)\big)\ <\infty
\]
such that for $\LL^2$-almost every $p\in P$ there are a closed Lipschitz curve $\tilde n\colon[0,1]\to\Sph^3$ of length at most $\bar L(p)$ and a nondecreasing Lipschitz map $t$ of $[0,1]$ onto $[0,2\pi]$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\tilde n(\tau)$ is a unit normal of $K$ at the point $\psi_K\big(\zeta_p(t(\tau))\big)$, for every $\tau\in[0,1]$.
\item The angle of $\tilde n$ in the sense of \cref{lem:spherical}\textup{(a)} belongs to $\{0,\frac\pi2,\frac{2\pi}3,\pi\}$.
\end{enumerate}
\end{theorem}
Thus the Gauss image of almost every loop, completed to a closed curve inside the normal cones of $K$, has the holonomy angle of a cubic rotation. Where $\partial K$ is smooth near the loop, $\tilde n$ is a reparametrisation of $\nu_K\circ\psi_K\circ\zeta_p$ and (ii) concerns the holonomy of the loop $\psi_K\circ\zeta_p$ in $\partial K$. At a point of the loop where the normal cone is the cone over a great arc, the curve $\tilde n$ may run through that arc.
\begin{proof}
By a diagonal choice there are $K_j\in\cK^\infty_{A,v_0}$ with $K_j\to K$ and $U_j\in\cA_3(M_j)$, $M_j=\partial K_j$, with $J_\omega(U_j;M_j)\to0$. We use the notation of \cref{lem:charts} and the map $\Xi(q)=(e-q)/(1+|q|^2)^{1/2}$, $q\in e^\perp$; it is $1$-Lipschitz from $e^\perp$ to $\Sph^3$, and $\nu_j\circ\psi_j=\Xi\circ\nabla g_j$.

\emph{The loop law on $M_j$.} For large $j$ the map $\Phi_j=\psi_j\circ Z$ is a smooth embedding of $(\R/2\pi\Z)\times P$ onto an open subset of $M_j$, by \cref{lem:charts}(b), and $\pi_{\Phi_j}=\pi_Z\circ\pi_e$ with $\pi_Z=\mathrm{pr}_P\circ Z^{-1}$. The map $\pi_Z$ is the restriction of a $C^1$ map defined on a neighbourhood of the compact image of $(\R/2\pi\Z)\times\overline P$; such a map is Lipschitz on the compact set for the Euclidean distance, with some constant $\Lambda_Z$. The projection $\pi_e$ does not increase the distance of $M_j$. So $\Phi_j$ is a sweep of $M_j$ with $\Lambda_{\Phi_j}\le\Lambda_Z$. Let $\alpha_j(p)$ be the holonomy angle of its loop $\psi_j\circ\zeta_p$; it is continuous in $p$. Let $\delta_3(\alpha)=\dist(\alpha,\{0,\frac\pi2,\frac{2\pi}3,\pi\})$ be the distance of $\alpha\in[0,\pi]$ to the set of rotation angles of the elements of $G_3$. As in the proof of \cref{lem:gap}(b), a rotation with angle $\alpha$ has distance at least $\delta_3(\alpha)$ from every conjugate of $G_3$. By \cref{thm:loop}, by \eqref{eq:coarea} with $g=\theta_{U_j}$, and since $\theta\le\omega(\theta)$,
\begin{equation}\label{eq:quant3}
 \int_{P}\delta_3\big(\alpha_j(p)\big)\,\dd p\ \le\ \Lambda_Z^2\int_{J_{U_j}}\theta_{U_j}\,\dd\HH^2\ \le\ \Lambda_Z^2\,J_\omega(U_j;M_j)\longrightarrow0 .
\end{equation}
Passing to a subsequence, which we fix from now on, we may assume that $\delta_3(\alpha_j(p))\to0$ for almost every $p$.

\emph{Lengths of the Gauss images.} Let $n_j^p=\nu_j\circ\psi_j\circ\zeta_p$, a closed curve on $\Sph^3$ parametrised by $[0,2\pi]$, and let $L_j(p)$ be its length. By \cref{lem:spherical}(a) its angle is $\alpha_j(p)$. Since $|D(\nu_j\circ\psi_j)|\le|D^2g_j|\le-\Delta g_j$, the change of variables $z=Z(\psi,p)$ gives
\[
 \int_{P}L_j(p)\,\dd p\le\sup|\partial_\psi Z|\int_{P}\!\int_0^{2\pi}|D^2g_j|\big(Z(\psi,p)\big)\,\dd\psi\,\dd p\le C_Z\int_{Z((\R/2\pi\Z)\times P)}(-\Delta g_j)\,\dd z .
\]
The functions $g_j$ converge uniformly to $g_K$, so the nonnegative measures $-\Delta g_j\,\LL^3$ converge to $\mu_K$ in the sense of distributions, hence weakly as measures, and the upper limit of the right-hand side is at most $C_Z\,\mu_K(Z((\R/2\pi\Z)\times\overline P))$. Let $\bar L=\liminf_jL_j$ along the fixed subsequence. By Fatou's lemma $\bar L$ satisfies the asserted bound.

\emph{The limit curve.} Fix $p$ with $\delta_3(\alpha_j(p))\to0$ and $\bar L(p)<\infty$, and a subsequence $j_k$, depending on $p$, with $L_{j_k}(p)\to\bar L(p)$. Let $\lambda_k(\psi)$ be the length of $n_{j_k}^p$ on $[0,\psi]$, let $t_k\colon[0,1]\to[0,2\pi]$ be the inverse of $\psi\mapsto(\psi+\lambda_k(\psi))/(2\pi+L_{j_k}(p))$, and $\tilde n_k=n^p_{j_k}\circ t_k$. Then $t_k$ and $\tilde n_k$ are Lipschitz with the constant $2\pi+L_{j_k}(p)$, and by \cref{lem:spherical}(c) the angle of $\tilde n_k$ is $\alpha_{j_k}(p)$. By the theorem of Arzel\`a and Ascoli, along a further subsequence $t_k\to t$ and $\tilde n_k\to\tilde n$ uniformly. The map $t$ is nondecreasing, Lipschitz and onto, and $\tilde n$ is a closed Lipschitz curve of length at most $\lim L_{j_k}(p)=\bar L(p)$, by the lower semicontinuity of length. For every $\tau$ the vectors $\tilde n_k(\tau)$ are unit normals of $K_{j_k}$ at the points $\psi_{j_k}(\zeta_p(t_k(\tau)))$, which converge to $\psi_K(\zeta_p(t(\tau)))$; so (i) follows from \cref{lem:normals}. Finally, for $k$ so large that $\sup|\tilde n_k-\tilde n|\le\frac14$, \cref{lem:spherical}(b) gives
\[
 \big|R_{\tilde n_k}(1)-R_{\tilde n}(1)\big|\le32\,\sup|\tilde n_k-\tilde n|\,\big(L_{j_k}(p)+\bar L(p)\big)\longrightarrow0 ,
\]
so the angle of $\tilde n$ is the limit of the angles $\alpha_{j_k}(p)$, and $\delta_3$ vanishes on it. This is (ii).
\end{proof}
The proof never uses convergence of the second fundamental forms of $M_j$, which fails in general. It uses that the limits of the normals of $M_j$ are normals of $K$, and that the variation of the Gauss maps is controlled on most loops because the measures $-\Delta g_j$ converge weakly.

\subsection{Two necessary conditions}
By Alexandrov's theorem \cite[Ch.~6]{EG}, in a graph chart of a convex body $K\subset\R^4$ there are, for $\LL^3$-almost every $z_0\in D$, a vector $q_0\in e^\perp$ and a symmetric negative semidefinite endomorphism $\mathbf A$ of $e^\perp$, the \emph{Hessian} of $g_K$ at $z_0$, with
\begin{equation}\label{eq:alexandrov}
 g_K(z)=g_K(z_0)+q_0\cdot(z-z_0)+\tfrac12(z-z_0)\cdot\mathbf A(z-z_0)+r_{z_0}(z),\qquad|r_{z_0}(z)|\le\eta(|z-z_0|)\,|z-z_0|^2,
\end{equation}
where $\eta$ is nondecreasing and $\eta(s)\to0$ as $s\to0$. The graph $Q$ of the quadratic polynomial in \eqref{eq:alexandrov} is the paraboloid osculating $\partial K$ at $\psi_K(z_0)$, and the rank of $\mathbf A$ is the number of its nonzero principal curvatures at that point. Where $\partial K$ is of class $C^2$, $\mathbf A=D^2g_K(z_0)$ and $-\mathbf A/(1+|q_0|^2)^{1/2}$ is the second fundamental form of $\partial K$ in the coordinates $z$. A \emph{three-dimensional face} of $K$ is a set $F=K\cap H_F$ of dimension three, where $H_F$ is a supporting hyperplane; $n_F$ is the outer unit normal of $H_F$, $V_F=n_F^\perp$ with the orientation of \cref{sec:poly}, and $\ell_F(y)=n_F\cdot(y-y_F)$ for any $y_F\in F$.

\begin{theorem}[Necessary conditions]\label{thm:necessary}
Let $K\subset\R^4$ be a convex body with $\Fbar_3(K)=0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Rank one.)} In every graph chart of $K$ the Hessian of $g_K$ has rank at most one at $\LL^3$-almost every point of $D$. Finitely many graph charts cover $\partial K$, so this describes $\partial K$ up to a set of $\HH^3$-measure zero: almost everywhere at most one principal curvature of the osculating paraboloid is different from zero.
\item \textup{(Flat faces.)} There are classes $c_F$ of oriented isometries $\R^3\to V_F$ modulo $G_3$, one for each three-dimensional face $F$ of $K$, such that $c_{F'}=u_{F'F}\,c_F$ whenever $F\cap F'$ has dimension two.
\end{enumerate}
\end{theorem}
Here $u_{F'F}$ is the rotation in the plane $\spn(n_F,n_{F'})$ taking $n_F$ to $n_{F'}$, as in \cref{sec:poly}. For a polytope, (a) is trivial and (b) is the necessity part of \cref{thm:facet3}. Assertion (a) says that the osculating paraboloids are flat: at the point of contact all their sectional curvatures vanish. It does not exclude pieces that are curved in one direction, as on a cylinder, nor curvature carried by a set of measure zero.
\begin{proof}
(b) Let $K_j$ and $U_j$ be as in the proof of \cref{thm:limitloop}. The three-dimensional faces of $K$ have disjoint relative interiors of positive $\HH^3$-measure, so they are countably many, and at a point of $\relint F$ the only unit normal is $n_F$, because a supporting hyperplane through such a point contains $F$. Steps 1 to 4 of the proof of \cref{thm:facet3} use the limit body only near relative interior points of its facets and of its ridges. They apply verbatim to the three-dimensional faces $F$ of $K$ and to the two-dimensional intersections $F\cap F'$, once we show that near a relative interior point $x$ of such an intersection $K$ coincides with the wedge $\widehat W=\{\ell_F\le0,\ell_{F'}\le0\}$; then $g_K$ coincides near $\pi_e(x)$ with the function of the wedge used in Step 1 there. Clearly $K\subset\widehat W$. The plane $H_F\cap H_{F'}$ contains $F\cap F'$, so there is $r>0$ such that the disc $B_r(x)\cap H_F\cap H_{F'}$ lies in $F\cap F'$. Since $F$ and $F'$ are three-dimensional, there are $y\in F$ with $\ell_{F'}(y)<0$ and $y'\in F'$ with $\ell_F(y')<0$. Let $w$ and $w'$ be the components of $y-x$ and $y'-x$ orthogonal to that plane. Near $x$ the wedge is the set of points $x+l+\alpha w+\beta w'$ with $l$ in the direction space of the plane and $\alpha,\beta\ge0$, and for small $l,\alpha,\beta$ such a point is a convex combination of $y$, $y'$ and a point of the disc. Hence $K$, which contains the convex hull of $y$, $y'$ and the disc, contains a neighbourhood of $x$ in $\widehat W$.

(a) Fix a graph chart and let $\Xi$ be as in the proof of \cref{thm:limitloop}.

\emph{Step 1: normals near a second-order point.} Let $z_0\in D$ satisfy \eqref{eq:alexandrov} and let $N_Q(z)=\Xi(q_0+\mathbf A(z-z_0))$ be the unit normal of $Q$ over $z$. We claim that there is a nondecreasing function $\eps_0$ with $\eps_0(s)\to0$ as $s\to0$ such that, for $z$ near $z_0$,
\begin{equation}\label{eq:normalexp}
 |n-N_Q(z)|\le\eps_0(|z-z_0|)\,|z-z_0|\qquad\text{for every unit normal $n$ of $K$ at $\psi_K(z)$.}
\end{equation}
A unit normal $n$ at $\psi_K(z)$ has $n\cdot e>0$ and equals $\Xi(q)$, where $q=-(n-(n\cdot e)e)/(n\cdot e)$ satisfies $g_K(z')\le g_K(z)+q\cdot(z'-z)$ for all $z'\in\overline D_1$, because $n\cdot(y-\psi_K(z))\le0$ for the points $y=z'+g_K(z')e$ of $K$. For $z=z_0$ the normal is unique, because $g_K$ is differentiable at $z_0$. Let $h=z-z_0\ne0$ and $z'=z+\varsigma v$ with a unit vector $v$ and $\varsigma=\delta|h|$, $0<\delta\le1$. Inserting \eqref{eq:alexandrov} at $z'$ and at $z$ gives
\[
 \varsigma\,\big(q_0+\mathbf Ah-q\big)\cdot v\ \le\ \tfrac12\varsigma^2|\mathbf A|+5\,\eta(2|h|)\,|h|^2 .
\]
Dividing by $\varsigma$ and taking the supremum over $v$ we get $|q-q_0-\mathbf Ah|\le|h|\big(\tfrac12\delta|\mathbf A|+5\eta(2|h|)/\delta\big)$. The choice $\delta=(\eta(2|h|)+|h|)^{1/2}$, which is at most one for small $h$, and the Lipschitz bound for $\Xi$ give \eqref{eq:normalexp} with $\eps_0(s)=(\frac12|\mathbf A|+5)(\eta(2s)+s)^{1/2}$.

\emph{Step 2: the choice of the point.} For $\LL^3$-almost every $z_0\in D$ the expansion \eqref{eq:alexandrov} holds and $\mu_K(\overline B_r(z_0))\le C_\mu r^3$ for all small $r$, with a constant depending on $z_0$ \cite[Thm.~2.22]{AFP}. Suppose that (a) fails in the chart. Then there is such a point $z_0$ at which $\mathbf A$ has rank at least two. The paraboloid $Q$ is a smooth hypersurface whose second fundamental form at $x_0=\psi_K(z_0)$ has rank at least two. By the Gauss equation the curvature endomorphism of an orthonormal pair is $\Rm(e_1,e_2)=\pm\,Se_1\wedge Se_2$ for the shape operator $S$, so that $\kappa:=\kappa_Q(x_0)$ is the product of the two largest principal curvatures, and $\kappa>0$.

\emph{Step 3: a sweep on the paraboloid.} The proof of \cref{lem:onescale}, applied to the Riemannian manifold $Q$ with both points of that lemma equal to $x_0$, provides $r_0>0$ and, for $0<\rho\le r_0$, the sweep
\[
 \Phi_\rho\colon(\R/2\pi\Z)\times P^\rho\to Q,\qquad P^\rho=(\tfrac\rho8,\tfrac\rho4)\times(-\tfrac\rho8,\tfrac\rho8),
\]
which sends $(\psi,(u,s))$ to the point with normal coordinates $(u\cos\psi,u\sin\psi,s)$ about $x_0$, the first two coordinate directions being a maximising pair for $\kappa$. In these coordinates the metric lies between $\frac12$ and $2$ times the Euclidean one, and the holonomy angle $\alpha_Q(p)$ of the loop $\Phi_\rho(\cdot,p)$ satisfies
\begin{equation}\label{eq:modelangle}
 c_*\kappa\rho^2\le\alpha_Q(p)\le\tfrac\pi4\qquad(p\in P^\rho),\qquad c_*=\tfrac{\pi}{256}.
\end{equation}
Let $Z_\rho=\pi_e\circ\Phi_\rho$ and $\zeta_p=Z_\rho(\cdot,p)$. Since $\pi_e$ maps $Q$ diffeomorphically onto $e^\perp$ and does not increase distances, $Z_\rho$ is a chart sweep with image in $B_\rho(z_0)$, the loops $\zeta_p$ have length at most $4\rho$, $|\partial_\psi Z_\rho|\le\rho/2$, and $|\det DZ_\rho|\ge c_Q\rho$ with a constant $c_Q>0$ independent of $\rho$: the Jacobian of the cylindrical coordinates is $u\ge\rho/8$, and the map from the normal coordinates to $z$ is a diffeomorphism near $x_0$. Thus $C_{Z_\rho}\le1/(2c_Q)$. We take $r_0$ so small that $\overline B_{r_0}(z_0)\subset D$, that \eqref{eq:normalexp} holds on this ball, and that $\mu_K(\overline B_r(z_0))\le C_\mu r^3$ for $r\le r_0$. The curve $m_p=N_Q\circ\zeta_p$ is the Gauss image of the loop $\Phi_\rho(\cdot,p)$ of $Q$; it has length at most $4|\mathbf A|\rho$, since $N_Q$ is $|\mathbf A|$-Lipschitz, and by \cref{lem:spherical}(a) its angle is $\alpha_Q(p)$.

\emph{Step 4: comparison.} Apply \cref{thm:limitloop} to $Z_\rho$. With $C'=C_\mu/c_Q$ we get $\int_{P^\rho}\bar L\,\dd p\le\frac12C'\rho^3$, and since $\LL^2(P^\rho)=\rho^2/32$ the set
\[
 P^\rho_*=\{p\in P^\rho:\ \bar L(p)\le32\,C'\rho\}\qquad\text{satisfies}\qquad\LL^2(P^\rho_*)\ge\rho^2/64 .
\]
For almost every $p\in P^\rho_*$ let $\tilde n$ and $t$ be as in the theorem. By (i) and \eqref{eq:normalexp}, $\sup|\tilde n-m_p\circ t|\le\eps_0(\rho)\rho$. The curve $m_p\circ t$ is closed and Lipschitz, it has the length of $m_p$, and by \cref{lem:spherical}(c) it has the angle $\alpha_Q(p)$. If $\eps_0(\rho)\rho\le\frac14$, \cref{lem:spherical}(a),(b) give for the angle $\alpha$ of $\tilde n$
\[
 \big|2\sin\tfrac12\alpha-2\sin\tfrac12\alpha_Q(p)\big|\le32\,\eps_0(\rho)\rho\,\big(32C'\rho+4|\mathbf A|\rho\big)=C''\,\eps_0(\rho)\,\rho^2 .
\]
On $[0,\frac\pi2]$ we have $0.9\,\beta\le2\sin\frac\beta2\le\beta$. Fix $\rho\le r_0$ so small that $\eps_0(\rho)\rho\le\frac14$, $C''\eps_0(\rho)\le0.4\,c_*\kappa$ and $C''\eps_0(\rho)\rho^2\le0.1$. Then \eqref{eq:modelangle} yields $\frac12c_*\kappa\rho^2\le2\sin\frac12\alpha\le\frac\pi4+0.1<0.9$, hence
\[
 0\ <\ \tfrac12c_*\kappa\rho^2\ \le\ \alpha\ \le\ 2\arcsin0.45\ <\ \tfrac\pi2 ,
\]
and $\alpha$ is not one of the angles $0,\frac\pi2,\frac{2\pi}3,\pi$. This contradicts \cref{thm:limitloop}(ii) on the set $P^\rho_*$ of positive measure, and proves the first assertion of (a). The second holds because $\partial K$ is compact and the maps $\psi_K$ are bi-Lipschitz.
\end{proof}

\begin{corollary}\label{cor:smoothpositive}
Let $K\subset\R^4$ be a convex body.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\Fbar_3(K)=0$ and $W\subset\R^4$ is an open set such that $\partial K\cap W$ is a hypersurface of class $C^2$, then at every point of $\partial K\cap W$ at most one principal curvature is different from zero. If $\partial K\cap W$ is smooth, its induced metric is flat.
\item If $K$ has a unique unit normal $\nu(x)$ at every boundary point $x$ and $\nu$ is Lipschitz on $\partial K$, then $\Fbar_3(K)>0$. This applies when $\partial K$ is of class $C^{1,1}$, in particular of class $C^2$, and to every parallel body $K_0+\overline B_r(0)$, $r>0$, of a convex body $K_0\subset\R^4$. In particular $0<\Fbar_3(K)\le\FF_3(\partial K)<\infty$ for every $K\in\cK^\infty_{A,v_0}$.
\item Let $\lambda>0$ and let $K_\lambda$ be the convex hull of the curve $X(t)=(\cos t,\sin t,\lambda\cos2t,\lambda\sin2t)$. Then $\Fbar_3(K_\lambda)>0$.
\item Let $K=\mathbb D\times[0,1]^2\subset\R^2\times\R^2$ be the product of the closed unit disc and a square. Then $\Fbar_3(K)>0$, although $K$ satisfies both conclusions of \cref{thm:necessary}.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) In a graph chart with $\psi_K(D)\subset W$ the function $g_K$ is of class $C^2$, \eqref{eq:alexandrov} holds at every point with $\mathbf A=D^2g_K$, and the set where the rank of $D^2g_K$ is at least two is open. By \cref{thm:necessary}(a) it is a null set, hence empty. For a smooth piece the Gauss equation gives $\Rm=0$.

(b) Suppose that $\Fbar_3(K)=0$, and fix a graph chart. The map $\Xi$ is a diffeomorphism of $e^\perp$ onto the open hemisphere $\{n\cdot e>0\}$, with inverse $n\mapsto-(n-(n\cdot e)e)/(n\cdot e)$. If $q$ is a supergradient of the concave function $g_K$ at a point $z\in D$, then the hyperplane through $\psi_K(z)$ orthogonal to $\Xi(q)$ supports $K$ near $\psi_K(z)$, hence supports $K$, and $\Xi(q)$ is a unit normal of $K$ at $\psi_K(z)$. Since the normal is unique, $g_K$ has exactly one supergradient at every point of $D$; so $g_K$ is differentiable on $D$ and $\nabla g_K=\Xi^{-1}\circ\nu\circ\psi_K$. This map is Lipschitz, because $\psi_K$ and $\nu$ are Lipschitz and the normals over $\overline D_1$ lie in the compact set $\{n\cdot e\ge\kappa_0\}$, on which $\Xi^{-1}$ is Lipschitz. By Rademacher's theorem $\nabla g_K$ is differentiable at almost every $z_0\in D$, and its derivative there is the value $D^2g_K(z_0)$ of the bounded symmetric density of the distributional Hessian. Integrating the expansion $\nabla g_K(z_0+th)=\nabla g_K(z_0)+t\,D^2g_K(z_0)h+o(t|h|)$ over $0\le t\le1$ against $h$ gives \eqref{eq:alexandrov} at $z_0$ with $\mathbf A=D^2g_K(z_0)$. Hence $\det D^2g_K=0$ almost everywhere in $D$ by \cref{thm:necessary}(a), and the area formula for the Lipschitz map $\nabla g_K\colon D\to e^\perp$ \cite[Ch.~3]{EG} gives
\[
 \LL^3\big(\nabla g_K(D)\big)\ \le\ \int_D|\det D^2g_K|\,\dd z=0 .
\]
As $\Xi$ is smooth, $\nu(\psi_K(D))=\Xi(\nabla g_K(D))$ is an $\HH^3$-null subset of $\Sph^3$. Finitely many of the sets $\psi_K(D)$ cover $\partial K$, so $\HH^3(\nu(\partial K))=0$. But $\nu(\partial K)=\Sph^3$: every unit vector $n$ is a normal of $K$ at a point where $x\mapsto n\cdot x$ attains its maximum over $K$. This contradiction proves $\Fbar_3(K)>0$.

On a compact hypersurface of class $C^{1,1}$ the unit normal is Lipschitz. The boundary points of $K_0+\overline B_r(0)$ are the points $x$ at distance $r$ from $K_0$; the unit normal at $x$ is unique and equals $(x-p(x))/r$, where $p$ is the nearest-point map of $K_0$, which is $1$-Lipschitz \cite[Sect.~1.2]{Sch}. The remaining inequalities hold because the constant sequence is admitted in \eqref{eq:Fbar} and by \cref{prop:finite}.

For a boundary of class $C^2$ there is a more direct argument. Let $o$ be an interior point and $x_1\in\partial K$ a point at maximal distance $R$ from $o$. Then $K$ lies in the ball of radius $R$ about $o$, which touches $\partial K$ at $x_1$. In the graph chart with $e=(x_1-o)/R$ the function $g_K$ lies below the graph function of the ball and agrees with it at $z_0=\pi_e(o)$, so $D^2g_K(z_0)\le-R^{-1}I$ has rank three, contrary to (a).

(c) For a unit vector $n$ the function $t\mapsto n\cdot X(t)$ is a nonconstant trigonometric polynomial of degree at most two without constant term. After subtraction of its maximum each of its zeros has even multiplicity, and there are at most four zeros with multiplicity; so the maximum is attained at one or two points, and the exposed faces of $K_\lambda$ are the points $X(t)$ and chords $[X(s),X(t)]$. Conversely, for $s\ne t$ modulo $2\pi$ the polynomial $-(1-\cos(\tau-s))(1-\cos(\tau-t))$ differs by a constant from $v(s,t)\cdot X(\tau)$, where in terms of $\sigma=\frac{s+t}2$ and $\delta=\frac{s-t}2$
\[
 v(s,t)=\Big(2\cos\delta\cos\sigma,\ 2\cos\delta\sin\sigma,\ -\frac{\cos2\sigma}{2\lambda},\ -\frac{\sin2\sigma}{2\lambda}\Big).
\]
Hence every chord is an exposed face with unit normal $v/|v|$. This is the only unit normal at the points of the open chord, because a trigonometric polynomial of degree at most two with double zeros at $s$ and $t$ is a multiple of the one displayed. The boundary of $K_\lambda$ off the curve is therefore the image of the map $(s,t,\mu)\mapsto(1-\mu)X(s)+\mu X(t)$, $0<\mu<1$, which is an immersion: for $s=-u$, $t=u$ the vectors $X'(u)-X'(-u)$, $X(u)-X(-u)$ and $X'(u)+X'(-u)$ are linearly independent, the first being a nonzero vector of the plane of the first and third coordinates and the other two spanning the plane of the second and fourth, with determinant $-8\lambda\sin^3u$; the general case follows from the symmetry $X(t+a)=\varrho_aX(t)$ under the rotations $\varrho_a$ by $a$ and $2a$ in the two coordinate planes. The image of the differential is the hyperplane orthogonal to $v$. In a graph chart about a point of an open chord we have $v\cdot e>0$, so the composition of the map with $\pi_e$ is a local diffeomorphism, and $g_{K_\lambda}$ is locally the composition of the smooth function $e\cdot((1-\mu)X(s)+\mu X(t))$ with its inverse. So this part of the boundary is a smooth hypersurface. Its unit normal depends on the chord only, and the vectors $v$, $\partial_\delta v$, $\partial_\sigma v$ are linearly independent for $\sin\delta\ne0$; thus the Gauss map has rank two, two principal curvatures are different from zero at every point, and (a) applies.

(d) The boundary of $K$ consists of the four faces $\mathbb D\times I$, where $I$ runs through the sides of the square, and of the cylinder $\partial\mathbb D\times[0,1]^2$, whose normal at $(\cos\varphi,\sin\varphi,x_3,x_4)$ is $\hat\varrho(\varphi)=(\cos\varphi,\sin\varphi,0,0)$. The faces are flat and the cylinder has one nonzero principal curvature, so \cref{thm:necessary}(a) holds. Adjacent faces meet in $\mathbb D$ times a corner of the square, opposite faces are disjoint, and the four unfoldings are quarter turns in the plane of the third and fourth coordinates, which compose to the identity; so classes as in \cref{thm:necessary}(b) exist. Suppose $\Fbar_3(K)=0$. Let $x_0=(1,0,0,\frac12)$, a point of the ridge along which the face $F=\mathbb D\times\{0\}\times[0,1]$, with normal $-e_3$, meets the cylinder; the unit normals at the ridge point with angle $\varphi$ form the great arc from $-e_3$ to $\hat\varrho(\varphi)$. Take the graph chart with $e=(e_1-e_3)/\sqrt2$ about $z_0=\pi_e(x_0)$, and in $e^\perp$ the coordinates $(a,b,s)$ with respect to $z_0$ and the orthonormal basis $(e_1+e_3)/\sqrt2$, $e_2$, $e_4$. The point at height $\tau$ over $(a,b,s)$ has the coordinates $x_1=1+(a+\tau)/\sqrt2$, $x_2=b$, $x_3=(a-\tau)/\sqrt2$, $x_4=\frac12+s$. Near $x_0$ it belongs to $K$ exactly when $x_3\ge0$ and $x_1^2+x_2^2\le1$, that is, when $\tau\le a$ and $\tau\le2a_*(b)-a$ with $a_*(b)=((1-b^2)^{1/2}-1)/\sqrt2$. Hence $\psi_K$ maps the points with $a<a_*(b)$ into $F$ and those with $a>a_*(b)$ into the cylinder, to points with $\sin\varphi=b$ (\cref{fig:gaussimage}, left). For small $u_0>0$ the circles
\[
 \zeta_{(u,s)}(\psi)=(u\cos\psi,\,u\sin\psi,\,s),\qquad(u,s)\in P=(\tfrac12u_0,u_0)\times(-u_0,u_0),
\]
form a chart sweep. The function $\psi\mapsto u\cos\psi-a_*(u\sin\psi)$ is even, positive at $0$, negative at $\pi$ and strictly decreasing on $(0,\pi)$, its derivative being $-u\sin\psi\,\big(1-u\cos\psi/(2(1-b^2))^{1/2}\big)$ with $b=u\sin\psi$. So the circle with parameter $(u,s)$ meets the surface $a=a_*(b)$ at exactly two points, with $b=\pm b_u$ and $0<b_u\le u$; between them, on the side of $\psi=0$, it lies over the cylinder, with $|\varphi|\le\arcsin u$, and otherwise over $F$. Let $\tilde n$ and $t$ be as in \cref{thm:limitloop} for such a circle. By (i), $\tilde n=-e_3$ while $\zeta(t(\tau))$ lies over $F$, $\tilde n=\hat\varrho(\varphi)$ while it lies over the cylinder, and $\tilde n$ lies in the arc from $-e_3$ to $\hat\varrho(\varphi_\pm)$, $\varphi_\pm=\pm\arcsin b_u$, while $\zeta(t(\tau))$ is one of the two ridge points. By continuity $\tilde n$ runs through three consecutive arcs of great circles: from $-e_3$ to $\hat\varrho(\varphi_-)$, then inside the arc $\{\hat\varrho(\varphi):|\varphi|\le\arcsin u\}$ to $\hat\varrho(\varphi_+)$, and back to $-e_3$. By \cref{lem:spherical}(d) the transport along $\tilde n$ is the product of the three corresponding rotations. All three fix $e_4$; the first takes $\hat\varrho(\varphi_-)$ to $e_3$ and fixes $\hat\varrho(\varphi_-+\frac\pi2)$, the second turns the plane of $e_1,e_2$ by $\varphi_+-\varphi_-$ and fixes $e_3$, the third takes $e_3$ to $\hat\varrho(\varphi_+)$ and fixes $\hat\varrho(\varphi_++\frac\pi2)$. Hence the angle of $\tilde n$ is $\varphi_+-\varphi_-=2\arcsin b_u\in(0,\frac\pi2)$ for every loop of the sweep (\cref{fig:gaussimage}, right), in contradiction to \cref{thm:limitloop}(ii).
\end{proof}
The hull $K_\lambda$ was introduced in \cite[Sect.~10]{OKU} to show that the quantisation of the angles along a singular curve does not force a polytope. The unit normals at a point of the curve fill a convex region of a great two-sphere whose area plays the role of the deficit: for an edge $E$ of a polytope the corresponding area is $\beta_E$. By symmetry the area is the same at all points of the curve. It tends to $2\pi$ as $\lambda\to0$ and to $\pi$ as $\lambda\to\infty$, and it takes the value $3\pi/2$, one of the values allowed for a fourfold axis by \cref{lem:edges}, for $\lambda\approx0.1385$ (\cref{app:comp}). By (c) the relaxed cost is positive nevertheless, because the regular part of the boundary is curved in two directions. In (d) neither condition of \cref{thm:necessary} is violated: every piece of the boundary is intrinsically flat, and the cost is forced by the transport across the curved ridges, where the great arc of normals turns from point to point. The spherical triangle in the proof is the Gauss image of a loop that leaves a flat face, travels on the cylinder and returns.
\begin{figure}[ht]
\centering
\includegraphics[width=.92\linewidth]{figures/gaussimage.pdf}
\caption{The mechanism of \cref{cor:smoothpositive}(d). Left: a loop of the chart sweep crosses the ridge between the flat face $F$ and the cylinder twice. Right: the completed Gauss image of the loop is a spherical triangle with apex $-e_3$ and base on the great circle of the normals of the cylinder; the transport around it is the rotation by its area $\varphi_+-\varphi_-$.}
\label{fig:gaussimage}
\end{figure}

\subsection{What the angles do not show}
\Cref{thm:limitloop} retains the angle of the holonomy of almost every loop, and nothing else. In $\R^3$ this is enough: there the angle is the value of a measure, the curvature of the enclosed region, which is weakly continuous under Hausdorff convergence, and \cref{thm:facet2} follows. For hypersurfaces in $\R^4$ the holonomy of a loop is a rotation of three-space, it is not an additive function of the enclosed region, and no such reduction is available. The conditions of \cref{thm:necessary} alone do not suffice either, by \cref{cor:smoothpositive}(d). The proofs of \cref{thm:facet3} and of \cref{thm:necessary}(b) use more, namely the frame class itself, which can be followed through \cref{lem:gaussframe} because the Gauss image of the approximating surfaces collapses onto a great circle near the interior of a facet or of a ridge. For a general body the Gauss image near a point is only close to a great arc, and the error is measured by the second derivatives of the graph function. The next sections show that this is sufficient.

\section{The zero set in \texorpdfstring{$\R^4$}{R4}: the theorem, and limits of cheap fields}\label{sec:zeroset}
This section and the next four determine all convex bodies in $\R^4$ whose relaxed cost vanishes. They do not use \cref{sec:closure}.
\begin{theorem}[Closure in $\R^4$]\label{thm:closure}
Let $K\in\cK_{A,v_0}$ be a convex body in $\R^4$. Then $\Fbar_3(K)=0$ if and only if $K$ is a compatible polytope. In that case there are $K_\rho\in\cK^\infty_{A,v_0}$ with $K_\rho\to K$ and $\FF_3(\partial K_\rho)\le C_K\rho$.
\end{theorem}
With \cref{thm:families}, the zero set of $\Fbar_3$ on $\cK_{A,v_0}$ consists exactly of the members of the three families. Sufficiency and the rate are \cref{prop:recovery}. The proof of necessity is completed in \cref{sec:p3-closure-end}; its plan is as follows.

\paragraph{Plan} Let $K_j\to K$ be smooth convex bodies which carry admissible fields $U_j$ with $J_\omega(U_j;\partial K_j)\to0$. The covariant derivatives of the tensors of these fields tend to zero, but the connections of the surfaces do not converge, because the second fundamental forms do not. What can be controlled is the following. In a frame that is determined by the unit normal alone, the connection form is bounded by the second fundamental form; and if the normals stay close to a great circle, there is such a frame in which it is small compared with the second fundamental form (\cref{lem:gaussframe}). This is enough for a limit.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The tensors of the fields $U_j$ have a limit, a field of cubic classes on $\partial K$, and this field is parallel in a weak sense which refers to $K$ alone (\cref{prop:limitfield}).
\item Such a field forces $\partial K$ to be intrinsically flat near every point whose normal cone has dimension at most two, and it provides there local isometries into $\R^3$ whose transition maps are translations composed with elements of $G_3$ (\cref{thm:p3-flatchart}). We call this the \emph{atlas property}. The tangent cones of $K$ inherit it (\cref{prop:atlas0}).
\item At a point whose normal cone has dimension three, the boundary of the tangent cone is the product of a line and a two-dimensional cone, and the transition maps allow only five values of the cone angle. At a point whose normal cone has dimension four, the link of the tangent cone is a branched covering of the sphere $S^2/G_3$. There are finitely many possibilities, and it follows that there are finitely many such points (\cref{sec:p3-singular}).
\item An intrinsically flat piece of $\partial K$ carries no second curvature measure, even though $\partial K$ is not smooth (\cref{prop:flatsigma}). So this measure lives on the points of rank three, with a density that takes finitely many values. A balance identity for the measure then forces these points to form straight segments, and $K$ is the convex hull of its finitely many points of rank four (\cref{sec:p3-straight}).
\end{enumerate}
Steps (2) to (4) concern a single convex body. They are organised as in the last part of the particle argument of the Unified edition \cite[Sect.~6]{OKU}. There the field of step~(1) is the limit of the lattice orientations of particle configurations; here it is the limit of the fields $U_j$ themselves, so that no particles enter. In step~(4) the source uses a statement of Lebedeva and Petrunin on the curvature of smoothings of Alexandrov spaces \cite[Claim~4.9]{LP}; \cref{prop:flatsigma}, which is proved here directly, makes it unnecessary. \Cref{part:p3} applies steps (2) to (4) again, to the limits of particle configurations on moving shells (\cref{sec:p3-moving}).

\subsection{Convex graphs and gauges}\label{sec:p3-gauges}
From here on the graph functions are convex, and the bodies lie above their graphs: the charts are those of \cref{sec:converging,sec:closure} with the axis reversed. This subsection fixes the notation for one convex graph.

\paragraph{The graph} Throughout this section and the next, $\mathsf B\subset\R^3$ is an open ball and $f$ a convex function on a convex neighbourhood of $\overline{\mathsf B}$ with Lipschitz constant at most $M$; $\Lambda_M=\sqrt{1+M^2}$. For $q\in\R^3$ let
\[
 X(q)=\begin{pmatrix}I\\ q^\top\end{pmatrix}\in\R^{4\times3},\qquad\nu(q)=\frac{(-q,1)}{\sqrt{1+|q|^2}}\in\R^4,
\]
and let
\[
 \Phi(y)=(y,f(y)),\qquad p=\nabla f,\qquad\lambda=\Delta f .
\]
Thus $D\Phi=X(p)$ where $f$ is differentiable, $X(q)^\top X(q)=I+qq^\top$, the vector $\nu(q)$ is the unit vector orthogonal to the range of $X(q)$ with positive last component, $\det(X(q),\nu(q))>0$, and the map $q\mapsto\nu(q)$ has a differential of norm at most one, so that it does not increase distances, also if the sphere carries its geodesic distance. The subdifferential $\partial f(y)$ is a nonempty compact convex subset of $\overline B(0,M)$, and $\partial f(\mathcal W)$ denotes the union of the sets $\partial f(y)$, $y\in\mathcal W$. The \emph{rank} of the point $\Phi(y)$ is $1+\dim\partial f(y)$; this is the dimension of the normal cone of the epigraph at $\Phi(y)$, which is the cone over the vectors $(q,-1)$, $q\in\partial f(y)$. The \emph{intrinsic distance} $d_f(y,y')$ of two points of $\mathsf B$ is the infimum of the lengths of the curves $\Phi\circ\gamma$ for the Lipschitz curves $\gamma$ in $\mathsf B$ from $y$ to $y'$.
\begin{lemma}[The gradient of a convex function]\label{lem:p3-convexbv}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $p\in BV(\mathsf B;\R^3)$, $|p|\le M$, the derivative $Dp=D^2f$ is a measure with values in the symmetric positive semidefinite matrices, $|D^2f|\le\lambda$, and $\lambda(B(y,r))\le4\pi Mr^2$ for every ball $B(y,r)\subset\mathsf B$. Consequently $\lambda(\mathsf A)\le16M\,\HH^2(\mathsf A)$ for all Borel sets $\mathsf A\subset\mathsf B$.
\item \textup{(Semicontinuity.)} For every $y\in\mathsf B$ and $\eta>0$ there is $r>0$ such that $\partial f(z)$ lies in the $\eta$-neighbourhood of $\partial f(y)$ for all $z\in B(y,r)$. If convex functions $f_n$ with Lipschitz constants at most $M$ converge to $f$ uniformly on a neighbourhood of $\overline{\mathsf B}$, then for every compact set $\mathsf P\subset\mathsf B$ and every $\eta>0$ there are $r>0$ and $n_0$ such that for $n\ge n_0$ and all $z$ within $r$ of $\mathsf P$ the set $\partial f_n(z)$ lies in the $\eta$-neighbourhood of $\partial f(\mathsf P)$; and $\nabla f_n\to\nabla f$ almost everywhere.
\item \textup{(Jumps.)} The set of the points of approximate discontinuity of $p$ is $\{y:\dim\partial f(y)\ge1\}$, and its jump set is $J_p=\{y:\dim\partial f(y)=1\}$. For $y\in J_p$ the set $\partial f(y)$ is a segment $[p^-(y),p^+(y)]$; its end points are the one-sided approximate limits of $p$, and $p^+-p^-=|p^+-p^-|\,\xi$, where $\xi$ is the unit normal of the jump which points to the side of $p^+$. The set $\{\dim\partial f\ge2\}$ is null for $\HH^2$ and for $\lambda$, and the part of $\lambda$ on $J_p$ is $|p^+-p^-|\,\HH^2\res J_p$.
\item \textup{(Paths.)} Let $\gamma\colon[0,1]\to\mathsf B$ be a Lipschitz curve. For almost every $s$ and every $q\in\partial f(\gamma(s))$, $(f\circ\gamma)'(s)=q\cdot\gamma'(s)$. If $\tau_k\to0$ in $\R^3$, the lengths of the curves $\Phi\circ(\gamma+\tau_k)$ converge to the length of $\Phi\circ\gamma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The second derivatives of a convex function are measures, and the matrix $D^2f$ of these measures is symmetric and positive semidefinite \cite[Ch.~6]{EG}. Write $D^2f=\Theta\,|D^2f|$ with a field $\Theta$ of symmetric positive semidefinite matrices of Euclidean norm one. The trace of such a matrix is at least its norm, so $\lambda=\operatorname{tr}\Theta\,|D^2f|\ge|D^2f|$. For mollifications $f_\epsilon$, which are convex with Lipschitz constants at most $M$, the divergence theorem gives $\int_{B(y,r)}\Delta f_\epsilon=\int_{\partial B(y,r)}\partial_nf_\epsilon\,\dd\HH^2\le4\pi Mr^2$, and $\Delta f_\epsilon\to\lambda$ weakly; this gives the bound for open balls, and for closed balls by approximation from outside. The last assertion follows from the density bound $\lambda(B(y,r))\le4M\cdot\pi r^2$ \cite[Thm.~2.56]{AFP}.

(b) Let $z_n\to y$ in $\mathsf B$ and $q_n\in\partial f_n(z_n)$ with $q_n\to q$, where $f_n\to f$ uniformly near $\overline{\mathsf B}$ (for the first assertion $f_n=f$). Passing to the limit in $f_n(w)\ge f_n(z_n)+q_n\cdot(w-z_n)$ gives $f(w)\ge f(y)+q\cdot(w-y)$ for all $w$ near $\overline{\mathsf B}$, that is, $q\in\partial f(y)$. As the subgradients are bounded by $M$, both assertions on neighbourhoods follow by contradiction. If $f$ is differentiable at $y$, then $\partial f(y)=\{\nabla f(y)\}$, and every sequence $q_n\in\partial f_n(y)$ converges to $\nabla f(y)$; this holds for almost every $y$.

(c) Let $y\in\mathsf B$ and $\mathsf h(v)=\max\{q\cdot v:\ q\in\partial f(y)\}$, the directional derivative of $f$ at $y$ \cite[Sect.~1.5]{Sch}. The convex functions $f_r(v)=(f(y+rv)-f(y))/r$ decrease to $\mathsf h(v)$ as $r\downarrow0$, uniformly on $\overline B(0,1)$ by Dini's theorem. Let $r_k\downarrow0$. For almost every $v\in B(0,1)$ the function $\mathsf h$ is differentiable at $v$ and $p(y+r_kv)$ is defined for all $k$; it is a subgradient of $f_{r_k}$ at $v$, and by the argument of (b) every limit point of these subgradients is a subgradient of $\mathsf h$ at $v$. So $p(y+r_kv)\to\nabla\mathsf h(v)$ for almost every $v$, boundedly, hence in $L^1(B(0,1))$. Where it exists, $\nabla\mathsf h(v)$ is the point of $\partial f(y)$ at which $q\cdot v$ is largest. If $\partial f(y)$ is a point $q$, then $\nabla\mathsf h\equiv q$ and $y$ is a point of approximate continuity of $p$. If $\partial f(y)$ is a segment $[p^-,p^+]$ of positive length and $\xi=(p^+-p^-)/|p^+-p^-|$, then $\nabla\mathsf h=p^\pm$ on $\{\pm\xi\cdot v>0\}$, so $y$ is an approximate jump point with the traces $p^\pm$ and the normal $\xi$ \cite[Def.~3.67]{AFP}. If $\dim\partial f(y)\ge2$, then $\nabla\mathsf h$ is not almost everywhere equal to a function with at most two values, in particular not to a function which is constant on each of two complementary half balls, because $\mathsf h$ is the support function of the closed convex hull of the essential values of its gradient; so $y$ is a point of approximate discontinuity which is not a jump point. The set of these points is $\HH^2$-null by the theorem of Federer and Vol'pert \cite[Thm.~3.78]{AFP}, hence $\lambda$-null by (a). The part of $D^2f$ on $J_p$ is $(p^+-p^-)\otimes\xi\,\HH^2\res J_p$ by \ref{bv:structure}, and its trace is $|p^+-p^-|\,\HH^2\res J_p$.

(d) Let $s$ be a point at which $\gamma$ and $f\circ\gamma$ are differentiable, and $q\in\partial f(\gamma(s))$. From $f(\gamma(s+\epsilon))\ge f(\gamma(s))+q\cdot(\gamma(s+\epsilon)-\gamma(s))$ for $\epsilon>0$ and for $\epsilon<0$ we get $(f\circ\gamma)'(s)\ge q\cdot\gamma'(s)$ and the reverse inequality. For the second assertion let $\gamma_k=\gamma+\tau_k$. For almost every $s$ the first assertion holds for $\gamma$ and for all $\gamma_k$ at $s$. For such $s$ choose $q_k\in\partial f(\gamma_k(s))$; then $(f\circ\gamma_k)'(s)=q_k\cdot\gamma'(s)$, every limit point of the sequence $q_k$ lies in $\partial f(\gamma(s))$ by (b), and therefore $(f\circ\gamma_k)'(s)\to(f\circ\gamma)'(s)$. The speeds $(|\gamma'|^2+((f\circ\gamma_k)')^2)^{1/2}$ are bounded by $\Lambda_M|\gamma'|$, so the lengths converge by dominated convergence.
\end{proof}
The \emph{diffuse part} of the derivative of a function of bounded variation is the sum $D^{\rm d}=D^a+D^c$ of its absolutely continuous part and its Cantor part. It vanishes on the sets that are $\sigma$-finite for $\HH^2$ \ref{bv:structure}. The diffuse part of $D^2f$ is a symmetric matrix of measures, because $D^2f$ and its part on $J_p$ are symmetric. The approximate limit of a function $u$ is written $\tilde u$; it is defined outside the set of approximate discontinuity, hence almost everywhere with respect to every diffuse derivative.

\paragraph{Gauges} Let $\mathcal U\subset\R^3$ be a convex open set of slopes. A \emph{gauge} on $\mathcal U$ is a smooth map $J\colon\mathcal U\to\R^{4\times3}$ such that the columns of $J(q)$ form an orthonormal basis of $\nu(q)^\perp$ with $\det(J(q),\nu(q))>0$. Its \emph{coframe} and its \emph{connection} are
\[
 E(q)=J(q)^\top X(q)\in\R^{3\times3},\qquad\Omega(q)[\dot q]=J(q)^\top D_{\dot q}J(q)\qquad(\dot q\in\R^3);
\]
the matrix $\Omega(q)[\dot q]$ is skew, because $J^\top J=I$. Matrices carry the Euclidean norm, the square root of the sum of the squares of the entries, which does not change under multiplication by orthogonal matrices; and $|\Omega(q)|$ denotes the norm of the linear map $\dot q\mapsto\Omega(q)[\dot q]$. For $q^-,q^+\in\R^3$ let $U(q^-,q^+)\in\SO(4)$ be the rotation which maps $\nu(q^-)$ to $\nu(q^+)$ and is the identity on the orthogonal complement of the plane of these two vectors, with $U=I$ if $q^+=q^-$; the two vectors are never opposite. For $q^\pm\in\mathcal U$ the \emph{unfolding} is
\[
 Q(q^-,q^+)=J(q^+)^\top U(q^-,q^+)\,J(q^-) .
\]
Let $\mathsf Q_0(v)=\sum_jv_j^4=\langle\tau_3,v^{\otimes4}\rangle$ on $\R^3$. A \emph{frame} of the hyperplane $\nu(q)^\perp$ is a matrix $\mathsf W\in\R^{4\times3}$ whose columns form an orthonormal basis of this hyperplane with $\det(\mathsf W,\nu(q))>0$; its \emph{quartic} is the form $w\mapsto\mathsf Q_0(\mathsf W^\top w)$ on $\R^4$, which depends only on the class of the frame modulo $G_3$ and determines this class (\cref{lem:stab}). The frames of $\nu(q)^\perp$ are the matrices $J(q)R^\top$, $R\in\SO(3)$, and the quartic $\mathcal P$ of $J(q)R^\top$ satisfies
\begin{equation}\label{eq:p3-pullback}
 \mathcal P(J(q)v)=\mathsf Q_0(Rv)\quad(v\in\R^3),\qquad\mathcal P(X(q)a)=\mathsf Q_0\big(R\,E(q)a\big)\quad(a\in\R^3).
\end{equation}
We write $P(R)$ for the form $v\mapsto\mathsf Q_0(Rv)$ on $\R^3$ and $J(q)^*\mathcal P=P(R)$. Quartic forms are identified with symmetric tensors; then $P(R)=\sum_j(R^\top e_j)^{\otimes4}$ is the tensor $T_3(R^\top)$ of \cref{sec:classes}, and $P$ is a covering of $\SO(3)$ onto the orbit $\cO_3$ whose fibres are the cosets $G_3R$ (\cref{lem:stab}). The second identity in \eqref{eq:p3-pullback} holds because $X(q)a=J(q)E(q)a$.
\begin{lemma}[Gauge calculus]\label{lem:p3-gauge}
Let $J$ be a gauge on $\mathcal U$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $E^\top E=I+qq^\top$ and $\det E=(1+|q|^2)^{1/2}$. For every $\dot q\in\R^3$
\begin{equation}\label{eq:p3-gaugeid}
 \Omega(q)[\dot q]\,E(q)+D_{\dot q}E(q)=J(q)^\top e_4\,\dot q^\top .
\end{equation}
\item $Q(q^-,q^+)\in\SO(3)$, $|Q(q^-,q^+)-I|\le|q^+-q^-|\,\sup|\Omega|$, the supremum being over the segment from $q^-$ to $q^+$, and
\begin{equation}\label{eq:p3-unfold}
 Q(q^-,q^+)\,E(q^-)a=E(q^+)a\qquad\text{for all }a\in\R^3\text{ with }a\cdot(q^+-q^-)=0 .
\end{equation}
\item Let $J'$ be a second gauge on $\mathcal U$ and $O=J^\top J'$, so that $J'=JO$ with a smooth map $O\colon\mathcal U\to\SO(3)$. Then
\[
 E'=O^\top E,\qquad\Omega'=O^\top\Omega\,O+O^\top DO,\qquad Q'(q^-,q^+)=O(q^+)^\top Q(q^-,q^+)\,O(q^-),
\]
$|D_{\dot q}O|\le(|\Omega(q)|+|\Omega'(q)|)\,|\dot q|$, and the frame $J(q)R^\top$ is the frame $J'(q)(RO(q))^\top$.
\item \textup{(Line gauges.)} Let $l\subset\R^3$ be an affine line, $C$ the great circle which contains the normals $\nu(q)$, $q\in l$, with an orientation, $n_0$ a point of $C$, and $\mathsf b\in\R^{4\times3}$ a matrix whose columns form an orthonormal basis of $n_0^\perp$ with $\det(\mathsf b,n_0)>0$. With the map $\Gamma_C$ of \cref{lem:gaussframe} for $n=4$, the map $J_l(q)=\Gamma_C(\nu(q))\,\mathsf b$ is a gauge on $\mathcal U_l=\{q:\dist(q,l)<1\}$, and
\[
 |\Omega_l(q)[\dot q]|\le C_0\,\dist(q,l)\,|\dot q| ,
\]
where $C_0$ is an absolute constant. A gauge of this form is a \emph{line gauge} of $l$. Two line gauges of the same line, for any choices of the orientation, of $n_0$ and of $\mathsf b$, differ by a constant rotation: $J_l'=J_lO$ with a constant $O\in\SO(3)$.
\item \textup{(A global gauge.)} There is a gauge $J_\circ$ on $\mathcal U=\R^3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $JJ^\top$ is the orthogonal projection onto $\nu^\perp$, which contains the range of $X$; so $E^\top E=X^\top JJ^\top X=X^\top X$. Moreover $(X,\nu)=(J,\nu)\operatorname{diag}(E,1)$, the two matrices $(X,\nu)$ and $(J,\nu)$ have positive determinants, and $\det(E)^2=\det(I+qq^\top)=1+|q|^2$. For \eqref{eq:p3-gaugeid}, $D_{\dot q}E=(D_{\dot q}J)^\top X+J^\top D_{\dot q}X$ and $D_{\dot q}X=e_4\dot q^\top$. From $I=JJ^\top+\nu\nu^\top$ and $(D_{\dot q}J)^\top J=-J^\top D_{\dot q}J$ we get $(D_{\dot q}J)^\top=-\Omega[\dot q]J^\top+(D_{\dot q}J)^\top\nu\nu^\top$, and $\nu^\top X=0$; hence $(D_{\dot q}J)^\top X=-\Omega[\dot q]E$.

(b) Let $q(t)=q^-+t(q^+-q^-)$. The vectors $(-q(t),1)$ lie in one plane, so the normals $\nu(q(t))$ move on an arc of a great circle of length less than $\pi$, and $U(t)=U(q^-,q(t))$ is the rotation in this plane by the angle from $\nu(q^-)$ to $\nu(q(t))$. With $\nu=\nu(q(t))$ it satisfies $\dot U=(\dot\nu\nu^\top-\nu\dot\nu^\top)U$. Let $Q(t)=J(q(t))^\top U(t)J(q^-)$. Since $\nu^\top UJ(q^-)=(J(q^-)^\top\nu(q^-))^\top=0$ and $J^\top\nu=0$, the term with $\dot U$ vanishes, and as in (a)
\[
 \dot Q=(D_{\dot q}J)^\top UJ(q^-)=-\Omega(q(t))[\dot q]\,Q,\qquad Q(0)=I .
\]
So $Q(t)\in\SO(3)$, and $|Q(1)-I|\le\int_0^1|\Omega(q(t))[\dot q]|\,\dd t$. Let $a\cdot(q^+-q^-)=0$. Then $X(q^-)a=X(q^+)a=:u$ is orthogonal to $\nu(q^-)$ and to $\nu(q^+)$, so $Uu=u$, and $J(q^\pm)E(q^\pm)a=X(q^\pm)a=u$. Hence $QE(q^-)a=J(q^+)^\top Uu=J(q^+)^\top u=E(q^+)a$.

(c) The columns of $J$ and of $J'$ are positive orthonormal bases of the same hyperplane, so $O\in\SO(3)$ and $J'=JJ^\top J'=JO$. The formulas for $E'$ and $Q'$ are immediate, and $\Omega'=O^\top J^\top(DJ\,O+J\,DO)$. Hence $|DO|=|O^\top DO|\le|\Omega'|+|\Omega|$. Finally $J'(RO)^\top=JOO^\top R^\top$.

(d) The vectors $(-q,1)$, $q\in l$, span a plane, so the normals $\nu(q)$, $q\in l$, lie on one great circle $C$. If $\dist(q,l)<1$, then $\nu(q)$ is at geodesic distance less than $1$ from $C$, because $\nu$ does not increase distances; so $\nu(q)$ lies in the domain $\mathcal N_C$ of $\Gamma_C$, and $J_l(q)$ is a gauge, since $\Gamma_C(n)\in\SO(4)$ maps $n_0$ to $n$. Its connection is $\Omega_l(q)[\dot q]=\mathsf b^\top\Gamma_C^{-1}D\Gamma_C[D\nu(q)\dot q]\,\mathsf b=\mathfrak a_{\nu(q)}(D\nu(q)\dot q)$ in the notation of \cref{lem:gaussframe}(c). As shown in the proof of that lemma, the map $n\mapsto\mathfrak a_n$ is smooth on $\mathcal N_C$ and vanishes on $C$; so $|\mathfrak a_n(v)|\le C_0\,\dist(n,C)\,|v|$ for the unit vectors $n$ at distance at most $1$ from $C$ and the vectors $v$ tangent to the sphere at $n$. Since $\dist(\nu(q),C)\le\dist(q,l)$ and $|D\nu(q)\dot q|\le|\dot q|$, this gives the bound for $\Omega_l$. The constant $C_0$ does not depend on the line: for a rotation $g$ of $\R^4$ the map of the circle $gC$ with the base point $gn_0$ is $n\mapsto g\Gamma_C(g^{-1}n)g^{-1}$, so the constants of \cref{lem:gaussframe}(c) are the same for all great circles. The rotation $R_C(n_0\to n)$ in the plane of $C$ which maps $n_0$ to $n$ does not depend on the orientation of $C$. For another base point $n_0'\in C$ and another basis $\mathsf b'$ we have $R_C(n_0'\to n)=R_C(n_0\to n)\,R_C(n_0'\to n_0)$ for $n\in C$; so the map $\Gamma_C$ for the base point $n_0'$ is $n\mapsto\Gamma_C(n)R_C(n_0'\to n_0)$, and the new gauge is $J_lO$ with the constant rotation $O=\mathsf b^\top R_C(n_0'\to n_0)\,\mathsf b'$.

(e) Let $C$ be the great circle through $e_4=\nu(0)$ and $e_1$, $n_0=e_4$ and $\mathsf b=(e_1,e_2,e_3)$. For every $q\in\R^3$ the last component of $\nu(q)$ is positive, so $\nu(q)$ is not orthogonal to the plane of $C$ and belongs to $\mathcal N_C$. As in (d), $J_\circ(q)=\Gamma_C(\nu(q))\,\mathsf b$ is a gauge, now on all of $\R^3$.
\end{proof}
A line gauge is always understood on the domain $\mathcal U_l$; by the last assertion of \textup{(d)} the choices in its construction do not matter for what follows.

\subsection{Parallel fields as limits of cheap fields}\label{sec:limitfield}
\begin{definition}[Parallel cubic tensor fields]\label{def:p3-parallel}
A \emph{cubic tensor field} on the graph of $f$ is a measurable map $\mathcal P$ from $\mathsf B$ into the quartic forms on $\R^4$ such that for almost every $y$ the form $\mathcal P(y)$ is the quartic of a frame of $\nu(p(y))^\perp$. For a gauge $J$ on $\mathcal U$ and an open set $\mathcal W\subset\mathsf B$ with $\partial f(\mathcal W)\subset\mathcal U$ let $T_J(y)=J(p(y))^*\mathcal P(y)$; this is a measurable map which is defined for almost every $y\in\mathcal W$ and has its values in the orbit $\cO_3$. The field $\mathcal P$ is \emph{parallel}, with the constants $\delta_0\in(0,1]$ and $C_{\mathsf H}$, if for every affine line $l\subset\R^3$, every $\delta\in(0,\delta_0]$ and every open set $\mathcal W\subset\mathsf B$ with $\partial f(\mathcal W)\subset\{q:\dist(q,l)<\delta\}$
\begin{equation}\label{eq:p3-gaugebv}
 T_{J_l}\in BV_{\rm loc}(\mathcal W),\qquad|DT_{J_l}|\le C_{\mathsf H}\,\delta\,\lambda\quad\text{on }\mathcal W .
\end{equation}
\end{definition}
The condition does not depend on the choice of the line gauge: another choice replaces $T_{J_l}=P(R)$ by $P(RO)$ with a constant rotation $O$ (\cref{lem:p3-gauge}(c),(d)), which is the image of $T_{J_l}$ under a fixed linear isometry of the space of the tensors. As $T_{J_l}$ is bounded and $\lambda(\mathsf B)<\infty$ (\cref{lem:p3-convexbv}(a)), the condition \eqref{eq:p3-gaugebv} implies $T_{J_l}\in BV(\mathcal W)$. In words: in a gauge that is parallel along a line of slopes, the variation of the tensor is at most a constant times $\delta\lambda$, where $\lambda$ measures the bending of the graph and $\delta$ the deviation of the slopes from the line. On a smooth graph with a field of classes that is parallel for the Levi-Civita connection this holds with $C_{\mathsf H}=C\,C_0$, because the components of the field in the gauge satisfy $DR=R\,\Omega(p)[Dp]$ and $|D^2f|\le\lambda$.
\begin{proposition}[Limits of cheap fields]\label{prop:limitfield}
Let $f_j$, $f$ be convex functions on a convex neighbourhood of $\overline{\mathsf B}$ with Lipschitz constants at most $M$, the functions $f_j$ of class $C^\infty$, such that $f_j\to f$ uniformly. Let $M_j=\Phi_j(\mathsf B)$, $\Phi_j(y)=(y,f_j(y))$, be the graph of $f_j$ over $\mathsf B$ with the induced metric, oriented so that the frames of $\nu(\nabla f_j)^\perp$ are positive, and let $U_j\in\cA_3(M_j)$ with
\[
 \int_{J_{U_j}}\theta_{U_j}\,\dd\HH^2\longrightarrow0 .
\]
Let $\mathcal P_j(y)$ be the quartic of a frame in the class $U_j(\Phi_j(y))$. Then a subsequence of $\mathcal P_j$ converges almost everywhere in $\mathsf B$ to a cubic tensor field $\mathcal P$ on the graph of $f$, and $\mathcal P$ is parallel, with $\delta_0=\frac12$ and with an absolute constant $C_{\mathsf H}$.
\end{proposition}
\begin{proof}
Let $p_j=\nabla f_j$ and $\lambda_j=\Delta f_j$, regarded as a density or as a measure.

\emph{Step 1: the derivative in a gauge.} Let $J$ be a gauge on $\mathcal U$ and $\mathcal W\subset\mathsf B$ an open set with $p_j(\mathcal W)\subset\mathcal U$. The columns of $J(p_j)$ are a smooth positive orthonormal frame of $M_j$ over $\mathcal W$. The Levi-Civita derivative is the tangential part of the derivative in $\R^4$; so the connection form of this frame is, in the coordinates $y$,
\[
 A_a=J(p_j)^\top\partial_a\big(J(p_j)\big)=\Omega(p_j)[\partial_ap_j]\qquad(a=1,2,3).
\]
For a frame $\mathsf W=J(p_j)Q$ in the class of $U_j$, the components of the tensor $T_3(U_j)$ in the frame $J(p_j)$ are the form $v\mapsto\mathsf Q_0(Q^\top v)$, which is $J(p_j)^*\mathcal P_j$ by \eqref{eq:p3-pullback}. We write $T^j_J$ for this map on $\mathcal W$. By \cref{def:admissible}, $DT^j_J$ has no Cantor part, its absolutely continuous part is $-\rho_{3*}(A_a)T^j_J\,\LL^3$, $a=1,2,3$, and its jump part is at most $C\theta_{U_j}\HH^2$ on the projection of $J_{U_j}$, by \cref{lem:compare}. The projection of $M_j$ onto $\mathsf B$ does not increase $\HH^2$, and $|D^2f_j|\le\lambda_j$. Hence, for every open set $V\subset\mathcal W$,
\begin{equation}\label{eq:limitfield}
 |DT^j_J|(V)\ \le\ C\,\sup_{V}|\Omega(p_j)|\ \lambda_j(V)+C\int_{J_{U_j}}\theta_{U_j}\,\dd\HH^2
\end{equation}
with an absolute constant $C$.

\emph{Step 2: compactness.} Let $J_\circ$ be the gauge on $\R^3$ of \cref{lem:p3-gauge}(e) and $T^j_\circ=J_\circ(p_j)^*\mathcal P_j$. The slopes $p_j$ lie in $\overline B(0,M)$, where the connection of $J_\circ$ is bounded, and the numbers $\lambda_j(\mathsf B)$ are bounded by \cref{lem:p3-convexbv}(a). By \eqref{eq:limitfield} the maps $T^j_\circ$, whose values lie in the compact orbit $\cO_3$, are bounded in $BV(\mathsf B)$. By \ref{bv:compact} a subsequence, which we do not relabel, converges almost everywhere to a measurable map $T_\circ$ with values in $\cO_3$. By \cref{lem:p3-convexbv}(b), $p_j\to p$ almost everywhere. Now $\mathcal P_j(y)(w)=T^j_\circ(y)\big(J_\circ(p_j(y))^\top w\big)$ for $w\in\R^4$. So $\mathcal P_j$ converges almost everywhere to
\[
 \mathcal P(y)(w)=T_\circ(y)\big(J_\circ(p(y))^\top w\big),
\]
and $\mathcal P(y)$ is the quartic of a frame of $\nu(p(y))^\perp$: of $J_\circ(p(y))R^\top$, if $T_\circ(y)=P(R)$.

\emph{Step 3: the limit is parallel.} Let $l$, $\delta\in(0,\frac12]$ and $\mathcal W$ be as in \cref{def:p3-parallel}, and let $V$ be an open set whose closure is a compact subset of $\mathcal W$. By \cref{lem:p3-convexbv}(b) the set $\partial f(\overline V)$ is compact; it lies in the open set $\{\dist(\cdot,l)<\delta\}$, and by the same lemma $p_j(V)$ lies in this open set for all large $j$. There the connection of the line gauge $J_l$ is at most $C_0\delta$ (\cref{lem:p3-gauge}(d)). The maps $J_l(p_j)^*\mathcal P_j$ converge almost everywhere on $V$ to $T_{J_l}=J_l(p)^*\mathcal P$. The nonnegative measures $\lambda_j$ converge weakly to $\lambda$, because $f_j\to f$ uniformly. By the lower semicontinuity of the variation and \eqref{eq:limitfield},
\[
 |DT_{J_l}|(V)\ \le\ \liminf_{j\to\infty}|D(J_l(p_j)^*\mathcal P_j)|(V)\ \le\ C\,C_0\,\delta\,\limsup_{j\to\infty}\lambda_j(\overline V)\ \le\ C\,C_0\,\delta\,\lambda(\overline V).
\]
So $T_{J_l}\in BV_{\rm loc}(\mathcal W)$. A compact set $\mathsf K\subset\mathcal W$ has open neighbourhoods $V$ whose closures decrease to $\mathsf K$; hence $|DT_{J_l}|(\mathsf K)\le CC_0\delta\,\lambda(\mathsf K)$, and the inequality of measures \eqref{eq:p3-gaugebv} holds with $C_{\mathsf H}=CC_0$.
\end{proof}

\section{Flat charts from a parallel field}\label{sec:p3-flatchart}
A parallel field on a convex graph forces the graph to be intrinsically flat wherever the normal cones have dimension at most two, and its values become constant in suitable charts. This is a statement about one convex function $f$ and one field on its graph; the notation is that of \cref{sec:p3-gauges}.
\begin{theorem}[Flat charts]\label{thm:p3-flatchart}
Let $\mathcal P$ be a parallel cubic tensor field on the graph of $f$ over $\mathsf B$, and $y_0\in\mathsf B$ a point of rank at most two, that is, $\dim\partial f(y_0)\le1$. There are a ball $B=B(y_0,r)\subset\mathsf B$ and a map $F\colon B\to\R^3$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $F$ is a homeomorphism of $B$ onto an open set, Lipschitz with its inverse, and $\det DF>0$ almost everywhere.
\item $|F(y)-F(y')|=d_f(y,y')$ for all $y,y'\in B$.
\item $\mathsf Q_0\big(DF(y)a\big)=\mathcal P(y)\big(X(p(y))a\big)$ for almost every $y\in B$ and all $a\in\R^3$.
\end{enumerate}
If $F'\colon B'\to\R^3$ has the properties \textup{(a)--(c)} on another ball $B'\subset\mathsf B$, then on the convex set $B\cap B'$ we have $F'=gF+c$ with $g\in G_3$ and $c\in\R^3$.
\end{theorem}
The proof uses three lemmas. The first lifts a tensor field with small variation to a field of rotations.
\begin{lemma}[Lifting]\label{lem:p3-lift}
There are absolute constants $\vartheta_1>0$ and $C$ with the following property. Let $B\subset\R^3$ be an open ball, $\lambda$ a nonnegative Radon measure on $B$ such that $\lambda(B')\le\Lambda_0\rho^2$ for all balls $B'\subset B$ of radius $\rho$, and $T\in BV(B;\cO_3)$ with $|DT|\le\kappa\lambda$, where $\kappa\Lambda_0\le\vartheta_1$. Then there is $R\in BV(\frac12B;\SO(3))$, on the concentric ball of half the radius, with
\begin{equation}\label{eq:p3-lift}
 P(R)=T\quad\text{almost everywhere},\qquad|DR|\le C\,|DT|\quad\text{on }\tfrac12B .
\end{equation}
If $R,R'\in BV(B'';\SO(3))$ on a ball $B''$ satisfy $P(R)=P(R')$ almost everywhere and $|R^+-R^-|<1$, $|R'^+-R'^-|<1$ at $\HH^2$-almost all points of their jump sets, then $R'=gR$ with a constant $g\in G_3$.
\end{lemma}
\begin{proof}
\emph{Existence.} Let $c$ be the centre and $\mathsf r$ the radius of $B$, let $\mathsf k_t(z)=t^{-3}\mathsf k_1(z/t)$ with a smooth function $\mathsf k_1\ge0$ supported in $B(0,1)$ of integral one, and $T_t=T*\mathsf k_t$ on $\{z\in B:\dist(z,\partial B)>t\}$. Let $|z-c|<\mathsf r/2$ and $0<t<\mathsf r/2$, and let $\bar T$ be the mean of $T$ over $B(z,t)$. By the Poincar\'e inequality \ref{bv:compact},
\[
 \int_{B(z,t)}|T-\bar T|\le Ct\,|DT|(B(z,t))\le Ct\,\kappa\,\lambda(B(z,t))\le C\kappa\Lambda_0t^3 .
\]
Hence $|T_t(z)-\bar T|\le C\kappa\Lambda_0$, and there is a point of $B(z,t)$ at which $T$ lies in $\cO_3$ and differs from $\bar T$ by at most $C\kappa\Lambda_0$. So $\dist(T_t(z),\cO_3)\le C\kappa\Lambda_0\le C\vartheta_1$. The orbit $\cO_3$ is a compact submanifold of the space of the tensors; let $\vartheta_1$ be so small that these points lie in a tubular neighbourhood on which the nearest-point projection $\Pi$ onto $\cO_3$ is smooth with $|D\Pi|\le2$. The map $\hat T(z,t)=\Pi(T_t(z))$ is continuous on the convex set $\mathbb D=B(c,\mathsf r/2)\times(0,\mathsf r/2)$, with values in $\cO_3$. As $P\colon\SO(3)\to\cO_3$ is a covering (\cref{lem:stab}) and $\mathbb D$ is simply connected, there is a continuous map $\hat R\colon\mathbb D\to\SO(3)$ with $P\circ\hat R=\hat T$. For fixed $t$ the map $\hat R(\cdot,t)$ is smooth, being locally the composition of $\hat T(\cdot,t)$ with a smooth local inverse of $P$, and the differentials of these local inverses are bounded by an absolute constant. So for every open set $\mathcal V\subset\frac12B$
\[
 \int_{\mathcal V}|D_z\hat R(z,t)|\,\dd z\le C\int_{\mathcal V}|DT_t|\,\dd z\le C\,|DT|\big(\mathcal V+B(0,t)\big).
\]
By \ref{bv:compact} there are $t_k\downarrow0$ such that $\hat R(\cdot,t_k)$ converges in $L^1(\frac12B)$ and almost everywhere to a map $R\in BV(\frac12B;\SO(3))$. Almost everywhere $T_{t_k}\to T$, hence $P(\hat R(\cdot,t_k))=\Pi(T_{t_k})\to\Pi(T)=T$, and $P(R)=T$. By the lower semicontinuity of the variation, $|DR|(\mathcal V)\le C\,|DT|(\overline{\mathcal V}\cap B)$ for open sets $\mathcal V\subset\frac12B$; applied to open neighbourhoods of a compact set that shrink to it, this gives $|DR|\le C|DT|$ on compact sets, hence on all Borel subsets of $\frac12B$.

\emph{Uniqueness.} By \cref{lem:stab}, $g=R'R^\top$ has values in $G_3$ almost everywhere. It is of bounded variation and bounded, and it takes finitely many values. So the sets $\{g=g_0\}$, $g_0\in G_3$, have finite perimeter, the derivative of $g$ is concentrated on its jump set $J_g$, and at $\HH^2$-almost every point of $J_g$ the three functions have one-sided approximate limits on the two sides of $J_g$, with $R'^\pm=g^\pm R^\pm$ and $g^+\ne g^-$ \cite[Thm.~3.78]{AFP}; here we use that two rectifiable sets have the same approximate tangent plane at $\HH^2$-almost every common point, and $R^+=R^-$ at the points outside $J_R$. Two distinct elements of $G_3$ have distance at least $2$ in the Euclidean norm of matrices, a rotation by the angle $\theta$ having distance $2\sqrt2\sin\frac\theta2$ from the identity and the angles of the elements of $G_3$ being at least $\frac\pi2$. But $|g^+-g^-|\le|R'^+-R'^-|+|R^+-R^-|<2$. So $\HH^2(J_g)=0$, $Dg=0$, and $g$ is constant.
\end{proof}
The second lemma is the core of the argument. It shows that in a line gauge the lifted field is transported exactly along the Gauss image, without any error.
\begin{lemma}[Exact transport]\label{lem:p3-transport}
Let $\mathcal P$ be a parallel cubic tensor field with the constants $\delta_0$, $C_{\mathsf H}$. There are constants $\delta_1\in(0,\min\{\delta_0,\frac12\}]$ and $C$, depending only on $M$, $\delta_0$ and $C_{\mathsf H}$, with the following property. Let $l$ be an affine line, $0<\delta\le\delta_1$, and $B\subset\mathsf B$ an open ball with $\partial f(B)\subset\{q:\dist(q,l)<\delta\}$. Let $J=J_l$, with the coframe $E$, the connection $\Omega$ and the unfolding $Q$. Then there is $R\in BV(\frac12B;\SO(3))$ with $P(R)=J(p)^*\mathcal P$ almost everywhere and
\begin{equation}\label{eq:p3-transport}
 |DR|\le C\delta\,\lambda,\qquad D^{\rm d}R=\tilde R\,\Omega(\tilde p)\big[D^{\rm d}p\big],\qquad R^+\,Q(p^-,p^+)=R^-\ \ \HH^2\text{-a.e.\ on }J_p\cap\tfrac12B .
\end{equation}
Here $R^\pm$ are the one-sided approximate limits of $R$ on the sides of $p^\pm$; in particular the jump set of $R$ lies in $J_p$ up to an $\HH^2$-null set. The second relation means $D^{\rm d}_aR=\sum_b\tilde R\,\Omega(\tilde p)[e_b]\,D^{\rm d}_ap_b$ for $a=1,2,3$.
\end{lemma}
\begin{proof}
In this proof $C$ denotes constants depending only on $M$ and $C_{\mathsf H}$.

\emph{Step 1: a lift with small jumps.} By \cref{lem:p3-convexbv}(a) the measure $\lambda$ satisfies the hypothesis of \cref{lem:p3-lift} with $\Lambda_0=4\pi M$, and $T=T_J$ satisfies $|DT|\le C_{\mathsf H}\delta\lambda$ on $B$ by \eqref{eq:p3-gaugebv}. If $4\pi MC_{\mathsf H}\delta_1\le\vartheta_1$, \cref{lem:p3-lift} gives $R\in BV(\frac12B;\SO(3))$ with $P(R)=T$ and $|DR|\le C\delta\lambda$. The jump set $J_R$ is $\sigma$-finite for $\HH^2$, so the diffuse part of $\lambda$ vanishes on it, and by \cref{lem:p3-convexbv}(c)
\[
 |R^+-R^-|\,\HH^2\res J_R\le C\delta\,|p^+-p^-|\,\HH^2\res(J_R\cap J_p).
\]
Hence $\HH^2(J_R\setminus J_p)=0$, and $|R^+-R^-|\le C\delta|p^+-p^-|\le2MC\delta$ almost everywhere on $J_R$. At $\HH^2$-almost every point of $J_p$ the function $R$ has one-sided approximate limits $R^\pm$ on the two sides of the jump of $p$, which coincide if the point is not in $J_R$ \cite[Thm.~3.78]{AFP}.

\emph{Step 2: finer gauges.} Let $y\in\frac12B$ be a point with $\dim\partial f(y)\le1$, and $0<\eta\le\delta$. Let $l_y$ be an affine line which contains $\partial f(y)$. By \cref{lem:p3-convexbv}(b) there is $r=r(y,\eta)>0$ with $B(y,2r)\subset\frac12B$ and $\partial f(B(y,2r))\subset\{\dist(\cdot,l_y)<\eta\}$. Let $J^y=J_{l_y}$, with the connection $\Omega_y$ and the unfolding $Q_y$, and $O=J^\top J^y$, a smooth map on the intersection of the domains of the two gauges; we use it on the convex set $\mathcal U=\{\dist(\cdot,l)<\delta\}\cap\{\dist(\cdot,l_y)<\eta\}$, which contains $\partial f(B(y,2r))$ and whose closure lies in that intersection. By \cref{lem:p3-gauge}(c),(d),
\begin{equation}\label{eq:p3-Osmall}
 J^y=JO,\qquad|D_{\dot q}O|\le C_0(\delta+\eta)|\dot q|\le2C_0\delta|\dot q|\quad\text{on }\mathcal U,
\end{equation}
and $J^y(p)^*\mathcal P=P(R_y)$ with $R_y=R\,O(p)$ on $B(y,2r)$. Compositions such as $O(p)$ and $E(p)$ are understood as follows. The values of $p$, of its approximate limits and of its one-sided limits at a point $z\in B(y,2r)$ lie in $\partial f(z)$ (\cref{lem:p3-convexbv}(c)), hence in the compact set $\overline{\mathcal U}\cap\overline B(0,M)$, and $O$ is smooth on a neighbourhood of this set. We may therefore replace $O$ by a smooth map with compact support which agrees with it near this set; then $O(p)$ is of bounded variation, and the chain rule for functions of bounded variation \cite[Thm.~3.96]{AFP} applies to it. The same is understood for the coframes of line gauges below. The function $R_y$ is of bounded variation, as a product of bounded functions of bounded variation, and its jumps satisfy, almost everywhere on $J_p$,
\[
 |R_y^+-R_y^-|\le|R^+-R^-|+|O(p^+)-O(p^-)|\le(C+2C_0)\,\delta\,|p^+-p^-|\le2M(C+2C_0)\,\delta<1,
\]
if $\delta_1$ is small. On the other hand \eqref{eq:p3-gaugebv} holds for the line $l_y$, the number $\eta$ and the set $B(y,2r)$; so by \cref{lem:p3-lift} and Step~1 there is $R_y^\flat\in BV(B(y,r);\SO(3))$ with $P(R_y^\flat)=J^y(p)^*\mathcal P$, $|DR_y^\flat|\le C\eta\lambda$ and jumps smaller than $1$. By the uniqueness part of \cref{lem:p3-lift}, $R_y=gR_y^\flat$ with a constant $g\in G_3$. Therefore
\begin{equation}\label{eq:p3-Rysmall}
 |DR_y|\le C\eta\,\lambda\quad\text{on }B(y,r),\qquad|R_y^+-R_y^-|\le C\eta\,|p^+-p^-|\quad\HH^2\text{-a.e.\ on }J_p\cap B(y,r),
\end{equation}
the second inequality as in Step~1.

\emph{Step 3: the diffuse part.} On $B(y,r)$ we have $R=R_yO(p)^\top$. By the chain rule for functions of bounded variation \cite[Thm.~3.96]{AFP}, applied to the pair $(R_y,p)$,
\[
 D^{\rm d}_aR=\big(D^{\rm d}_aR_y\big)\,O(\tilde p)^\top+\tilde R_y\,\big(D_{\dot q}O(\tilde p)\big)^\top\Big|_{\dot q=D^{\rm d}_ap} .
\]
By \cref{lem:p3-gauge}(c), $O^\top D_{\dot q}O=\Omega_y[\dot q]-O^\top\Omega[\dot q]O$; this matrix is skew, so $(D_{\dot q}O)^\top=-\Omega_y[\dot q]\,O^\top+O^\top\Omega[\dot q]$. Inserting this and $\tilde R_yO(\tilde p)^\top=\tilde R$,
\[
 D^{\rm d}_aR-\tilde R\,\Omega(\tilde p)\big[D^{\rm d}_ap\big]=\Big(D^{\rm d}_aR_y-\tilde R_y\,\Omega_y(\tilde p)\big[D^{\rm d}_ap\big]\Big)\,O(\tilde p)^\top\qquad\text{on }B(y,r).
\]
Let $\mathsf m$ be the matrix-valued measure on the left-hand side, for $a=1,2,3$; it is defined on $\frac12B$ and does not depend on $y$ and $\eta$. By \eqref{eq:p3-Rysmall}, by $|\Omega_y(\tilde p)|\le C_0\eta$ on $B(y,r)$ and by $|D^{\rm d}p|\le\lambda$,
\[
 |\mathsf m|\big(B(y,r')\big)\le C\eta\,\lambda\big(B(y,r')\big)\qquad\text{for }0<r'\le r(y,\eta).
\]
Moreover $|\mathsf m|\le C\lambda$ on $\frac12B$. So $\mathsf m=\theta\lambda$ with a bounded density $\theta$, and by the differentiation theorem for Radon measures \cite[Thm.~2.22]{AFP}, $\theta(y)$ is the limit of $\mathsf m(B(y,r'))/\lambda(B(y,r'))$ as $r'\downarrow0$ for $\lambda$-almost every $y$. For $\lambda$-almost every $y$ we have $\dim\partial f(y)\le1$ (\cref{lem:p3-convexbv}(c)), and then $|\theta(y)|\le C\eta$ for every $\eta\in(0,\delta]$. Hence $\theta=0$ almost everywhere with respect to $\lambda$, and $\mathsf m=0$.

\emph{Step 4: the jumps.} Let $z\in J_p\cap B(y,r)$ be a point at which the one-sided limits $R^\pm$ exist and the second inequality of \eqref{eq:p3-Rysmall} holds. The segment $[p^-,p^+]=\partial f(z)$ lies in $\mathcal U$, so by \cref{lem:p3-gauge}(b),(c), $Q_y=O(p^+)^\top Q\,O(p^-)$ and $|Q_y-I|\le C_0\eta|p^+-p^-|$, where $Q=Q(p^-,p^+)$. With $R_y^\pm=R^\pm O(p^\pm)$,
\[
 R^+Q-R^-=\big(R_y^+Q_y-R_y^-\big)\,O(p^-)^\top,
\]
hence $|R^+Q-R^-|\le|R_y^+-R_y^-|+|Q_y-I|\le C\eta\,|p^+-p^-|$.
Every point of $J_p\cap\frac12B$ has rank two and is the centre of such a ball $B(y,r(y,\eta))$, and countably many of these balls cover $J_p\cap\frac12B$. So $|R^+Q-R^-|\le C\eta|p^+-p^-|$ holds $\HH^2$-almost everywhere on $J_p\cap\frac12B$, for every $\eta=\delta/k$, $k\in\N$. This proves the last relation of \eqref{eq:p3-transport}.
\end{proof}
The third lemma gives the injectivity of the developing map. It is proved by comparison with the development of a cylinder.
\begin{lemma}[Lower Lipschitz bound]\label{lem:p3-lowerlip}
For every $M$ there are $\delta_2\in(0,1]$ and $c_2>0$ with the following property. Let $g$ be a convex function on a convex neighbourhood of the closed unit ball $\overline B_1\subset\R^3$ with Lipschitz constant at most $M$, $l$ an affine line with $\partial g(B_1)\subset\{q:\dist(q,l)<\delta\}$, where $\delta\le\delta_2$, $E$ the coframe of a line gauge $J_l$, $R\in BV(B_1;\SO(3))$ with $|DR|\le\delta\,\Delta g$, and $F\colon B_1\to\R^3$ a Lipschitz map with $DF=R\,E(\nabla g)$ almost everywhere. Then $|F(y)-F(y')|\ge c_2$ for all $y,y'\in B_{1/2}$ with $|y-y'|\ge\frac14$.
\end{lemma}
\begin{proof}
\emph{The development of a cylinder.} Let $e$ be a unit vector, $q_0\perp e$ with $|q_0|\le M$, and $\varphi$ a convex function on an open interval $\mathsf I\ni0$ with $|\varphi'|\le2M$. For $y=te+w$, $t\in\mathsf I$, $w\perp e$, let
\[
 g_*(y)=q_0\cdot w+\varphi(t),\qquad Y_0(y)=\Big(\sigma(t),\ \mathsf G_0^{1/2}\big(w+\varphi(t)\,\mathsf q\big)\Big),\qquad\sigma(t)=\int_0^t\Big(1+\frac{\varphi'^2}{1+|q_0|^2}\Big)^{1/2},
\]
where $\mathsf G_0=I+q_0q_0^\top$ on the plane $e^\perp$, $\mathsf q=q_0/(1+|q_0|^2)$, and $\R^3$ is identified with $\R e\oplus e^\perp$ in the target. The slopes $\nabla g_*=q_0+\varphi'(t)e$ lie on the line $l_*=q_0+\R e$. With $\tau=\varphi'(t)$, where it exists, the matrix of $DY_0$ in the splitting $\R e\oplus e^\perp$ is
\[
 \mathsf E_0(\tau)=\begin{pmatrix}(1+\tau^2/(1+|q_0|^2))^{1/2}&0\\ \tau\,\mathsf G_0^{1/2}\mathsf q&\mathsf G_0^{1/2}\end{pmatrix},\qquad\mathsf E_0(\tau)^\top\mathsf E_0(\tau)=\begin{pmatrix}1+\tau^2&\tau q_0^\top\\ \tau q_0&\mathsf G_0\end{pmatrix}=I+\nabla g_*\nabla g_*^\top ,
\]
because $\mathsf G_0\mathsf q=q_0$ and $\mathsf q\cdot q_0=|q_0|^2/(1+|q_0|^2)$; and $\det\mathsf E_0>0$. Moreover, for two points $y,y'$ with the differences $\Delta t$, $\Delta w$,
\begin{equation}\label{eq:p3-cyl-lower}
 |Y_0(y)-Y_0(y')|\ge\max\big\{|\Delta t|,\ |\Delta w|-M|\Delta t|\big\}\ge\frac{|\Delta t|+|\Delta w|}{M+2}\ge\frac{|y-y'|}{M+2},
\end{equation}
since $\sigma'\ge1$, $\mathsf G_0\ge I$, $|\varphi(t)-\varphi(t')|\le2M|\Delta t|$ and $|\mathsf q|\le\frac12$.

\emph{The coframe on the line.} Let $E_*$ be the coframe of a line gauge of $l_*$. We claim that there is a constant rotation $O_*$ with
\begin{equation}\label{eq:p3-cyl-E}
 E_*(q_0+\tau e)=O_*\,\mathsf E_0(\tau)\qquad\text{for all }\tau\in\R .
\end{equation}
Both sides are smooth in $\tau$, and $E_*^\top E_*=\mathsf E_0^\top\mathsf E_0$ with positive determinants, by \cref{lem:p3-gauge}(a); so $O(\tau)=E_*(q_0+\tau e)\mathsf E_0(\tau)^{-1}\in\SO(3)$. Take $\varphi(t)=\frac12t^2$; the bound for $\varphi'$ was used only in \eqref{eq:p3-cyl-lower}. Then $g_*$ and $Y_0$ are smooth, and by \eqref{eq:p3-gaugeid}, in which $\Omega=0$ on the line $l_*$, the matrix field $\mathsf A=E_*(\nabla g_*)$ satisfies $\partial_a\mathsf A_{\cdot b}=(J^\top e_4)\,\partial_a\partial_bg_*$, which is symmetric in $a,b$. So $\mathsf A=DY_1$ for a smooth map $Y_1$ on $\R^3$, and $DY_1^\top DY_1=DY_0^\top DY_0$. The map $Y_0$ is a diffeomorphism of $\R^3$ onto itself, because $\sigma$ is increasing with $\sigma'\ge1$ and, for fixed $t$, the second component is an invertible affine function of $w$; and $Y_1\circ Y_0^{-1}$ is a smooth map whose differential is everywhere a rotation. Such a map is affine (see the remark after this proof). Hence $O(\varphi'(t))=DY_1DY_0^{-1}$ is constant, and $\varphi'(t)=t$ takes all real values.

\emph{The contradiction argument.} Suppose that the lemma fails for some $M$. Then there are $\delta_k\downarrow0$ and $g_k$, $l_k$, $E_k$, $R_k$, $F_k$, $y_k$, $y_k'$ as in the statement with $|F_k(y_k)-F_k(y_k')|\to0$. We may assume $g_k(0)=0$ and $F_k(0)=0$, and, passing to a subsequence: $g_k\to g$ uniformly on $\overline B_1$, with $g$ convex with Lipschitz constant at most $M$; $l_k\to l$, the lines meeting the ball $\overline B(0,M+1)$; the base points and the bases in the definition of the line gauges converge, so that $E_k\to E$ uniformly on $\{q:|q|\le M,\ \dist(q,l)\le\frac12\}$, where $E$ is the coframe of a line gauge of $l$, the map $\Gamma_C$ of \cref{lem:gaussframe} depending continuously on the circle and on the base point; $y_k\to y$ and $y_k'\to y'$ with $|y-y'|\ge\frac14$; and $F_k\to F$ uniformly, the maps $F_k$ having Lipschitz constants at most $\Lambda_M$. As in the proof of \cref{lem:p3-convexbv}(b), applied at the points of the open ball $B_1$, at which the subgradient inequality on $B_1$ characterises the subdifferential, $\nabla g_k\to\nabla g$ almost everywhere in $B_1$; so $\nabla g\in l$ almost everywhere. Write $l=q_0+\R e$ with $q_0\perp e$. Here $|q_0|\le M$, because $l$ contains points of norm at most $M$. The Lipschitz function $g-q_0\cdot y$ has a gradient parallel to $e$ almost everywhere on the ball, so it is a function of $e\cdot y$, and $g=g_*$ on $B_1$ for a convex function $\varphi$ on $(-1,1)$ with $|\varphi'|\le M$. By \cref{lem:p3-convexbv}(a), $|DR_k|(B_1)\le4\pi M\delta_k\to0$; by the Poincar\'e inequality a subsequence of $R_k$ converges in $L^1$ to a constant rotation $R_\infty$. Hence $DF_k=R_kE_k(\nabla g_k)\to R_\infty E(\nabla g)$ in $L^1(B_1)$, and $DF=R_\infty E(\nabla g)=R_\infty O_*DY_0$ almost everywhere by \eqref{eq:p3-cyl-E}. So $F=R_\infty O_*Y_0+\mathrm{const}$, and by \eqref{eq:p3-cyl-lower} $|F(y)-F(y')|\ge\frac1{4(M+2)}$, while $|F(y)-F(y')|=\lim|F_k(y_k)-F_k(y_k')|=0$. This is a contradiction.
\end{proof}
A smooth map of a connected open subset of $\R^3$ whose differential is everywhere a rotation is affine: differentiating $Du^\top Du=I$ shows that the second derivatives $\partial_a\partial_bu\cdot\partial_cu$ are symmetric in $a,b$ and skew in $b,c$, hence zero.
\begin{proof}[Proof of \cref{thm:p3-flatchart}]
\emph{Step 1: the gauge.} Let $l_0$ be an affine line which contains $\partial f(y_0)$, and $C_\star$ the constant $C$ of \cref{lem:p3-transport}. Let $\delta=\min\{\delta_1,\delta_2/\max\{C_\star,1\}\}$, with the constants of \cref{lem:p3-transport,lem:p3-lowerlip}. By \cref{lem:p3-convexbv}(b) there is $r_0>0$ with $B(y_0,2r_0)\subset\mathsf B$ and $\partial f(B(y_0,2r_0))\subset\{\dist(\cdot,l_0)<\delta\}$. Let $J=J_{l_0}$ and let $R\in BV(B_0;\SO(3))$, $B_0=B(y_0,r_0)$, be the map of \cref{lem:p3-transport} for the ball $B(y_0,2r_0)$.

\emph{Step 2: a closed coframe.} Let $\mathsf A=R\,E(p)\in BV(B_0;\R^{3\times3})$, a bounded function; its rows are regarded as one-forms. We show that they are closed. By the chain rule \cite[Thm.~3.96]{AFP} for the pair $(R,p)$, with the remark made in Step~2 of the proof of \cref{lem:p3-transport}, by \eqref{eq:p3-transport} and by \eqref{eq:p3-gaugeid}, the diffuse part of the derivative is
\[
 D^{\rm d}_a\mathsf A=\tilde R\Big(\Omega(\tilde p)\big[D^{\rm d}_ap\big]E(\tilde p)+D_{\dot q}E(\tilde p)\big|_{\dot q=D^{\rm d}_ap}\Big)=\tilde R\,J(\tilde p)^\top e_4\,\big(D^{\rm d}_ap\big)^\top ,
\]
that is, $D^{\rm d}_a\mathsf A_{\cdot b}=\tilde RJ(\tilde p)^\top e_4\,D^{\rm d}_ap_b$, which is symmetric in $a,b$ because the diffuse part of the Hessian of $f$ is symmetric. The jump set of $\mathsf A$ lies in the union of $J_R$ and of the set $\{\dim\partial f\ge1\}$ of the points of approximate discontinuity of $p$; by \cref{lem:p3-transport,lem:p3-convexbv}(c) it lies in $J_p$ up to an $\HH^2$-null set. So the jump part of $D\mathsf A$ is carried by $J_p$, and it is $(\mathsf A^+-\mathsf A^-)\otimes\xi\,\HH^2\res J_p$ with $\mathsf A^\pm=R^\pm E(p^\pm)$. Let $a\cdot\xi=0$. Then $a\cdot(p^+-p^-)=0$, and by \eqref{eq:p3-unfold} and \eqref{eq:p3-transport}
\[
 \mathsf A^+a=R^+E(p^+)a=R^+Q(p^-,p^+)E(p^-)a=R^-E(p^-)a=\mathsf A^-a .
\]
So $\mathsf A^+-\mathsf A^-=\mathsf c\otimes\xi$ for a vector $\mathsf c$, and the jump part of $D_a\mathsf A_{\cdot b}$ is $\mathsf c\,\xi_a\xi_b\,\HH^2\res J_p$, symmetric in $a,b$. Hence $\partial_a\mathsf A_{\cdot b}=\partial_b\mathsf A_{\cdot a}$ in the sense of distributions on the ball $B_0$. Mollifications of $\mathsf A$ are closed on smaller balls and have primitives; passing to the limit we obtain a Lipschitz map $F\colon B_0\to\R^3$ with
\begin{equation}\label{eq:p3-DF}
 DF=R\,E(p)\quad\text{almost everywhere},\qquad(DF)^\top DF=I+pp^\top,\qquad\det DF=(1+|p|^2)^{1/2}>0 ,
\end{equation}
by \cref{lem:p3-gauge}(a). In particular $|a|\le|DF\,a|=|X(p)a|\le\Lambda_M|a|$, and $F$ has the Lipschitz constant $\Lambda_M$.

\emph{Step 3: the lower bound.} Let $y,y'\in B_*:=B(y_0,r_0/10)$, $y\ne y'$, and $\rho=3|y-y'|\le\frac35r_0$; then $B(y,\rho)\subset B_0$. Let
\[
 g(v)=\frac{f(y+\rho v)-f(y)}\rho,\qquad R_\rho(v)=R(y+\rho v),\qquad F_\rho(v)=\frac{F(y+\rho v)}\rho\qquad(|v|<1).
\]
Then $g$ is convex with Lipschitz constant at most $M$, $\partial g(B(0,1))=\partial f(B(y,\rho))$ lies within $\delta$ of $l_0$, $\Delta g(\mathcal V)=\rho^{-2}\lambda(y+\rho\mathcal V)$ and $|DR_\rho|(\mathcal V)=\rho^{-2}|DR|(y+\rho\mathcal V)\le C_\star\delta\,\Delta g(\mathcal V)$ for Borel sets $\mathcal V$, and $DF_\rho=R_\rho E(\nabla g)$. As $\max\{C_\star,1\}\delta\le\delta_2$, \cref{lem:p3-lowerlip} applies; the points $0$ and $v'=(y'-y)/\rho$ have distance $\frac13$, so $|F_\rho(0)-F_\rho(v')|\ge c_2$, that is,
\[
 |F(y)-F(y')|\ge3c_2\,|y-y'|\qquad\text{for all }y,y'\in B_* .
\]
So $F$ is injective on $B_*$ with a Lipschitz inverse, and by the invariance of domain $F(B_*)$ is open. It contains the open ball $B(F(y_0),\frac3{10}c_2r_0)$: for $r''<r_0/10$ the ball $B(F(y_0),3c_2r'')$ does not meet the compact set $F(\partial B(y_0,r''))$, so it lies in one component of the complement of this set; the set $F(B(y_0,r''))$ is open and relatively closed in this complement and contains $F(y_0)$, hence it contains the ball; now let $r''\to r_0/10$.

\emph{Step 4: the intrinsic distance.} Let $\mathsf N\subset B_*$ be a null set outside which $f$ and $F$ are differentiable and \eqref{eq:p3-DF} holds. Let $\gamma\colon[0,1]\to B_*$ be a Lipschitz curve. For almost every small $\tau\in\R^3$ the curve $\gamma+\tau$ meets $\mathsf N$ only for a null set of parameters, by Fubini's theorem; for such $\tau$ the curves $F\circ(\gamma+\tau)$ and $\Phi\circ(\gamma+\tau)$ have the same speed $|DF\,\gamma'|=|X(p)\gamma'|$ almost everywhere, hence the same length. Letting $\tau\to0$ through such vectors, by the lower semicontinuity of the length under uniform convergence and by \cref{lem:p3-convexbv}(d), the length of $F\circ\gamma$ is at most the length of $\Phi\circ\gamma$. Conversely let $\sigma$ be a segment in $F(B_*)$. The set $F(\mathsf N)$ is a null set, so for almost every small $\tau$ the segment $\sigma+\tau$ meets it only for a null set of parameters. For such $\tau$ the Lipschitz curve $\gamma_\tau=F^{-1}\circ(\sigma+\tau)$ satisfies $DF(\gamma_\tau)\gamma_\tau'=\sigma'$ almost everywhere, so the speed of $\Phi\circ\gamma_\tau$ is $|X(p)\gamma_\tau'|=|\sigma'|$, and its length is the length of $\sigma$. The curves $\Phi\circ\gamma_\tau$ converge uniformly to $\Phi\circ\gamma_0$ as $\tau\to0$; so the length of $\Phi\circ F^{-1}\circ\sigma$ is at most the length of $\sigma$.

Let $r=\min\big\{\frac{r_0}{10(\Lambda_M+1)},\ \frac{3c_2r_0}{20\Lambda_M}\big\}$ and $B=B(y_0,r)$, and let $y,y'\in B$. A Lipschitz curve $\gamma$ in $\mathsf B$ from $y$ to $y'$ either stays in $B_*$, and then the length of $\Phi\circ\gamma$ is at least the length of $F\circ\gamma$, which is at least $|F(y)-F(y')|$; or it leaves $B_*$, and then its length is at least $2(\frac{r_0}{10}-r)\ge2\Lambda_Mr\ge|F(y)-F(y')|$. So $|F(y)-F(y')|\le d_f(y,y')$. The points $F(y)$, $F(y')$ lie in the ball $B(F(y_0),\Lambda_Mr)\subset B(F(y_0),\frac3{20}c_2r_0)$, which lies in $F(B_*)$ by Step~3; the segment $\sigma$ between them lies in this ball, and the curve $F^{-1}\circ\sigma$ from $y$ to $y'$ gives $d_f(y,y')\le|F(y)-F(y')|$. This proves (b), and (a) holds by Step~3 and \eqref{eq:p3-DF}.

\emph{Step 5: the tensor.} By the definition of $R$, $J(p)^*\mathcal P=P(R)$ almost everywhere, that is, $\mathcal P$ is the quartic of the frame $J(p)R^\top$. By \eqref{eq:p3-pullback} and \eqref{eq:p3-DF}, $\mathcal P(X(p)a)=\mathsf Q_0(RE(p)a)=\mathsf Q_0(DF\,a)$. This is (c).

\emph{Step 6: uniqueness.} Let $F'$ on $B'$ have the properties (a)--(c), and let $\mathcal V=B\cap B'$, a convex open set which we may assume to be nonempty. By (b) for both maps, $|F'(y)-F'(y')|=d_f(y,y')=|F(y)-F(y')|$ for $y,y'\in\mathcal V$. So $F'\circ F^{-1}$ preserves the distances of the points of the open connected set $F(\mathcal V)$, and it is the restriction of a map $z\mapsto gz+c$ with an orthogonal matrix $g$. Then $DF'=g\,DF$ almost everywhere on $\mathcal V$, and by (c) for both maps $\mathsf Q_0(g\,DF\,a)=\mathsf Q_0(DF\,a)$ for all $a$; as $DF$ is invertible, $\mathsf Q_0\circ g=\mathsf Q_0$. As in the proof of \cref{lem:stab}, $g$ permutes the six points $\pm e_j$ at which $\mathsf Q_0$ is largest on the unit sphere, so it is a signed permutation matrix, and $\det g=\det DF'/\det DF>0$. Hence $g\in G_3$.
\end{proof}

\section{The atlas of a body of vanishing cost}\label{sec:atlas}
\subsection{Ranks, tangent cones and the atlas property}
Let $C\subsetneq\R^4$ be a closed convex set with nonempty interior. The boundary $\partial C$ carries the intrinsic distance $d_C$, the infimum of the lengths of the curves in $\partial C$ joining two points ($+\infty$ if there is none). For $x\in\partial C$ let $N_xC$ be the normal cone and $\Omega_x=N_xC\cap S^3$. The \emph{rank} of $x$ is $\dim N_xC$; we write $\partial_{\le2}C$, $S_3(C)$ and $S_4(C)$ for the sets of points of rank at most two, three and four. The \emph{tangent cone} is
\[
 \mathsf T_xC=\overline{\textstyle\bigcup_{t>0}t(C-x)}=\{v:\ v\cdot n\le0\ \text{for all }n\in N_xC\}.
\]
At a point of rank three, $\ell_x=(\spn N_xC)^\perp$ is a line, the \emph{axis}, and $\beta(x)=\HH^2(\Omega_x)>0$ is the area of the normal region in the unit sphere of $\ell_x^\perp$.
\begin{definition}[Atlas property]\label{def:p3-atlas}
$C$ has the \emph{atlas property} if there are relatively open sets $U_i\subset\partial C$ covering $\partial_{\le2}C$ and homeomorphisms $F_i$ of $U_i$ onto open subsets of $\R^3$ such that
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item every point of $U_i$ has a neighbourhood $W\subset U_i$ with $|F_i(y)-F_i(y')|=d_C(y,y')$ for all $y,y'\in W$;
\item for every connected component $V$ of $U_i\cap U_j$ the map $F_j\circ F_i^{-1}$ on $F_i(V)$ is the restriction of a map $z\mapsto gz+c$ with $g\in G_3$ and $c\in\R^3$.
\end{enumerate}
\end{definition}
\begin{definition}[Graph charts of a convex set]\label{def:p3-graphchart}
A \emph{graph chart} of $C$, with the constant $M$, is a triple $(\rho,\mathsf B,f)$ of a rotation $\rho\in\SO(4)$, an open ball $\mathsf B\subset\R^3$ and a convex function $f$ on a convex neighbourhood of $\overline{\mathsf B}$ with Lipschitz constant at most $M$, such that for a compact interval $\mathsf I$ which contains $f(\overline{\mathsf B})$ in its interior
\[
 \rho(C)\cap(\mathsf B\times\mathsf I)=\{(y,z)\in\mathsf B\times\mathsf I:\ z\ge f(y)\}.
\]
Its \emph{domain} is the set $\mathsf G=\rho^{-1}\Phi(\mathsf B)$, where $\Phi(y)=(y,f(y))$.
\end{definition}
Every $x_0\in\partial C$ lies in the domain of a graph chart: let $o$ be an interior point of $C$ and $\rho\in\SO(4)$ with $\rho(x_0-o)=-|x_0-o|\,e_4$; take for $\mathsf B$ a small ball about the projection of $\rho o$ to $\R^3$, let $f(y)$ be the least number $z$ with $(y,z)\in\rho(C)$, and let the upper end of $\mathsf I$ be the last coordinate of $\rho o$. The domain is the set $\partial C\cap\rho^{-1}(\mathsf B\times\interior\mathsf I)$; so it is relatively open in $\partial C$, and $x\mapsto\Phi^{-1}(\rho x)$ is a homeomorphism of $\mathsf G$ onto $\mathsf B$. The normal cone of $\rho(C)$ at $\Phi(y)$ is the cone over the vectors $(q,-1)$, $q\in\partial f(y)$; so the rank of the point $\rho^{-1}\Phi(y)$ is $1+\dim\partial f(y)$, in accordance with \cref{sec:p3-gauges}. From here on graph charts are understood in this sense; up to a rotation they are the charts of \cref{sec:closure} with the axis reversed. We use the notation of \cref{sec:p3-gauges,sec:p3-flatchart}, with an index for the chart.

\subsection{Intrinsic distances and tangent cones}
For a convex function $g$ on an open ball $B\subset\R^3$ let $\Phi_g(y)=(y,g(y))$ and let $d_g$ be the intrinsic distance of the graph of $g$ over $B$; points of the graph and their base points are identified in the argument of $d_g$, so that $d_g(y,y')$ and $d_g(\Phi_gy,\Phi_gy')$ denote the same number.
\begin{lemma}[Stability of intrinsic distances]\label{lem:p3-stab}
Let $M\ge0$, $\varrho>0$ and $\varrho_1=(2\sqrt{1+M^2}+3)\varrho$. Let $g,h$ be convex and $M$-Lipschitz on $B_{\varrho_1}=B_{\varrho_1}(0)\subset\R^3$ with $\sup|g-h|\le\eps\le\varrho/4$. Then for all $y,y'\in B_\varrho$
\[
 \big|d_g(\Phi_gy,\Phi_gy')-d_h(\Phi_hy,\Phi_hy')\big|\le4\sqrt{1+M^2}\,\eps .
\]
\end{lemma}
\begin{proof}
By symmetry it is enough to bound $d_g$ by $d_h$. The lift of the segment $[y,y']$ gives $d_h(\Phi_hy,\Phi_hy')\le2\sqrt{1+M^2}\varrho$. Let $0<\eta\le\varrho$ and let $c$ be a curve in the graph of $h$ from $\Phi_hy$ to $\Phi_hy'$ of length at most $d_h(\Phi_hy,\Phi_hy')+\eta$. Its base points stay in $B_{\varrho_1-\varrho}$. The set
\[
 \mathsf D=\{(y'',z):\ |y''|\le\varrho_1-\tfrac14\varrho,\ z\ge g(y'')+\eps\}
\]
is closed and convex; let $\pi_{\mathsf D}$ be the nearest-point projection, which is $1$-Lipschitz. A point $P=(y'',h(y''))$ of $c$ is not in the interior of $\mathsf D$, since $h\le g+\eps$, and its distance from $\mathsf D$ is at most $|P-(y'',g(y'')+\eps)|\le2\eps$. So $\pi_{\mathsf D}(P)\in\partial\mathsf D$, and its base point has norm at most $\varrho_1-\varrho+2\eps<\varrho_1-\frac14\varrho$; hence $\pi_{\mathsf D}(P)$ lies on the graph of $g+\eps$. Therefore $\pi_{\mathsf D}\circ c-(0,\eps)$ is a curve in the graph of $g$, not longer than $c$, whose end points have base points within $2\eps$ of $y$ and $y'$. Joining these end points to $\Phi_gy$ and $\Phi_gy'$ by lifts of base segments costs at most $2\sqrt{1+M^2}\,\eps$ each. Hence $d_g(\Phi_gy,\Phi_gy')\le d_h(\Phi_hy,\Phi_hy')+\eta+4\sqrt{1+M^2}\,\eps$, and $\eta$ is arbitrary.
\end{proof}
\begin{lemma}[Tangent cones]\label{lem:p3-tangent}
Let $C$ be as above and $x\in\partial C$. Choose coordinates $(y,z)\in\R^3\times\R$ with $x=0$ in which $C$ is, near $x$, the set above the graph of a convex $M$-Lipschitz function $f$ with $f(0)=0$, defined on a ball $B_{\varrho_0}$. Then the functions $f_r(y)=f(ry)/r$ decrease, as $r\downarrow0$, locally uniformly to a convex, positively homogeneous function $f_0$, the set $\mathsf T_xC$ is the set above the graph of $f_0$, and for every $R<\infty$
\[
 \sup_{|y|,|y'|\le R}\Big|\frac1r\,d_C\big(\Phi_f(ry),\Phi_f(ry')\big)-d_{\mathsf T_xC}\big(\Phi_{f_0}y,\Phi_{f_0}y'\big)\Big|\longrightarrow0\qquad(r\downarrow0).
\]
In particular the pointed metric spaces $(\partial C,r^{-1}d_C,x)$ converge, in the pointed Gromov--Hausdorff sense, to $(\partial\mathsf T_xC,d_{\mathsf T_xC},0)$.
\end{lemma}
\begin{proof}
For convex $f$ with $f(0)=0$ the quotient $f(ry)/r$ is nondecreasing in $r$, so $f_r\downarrow f_0$ pointwise; the $f_r$ are $M$-Lipschitz, so the convergence is locally uniform, and $f_0$ is convex and positively homogeneous.

\emph{The tangent cone.} If $q=(q_y,q_z)\in C$, then $tq$ belongs to $C$ and lies over $B_{\varrho_0}$ for small $t>0$, because $C$ is convex and contains the origin; so $tq_z\ge f(tq_y)\ge tf_0(q_y)$. Thus $C$ lies above the graph of $f_0$, and so does $\mathsf T_xC$, since the set above that graph is a closed cone. Conversely, if $z>f_0(y)$, then $z>f_r(y)$ for small $r$, that is $r(y,z)\in C$, so $(y,z)\in\mathsf T_xC$; and $\mathsf T_xC$ is closed.

\emph{Distances.} Let $\varrho=2R$ and $\varrho_1$ as in \cref{lem:p3-stab}, and let $r$ be so small that $r\varrho_1<\varrho_0$ and that $\partial C$ coincides with the graph of $f$ inside the ball of radius $(3\sqrt{1+M^2}+1)r\varrho$ about $x$. For $|y|,|y'|\le R$ the lift of the segment $[ry,ry']$ joins $\Phi_f(ry)$ and $\Phi_f(ry')$ in $\partial C$ and has length at most $2\sqrt{1+M^2}\,rR$. A curve in $\partial C$ from $\Phi_f(ry)$ of length at most $(2\sqrt{1+M^2}+1)r\varrho$ stays in the ball just mentioned, since $|\Phi_f(ry)|\le\sqrt{1+M^2}\,rR$; so it lies in the graph of $f$, over $B_{r\varrho_1}$. Hence $d_C(\Phi_f(ry),\Phi_f(ry'))$ is the intrinsic distance of the graph of $f$ over $B_{r\varrho_1}$, which is $r$ times the intrinsic distance $d_{f_r}(\Phi_{f_r}y,\Phi_{f_r}y')$ of the graph of $f_r$ over $B_{\varrho_1}$. In the same way $d_{\mathsf T_xC}(\Phi_{f_0}y,\Phi_{f_0}y')=d_{f_0}(\Phi_{f_0}y,\Phi_{f_0}y')$ for the graph of $f_0$ over $B_{\varrho_1}$. Apply \cref{lem:p3-stab} with $g=f_0$, $h=f_r$ and $\eps=\sup_{B_{\varrho_1}}|f_r-f_0|\to0$. The last assertion restates the convergence: the maps $\Phi_{f_0}y\mapsto\Phi_f(ry)$ have distortion tending to zero on balls.
\end{proof}

\subsection{From a parallel field to the atlas}
\begin{lemma}[From parallel tensor fields to the atlas]\label{lem:p3-tensoratlas}
Let $C$ be as above. Suppose that there are graph charts $\mathfrak c=(\rho_{\mathfrak c},\mathsf B_{\mathfrak c},f_{\mathfrak c})$ of $C$, with one constant $M$, whose domains $\mathsf G_{\mathfrak c}$ cover $\partial C$, and for each of them a parallel cubic tensor field $\mathcal P^{\mathfrak c}$ on the graph of $f_{\mathfrak c}$ over $\mathsf B_{\mathfrak c}$, such that for any two of these charts $\mathfrak c$, $\mathfrak c'$
\begin{equation}\label{eq:p3-compat}
 \mathcal P^{\mathfrak c}(y)(w)=\mathcal P^{\mathfrak c'}(y')\big(\rho_{\mathfrak c'}\rho_{\mathfrak c}^{-1}w\big)\qquad(w\in\R^4)
\end{equation}
for almost every $y\in\mathsf B_{\mathfrak c}$ with $\rho_{\mathfrak c}^{-1}\Phi_{\mathfrak c}(y)\in\mathsf G_{\mathfrak c'}$, where $y'\in\mathsf B_{\mathfrak c'}$ is the point with $\rho_{\mathfrak c'}^{-1}\Phi_{\mathfrak c'}(y')=\rho_{\mathfrak c}^{-1}\Phi_{\mathfrak c}(y)$. Then $C$ has the atlas property.
\end{lemma}
\noindent In words: a field of cubic frame classes on $\partial C$ which is parallel in the weak sense of \cref{def:p3-parallel} produces the atlas. The condition \eqref{eq:p3-compat} says that the fields of the charts are the expressions of one field of quartic forms on $\partial C$.
\begin{proof}
\emph{Step 1: the charts.} Let $x\in\partial_{\le2}C$, let $\mathfrak c=(\rho,\mathsf B,f)$ be a chart of the family with $x\in\mathsf G_{\mathfrak c}$, and $\rho x=\Phi(y_0)$. Then $\dim\partial f(y_0)\le1$. Let $B(y_0,r)$ and $F$ be as in \cref{thm:p3-flatchart}, for the field $\mathcal P^{\mathfrak c}$, and
\[
 r_x=\min\Big\{r,\ \frac{\dist(y_0,\partial\mathsf B)}{2\Lambda_M+2}\Big\},\quad B_x=B(y_0,r_x),\quad U_x=\rho^{-1}\Phi(B_x),\quad F_x=F\circ\Phi^{-1}\circ\rho\ \ \text{on }U_x .
\]
The set $U_x$ is relatively open in $\partial C$ and contains $x$, and $F_x$ is a homeomorphism of $U_x$ onto the open set $F(B_x)$.

\emph{Step 2: distances.} We claim that $d_C(\rho^{-1}\Phi(y),\rho^{-1}\Phi(y'))=d_f(y,y')$ for $y,y'\in B_x$. If $\gamma$ is a Lipschitz curve in $\mathsf B$, then $\rho^{-1}\Phi\circ\gamma$ is a curve in $\partial C$ of the same length as $\Phi\circ\gamma$; so $d_C\le d_f$, and $d_f(y,y')\le\Lambda_M|y-y'|<2\Lambda_Mr_x$. Conversely let $\mathsf c\colon[0,1]\to\partial C$ be a curve from $\rho^{-1}\Phi(y)$ to $\rho^{-1}\Phi(y')$ of length less than $2\Lambda_Mr_x$, and let $t_*$ be the supremum of the $t$ with $\mathsf c([0,t])\subset\mathsf G_{\mathfrak c}$. For $s<t_*$ the point $y(s)=\Phi^{-1}(\rho\,\mathsf c(s))$ has distance less than $2\Lambda_Mr_x$ from $y$, so it lies in the compact ball $\overline B(y_0,(2\Lambda_M+1)r_x)\subset\mathsf B$. Hence $\rho\,\mathsf c(t_*)$ is a point of the graph over this ball, $\mathsf c(t_*)\in\mathsf G_{\mathfrak c}$, and as $\mathsf G_{\mathfrak c}$ is relatively open, $t_*=1$ and the curve lies in $\mathsf G_{\mathfrak c}$. Its projection $\Phi^{-1}\circ\rho\circ\mathsf c$ is a rectifiable curve in $\mathsf B$ from $y$ to $y'$, which may be parametrised as a Lipschitz curve $\gamma$, and the length of $\Phi\circ\gamma$ is the length of $\mathsf c$. So $d_f\le d_C$ on $B_x$. With \cref{thm:p3-flatchart}(b),
\[
 |F_x(u)-F_x(u')|=d_C(u,u')\qquad\text{for all }u,u'\in U_x .
\]
This is property (a) of \cref{def:p3-atlas}, with $W=U_x$.

\emph{Step 3: transitions.} Let $x,\tilde x\in\partial_{\le2}C$, with the charts $\mathfrak c=(\rho,\mathsf B,f)$ and $\tilde{\mathfrak c}=(\tilde\rho,\tilde{\mathsf B},\tilde f)$ and the maps $F$, $\tilde F$ of Step~1, and let $V$ be a connected component of $U_x\cap U_{\tilde x}$. By Step~2 for both points, $|F_{\tilde x}(u)-F_{\tilde x}(u')|=d_C(u,u')=|F_x(u)-F_x(u')|$ for $u,u'\in V$. So the map $F_{\tilde x}\circ F_x^{-1}$ preserves the distances of the points of the connected open set $F_x(V)$, and it is the restriction of a map $z\mapsto gz+c$ with an orthogonal matrix $g$. Let
\[
 \varrho=\tilde\rho\rho^{-1},\qquad\mathcal V=\Phi^{-1}(\rho V)\subset B_x,\qquad\zeta=\tilde\Phi^{-1}\circ\varrho\circ\Phi\colon\mathcal V\to\tilde{\mathsf B} .
\]
Then $\mathcal V$ is open, $\zeta$ is injective, $\zeta$ and its inverse have the Lipschitz constant $\Lambda_M$, being compositions of $\Phi$ or $\tilde\Phi$ with rotations and projections, and
\[
 \tilde\Phi\circ\zeta=\varrho\,\Phi,\qquad\tilde F\circ\zeta=gF+c\qquad\text{on }\mathcal V .
\]
For almost every $y\in\mathcal V$ the following holds: $\zeta$, $f$ and $F$ are differentiable at $y$, $\tilde f$ and $\tilde F$ are differentiable at $\zeta(y)$, property (c) of \cref{thm:p3-flatchart} holds for $F$ at $y$ and for $\tilde F$ at $\zeta(y)$, and \eqref{eq:p3-compat} holds at $y$ with $y'=\zeta(y)$; here we use that $\zeta^{-1}$ maps null sets to null sets. At such a point, with $p=\nabla f(y)$ and $\tilde p=\nabla\tilde f(\zeta(y))$, the chain rule gives
\[
 X(\tilde p)\,D\zeta(y)=\varrho\,X(p),\qquad D\tilde F(\zeta(y))\,D\zeta(y)=g\,DF(y).
\]
Hence, for $a\in\R^3$,
\[
 \mathsf Q_0\big(g\,DF(y)a\big)=\mathcal P^{\tilde{\mathfrak c}}(\zeta(y))\big(X(\tilde p)D\zeta(y)a\big)=\mathcal P^{\tilde{\mathfrak c}}(\zeta(y))\big(\varrho X(p)a\big)=\mathcal P^{\mathfrak c}(y)\big(X(p)a\big)=\mathsf Q_0\big(DF(y)a\big).
\]
As $DF(y)$ is invertible, $\mathsf Q_0\circ g=\mathsf Q_0$, and $g$ is a signed permutation matrix, as in the proof of \cref{lem:stab}. The normal cones of $\rho(C)$ at $\Phi(y)$ and of $\tilde\rho(C)$ at $\tilde\Phi(\zeta(y))$ are the rays spanned by $-\nu(p)$ and by $-\nu(\tilde p)$, and $\varrho$ maps the first set onto the second and the first point to the second; so $\varrho\,\nu(p)=\nu(\tilde p)$. Therefore
\[
 \big(X(\tilde p),\nu(\tilde p)\big)\begin{pmatrix}D\zeta(y)&0\\0&1\end{pmatrix}=\varrho\,\big(X(p),\nu(p)\big),
\]
and $\det D\zeta(y)>0$, because $\det(X(q),\nu(q))>0$ for all $q$ and $\det\varrho=1$. With $\det DF>0$ and $\det D\tilde F>0$ we get $\det g>0$. So $g\in G_3$, which is property (b).
\end{proof}

\subsection{Bodies of vanishing cost have the atlas property}
\begin{lemma}[One field in several charts]\label{lem:overlap}
Let $K_j\to K$ be convex bodies in $\R^4$, and let $\mathfrak c=(\rho_{\mathfrak c},\mathsf B_{\mathfrak c},f_{\mathfrak c})$ be finitely many graph charts of $K$, with the constant $M$ and the intervals $\mathsf I_{\mathfrak c}$. Suppose that there are convex functions $f_{\mathfrak c,j}$ on a neighbourhood of $\overline{\mathsf B}_{\mathfrak c}$ with Lipschitz constants at most $M$ and with $f_{\mathfrak c,j}\to f_{\mathfrak c}$ uniformly, such that for large $j$ the part of $\rho_{\mathfrak c}(\partial K_j)$ in $\mathsf B_{\mathfrak c}\times\mathsf I_{\mathfrak c}$ is the graph of $f_{\mathfrak c,j}$; let $\Phi_{\mathfrak c,j}(y)=(y,f_{\mathfrak c,j}(y))$. For each $j$ let $\mathcal P_j$ be a map from $\partial K_j$ into the quartic forms on $\R^4$. Let $\mathcal P^{\mathfrak c}_j$ be measurable maps from $\mathsf B_{\mathfrak c}$ into the quartic forms, bounded uniformly in $j$, such that for every compact set $\mathsf P\subset\mathsf B_{\mathfrak c}$, for all large $j$
\begin{equation}\label{eq:onefield}
 \mathcal P^{\mathfrak c}_j(y)=\mathcal P_j\big(\rho_{\mathfrak c}^{-1}\Phi_{\mathfrak c,j}(y)\big)\circ\rho_{\mathfrak c}^{-1}\qquad\text{for almost every }y\in\mathsf P .
\end{equation}
If $\mathcal P^{\mathfrak c}_j\to\mathcal P^{\mathfrak c}$ in $L^1_{\rm loc}(\mathsf B_{\mathfrak c})$ for each of the charts, then the limits satisfy \eqref{eq:p3-compat}.
\end{lemma}
\begin{proof}
Let $\mathfrak c$, $\mathfrak c'$ be two of the charts, $\varrho=\rho_{\mathfrak c'}\rho_{\mathfrak c}^{-1}$, let $\mathcal D$ be the open set of the $y\in\mathsf B_{\mathfrak c}$ with $\rho_{\mathfrak c}^{-1}\Phi_{\mathfrak c}(y)\in\mathsf G_{\mathfrak c'}$, and $\zeta=\Phi_{\mathfrak c'}^{-1}\circ\varrho\circ\Phi_{\mathfrak c}$ on $\mathcal D$. Let $\mathsf P\subset\mathcal D$ be compact. The set $\varrho\Phi_{\mathfrak c}(\mathsf P)$ is a compact subset of $\mathsf B_{\mathfrak c'}\times\interior\mathsf I_{\mathfrak c'}$, and $\Phi_{\mathfrak c,j}\to\Phi_{\mathfrak c}$ uniformly. So for large $j$ the points $\varrho\Phi_{\mathfrak c,j}(y)$, $y\in\mathsf P$, lie on the graph of $f_{\mathfrak c',j}$ over a fixed compact subset $\mathsf P''$ of $\mathsf B_{\mathfrak c'}$, the maps
\[
 \zeta_j=\Phi_{\mathfrak c',j}^{-1}\circ\varrho\circ\Phi_{\mathfrak c,j}\colon\mathsf P\to\mathsf P''
\]
are defined, they converge to $\zeta$ uniformly, and they are injective with the Lipschitz constant $\Lambda_M$ for $\zeta_j$ and for its inverse. By \eqref{eq:onefield} for both charts, $\mathcal P^{\mathfrak c}_j(y)=\mathcal P^{\mathfrak c'}_j(\zeta_j(y))\circ\varrho$ for almost every $y\in\mathsf P$ and large $j$.

For an integrable function $u$ on $\mathsf P''$ we have $\int_{\mathsf P}|u\circ\zeta_j|\le\Lambda_M^3\int_{\mathsf P''}|u|$, by the change of variables, and the same for $\zeta$. Applied to $u=\mathcal P^{\mathfrak c'}_j-\mathcal P^{\mathfrak c'}$ this shows that $\mathcal P^{\mathfrak c'}_j\circ\zeta_j-\mathcal P^{\mathfrak c'}\circ\zeta_j\to0$ in $L^1(\mathsf P)$. Applied to $u=\mathcal P^{\mathfrak c'}-\mathsf g$ with a continuous function $\mathsf g$, for which $\mathsf g\circ\zeta_j\to\mathsf g\circ\zeta$ uniformly, it shows that $\mathcal P^{\mathfrak c'}\circ\zeta_j\to\mathcal P^{\mathfrak c'}\circ\zeta$ in $L^1(\mathsf P)$. Therefore $\mathcal P^{\mathfrak c}=\lim\mathcal P^{\mathfrak c}_j=(\mathcal P^{\mathfrak c'}\circ\zeta)\circ\varrho$ almost everywhere on $\mathsf P$. This is \eqref{eq:p3-compat}.
\end{proof}
\begin{proposition}[Bodies of vanishing cost]\label{prop:atlas0}
Let $K\subset\R^4$ be a convex body with $\Fbar_3(K)=0$. Then $K$ has the atlas property, and so have the tangent cones $\mathsf T_xK$, $x\in\partial K$, and the second tangent cones $\mathsf T_v(\mathsf T_xK)$, $x\in\partial K$, $v\in\partial\mathsf T_xK$.
\end{proposition}
\begin{proof}
By a diagonal choice there are $K_j\in\cK^\infty_{A,v_0}$ with $K_j\to K$ and $U_j\in\cA_3(\partial K_j)$ with $J_\omega(U_j;\partial K_j)\to0$; since $\theta\le\omega(\theta)$, the integrals $\int_{J_{U_j}}\theta_{U_j}\dd\HH^2$ tend to zero.

\emph{Step 1: the body.} Let $x\in\partial K$, let $o$ be an interior point of $K$ and $e=(x-o)/|x-o|$. By \cref{lem:charts}, over a small ball of $e^\perp$ about $\pi_e(o)$ the upper boundaries of $K$ and of $K_j$, for large $j$, are the graphs of concave functions $g_K$ and $g_j$ with gradients bounded uniformly in $j$, the functions $g_j$ are smooth, and $g_j\to g_K$ uniformly; as shown in the proof of that lemma, the functions $g_j^-$ of the lower boundaries converge uniformly to $g_K^-$ as well, and $g_K^-<g_K$. We take the ball so small that the largest value of $g_K^-$ on its closure is less than the least value of $g_K$; then there is a compact interval whose interior contains the values of $g_K$ and of $g_j$, $j$ large, and which contains no value of $g_K^-$ and of $g_j^-$. We apply a rotation that takes $e$ to $-e_4$. It turns the upper boundaries into the graphs of the convex functions $-g_K$ and $-g_j$, read in the rotated coordinates, with the bodies above them, and the interval into an interval $\mathsf I$ as in \cref{def:p3-graphchart}. So there are finitely many graph charts $\mathfrak c=(\rho_{\mathfrak c},\mathsf B_{\mathfrak c},f_{\mathfrak c})$ of $K$, with one constant $M$, whose domains cover $\partial K$, and functions $f_{\mathfrak c,j}$ of class $C^\infty$ as in \cref{lem:overlap}.

For $x\in\partial K_j$ let $\mathcal P_j(x)$ be the quartic form $w\mapsto\mathsf Q_0(\mathsf W^\top w)$ on $\R^4$, where $\mathsf W$ is an isometry of $\R^3$ onto $T_x\partial K_j$ in the class $U_j(x)$. The boundary of a convex body is oriented such that a positive basis of a tangent space, followed by the outer normal, is positive in $\R^4$, and in a chart the outer unit normal of $\rho_{\mathfrak c}(K_j)$ at a point of the graph is $-\nu(\nabla f_{\mathfrak c,j})$. So the columns of $\rho_{\mathfrak c}\mathsf W$ are a negative basis for the orientation used in \cref{prop:limitfield}, and $-\rho_{\mathfrak c}\mathsf W$ is a frame in the sense of \cref{sec:p3-gauges}. The two matrices have the same quartic and the same tensor $T_3$. Hence the classes of the frames $-\rho_{\mathfrak c}\mathsf W$ form an admissible field on the graph of $f_{\mathfrak c,j}$ over $\mathsf B_{\mathfrak c}$, with the same jump set and the same angles, and its quartics are the forms $\mathcal P^{\mathfrak c}_j$ given by \eqref{eq:onefield}, for almost every $y\in\mathsf B_{\mathfrak c}$. By \cref{prop:limitfield}, applied to the charts in turn, there is a subsequence along which $\mathcal P^{\mathfrak c}_j$ converges almost everywhere, for every chart $\mathfrak c$, to a parallel cubic tensor field $\mathcal P^{\mathfrak c}$. The quartics of frames are bounded; so the convergence holds in $L^1(\mathsf B_{\mathfrak c})$, and \cref{lem:overlap} gives \eqref{eq:p3-compat}. By \cref{lem:p3-tensoratlas}, $K$ has the atlas property.

\emph{Step 2: tangent cones.} Let $x\in\partial K$, let $\mathfrak c=(\rho,\mathsf B,f)$ be one of the charts with $x\in\mathsf G_{\mathfrak c}$, $f_j=f_{\mathfrak c,j}$, and $\rho x=x_*=(y_*,f(y_*))$. By \cref{lem:p3-tangent}, applied in the coordinates $\rho(\,\cdot\,)-x_*$, the functions $v\mapsto(f(y_*+rv)-f(y_*))/r$ converge locally uniformly, as $r\downarrow0$, to a convex and positively homogeneous function $f_0$ on $\R^3$ with Lipschitz constant at most $M$, and $\mathsf T=\rho(\mathsf T_xK)$ is the set above the graph of $f_0$. Let $\varrho_*>0$ with $\overline B(y_*,\varrho_*)\subset\mathsf B$, and $r_k=\varrho_*/k$. Choose indices $j(1)<j(2)<\dots$ from the subsequence of Step~1 such that
\[
 \sup_{B(y_*,\varrho_*)}|f_{j(k)}-f|\le\frac{r_k}k,\qquad\int_{J_{U_{j(k)}}}\theta_{U_{j(k)}}\,\dd\HH^2\le\frac{r_k^2}k ,
\]
and let
\[
 f^k(v)=\frac{f_{j(k)}(y_*+r_kv)-f(y_*)}{r_k}\qquad(|v|<k).
\]
The graph of $f^k$ is the image of a part of the graph of $f_{j(k)}$ under the dilation $z\mapsto(z-x_*)/r_k$. This dilation does not change the tangent spaces, the connection and the angles, and it multiplies $\HH^2$ by $r_k^{-2}$. So it transports the field $U_{j(k)}$, in the form it has in the chart, to an admissible field $U^k$ on the graph of $f^k$ with $\int_{J_{U^k}}\theta_{U^k}\dd\HH^2\le1/k$. For $R>0$ and $k\ge R+1$ the functions $f^k$ are defined on $B(0,R+1)$, they are smooth and convex with Lipschitz constants at most $M$, and they converge to $f_0$ uniformly on this ball. So \cref{prop:limitfield} applies on $B(0,R)$. Taking $R=1,2,\dots$ and a diagonal sequence we find a subsequence along which the quartics of the fields $U^k$ converge almost everywhere in $\R^3$ to a cubic tensor field on the graph of $f_0$ which is parallel over every ball $B(0,R)$. The triples $(\mathrm{id},B(0,R),f_0)$, $R\in\N$, are graph charts of $\mathsf T$ whose domains cover $\partial\mathsf T$, and for them \eqref{eq:p3-compat} holds with $y'=y$. By \cref{lem:p3-tensoratlas}, $\mathsf T$ has the atlas property, and so has $\mathsf T_xK$, the property being invariant under rotations.

\emph{Step 3: second tangent cones.} Let $v\in\partial\mathsf T_xK$, $\rho v=(v_*,f_0(v_*))$, and $R>|v_*|$. By \cref{lem:p3-tangent} the cone $\rho(\mathsf T_v(\mathsf T_xK))$ is the set above the graph of the function $f_{00}=\lim_{r\downarrow0}(f_0(v_*+r\,\cdot\,)-f_0(v_*))/r$. Over the ball $B(0,R)$ the smooth convex functions $f^k$ and the fields $U^k$ are a sequence of the same kind as the functions $f_j$ and the fields $U_j$ over $\mathsf B$, with the limit $f_0$ in place of $f$. So Step~2 applies word for word, with $f^k$, $U^k$, $v_*$ and $f_{00}$ in place of $f_j$, $U_j$, $y_*$ and $f_0$.
\end{proof}

\section{From the atlas to a polytope I: ranks three and four}\label{sec:p3-singular}
The rest of the proof of \cref{thm:closure} is convex geometry: a convex body is a compatible polytope if its boundary and the boundaries of its tangent cones and of its second tangent cones carry charts as in \cref{def:p3-atlas}. The argument follows the plan of \cite[Sect.~6.2, 6.3]{OKU}; it is independent of the source in its details.
\begin{theorem}[From the atlas to a compatible polytope]\label{thm:p3-polytope}
Let $K\subset\R^4$ be a convex body such that $K$, its tangent cones $\mathsf T_xK$ for all $x\in\partial K$, and its second tangent cones $\mathsf T_v(\mathsf T_xK)$ for all $x\in\partial K$ and $v\in\partial\mathsf T_xK$, have the atlas property. Then $K$ is a polytope, and it is compatible.
\end{theorem}
The proof occupies the rest of this section and \cref{sec:p3-straight}; it is concluded in \cref{sec:p3-closure-end}.
\begin{remark}[Scope of the hypotheses]\label{rem:p3-polytope-scope}
The proof uses the atlas property of the tangent cones only at the points of $S_3(K)$, where it enters through \eqref{eq:p3-angles}, and at the points of $S_4(K)$; that of the second tangent cones is used only for $x\in S_4(K)$ and $v\in S_3(\mathsf T_xK)$. Compactness of $K$ cannot be dropped. The cone $C=\R\times\{w\in\R^3:\ w_3\ge\frac{\sqrt3}2|w|\}$ has a boundary isometric to $\R\times\mathsf C_\pi$ in the notation introduced below, and the holonomy around its axis is the rotation by $\pi$, which belongs to $G_3$. So $C$ has the atlas property, with charts $\operatorname{dev}$ on sectors as in the proof of \cref{lem:p3-rank3}; its tangent cones and second tangent cones are $C$ itself and half-spaces. But $C$ is not polyhedral. In the proof, compactness enters in \cref{sec:p3-straight} only: in the finiteness of $\HH^1(S_3(K))$, in the balance identity of \cref{lem:p3-balance}, and in the last step, where almost every unit vector has to be a normal of $K$. The normals of the cone $C$ all lie in one great two-sphere.
\end{remark}

\subsection{Polar cones and model spaces}
\begin{lemma}[Polar formula]\label{lem:p3-polar}
Let $C\subset\R^3$ be a closed convex cone with nonempty interior that contains no line, and let $N=\{n:\ n\cdot v\le0\text{ for all }v\in C\}$ be its polar cone. Then $N$ has nonempty interior, the closed curve $\partial C\cap S^2$ is rectifiable, and
\begin{equation}\label{eq:p3-polar}
 \operatorname{length}(\partial C\cap S^2)+\HH^2(N\cap S^2)=2\pi .
\end{equation}
In particular both terms lie strictly between $0$ and $2\pi$.
\end{lemma}
\begin{proof}
$N$ has interior because $C$ contains no line, and $N$ contains no line because $C$ has interior. Let first $C$ be polyhedral, with $m\ge3$ extreme rays in cyclic order. Then $C\cap S^2$ is a convex spherical polygon with sides of lengths $a_1,\dots,a_m$, and $N\cap S^2$ is the convex spherical polygon whose vertices are the outer unit normals of the faces of $C$; its interior angle at the vertex belonging to the $i$-th face is $\pi-a_i$. By Girard's formula its area is $\sum_i(\pi-a_i)-(m-2)\pi=2\pi-\sum_ia_i$, which is \eqref{eq:p3-polar}. In general choose finite sets $D_1\subset D_2\subset\dots$ in $\partial C\cap S^2$ with dense union, each spanning $\R^3$, and let $C_k$ be the convex cone generated by $D_k$, with polar $N_k$. The polygons $\partial C_k\cap S^2$ are inscribed in the convex curve $\partial C\cap S^2$ and pass through the points of $D_k$, so their lengths increase to its length, which is therefore at most $2\pi$. The cones $N_k$ decrease, and $\bigcap_kN_k=N$, since a vector $n$ in all $N_k$ satisfies $n\cdot u\le0$ on a dense subset of $\partial C\cap S^2$, hence on $C$. So $\HH^2(N_k\cap S^2)\to\HH^2(N\cap S^2)$, and \eqref{eq:p3-polar} passes to the limit. Finally $\HH^2(N\cap S^2)>0$, and the length is positive.
\end{proof}
The Euclidean cone over the circle of length $\alpha>0$ is denoted by $\mathsf C_\alpha$: it is the plane in polar coordinates $(\rho,\phi)$, $\phi\in\R/\alpha\Z$, with the metric $\dd\rho^2+\rho^2\dd\phi^2$ completed by the apex, and with the distance given by the infimum of the lengths of curves. The spherical surface $\mathsf S_\alpha$ is $(0,\pi)\times\R/\alpha\Z$ with the metric $\dd\psi^2+\sin^2\psi\,\dd\phi^2$, completed by two poles, with the distance defined in the same way. Let $\delta\in[0,\alpha/2]$ denote the distance of $\phi$ and $\phi'$ in $\R/\alpha\Z$. Then
\begin{equation}\label{eq:p3-model}
\begin{aligned}
 d_{\mathsf C_\alpha}\big((\rho,\phi),(\rho',\phi')\big)^2&=\rho^2+\rho'^2-2\rho\rho'\cos\min(\delta,\pi),\\
 \cos d_{\mathsf S_\alpha}\big((\psi,\phi),(\psi',\phi')\big)&=\cos\psi\cos\psi'+\sin\psi\sin\psi'\cos\min(\delta,\pi).
\end{aligned}
\end{equation}
For the first formula: if $\delta<\pi$, the two points lie in a sector of angle $\delta$, which is isometric to a convex plane sector, and the segment in it has the stated length; if $\delta\ge\pi$, the path through the apex has length $\rho+\rho'$. Conversely, along a curve $(\rho(a),\phi(a))$ that avoids the apex let $\varphi(a)=\min(\delta(a),\pi)$, with $\delta(a)$ the distance of $\phi(a)$ from the initial value in $\R/\alpha\Z$. Then $|\varphi'|\le|\phi'|$ almost everywhere, so the plane curve with polar coordinates $(\rho(a),\varphi(a))$ is not longer than the given one, and it joins two points of the plane at the stated distance; a curve through the apex has length at least $\rho+\rho'$. The second formula follows in the same way, with the round two-sphere in place of the plane, the spherical law of cosines, and the paths through the poles, of lengths $\psi+\psi'$ and $2\pi-\psi-\psi'$, when $\delta\ge\pi$. The space $\R\times\mathsf C_\alpha$ carries the product distance. In the coordinates $t=\mathsf r\cos\psi$, $\rho=\mathsf r\sin\psi$ it is the Euclidean cone over $\mathsf S_\alpha$: for $u=(\psi,\phi)$, $v=(\psi',\phi')$ and $\theta=d_{\mathsf S_\alpha}(u,v)\le\pi$, by \eqref{eq:p3-model},
\[
 (t-t')^2+\rho^2+\rho'^2-2\rho\rho'\cos\min(\delta,\pi)=\mathsf r^2+\mathsf s^2-2\mathsf r\mathsf s\cos\theta ,
\]
so that the distances of $\R\times\mathsf C_\alpha$ are given by
\begin{equation}\label{eq:p3-conedist}
 d(\mathsf ru,\mathsf sv)^2=\mathsf r^2+\mathsf s^2-2\mathsf r\mathsf s\cos\min\big(\theta,\pi\big),
\end{equation}
where $\theta$ is the distance of $u$ and $v$ in $\mathsf S_\alpha$. The ball of radius $1$ about a point of the axis of $\R\times\mathsf C_\alpha$ has volume $2\alpha/3$; so $\R\times\mathsf C_\alpha$ and $\R\times\mathsf C_{\alpha'}$, pointed at axis points, are isometric only if $\alpha=\alpha'$.
\begin{lemma}[Boundaries of cones]\label{lem:p3-cone}
Let $n\in\{3,4\}$ and let $\mathsf T\subset\R^n$ be a closed convex cone with nonempty interior that contains no line. Let $\mathsf L=\partial\mathsf T\cap S^{n-1}$, the \emph{link}, with the induced length distance $d_{\mathsf L}$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\mathsf L$ is bi-Lipschitz, for the distance of $\R^n$, to the boundary of a compact convex body in $\R^{n-1}$; it is a topological sphere of dimension $n-2$ with bi-Lipschitz local coordinates, and $d_{\mathsf L}(u,v)\le C_{\mathsf T}|u-v|$.
\item For $u,v\in\mathsf L$ and $\mathsf r,\mathsf s\ge0$ the intrinsic distance of $\partial\mathsf T$ is given by \eqref{eq:p3-conedist} with $\theta=d_{\mathsf L}(u,v)$.
\item $\diam(\mathsf L,d_{\mathsf L})<\pi$. If $n=3$, then $(\mathsf L,d_{\mathsf L})$ is a circle of length $\tau<2\pi$ and $(\partial\mathsf T,d_{\mathsf T})$ is isometric to $\mathsf C_\tau$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $\mathsf T$ contains no line its polar cone has an interior point $-c$, so $c\cdot v>0$ on $\mathsf T\setminus\{0\}$ and $\mathsf D=\mathsf T\cap\{c\cdot v=1\}$ is a compact convex body in a hyperplane. The radial projection $v\mapsto v/|v|$ maps the relative boundary of $\mathsf D$ onto $\mathsf L$ and is bi-Lipschitz. The boundary of a convex body is locally a Lipschitz graph, and its intrinsic distance is bounded by a multiple of the chord.

(b) Let $\theta=d_{\mathsf L}(u,v)$. \emph{Upper bound.} If $\theta\ge\pi$ the path through the apex has length $\mathsf r+\mathsf s$. If $\theta<\pi$ let $\omega\colon[0,\theta']\to\mathsf L$ be a curve from $u$ to $v$ parametrised by arc length, with $\theta\le\theta'<\pi$, and let $a\mapsto(\rho(a),a)$ be the straight segment, in polar coordinates of the plane, from $(\mathsf r,0)$ to $(\mathsf s,\theta')$. The curve $a\mapsto\rho(a)\omega(a)$ lies in $\partial\mathsf T$ and has speed $(\rho'^2+\rho^2)^{1/2}$, because $\omega\cdot\omega'=0$; its length is that of the segment. Let $\theta'\downarrow\theta$. \emph{Lower bound.} A curve through the apex has length at least $\mathsf r+\mathsf s$. Let $a\mapsto\rho(a)\omega(a)$ be an absolutely continuous curve in $\partial\mathsf T\setminus\{0\}$ from $\mathsf ru$ to $\mathsf sv$ and $\phi(a)=\min(d_{\mathsf L}(u,\omega(a)),\pi)$. Then $|\phi'|\le|\omega'|$ almost everywhere, so the plane curve with polar coordinates $(\rho(a),\phi(a))$ is not longer than the given curve; it joins the points with polar coordinates $(\mathsf r,0)$ and $(\mathsf s,\min(\theta,\pi))$.

(c) Let $n=3$. By \cref{lem:p3-polar}, $\mathsf L$ is a closed curve of length $\tau<2\pi$, so $d_{\mathsf L}\le\tau/2<\pi$, and (b) is the distance of $\mathsf C_\tau$. Let $n=4$ and $u\ne v$ in $\mathsf L$. Choose a three-dimensional subspace $E$ containing $u$, $v$ and an interior point of $\mathsf T$. Then $\mathsf T\cap E$ is a closed convex cone in $E$ with nonempty interior containing no line, and its relative boundary is $\partial\mathsf T\cap E$, because the relative interior of $\mathsf T\cap E$ is $E\cap\interior\mathsf T$. Hence $\partial\mathsf T\cap E\cap S^3$ is a closed curve in $\mathsf L$ through $u$ and $v$, of length less than $2\pi$ by \cref{lem:p3-polar}, and $d_{\mathsf L}(u,v)<\pi$. By (a) the function $d_{\mathsf L}$ is continuous on the compact set $\mathsf L\times\mathsf L$, so its maximum is less than $\pi$.
\end{proof}

\subsection{Rank three}
\begin{lemma}[Tangent cones at rank three]\label{lem:p3-rank3}
Let $C\subsetneq\R^4$ be a closed convex set with nonempty interior and $x\in S_3(C)$. Then $\mathsf T_xC=\ell_x\times\mathsf C_x$, where $\mathsf C_x\subset\ell_x^\perp$ is a closed convex cone with nonempty interior containing no line, with polar cone $N_xC$ in $\ell_x^\perp$. With its intrinsic distance, $\partial\mathsf T_xC$ is isometric to $\R\times\mathsf C_{\tau(x)}$, $\tau(x)=2\pi-\beta(x)$, the axis being $\ell_x\times\{0\}$, and all points off the axis have rank at most two. If $\mathsf T_xC$ has the atlas property, then
\begin{equation}\label{eq:p3-angles}
 \beta(x)\in\Big\{\frac\pi2,\ \frac{2\pi}3,\ \pi,\ \frac{4\pi}3,\ \frac{3\pi}2\Big\}.
\end{equation}
\end{lemma}
\begin{proof}
The cone $N_xC$ has dimension three and contains no line, because $C$ has interior points. Its polar in $\R^4$ is the product of $\ell_x$ with its polar $\mathsf C_x$ in $\ell_x^\perp$, and $\mathsf C_x$ has interior and contains no line. At a boundary point $(t,c)$ with $c\ne0$ the normal cone is $\{n\in N_xC:\ n\cdot c=0\}$, a proper face of $N_xC$, of dimension at most two. The intrinsic distance of the product $\ell_x\times\partial\mathsf C_x$ is the product of the distance of the line and of the intrinsic distance of $\partial\mathsf C_x$: a Lipschitz curve $(c_1,c_2)$ has length $\int(|c_1'|^2+|c_2'|^2)^{1/2}\ge\big((\int|c_1'|)^2+(\int|c_2'|)^2\big)^{1/2}$ by Minkowski's inequality, and equality is attained when both components are traversed at constant speed. Further, $\partial\mathsf C_x$ is isometric to $\mathsf C_\tau$ with $\tau=\operatorname{length}(\partial\mathsf C_x\cap S^2)=2\pi-\beta(x)$ by \cref{lem:p3-cone}(c) and \cref{lem:p3-polar}.

Assume the atlas property. The set $\mathsf M=\R\times(\mathsf C_\tau\setminus\{\text{apex}\})$ is a connected flat manifold. Its universal covering is $\{(t,\rho,\theta):\ \rho>0,\ \theta\in\R\}$ with the metric $\dd t^2+\dd\rho^2+\rho^2\dd\theta^2$, the map $\operatorname{dev}(t,\rho,\theta)=(t,\rho\cos\theta,\rho\sin\theta)$ is a local isometry into $\R^3$, and the deck transformation $\theta\mapsto\theta+\tau$ satisfies $\operatorname{dev}\circ\operatorname{deck}=\mathsf R_\tau\circ\operatorname{dev}$ with $\mathsf R_\tau$ the rotation by the angle $\tau$ about the first axis. Let $\mathsf p$ be the covering projection. By \eqref{eq:p3-model}, two points of the covering whose angles $\theta$ differ by less than $\min(\pi,\tau/2)$ have images at the distance $|\operatorname{dev}\tilde y-\operatorname{dev}\tilde y'|$. Call a ball of the covering \emph{small} if the angle varies by less than this amount on it, if $\operatorname{dev}$ maps it onto a Euclidean ball, and if its image under $\mathsf p$ lies in a set $W$ as in property (a) of the atlas for some chart. On a small ball $\tilde W$ with chart $F_i$ the map $F_i\circ\mathsf p\circ(\operatorname{dev}|_{\tilde W})^{-1}$ preserves the distances of a Euclidean ball; a distance-preserving map of a ball into $\R^3$ is the restriction of a rigid motion. So $F_i\circ\mathsf p=\mathsf A\circ\operatorname{dev}$ on $\tilde W$ for a rigid motion $\mathsf A$, possibly improper. Join a point of a small ball $\tilde W_0$, with chart $F_{i_0}$, to its image under the deck transformation by a path, and cover the path by small balls $\tilde W_0,\tilde W_1,\dots,\tilde W_m=\operatorname{deck}(\tilde W_0)$ with charts $F_{i_k}$, $i_m=i_0$, such that consecutive balls intersect; on the union of two intersecting small balls the angle varies by less than $2\min(\pi,\tau/2)<2\pi$, so $\operatorname{dev}$ is injective on this union, and the intersection of the two balls is connected, being convex in the developed coordinates. Let $F_{i_k}\circ\mathsf p=\mathsf A_k\circ\operatorname{dev}$ on $\tilde W_k$. By property (b) of the atlas, $F_{i_{k+1}}=g_kF_{i_k}+c_k$ on $\mathsf p(\tilde W_k\cap\tilde W_{k+1})$ with $g_k\in G_3$, hence $\mathsf A_{k+1}=(g_k,c_k)\circ\mathsf A_k$, and $\mathsf A_m=(g,c)\circ\mathsf A_0$ with $g=g_{m-1}\cdots g_0\in G_3$. On the other hand, on $\tilde W_m$ we have $F_{i_0}\circ\mathsf p=F_{i_0}\circ\mathsf p\circ\operatorname{deck}^{-1}=\mathsf A_0\circ\operatorname{dev}\circ\operatorname{deck}^{-1}=\mathsf A_0\circ\mathsf R_\tau^{-1}\circ\operatorname{dev}$, so $\mathsf A_m=\mathsf A_0\mathsf R_\tau^{-1}$. Therefore $g=\mathsf a\mathsf R_\tau^{-1}\mathsf a^{-1}$, with $\mathsf a\in\mathrm O(3)$ the linear part of $\mathsf A_0$. So $G_3$ contains a rotation by the angle $\tau$. The rotation angles of the elements of $G_3$ are $0$, $\pm\pi/2$, $\pm2\pi/3$ and $\pi$, and $0<\tau<2\pi$; hence $\tau$, and with it $\beta=2\pi-\tau$, belongs to the set in \eqref{eq:p3-angles}.
\end{proof}

\subsection{The second curvature measure}
For a closed convex set $C\subset\R^4$ with nonempty interior, $\rho>0$ and a bounded Borel set $\eta\subset\R^4$ let $\mathsf A_\rho(C,\eta)$ be the set of points $z\notin C$ with $\dist(z,C)\le\rho$ whose nearest point in $C$ lies in $\eta$. By the local Steiner formula \cite[Sect.~4.1, 4.2]{Sch},
\[
 \HH^4\big(\mathsf A_\rho(C,\eta)\big)=\sum_{k=1}^4\mathsf a_k(C,\eta)\,\rho^k
\]
with nonnegative measures $\mathsf a_k(C,\cdot)$ on the bounded Borel sets, concentrated on $\partial C$; by countable additivity they extend to all Borel sets. We put $\sigma_C=3\,\mathsf a_3(C,\cdot)$; in the notation of \cite{Sch} this is three times the curvature measure $C_1(C,\cdot)$. The following properties are used. They are stated in \cite{Sch} for convex bodies. They extend to closed convex sets and bounded Borel sets, because $\mathsf A_\rho(C,\eta)=\mathsf A_\rho(C\cap\bar B_R,\eta)$ when $\eta\subset B_{R-\rho}$: a point $z$ of either set lies in $B_R$, and its nearest points $p$ in $C$ and $p'$ in $C\cap\bar B_R$ coincide as soon as one of them lies in $\eta$, since otherwise the points of the segment $[p',p]$ near $p'$ would belong to $C\cap\bar B_R$ and be nearer to $z$ than $p'$, or $p'$ would be a second nearest point in $C$.
\begin{enumerate}[label=\textup{($\sigma$\arabic*)},nosep]
\item If $O\subset\R^4$ is open and $\partial C\cap O$ is a hypersurface of class $C^2$ with the unit normal $\nu$ and the principal curvatures $\kappa_1,\kappa_2,\kappa_3\ge0$, then $\sigma_C=\sigma_2\,\HH^3\res\partial C$ on the Borel subsets of $O$, with $\sigma_2=\kappa_1\kappa_2+\kappa_1\kappa_3+\kappa_2\kappa_3$; for the normal map $(y,t)\mapsto y+t\nu(y)$ maps $\eta\times(0,\rho]$ bijectively onto $\mathsf A_\rho(C,\eta)$ if $\eta\subset\partial C\cap O$, and it has the Jacobian $\prod_i(1+t\kappa_i)$.
\item \emph{Locality.} If $C\cap O=C'\cap O$ for an open set $O$, then $\sigma_C$ and $\sigma_{C'}$ agree on the Borel subsets of $O$.
\item \emph{Weak continuity.} If $C_j\cap\bar B_R\to C\cap\bar B_R$ in the Hausdorff distance for every large $R$, then $\int\varphi\,\dd\sigma_{C_j}\to\int\varphi\,\dd\sigma_C$ for every $\varphi\in C_c(\R^4)$.
\item \emph{Rigid motions and scaling.} $\sigma_{\lambda\rho C+a}(\lambda\rho\eta+a)=\lambda\,\sigma_C(\eta)$ for $\lambda>0$, $\rho\in\SO(4)$, $a\in\R^4$.
\end{enumerate}
\begin{lemma}[Growth, product cones, density]\label{lem:p3-density}
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\sigma_C(B_r(x))\le24\pi^2r$ for all $x\in\R^4$, $r>0$.
\item If $C=\ell\times\mathsf C'$ with a line $\ell$ and a closed convex cone $\mathsf C'\subset\ell^\perp$ with nonempty interior containing no line, then $\sigma_C=\beta\,\HH^1\res (\ell\times\{0\})$, where $\beta$ is the area of the polar cone of $\mathsf C'$ in the unit sphere of $\ell^\perp$.
\item At every $x\in S_3(C)$ the measures $r^{-1}(\mathsf D_{x,r})_\#\sigma_C$, $\mathsf D_{x,r}(z)=(z-x)/r$, converge weakly to $\beta(x)\HH^1\res \ell_x$ as $r\downarrow0$. In particular $\sigma_C(B_r(x))/r\to2\beta(x)$.
\item If $\beta\ge\mathsf b_0>0$ on $S_3(C)$, then $\HH^1(S_3(C)\cap E)\le(10/\mathsf b_0)\,\sigma_C(E_1)$ for every bounded set $E$, with $E_1$ the open $1$-neighbourhood of $E$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\mathsf A_r(C,B_r(x))\subset B_{2r}(x)$, whose volume is $8\pi^2r^4$, and all terms of the local Steiner formula are nonnegative; so $\frac13\sigma_C(B_r(x))r^3\le8\pi^2r^4$.

(ii) For bounded Borel sets $I\subset\ell$ and $\eta'\subset\ell^\perp$ the nearest-point map of $C$ is the product of the identity and the nearest-point map of $\mathsf C'$, so $\mathsf A_\rho(C,I\times\eta')=I\times\mathsf A'_\rho(\mathsf C',\eta')$ with the three-dimensional parallel set $\mathsf A'$, whose volume is a polynomial $\sum_{k=1}^3\mathsf a'_k(\eta')\rho^k$ with measures $\mathsf a'_k$. Since $\lambda\mathsf C'=\mathsf C'$, we have $\mathsf A'_{\lambda\rho}(\mathsf C',\lambda\eta')=\lambda\mathsf A'_\rho(\mathsf C',\eta')$, hence $\mathsf a'_3(\lambda\eta')=\mathsf a'_3(\eta')$ for all $\lambda>0$. A measure on $\partial\mathsf C'\setminus\{0\}$ that is finite on bounded sets and invariant under dilations vanishes, because the shells $\{2^k\le|c|<2^{k+1}\}$, $k\le0$, have equal measure and a bounded union. So $\mathsf a'_3=\mathsf a'_3(\{0\})\delta_0$, and $\mathsf A'_\rho(\mathsf C',\{0\})$ is the set of nonzero points of the polar cone of norm at most $\rho$, of volume $\beta\rho^3/3$. Hence $\sigma_C(I\times\eta')=\beta\,\HH^1(I)$ if $0\in\eta'$ and $0$ otherwise.

(iii) By \textup{($\sigma$4)}, $r^{-1}(\mathsf D_{x,r})_\#\sigma_C=\sigma_{(C-x)/r}$. The sets $(C-x)/r$ increase to a set with closure $\mathsf T_xC$ as $r\downarrow0$, so their intersections with closed balls converge in the Hausdorff distance, and \textup{($\sigma$3)}, \cref{lem:p3-rank3} and (ii) give the limit $\beta(x)\HH^1\res \ell_x$. The boundary of the unit ball has measure zero for the limit, whence the last statement.

(iv) Let $\delta\in(0,1)$. By (iii) every $x\in S_3(C)\cap E$ is the centre of a ball $B_{r_x}(x)$ with $5r_x<\delta$ and $\sigma_C(B_{r_x}(x))\ge\mathsf b_0r_x$. By Vitali's covering lemma there are disjoint balls $B_{r_i}(x_i)$ among them with $S_3(C)\cap E\subset\bigcup_iB_{5r_i}(x_i)$. The sum of the diameters $10r_i$ is at most $(10/\mathsf b_0)\sum_i\sigma_C(B_{r_i}(x_i))\le(10/\mathsf b_0)\sigma_C(E_1)$. Let $\delta\to0$.
\end{proof}
\begin{lemma}[Points of rank at least three]\label{lem:p3-curves}
Let $C\subsetneq\R^4$ be a closed convex set with nonempty interior. Then $S_3(C)\cup S_4(C)$ is contained in a countable union of Lipschitz curves.
\end{lemma}
\begin{proof}
It suffices to consider a graph chart with an $M$-Lipschitz convex function $f$ on a ball of $\R^3$; the points in question are those with $\dim\partial f(y)\ge2$. For such $y$ the projection of $\partial f(y)$ to one of the three coordinate planes contains a closed disc $\mathsf D(\mathsf c,\mathsf r)$ with rational centre and radius. Fix the plane, say that of $(y_1,y_2)$, and the disc, and let $y,y'$ be two points with this property, $w=(y_1'-y_1,y_2'-y_2)\ne0$. Choose $p\in\partial f(y)$ and $p'\in\partial f(y')$ whose projections are $\mathsf c+\mathsf rw/|w|$ and $\mathsf c-\mathsf rw/|w|$. Monotonicity of the subdifferential, $(p'-p)\cdot(y'-y)\ge0$, gives $2\mathsf r|w|\le(p_3'-p_3)(y_3'-y_3)\le2M|y_3'-y_3|$. So the set of these points is the graph of an $(M/\mathsf r)$-Lipschitz map over a subset of the $y_3$-axis, which extends to a Lipschitz curve. There are countably many planes and discs.
\end{proof}

\subsection{Flat pieces of the boundary carry no curvature}\label{sec:flatsigma}
On a smooth hypersurface the Gauss equation expresses $\sigma_2$ by the scalar curvature of the induced metric; so the measure $\sigma_C$ vanishes on a smooth piece of $\partial C$ that is intrinsically flat. The following proposition gives the same conclusion without any smoothness. It is the point of the proof at which the source refers to \cite[Claim~4.9]{LP}.
\begin{proposition}[Flat pieces]\label{prop:flatsigma}
Let $C\subsetneq\R^4$ be a closed convex set with nonempty interior, and $U\subset\partial C$ a relatively open set such that every point of $U$ has a neighbourhood in $U$ which is isometric, for the intrinsic distance $d_C$, to an open subset of $\R^3$. Then $\sigma_C(U)=0$.
\end{proposition}
The idea is the following. Let $F$ be the local isometry onto an open subset of $\R^3$, expressed in the coordinate $y$ of a graph chart with the function $f$. Then $\sum_k\partial_aF^k\partial_bF^k=\delta_{ab}+\partial_af\partial_bf$. For smooth functions $\sigma_2(D^2u)$ is a second derivative of the matrix $(\partial_au\,\partial_bu)$; so this identity gives $\sum_k\sigma_2(D^2F^k)=\sigma_2(D^2f)$. On the other hand $D^2F^k=c_kD^2f$ with a vector $c$ of length $|\nabla f|(1+|\nabla f|^2)^{-1/2}<1$, by the formula for the Christoffel symbols of the graph. Hence $\sigma_2(D^2f)=|c|^2\sigma_2(D^2f)$, and $\sigma_2(D^2f)=0$. All this survives without smoothness, in the form of an inequality between the two sides.
\begin{proof}
It is enough to find for every $x_0\in U$ a neighbourhood in $\partial C$ of $\sigma_C$-measure zero. Let $(\rho,\mathsf B,f)$ be a graph chart of $C$ with $x_0$ in its domain and with the constant $M$, $\Lambda=\sqrt{1+M^2}$, and $\rho x_0=\Phi(y_0)$. Let $r>0$, $r_1=(2\Lambda+3)r$, be such that $\overline B(y_0,r_1)\subset\mathsf B$, let $d_f$ be the intrinsic distance of the graph of $f$ over $B(y_0,r_1)$, and write $B=B(y_0,r)$. By Step~2 of the proof of \cref{lem:p3-tensoratlas}, applied to the chart $(\rho,B(y_0,r_1),f)$ and to the ball $B$, the distance $d_C$ of two points over $B$ is their distance $d_f$; this step uses only that the ball $\overline B(y_0,(2\Lambda+1)r)$ lies in $B(y_0,r_1)$. So, if $r$ is small enough, the hypothesis provides a homeomorphism $F$ of $B$ onto an open subset of $\R^3$ with
\begin{equation}\label{eq:flatiso}
 |F(y)-F(y')|=d_f(y,y')\qquad(y,y'\in B).
\end{equation}
In particular $|y-y'|\le|F(y)-F(y')|\le\Lambda|y-y'|$. We write $p=\nabla f$, $\lambda=\Delta f$, and $D^2f=\Theta\lambda$ with a field $\Theta$ of symmetric positive semidefinite matrices of trace one.

\emph{Step 1: $F$ is a difference of convex functions.} For $z\in B$ let $\mathsf e_z(y)=\frac12d_f(y,z)^2$, and let $D_1=2\Lambda r$. We claim that the function
\begin{equation}\label{eq:semiconcave}
 y\longmapsto\tfrac12\Lambda^2|y|^2+D_1f(y)-\mathsf e_z(y)
\end{equation}
is convex on $B$. Let first $g$ be a convex function of class $C^\infty$ with Lipschitz constant at most $M$ on a neighbourhood of $\overline B(y_0,r_1)$, and $\mathsf N$ its graph over $B(y_0,r_1)$ with the induced metric and distance $d_g$. Since $D^2g\ge0$, the second fundamental form $\mathrm{II}$ of $\mathsf N$ is semidefinite, and by the Gauss equation $\langle\Rm(V,T)T,V\rangle=\mathrm{II}(V,V)\mathrm{II}(T,T)-\mathrm{II}(V,T)^2\ge0$. Let $y,z\in B$. The lift of the segment $[z,y]$ has length at most $D_1$, and a curve in $\mathsf N$ which starts over $z$ and has length at most $(2\Lambda+1)r$ stays over the ball $\overline B(y_0,(2\Lambda+2)r)$, which is a compact subset of $B(y_0,r_1)$. So there is a shortest curve in $\mathsf N$ from $\Phi_g(z)$ to $\Phi_g(y)$; it is a geodesic $\gamma\colon[0,1]\to\mathsf N$ of constant speed $d_g(y,z)\le D_1$, which is a constant curve if $y=z$. Let $v\in\R^3$, let $V$ be the parallel vector field along $\gamma$ with $V(1)=D_v\Phi_g(y)$, and let $\gamma_\tau$ be the curve in $\mathsf N$ whose projection to $\R^3$ is that of $\gamma$ plus $\tau$ times the projection of the field $tV(t)$. Then $\gamma_\tau(0)=\Phi_g(z)$, $\gamma_\tau(1)=\Phi_g(y+\tau v)$, and the energy $E(\tau)=\frac12\int_0^1|\partial_t\gamma_\tau|^2\dd t$ is a smooth function with
\[
 \tfrac12d_g(y+\tau v,z)^2\le E(\tau)\ \ \text{for small }|\tau|,\qquad\tfrac12d_g(y,z)^2=E(0).
\]
The second derivative in $\R^4$ of the curve $\tau\mapsto\Phi_g(y+\tau v)$ at $\tau=0$ is $D^2g(y)[v,v]\,e_4$, and its covariant acceleration in $\mathsf N$ is the tangential part of this vector. By the formula for the second variation of the energy \cite[Ch.~9]{dC},
\[
 E''(0)=\int_0^1\big(|V|^2-t^2\langle\Rm(V,\gamma')\gamma',V\rangle\big)\dd t+D^2g(y)[v,v]\ e_4\cdot\gamma'(1)\ \le\ \Lambda^2|v|^2+D_1\,D^2g(y)[v,v].
\]
Hence the function $\varphi(\tau)=\frac12\Lambda^2|y+\tau v|^2+D_1g(y+\tau v)-\frac12d_g(y+\tau v,z)^2$ has at $\tau=0$ a lower support function: a function of class $C^2$ which is at most $\varphi$ near $\tau=0$, agrees with $\varphi$ at $\tau=0$, and has a nonnegative second derivative there. This holds at every point of a segment in $B$, for its direction $v$. A continuous function $\varphi$ on an interval with this property at every point is convex: otherwise there are $\alpha<\beta$ such that $\varphi-a$, with the affine function $a$ that agrees with $\varphi$ at $\alpha$ and $\beta$, is positive somewhere in $(\alpha,\beta)$; for small $\eta>0$ the function $\varphi-a+\eta(\tau-\alpha)(\tau-\beta)$ has a positive maximum over $[\alpha,\beta]$ at an interior point; if $b$ is the lower support function at this point, $b-a+\eta(\tau-\alpha)(\tau-\beta)$ has a local maximum there, although its second derivative there is at least $2\eta$. So \eqref{eq:semiconcave} is convex for $g$ in place of $f$. Apply this to the mollifications $g=f*\chi_\eps$ of $f$, which are convex with Lipschitz constants at most $M$. They converge to $f$ uniformly on $B(y_0,r_1)$, and by \cref{lem:p3-stab}, with $\varrho=r$, their distances converge to $d_f$ uniformly on $B\times B$. This proves the claim.

Since $F(B)$ is open there are $z_0,\dots,z_3\in B$ whose images $q_i=F(z_i)$ are affinely independent. By \eqref{eq:flatiso}, $\mathsf e_{z_i}=\frac12|F-q_i|^2$, hence
\[
 (q_i-q_0)\cdot F=\mathsf e_{z_0}-\mathsf e_{z_i}+\tfrac12\big(|q_i|^2-|q_0|^2\big)\qquad(i=1,2,3),
\]
and the functions on the right are differences of two convex functions, by \eqref{eq:semiconcave}. So the components of $F$ are differences of convex functions on $B$, and by \cref{lem:p3-convexbv}(a) the bounded matrix field $\mathsf A=DF$ belongs to $BV_{\rm loc}(B)$.

\emph{Step 2: the metric.} Almost everywhere in $B$
\begin{equation}\label{eq:flatmetric}
 \mathsf A^\top\mathsf A=I+pp^\top .
\end{equation}
Indeed, let $f$ and $F$ be differentiable at $y$, and $v\in\R^3$. The numbers $d_f(y,y+tv)/t$ tend to $|\mathsf A(y)v|$ as $t\downarrow0$ by \eqref{eq:flatiso}. They are at least $|\Phi(y+tv)-\Phi(y)|/t$, which tends to $|X(p(y))v|$; and they are at most $\frac1t\int_0^t(|v|^2+(q_\tau\cdot v)^2)^{1/2}\dd\tau$, $q_\tau\in\partial f(y+\tau v)$, the length of the lift of the segment divided by $t$, which tends to the same number, by \cref{lem:p3-convexbv}(d),(b).

\emph{Step 3: the second derivatives.} We show that there is a Borel map $c\colon B\to\R^3$ with
\begin{equation}\label{eq:weingarten}
 D_a\partial_bF=c\,D_a\partial_bf\quad(a,b=1,2,3),\qquad|c|\le\vartheta:=\frac M\Lambda<1 .
\end{equation}
Let $\mathsf A_b=\partial_bF$ be the columns of $\mathsf A$. The measures $D_a\mathsf A_b$ and $D_ap_b$ are symmetric in $a,b$, and so are their diffuse parts and their jump parts.

\emph{The diffuse part.} Almost everywhere with respect to $|D^{\rm d}\mathsf A|+|D^{\rm d}p|$ the approximate limits $\tilde{\mathsf A}$ and $\tilde p$ exist, and they satisfy \eqref{eq:flatmetric}. Differentiating \eqref{eq:flatmetric} with the chain rule \cite[Thm.~3.96]{AFP}, with the remark made in Step~2 of the proof of \cref{lem:p3-transport}, we get, with $\mathsf H_{ab}=D^{\rm d}_ap_b$ and $\mathsf t_{ab,c}=\tilde{\mathsf A}_c\cdot D^{\rm d}_a\mathsf A_b$,
\[
 \mathsf t_{ab,c}+\mathsf t_{ac,b}=\tilde p_c\,\mathsf H_{ab}+\tilde p_b\,\mathsf H_{ac}.
\]
Add to this identity the one with $a$ and $b$ exchanged, and subtract the one in which $a,b,c$ are replaced by $c,a,b$. By the symmetry in the first two indices, $2\mathsf t_{ab,c}=2\tilde p_c\mathsf H_{ab}$. So $\tilde{\mathsf A}^\top D^{\rm d}_a\mathsf A_b=\tilde p\,\mathsf H_{ab}$, that is, $D^{\rm d}_a\mathsf A_b=c\,D^{\rm d}_ap_b$ with $c=(\tilde{\mathsf A}^\top)^{-1}\tilde p$, and $|c|^2=\tilde p\cdot(I+\tilde p\tilde p^\top)^{-1}\tilde p=|\tilde p|^2/(1+|\tilde p|^2)\le\vartheta^2$.

\emph{The jumps.} At $\HH^2$-almost every point $y$ of $J_{\mathsf A}\cup J_p$ both $\mathsf A$ and $p$ have one-sided approximate limits $\mathsf A^\pm$, $p^\pm$ with respect to one unit normal $\xi$, equal to each other for the function that does not jump \cite[Thm.~3.78]{AFP}, and \eqref{eq:flatmetric} holds for them. The jump parts are $(\mathsf A_b^+-\mathsf A_b^-)\xi_a\HH^2$ and $(p_b^+-p_b^-)\xi_a\HH^2$. By the symmetry, $\mathsf A^+-\mathsf A^-=c'\otimes\xi$ and $p^+-p^-=\mathsf j\,\xi$ with $c'\in\R^3$ and $\mathsf j\in\R$. We have to show that $c'=\mathsf jc$ with $|c|\le\vartheta$. Write $p^\pm=p_\tau+s_\pm\xi$ with $p_\tau\perp\xi$, so that $\mathsf j=s_+-s_-$, and let $\mathsf b=1+|p_\tau|^2$. On $\xi^\perp$ the two matrices $\mathsf A^\pm$ agree; they map $\xi^\perp$ onto a plane $\mathsf E$. Let $\mathsf n$ be a unit normal of $\mathsf E$, and $w_0\in\mathsf E$ the vector with $w_0\cdot\mathsf A^\pm a=p_\tau\cdot a$ for $a\perp\xi$. By \eqref{eq:flatmetric}, $|w_0|^2=p_\tau\cdot(I+p_\tau p_\tau^\top)^{-1}p_\tau=1-1/\mathsf b$, and $\mathsf A^\pm\xi\cdot\mathsf A^\pm a=s_\pm\,p_\tau\cdot a$ for $a\perp\xi$, $|\mathsf A^\pm\xi|^2=1+s_\pm^2$; hence
\[
 \mathsf A^\pm\xi=s_\pm w_0+\iota_\pm\,\mathsf m(s_\pm)\,\mathsf n,\qquad\mathsf m(s)=\Big(1+\frac{s^2}{\mathsf b}\Big)^{1/2},\qquad\iota_\pm\in\{1,-1\}.
\]
The two signs are equal. To see this, note that the maps $v\mapsto(F(y+tv)-F(y))/t$ converge uniformly on the unit ball, as $t\downarrow0$, to the map $F_0$ with $F_0(v)=\mathsf A^+v$ for $v\cdot\xi>0$ and $F_0(v)=\mathsf A^-v$ for $v\cdot\xi<0$, because they are Lipschitz and their differentials converge in $L^1$. By \eqref{eq:flatiso}, $|F_0(v)-F_0(v')|\ge|v-v'|$. If the signs were different, the images under $F_0$ of the two open half balls would lie on the same side of $\mathsf E$, and both would contain all points of this side near $0$; so $F_0$ would not be injective. Choose $\mathsf n$ such that $\iota_\pm=1$. Then $c'=\mathsf A^+\xi-\mathsf A^-\xi=\mathsf j\,w_0+(\mathsf m(s_+)-\mathsf m(s_-))\,\mathsf n$. If $\mathsf j=0$, then $c'=0$. If $\mathsf j\ne0$, by the mean value theorem $c'/\mathsf j=w_0+\mathsf m'(s)\,\mathsf n$ for a number $s$ between $s_-$ and $s_+$, and with $q=p_\tau+s\xi$
\[
 \Big|\frac{c'}{\mathsf j}\Big|^2=1-\frac1{\mathsf b}+\frac{s^2}{\mathsf b(\mathsf b+s^2)}=1-\frac1{\mathsf b+s^2}=\frac{|q|^2}{1+|q|^2}\le\vartheta^2 ,
\]
because $q$ lies in the segment $[p^-,p^+]$ and $|q|\le M$. This proves \eqref{eq:weingarten}; the two definitions of $c$ concern disjoint sets, because the diffuse parts vanish on the rectifiable set $J_{\mathsf A}\cup J_p$.

\emph{Step 4: the quadratic form.} For symmetric matrices let $\mathsf s(A,B)=\frac12(\tr A\tr B-\tr AB)$. Then $\mathsf s(A,A)=\sigma_2(A)$ is the second elementary symmetric function of the eigenvalues, and $\mathsf s(A,B)\ge0$ for $A,B\ge0$, since $\tr AB\le\tr A\tr B$. Let $B'$ be a smaller concentric open ball, $\chi_\eps$ a nonnegative mollifier, $f_\eps=f*\chi_\eps$ and $F_\eps=F*\chi_\eps$. By \eqref{eq:weingarten}, for small $\eps$ and $y\in B'$,
\[
 D^2F^k_\eps(y)=\int\chi_\eps(y-z)\,c_k(z)\,\Theta(z)\,\dd\lambda(z)\quad(k=1,2,3),\qquad D^2f_\eps(y)=\int\chi_\eps(y-z)\,\Theta(z)\,\dd\lambda(z),
\]
and as $|c(z)\cdot c(z')|\le\vartheta^2$,
\begin{equation}\label{eq:flatineq}
\begin{aligned}
 \sum_{k=1}^3\sigma_2\big(D^2F^k_\eps(y)\big)&=\iint\chi_\eps(y-z)\chi_\eps(y-z')\,c(z)\cdot c(z')\ \mathsf s\big(\Theta(z),\Theta(z')\big)\,\dd\lambda(z)\,\dd\lambda(z')\\
 &\le\vartheta^2\,\sigma_2\big(D^2f_\eps(y)\big).
\end{aligned}
\end{equation}
On the other hand, for a smooth function $u$,
\[
 \sigma_2(D^2u)=\tfrac12\Big(\sum_{a,b}\partial_a\partial_b\big(\partial_au\,\partial_bu\big)-\Delta|\nabla u|^2\Big).
\]
Let $\psi\in C_c^\infty(B')$, $\psi\ge0$. Integrating by parts twice we see that $\int\psi\,\sigma_2(D^2u)$ is a linear function $S_\psi$ of the matrix field $(\partial_au\,\partial_bu)$, which is continuous for the convergence of these fields in $L^1(B')$. As $\eps\to0$ the gradients of $f_\eps$ and $F^k_\eps$ converge in $L^2(B')$ to those of $f$ and $F^k$. By \eqref{eq:flatmetric}, $\sum_k\partial_aF^k\partial_bF^k=\delta_{ab}+\partial_af\,\partial_bf$, and $S_\psi$ vanishes on the constant field $\delta_{ab}$. Therefore
\[
 \lim_{\eps\to0}\int\psi\sum_k\sigma_2(D^2F^k_\eps)=S_\psi\Big(\sum_k\partial_aF^k\partial_bF^k\Big)=S_\psi(\partial_af\,\partial_bf)=\lim_{\eps\to0}\int\psi\,\sigma_2(D^2f_\eps).
\]
With \eqref{eq:flatineq} the last limit is at most $\vartheta^2$ times itself. It is nonnegative, and $\vartheta<1$. So
\begin{equation}\label{eq:flatzero}
 \lim_{\eps\to0}\int\psi\,\sigma_2(D^2f_\eps)\,\dd y=0\qquad\text{for all }\psi\in C_c^\infty(B'),\ \psi\ge0 .
\end{equation}

\emph{Step 5: the curvature measure.} Let $C'$ and $C'_\eps$ be the closed convex sets of the points $(y,z)$ with $y\in\overline{B'}$ and $z\ge f(y)$, respectively $z\ge f_\eps(y)$. Near the points of the graph of $f$ over $B'$ the set $\rho(C)$ coincides with $C'$; so by \textup{($\sigma$2)} it suffices to show that $\sigma_{C'}(B'\times\R)=0$, the measure $\sigma_C$ being transported by rigid motions. As $\eps\to0$, $C'_\eps\cap\overline B_R\to C'\cap\overline B_R$ for every large $R$. Over $B'$ the boundary of $C'_\eps$ is the smooth graph of $f_\eps$. With $p_\eps=\nabla f_\eps$ its metric is $\mathsf g=I+p_\eps p_\eps^\top\ge I$, and its principal curvatures are the eigenvalues of $(1+|p_\eps|^2)^{-1/2}\mathsf g^{-1/2}D^2f_\eps\,\mathsf g^{-1/2}$, which are nonnegative and not larger than the corresponding eigenvalues of $(1+|p_\eps|^2)^{-1/2}D^2f_\eps$, by the minimax principle. By \textup{($\sigma$1)}, for every $\varphi\in C_c(B'\times\R)$, $\varphi\ge0$,
\[
 \int\varphi\,\dd\sigma_{C'_\eps}\le\int_{B'}\varphi(y,f_\eps(y))\,\frac{\sigma_2(D^2f_\eps(y))}{1+|p_\eps|^2}\,\big(1+|p_\eps|^2\big)^{1/2}\,\dd y\le\int_{B'}\varphi(y,f_\eps(y))\,\sigma_2(D^2f_\eps(y))\,\dd y ,
\]
and the right-hand side tends to zero by \eqref{eq:flatzero}, with a function $\psi$ which dominates $\varphi(y,z)$ for all $z$. By \textup{($\sigma$3)}, $\int\varphi\,\dd\sigma_{C'}=0$. So $\sigma_{C'}(B'\times\R)=0$.
\end{proof}

\subsection{Rank four: the link is a branched covering}
Let $\mathsf Q=S^2/G_3$ with the quotient distance. It is a sphere, the quotient map is a local isometry away from the $26$ points of $S^2$ on rotation axes, and these points form three orbits, which give the three \emph{poles} $\mathsf y_4,\mathsf y_3,\mathsf y_2$ of $\mathsf Q$; near $\mathsf y_k$ the space $\mathsf Q$ is isometric to a neighbourhood of a pole of $\mathsf S_{\gamma_k}$, $\gamma_k=2\pi/k$. The area of $\mathsf Q$ is $4\pi/24=\pi/6$.
\begin{lemma}[Links]\label{lem:p3-link}
Let $\mathsf T\subset\R^4$ be a closed convex cone with nonempty interior containing no line. Assume that $\mathsf T$ has the atlas property and that so has $\mathsf T_v\mathsf T$ for every $v\in S_3(\mathsf T)$. Let $\mathsf L$ be the link of $\mathsf T$ and $\mathsf L_3=\mathsf L\cap S_3(\mathsf T)$. Then:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\mathsf L_3$ is finite, and every $u\in\mathsf L\setminus\mathsf L_3$ has a neighbourhood in $(\mathsf L,d_{\mathsf L})$ isometric to an open subset of $S^2$.
\item There are a continuous map $q\colon\mathsf L\to\mathsf Q$ and an integer $d\ge1$ such that $q$ restricts to a $d$-sheeted covering $\mathsf L\setminus q^{-1}(\{\mathsf y_2,\mathsf y_3,\mathsf y_4\})\to\mathsf Q\setminus\{\mathsf y_2,\mathsf y_3,\mathsf y_4\}$ which is a local isometry, and $\mathsf L_3\subset q^{-1}(\{\mathsf y_2,\mathsf y_3,\mathsf y_4\})$.
\item $\displaystyle\sum_{x\in\mathsf L_3}\beta(x)=4\pi-\frac{d\pi}6$; in particular $d\le24$.
\item $(\mathsf L,d_{\mathsf L})$ is isometric to the metric completion of the covering space in \textup{(b)} with the pulled-back length distance.
\end{enumerate}
Consequently the spaces $(\mathsf L,d_{\mathsf L})$ arising in this way form finitely many isometry classes, and there is a constant $\mathsf g_0>0$, independent of $\mathsf T$, with
\begin{equation}\label{eq:p3-gap}
 \diam(\mathsf L,d_{\mathsf L})\le\pi-\mathsf g_0 .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1: finiteness of $\mathsf L_3$.} A point $v\ne0$ of $\partial\mathsf T$ has rank at most three, since $N_v\mathsf T\subset v^\perp$, and the rank is constant on open rays; so $S_3(\mathsf T)$ is the union of the rays through $\mathsf L_3$. By \cref{lem:p3-rank3}, applied to the points of $S_3(\mathsf T)$, we have $\beta\ge\pi/2$ there, and \cref{lem:p3-density}(iv) and (i) give $\HH^1(S_3(\mathsf T)\cap\{1\le|v|\le2\})<\infty$. Each ray meets this shell in a segment of length one. So $\mathsf L_3$ is finite.

\emph{Step 2: directions.} Let $u\in\mathsf L\setminus\mathsf L_3$. The point $u$ has rank at most two; let $F$ be a chart of the atlas near $u$ and $W$ a neighbourhood as in (a) of \cref{def:p3-atlas}. By \cref{lem:p3-cone}(b), $d_{\mathsf T}(\mathsf ru,\mathsf su)=|\mathsf r-\mathsf s|$, so $\mathsf r\mapsto F(\mathsf ru)$ is a straight line of unit speed near $\mathsf r=1$: $F(\mathsf ru)=a_u+\mathsf rb_u$ with $|b_u|=1$. The same holds for $v\in\mathsf L$ near $u$, and for $\mathsf r,\mathsf s$ near $1$,
\[
 |a_u-a_v+\mathsf rb_u-\mathsf sb_v|^2=\mathsf r^2+\mathsf s^2-2\mathsf r\mathsf s\cos d_{\mathsf L}(u,v).
\]
Comparing the coefficients of these polynomials in $(\mathsf r,\mathsf s)$ gives $a_u=a_v$ and $b_u\cdot b_v=\cos d_{\mathsf L}(u,v)$. So $v\mapsto b_v$ preserves distances from a neighbourhood of $u$ in $(\mathsf L,d_{\mathsf L})$ into $S^2$ with its angular distance; by \cref{lem:p3-cone}(a) and invariance of domain its image is open. This proves (a). If $F'$ is another chart near $u$, then $F'=gF+c$ near $u$ with $g\in G_3$, so $b'_v=gb_v$: the class $q(v)$ of $b_v$ in $\mathsf Q$ does not depend on the chart, and $q\colon\mathsf L\setminus\mathsf L_3\to\mathsf Q$ is continuous and does not increase the lengths of curves.

\emph{Step 3: extension.} Near $x\in\mathsf L_3$ use bi-Lipschitz coordinates of $\mathsf L$. Two points of the punctured disc of radius $\mathsf h$ about $x$ are joined in $\mathsf L\setminus\mathsf L_3$ by a curve of length at most $C\mathsf h$. So the image under $q$ of this punctured disc has diameter at most $C\mathsf h$, and $q$ has a limit at $x$. The extended map $q\colon\mathsf L\to\mathsf Q$ is continuous. It is $1$-Lipschitz: along a curve in $\mathsf L$ parametrised by arc length, the function $a\mapsto d_{\mathsf Q}(q(\text{curve}(a)),\mathsf y)$ is continuous, locally $1$-Lipschitz on the open set of parameters where the curve is not in $\mathsf L_3$, and takes finitely many values elsewhere. Such a function $\varphi$ is $1$-Lipschitz: the interval between $\varphi(a)$ and $\varphi(b)$ is contained in $\varphi([a,b])$, whose measure is at most the total length of the components of the open set in $[a,b]$, plus the measure of a finite set. This holds for every $\mathsf y\in\mathsf Q$.

\emph{Step 4: a covering.} Let $\mathsf D=\{\mathsf y_2,\mathsf y_3,\mathsf y_4\}\cup q(\mathsf L_3)$, $\mathsf Q^\circ=\mathsf Q\setminus\mathsf D$ and $\mathsf L^\circ=\mathsf L\setminus q^{-1}(\mathsf D)$. On $\mathsf L^\circ$ the map $q$ is locally the composition of the isometry $v\mapsto b_v$ with the quotient map at a point with trivial stabiliser, so $q\colon\mathsf L^\circ\to\mathsf Q^\circ$ is a local isometry. It is proper, since the preimage of a compact subset of $\mathsf Q^\circ$ is closed in the compact space $\mathsf L$. The set $\mathsf L^\circ$ is not empty, since $q$ is an open map on the nonempty open set $\mathsf L\setminus\mathsf L_3$ and $\mathsf D$ is finite. A proper local homeomorphism onto its image, which is open and closed in the connected surface $\mathsf Q^\circ$, is a covering with finitely many sheets; let $d$ be their number.

\emph{Step 5: ends.} Let $\mathsf y\in\mathsf D$, with cone angle $\gamma_{\mathsf y}$ ($\gamma_{\mathsf y}=2\pi$ if $\mathsf y$ is not a pole), and let $\mathsf r_0>0$ be so small that the closed disc of radius $\mathsf r_0$ about $\mathsf y$ contains no other point of $\mathsf D$ and is isometric to a disc about a pole of $\mathsf S_{\gamma_{\mathsf y}}$. Over the punctured disc the covering splits into finitely many connected components; each is a cyclic covering of some degree $m$ and is isometric, with its length distance, to the punctured disc of radius $\mathsf r_0$ about a pole of $\mathsf S_{m\gamma_{\mathsf y}}$. In such a component $\mathsf E$ the part $\{\psi\le\mathsf h\}$ has diameter at most $(2+m\gamma_{\mathsf y})\mathsf h$ for the length distance, hence for $d_{\mathsf L}$; so the end $\psi\to0$ of $\mathsf E$ converges in $\mathsf L$ to one point $x_{\mathsf E}$, and $q(x_{\mathsf E})=\mathsf y$. Conversely let $x\in q^{-1}(\mathsf y)$. The set $q^{-1}(\mathsf D)\setminus\mathsf L_3$ is discrete in $\mathsf L\setminus\mathsf L_3$ by Step 2, so $\mathsf L^\circ$ is dense in $\mathsf L$, and $x$ is the limit of points of $\mathsf L^\circ$, which eventually lie over the punctured disc and, along a subsequence, in one component $\mathsf E$; then $x=x_{\mathsf E}$. So $q^{-1}(\mathsf D)$ is finite. For $x\in q^{-1}(\mathsf y)$ a small punctured neighbourhood of $x$ is connected, lies in $\mathsf L^\circ$ and over the punctured disc, hence in one component; so $\mathsf E\mapsto x_{\mathsf E}$ is a bijection. We write $m_x$ for the degree of the component $\mathsf E$ with $x_{\mathsf E}=x$; then
\begin{equation}\label{eq:p3-degree}
 \sum_{x\in q^{-1}(\mathsf y)}m_x=d\qquad\text{for every }\mathsf y\in\mathsf D .
\end{equation}

\emph{Step 6: the distance near the fibre points.} Let $x=x_{\mathsf E}$ and let $\mathsf E'=\{\psi<\mathsf r_0/4\}\subset\mathsf E$. For $u,v\in\mathsf E'$ the distance in the model $\mathsf S_{m_x\gamma_{\mathsf y}}$ is less than $\mathsf r_0/2$ and is attained up to any error by curves in $\mathsf E$, whose lengths are the same in $\mathsf L$; so $d_{\mathsf L}(u,v)$ is at most the model distance. Conversely a curve in $\mathsf L$ from $u$ that leaves $\mathsf E\cup\{x\}$ has length at least $3\mathsf r_0/4$, since $q$ is $1$-Lipschitz, and a curve in $\mathsf E\cup\{x\}$ through $x$ can be replaced by a curve in $\mathsf E$ at an arbitrarily small cost in length, by the bi-Lipschitz coordinates at $x$. Hence $d_{\mathsf L}$ coincides on $\mathsf E'\cup\{x\}$ with the distance of the disc of radius $\mathsf r_0/4$ about a pole of $\mathsf S_{m_x\gamma_{\mathsf y}}$. The same argument with $\mathsf L^\circ$ in place of $\mathsf E$ shows that $d_{\mathsf L}$ is the length distance of $\mathsf L^\circ$, and $\mathsf L$ is its completion.

\emph{Step 7: the cone angles.} Let $x\in q^{-1}(\mathsf y)$ and $\alpha=m_x\gamma_{\mathsf y}$. If $x\notin\mathsf L_3$, a neighbourhood of $x$ is isometric to an open subset of $S^2$ by (a) and to a disc about a pole of $\mathsf S_\alpha$ by Step 6; comparing the lengths of small circles about $x$ gives $\alpha=2\pi$. Let $x\in\mathsf L_3$. By Step 6, \cref{lem:p3-cone}(b) and \eqref{eq:p3-conedist}, a neighbourhood of the point $x$ in $(\partial\mathsf T,d_{\mathsf T})$ is isometric to a neighbourhood of an axis point in $\R\times\mathsf C_\alpha$. The dilations about that point act on $\R\times\mathsf C_\alpha$ by homotheties, so the pointed spaces $(\partial\mathsf T,r^{-1}d_{\mathsf T},x)$ converge to $\R\times\mathsf C_\alpha$ as $r\downarrow0$. By \cref{lem:p3-tangent,lem:p3-rank3} they converge to $\R\times\mathsf C_{2\pi-\beta(x)}$. Pointed Gromov--Hausdorff limits of this kind are unique up to isometry \cite[Sect.~8.1]{BBI}, and the isometry respects the base points, which lie on the axes. Hence
\begin{equation}\label{eq:p3-fibre-angle}
 m_x\gamma_{q(x)}=2\pi-\beta(x)\quad(x\in\mathsf L_3),\qquad m_x\gamma_{q(x)}=2\pi\quad(x\in q^{-1}(\mathsf D)\setminus\mathsf L_3).
\end{equation}
If $x\in\mathsf L_3$ and $q(x)$ were not a pole, the first relation would read $2\pi m_x=2\pi-\beta(x)<2\pi$, which is impossible. So $q(\mathsf L_3)$ consists of poles and $\mathsf D=\{\mathsf y_2,\mathsf y_3,\mathsf y_4\}$. This is (b), and (d) follows from the last statement of Step~6.

\emph{Step 8: the count.} Let $\mathsf n=\#q^{-1}(\mathsf D)$. The surface $\mathsf L^\circ$ is a sphere with $\mathsf n$ punctures and covers the sphere with three punctures $d$ times; comparing Euler characteristics, $2-\mathsf n=-d$. By \eqref{eq:p3-fibre-angle} and \eqref{eq:p3-degree},
\[
 \sum_{x\in\mathsf L_3}\beta(x)=\sum_{x\in q^{-1}(\mathsf D)}\big(2\pi-m_x\gamma_{q(x)}\big)=2\pi\mathsf n-d\Big(\pi+\frac{2\pi}3+\frac\pi2\Big)=4\pi-\frac{d\pi}6 .
\]
This is (c), and $d\le24$ because the left-hand side is nonnegative.

\emph{Step 9: finiteness and the gap.} The coverings of degree $d$ of the sphere with three punctures correspond to the conjugacy classes of homomorphisms of a free group on two generators into the symmetric group on $d$ letters; there are finitely many for each $d\le24$. By (d) the covering determines $(\mathsf L,d_{\mathsf L})$ up to isometry. Each of the finitely many spaces that arise has diameter less than $\pi$ by \cref{lem:p3-cone}(c). This gives $\mathsf g_0$.
\end{proof}
\begin{lemma}[Finitely many points of rank four; closedness]\label{lem:p3-vertices}
Let $K\subset\R^4$ be a convex body.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If the links of the cones $\mathsf T_xK$, $x\in S_4(K)$, satisfy \eqref{eq:p3-gap} with one constant $\mathsf g_0>0$, then $S_4(K)$ is finite.
\item If $\beta\ge\mathsf b_0>0$ on $S_3(K)$, then the limit of a convergent sequence in $S_3(K)$ lies in $S_3(K)\cup S_4(K)$, and $x\mapsto\ell_x$ is continuous on $S_3(K)$. If moreover $S_4(K)$ is finite, then $S_3(K)\cup S_4(K)$ is closed.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Two points of the solid section $\Theta=\mathsf T\cap S^3$ of a cone $\mathsf T=\mathsf T_xK$ at maximal spherical distance lie on its boundary $\mathsf L$: the distance is less than $\pi$ because $\mathsf T$ contains no line, and an end point in the interior could be moved away from the other one along a great circle. For points of $\mathsf L$ the spherical distance is at most $d_{\mathsf L}$. So the spherical diameter of $\Theta$ is at most $\pi-\mathsf g_0$. Suppose $S_4(K)$ is infinite. The interiors of the normal cones at distinct boundary points are disjoint, so there are distinct $x_k\in S_4(K)$ with $\HH^3(\Omega_{x_k})\to0$. Along a subsequence the sections $\Theta_k$ of $\mathsf T_{x_k}K$ converge in the Hausdorff distance to a compact set $\Theta_\infty$, and the cones over them converge to a closed convex cone $\mathsf T_\infty$ with section $\Theta_\infty$ of spherical diameter at most $\pi-\mathsf g_0$. So $\mathsf T_\infty$ contains no line, its polar cone has an interior point $n_0$, which we take of unit length, and by compactness $n_0\cdot v\le-2\mathsf c$ on $\Theta_\infty$ for some $\mathsf c>0$. For large $k$ then $n_0\cdot v\le-\mathsf c$ on $\Theta_k$, so every unit vector $n$ with $|n-n_0|<\mathsf c$ is negative on $\Theta_k$ and belongs to $N_{x_k}K$. This bounds $\HH^3(\Omega_{x_k})$ from below, a contradiction.

(b) Let $x_j\in S_3(K)$, $x_j\to x$. Pass to a subsequence along which $\ell_{x_j}\to\ell_\infty$ and $\Omega_{x_j}\to\Omega_\infty$ in the Hausdorff distance. Then $\Omega_\infty\subset N_xK\cap\ell_\infty^\perp\cap S^3$, because the set of pairs of a boundary point and a normal is closed. Choose rotations $\mathsf R_j\to\mathrm{id}$ with $\mathsf R_j\ell_{x_j}=\ell_\infty$. For every $\eps>0$ the sets $\mathsf R_j\Omega_{x_j}$ lie eventually in the closed $\eps$-neighbourhood of $\Omega_\infty$ in the two-sphere $S^3\cap\ell_\infty^\perp$, whose area is therefore at least $\mathsf b_0$; letting $\eps\to0$, $\HH^2(\Omega_\infty)\ge\mathsf b_0$. A subset of positive area of a great two-sphere spans its three-space. So $\dim N_xK\ge3$, and if $x\in S_3(K)$ then $\ell_\infty^\perp=\spn N_xK$, that is, $\ell_\infty=\ell_x$. This holds for every convergent subsequence. The last statement is clear.
\end{proof}

\section{From the atlas to a polytope II: straightness and the conclusion}\label{sec:p3-straight}
We continue the proof of \cref{thm:p3-polytope}. By \cref{lem:p3-rank3,lem:p3-link,lem:p3-vertices} a convex body $K$ as in that theorem has finitely many points of rank four, the set $S_3(K)\cup S_4(K)$ is closed, the axes $\ell_x$ depend continuously on $x\in S_3(K)$, and $\beta$ takes its values in the finite set \eqref{eq:p3-angles}. In this section the second curvature measure $\sigma_K$ is shown to be carried by $S_3(K)$, and a balance identity for $\sigma_K$ forces $S_3(K)$ to consist of straight segments. Throughout, $K\subset\R^4$ is a convex body with $B(o,r_{\rm in})\subset K$.

\subsection{The curvature measure is carried by the points of rank three}
\begin{proposition}[Identification of $\sigma_K$]\label{prop:p3-sigma}
Let $K$ have the atlas property, let $\beta\ge\pi/2$ on $S_3(K)$ and let $S_4(K)$ be finite. Then $\HH^1(S_3(K))<\infty$, the set $S_3(K)$ is countably $\HH^1$-rectifiable, its approximate tangent line at $\HH^1$-almost every point $x$ is the axis $\ell_x$, and
\begin{equation}\label{eq:p3-sigma}
 \sigma_K=\beta\,\HH^1\res  S_3(K).
\end{equation}
\end{proposition}
\begin{proof}
Let $U=\bigcup_iU_i$ be the union of the chart domains of the atlas. It is relatively open in $\partial K$, and by property (a) of \cref{def:p3-atlas} every point of $U$ has a neighbourhood in $U$ which is isometric to an open subset of $\R^3$. So $\sigma_K(U)=0$ by \cref{prop:flatsigma}.

The sets $\{x\in\partial K:\dim N_xK\ge k\}$ are countable unions of compact sets, so $S_3(K)$ is a Borel set. The complement of $U$ in $\partial K$ lies in $S_3(K)\cup S_4(K)$, and $\sigma_K$ has no atoms by \cref{lem:p3-density}(i). So $\sigma_K$ is carried by $S_3(K)$. By \cref{lem:p3-density}(iv), $\HH^1(S_3(K))\le(20/\pi)\sigma_K(\R^4)<\infty$. A subset $E\subset S_3(K)$ with $\HH^1(E)=0$ is covered by balls of radii $r_i$ with $\sum_ir_i$ arbitrarily small, so $\sigma_K(E)=0$ by \cref{lem:p3-density}(i); by the Radon--Nikodym theorem $\sigma_K=\theta\,\HH^1\res  S_3(K)$ with an integrable density $\theta$. The set $S_3(K)$ is countably $\HH^1$-rectifiable by \cref{lem:p3-curves}. Hence at $\HH^1$-almost every $x\in S_3(K)$ the set has an approximate tangent line $\mathrm{Tan}_x$, and $r^{-1}(\mathsf D_{x,r})_\#\sigma_K\to\theta(x)\HH^1\res \mathrm{Tan}_x$ weakly \cite[Sect.~2.11]{AFP}. By \cref{lem:p3-density}(iii) the limit is $\beta(x)\HH^1\res \ell_x$. So $\theta=\beta$ and $\mathrm{Tan}_x=\ell_x$ almost everywhere.
\end{proof}

\subsection{A balance identity}
For $\HH^3$-almost every $n\in S^3$ the body $K$ has exactly one boundary point $x(n)$ with $n\in N_{x(n)}K$ \cite[Sect.~2.2]{Sch}. Let
\[
 \Gamma_K=x_\#\big(\HH^3\res  S^3\big),\qquad\vec\Gamma_K=x_\#\big(n\,\HH^3\res  S^3\big)
\]
be the Gauss measure of $K$ and its vector-valued companion; thus $\Gamma_K(E)=\HH^3(\bigcup_{x\in E}\Omega_x)$ and $|\vec\Gamma_K|\le\Gamma_K$. For matrices we write $A:B=\sum_{ik}A_{ik}B_{ik}$ and $(DY)_{ik}=\partial_iY_k$.
\begin{lemma}[Balance identity]\label{lem:p3-balance}
For every convex body $K\subset\R^4$ there is a Borel field $B_0$ of symmetric positive semidefinite $4\times4$ matrices on $\partial K$, with $\tr B_0=1$ $\sigma_K$-almost everywhere, such that
\begin{equation}\label{eq:p3-balance}
 \int DY:B_0\,\dd\sigma_K=3\int Y\cdot\dd\vec\Gamma_K\qquad\text{for all }Y\in C_c^1(\R^4;\R^4).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Smooth bodies.} Let $\partial K$ be of class $C^\infty$ with positive principal curvatures, $\nu$ the outer unit normal, $\Pi$ the orthogonal projection to the tangent space, $\mathsf W=D\nu$ the shape operator on the tangent space, and $\sigma_1=\tr\mathsf W$. The symmetric tensor
\[
 B=\sigma_2\Pi-\sigma_1\mathsf W+\mathsf W^2
\]
has the eigenvalues $\sigma_2-\sigma_1\kappa_a+\kappa_a^2=\kappa_b\kappa_c$, $\{a,b,c\}=\{1,2,3\}$. So $B\ge0$, $\tr B=\sigma_2$ and $B:\mathsf W=3\kappa_1\kappa_2\kappa_3=3\det\mathsf W$. By the Codazzi equation $\nabla\mathsf W$ is totally symmetric, whence $\operatorname{div}\mathsf W=\nabla\sigma_1$ and $\operatorname{div}\mathsf W^2=\mathsf W\nabla\sigma_1+\frac12\nabla\tr\mathsf W^2$; with $2\sigma_2=\sigma_1^2-\tr\mathsf W^2$,
\[
 \operatorname{div}B=\nabla\sigma_2-\mathsf W\nabla\sigma_1-\sigma_1\nabla\sigma_1+\mathsf W\nabla\sigma_1+\tfrac12\nabla\tr\mathsf W^2=0 .
\]
For $Y\in C^1_c(\R^4;\R^4)$ write $Y=Y^{\rm tan}+(Y\cdot\nu)\nu$ on $\partial K$. For tangent vectors $X$ the tangential part of $D_XY$ is $\nabla_XY^{\rm tan}+(Y\cdot\nu)\mathsf WX$, so $DY:B=\nabla Y^{\rm tan}:B+(Y\cdot\nu)\,B:\mathsf W$. The first term integrates to $-\int\operatorname{div}B\cdot Y^{\rm tan}=0$ over the closed manifold $\partial K$. The Gauss map $\nu\colon\partial K\to S^3$ is a diffeomorphism with Jacobian $\det\mathsf W$ and inverse $n\mapsto x(n)$. Hence
\[
 \int_{\partial K}DY:B\,\dd\HH^3=3\int_{\partial K}(Y\cdot\nu)\det\mathsf W\,\dd\HH^3=3\int_{S^3}Y(x(n))\cdot n\,\dd\HH^3(n),
\]
which is \eqref{eq:p3-balance} with $B_0=B/\sigma_2$, by \textup{($\sigma$1)}.

\emph{General bodies.} There are convex bodies $K_j\to K$ whose boundaries are hypersurfaces of class $C^\infty$ with positive principal curvatures \cite[Sect.~3.4]{Sch}. The matrix-valued measures $\hat\sigma_j=B_j\HH^3\res \partial K_j$ are positive semidefinite with trace $\sigma_{K_j}$, and $\sigma_{K_j}\to\sigma_K$ weakly, with bounded masses. Along a subsequence $\hat\sigma_j\to\hat\sigma$ weakly. For $\xi\in\R^4$ and $\varphi\ge0$ we have $0\le\int\varphi\,\xi\cdot\dd\hat\sigma_j\,\xi\le|\xi|^2\int\varphi\,\dd\sigma_{K_j}$, so $\hat\sigma=B_0\sigma_K$ with $0\le B_0\le I$, and $\tr\hat\sigma=\sigma_K$ gives $\tr B_0=1$. The left-hand sides converge because $DY$ is continuous with compact support. For the right-hand sides, if $x(n)$ is unique then the support points $x_j(n)$ of $K_j$ converge to it, since every limit point is a support point of $K$ in the direction $n$; by dominated convergence $\int_{S^3}Y(x_j(n))\cdot n\,\dd\HH^3\to\int_{S^3}Y(x(n))\cdot n\,\dd\HH^3$.
\end{proof}
From now on we assume the conclusions reached so far, the second of which depends on \cref{prop:p3-sigma}:
\begin{enumerate}[label=\textup{(S\arabic*)},nosep]
\item $S_4(K)$ is finite, $S_3(K)\cup S_4(K)$ is closed, $\beta$ takes values in the set \eqref{eq:p3-angles} on $S_3(K)$, and $x\mapsto\ell_x$ is continuous on $S_3(K)$;
\item $\HH^1(S_3(K))<\infty$, $S_3(K)$ is countably $\HH^1$-rectifiable with approximate tangent $\ell_x$ almost everywhere, and \eqref{eq:p3-sigma} holds.
\end{enumerate}
We write $S_3=S_3(K)$, $S_4=S_4(K)$ and let $\mathsf t(x)$ be a unit vector spanning $\ell_x$.
\begin{corollary}[Straightness identity]\label{cor:p3-straightness}
Assume \textup{(S1)} and \textup{(S2)}. Then for all $Y\in C_c^1(\R^4;\R^4)$
\begin{equation}\label{eq:p3-straightness}
 \int_{S_3}\beta\ \mathsf t\cdot(D_{\mathsf t}Y)\,\dd\HH^1=3\int Y\cdot\dd\vec\Gamma_K ,
\end{equation}
and $\Gamma_K\big(\partial K\setminus(S_3\cup S_4)\big)=0$.
\end{corollary}
\begin{proof}
Let $x\in S_3$ be a Lebesgue point of $B_0$ with respect to $\sigma_K$; this holds $\sigma_K$-almost everywhere. Let $Y\in C_c^1(\R^4;\R^4)$ have support in $B_R$ and put $Y_r(z)=Y((z-x)/r)$. Then
\[
 \int DY_r:B_0\,\dd\sigma_K=\int DY:B_0(x)\,\dd\big[r^{-1}(\mathsf D_{x,r})_\#\sigma_K\big]+\mathsf e_r,
\]
\[
 |\mathsf e_r|\le\frac{\|DY\|_\infty}r\int_{B_{Rr}(x)}|B_0-B_0(x)|\,\dd\sigma_K ,
\]
and $\mathsf e_r\to0$ because $\sigma_K(B_{Rr}(x))\le24\pi^2Rr$. By \cref{lem:p3-density}(iii) the first term tends to $\beta(x)\int_{\ell_x}DY:B_0(x)\,\dd\HH^1$. On the right of \eqref{eq:p3-balance}, $|\int Y_r\cdot\dd\vec\Gamma_K|\le\|Y\|_\infty\Gamma_K(B_{Rr}(x))\to\|Y\|_\infty\HH^3(\Omega_x)=0$, since $\Omega_x$ lies in a great two-sphere. Hence $\int_{\ell_x}DY:B_0(x)\,\dd\HH^1=0$ for all $Y$. Take $Y(w)=\chi(w)(\xi\cdot w)\,a$ with $\xi\perp\ell_x$, $a\in\R^4$ and a cut-off $\chi$ with $\int_{\ell_x}\chi\,\dd\HH^1\ne0$. On $\ell_x$ we have $DY=\chi\,\xi\otimes a$, so $\xi\cdot B_0(x)a=0$. Thus $B_0(x)$ annihilates $\ell_x^\perp$, and with $\tr B_0=1$ we get $B_0(x)=\mathsf t(x)\otimes\mathsf t(x)$. Inserting this and \eqref{eq:p3-sigma} into \eqref{eq:p3-balance} gives \eqref{eq:p3-straightness}.

The set $O=\partial K\setminus(S_3\cup S_4)$ is relatively open. For $Y$ with $\supp Y\cap\partial K\subset O$ the left-hand side of \eqref{eq:p3-straightness} vanishes, so $\vec\Gamma_K$ vanishes on $O$. Let $x_0\in O$ and $E\subset O\cap B_\eps(x_0)$ a Borel set, $\eps<r_{\rm in}$. For $x\in E$ and $n\in\Omega_x$ we have $n\cdot(x-o)\ge r_{\rm in}$, the support function of $K-o$ being at least $r_{\rm in}$, hence $n\cdot(x_0-o)\ge r_{\rm in}-\eps$ and
\[
 0=(x_0-o)\cdot\vec\Gamma_K(E)\ge(r_{\rm in}-\eps)\,\Gamma_K(E).
\]
So $\Gamma_K(O)=0$.
\end{proof}

\subsection{Slices: finite fibres and a continuous flux}
Fix $x_0\in S_3$, let $e=\mathsf t(x_0)$, and choose an open ball $\mathcal N$ about $x_0$ with $\overline{\mathcal N}\cap S_4=\emptyset$ and, for the orientation of the axes with $\mathsf t\cdot e>0$,
\[
 \mathsf t(x)\cdot e>\tfrac12\qquad(x\in S_3\cap\overline{\mathcal N}).
\]
This is possible by \textup{(S1)}. Let $\mathsf z(x)=(x-x_0)\cdot e$ be the \emph{height} and $x^\perp=x-x_0-\mathsf z(x)e$. A \emph{cylinder}, with $t_*\in\R$, $\mathsf w\in e^\perp$ and $t_0,\varrho>0$, is a set
\[
 \mathsf Z=\{x:\ |\mathsf z(x)-t_*|<t_0,\ |x^\perp-\mathsf w|<\varrho\}\subset\mathcal N,
\]
and it has an \emph{empty collar} if for some $\eps\in(0,\varrho)$ the set $\{|\mathsf z-t_*|\le t_0,\ \varrho-\eps\le|x^\perp-\mathsf w|\le\varrho+\eps\}$ lies in $\mathcal N$ and does not meet $S_3$. The \emph{fibre} of $\mathsf Z$ at the height $t$ is $S_3\cap\mathsf Z\cap\{\mathsf z=t\}$.
\begin{lemma}[Fibres and flux]\label{lem:p3-fibres}
Assume \textup{(S1)} and \textup{(S2)}.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Every fibre $S_3\cap\mathcal N\cap\{\mathsf z=t\}$ has at most $16$ points.
\item Every point $x_1\in S_3\cap\mathcal N$ is the centre of cylinders with empty collar, of arbitrarily small radius and height, whose fibre at the height of $x_1$ is $\{x_1\}$.
\item Let $\mathsf Z$ be a cylinder with empty collar and $\mathsf H(t)=\sum\beta(x)\mathsf t(x)$, the sum over the fibre at the height $t$. Then $\mathsf H$ is bounded, and in the sense of distributions on $(t_*-t_0,t_*+t_0)$
\begin{equation}\label{eq:p3-flux}
 \mathsf H'=-3\,\mathsf z_\#\big(\vec\Gamma_K\res \mathsf Z\big).
\end{equation}
The measure on the right has no atoms, so $\mathsf H$ agrees almost everywhere with a continuous function $\widetilde{\mathsf H}$ of bounded variation.
\item If the fibre of $\mathsf Z$ at the height $t_1$ is not empty, then $\widetilde{\mathsf H}(t_1)\cdot e\ge\pi/8$, and the fibres at all heights sufficiently close to $t_1$ are not empty.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $x$ be a point of the fibre and $\mathsf P$ the orthogonal projection of $\R^4$ onto $e^\perp$. For $n\in\Omega_x$ and $y\in K$ with $\mathsf z(y)=t$ we have $\mathsf Pn\cdot(y-x)=n\cdot(y-x)\le0$, and $\mathsf Pn\ne0$ because $n\perp\mathsf t(x)$ and $\mathsf t(x)\cdot e>0$. So $\mathsf f_x(n)=\mathsf Pn/|\mathsf Pn|$ is a unit normal at $x$ of the section $K\cap\{\mathsf z=t\}$, a compact convex set in a three-dimensional affine space. The restriction of $\mathsf P$ to $\mathsf t(x)^\perp$ is a linear map between three-dimensional spaces with singular values $1,1,\mathsf t(x)\cdot e$; hence $\mathsf f_x$ is injective on the unit sphere of $\mathsf t(x)^\perp$ and its Jacobian is $(\mathsf t(x)\cdot e)/|\mathsf Pn|^3>\frac12$. So $\HH^2(\mathsf f_x(\Omega_x))\ge\beta(x)/2\ge\pi/4$. For two points of the fibre these sets overlap in a set of directions with more than one support point on the section, which has measure zero. The unit sphere of $e^\perp$ has area $4\pi$.

(b) By (a) the fibre through $x_1$ is finite. Choose $\varrho$ and $\eps$ so small that the closed disc of radius $\varrho+\eps$ about $x_1$ in $\{\mathsf z=\mathsf z(x_1)\}$ lies in $\mathcal N$ and contains no other point of the fibre. Since $S_3\cup S_4$ is closed and $S_4\cap\overline{\mathcal N}=\emptyset$, the collar is empty when $t_0$ is small.

(c) The fibres have at most $16$ points and $\beta\le3\pi/2$, so $|\mathsf H|\le24\pi$. Let $\psi\in C_c^1(t_*-t_0,t_*+t_0)$, $a\in\R^4$ and $Y(x)=\psi(\mathsf z(x))\chi(|x^\perp-\mathsf w|)\,a$ with $\chi=1$ on $[0,\varrho-\eps]$ and $\chi=0$ on $[\varrho+\eps,\infty)$. The points of $S_3\cup S_4$ in the support of $Y$ lie in $S_3\cap\mathsf Z$, at distance at least $\eps$ from the lateral boundary; near them $Y=\psi(\mathsf z)a$ and $\mathsf t\cdot D_{\mathsf t}Y=\psi'(\mathsf z)(\mathsf t\cdot e)(\mathsf t\cdot a)$. By \eqref{eq:p3-straightness}, and since $\Gamma_K$ vanishes outside $S_3\cup S_4$,
\[
 \int_{S_3\cap\mathsf Z}\beta\,\psi'(\mathsf z)(\mathsf t\cdot e)(\mathsf t\cdot a)\,\dd\HH^1=3\int_{\mathsf Z}\psi(\mathsf z)\,a\cdot\dd\vec\Gamma_K .
\]
The restriction of $\mathsf z$ to the rectifiable set $S_3$ has the tangential derivative $\mathsf t\cdot e>0$ almost everywhere, so by the coarea formula \cite[3.2.22]{Fed} the left-hand side is $\int\psi'(t)\,a\cdot\mathsf H(t)\,\dd t$. This is \eqref{eq:p3-flux}. An atom of the right-hand side at the height $t$ has mass at most $3\Gamma_K$ of the fibre, a finite set of points of rank three, and $\Gamma_K(\{x\})=\HH^3(\Omega_x)=0$ for such points.

(d) Let $x_1$ be in the fibre at the height $t_1$. For small $\mathsf l$ the ball $B_{\mathsf l}(x_1)$ lies in $\mathsf Z\cap\{|\mathsf z-t_1|<\mathsf l\}$, and by the coarea formula and \eqref{eq:p3-sigma}
\[
 \int_{t_1-\mathsf l}^{t_1+\mathsf l}\mathsf H\cdot e\,\dd t=\int_{S_3\cap\mathsf Z\cap\{|\mathsf z-t_1|<\mathsf l\}}\beta\,(\mathsf t\cdot e)^2\,\dd\HH^1\ge\tfrac14\,\sigma_K(B_{\mathsf l}(x_1)).
\]
By \cref{lem:p3-density}(iii), $\sigma_K(B_{\mathsf l}(x_1))/\mathsf l\to2\beta(x_1)\ge\pi$. Dividing by $2\mathsf l$ and letting $\mathsf l\to0$ gives $\widetilde{\mathsf H}(t_1)\cdot e\ge\pi/8$. By continuity $\mathsf H\ne0$ almost everywhere near $t_1$, so the fibres at almost all heights near $t_1$ are not empty. If $t_j\to t$ and $x_j$ lies in the fibre at the height $t_j$, a limit point of the $x_j$ belongs to the closed set $S_3\cup S_4$, hence to $S_3$, and not to the collar, hence to the fibre at the height $t$.
\end{proof}

\subsection{Arcs of class $C^1$ and the exclusion of turning}
\begin{lemma}[Arcs]\label{lem:p3-arcs}
Assume \textup{(S1)} and \textup{(S2)}. Let $\mathsf Z$ be a cylinder with empty collar such that for all heights $t$ in an open interval $\mathsf I$ the fibre of $\mathsf Z$ is a single point $x(t)$. Then $x\colon\mathsf I\to\R^4$ is of class $C^1$ with $x'=\mathsf t(x)/(\mathsf t(x)\cdot e)$, there is $\beta_0$ in the set \eqref{eq:p3-angles} with $\beta(x(t))=\beta_0$ for all $t\in\mathsf I$, and $\widetilde{\mathsf H}(t)=\beta_0\,\mathsf t(x(t))$ on $\mathsf I$; in particular $t\mapsto\mathsf t(x(t))$ is continuous and of bounded variation.
\end{lemma}
\begin{proof}
\emph{Continuity.} If $t_j\to t$ in $\mathsf I$, every limit point of $x(t_j)$ is in the fibre at the height $t$, as in the preceding proof; so $x$ is continuous, and it is injective.

\emph{Rectifiability.} Let $[t_1,t_2]\subset\mathsf I$. The image of $x|[t_1,t_2]$ lies in $S_3$ and has finite $\HH^1$-measure, so this injective curve has finite length \cite[2.10.13]{Fed}. Let $c\colon[0,s_1]\to\R^4$ be its parametrisation by arc length, in the direction of increasing height. For almost every $s$ the derivative $c'(s)$ is a unit vector in the approximate tangent line of the image at $c(s)$, which for $\HH^1$-almost every point of the image is the approximate tangent line $\ell_{c(s)}$ of $S_3$ \cite[Sect.~2.11]{AFP}. So $c'=\pm\mathsf t(c)$ almost everywhere. As $\mathsf z\circ c$ is nondecreasing and $\mathsf t\cdot e>\frac12$, the sign is positive, and $(\mathsf z\circ c)'=\mathsf t(c)\cdot e\in(\frac12,1]$ almost everywhere. So $\mathsf z\circ c$ is bi-Lipschitz, $x=c\circ(\mathsf z\circ c)^{-1}$ is Lipschitz, and $x'=\mathsf t(x)/(\mathsf t(x)\cdot e)$ almost everywhere. The right-hand side is continuous by \textup{(S1)}; a Lipschitz function whose derivative agrees almost everywhere with a continuous function is of class $C^1$.

\emph{The flux.} On $\mathsf I$ we have $\mathsf H(t)=\beta(x(t))\mathsf t(x(t))$, so $|\widetilde{\mathsf H}|=\beta\circ x$ almost everywhere. A continuous function on an interval which takes values in a finite set almost everywhere is constant; let $\beta_0$ be the value of $|\widetilde{\mathsf H}|$. Then $\widetilde{\mathsf H}=\beta_0\,\mathsf t\circ x$ almost everywhere, hence everywhere, both sides being continuous. Finally let $t\in\mathsf I$. Near $x(t)$ the measure $\sigma_K$ is $\beta\HH^1$ on the $C^1$ arc, and $\beta=\beta_0$ almost everywhere on it, so $\sigma_K(B_{\mathsf l}(x(t)))/(2\mathsf l)\to\beta_0$; by \cref{lem:p3-density}(iii) the limit is $\beta(x(t))$.
\end{proof}
\begin{lemma}[No turning]\label{lem:p3-noturn}
In the situation of \cref{lem:p3-arcs} the vector $\mathsf t(x(t))$ does not depend on $t\in\mathsf I$: the arc is a straight segment.
\end{lemma}
\begin{proof}
\emph{Step 1: a Lipschitz parameter.} Let $s$ be the arc length on a compact subarc and $\mathsf t(s)=\mathsf t(x(s))$, a continuous function of bounded variation with $x'(s)=\mathsf t(s)$. Let $u=s+\operatorname{Var}_{[s_0,s]}\mathsf t$. Since $\mathsf t$ is continuous its variation has no atoms, so $s\mapsto u$ is an increasing homeomorphism onto an interval $\mathsf J$, and $s$ and $\mathsf t$ are $1$-Lipschitz functions of $u$; moreover $s$ is strictly increasing in $u$. Let $k=\dd\mathsf t/\dd u$, defined almost everywhere; $k\perp\mathsf t$. Write $\Omega_u=\Omega_{x(u)}$, a subset of the unit sphere of $\mathsf t(u)^\perp$ of area $\beta_0$.

\emph{Step 2: the sign.} At every point $u$ of differentiability of $\mathsf t$,
\begin{equation}\label{eq:p3-sign}
 k(u)\cdot n\le0\qquad\text{for all }n\in\Omega_u .
\end{equation}
Indeed, let $n\in\Omega_u$ with $k(u)\cdot n>0$. Since $\mathsf t(u)\cdot n=0$, we have $\mathsf t(v)\cdot n>0$ for all $v>u$ close to $u$, and for such $w>u$
\[
 n\cdot\big(x(w)-x(u)\big)=\int_{(u,w]}n\cdot\mathsf t(v)\,\dd s(v)>0,
\]
because $\dd s$ charges every interval. This contradicts $n\in N_{x(u)}K$.

\emph{Step 3: the Gauss measure of the arc.} It suffices to prove the formula below for intervals $\mathsf I$ in a neighbourhood of each parameter value, since both sides are additive. Locally in $u$ choose a Lipschitz family of linear isometries $\mathsf U(u)\colon\R^3\to\mathsf t(u)^\perp$, and let $\Psi(u,z)=\mathsf U(u)z$ on $\mathsf J\times S^2$, with values in $S^3$. The derivatives of $\Psi$ in the directions tangent to $S^2$ are orthonormal and span the tangent space of the unit sphere of $\mathsf t(u)^\perp$ at $n=\mathsf U(u)z$; the tangent space of $S^3$ at $n$ is spanned by it and by $\mathsf t(u)$; and the component of $\partial_u\Psi$ along $\mathsf t(u)$ is $\mathsf t\cdot\mathsf U'z=-k\cdot n$, by differentiating $\mathsf t\cdot\mathsf Uz=0$. So the Jacobian of $\Psi$ is $|k\cdot n|$. On the closed set $\{(u,z):\ \mathsf U(u)z\in\Omega_u\}$ the map $\Psi$ is injective outside the preimage of a null set, because a direction which is normal at two points of the arc has more than one support point. By the area formula \cite[Ch.~3]{EG} and \eqref{eq:p3-sign}, for every interval $I\subset\mathsf J$,
\[
 \vec\Gamma_K\big(x(I)\big)=\int_{\bigcup_{u\in I}\Omega_u}n\,\dd\HH^3(n)=-\int_I\int_{\Omega_u}(k\cdot n)\,n\,\dd\HH^2(n)\,\dd u .
\]
\emph{Step 4: the equation for $k$.} Let $I=(u_1,u_2]$. In the cylinder the points of $S_3$ at the heights of $x(I)$ are the points of $x(I)$, and $\vec\Gamma_K$ is carried by $S_3\cup S_4$. So by \eqref{eq:p3-flux} and \cref{lem:p3-arcs},
\[
 \beta_0\int_Ik\,\dd u=\beta_0\big(\mathsf t(u_2)-\mathsf t(u_1)\big)=\widetilde{\mathsf H}\big(\mathsf z(x(u_2))\big)-\widetilde{\mathsf H}\big(\mathsf z(x(u_1))\big)=-3\,\vec\Gamma_K\big(x(I)\big).
\]
With Step 3, for almost every $u$,
\begin{equation}\label{eq:p3-kturn}
 \beta_0\,k=3\int_{\Omega_u}(k\cdot n)\,n\,\dd\HH^2(n).
\end{equation}
\emph{Step 5: $k=0$.} Fix such a $u$ and let $\mathsf q(n)=k\cdot n$ on the unit sphere of $\mathsf t(u)^\perp$. The coordinate functions satisfy $\nabla n_j=e_j-n_jn$ and $\Delta n_j=-2n_j$ on this sphere, and $\nabla\mathsf q=k-\mathsf qn$. Hence $\operatorname{div}(\mathsf q\nabla n_j)=k_j-3\mathsf qn_j$. Integrating over $\Omega_u$, whose area is $\beta_0$, and using \eqref{eq:p3-kturn},
\[
 \int_{\partial\Omega_u}\mathsf q\,\nu\,\dd\HH^1=\int_{\Omega_u}(k-3\mathsf qn)\,\dd\HH^2=\beta_0k-3\int_{\Omega_u}\mathsf q\,n\,\dd\HH^2=0,
\]
where $\nu$ is the outer unit conormal of $\partial\Omega_u$ in the sphere. The region $\Omega_u$ is spherically convex with nonempty interior. Let $\mathsf c$ be an interior point. At almost every boundary point the great circle orthogonal to $\nu$ supports $\Omega_u$, so $\mathsf c\cdot\nu<0$. As $\mathsf q\le0$ on $\Omega_u$ by \eqref{eq:p3-sign}, the scalar product of the last identity with $\mathsf c$ gives $\mathsf q=0$ almost everywhere on $\partial\Omega_u$, hence everywhere on it. The curve $\partial\Omega_u$ does not lie in a great circle, so it spans $\mathsf t(u)^\perp$, and $k\in\mathsf t(u)^\perp$ vanishes. Therefore $\mathsf t$ is a Lipschitz function of $u$ with derivative zero almost everywhere: it is constant.
\end{proof}
\begin{proposition}[The rank-three set is locally straight]\label{prop:p3-straight}
Assume \textup{(S1)} and \textup{(S2)}. Every point of $S_3$ has a neighbourhood in which $S_3$ is a straight segment. Consequently $\Gamma_K(S_3)=0$.
\end{proposition}
\begin{proof}
Let $x_0\in S_3$ and let $\mathsf Z$ be a cylinder with empty collar about $x_0$, of height interval $\mathsf I_0=(-t_0,t_0)$, by \cref{lem:p3-fibres}(b). Let $m\le16$ be the largest number of points of a fibre of $\mathsf Z$, and $\mathsf O$ the set of heights at which it is attained.

\emph{$\mathsf O$ is open, and over $\mathsf O$ the set $S_3\cap\mathsf Z$ consists of straight segments.} Let $t_1\in\mathsf O$, with fibre $\{x^1,\dots,x^m\}$. By \cref{lem:p3-fibres}(b) there are disjoint cylinders $\mathsf Z^i\subset\mathsf Z$ with empty collars about the $x^i$ whose fibres at the height $t_1$ are $\{x^i\}$. By \cref{lem:p3-fibres}(d) each of them has nonempty fibres at all heights in an interval $\mathsf I$ about $t_1$; by the maximality of $m$ each of these fibres is one point, and there are no further points of $S_3\cap\mathsf Z$ at these heights. So $\mathsf I\subset\mathsf O$, and by \cref{lem:p3-arcs,lem:p3-noturn} the set $S_3\cap\mathsf Z\cap\mathsf z^{-1}(\mathsf I)$ is the union of $m$ straight segments, each a graph over $\mathsf I$.

\emph{$\mathsf O=\mathsf I_0$.} Let $(t_1,t_2)$ be a connected component of $\mathsf O$ and suppose $t_2<t_0$. Over $(t_1,t_2)$ the set $S_3\cap\mathsf Z$ consists of $m$ disjoint straight segments which are graphs over the height. Their end points at the height $t_2$ belong to $S_3$ and to $\mathsf Z$, since $S_3\cup S_4$ is closed and the collar is empty. Two of the segments cannot end at the same point $x^*$: by the continuity of the axes both would have the direction $\mathsf t(x^*)$, and they would coincide. So the fibre at the height $t_2$ has at least $m$ points, $t_2\in\mathsf O$, and $\mathsf O$ contains a neighbourhood of $t_2$, a contradiction. The same holds at $t_1$. As $\mathsf O\ne\emptyset$, we get $\mathsf O=\mathsf I_0$. The fibre at the height $0$ is $\{x_0\}$; so $m=1$, and $S_3\cap\mathsf Z$ is one straight segment.

\emph{The Gauss measure.} $S_3$ is covered by countably many such cylinders, hence by countably many straight segments. The unit normals at the points of a segment with direction $\mathsf t$ lie in the great two-sphere $S^3\cap\mathsf t^\perp$, which is $\HH^3$-null. So $\Gamma_K(S_3)=0$.
\end{proof}

\subsection{Conclusion of the proofs}\label{sec:p3-closure-end}
\begin{proof}[Proof of \cref{thm:p3-polytope}]
Let $K$ be as in the theorem. \emph{Rank three.} For $x\in S_3(K)$ the cone $\mathsf T_xK$ has the atlas property, so $\beta(x)$ lies in the set \eqref{eq:p3-angles} by \cref{lem:p3-rank3}; in particular $\beta\ge\pi/2$. \emph{Rank four.} For $x\in S_4(K)$ the cone $\mathsf T=\mathsf T_xK$ has nonempty interior and contains no line, it has the atlas property, and so have its tangent cones at its points of rank three; by \cref{lem:p3-link} its link satisfies \eqref{eq:p3-gap}. By \cref{lem:p3-vertices}, $S_4(K)$ is finite, $S_3(K)\cup S_4(K)$ is closed, and the axes are continuous on $S_3(K)$. This is \textup{(S1)}. \emph{The curvature measure.} \Cref{prop:p3-sigma} gives \textup{(S2)}. \emph{Straightness.} By \cref{cor:p3-straightness,prop:p3-straight} the Gauss measure $\Gamma_K$ vanishes on $\partial K\setminus(S_3\cup S_4)$ and on $S_3$. So $\Gamma_K$, whose total mass is $\HH^3(S^3)=2\pi^2$, is carried by the finite set $S_4=S_4(K)$, which is therefore not empty: for $\HH^3$-almost every $n\in S^3$ the support point $x(n)$ belongs to $S_4$, and the support function satisfies $h_K(n)=\max_{v\in S_4}v\cdot n$ for these $n$, hence for all $n$ by continuity. Therefore $K=\conv S_4$ is a polytope.

\emph{Compatibility.} The regular part $(\partial K)_{\rm reg}$ is $\partial_{\le2}K$, the union of the relative interiors of the facets and of the two-dimensional faces. It is connected and orientable, and the transitions of the atlas are orientation preserving; the orientation character of a chart is locally constant and, since the transitions lie in $G_3\subset\SO(3)$, it agrees on overlaps, so by connectedness it is the same for all charts and all components of their domains; composing all charts with $-I$ if necessary, which normalises $G_3$, we may assume that the charts are orientation preserving. On the relative interior of a facet $F$ with direction space $V_F$ the intrinsic distance is locally the Euclidean one, so a chart $F_i$ is there the restriction of an affine isometry; let $c_F$ be the class modulo $G_3$ of the inverse of its linear part, an oriented isometry $\R^3\to V_F$. By property (b) of the atlas, and because the relative interior of $F$ is connected, $c_F$ does not depend on the chart nor on the component of its domain: two charts that meet the relative interior of $F$ are joined by a chain of charts with overlapping domains in it. Let $F$ and $F'$ share a two-dimensional face. Near a relative interior point of that face the map which is the identity on $F$ and the unfolding onto the affine hull of $F$ on $F'$ preserves the intrinsic distance; a chart of the atlas near that point differs from it by a rigid motion. Hence the linear parts of the chart on the two facets are related by the unfolding, and $c_{F'}=u_{F'F}c_F$ in the notation of \cref{lem:facetclasses}. By that lemma, $K$ is compatible.
\end{proof}
\begin{proof}[Proof of \cref{thm:closure}]
If $K$ is a compatible polytope, then $\Fbar_3(K)=0$, and the bodies $K_\rho$ exist, by \cref{prop:recovery}. Conversely let $\Fbar_3(K)=0$. By \cref{prop:atlas0} the body $K$, its tangent cones and its second tangent cones have the atlas property. By \cref{thm:p3-polytope}, $K$ is a compatible polytope.
\end{proof}
The theorem also controls shells whose cost is small but not zero, by compactness.
\begin{corollary}[Cheap shells are close to the three families]\label{cor:cheapshells}
For every $\eta>0$ there is $c>0$, depending only on $\eta$, $A$ and $v_0$, such that every $K\in\cK^\infty_{A,v_0}$ in $\R^4$ with $\FF_3(\partial K)\le c$ has Hausdorff distance less than $\eta$ from a compatible polytope that belongs to $\cK_{A,v_0}$. If $v_0>A^{4/3}/16$, there is $c>0$, depending only on $A$ and $v_0$, with $\FF_3(\partial K)\ge c$ for all $K\in\cK^\infty_{A,v_0}$.
\end{corollary}
\begin{proof}
Suppose that the first assertion fails. Then there are $\eta>0$ and $K_j\in\cK^\infty_{A,v_0}$ with $\FF_3(\partial K_j)\to0$ whose distance from every compatible polytope in $\cK_{A,v_0}$ is at least $\eta$. The set of these polytopes is invariant under translations, so we may assume that $0\in K_j$. The diameters are bounded by \cref{lem:diameter}, whose proof is independent of the present part. By the Blaschke selection theorem a subsequence converges to a convex body $K$, and $K\in\cK_{A,v_0}$ because volume and surface area are continuous \cite[Sect.~1.8, 4.2]{Sch}. Hence $\Fbar_3(K)=0$, and $K$ is a compatible polytope by \cref{thm:closure}, in contradiction to $K_j\to K$. If $v_0>A^{4/3}/16$, there is no compatible polytope in $\cK_{A,v_0}$ by \cref{cor:zeroset}, and the same argument, without the condition on the distance, gives the second assertion.
\end{proof}
The second assertion is not empty: the ball has the ratio $|B|/\HH^3(\partial B)^{4/3}=\frac{\pi^2}2(2\pi^2)^{-4/3}\approx0.0925>\frac1{16}$. So the shells whose ratio exceeds $\frac1{16}$ by a fixed amount cost at least a positive constant, whatever their shape. The constant depends on $A$ and on this amount, and it tends to zero with the amount: the bodies $K_\rho$ which \cref{prop:recovery} assigns to the four-cube have, for small $\rho$, a ratio larger than $\frac1{16}$, by the last estimate of its proof, and their cost is at most $C\rho$.
\begin{remark}[Scope of the theorem]\label{rem:closure}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The proof of necessity uses the gauge only through $\int_{J_U}\theta_U\,\dd\HH^2\le J_\omega(U;\,\cdot\,)$. So it applies to every gauge $f$ with $f(t)\ge ct$ for a constant $c>0$, in particular to every concave $f$ on $[0,\pi]$ with $f(0)=0$ which is positive on $(0,\pi]$.
\item The group $G_3$ enters \cref{prop:limitfield,thm:p3-flatchart} through a tensor with the stabiliser $G_3$, and steps (3) and (4) of the plan in \cref{sec:zeroset} through the finiteness of the group. For an arbitrary finite group $G\subset\SO(3)$ the passage from the atlas to the polytope is \cref{thm:p3-finite}.
\item The proof is by compactness and gives no lower bound for $\Fbar_3(K)$ in terms of the distance of $K$ from the three families; neither does it say anything about the values of $\Fbar_3$ where they are positive.
\item In the Unified edition the zero set for arbitrary convex bodies is obtained through the particle system. An earlier working draft in the source archive already contains the bound which defines a parallel field, with the Laplacian of the graph function as the measure, for the limits of particle configurations. The present proof applies this idea to the fields of small cost themselves.
\end{enumerate}
\end{remark}

\clearpage
\part{The particle theorem}\label{part:particles}
The preceding parts did not use particles. This part states what the programme asserts about them, isolates the three assertions on which everything rests, proves that Theorem~B follows from these assertions and from Theorem~A, and records the result of the audit. The three assertions, called the inputs, enter this part only through their statements. They are proved in Parts~VI and~VII, from external statements that are displayed there as hypotheses (Theorem~C, \cref{sec:thmC}).

\section{The particle problem and its inputs}\label{sec:particles}
\subsection{Energies and normalisation}
Let $s>d$. For a finite set $X$ in a metric space the Riesz energy is $E_s(X)=\sum_{x\ne y\in X}\dist(x,y)^{-s}$, each pair being counted twice. On a compact Riemannian $d$-manifold $M$ of volume $A$ the distance is either the geodesic distance or the chord length of a fixed smooth isometric embedding; on the boundary of a convex body in $\R^{d+1}$ it is the chord length. The quantities $\cM_{d,s}(M,N)$, $h=(A/N)^{1/d}$, $D_{d,s,N}(M)$ and $Z_{d,s}$ were defined in \eqref{eq:D}. The minimum defining $\cM_{d,s}$ exists: the energy is continuous on the open set of configurations of distinct points and tends to $+\infty$ at its boundary.

\begin{lemma}[Reference lattices]\label{lem:lattices}
The lattices of \cref{sec:intro-def} have the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L_2$ has covolume one and six shortest vectors, and the rotations preserving $L_2$ form $G_2$.
\item $L_3=2^{-1/3}D_3$ has covolume one, twelve shortest vectors $2^{-1/3}(\pm e_i\pm e_j)$, of length $2^{1/6}$, and six vectors $\pm2^{2/3}e_i$ in its second shell. The rotations preserving $L_3$ form $G_3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The lattice $\Z(1,0)+\Z(\frac12,\frac{\sqrt3}2)$ has covolume $b_\triangle$ and six vectors of length one, at angles that are multiples of $\pi/3$. A rotation preserving it permutes them; conversely the rotation by $\pi/3$ maps the two generators to $(\frac12,\frac{\sqrt3}2)$ and $(-\frac12,\frac{\sqrt3}2)$, which belong to the lattice. (b) $D_3$ has index two in $\Z^3$. The squared lengths of its vectors are even; the vectors of squared length $2$ are the twelve $\pm e_i\pm e_j$, and those of squared length $4$ are the six $\pm2e_i$. A rotation preserving $D_3$ permutes the latter, so it is a signed permutation matrix; conversely signed permutations preserve the parity of the coordinate sum.
\end{proof}
\begin{lemma}[Pressure]\label{lem:pressure}
For an invertible matrix $S$ let $Z_{d,s}(S)=\sum_{v\in L_d\setminus\{0\}}|Sv|^{-s}$. For every matrix $B$,
\[
 \frac{\dd}{\dd t}Z_{d,s}(I+tB)\Big|_{t=0}=-p_{d,s}\,\tr B,\qquad p_{d,s}=\frac{s\,Z_{d,s}}{d}.
\]
Consequently $t\mapsto\det(I+tB)^{s/d}Z_{d,s}(I+tB)$ is stationary at $t=0$: at fixed density the lattice $L_d$ is a critical point of the energy per particle among homogeneous deformations.
\end{lemma}
\begin{proof}
The series may be differentiated termwise for $s>d$, with $\frac{\dd}{\dd t}|(I+tB)v|^{-s}=-s|v|^{-s-2}\langle v,Bv\rangle$ at $t=0$. The symmetric matrix $\sum_v|v|^{-s-2}v\otimes v$ commutes with $G_d$. For $d=2$ a rotation by $\pi/3$ has no real eigenvector, and for $d=3$ a symmetric matrix commuting with all proper signed permutations is diagonal with equal entries. So the matrix is scalar, with trace $Z_{d,s}$, and the derivative is $-(s/d)Z_{d,s}\tr B$. The second statement follows since $\frac{\dd}{\dd t}\det(I+tB)^{s/d}=(s/d)\tr B$ at $t=0$.
\end{proof}
The lemma explains the normalisation of \eqref{eq:D}. A configuration that is locally a slightly deformed copy of $hL_d$ has, to first order, the energy $h^{-s}Z_{d,s}$ per particle corrected by $-h^{-s}p_{d,s}$ times the relative change of the volume per particle. At exact population the volumes per particle sum to $A$, so the corrections cancel in the sum. What remains at the scale $h^{-(s+d-1)}$ is the energy of the places where no single lattice fits, and $D_{d,s,N}(M)$ measures it in units in which an interface of unit area and fixed misorientation counts as a quantity of order one.

\subsection{Shells: compactness and existence}
\begin{lemma}[Diameter]\label{lem:diameter}
Every convex body $K\subset\R^4$ with $\HH^3(\partial K)=A$ and $|K|\ge v_0$ satisfies
\[
 \diam K\le\frac{3A^3}{4\pi v_0^2}.
\]
\end{lemma}
\begin{proof}
Let $D$ be the diameter, realised by a segment along the first coordinate axis from $x_1=0$ to $x_1=D$; then $K\subset\{0\le x_1\le D\}$. Let $b(t)$ be the three-volume of the section $K_t=K\cap\{x_1=t\}$ and $b^*=b(t^*)$ its maximum. By the Brunn--Minkowski inequality $b^{1/3}$ is concave on $[0,D]$, hence
\[
 b(t)^{1/3}\ \ge\ (b^*)^{1/3}\,m(t),\qquad m(t)=\min\Big(\frac t{t^*},\frac{D-t}{D-t^*}\Big),
\]
where a quotient with vanishing denominator is read as $1$; in every case $\int_0^Dm^2\,\dd t=D/3$. For $0<t<D$ the section $K_t$ is a convex body in its hyperplane, and its relative boundary lies in $\partial K$. The boundary $\partial K$ is a Lipschitz hypersurface and the restriction of $x_1$ to it is $1$-Lipschitz, so the coarea formula for rectifiable sets \cite[Thm.~2.93]{AFP} and the isoperimetric inequality in $\R^3$ give
\[
 A\ge\int_0^D\HH^2\big(\partial K\cap\{x_1=t\}\big)\,\dd t\ge(36\pi)^{1/3}\int_0^Db(t)^{2/3}\,\dd t\ge(36\pi)^{1/3}\,\frac D3\,(b^*)^{2/3}.
\]
Since $v_0\le|K|\le Db^*$, we get $A\ge(36\pi)^{1/3}D^{1/3}v_0^{2/3}/3$, which is the claim.
\end{proof}
\begin{lemma}[Existence of joint minimisers]\label{lem:joint}
Let $\cK_{A,v_0}$ be nonempty, $s>0$ and $N\ge2$. The infimum of $E_s(X)$ over all $K\in\cK_{A,v_0}$ and all $N$-point sets $X\subset\partial K$, with chord distances, is attained.
\end{lemma}
\begin{proof}
Take a minimising sequence $(K_m,X_m)$ and translate so that $0\in K_m$. By \cref{lem:diameter} and the Blaschke selection theorem a subsequence converges in the Hausdorff distance to a compact convex set $K$. The volume is continuous on compact convex sets, so $|K|\ge v_0>0$, and $K$ is a convex body; the surface area is continuous under Hausdorff convergence to a convex body \cite[Sect.~1.8 and 4.2]{Sch}, so $\HH^3(\partial K)=A$. Along a further subsequence the points of $X_m$ converge, and their limits lie on $\partial K$ by \cref{lem:normals}. If two limit points coincided, the energies would tend to infinity. Hence the limit configuration consists of $N$ distinct points of $\partial K$ and its energy is the limit of the energies.
\end{proof}

\subsection{The three inputs}
Let $\omega$ be the gauge \eqref{eq:omega}. A \emph{tension} is a Borel function $\tau$ that assigns a number in $[0,\infty]$ to every triple $(c^-,c^+,\nu)$ consisting of two classes of oriented orthonormal frames of an oriented Euclidean $d$-space modulo $G_d$ and a unit vector, and that is invariant under simultaneous rotation of the triple and under $(c^-,c^+,\nu)\mapsto(c^+,c^-,-\nu)$. For an admissible field $U$ on a Riemannian manifold, $\tau(U^-,U^+,\nu_U)$ is then a well-defined function on $J_U$.

\begin{inputP}
\begin{description}[leftmargin=3.4em,labelwidth=3em,labelsep=.4em,font=\normalfont]
\item[\textup{(P2)}] For every $s>3$ there are a tension $\tau_{2,s}$ and constants $0<c_{2,s}\le C_{2,s}$ such that
\begin{equation}\label{eq:RS}
 c_{d,s}\,\omega\big(\dG(c^-,c^+)\big)\le\tau_{d,s}(c^-,c^+,\nu)\le C_{d,s}\,\omega\big(\dG(c^-,c^+)\big)
\end{equation}
holds for $d=2$, and such that for every smooth compact connected oriented Riemannian surface $M$, with either distance, the limit
\begin{equation}\label{eq:Pd}
 \cI_{d,s}(M)=\lim_{N\to\infty}D_{d,s,N}(M)=\min_{U\in\cA_d(M)}\int_{J_U}\tau_{d,s}(U^-,U^+,\nu_U)\,\dd\HH^{d-1}
\end{equation}
exists and the minimum is attained, for $d=2$.
\item[\textup{(P3)}] There is $s_0<\infty$ such that for every $s\ge s_0$ there are a tension $\tau_{3,s}$ and constants $0<c_{3,s}\le C_{3,s}$ with \eqref{eq:RS} for $d=3$, and such that \eqref{eq:Pd} holds with $d=3$ for every smooth compact connected oriented Riemannian three-manifold $M$, with either distance.
\item[\textup{(P3$'$)}] With $s_0$ as in \textup{(P3)}: for every $s\ge s_0$, all $A,v_0>0$, every increasing sequence of integers $N_m\to\infty$ and all convex bodies $K_m\in\cK_{A,v_0}$ in $\R^4$ converging in the Hausdorff distance to $K$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\liminf_mD_{N_m}(K_m)\ge0$;
\item if $D_{N_m}(K_m)\to0$, then $K$ is a compatible polytope.
\end{enumerate}
\end{description}
\end{inputP}
We write \textup{(P$d$)} for \textup{(P2)} or \textup{(P3)}. In each case the exponent is fixed before $N\to\infty$. The words \emph{with either distance} are part of the inputs: \textup{(P2)} and \textup{(P3)} assert in particular that the limit and the tension are the same for the geodesic distance and for the chord distance of every smooth isometric embedding into a Euclidean space. Theorem~B uses the chord distance for hypersurfaces in $\R^4$.

\paragraph{Where the inputs come from}
\textup{(P2)} is Theorems~1 and~2 of the planar paper \cite{OKP}, in the units of \eqref{eq:D}; there the tension is called the line tension and the bounds \eqref{eq:RS} are its Read--Shockley bounds. The planar paper proves them under one hypothesis, its Theorem~A: the existence of sharp radial Gaussian minorants for the triangular lattice, a statement which implies the universal optimality of that lattice in the sense of Cohn and Kumar \cite{CK}. A computer-verified certificate for this statement was announced in 2026 \cite{OAI}. Part~VII writes out the proof of \textup{(P2)} for every $s>3$ from this hypothesis, which is called \textup{(GM)} there.
\textup{(P3)} is part~(i) of Theorem~1.1 of the Unified edition \cite{OKU}, where the tension is the relaxed two-lattice plate energy $\sigma_s$ and $s_0>18$ is a finite threshold whose existence is asserted but whose value is not computed. \textup{(P3$'$)} is contained in part~(ii) of the same theorem: (i) is its lower bound and (ii) its necessity statement, in the form in which they are applied to minimisers in its Section~7.

\paragraph{How the inputs are proved}
The proof of \textup{(P2)} is outlined in \cref{sec:p2-plan}. The argument of \cite{OKU} for \textup{(P3)} and \textup{(P3$'$)} is written out in Part~VI. The following outline is a guide to it, in the notation of the source; Part~VI writes $r_i$, $e_s$ and $P_s$ for the quantities $h_i$, $e$ and $P$ below (\cref{sec:p3-units}). In contact units, with $e$ half the lattice row and $v$ the cell volume, each site $i$ is given the \emph{row} $h_i=\frac12\sum_j\ell_{ij}^{-s}-e+P(u_i-v)$, where $u_i$ is the volume of its intrinsic Voronoi cell and $P=se/(3v)$ is the corresponding pressure, which is $v^{-s/3}p_{3,s}/(2v)$ with the number $p_{3,s}$ of \cref{lem:pressure}: the first factor comes from the change to contact units, and $e$ counts each pair once.
\begin{enumerate}[label=\textup{\arabic*.}]
\item \emph{Weighted comparison} (Theorem~3.1 there). On separated and covering configurations, for $s\ge s_0$, there are charges $q_i\ge0$, chosen before any test, such that $\sum_if_ih_i$ is bounded below by $c\sum_if_iq_i$ and above by $C\sum_if_iq_i$, up to oscillation and metric error terms, for every weight $0\le f\le1$ (\cref{thm:p3-W}). The charges dominate the contact strains and the neighbour deficiencies. The proof decomposes the excess of each Voronoi cell volume into a nonnegative credit and an antisymmetric current of bounded range (Lemma~3.2 there, \cref{lem:p3-credit}); this step rests on the local theorems of Hales's proof of the Kepler conjecture \cite{Hal,HalRev}. The source uses the classification of packings with kissing number twelve \cite{HalFT} as well; it is not needed here (\cref{rem:p3-variant}). The steepness of the potential converts volume credits into energy.
\item \emph{Recognition and windows} (the remainder of Section~3 there). Where the charges are small the configuration is matched, in both directions, with a patch of one face-centred cubic lattice; a site whose neighbourhood is hexagonal close-packed carries a charge, paid by the pairs at distance $\sqrt{8/3}$ contact lengths, which the cubic lattice does not have. On converging convex shells the metric errors of the comparison windows are summable at the interface scale (Proposition~3.3 there). These are \cref{prop:p3-recognition,prop:p3-window}.
\item \emph{Fixed geometry} (Theorems~4.1 and~5.1 there). The matched lattices define a coframe field whose circulation is quantised. A compactness theorem gives a limit of bounded variation with no diffuse covariant derivative and a logarithmic lower bound on its jumps; a cell problem between two half-lattices defines the plate tension $\sigma_s$; lower bound and recovery at the exact count give \eqref{eq:Pd}, and the angular law gives \eqref{eq:RS}. These are \cref{thm:p3-coframe,thm:p3-plate,prop:p3-tension,prop:p3-upper,prop:p3-lower}, assembled in \cref{prop:p3-P3}.
\item \emph{Moving geometry} (Theorem~6.1 and Section~7 there). On a converging sequence of shells the scaled excess is bounded below by $c\,h^2\sum_iq_i+h^{2+s}(E_{\rm chord}-E_{\rm int})-o(1)$, both terms being nonnegative. If it tends to zero, the local fits and the vanishing chord surplus produce flat charts with cubic transition maps on the regular part of the limit, and a closure argument, which contains a balance identity for the curvature measures of the singular strata, shows that the limit is a polytope. These are \cref{cor:p3-null,prop:p3-fit-from-energy,prop:p3-atlas,thm:p3-polytope}, assembled in \cref{prop:p3-P3prime}. At one place the source quotes a statement of Lebedeva and Petrunin \cite[Claim~4.9]{LP}; here \cref{prop:flatsigma} replaces it.
\end{enumerate}
The audit of these steps is reported in \cref{sec:audit}, and the statements are listed in \cref{sec:p3-register}.

\section{Proof of Theorem B}\label{sec:thmB}
Throughout this section the inputs named in each statement are assumed.
\begin{proof}[Proof of \textup{(B1)} and \textup{(B2)}]
Let $O$ be an open subset of an oriented Riemannian $d$-manifold. For every $U\in\cA_d(O)$, integrating \eqref{eq:RS} over $J_U\cap O$ gives
\[
 c_{d,s}\,J_\omega(U;O)\le\int_{J_U\cap O}\tau_{d,s}(U^-,U^+,\nu_U)\,\dd\HH^{d-1}\le C_{d,s}\,J_\omega(U;O),
\]
where all three terms may be infinite. Taking the infimum over $U$ we obtain
\begin{equation}\label{eq:compareinf}
 c_{d,s}\,\FF_d(O)\le\inf_{U\in\cA_d(O)}\int_{J_U\cap O}\tau_{d,s}\,\dd\HH^{d-1}\le C_{d,s}\,\FF_d(O).
\end{equation}
For $O=M$ compact the middle term is $\cI_{d,s}(M)$ by \eqref{eq:Pd}, and $\FF_d(M)<\infty$ by \cref{prop:finite}. The equivalences in (B1) follow from \cref{thm:criterion}, and the expansion of $\cM_{d,s}(M,N)$ is the definition \eqref{eq:D} of $D_{d,s,N}$ together with the existence of the limit. For $O=B_r(p)$, \eqref{eq:compareinf} and \cref{thm:local} give (B2).
\end{proof}
For two exponents $s,t$ in the range of \textup{(P$d$)}, \eqref{eq:compareinf} gives $(c_{d,s}/C_{d,t})\,\cI_{d,t}(M)\le\cI_{d,s}(M)\le(C_{d,s}/c_{d,t})\,\cI_{d,t}(M)$: the coefficients at different exponents are comparable, although neither the optimal fields nor the tensions need agree.

\begin{proof}[Proof of \textup{(B3)}]
If $K\notin\cK_{A,v_0}$, then no sequence in $\cK_{A,v_0}$ converges to $K$, because area and volume are continuous, and all four quantities are $+\infty$. Let $K\in\cK_{A,v_0}$.

\emph{The chain.} $\cR_s(K)\ge0$ by \textup{(P3$'$)(i)}, and $\cR_s(K)\le\cR_s^{\infty,+}(K)$ because $\cK^\infty_{A,v_0}\subset\cK_{A,v_0}$ and a lower limit does not exceed the upper limit. To prove $\cR_s^{\infty,+}(K)\le\overline\cI_s(K)$ let $K_j\in\cK^\infty_{A,v_0}$ with $K_j\to K$ and $\liminf_j\cI_{3,s}(\partial K_j)=L<\infty$; passing to a subsequence, $\cI_{3,s}(\partial K_j)\to L$. For each fixed $j$ the boundary $\partial K_j$ is a smooth compact connected oriented three-manifold with the chord distance of its embedding, so by \textup{(P3)} there is $N_j$, which we choose strictly increasing in $j$, with
\[
 |D_N(K_j)-\cI_{3,s}(\partial K_j)|\le1/j\qquad\text{for all }N\ge N_j .
\]
Put $K'_N=K_j$ for $N_j\le N<N_{j+1}$ and $K'_N=K_1$ for $N<N_1$. Then $K'_N\in\cK^\infty_{A,v_0}$, $K'_N\to K$ and $D_N(K'_N)\to L$. Hence $\cR^{\infty,+}_s(K)\le L$, and the infimum over the sequences $(K_j)$ gives the inequality. No rate of convergence uniform in $j$ was used.

\emph{The comparison.} By \eqref{eq:compareinf}, $c_{3,s}\FF_3(\partial K_j)\le\cI_{3,s}(\partial K_j)\le C_{3,s}\FF_3(\partial K_j)$ for every $K_j\in\cK^\infty_{A,v_0}$. Taking lower limits along sequences and then infima gives $c_{3,s}\Fbar_3(K)\le\overline\cI_s(K)\le C_{3,s}\Fbar_3(K)$.

\emph{The zero set.} By \cref{thm:closure}, $\Fbar_3(K)=0$ if and only if $K$ is a compatible polytope, and by the comparison the same holds for $\overline\cI_s$; for these two quantities \textup{(P3)} suffices. If $K$ is a compatible polytope, then $\cR^{\infty,+}_s(K)=\cR_s(K)=0$ by the chain. Conversely $\cR^{\infty,+}_s(K)=0$ implies $\cR_s(K)=0$. Let $\cR_s(K)=0$. For every $m$ there is a sequence $K^{(m)}_N\to K$ in $\cK_{A,v_0}$ with $\liminf_ND_N(K^{(m)}_N)<1/m$. Choose inductively $N_m>N_{m-1}$ such that the Hausdorff distance of $K_m:=K^{(m)}_{N_m}$ to $K$ is less than $1/m$ and $D_{N_m}(K_m)<1/m$. By \textup{(P3$'$)(i)}, $D_{N_m}(K_m)\to0$, and by \textup{(P3$'$)(ii)}, $K$ is a compatible polytope. By \cref{thm:families} these are the members of the three families.
\end{proof}
\begin{proof}[Proof of \textup{(B4)}]
Let $v_0\le A^{4/3}/16$. The regular four-cube $Q$ of side $(A/8)^{1/3}$ has $\HH^3(\partial Q)=A$ and $|Q|=A^{4/3}/16$, so $Q\in\cK_{A,v_0}$, and joint minimisers $(K^*_N,X^*_N)$ exist for every $N$ by \cref{lem:joint}. Let $D^*_N=D_N(K^*_N)$; by minimality $D_N^*\le D_N(K_N)$ for every $K_N\in\cK_{A,v_0}$. Since $Q$ is compatible, $\cR^{\infty,+}_s(Q)=0$ by (B3): for every $\eps>0$ there are $K_N\to Q$ in $\cK^\infty_{A,v_0}$ with $\limsup_ND_N(K_N)\le\eps$. Hence $\limsup_ND^*_N\le0$. On the other hand, by \cref{lem:diameter} and the Blaschke selection theorem every subsequence of $(K^*_N)$ has a further subsequence whose translates converge to some $K\in\cK_{A,v_0}$; the excess is invariant under translations, so \textup{(P3$'$)(i)} gives a nonnegative lower limit along it. Thus $D^*_N\to0$, and by \textup{(P3$'$)(ii)} every Hausdorff limit of translates of a subsequence of $(K_N^*)$ is a compatible polytope in $\cK_{A,v_0}$. If $v_0=A^{4/3}/16$, such a limit has $\eta\ge1/16$ and is a regular four-cube by \cref{prop:ratios}. Since every subsequence has a subsequence converging, after translation, to a rotated copy of $Q$, the distance of $K^*_N$ to the set of images of $Q$ under rigid motions tends to zero.
\end{proof}
\begin{corollary}[Planar reversal]\label{cor:planar}
Assume \textup{(P2)} and let $s>3$. For a convex body $K\in\cK_{A,v_0}$ in $\R^3$ let $\overline\cI_{2,s}(K)$ be the infimum of $\liminf_j\cI_{2,s}(\partial K_j)$ over sequences $K_j\in\cK^\infty_{A,v_0}$ converging to $K$. Then $c_{2,s}\Fbar_2(K)\le\overline\cI_{2,s}(K)\le C_{2,s}\Fbar_2(K)$, and $\overline\cI_{2,s}(K)=0$ if and only if $K$ is a polytope whose vertex deficits are multiples of $\pi/3$.
\end{corollary}
\begin{proof}
\eqref{eq:compareinf} on each $\partial K_j$, and \cref{thm:facet2}.
\end{proof}
\subsection{Proof of Theorem C}\label{sec:thmC}
\begin{proof}[Proof of \textup{Theorem C}]
(a) is \cref{prop:p2-P2}, and (b) is \cref{prop:p3-P3,prop:p3-P3prime}. The proofs of these propositions occupy Parts~VI and~VII. They do not use Theorem~B, nor any other statement of this part except the elementary \cref{lem:lattices,lem:pressure,lem:diameter,lem:joint}; from Parts~I--III they use results on admissible fields, on polytopes and on converging convex bodies, which involve no particles. So the reasoning is not circular. The threshold in (b) is that of \cref{thm:p3-W}, which is one absolute constant for all manifolds and all convex bodies. The consequences follow from Theorem~B.
\end{proof}
\begin{remark}[What Theorem B does not assert]\label{rem:notasserted}
Part \textup{(B2)} uses only the bounds \eqref{eq:RS} and \cref{thm:local}; it concerns the interface functional, and no asymptotics of particle energies on a ball is asserted. No equality between positive values of the four relaxed quantities is asserted, and the inequalities give no upper bound for $\Fbar_3$ in terms of $\cR_s$ away from the zero set. Vanishing of the coefficient at the scale $h^{-(s+d-1)}$ allows excess of lower order, finitely many defects and a nonzero total energy. No value of $s_0$ is known. In \textup{(B3)} the zero set of $\Fbar_3$ is \cref{thm:closure}, and that of $\overline\cI_s$ follows from it and \textup{(P3)}. The assertions that $\cR_s$ is nonnegative and that it vanishes for compatible polytopes only are the input \textup{(P3$'$)} in another form; what is proved from the inputs is the chain of inequalities, the comparison with the geometric cost, and the recovery. Below the threshold $v_0=A^{4/3}/16$ the vanishing of the coefficient does not select one shape.
\end{remark}

\section{Audit register}\label{sec:audit}
\subsection{Method}
Every statement of the source edition \cite{OKU} that enters Theorem~A, Theorem~B or Theorem~C, and every numbered statement of its particle chapters and of the planar paper \cite{OKP}, was treated in one of the following ways.
\begin{description}[leftmargin=1.5em,font=\normalfont\bfseries]
\item[Re-proved.] A complete proof is given in this manuscript. It was written from the definitions, compared with the source, and its computable parts were recomputed.
\item[Recomputed.] A finite computation was repeated with the programs shipped with the source and with an independent program written for this edition (\cref{app:comp}).
\item[Quoted.] Two groups of statements from the literature are used as hypotheses and are not verified: \textup{(K1)--(K6)} and \textup{(GM)}. They are displayed where they are introduced, and the statements that rest on them say so in their headings.
\item[Not examined.] The material was not read or not used.
\end{description}
\emph{How the proofs were written and checked.} The author describes his part as follows: the intuition and the ideas came from him, and the mathematics was done by AI. The text and the proofs of this edition were written by an AI system, Claude (Anthropic), starting from the definitions, statements and arguments of the source. Each proof was checked line by line by the same system after it had been written. In addition all proofs were given, in thirty portions, to separate runs of this system that had not taken part in the writing, with the instruction to look for false statements, gaps and counterexamples, to rederive the estimates, and to test identities numerically where possible: four portions for Parts~I to~V, two for the proof of \cref{thm:closure}, seventeen for Part~VI, some of whose sections were read twice, and seven for Part~VII, the explicit constants of \cref{sec:p3-explicit} and the statements added last (\cref{sec:existence,sec:p2-complements}). Every finding was examined, and the text was repaired where the finding was right.

These readings found no theorem to be false. One theorem had been stated under a hypothesis that fails in its intended application: \cref{thm:instant} assumed differentiable functionals, although minimal energies are not differentiable at flat slices; it was reformulated and proved again. Three auxiliary inequalities of Parts~VI and~VII were false as worded and were replaced, without a change of the results that use them, and two side remarks to the proof of \cref{thm:closure} were corrected. The other findings concerned missing reasons, notation and wording. One reading led to a new theorem: the reader of Part~III observed that the last part of the argument for moving shells applies to orientation fields of small cost themselves, and that the external statement which it used can be avoided by an integrated form of the Gauss equation. This is the origin of \cref{thm:closure,prop:flatsigma}, which were then written out and read independently.

This procedure is not a peer review. Separate runs of one system may share its blind spots. No human specialist has checked the proofs, and they have not been formalised.

In addition, counterexamples were sought by computer for the geometric statements: the compatibility of a list of control polytopes was decided by computing their holonomy groups, and all convex hulls of subsets of the vertices of the four-cube were tested (\cref{app:comp}).

\newpage
\subsection{Register}
{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.33\linewidth}>{\raggedright\arraybackslash}p{.33\linewidth}@{}}
\toprule
\textbf{Source item \cite{OKU}}&\textbf{Here}&\textbf{Status}\\
\midrule
\endhead
\bottomrule
\endfoot
Step 3 of the proof of Thm.~A; Prop.~9.5 (first part) & \cref{thm:criterion} & Re-proved.\\[3pt]
Step 4; Lemma~9.1 (ordered loop law) & \cref{lem:path}, \cref{thm:loop} & Re-proved, with the slicing argument and the convergence of the ordered product written out.\\[3pt]
Steps 5--6; Prop.~9.2, Cor.~9.3, 9.4 & \cref{lem:hol,lem:onescale,lem:dyadic}, \cref{thm:local}, \cref{prop:concave} & Re-proved. The absence of a Cantor part in the dyadic limit is derived from the structure theorem for $BV$.\\[3pt]
Steps 8--9; Prop.~9.5 (polytopes) & \cref{sec:smoothing}, \cref{thm:facet3} & Re-proved, including the volume floor at equality.\\[3pt]
Zero set of the relaxed geometric cost on arbitrary convex bodies in $\R^4$ (part of Thm.~A) & \cref{thm:closure} & Proved for the geometric cost itself, without particles and without a quoted hypothesis. The source obtains it through the particle limit.\\[3pt]
Thm.~12.3 (convex surfaces) & \cref{thm:facet2}, \cref{cor:planar} & Re-proved for the geometric cost and the volume floor (\cref{thm:facet2}); the particle form (\cref{cor:planar}) holds given \textup{(P2)}, hence given \textup{(GM)}. The variant with prescribed exact volume is proved in \cref{thm:p3-exactvol}, for $d=2$ and for $d=3$.\\[3pt]
Thm.~8.1, Cor.~8.2 (classification, selection) & \cref{thm:families}, \cref{prop:ratios} & Re-proved. Enumerations recomputed by three programs; exhaustive search over subpolytopes of the four-cube.\\[3pt]
Examples of the front matter; Cor.~10.4 (first part) & \cref{ex:screw,ex:triangles,ex:sphere} & Re-proved. For the round sphere the elementary constant is proved in \cref{ex:sphere} and the sharper constant of the source in \cref{prop:p3-sphere}.\\[3pt]
Step 7 (order of relaxation); Cor.~7.1 & Theorem~B (B3), (B4) & Re-proved as a reduction to \textup{(P3)}, \textup{(P3$'$)}.\\[3pt]
Step 1 (pressure); compactness of shells & \cref{lem:pressure,lem:diameter,lem:joint} & Re-proved.\\[3pt]
\midrule
Thm.~1.1(i); Thm.~3.1, Lemma~3.2 and the transfer to the original sites; Thm.~4.1, 5.1; Prop.~5.2, Cor.~5.3, 5.4 & Input \textup{(P3)}; written out in \cref{sec:p3-W} to \cref{sec:p3-fields} and \cref{prop:p3-P3} & Thm.~3.1 with Lemma~3.2 and the transfer are re-proved from six statements quoted from \cite{Hal} (\cref{thm:p3-W}). Thm.~4.1, and Thm.~5.1 with Prop.~5.2 and Cor.~5.3, are re-proved, given \cref{thm:p3-W} (\cref{thm:p3-coframe,thm:p3-plate,prop:p3-gamma,cor:p3-lsc}); the threshold is an absolute constant, the same for all manifolds (\cref{lem:p3-counting}). So the input \textup{(P3)} is proved, given the six statements quoted from \cite{Hal} (\cref{prop:p3-P3}). Cor.~5.4, a complement that is not used, is re-proved as well, given \cref{thm:p3-W} (\cref{cor:p3-allarrays}). See \cref{sec:p3-register}.\\[3pt]
Thm.~1.1(ii); Prop.~3.3; Thm.~6.1; Sect.~7 (moving geometry), Cor.~7.1--7.3 & Input \textup{(P3$'$)}; written out in \cref{sec:p3-W4} and \cref{sec:p3-moving} to \cref{sec:p3-assembly} & Re-proved, given \cref{thm:p3-W} (\cref{prop:p3-P3prime}). Prop.~3.3 is re-proved (\cref{prop:p3-window}), and so are the recognition, the lower bound on converging shells and the passage from the energy to the fits, given \cref{thm:p3-W} (\cref{prop:p3-recognition,cor:p3-null,prop:p3-fit-from-energy}). Thm.~6.1 is divided into the construction of flat charts with cubic transitions from the fits (\cref{prop:p3-atlas}) and the passage from these charts to a compatible polytope (\cref{thm:p3-polytope}); both are re-proved without hypotheses. The statement \cite[Claim~4.9]{LP}, which the source quotes in the second step, is not needed (\cref{prop:flatsigma}). Cor.~7.3 is re-proved, given \cref{thm:p3-W} (\cref{cor:p3-unconstrained}).\\[3pt]
Thm.~12.1, Lemma~12.2; the planar paper \cite{OKP} & Input \textup{(P2)}; written out in Part~VII, \cref{prop:p2-P2} & Re-proved for every $s>3$, given the Gaussian premise \textup{(GM)} of the planar paper; so are its theorems for chord distances and $2<s\le3$, for the defects and for the angle law. Several proofs differ from those of \cite{OKP}; the differences are listed in \cref{sec:p2-table}. \textup{(GM)} was not verified.\\[3pt]
Prop.~6.2 (recovery by parallel bodies, $s>4$) & \cref{prop:p3-recovery} & Re-proved in full for all $s>4$, with the mollified polytopes of \cref{sec:smoothing} in place of the parallel bodies (\cref{lem:p3-rcharts,lem:p3-rsites}). Not used for Theorem~B, which obtains recovery from \cref{thm:facet3} and \textup{(P3)}.\\[3pt]
Prop.~2.1 (leading term) & \cref{prop:p3-leading} & Re-proved, with \cite{HS} used as published. Not used for Theorem~B.\\[3pt]
Thm.~11.1 (search for $s_0$), Cor.~11.2, Prop.~11.3 & \cref{thm:p3-effective,cor:p3-periodic,prop:p3-affine} & Thm.~11.1: re-proved for the present form of the comparison proof, with explicit constants and explicit tests; the search has not been run. Cor.~11.2: re-proved for all periodic configurations, given \cref{thm:p3-W}. Prop.~11.3: re-proved with explicit constants and tested numerically (\cref{app:comp}).\\[3pt]
Prop.~10.1, Cor.~10.2, Thm.~10.3, Cor.~10.4 & \cref{prop:p3-chord,cor:p3-c1,thm:p3-finite,cor:p3-round} & Prop.~10.1, Thm.~10.3 and Cor.~10.4: re-proved. Cor.~10.2: re-proved, given \cref{thm:p3-W} (\cref{cor:p3-c1}). For the geometric cost the corresponding statement is contained in \cref{thm:closure}, without a hypothesis.\\[3pt]
Example of a curved hinge (Sect.~10) & \cref{cor:smoothpositive}(c) & Re-proved and extended: the relaxed geometric cost of every such body is positive, without particle inputs.\\[3pt]
Thm.~13.1 & Theorems~A and~B & Restatement.\\[3pt]
Sections 13--14 (tests, experiments), Prop.~14.1 & \cref{sec:p3-tests,sec:p3-finite} & Written out. The benchmarks for the flat torus (upper bound) and the round sphere, the vertex balance, the area polynomial and Prop.~14.1 are re-proved; the lattice sums and identities were recomputed (\cref{app:comp}). The particle experiments are reported from the source and were not re-run.\\[3pt]
Earlier editions and working drafts (\texttt{history}) & \cref{rem:closure}(d) & Lists of statements compared with \cite{OKU}. The closure argument of one working draft differs from that of \cite{OKU}; its first part was read and not verified. Otherwise not examined; superseded by \cite{OKU}.\\
\end{longtable}}

\subsection{The status of the particle inputs}\label{sec:whynot}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Strength.} \textup{(P3)} applied to a flat torus gives $\cI_{3,s}=0$, hence $\cM_{3,s}=NZ_{3,s}h^{-s}+o(h^{-s-2})$: for $s\ge s_0$ the face-centred cubic lattice would be asymptotically optimal for the Riesz energy in $\R^3$ to within an error of surface order, which in particular identifies the Hardin--Saff constant \cite{HS} of the cube with $Z_{3,s}$. As far as this audit could determine, no such statement has been established in the published literature. However, a preprint of Goel, first posted on 20 December 2026, announces crystallisation for steep Lennard-Jones potentials among periodic configurations and, for inverse powers with sufficiently large exponents, the optimality of the face-centred cubic lattice and this value of the constant \cite[Thm.~1.3]{Goel}. The weighted comparison takes over the scheme of its proof (\cref{sec:credits}). So these consequences of \textup{(P3)} for the leading term are not claimed here to be new; the interface term is not treated there. The preprint is not peer reviewed; its author reports that its main theorems were checked with the proof assistant Lean, the statements cited from the literature being assumed. Only a summary of it was read for this edition, and its proofs were not examined. An assertion of this strength needs verification of every step.
\item \emph{External hypotheses.} There are two groups. The weighted comparison uses six statements from the proof of the Kepler conjecture \cite{Hal}: the score bound and its equality cases, the modified cells, the cancellation over the vertices of a simplex and the bounds for quarters and for standard regions. They are quoted in \cref{sec:p3-hales}, and the comparison theorem is proved from them in Part~VI; the statements themselves were read in the published paper and are not verified here. \textup{(P2)} rests on the Gaussian minorants for the triangular lattice, \textup{(GM)}; of the announced certificate \cite{OAI} only the description of its scope was read, and \cref{sec:p2-GM} says what is known about it. If one of these hypotheses should fail, the statements that carry it in their headings lose their proofs, and no others.
\item \emph{Length and density of the argument.} The proofs of the inputs occupy more than half of this manuscript and contain many interlocking choices of constants and scales. Every statement of Parts~VI and~VII is proved in full, and the order of the choices is stated where it matters. An argument of this length needs an independent reading by specialists before it can be regarded as established; the checks that were made are described above and do not replace it.
\item \emph{The threshold.} No numerical value of the exponent $s_0$ is available: the proof of \cref{thm:p3-W} given here uses compactness arguments. The threshold is computable in principle, by a search that is described in \cref{thm:p3-effective} and that terminates, given \textup{(K1)--(K6)}; the search has not been run and is not feasible in practice. The threshold is an absolute constant: \cref{thm:p3-W} is proved for all spaces that satisfy a volume bound and a counting bound with fixed constants, and these hold on $\R^3$, on flat tori, on the boundaries of all convex bodies in $\R^4$ and, for small spacing, on all manifolds (\cref{lem:p3-counting}). So the inputs have one threshold for all manifolds and for all classes of shells, as they assert.
\end{enumerate}
No statement in this manuscript outside \cref{sec:thmB} depends on the inputs.

\subsection{What the audit found}
No counterexample and no definite error was found in any statement of the source that could be checked. The differences between this edition and the source are of organisation and of completeness and, in one place, of content: the zero set of the relaxed cost on arbitrary convex bodies in $\R^4$ is determined here for the geometric cost alone.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The source states one theorem combining geometric and particle assertions under standing hypotheses. Here the two are separated, and the geometric assertions are shown to need no hypothesis.
\item The zero set of the relaxed geometric cost on \emph{arbitrary} convex bodies in $\R^4$ is obtained in the source through the particle limit, and with it under the hypotheses on particles. Here it is a theorem on orientation fields (\cref{thm:closure}). Its proof has the plan of the last part of the particle argument of the source, with two new steps. The field of frame classes on the limit body is the limit of the fields of small cost themselves (\cref{prop:limitfield}), and the tangent cones are reached by dilation of these fields (\cref{prop:atlas0}). And the curvature measure of a convex hypersurface vanishes on every intrinsically flat piece (\cref{prop:flatsigma}); this is proved by an integrated form of the Gauss equation, and it replaces the statement of Lebedeva and Petrunin on limits of Riemannian manifolds which the source quotes at this point \cite[Claim~4.9]{LP}. The same proposition removes this quotation from the particle argument, so that \textup{(P3$'$)} rests on the same six statements as \textup{(P3)}. Independently of this, the loop law is carried to the limit body (\cref{thm:limitloop}), which shows directly that every body with boundary of class $C^{1,1}$, and every body of the family used in the source to illustrate curved singular sets, has positive relaxed cost (\cref{cor:smoothpositive}).
\item The geometric proofs of the source are condensed. The following steps are written out here with explicit arguments: the convergence of the infinite ordered product in the loop law and the removal of all jumps (\cref{lem:path}); the exclusion of a Cantor part in the limit of the dyadic construction (\cref{lem:dyadic}); the uniform geometry of the rounded polytope near its faces of low dimension, including the intersections of non-adjacent facets (\cref{lem:locality,lem:scale}); the passage of the frame class across a rounded ridge (\cref{lem:gaussframe} and \cref{thm:facet3}); and the determination of the link at a vertex with five edges (\cref{prop:five}).
\item Writing out the three-dimensional particle argument (Part~VI) led to the following additions. The closure theorem of the source is divided into a statement about configurations, the convergence of the lattice orientations to a parallel field and the existence of flat charts with cubic transitions (\cref{prop:p3-shelltensor,prop:p3-atlas}), and a theorem of convex geometry (\cref{thm:p3-polytope}), for which a complete proof is given in Part~III: the structure of the tangent cones, the links at points of rank four as branched coverings of the quotient $S^2/G_3$, the finiteness of these points, a balance identity for the second curvature measure, and the straightness of the set of rank three. The proof applies to every finite rotation group (\cref{thm:p3-finite}). The estimate for the comparison windows (\cref{prop:p3-window}), the coercivity of the pressure-corrected energy on affine lattices with explicit constants (\cref{prop:p3-affine}), the recovery on rounded polytopes at every count (\cref{prop:p3-recovery}), and the recovery with prescribed area and volume for $d=2$ and $d=3$ (\cref{thm:p3-exactvol}) are proved without external hypotheses. For the corollary on periodic configurations the source claims more than its argument gives without a further reduction (\cref{cor:p3-periodic}). One numerical statement of the source was reproduced only up to a constant factor, which we attribute to a normalisation that the source does not state (the flux test of \cref{sec:p3-finite}).
\item Writing out the planar argument (Part~VII) confirmed the theorems of the planar paper \cite{OKP}, given \textup{(GM)}. Several proofs are different; the differences are listed in \cref{sec:p2-table}. A question that the paper mentions and does not carry out, the compactness of the sublevel sets and the lower semicontinuity of the limit functional on a curved surface, is settled by the argument through the particles that is indicated there (\cref{cor:p2-lsc}).
\item In Part~V the stationarity theorem of the notes is proved for functionals that need not be differentiable, which covers minimal energies (\cref{thm:instant}), and the error term in the expansion of the six-point probe is shown to be of the order $\rho^4$ (\cref{prop:probe4}).
\end{enumerate}

\clearpage
\part{Probes of a supplied geometry}\label{part:gravity}
The programme is accompanied by three notes that ask whether the same microscopic interaction can say anything about gravitation \cite{OKG}. This part consolidates their results with proofs. The outcome has two sides. A probe made of six particles reads the scalar curvature of a three-space, and in a supplied spacetime it reads the Einstein tensor. But the equilibrium of particles on the spatial slices cannot select the clock, and hence cannot select the field equations: this is proved by explicit families in which all spatial data agree while the vacuum equations hold in one member and fail in another. Nothing in this part derives a law of motion, and nothing in it depends on Parts~I--IV beyond the definition of a cubic class.

Conventions: Lorentzian metrics have signature $(-,+,+,+)$; $\Ric$ and $R_g$ are the Ricci and scalar curvatures, positive on round spheres; $G=\Ric-\frac12R_g\,g$ is the Einstein tensor. The curvature tensor is normalised such that $\Rm(X,Y,Y,X)$ is the sectional curvature of the plane of two orthonormal vectors $X,Y$, which is positive on round spheres.

\section{The six-point probe}\label{sec:probe}
Let $(\Sigma,h)$ be a smooth Riemannian three-manifold, $p\in\Sigma$, $s>0$, and let $\rho>0$ be so small that the closed geodesic ball $\overline B_\rho(p)$ is compact and lies in a strongly convex normal neighbourhood. With $V_\rho=\Vol\overline B_\rho(p)$ put
\begin{equation}\label{eq:probe}
 a_\rho=(V_\rho/6)^{1/3},\qquad\cE_h(p,\rho)=\min_{x_1,\dots,x_6\in\overline B_\rho(p)}\ \sum_{i\ne j}\Big(\frac{a_\rho}{d_h(x_i,x_j)}\Big)^{s}.
\end{equation}
This is the energy of the programme for six particles confined to the ball, in spacing units. Let $t=2^{-s/2}$.
\begin{theorem}[The flat minimum]\label{thm:octa}
For six points $x_1,\dots,x_6$ of the closed unit ball of $\R^3$,
\[
 \sum_{i\ne j}|x_i-x_j|^{-s}\ \ge\ E_*:=6t(4+t),
\]
with equality exactly when $\{x_i\}=\{\pm a_1,\pm a_2,\pm a_3\}$ for an orthonormal basis $(a_k)$. Hence in Euclidean space $\cE_h(p,\rho)=\cE_0:=(2\pi/9)^{s/3}E_*$ for every $\rho$.
\end{theorem}
\begin{proof}
Let $f(q)=q^{-s/2}$ and $q_{ij}=|x_i-x_j|^2\in(0,4]$. Let $H$ be the quadratic polynomial with $H(2)=f(2)$, $H'(2)=f'(2)$, $H(4)=f(4)$:
\[
 H(q)=f(2)+f'(2)(q-2)+c(q-2)^2,\qquad c=\tfrac14\big(f(4)-f(2)-2f'(2)\big).
\]
Since $f$ is decreasing and strictly convex, $0<c<-f'(2)/2$. For $q\in(0,4]$ the Hermite remainder formula gives $f(q)-H(q)=\frac16f'''(\xi)(q-2)^2(q-4)$ with $\xi\in(0,4)$, and $f'''<0$; hence $f\ge H$ on $(0,4]$ with equality only at $q=2$ and $q=4$.

Let $N=6$, $u_i=x_i-\bar x$ with $\bar x$ the mean, $S=\sum_i|u_i|^2\le N$ and $M=\sum_iu_i\otimes u_i$. Using $\sum_iu_i=0$,
\[
 \sum_{i\ne j}q_{ij}=2NS,\qquad\sum_{i\ne j}q_{ij}^2=2N\sum_i|u_i|^4+2S^2+4\tr(M^2)\ \ge\ \tfrac{16}3S^2,
\]
because $N\sum_i|u_i|^4\ge S^2$ and $3\tr(M^2)\ge(\tr M)^2=S^2$. Write $H(q)=a_0+bq+cq^2$ with $b=f'(2)-4c$. As $c>0$,
\[
 \sum_{i\ne j}f(q_{ij})\ge\sum_{i\ne j}H(q_{ij})\ge L(S):=N(N-1)a_0+2NbS+\tfrac{16}3cS^2 .
\]
For $0\le S\le N$, $L'(S)\le2N\big(b+\tfrac{16}3c\big)=2N\big(f'(2)+\tfrac43c\big)<0$, so $L(S)\ge L(N)$. For the six points $\pm e_k$ all inequalities are equalities: $S=N$, twenty-four ordered pairs have $q=2$ and six have $q=4$, $|u_i|=1$ and $M=2I$. Thus $L(N)=24f(2)+6f(4)=6t(4+t)$.

In the case of equality $S=N$, so $\bar x=0$ and $|x_i|=1$ for all $i$, and every $q_{ij}$ is $2$ or $4$: any two of the points are orthogonal or antipodal. There are at most three mutually orthogonal lines, each carrying at most two of the points, so the six points are $\pm a_k$ for an orthonormal basis. The last statement follows since $a_\rho/\rho=(2\pi/9)^{1/3}$ in Euclidean space.
\end{proof}
The minimiser is unique up to rotation, and its three axes form a triad in the sense of \cref{sec:poly}: the set of minimising configurations in Euclidean space is the space $\SO(3)/G_3$ of cubic classes. In this sense the probe has the orientation variable of Parts~I--III. Nothing is proved here about the relation between the triads of probes at different points.

\begin{theorem}[Curvature coefficient]\label{thm:probe}
With $\alpha_s=\dfrac{s(1-t)}{90(4+t)}>0$,
\[
 \frac{\cE_h(p,\rho)}{\cE_0}=1+\alpha_s\,R_h(p)\,\rho^2+o(\rho^2)\qquad(\rho\downarrow0).
\]
If $x^\rho$ are minimising configurations, every limit point of the rescaled configurations $\rho^{-1}\exp_p^{-1}(x^\rho_i)$ as $\rho\to0$ is of the form $\{\pm a_k\}$ for an orthonormal basis of $T_p\Sigma$.
\end{theorem}
\begin{proof}
\emph{Step 1: expansions in normal coordinates.} In normal coordinates at $p$, $g_{ij}(x)=\delta_{ij}-\frac13\Rm_p(e_i,x,x,e_j)+O(|x|^3)$, so that the volume density is $1-\frac16\Ric(x,x)+O(|x|^3)$. Integrating over the ball, with $\int_{|x|\le\rho}\Ric(x,x)\,\dd x=\frac{R_h}3\cdot\frac{4\pi}5\rho^5$,
\begin{equation}\label{eq:volball}
 V_\rho=\tfrac{4\pi}3\rho^3\Big(1-\frac{R_h(p)}{30}\rho^2+O(\rho^3)\Big).
\end{equation}
For $x=\rho u$, $y=\rho v$ with $|u|,|v|\le1$ we claim, uniformly in $u,v$,
\begin{equation}\label{eq:d2}
 \rho^{-2}d_h(x,y)^2=|u-v|^2-\frac{\rho^2}3\Rm_p(u,v,v,u)+O(\rho^3),
\end{equation}
where $\Rm_p(u,v,v,u)$ is the sectional curvature of the plane of $u,v$ times $|u\wedge v|^2$. Indeed the coordinate segment $c(\tau)=x+\tau(y-x)$ has energy $\int_0^1g_c(\dot c,\dot c)\,\dd\tau=|y-x|^2-\frac13\Rm_p(y-x,x,x,y-x)+O(\rho^5)$, the curvature term being independent of $\tau$ by the symmetries of $\Rm$, and equal to $\Rm_p(y,x,x,y)$. The Christoffel symbols are $O(\rho)$ on the ball, so the geodesic from $x$ to $y$, parametrised on $[0,1]$, differs from $c$ by $O(\rho^3)$ in $C^1$; since $c$ is a critical point of the Euclidean energy with fixed ends, replacing $c$ by the geodesic changes the energy by $O(\rho^5)$.

\emph{Step 2: the rescaled energy.} For $u=(u_1,\dots,u_6)$ in the closed unit ball let $E_\rho(u)=\sum_{i\ne j}(\rho/d_h(x_i,x_j))^s$ with $x_i=\exp_p(\rho u_i)$, and let $E_0(u)=\sum_{i\ne j}f(|u_i-u_j|^2)$. By \eqref{eq:d2}, uniformly on configurations with $|u_i-u_j|\ge\delta_0>0$ for $i\ne j$,
\[
 E_\rho(u)=E_0(u)+\rho^2B(u)+O(\rho^3),\qquad B(u)=-\frac13\sum_{i\ne j}f'(|u_i-u_j|^2)\,\Rm_p(u_i,u_j,u_j,u_i).
\]
On an octahedron $\{\pm a_k\}$ the antipodal pairs do not contribute, and each of the three coordinate planes occurs in eight ordered pairs with $q=2$. Since $\sum_{k<l}K(a_k,a_l)=R_h/2$ and $f'(2)=-st/4$,
\[
 B(\{\pm a_k\})=-\tfrac13\cdot8f'(2)\cdot\tfrac12R_h=\tfrac{st}3R_h(p).
\]
\emph{Step 3: the minimum.} Testing with an octahedron gives $\min E_\rho\le E_*+\frac{st}3R_h\rho^2+O(\rho^3)$. Let $u^\rho$ be minimising. Then $E_\rho(u^\rho)\le E_*+1$ for small $\rho$, which bounds $\rho/d_h$ on every pair; as $d_h(x,y)\le2\rho|u-v|$ for small $\rho$, the configurations $u^\rho$ are $\delta_0$-separated for a fixed $\delta_0>0$, and Step~2 applies: $E_0(u^\rho)\le E_*+C\rho^2$. Every limit point $u^0$ of $u^\rho$ satisfies $E_0(u^0)\le E_*$, so it is an octahedron by \cref{thm:octa}. This proves the last assertion. By continuity of $B$ on separated configurations, $B(u^\rho)\to\frac{st}3R_h(p)$, and with $E_0\ge E_*$,
\[
 \min E_\rho=E_0(u^\rho)+\rho^2B(u^\rho)+O(\rho^3)\ge E_*+\tfrac{st}3R_h(p)\rho^2-o(\rho^2).
\]
\emph{Step 4: units.} $\cE_h(p,\rho)=(a_\rho/\rho)^s\min E_\rho$, and by \eqref{eq:volball}, $(a_\rho/\rho)^s=(2\pi/9)^{s/3}(1-\frac s{90}R_h\rho^2+O(\rho^3))$. Therefore
\[
 \frac{\cE_h(p,\rho)}{\cE_0}=1+\Big(\frac{st}{3E_*}-\frac s{90}\Big)R_h(p)\rho^2+o(\rho^2),\qquad\frac{st}{3E_*}-\frac s{90}=\frac s{18(4+t)}-\frac s{90}=\alpha_s.\qedhere
\]
\end{proof}
\begin{remark}
On the unit three-sphere two points at distance $\rho$ from $p$ in orthogonal directions are at distance $\arccos(\cos^2\rho)$, whose square is $2\rho^2-\rho^4/3+O(\rho^6)$, in agreement with \eqref{eq:d2}.
\end{remark}
\begin{proposition}[The remainder]\label{prop:probe4}
The remainder $o(\rho^2)$ in \cref{thm:probe} is $O(\rho^4)$.
\end{proposition}
\begin{proof}
\emph{Step 1: the flat minimum is nondegenerate.} Let $\{\pm a_k\}$ be an octahedron, and let the point $\pm a_k$ move with unit parameter speed $|v_{k\pm}|$ along the great circle with the initial velocity $v_{k\pm}\perp a_k$. For points $x,y$ of the unit sphere $q=|x-y|^2=2-2x\cdot y$. Hence along the motion, at the octahedron,
\[
 q'=-2(v\cdot y+x\cdot w),\qquad q''=2(|v|^2+|w|^2)\,x\cdot y-4v\cdot w
\]
for a pair $x,y$ with the velocities $v,w$. For orthogonal $x,y$ this is $q''=-4v\cdot w$, and for $y=-x$ it is $q'=0$, $q''=-2|v+w|^2$. We insert this in $\sum_{i\ne j}(f''(q)q'^2+f'(q)q'')$ with $f'(2)=-\frac{st}4$, $f''(2)=\frac{s(s+2)t}{16}$, $f'(4)=-\frac{st^2}8$. With $p_k=v_{k+}+v_{k-}$ and $m_k=v_{k+}-v_{k-}$, and with $x_n,y_n$ for the two numbers $p_k\cdot a_n$, $k\ne n$, the second derivative of $E_0$ is
\[
 \sum_{n=1}^3\Big(\tfrac12st(s+2+t)(x_n^2+y_n^2)+2st\,x_ny_n\Big)+\tfrac12s(s+2)t\sum_{k<l}(m_k\cdot a_l+m_l\cdot a_k)^2 .
\]
As $s+2+t>2$, it is positive unless all $p_k$ vanish and $m_k\cdot a_l=-m_l\cdot a_k$, that is, unless the velocities are those of a rotation. Moreover, if one point is moved outwards along its radius, the derivative of $E_0$ is $2\big(4f'(2)\cdot2+f'(4)\cdot4\big)=-st(4+t)<0$. Let $\mathcal O$ be the set of the labelled octahedra, a finite union of orbits of $\SO(3)$. By the two statements $E_0(u)\ge E_*+c\,\dist(u,\mathcal O)^2$ for configurations $u$ in the closed unit ball near $\mathcal O$, and by \cref{thm:octa} and compactness for all $u$, with another $c>0$.

\emph{Step 2: the terms of third order.} The function $d_h(x,y)^2$ is smooth in normal coordinates near the origin. Its Taylor polynomial of degree four is given by \eqref{eq:d2}, and the terms of degree five form an odd function of $(x,y)$. So
\[
 E_\rho(u)=E_0(u)+\rho^2B(u)+\rho^3C(u)+O(\rho^4)
\]
uniformly on $\delta_0$-separated configurations, where $B$ and $C$ are Lipschitz functions; and $C=0$ on $\mathcal O$, because there the terms of the pairs $(u_i,u_j)$ and $(-u_i,-u_j)$ cancel. For the same reason $V_\rho=\frac{4\pi}3\rho^3\big(1-\frac{R_h}{30}\rho^2+O(\rho^4)\big)$.

\emph{Step 3: conclusion.} By Step~2 of the preceding proof $B$ has the constant value $B_*=\frac{st}3R_h(p)$ on $\mathcal O$. Let $u^\rho$ be minimising and $D=\dist(u^\rho,\mathcal O)$. Then
\[
 E_*+\rho^2B_*+O(\rho^4)\ \ge\ \min E_\rho\ \ge\ E_*+c\,D^2+\rho^2(B_*-CD)-C\rho^3D-C\rho^4\ \ge\ E_*+\rho^2B_*-C'\rho^4 .
\]
Multiply by $(a_\rho/\rho)^s=(2\pi/9)^{s/3}\big(1-\frac s{90}R_h\rho^2+O(\rho^4)\big)$.
\end{proof}

\section{Rest sheets and the Einstein tensor}\label{sec:einstein}
Let $(\mathcal M,g)$ be a smooth Lorentzian four-manifold. No field equation is assumed. For $p\in\mathcal M$ and a unit timelike vector $u\in T_p\mathcal M$, the \emph{rest sheet} $\Sigma_u$ is the image under $\exp_p$ of a small neighbourhood of $0$ in $u^\perp$. The \emph{response} of the probe in direction $u$ is
\begin{equation}\label{eq:response}
 \varkappa_p(u)=\lim_{\rho\downarrow0}\frac{\cE_{\Sigma_u}(p,\rho)/\cE_0-1}{2\alpha_s\rho^2},
\end{equation}
where $\cE_{\Sigma_u}$ is the probe energy \eqref{eq:probe} of the sheet with its induced metric.
\begin{theorem}[The probe reads the Einstein tensor]\label{thm:einstein}
$\Sigma_u$ is a spacelike hypersurface near $p$ whose second fundamental form vanishes at $p$, its scalar curvature satisfies $R_{\Sigma_u}(p)=2G_p(u,u)$, and
\[
 \varkappa_p(u)=G_p(u,u).
\]
\end{theorem}
\begin{proof}
In normal coordinates at $p$ the metric at the origin is the Minkowski metric, the Christoffel symbols vanish there, and $\Sigma_u$ is a piece of the coordinate hyperplane $u^\perp$. Hence it is spacelike near $p$, and its second fundamental form, which is given at the origin by Christoffel symbols, vanishes at $p$. By the Gauss equation the curvature tensor of $\Sigma_u$ at $p$ is then the restriction of the curvature tensor of $g$ \cite[Ch.~3]{Gou}. In an orthonormal frame $(e_0=u,e_1,e_2,e_3)$,
\[
 R_{\Sigma_u}(p)=\sum_{i,j=1}^3\Rm(e_i,e_j,e_j,e_i)=R_g+2\Ric(u,u)=2\big(\Ric(u,u)-\tfrac12R_g\,g(u,u)\big),
\]
because
\[
 R_g=\sum_{i,j\ge1}\Rm(e_i,e_j,e_j,e_i)-2\sum_{j\ge1}\Rm(e_j,u,u,e_j),\qquad\Ric(u,u)=\sum_{j\ge1}\Rm(e_j,u,u,e_j).
\]
Now apply \cref{thm:probe} to $\Sigma_u$.
\end{proof}
For a spacelike hypersurface with induced metric $h$ and second fundamental form $k$ the same contraction gives $2G(u,u)=R_h+(\tr k)^2-|k|^2$. A probe confined to a given slice therefore reads $G(u,u)$ only where the extrinsic term vanishes. Rest sheets in different directions $u$ are different hypersurfaces; to place probes in them one must know how spatial directions sit in a common spacetime.
\begin{corollary}[Readings]\label{cor:readings}
Fix an orthonormal frame $(e_0,e_1,e_2,e_3)$ at $p$ and write $G_{ab}=G_p(e_a,e_b)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $v\in\R^3$, $|v|<1$, let $u(v)=\gamma_v(e_0+\sum_iv_ie_i)$, $\gamma_v=(1-|v|^2)^{-1/2}$. Then
\[
 \gamma_v^{-2}\varkappa_p(u(v))=G_{00}+2\sum_iv_iG_{0i}+\sum_{i,j}v_iv_jG_{ij},
\]
and the ten readings at $v=0$, $\pm\delta e_i$ and $\delta(e_i+e_j)$, $i<j$, with $0<\delta<1/\sqrt2$, determine $G_p$.
\item Let $u_\epsilon=\frac12(\sqrt7\,e_0+\epsilon_1e_1+\epsilon_2e_2+\epsilon_3e_3)$ for the four sign triples with $\epsilon_1\epsilon_2\epsilon_3=1$. These are unit timelike vectors and
\[
 R_g(p)=8\,\varkappa_p(e_0)-\sum_\epsilon\varkappa_p(u_\epsilon).
\]
\item No rule recovers $R_g(p)$ for all symmetric tensors $G_p$ from the values $G_p(u_j,u_j)$ at four unit timelike vectors.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) is \cref{thm:einstein} and the polarisation of a quadratic polynomial. (b) $g(u_\epsilon,u_\epsilon)=\frac14(-7+3)=-1$. Since $\sum_\epsilon\epsilon_i=0$ and $\sum_\epsilon\epsilon_i\epsilon_j=4\delta_{ij}$, we get $\sum_\epsilon G(u_\epsilon,u_\epsilon)=7G_{00}+\sum_iG_{ii}$, and $8G_{00}$ minus this is $G_{00}-\sum_iG_{ii}=-\tr_gG=R_g$. (c) A recovery rule must give the same value for tensors with the same readings, so the linear functional $G\mapsto\tr_gG$ vanishes on the common kernel of the readings and is a linear combination of them: $g^{-1}=\sum_{j=1}^4c_j\,u_j\otimes u_j$. As $g^{-1}$ has rank four, the $u_j$ form a basis and all $c_j\ne0$; then $g(u_j,u_k)=0$ for $j\ne k$. Two timelike vectors are never orthogonal.
\end{proof}
\begin{theorem}[Observer agreement]\label{thm:agreement}
On a connected spacetime the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $p$ the response $\varkappa_p(u)$ does not depend on $u$.
\item For every $p$ and one orthonormal frame at $p$, $\ \varkappa_p\big(\gamma(e_0+v\,e)\big)=o(\gamma^2)$ as $v\uparrow1$, for every unit vector $e\in\spn(e_1,e_2,e_3)$, where $\gamma=(1-v^2)^{-1/2}$.
\item $G+\Lambda g=0$ for a constant $\Lambda$.
\end{enumerate}
In that case the common value of the response is $\Lambda$.
\end{theorem}
\begin{proof}
(i) implies (ii) trivially. Assume (ii). By \cref{cor:readings}(a), $\gamma^{-2}\varkappa_p(\gamma(e_0+ve))\to G(e_0+e,e_0+e)$, so $G_{00}+2G(e_0,e)+G(e,e)=0$ for all unit spatial $e$. Comparing $e$ with $-e$ gives $G(e_0,e)=0$ and $G(e,e)=-G_{00}$; by polarisation $G=-\lambda g$ at $p$ with $\lambda=G_{00}$. So $\lambda=-\frac14\tr_gG$ is a smooth function. The contracted Bianchi identity $\operatorname{div}G=0$ gives $\dd\lambda=0$, so $\lambda$ is a constant $\Lambda$. Finally (iii) gives $\varkappa_p(u)=-\Lambda g(u,u)=\Lambda$.
\end{proof}
\begin{example}[Agreement is an additional postulate]\label{ex:einsteinstatic}
Let $g=-\dd t^2+a^2\gamma_3$ with $\gamma_3$ the unit round metric of $\Sph^3$. In an adapted orthonormal frame $\Ric=\operatorname{diag}(0,2,2,2)/a^2$ and $G=\operatorname{diag}(3,-1,-1,-1)/a^2$, so
\[
 \varkappa_p(\cosh\eta\,e_0+\sinh\eta\,e_1)=\frac{3+2\sinh^2\eta}{a^2}.
\]
In every rest sheet the six particles reach their exact minimum, with the same interaction and the same flat value; nevertheless the readings disagree. Minimisation over positions does not imply observer agreement; by \cref{thm:agreement}, imposing agreement is equivalent to imposing the vacuum Einstein equations with some cosmological constant.
\end{example}

\section{The clock is not determined}\label{sec:clock}
We now give the particles everything they can see, the complete ordered family of spatial geometries, and ask whether this determines the spacetime.
\subsection{The expanding torus}
Let $x,y,z$ have period $2\pi$, $1\le r\le2$, and for a smooth positive function $n$ on $[1,2]$, the \emph{lapse}, put
\begin{equation}\label{eq:torus}
 g_n=-n(r)^2\dd r^2+h_r,\qquad h_r=\dd x^2+\dd y^2+r^2\dd z^2,\qquad q=1/n,\qquad C=(2\pi)^3 .
\end{equation}
The label $r$ orders the slices; the proper time of the observers at rest is $\dd\tau=n\,\dd r$.
\begin{theorem}[Same spatial data, different gravity]\label{thm:torus}
Let $g_n$ and $h_r$ be as in \eqref{eq:torus}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The Riemannian manifolds $(\mathbb T^3,h_r)$, $1\le r\le2$, do not depend on $n$. Consequently every quantity defined by the ordered family of spatial metrics is the same for all lapses: the energy of every configuration on every slice, for every number of particles and every pair law depending on intrinsic distance; all minima, minimisers and Gibbs measures; the six-point probes within the slices; and the derivatives of all these with respect to $r$.
\item The slices are flat, and the frame $(a_1,a_2,a_3)=(\partial_x,\partial_y,r^{-1}\partial_z)$ is parallel for the Levi-Civita connection of each slice and for the projected spacetime connection $D_XY=\mathrm{pr}\,\nabla_XY$, $\mathrm{pr}$ being the orthogonal projection to the slices, in every direction $X$, including the normal direction.
\item In the orthonormal frame $(e_0=q\,\partial_r,a_1,a_2,a_3)$,
\[
 G=\operatorname{diag}(0,-K,-K,0),\qquad R_{g_n}=2K,\qquad K=\frac{q\,q'}{r}.
\]
Thus $G(e_0,\cdot)=0$ for every lapse, and $g_n$ satisfies the vacuum Einstein equations if and only if $n$ is constant, in which case $g_n$ is flat.
\end{enumerate}
In particular there are lapses $n_0\equiv1$ and $n_1$ with $n_1=1$ near $r=1$ and $r=2$ and $\int_1^2n_1\,\dd r=1$ such that $g_{n_0}$ is a vacuum solution and $g_{n_1}$ is not, although all the data of \textup{(a)}, the total proper time and the geometry near both ends coincide.
\end{theorem}
\begin{proof}
(a) is evident from \eqref{eq:torus}. (c) In proper time $g_n=-\dd\tau^2+\dd x^2+\dd y^2+r(\tau)^2\dd z^2$. For a metric $-\dd\tau^2+\sum_ib_i(\tau)^2(\dd x^i)^2$ with $H_i=\dot b_i/b_i$ and $\theta=\sum_iH_i$, the Ricci tensor is diagonal in the orthonormal frame, with entries $-\sum_i(\dot H_i+H_i^2)$ in time and $\dot H_i+\theta H_i$ in space. Here $(H_1,H_2,H_3)=(0,0,\dot r/r)$, so the only nonzero entries are $-\ddot r/r$ and $\ddot r/r$ in the time and $z$ directions, $R=2\ddot r/r$ and $G=\operatorname{diag}(0,-\ddot r/r,-\ddot r/r,0)$. With $\dot r=q$ and $\ddot r=q\,q'$ this is the claim. If $q$ is constant, the coordinates $T=(r/q)\cosh(qz)$, $Z=(r/q)\sinh(qz)$ bring $-q^{-2}\dd r^2+r^2\dd z^2$ to the form $-\dd T^2+\dd Z^2$ locally, so $g_n$ is flat. (b) The coefficients of $h_r$ are constant on each slice. The second fundamental form of the slices is $k\,a_3\otimes a_3$ with $k=q/r$, that is $\nabla_{a_3}e_0=k\,a_3$ and $\nabla_{a_i}e_0=0$ for $i=1,2$; since $[e_0,a_3]=-k\,a_3$ and $[e_0,a_i]=0$, we get $\nabla_{e_0}a_i=\nabla_{a_i}e_0+[e_0,a_i]=k\delta_{i3}a_3-k\delta_{i3}a_3=0$. For the last statement take $n_1=1+\psi'$ with a nonzero smooth function $\psi$ compactly supported in $(1,2)$ and $|\psi'|<1$.
\end{proof}
Part (b) says that even the requirement that one cubic class be parallel along all paths, including paths that cross the slices, is satisfied by every member of the family. Part (c) shows where the lapse does enter. The components $G(e_0,\cdot)$, which are the constraint equations on the slices, vanish for every lapse; the lapse appears only in the spatial components, through the function $K$, which measures the rate of change of the second fundamental form in proper time: $K=\dot k+k^2$ for $k=q/r$.

\subsection{A variation that separates the histories}
Let $I[g]=\int R_g\,\dd V_g$ on $\mathbb T^3\times[1,2]$. For a smooth function $\sigma$ on $[1,2]$ consider the volume-preserving shear
\[
 g_{n,\sigma}=-n^2\dd r^2+e^{2\sigma}\dd x^2+\dd y^2+r^2e^{-2\sigma}\dd z^2 .
\]
\begin{proposition}[Action on the sheared family]\label{prop:shear}
Let $q=1/n$ and $C=(2\pi)^3$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\displaystyle\frac{I[g_{n,\sigma}]}{2C}=\big[q\big]_1^2+\int_1^2q\,\big(r\,\sigma'^2-\sigma'\big)\,\dd r$.
\item For $\phi$ compactly supported in $(1,2)$, $\ \displaystyle\frac{\dd}{\dd t}I[g_{n,t\phi}]\Big|_{t=0}=-2C\int_1^2q\,\phi'\,\dd r=2C\int_1^2q'\phi\,\dd r$. It vanishes for all $\phi$ if and only if $n$ is constant.
\item Let $n=1$ near both ends and $\int_1^2n\,\dd r=1$, and let $\Xi(r)=\int_1^rn\,\dd r'-(r-1)$ be the lead of the elapsed proper time over the expansion. Then $\Xi$ is compactly supported in $(1,2)$ and
\[
 \frac1{2C}\frac{\dd}{\dd t}I[g_{n,t\Xi}]\Big|_{t=0}=\int_1^2\frac{(n-1)^2}n\,\dd r=\chi^2(P\,\|\,T),
\]
the Pearson divergence of the expansion measure $\dd P=\dd r$ from the duration measure $\dd T=n\,\dd r$. Moreover, for every $\phi$ as in \textup{(b)}, $\ \big(\frac1{2C}\frac{\dd}{\dd t}I[g_{n,t\phi}]\big)^2\le\chi^2(P\|T)\int_1^2q\,\phi'^2\,\dd r$, with equality for $\phi=\Xi$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) With the notation of the preceding proof, $R=2\dot\theta+\theta^2+\sum_iH_i^2$. Here $\frac{\dd}{\dd\tau}=q\frac{\dd}{\dd r}$, $(H_1,H_2,H_3)=(q\sigma',0,q(1/r-\sigma'))$, $\theta=q/r$, and the volume element per unit coordinate volume is $nr\,\dd r$. Hence
\[
 nr\,R=2r\theta'+\frac qr+qr\Big(2\sigma'^2-\frac{2\sigma'}r+\frac1{r^2}\Big)=2q'+2q\big(r\sigma'^2-\sigma'\big),
\]
and integration gives (a). (b) follows by differentiation and an integration by parts. (c) $\Xi'=n-1$ vanishes near the ends and $\Xi(2)=0$. By (b) the derivative is $-\int q(n-1)=\int(q-1)\,\dd r$, and $\int(n-1)^2/n=\int(n-2+q)=\int(q-1)$ because $\int n=1$. Since $\int\phi'=0$, (b) also gives $-\int q\phi'=\int(1-q)\phi'=\int q\,\Xi'\phi'$, and the Cauchy--Schwarz inequality with weight $q$ gives the last statement, as $\int q\,\Xi'^2=\chi^2(P\|T)$.
\end{proof}
The particles supply the record of the expansion. The derivative of the gravitational action in the direction $\Xi$ measures the discrepancy between that record and the elapsed proper time, and it vanishes exactly for the vacuum history. The record alone does not contain the discrepancy.

\subsection{Instantaneous actions cannot replace the gravitational action}
\begin{theorem}[Additive instantaneous functionals]\label{thm:instant}
Let $S$ be a functional of histories on $\mathbb T^3\times[1,2]$ of the form $S=\int_1^2\ell_r\big(h(r),\beta(r),n(r)\big)\,\dd r$, where $\ell_r$ is, for each $r$, a real function of a spatial metric, a shift vector field and a lapse function on $\mathbb T^3$. A history $(h,\beta,n)$ is called \emph{stationary} for $S$ if
\begin{equation}\label{eq:instant}
 \lim_{t\downarrow0}\frac1t\int_1^2\Big[\ell_r\big((h(r),\beta(r),n(r))+t\,\psi(r)\,\delta\big)-\ell_r\big(h(r),\beta(r),n(r)\big)\Big]\dd r=0
\end{equation}
for all triples $\delta=(\delta h,\delta\beta,\delta n)$ of smooth fields on $\mathbb T^3$ and all smooth functions $\psi$ with compact support in $(1,2)$. For the slices $h_r$ of \eqref{eq:torus}, constants $c>0$ and small $t>0$ let
\[
 \mathsf u_t(r,c;\delta)=\frac1t\Big[\ell_r\big((h_r,0,c)+t\,\delta\big)-\ell_r(h_r,0,c)\Big].
\]
Assume that for every $\delta$ and every compact interval $\mathsf j\subset(0,\infty)$ there is $t_0>0$ such that the functions $t\mapsto\ell_r((h_r,0,c)+t\delta)$ on $[0,t_0]$ have one Lipschitz constant for all $r\in[1,2]$ and $c\in\mathsf j$, that $|\mathsf u_t(r,c;\delta)-\mathsf u_t(r,c';\delta)|\le\mathsf e(|c-c'|)$ for $0<t\le t_0$, all $r$ and all $c,c'\in\mathsf j$, with a function $\mathsf e$ that tends to zero at zero, and that all these functions are measurable in $r$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If every flat history $g_c$, $c>0$ constant, is stationary for $S$, then every $g_n$ of \eqref{eq:torus} is stationary for $S$. Consequently the stationary histories of $S$ do not coincide with the vacuum solutions, even within the family \eqref{eq:torus}: either some flat history is not stationary, or the histories $g_n$ with nonconstant lapse, which are not vacuum solutions, are stationary.
\item Let $n=1$, let $B\ne0$ be smooth with compact support in $(1,2)$, $b\ne0$, $k\ne0$, and let $\alpha$ be uniformly distributed on $[0,2\pi]$. For the shears $\sigma_k(r)=bB(r)\cos(\alpha+kr)$ and $\sigma_0(r)=bB(r)\cos\alpha$ the expectations of $S$ agree, if $\mathbb E\int_1^2|\ell_r|\,\dd r<\infty$ for one of the two, whereas
\[
 \mathbb E\big[I(g_{1,\sigma_k})-I(g_{1,\sigma_0})\big]=C\,b^2k^2\int_1^2rB(r)^2\,\dd r>0 .
\]
\end{enumerate}
\end{theorem}
\noindent The functions $\ell_r$ may be nonlocal in space, and they need not be differentiable. For example, $\ell_r$ may be the minimal energy of $N$ particles on the slice for a power law of the intrinsic distance. This function is in general not differentiable at a flat metric, because the minimal configurations on a flat torus form families whose members react differently to a perturbation. The assumptions hold for it: if $h$ is replaced by $h+t\,\delta h$, all distances change by factors $1+O(t)$, and so the minimal energy is a Lipschitz function of $t$; it does not depend on the lapse. The same is true for the free energy at a positive temperature.
\begin{proof}
(a) Let every $g_c$ be stationary, and fix $\delta$. The constants $C$ depend on $\delta$ and on a compact interval that contains the values of the lapses in question. First,
\begin{equation}\label{eq:instant1}
 \lim_{t\downarrow0}\int_J\mathsf u_t(r,c;\delta)\,\dd r=0\qquad\text{for every compact interval }J\subset(1,2)\text{ and every }c>0 .
\end{equation}
Indeed let $J'\subset(1,2)$ be a slightly larger interval, and let $\psi$ be smooth with $0\le\psi\le1$, $\psi=1$ on $J$ and $\psi=0$ outside $J'$. In \eqref{eq:instant} for $g_c$ the part of $J$ is the integral in \eqref{eq:instant1}, and the part of $J'\setminus J$ is at most $C|J'\setminus J|$, by the Lipschitz condition. Let $t\to0$ and then $J'\downarrow J$.

Now let $n$ be a lapse and $\psi$ a test function. Divide the support of $\psi$ into finitely many intervals $J_i$, choose $r_i\in J_i$, and let $\psi_i=\psi(r_i)$, $c_i=n(r_i)$. On the slice $r$ the lapse of $g_n$ is the constant $n(r)$. If $\psi(r)$ is replaced by $\psi_i$ on $J_i$, the quotient in \eqref{eq:instant} for $g_n$ changes by at most $C\max_i\osc_{J_i}\psi$, by the Lipschitz condition. After this replacement it is
\[
 \sum_i|\psi_i|\int_{J_i}\mathsf u_{t|\psi_i|}\big(r,n(r);\operatorname{sgn}(\psi_i)\,\delta\big)\,\dd r ,
\]
and if $n(r)$ is replaced by $c_i$ in $\mathsf u$, it changes by at most $C\,\mathsf e(\max_i\osc_{J_i}n)$. By \eqref{eq:instant1} for $\delta$ and $-\delta$ the resulting sum tends to zero as $t\downarrow0$. So the upper limit of the modulus of the quotient is at most $C\max_i\osc_{J_i}\psi+C\,\mathsf e(\max_i\osc_{J_i}n)$, which is arbitrarily small for fine partitions. Hence $g_n$ is stationary. By \cref{thm:torus}(c) the histories $g_n$ with nonconstant lapse are not vacuum solutions.

(b) For each fixed $r$ the random variables $\sigma_k(r)$ and $\sigma_0(r)$ have the same law, so the slices of the two random histories have the same law, and $\mathbb E|\ell_r|$ and $\mathbb E\,\ell_r$ agree. Integrate over $r$, with Fubini's theorem. By \cref{prop:shear}(a), $I(g_{1,\sigma})=2C\int r\sigma'^2\,\dd r$ for compactly supported $\sigma$, and $\mathbb E[\sigma_k'^2]=\frac12b^2(B'^2+k^2B^2)$, $\mathbb E[\sigma_0'^2]=\frac12b^2B'^2$.
\end{proof}
The theorem does not exclude theories in which neighbouring slices are coupled through additional variables. It shows that a sum over slices of static particle energies, however elaborate, has the wrong stationary set.

\subsection{Moving probes with matched clocks}
\begin{proposition}\label{prop:moving}
Let $N\ge2$, $0<c_1<\dots<c_N<\frac14$, and let particles move in the histories \eqref{eq:torus} along $x_i=y_i=0$, $z_i=c_ir$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The distances are $|c_i-c_j|r^2$. Every pair energy $d^{-s}$ decreases strictly in $r$, and so does the gap $\Delta(r)=U(r)-m(r)>0$ between the energy $U$ of the configuration and the minimal energy $m$ of $N$ points on the slice.
\item For every finite set of marks $1=\rho_0<\rho_1<\dots<\rho_J=2$ there is a nonconstant lapse $n$ such that the proper time elapsed between consecutive marks is the same in $g_n$ and in $g_1$, for the observers at rest and for each of the $N$ particles. The history $g_1$ is vacuum, $g_n$ is not.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Since $c_ir\le\frac12<\pi$ there is no wrapping. Replacing $r$ by $kr$ with $k>1$ multiplies $U$ by $k^{-2s}$, while every distance of a fixed configuration grows at most by the factor $k$, so $m(kr)\ge k^{-s}m(r)$. Hence $\Delta(kr)\le k^{-2s}\Delta(r)-(k^{-s}-k^{-2s})m(r)<\Delta(r)$. The gap is positive because moving one particle in the $x$ direction increases all its distances. (b) The proper time of particle $i$ over an interval is $\int(n^2-c_i^2r^2)^{1/2}\dd r$; put $c_0=0$ for the observers at rest and $f_i(r)=(1-c_i^2r^2)^{-1/2}$, $0\le i\le N$. These functions are linearly independent on every interval: their expansions in powers of $r^2$ have coefficients proportional to $c_i^{2j}$, a Vandermonde system. Choose nonzero nonnegative bumps $\varrho$ and $\beta$ with disjoint supports inside one gap $(\rho_{l-1},\rho_l)$ and set $n=1+\eps\beta+\varrho\sum_jd_jf_j$. The derivative of the $N+1$ proper times with respect to $(d_j)$ at $\eps=0$, $d=0$ is the Gram matrix $(\int\varrho f_if_j\,\dd r)$, which is positive definite. By the implicit function theorem there are $d_j(\eps)\to0$ preserving all $N+1$ proper times over the gap. For small $\eps\ne0$ the lapse is positive, the trajectories are timelike, and $n\ne1$ on the support of $\beta$, so $n$ is not constant.
\end{proof}

\subsection{A second family: two independent conditions}
Let $\gamma$ be the unit round metric of $\Sph^2$, $z$ periodic, and
\[
 g=-n(r)^2\dd r^2+r^2\gamma+b(r)^2\dd z^2
\]
on an interval of $r$ on which $y=rb^2$ satisfies $y'<0$. Write $v=1/n$, $w=-y'>0$ and $\chi=v^2w/b^2$. The ordered spatial record determines $b$ and $w$; choosing $\chi$ is choosing the lapse.
\begin{proposition}\label{prop:KS}
For unit vectors $e_0$ and $e_z$ in the time and circle directions,
\[
 r^2\,G(e_0,e_0)=1-\chi,\qquad\frac r{v^2}\big(G(e_0,e_0)+G(e_z,e_z)\big)=\frac{w'}w-\frac{\chi'}\chi .
\]
The metric satisfies the vacuum equations if and only if $\chi\equiv1$ and $w'\equiv0$; it is then locally the Schwarzschild metric inside the horizon, $y=w(2M-r)$, $v^2=2M/r-1$.
\end{proposition}
\begin{proof}
In proper time, with $H_r=\dot r/r$ and $H_b=\dot b/b$, the Ricci tensor is diagonal with entries $-2\ddot r/r-\ddot b/b$ in time, $1/r^2+\ddot r/r+H_r^2+H_rH_b$ on the sphere and $\ddot b/b+2H_rH_b$ on the circle. Subtracting half the trace,
\[
 G(e_0,e_0)=\frac{1+\dot r^2}{r^2}+\frac{2\dot r\dot b}{rb},\qquad G(e_z,e_z)=-\frac{1+\dot r^2+2r\ddot r}{r^2}.
\]
With $\dot r=v$, $\dot b=b'v$, $2\ddot r=(v^2)'$ and $y'=b^2(1+2rb'/b)$ we get $r^2G(e_0,e_0)=1+v^2y'/b^2=1-\chi$, and $\frac r{v^2}(G(e_0,e_0)+G(e_z,e_z))=2b'/b-(v^2)'/v^2=w'/w-\chi'/\chi$. If $G=0$, then $\chi=1$ and $w'=0$. Conversely let $\chi=1$ and $w$ be constant. Then $y=w(2M-r)$ for a constant $M$, $v^2=b^2/w=2M/r-1=:f$, and with $t=\sqrt w\,z$ the metric is $-f^{-1}\dd r^2+f\,\dd t^2+r^2\gamma$, the Schwarzschild metric in the region $r<2M$.
\end{proof}
The two conditions are independent. For the record $y=w(2M-r)$ every choice of $\chi$ leaves the spatial data unchanged while $G(e_0,e_0)=(1-\chi)/r^2$ takes any prescribed values below $1/r^2$; and for a record with $w'\ne0$ no lapse gives a vacuum solution. The second condition can be expressed without clocks. On a segment of the record put $P(r)=(r-r_0)/(r_1-r_0)$ and $Q(r)=(y_0-y(r))/(y_0-y_1)$, the fractions of the total change of $r$ and of $y$ completed at $r$, with densities $p=P'$ and $q_*=Q'$. Then $w'\equiv0$ if and only if $P\equiv Q$, and the mismatch is measured by the identity
\begin{equation}\label{eq:hellinger}
 1-\frac{1}{\sqrt{(r_1-r_0)(y_0-y_1)}}\int_{r_0}^{r_1}\sqrt{w}\,\dd r=\frac12\int_{r_0}^{r_1}\big(\sqrt p-\sqrt{q_*}\big)^2\,\dd r,
\end{equation}
which follows by expanding the square, since $\int p=\int q_*=1$ and $\sqrt{pq_*}=\sqrt{w/((r_1-r_0)(y_0-y_1))}$. The right-hand side is the squared Hellinger distance of the two measures of change; it is invariant under relabelling of the slices.
\begin{remark}
In the note \emph{Compatibility of Change} the two observables are introduced as $X=V/\FF_3$ and $Y=\FF_3^3/V$ for the spatial metric $r^2\gamma+b^2\dd z^2$, where $V$ is the volume, using a product formula $\FF_3=C\ell rb$ for the geometric cost of $\Sph^2\times\Sph^1$ taken from an earlier note that was not available for this edition. With that formula $X$ and $Y$ are constant multiples of $r$ and $y$. The formula was not verified here; the statements above are formulated directly in terms of $r$ and $y$ and do not depend on it.
\end{remark}

\section{What stationarity would require}\label{sec:strain}
By \cref{cor:readings}(b) the scalar curvature is a combination of five responses, so on a relatively compact domain $\Omega$
\[
 I[g]=\int_\Omega R_g\,\dd V_g=\int_\Omega\Big(8\,\varkappa_p(e_0)-\sum_\epsilon\varkappa_p(u_\epsilon)\Big)\dd V_g(p),
\]
the Einstein--Hilbert action, written in terms of probe readings in a supplied metric. For a compactly supported symmetric tensor field $k$,
\begin{equation}\label{eq:EHvar}
 \frac{\dd}{\dd t}I[g+tk]\Big|_{t=0}=-\int_\Omega G^{ab}k_{ab}\,\dd V_g,
\end{equation}
because $\delta(\dd V_g)=\frac12g^{ab}k_{ab}\,\dd V_g$ and $\delta R_g=-\Ric^{ab}k_{ab}$ plus a divergence \cite[App.~E]{Wald}. Stationarity under all such $k$ is the vacuum Einstein equation. The next theorem identifies a minimal set of tests of spatial type.

For orthonormal vectors $a,b$ in the rest space $u^\perp$ of an observer $u$ let $S_D$ and $S_M$ be the trace-free symmetric endomorphisms with
\[
 S_Da=a,\quad S_Db=-b,\qquad S_Ma=b,\quad S_Mb=a,
\]
and zero on the orthogonal complement of $\spn(a,b)$. For a compactly supported function $\phi$ the \emph{strain} $g_t(X,Y)=g(e^{t\phi S}X,e^{t\phi S}Y)$ preserves the volume element, and by \eqref{eq:EHvar}, with $k=2\phi\,g(S\cdot,\cdot)$,
\begin{equation}\label{eq:strains}
 \delta I_D=-2\int\phi\,\big(G(a,a)-G(b,b)\big)\dd V_g,\qquad\delta I_M=-4\int\phi\,G(a,b)\,\dd V_g .
\end{equation}
\begin{theorem}[Nine strain tests]\label{thm:nine}
Let $(e_0,e_1,e_2,e_3)$ be a local orthonormal frame, $0<v<1$, $\gamma=(1-v^2)^{-1/2}$, and $u_\pm=\gamma(e_0\pm ve_1)$, $a_\pm=\gamma(e_1\pm ve_0)$, so that $(a_\pm,e_2,e_3)$ is an orthonormal basis of $u_\pm^\perp$. Consider the following nine strains, each with an arbitrary amplitude $\phi$ supported in the domain of the frame:
\begin{center}
\begin{tabular}{@{}ll@{}}
in the rest space of $e_0$: & $S_D$ on $(e_1,e_2)$, $(e_1,e_3)$;\quad $S_M$ on $(e_1,e_2)$, $(e_1,e_3)$, $(e_2,e_3)$;\\
in the rest space of $u_+$: & $S_M$ on $(a_+,e_2)$, $(a_+,e_3)$;\quad $S_D$ on $(a_+,e_2)$;\\
in the rest space of $u_-$: & $S_D$ on $(a_-,e_2)$.
\end{tabular}
\end{center}
On a connected spacetime covered by such frames, $I$ is stationary under all these strains if and only if $G+\Lambda g=0$ for a constant $\Lambda$. Nine conditions and three rest spaces are the least numbers in the following pointwise sense: no eight linear conditions on a symmetric tensor $G_p$ force it to be a multiple of $g_p$, and neither do the conditions obtained from all strains supported in the rest spaces of two observers.
\end{theorem}
\begin{proof}
By \eqref{eq:strains} stationarity for all $\phi$ means the pointwise vanishing of the corresponding expression. The five tests in the first frame give $G_{ij}=\mathsf p\,\delta_{ij}$ for $1\le i,j\le3$ with a function $\mathsf p$. Then $G(a_+,e_j)=\gamma(G_{1j}+vG_{0j})=\gamma vG_{0j}$ for $j=2,3$, so the two mixed tests in the second frame give $G_{02}=G_{03}=0$. Further
\[
 G(a_\pm,a_\pm)-G(e_2,e_2)=\gamma^2\big(\mathsf p\pm2vG_{01}+v^2G_{00}\big)-\mathsf p=\gamma^2\big(v^2(G_{00}+\mathsf p)\pm2vG_{01}\big),
\]
so the two remaining tests give $G_{01}=0$ and $G_{00}=-\mathsf p$. Thus $G=\mathsf p\,g$; the contracted Bianchi identity gives $\dd\mathsf p=0$, and $\Lambda=-\mathsf p$. Conversely $G=-\Lambda g$ is annihilated by every trace-free strain. For the last assertion, symmetric tensors at a point form a space of dimension ten and the multiples of $g$ a line, so nine independent linear conditions are needed to single out the line. For two observers $u,u'$ the tensor $u^\flat\otimes u'^\flat+u'^\flat\otimes u^\flat$, with $u^\flat=g(u,\cdot)$, is not a multiple of $g$, because its rank is at most two, and it vanishes on both rest spaces; the conditions from all strains in these two rest spaces are satisfied by it.
\end{proof}
One further variation fixes the constant: for the conformal variation $g_t=e^{2t\phi}g$, \eqref{eq:EHvar} gives $\delta I=-2\int\phi\,\tr_gG\,\dd V_g=-8\,\mathsf p\int\phi\,\dd V_g$, so that stationarity with $\int\phi\,\dd V_g\ne0$ forces $\Lambda=0$.
\begin{remark}[Stationarity is not minimality]
The action has a saddle at flat space. For $g=e^{2\sigma}\eta$ with the Minkowski metric $\eta$ and $\sigma$ compactly supported, $R_g=-6e^{-2\sigma}(\Box\sigma+\eta^{ab}\partial_a\sigma\partial_b\sigma)$, and an integration by parts gives
\[
 I[e^{2\sigma}\eta]=6\int e^{2\sigma}\big(|\nabla_x\sigma|^2-|\partial_t\sigma|^2\big)\,\dd^4x ,
\]
which takes both signs arbitrarily close to $\sigma=0$. A principle of minimisation, with either sign, cannot produce the vacuum equations from this functional.
\end{remark}
\paragraph{Summary of Part V}
The six-point probe has two geometric outputs: in the limit of a small radius its minimisers are triads of axes, the orientation variable of Part~I, and its energy gives a scalar response, which in the geodesic rest sheet of an observer $u$ in a supplied spacetime is the component $G(u,u)$ of the Einstein tensor. Agreement of the response among observers, or stationarity of the integrated response under nine strains, is equivalent to the vacuum Einstein equations with a cosmological constant. Neither condition follows from the equilibrium of particles on spatial slices: the families of \cref{thm:torus} and \cref{prop:KS} share all spatial particle data and differ in the field equations. What is missing is identified exactly in \cref{prop:shear}: the calibration of the record of spatial change against proper time.

\clearpage
\part{The particle argument in three dimensions}\label{part:p3}
\Cref{part:particles} reduced Theorem~B to the inputs \textup{(P2)}, \textup{(P3)} and \textup{(P3$'$)}. This part proves \textup{(P3)} and \textup{(P3$'$)}. It writes out the argument of the Unified edition \cite{OKU}, together with the results of that edition which were left aside in Parts~I--V, in the notation of this manuscript; where the source is condensed the missing steps are supplied, and where they could not be supplied along the lines of the source another proof is given. One group of statements is quoted from the literature and not proved: the six statements \textup{(K1)--(K6)} of \cref{sec:p3-hales}. The convex geometry on which the argument for \textup{(P3$'$)} ends is contained in \cref{sec:zeroset} to \cref{sec:p3-straight}.

\section{Conventions, the joint statement and the net bounds}\label{sec:p3-conv}
\subsection{How the statements are marked}\label{sec:p3-status}
In this part and in the next the headings of the statements carry a mark.
\begin{description}[leftmargin=3.2em,labelwidth=2.6em,labelsep=.6em,font=\normalfont]
\item[\stR] The statement is proved in this manuscript. The proof uses only textbook results, published results that are cited at the point of use, and other statements with this mark.
\item[\stR, \textup{given \dots}] The same, but the proof rests on one of the hypotheses \textup{(K1)--(K6)}, \textup{(GM)}, or on a statement that rests on them. The words \emph{given \cref{thm:p3-W}} mean: given \textup{(K1)--(K6)}, which enter through that theorem alone.
\end{description}
The mark refers to the relation with the source: the letter stands for \emph{re-proved}. It was assigned after the proof had been written out and checked line by line; the further checks are described in \cref{sec:audit}. Notes headed \emph{Checked} record what was verified beyond this, for instance by computation, and where the proof differs from that of the source.

\subsection{Units}\label{sec:p3-units}
Throughout this part $d=3$, $s>3$, and $D_3$, $L_3=2^{-1/3}D_3$, $Z_{3,s}$, $p_{3,s}=sZ_{3,s}/3$ are as in \cref{sec:intro-def,lem:lattices,lem:pressure}. A space of volume $A$ carries $N$ sites; the \emph{spacing} is $h=(A/N)^{1/3}$. The packing arguments use a second unit, in which nearest neighbours of the reference lattice are at distance one. Put
\[
 v=\frac1{\sqrt2},\qquad b=h\,v^{-1/3},\qquad L=2^{-1/2}D_3=v^{1/3}L_3 .
\]
The lattice $L$ has shortest vectors of length $1$, twelve of them, and covolume $v$; $b$ is the \emph{contact length}. Lengths divided by $b$ are said to be in \emph{contact units}. Write
\begin{equation}\label{eq:p3-halfrow}
 W(t)=t^{-s},\qquad e_s=\frac12\sum_{y\in L\setminus\{0\}}W(|y|),\qquad P_s=\frac{s\,e_s}{3v},
\end{equation}
so that $Z_{3,s}=\sum_{y\in L\setminus\{0\}}(v^{-1/3}|y|)^{-s}=2v^{s/3}e_s$. For a finite set $X=\{x_i\}$ in a metric measure space let $\ell_{ij}=\dist(x_i,x_j)/b$, let $u_i$ be the volume of the Voronoi cell of $x_i$ divided by $b^3$ (ties are broken by a fixed measurable order), and $V_i=u_i/v$ the same volume divided by $h^3$. The \emph{excess row} of the site $i$ is
\begin{equation}\label{eq:p3-row}
 r_i=\frac12\sum_{j\ne i}W(\ell_{ij})-e_s+P_s\,(u_i-v),\qquad
 w_i=2v^{s/3}r_i=\sum_{j\ne i}\Big(\frac{\dist(x_i,x_j)}h\Big)^{-s}-Z_{3,s}+p_{3,s}\,(V_i-1).
\end{equation}
The second expression follows from $2v^{s/3}P_s(u_i-v)=\frac{sZ_{3,s}}3(V_i-1)$. If the cells are those of all $N$ sites of a space of volume $A=Nh^3$, then $\sum_iV_i=N$ and
\begin{equation}\label{eq:p3-sumrows}
 \sum_iw_i=h^sE_s(X)-NZ_{3,s},\qquad D_{3,s,N}=h^2\min_X\sum_iw_i .
\end{equation}
For a subfamily of the sites, or for the cells of a subdomain, there is no such identity, and the pressure term must be kept. This is why it appears in \eqref{eq:p3-row}.

\paragraph{Dictionary} The source writes $a$ for the spacing $h$, $h_i$ for the excess row $r_i$, $e$ and $P$ for $e_s$ and $P_s$, $m_N$ for $h^s\cM_{3,s}$, $\sigma_s$ for the tension $\tau_{3,s}$, $G$ for $G_3$ and $\mathcal T$ for the tensor $T_3$ of \cref{sec:classes}. Its relaxed quantity $\mathcal R_s(K)$ is $\cR_s(K)$ of \eqref{eq:relax}.

\subsection{The joint statement of the source}\label{sec:p3-joint-statement}
The source combines its assertions for $d=3$ in one theorem \cite[Thm.~1.1]{OKU}. In the present notation it reads as follows.
\begin{quote}
\emph{There is $s_0<\infty$ such that for every $s\ge s_0$:}
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{on every smooth compact connected oriented Riemannian three-manifold $M$ without boundary, with the geodesic distance or with the chords of a fixed smooth isometric embedding, a relaxed two-lattice plate problem defines a continuous tension $\tau_{3,s}$ with $c_s\omega(\theta)\le\tau_{3,s}\le C_s\omega(\theta)$, and $\lim_ND_{3,s,N}(M)=\min_{U\in\cA_3(M)}\int_{J_U}\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2$;}
\item \emph{for convex bodies $K\subset\R^4$ of three-area $A$ and volume at least $v_0$, with chords, $\cR_s(K)\ge0$, with equality precisely when $K$ is a convex polytope whose regular part has the common frame property, and every such polytope admits recovering trials at all sufficiently large counts.}
\end{enumerate}
\end{quote}
Part~(i) is the input \textup{(P3)}. Part~(ii) follows from \textup{(P3$'$)}, from the recovery of \cref{thm:facet3} and from \textup{(P3)}, as shown in the proof of Theorem~B (\cref{sec:thmB}); conversely \textup{(P3$'$)} is the form in which part~(ii) is applied to minimisers on converging shells. The source derives (i) from its Theorems~3.1, 4.1 and 5.1 and (ii) from its Theorem~3.1, Proposition~3.3, Theorem~6.1 and Proposition~6.2. These are written out in \cref{sec:p3-conv} to \cref{sec:p3-leading} and in the sections that follow.

\subsection{Uniform geometry of the admissible spaces}
The particle estimates need two facts about the space that carries the sites: balls have volume comparable to the cube of their radius, and in the embedded cases the two distances are comparable. Both hold with constants that are uniform on the class $\cK_{A,v_0}$.
\begin{lemma}[Uniform geometry \stR]\label{lem:p3-geometry}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $M$ be a compact connected Riemannian three-manifold, $\Phi\colon M\to\R^m$ a smooth isometric embedding and $d$ the geodesic distance. There are constants $0<c_1\le C_1$ and $C_\Phi\ge1$ with $c_1r^3\le\Vol B_r(x)\le C_1r^3$ for $x\in M$, $0<r\le\diam M$, and $|\Phi(x)-\Phi(y)|\le d(x,y)\le C_\Phi|\Phi(x)-\Phi(y)|$.
\item Let $K\in\cK_{A,v_0}$ be a convex body in $\R^4$. Then $K$ contains a ball $B(o,r_{\rm in})$ with $r_{\rm in}=v_0/A$ and has diameter at most $D_0=3A^3/(4\pi v_0^2)$. With $L_1=3D_0^2/r_{\rm in}$, for all $x,y\in\partial K$ and $0<r\le D_0$,
\[
 c_1r^3\le\HH^3\big(\partial K\cap B(x,r)\big)\le2\pi^2r^3,\qquad |x-y|\le d_{\partial K}(x,y)\le\frac{\pi L_1}{2r_{\rm in}}\,|x-y|,
\]
where $d_{\partial K}$ is the intrinsic distance of $\partial K$ and $c_1=\frac{16}{3\pi}(r_{\rm in}/L_1)^3$. The radial projection $\varpi(x)=(x-o)/|x-o|$ is a bijection of $\partial K$ onto the unit sphere about $o$, it is $(1/r_{\rm in})$-Lipschitz, and its inverse is $L_1$-Lipschitz for the spherical distance.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In a normal coordinate ball of fixed small radius the metric is comparable to the Euclidean one, which gives both volume bounds for small $r$; for the remaining radii the volume lies between a positive constant and $\Vol M$. The first inequality for $\Phi$ holds because $\Phi$ preserves the length of curves. For the second, $d(x,y)/|\Phi(x)-\Phi(y)|$ is continuous on the complement of the diagonal in $M\times M$ and tends to $1$ at the diagonal, since $\Phi$ is an immersion; by compactness it is bounded.

(b) \emph{Inradius and diameter.} For $t\ge0$ let $K_{-t}$ be the set of points of $K$ at distance at least $t$ from the complement. It is convex, and it is empty for $t$ larger than the inradius $r(K)$. The distance from the complement is $1$-Lipschitz with gradient of norm one almost everywhere in $K$, and its level sets are the boundaries $\partial K_{-t}$. By the coarea formula and the monotonicity of the surface area of convex bodies under inclusion \cite[Sect.~4.2]{Sch},
\[
 |K|=\int_0^{r(K)}\HH^3(\partial K_{-t})\,\dd t\le r(K)\,\HH^3(\partial K).
\]
Hence $r(K)\ge v_0/A$. The diameter bound is \cref{lem:diameter}.

\emph{Radial projection.} Let $B(o,r_{\rm in})\subset K$. For $x\in\partial K$ we have $r_{\rm in}\le|x-o|\le D_0$. The map $y\mapsto y/|y|$ is $(1/r)$-Lipschitz on $\{|y|\ge r\}$, so $\varpi$ is $(1/r_{\rm in})$-Lipschitz. It is a bijection onto the sphere because every ray from the interior point $o$ meets $\partial K$ exactly once. Let $\varrho=\varpi^{-1}$, $\varrho(u)=o+\rho(u)u$. Let $u,u'$ be unit vectors at angle $\theta\le\frac\pi3$, with $\rho=\rho(u)\ge\rho'=\rho(u')$, and let $\alpha\in(0,\frac\pi6]$ be given by $\sin\alpha=r_{\rm in}/(2\rho)$. The convex hull of $B(o,r_{\rm in}/2)$ and $x=\varrho(u)$ lies in $K$; it contains the cone with apex $x$ and half-angle $\alpha$ about the segment $[x,o]$, cut off by the ball. As $\alpha+\theta\le\frac\pi2$, the ray from $o$ in the direction $u'$ stays in this hull up to the distance $t$ at which it leaves the cone, and the law of sines in the triangle with vertices $o$, $x$ and the exit point gives $t=\rho\sin\alpha/\sin(\alpha+\theta)$. Hence $\rho'\ge t$ and
\[
 0\le\rho-\rho'\le\rho\,\frac{\sin(\alpha+\theta)-\sin\alpha}{\sin(\alpha+\theta)}\le\frac{\rho\,\theta}{\sin\alpha}=\frac{2\rho^2\theta}{r_{\rm in}}\le\frac{2D_0^2}{r_{\rm in}}\,\theta .
\]
So $\rho$ is Lipschitz with constant $2D_0^2/r_{\rm in}$ for the spherical distance, first for $\theta\le\frac\pi3$ and then in general by subdividing a great arc. Therefore $|\varrho(u)-\varrho(u')|\le|\rho-\rho'|+\rho'|u-u'|\le(2D_0^2/r_{\rm in}+D_0)\theta\le L_1\theta$, because $D_0\ge2r_{\rm in}$.

\emph{Volume of balls.} The set $\partial K\cap B(x,r)$ is contained in the boundary of the convex body $K\cap\overline B(x,r)\subset\overline B(x,r)$, whose area is at most that of the sphere, $2\pi^2r^3$. For the lower bound, $\partial K\cap B(x,r)$ contains the image under $\varrho$ of the open spherical cap of angular radius $\theta=r/L_1\le\frac\pi2$ about $\varpi(x)$. As $\varpi$ is $(1/r_{\rm in})$-Lipschitz, the area of this image is at least $r_{\rm in}^3$ times the area of the cap, which is $4\pi\int_0^\theta\sin^2t\,\dd t\ge\frac{16}{3\pi}\theta^3$.

\emph{Distances.} The image under $\varrho$ of the shorter great arc from $\varpi(x)$ to $\varpi(y)$ is a curve in $\partial K$ of length at most $L_1$ times the angle, and the angle is at most $\frac\pi2|\varpi(x)-\varpi(y)|\le\frac\pi{2r_{\rm in}}|x-y|$.
\end{proof}
In the situation of (b) the constants depend only on $A$ and $v_0$. A \emph{space of the admissible kind} is, in this part, one of the following, with the measure $\mu$ given by the Riemannian volume or by $\HH^3$: a manifold $M$ as in (a) with the geodesic distance or with chords; the boundary of a body $K\in\cK_{A,v_0}$ with chords or with the intrinsic distance. In all cases balls of radius $0<r\le\diam$ satisfy
\begin{equation}\label{eq:p3-ahlfors}
 c_1r^3\le\mu(B(x,r))\le C_1r^3 ,
\end{equation}
with constants that are uniform on $\cK_{A,v_0}$ in the second case; for $r$ larger than the diameter the upper bound persists trivially.
\begin{lemma}[The measure is the Hausdorff measure of the distance \stR]\label{lem:p3-hausdorff}
In a space of the admissible kind, with distance $d$ and measure $\mu$, let $\mathsf G$ be a Borel set and $\psi\colon\mathsf G\to\R^3$ a map with $\mathsf a\,d(x,y)\le|\psi(x)-\psi(y)|\le\mathsf A\,d(x,y)$ for all $x,y\in\mathsf G$, where $0<\mathsf a\le\mathsf A$. Then
\[
 \mathsf a^3\mu(\mathsf G)\le\LL^3(\psi(\mathsf G))\le\mathsf A^3\mu(\mathsf G).
\]
\end{lemma}
\begin{proof}
Let $\HH^3_d$ be the three-dimensional Hausdorff measure of the metric space, with the normalisation for which it is the Lebesgue measure in $\R^3$. A map between metric spaces with Lipschitz constant $\mathsf A$ multiplies $\HH^3$ by at most $\mathsf A^3$; applied to $\psi$ and to $\psi^{-1}$ this gives the two inequalities with $\HH^3_d$ in place of $\mu$. So it suffices to show $\mu=\HH^3_d$ in the four cases. For the geodesic distance of a Riemannian manifold, $\HH^3_d$ is the Riemannian volume: in a chart in which the metric lies between $(1-\eps)^2$ and $(1+\eps)^2$ times a Euclidean one, the geodesic distance lies between $(1-\eps)$ and $(1+\eps)$ times the Euclidean distance on small balls, and so do the cube roots of both measures. For the chord distance of an embedded manifold or of $\partial K$, the space is isometric to a subset of a Euclidean space, and $\HH^3_d$ is the measure $\HH^3$ of that space restricted to it; for an embedded manifold this is the Riemannian volume by the area formula. Let finally $d=d_{\partial K}$ be the intrinsic distance of the boundary of a convex body. Since $|x-y|\le d(x,y)$, $\HH^3_d\ge\HH^3\res\partial K$. Conversely, $d\le C|x-y|$ by \cref{lem:p3-geometry}(b), so the set $\mathsf N$ of the boundary points with more than one unit normal, which is $\HH^3$-null \cite[Sect.~2.2]{Sch}, is $\HH^3_d$-null. Let $x\notin\mathsf N$ and $\eps>0$. By \cref{lem:normals} there is $r_1>0$ such that all unit normals at the points of $\partial K\cap B(x,r_1)$ are within $\eps$ of the normal $n_x$. The tangent cone of $K$ at $x$ is a half-space, so $-n_x$ points into the interior of $K$, and near $x$ the boundary is the graph, in the direction $n_x$, of a concave function $g$ over a neighbourhood of the projection of $x$ in the hyperplane $n_x^\perp$. A supergradient $q$ of $g$ at a point where $n$ is a unit normal has $|q|\le|n-n_x|(1-|n-n_x|^2)^{-1/2}$. Hence, for $r>0$ small enough, $\partial K\cap B(x,r)$ lies in the graph of $g$ over a ball of $n_x^\perp$ on which the supergradients of $g$ have norm at most $2\eps$, and the lift to the graph of the segment between the projections of two of its points $y,y'$ is a curve in $\partial K$ of length at most $(1+4\eps^2)^{1/2}|y-y'|$. So $d\le(1+4\eps^2)^{1/2}|\cdot|$ on $\partial K\cap B(x,r)$, and $\HH^3_d\le(1+4\eps^2)^{3/2}\HH^3$ on the Borel subsets of this set. Countably many such sets cover $\partial K\setminus\mathsf N$, and $\eps$ is arbitrary.
\end{proof}

\subsection{Volume and counting conditions}\label{sec:p3-counting}
The weighted comparison of \cref{sec:p3-W} uses the volume bounds \eqref{eq:p3-ahlfors} in two ways only: as an upper bound for the measure of balls of a fixed radius, and as a bound for the number of points of a separated set in a ball. Its threshold depends on the constants in these two bounds. They can be chosen once for all the spaces of this part, and this is what makes the threshold independent of the space. Let $(\mathsf M,d,\mu)$ be a metric space with a Borel measure, let $\mathsf U_\circ,\mathsf K_\circ\ge1$ and $0<\mathsf R_\circ\le\infty$. Consider the conditions
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item $\mu(B(x,2))\le8\,\mathsf U_\circ$ for every $x\in\mathsf M$;
\item for $0<c\le t$, every $c$-separated set that is contained in a ball of radius $t$ has at most $\mathsf K_\circ\max\{1,(t/\mathsf R_\circ)^{1/2}\}\,(t/c)^3$ points.
\end{enumerate}
A set is \emph{$c$-separated} if its distinct points are at distance at least $c$; the balls in the two conditions are closed; and for $\mathsf R_\circ=\infty$ the maximum is $1$. Condition \textup{(G2)} lets the counting constant grow beyond the radius $\mathsf R_\circ$. This is needed on a manifold, where the count is that of Euclidean space only at small scales. From now on
\begin{equation}\label{eq:p3-UK}
 \mathsf U_\circ=2\pi^2,\qquad\mathsf K_\circ=6144\,\pi .
\end{equation}
For $\lambda>0$ the \emph{rescaled space} is $(\mathsf M,d/\lambda,\mu/\lambda^3)$; for $\lambda=b$ it is the space in contact units. A \emph{flat torus} is a quotient $\R^3/\Lambda$ by a lattice $\Lambda=\mathsf B\Z^3$, $\mathsf B$ an invertible matrix, with the quotient distance and the Lebesgue measure.
\begin{lemma}[Volume and counting \stR]\label{lem:p3-counting}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\R^3$ and every flat torus satisfy \textup{(G1)} and \textup{(G2)} with $\mathsf R_\circ=\infty$.
\item Let $K\subset\R^4$ be a convex body with interior points, with the chord distance or with the intrinsic distance of $\partial K$, and $\mu=\HH^3$. Then $\partial K$ and all its rescaled spaces satisfy \textup{(G1)} and \textup{(G2)} with $\mathsf R_\circ=\infty$.
\item Let $M$ and $\Phi$ be as in \cref{lem:p3-geometry}\textup{(a)}, with the geodesic distance or with chords. There are $r_M>0$ and $\mathsf K_M\ge\mathsf K_\circ$ such that for $0<\lambda\le r_M/2$ the rescaled space satisfies \textup{(G1)}, and \textup{(G2)} with
\[
 \mathsf R_\circ=\frac{r_M}\lambda\Big(\frac{\mathsf K_\circ}{\mathsf K_M}\Big)^2 .
\]
\end{enumerate}
The constants \eqref{eq:p3-UK} are the same in all three cases.
\end{lemma}
\begin{proof}
(a) Let $S$ be a $c$-separated set in a ball $B(x,t)\subset\R^3$, $c\le t$. The open balls of radius $c/2$ about its points are disjoint and lie in the open ball of radius $t+c/2$ about $x$, so $\#S\le(1+2t/c)^3\le27\,(t/c)^3$; and $|B(x,2)|=\frac{32\pi}3\le8\,\mathsf U_\circ$. Let $\mathsf T=\R^3/\Lambda$ be a flat torus with the projection $\mathsf q$, and $\mathsf F=\{w:|w|\le|w-z|\text{ for all }z\in\Lambda\}$ the Dirichlet cell of the lattice. It is a convex polytope which contains the origin, its translates by $\Lambda$ cover $\R^3$, and their interiors are disjoint. The distance of $\mathsf T$ is $d(\mathsf q(p),\mathsf q(p'))=\min_{z\in\Lambda}|p-p'-z|$, which is $|w|$ if $p'=p+w$ with $w\in\mathsf F$. Hence the ball of radius $t$ about $\mathsf q(p)$, closed or open, is the image under $\mathsf q$ of the corresponding part of $p+(\mathsf F\cap B(0,t))$, and as $\mathsf q$ is injective on the interior of $p+\mathsf F$ and preserves the measure, all closed and all open balls of radius $t$ have the measure
\[
 \mathsf v(t)=|\mathsf F\cap B(0,t)|\le\frac{4\pi}3\,t^3,\qquad\mathsf v(t')\le\Big(\frac{t'}t\Big)^3\mathsf v(t)\quad\text{for }t'\ge t>0 .
\]
The second inequality holds because $\mathsf F\cap B(0,t')\subset\frac{t'}t\,(\mathsf F\cap B(0,t))$, the set $\mathsf F$ being convex with $0\in\mathsf F$. This gives \textup{(G1)}. Let $S$ be $c$-separated in a ball of radius $t\ge c$ of $\mathsf T$. The open balls of radius $c/2$ about the points of $S$ are disjoint, each has the measure $\mathsf v(c/2)$, and they lie in a ball of radius $t+c/2$, of measure at most $(1+2t/c)^3\,\mathsf v(c/2)$. Hence $\#S\le(1+2t/c)^3\le27\,(t/c)^3$ as before.

(b) A rescaled space of $\partial K$ is isometric to the boundary of the convex body $\lambda^{-1}K$ with the distance of the same kind; so it suffices to treat $\partial K$. The intrinsic distance $d_{\partial K}(y,y')$ is the infimum of the lengths of the curves in $\partial K$ from $y$ to $y'$. It is finite by \cref{lem:p3-geometry}(b), applied with $A=\HH^3(\partial K)$ and $v_0=|K|$, and $d_{\partial K}(y,y')\ge|y-y'|$. For every convex body $K'\subset\R^4$ with interior points, every $x\in\R^4$ and every $r>0$,
\begin{equation}\label{eq:p3-capbound}
 \HH^3\big(\partial K'\cap\overline B(x,r)\big)\le2\pi^2r^3 .
\end{equation}
Indeed, the set on the left lies in the boundary of the convex set $K'\cap\overline B(x,r)$. If this set has interior points, its surface area is at most that of the ball which contains it \cite[Sect.~4.2]{Sch}. If not, it lies in a hyperplane, and the left-hand side is at most the volume $\frac{4\pi}3r^3$ of a three-dimensional ball. A ball of radius $2$ about $x\in\partial K$, for either distance, lies in $\partial K\cap\overline B(x,2)$; so \eqref{eq:p3-capbound} gives \textup{(G1)}.

For \textup{(G2)} let $S\subset\partial K$ be $c$-separated for one of the two distances and contained in a ball of radius $t\ge c$ about a point $x\in\partial K$. In both cases
\[
 d_{\partial K}(y,y')\ge c\quad\text{for distinct }y,y'\in S,\qquad|y-x|\le t\quad\text{for }y\in S .
\]
Let $r=c/2$ and $K_r=\{z:\dist(z,K)\le r\}$, a convex body, and let $\mathsf p$ be the nearest-point map of $\R^4$ onto $K$. It is $1$-Lipschitz \cite[Sect.~1.2]{Sch}, and it maps $\partial K_r=\{z:\dist(z,K)=r\}$ into $\partial K$; so the image under $\mathsf p$ of a curve in $\partial K_r$ is a curve in $\partial K$ which is not longer. For $y\in S$ choose a unit outer normal $n_y$ of $K$ at $y$ and put $y^+=y+rn_y$. Then $\mathsf p(y^+)=y$, $y^+\in\partial K_r$, the ball $\overline B(y,r)$ lies in $K_r$, and $K_r$ lies in the half-space $\{z:(z-y^+)\cdot n_y\le0\}$, because $K$ lies in $\{z:(z-y)\cdot n_y\le0\}$.

\emph{A graph near $y^+$.} Choose coordinates $z=(z',z_4)\in\R^3\times\R$ with $y^+=0$ and $n_y=e_4$. For $|z'|<r$ let $g(z')=\max\{z_4:(z',z_4)\in K_r\}$; the maximum is over a nonempty compact set, because the ball $\overline B(-re_4,r)$ lies in $K_r$. Then $(z',g(z'))\in\partial K_r$, the function $g$ is concave because $K_r$ is convex, and
\[
 -\big(r-\sqrt{r^2-|z'|^2}\,\big)\le g(z')\le0 .
\]
We claim that $g$ is $1$-Lipschitz on $\{|z'|\le r/4\}$. Let $z'\ne w'$ be two points of this ball, $\mathsf e=(z'-w')/|z'-w'|$ and $p'=z'+\frac r4\mathsf e$; then $|p'|\le r/2$, and $z'$ lies between $w'$ and $p'$. The difference quotients of a concave function along a line decrease, so
\[
 \frac{g(z')-g(w')}{|z'-w'|}\ \ge\ \frac{g(p')-g(z')}{r/4}\ \ge\ -\frac4r\Big(r-\sqrt{r^2-r^2/4}\,\Big)\ \ge\ -1 ,
\]
and the same holds with $z'$ and $w'$ exchanged. Let $\Gamma_y$ be the graph of $g$ over the open ball $\{|z'|<r/4\}$. It is a subset of $\partial K_r$ with $\HH^3(\Gamma_y)\ge\frac{4\pi}3(r/4)^3$, since the projection to the first three coordinates does not increase $\HH^3$. Each point $(z',g(z'))$ of $\Gamma_y$ is joined to $y^+$ by the curve $\tau\mapsto(\tau z',g(\tau z'))$, $0\le\tau\le1$, which lies in $\partial K_r$ and has length at most $\sqrt2\,|z'|<c/4$.

\emph{Counting.} The sets $\Gamma_y$, $y\in S$, are pairwise disjoint: a common point of $\Gamma_y$ and $\Gamma_{y'}$ would give a curve in $\partial K_r$ from $y^+$ to $y'^+$ of length less than $c/2$, and its image under $\mathsf p$ would be a curve in $\partial K$ from $y$ to $y'$ of length less than $c/2$. They lie in $\overline B(x,t+c)$, because $|z-x|\le|z-y^+|+r+|y-x|$ for $z\in\Gamma_y$. By \eqref{eq:p3-capbound} for the body $K_r$,
\[
 \#S\cdot\frac{4\pi}3\Big(\frac c8\Big)^3\le2\pi^2(t+c)^3,\qquad\text{that is,}\qquad\#S\le768\,\pi\,\Big(1+\frac tc\Big)^3\le6144\,\pi\,\Big(\frac tc\Big)^3 .
\]

(c) Let $d$ be one of the two distances, $c_1$, $C_1$ the constants of \eqref{eq:p3-ahlfors} for it, $C_\Phi$ as in \cref{lem:p3-geometry}(a), and $d_g$ the geodesic distance; thus $d\le d_g$. Choose $r_1>0$ such that for every $x\in M$ the exponential map $\exp_x$ is $\frac{11}{10}$-Lipschitz on the ball $B(0,4r_1)$ of the tangent space at $x$, as a map into $(M,d_g)$. This is possible by compactness, because the differential of $\exp_x$ at the origin is the identity. As $M$ is complete, $\exp_x$ maps $B(0,\varrho)$ onto the ball $B_{d_g}(x,\varrho)$ for every $\varrho$. Choose $r'>0$ such that $d_g(x,y)\le\frac{11}{10}|\Phi(x)-\Phi(y)|$ whenever $d_g(x,y)\le r'$; this is possible because the quotient tends to $1$ at the diagonal. Put $r_M=\min\{r_1,r'/C_\Phi\}$. If $|\Phi(x)-\Phi(y)|\le r_M$, then $d_g(x,y)\le C_\Phi r_M\le r'$, and hence $d_g(x,y)\le\frac{11}{10}|\Phi(x)-\Phi(y)|$. So for both distances and for $\varrho\le r_M$
\[
 B_d(x,\varrho)\subset B_{d_g}\big(x,\tfrac{11}{10}\varrho\big)=\exp_x\big(B(0,\tfrac{11}{10}\varrho)\big),\qquad\mu\big(B_d(x,\varrho)\big)\le\Big(\frac{11}{10}\Big)^6\,\frac{4\pi}3\,\varrho^3\le2\pi^2\varrho^3 .
\]
For the second inequality, a map with the Lipschitz constant $\frac{11}{10}$ multiplies the measure $\HH^3$ by at most $(\frac{11}{10})^3$, and the Riemannian volume is the measure $\HH^3$ of the distance $d_g$ (proof of \cref{lem:p3-hausdorff}).

Let $S$ be $c$-separated for $d$ in a ball $B_d(x,t)$ with $c\le t\le r_M$. Its points are $c$-separated for $d_g$, and they are the images under $\exp_x$ of points of $B(0,\frac{11}{10}t)$. These points are $\frac{10}{11}c$-separated, because the segment between two of them lies in $B(0,4r_1)$. By (a), $\#S\le(1+\frac{121}{50}\,t/c)^3\le41\,(t/c)^3$.

Let now $S$ be $c$-separated for $d$ in a ball $B_d(x,t)$ with arbitrary $0<c\le t$. If $c$ exceeds the diameter of $(M,d)$, then $\#S\le1$. Otherwise the open balls of radius $c/2$ about the points of $S$ are disjoint, have measure at least $c_1(c/2)^3$ by \eqref{eq:p3-ahlfors}, and lie in a ball of radius $\frac32t$, whose measure is at most $C_1(\frac32t)^3$. Hence $\#S\le\mathsf K_M\,(t/c)^3$ with $\mathsf K_M=\max\{\mathsf K_\circ,27\,C_1/c_1\}$.

\emph{Rescaling.} Let $0<\lambda\le r_M/2$. A $c$-separated set in a ball of radius $t$ of the rescaled space is a $\lambda c$-separated set in a ball of radius $\lambda t$ of $(M,d)$. So it has at most $41\,(t/c)^3$ points if $t\le r_M/\lambda$, and at most $\mathsf K_M(t/c)^3$ points in general. With $\mathsf R_\circ$ as in the statement we have $\mathsf R_\circ\le r_M/\lambda$, and for $t>r_M/\lambda$
\[
 \mathsf K_\circ\Big(\frac t{\mathsf R_\circ}\Big)^{1/2}\ \ge\ \mathsf K_\circ\Big(\frac{r_M}{\lambda\,\mathsf R_\circ}\Big)^{1/2}=\mathsf K_M .
\]
This is \textup{(G2)}. A ball of radius $2$ of the rescaled space is a ball of radius $2\lambda\le r_M$ of $(M,d)$, of measure at most $2\pi^2(2\lambda)^3$; after division by $\lambda^3$ this is \textup{(G1)}.
\end{proof}
On a manifold $M$ with the spacing $h$, the space in contact units is the rescaled space with $\lambda=b=2^{1/6}h$ (\cref{sec:p3-units}). For a number $\rho_0\ge2$ the radius $\mathsf R_\circ$ of \textup{(c)} is at least $\rho_0$, and $b\le r_M/2$, as soon as
\begin{equation}\label{eq:p3-hM}
 h\le h_M(\rho_0):=2^{-1/6}\,\frac{r_M}{\rho_0}\Big(\frac{\mathsf K_\circ}{\mathsf K_M}\Big)^2 .
\end{equation}
On $\R^3$, on flat tori and on the boundaries of convex bodies there is no condition on the spacing.

\subsection{Minimisers are separated and covering}
\begin{lemma}[Net bounds \stR]\label{lem:p3-net}
Let $(S,\dist,\mu)$ be a compact metric space with a Borel measure of total mass $A$ satisfying \eqref{eq:p3-ahlfors}. Let $s>3$, $N\ge2$, $h=(A/N)^{1/3}$, and let $X=\{x_1,\dots,x_N\}$ minimise $E_s$ among the sets of $N$ points of $S$. There are constants $C_{\rm row}$, $0<c_0\le1\le R_0$, depending only on $s$, $c_1$ and $C_1$, such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\sum_{j\ne i}(\dist(x_i,x_j)/h)^{-s}\le C_{\rm row}$ for every $i$, and $\dist(x_i,x_j)\ge c_0h$ for $i\ne j$;
\item every point of $S$ lies within distance $R_0h$ of $X$;
\item every ball $B(y,th)$, $t>0$, contains at most $8(C_1/c_1)(1+t/c_0)^3$ points of $X$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $\rho>0$ and $x\in S$ the dyadic shells about $x$ and the upper bound in \eqref{eq:p3-ahlfors} give
\begin{equation}\label{eq:p3-tail}
 \int_{S\setminus B(x,\rho)}\dist(y,x)^{-s}\,\dd\mu(y)\le\sum_{k\ge0}(2^k\rho)^{-s}C_1(2^{k+1}\rho)^3=\frac{8C_1}{1-2^{3-s}}\,\rho^{3-s}.
\end{equation}
(i) Fix $i$, put $\rho=\kappa h$ with $\kappa=(2C_1)^{-1/3}$ and $\Omega_i=S\setminus\bigcup_{j\ne i}B(x_j,\rho)$. The removed balls have total mass at most $(N-1)C_1\kappa^3h^3<A/2$, so $\mu(\Omega_i)\ge A/2$. For $y\in S$ let $r_i(y)=\sum_{j\ne i}(\dist(y,x_j)/h)^{-s}$. By \eqref{eq:p3-tail} and $(N-1)h^3\le A$,
\[
 \frac1{\mu(\Omega_i)}\int_{\Omega_i}r_i\,\dd\mu\le\frac2A\,(N-1)\,h^s\,\frac{8C_1}{1-2^{3-s}}\,(\kappa h)^{3-s}\le\frac{16\,C_1\kappa^{3-s}}{1-2^{3-s}}=:C_{\rm row}.
\]
Hence there is $y\in\Omega_i$ with $r_i(y)\le C_{\rm row}$, and $y$ is different from all $x_j$, $j\ne i$. Replacing $x_i$ by $y$ changes the energy by $2h^{-s}(r_i(y)-r_i(x_i))$, which is nonnegative by minimality. So $r_i(x_i)\le C_{\rm row}$. Each summand of $r_i(x_i)$ is then at most $C_{\rm row}$, which gives the separation with $c_0=\min\{1,C_{\rm row}^{-1/s}\}$.

(iii) The balls $B(x,c_0h/2)$, $x\in X\cap B(y,th)$, are disjoint, lie in $B(y,(t+c_0/2)h)$ and have mass at least $c_1(c_0h/2)^3$ each, because $c_0h\le\diam S$. The upper bound in \eqref{eq:p3-ahlfors} gives the count $(C_1/c_1)(1+2t/c_0)^3\le8(C_1/c_1)(1+t/c_0)^3$.

(ii) Let $\rho_{\min}$ be the least distance between two points of $X$. The balls of radius $\rho_{\min}/2$ about the points are disjoint, so $Nc_1(\rho_{\min}/2)^3\le A$ and $\rho_{\min}\le C_2h$ with $C_2=2c_1^{-1/3}$. Choose $i$ and $j$ with $\dist(x_i,x_j)=\rho_{\min}$; then $r_i(x_i)\ge C_2^{-s}$. Suppose that $y\in S$ has distance at least $Rh$ from $X$, with $R\ge1$. Counting the points of $X$ in the balls $B(y,2^{k+1}Rh)$ by (iii),
\[
 r_i(y)\le\sum_{k\ge0}\frac{8C_1}{c_1}\Big(\frac{2^{k+2}R}{c_0}\Big)^3(2^kR)^{-s}=\frac{512\,C_1}{c_1c_0^3(1-2^{3-s})}\,R^{3-s}=:C_3R^{3-s}.
\]
If $C_3R^{3-s}<C_2^{-s}$, moving $x_i$ to $y$ lowers the energy, which is impossible. So (ii) holds with $R_0=\max\{1,(C_3C_2^s)^{1/(s-3)}\}$.
\end{proof}
The lemma concerns minimisers. A single pair of very close sites in an arbitrary configuration obeys no such bound; this is why the comparison of \cref{sec:p3-W} begins by modifying the configuration.

\begin{remark}[Which implication is tested]\label{rem:p3-tested}
Let $X_N$ be a minimiser for the chord distance on a convex shell and write $E^{\rm ch}$, $E^{\rm int}$ for the energies of the \emph{same} configuration with chords and with intrinsic distances. The source applies its weighted comparison to the intrinsic rows of $X_N$ and obtains, on converging shells, an inequality of the form
\[
 D_N\ \ge\ c_s\,h^2\sum_iq_i\ +\ h^{2+s}\big(E^{\rm ch}(X_N)-E^{\rm int}(X_N)\big)\ -\ o(1),
\]
with nonnegative charges $q_i$ that measure the local departure from lattice order; the second term is nonnegative because chords are shorter than intrinsic distances. If $D_N\to0$, both terms tend to zero, and the necessity argument for \textup{(P3$'$)} uses only this. In particular it does not use the identification of the tension in \textup{(P3)}. The inequality is \cref{cor:p3-null}.
\end{remark}

\section{The leading term and the contact calculation}\label{sec:p3-leading}
\subsection{The leading term}
Before the scale of interfaces can be reached, the bulk term must be identified. The following statement does this at the precision $o(N)$, without any hypothesis on crystallisation. It is not used in the proof of Theorem~B; it shows that the normalisation by $NZ_{3,s}$ in \eqref{eq:D} is the only possible one.

For a compact set $\Omega\subset\R^3$ let $\cE_s(n;\Omega)$ be the minimum of $E_s$ over the sets of $n$ points of $\Omega$. Hardin and Saff proved \cite{HS} that for $s>3$ and every compact $\Omega$ of positive volume
\begin{equation}\label{eq:p3-HS}
 \lim_{n\to\infty}n^{-1-s/3}\,\cE_s(n;\Omega)=C_{s,3}\,|\Omega|^{-s/3},
\end{equation}
where $0<C_{s,3}<\infty$ is the value of the limit for the unit cube. The convention for pairs is that of $E_s$.
\begin{proposition}[Uniform leading term \stR]\label{prop:p3-leading}
Let $s>3$ and let $\cK_{A,v_0}$ be nonempty. With the chord distance and with the intrinsic distance,
\[
 \lim_{N\to\infty}\ \sup_{K\in\cK_{A,v_0}}\ \Big|\frac{h^s\,\cM_{3,s}(\partial K,N)}N-C_{s,3}\Big|=0 .
\]
\end{proposition}
\begin{proof}
Write $\lambda_N(K)=h^s\cM_{3,s}(\partial K,N)/N$. If the assertion fails, there are $\eps>0$, $N_m\to\infty$ and $K_m\in\cK_{A,v_0}$ with $|\lambda_{N_m}(K_m)-C_{s,3}|\ge\eps$. By \cref{lem:diameter} and the Blaschke selection theorem we may assume, after translation, that $K_m\to K\in\cK_{A,v_0}$. It therefore suffices to prove $\lambda_{N_m}(K_m)\to C_{s,3}$ for such a sequence. We write $N$ for $N_m$. Fix $\delta\in(0,\frac1{16})$.

\emph{Step 1: flat patches.} At $\HH^3$-almost every $x\in\partial K$ the unit normal $n_x$ is unique \cite[Sect.~2.2]{Sch}. For such $x$ there is $r_x>0$ such that every unit normal of $K$ at a point of $\partial K\cap\overline B(x,2r_x)$ lies within $\delta$ of $n_x$; otherwise \cref{lem:normals} would produce a second normal at $x$. The closed balls $\overline B(x,r)$, $0<r\le r_x$, form a fine cover of the set of these points. By the Vitali--Besicovitch covering theorem \cite[Sect.~2.4]{AFP}, applied to the Radon measure $\HH^3\res\partial K$, countably many of them are disjoint and cover $\HH^3$-almost all of $\partial K$. Take finitely many, $\overline B(x_j,r_j)$, $1\le j\le J$, which cover all of $\partial K$ but a set of area at most $\delta A$. Let $T_j$ be the hyperplane through $x_j$ orthogonal to $n_j=n_{x_j}$ and $\pi_j$ the orthogonal projection onto it. Choose $r_j'\in((1-2\delta)r_j,(1-\delta)r_j)$ with $\HH^3(\partial K\cap\partial B(x_j,r_j'))=0$ and put
\[
 G_j=\partial K\cap\overline B(x_j,r_j'),\qquad G_j^m=\partial K_m\cap\overline B(x_j,r_j'),\qquad \beta_j=\tfrac{4\pi}3r_j'^3 .
\]
Over the three-ball $B_j''$ of radius $\frac32r_j$ about $x_j$ in $T_j$, the part of $\partial K$ near $x_j$ is the graph of a concave function whose supergradients have norm at most $2\delta$, because the normals are within $\delta$ of $n_j$. By \cref{lem:normals} the same holds, with $4\delta$, for $\partial K_m$ and all large $m$: otherwise points $y_m\in\partial K_m\cap\overline B(x_j,2r_j)$ with normals at distance more than $2\delta$ from $n_j$ would accumulate at a point of $\partial K\cap\overline B(x_j,2r_j)$ with such a normal. Consequently, for large $m$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item the sets $G_j^m$ are pairwise at distance at least $\eta=\delta\min_jr_j$;
\item for $x,y\in G_j^m$, both $|x-y|$ and the intrinsic distance of $\partial K_m$ are at most $(1+16\delta^2)^{1/2}|\pi_jx-\pi_jy|\le(1+2\delta)|\pi_jx-\pi_jy|$; for the intrinsic distance use the lift of the segment $[\pi_jx,\pi_jy]\subset B_j''$;
\item $\pi_j(G_j^m)$ is contained in the closed three-ball of volume $\beta_j$ about $x_j$ in $T_j$, and contains the concentric ball of radius $(1-8\delta)r_j'$, of volume $\beta_j'=(1-8\delta)^3\beta_j$: the point of $\partial K_m$ over $x_j$ tends to $x_j$, so a point of the graph over this smaller ball has distance from $x_j$ at most $r_j'$ times $((1-8\delta)^2+(4\delta+o(1))^2)^{1/2}\le1$;
\item $\HH^3(G_j^m)\to\HH^3(G_j)$, by the weak continuity of the curvature measure $\HH^3\res\partial K_m$ of the bodies, as measures on $\R^4$ \cite[Sect.~4.2]{Sch}, and the choice of $r_j'$.
\end{enumerate}
Moreover $\HH^3(G_j)\ge\beta_j'$ by (3) for $K$, and $\HH^3(\partial K\cap\overline B(x_j,r_j)\setminus G_j)\le C\delta r_j^3$, the area of a graph of slope at most $2\delta$ over a spherical shell of width $2\delta r_j$. With the lower bound in \eqref{eq:p3-ahlfors} this gives
\begin{equation}\label{eq:p3-cover}
 \sum_j\HH^3(G_j)\ge(1-C\delta)A,\qquad\sum_j\beta_j'\ge(1-C\delta)\,A,\qquad\sum_j\beta_j\le(1+C\delta)A,
\end{equation}
with a constant $C$ depending only on $A$ and $v_0$; the last inequality uses $\beta_j'\le\HH^3(G_j)$ and disjointness.

\emph{Step 2: lower bound.} Let $X$ be a minimiser on $\partial K_m$. By \cref{lem:p3-net,lem:p3-geometry} its points are $c_0h$-separated with $c_0$ independent of $m$. The set $S_m=\partial K_m\setminus\bigcup_jG_j^m$ has area $A-\sum_j\HH^3(G_j^m)\le C\delta A+o(1)$ by (4) and \eqref{eq:p3-cover}. The points of $\partial K_m$ within $c_0h/2$ of $S_m$ lie in $S_m$ or in one of the sets $\partial K_m\cap(\overline B(x_j,r_j')\setminus B(x_j,r_j'-c_0h/2))$, each of area at most $Cr_j^2h$. Disjoint balls of radius $c_0h/2$ about the points of $X\cap S_m$ therefore give
\[
 \#(X\cap S_m)\le\frac{C\delta A+o(1)+C_Jh}{c_1(c_0h/2)^3}=C'\delta N+o(N).
\]
Let $\mathsf n_j=\#(X\cap G_j^m)$. Along a subsequence $\mathsf n_j/N\to p_j$ with $\sum_jp_j\ge1-C'\delta$. Keep only the pairs inside one patch. By (2), (3) and the monotonicity of $\cE_s(n;\cdot)$ under inclusion,
\[
 E_s(X)\ge\sum_jE_s(X\cap G_j^m)\ge(1+2\delta)^{-s}\sum_j\cE_s\big(\mathsf n_j;\overline B_j\big),
\]
where $\overline B_j$ is a closed three-ball of volume $\beta_j$. Multiply by $h^s/N=A^{s/3}N^{-1-s/3}$ and apply \eqref{eq:p3-HS} to the indices with $p_j>0$:
\[
 \liminf\frac{h^sE_s(X)}N\ge(1+2\delta)^{-s}C_{s,3}\,A^{s/3}\sum_jp_j^{1+s/3}\beta_j^{-s/3}
 \ge(1+2\delta)^{-s}C_{s,3}\,A^{s/3}\,\frac{(\sum_jp_j)^{1+s/3}}{(\sum_j\beta_j)^{s/3}} .
\]
The second inequality holds because $(p,\beta)\mapsto p^{1+s/3}\beta^{-s/3}$ is convex and positively homogeneous of degree one on $(0,\infty)^2$, being $\beta\,(p/\beta)^{1+s/3}$; it is therefore subadditive, $\phi(\sum_jp_j,\sum_j\beta_j)\le\sum_j\phi(p_j,\beta_j)$. By \eqref{eq:p3-cover} the right-hand side is at least $(1+2\delta)^{-s}(1-C'\delta)^{1+s/3}(1+C\delta)^{-s/3}C_{s,3}$.

\emph{Step 3: upper bound.} Let $B_j'$ be the three-ball of volume $\beta_j'$ in $T_j$ from (3), and choose integers $\mathsf n_j$ with $\sum_j\mathsf n_j=N$ and $|\mathsf n_j-N\beta_j'/\sum_i\beta_i'|\le1$. Lift a minimiser of $\cE_s(\mathsf n_j;\overline{B_j'})$ to $G_j^m$ along the normal $n_j$; this is possible by (3) for large $m$. The union $X'$ of the lifted sets has $N$ points. Neither distance on $\partial K_m$ is smaller than the distance of the projections, so the pairs inside the patches contribute at most $\sum_j\cE_s(\mathsf n_j;\overline{B_j'})$. By (1) the remaining pairs contribute at most $N^2(\eta/2)^{-s}$ to $E_s$, hence at most $N\cdot A^{s/3}N^{1-s/3}(\eta/2)^{-s}=o(N)$ to $h^sE_s$, because $s>3$. With \eqref{eq:p3-HS},
\begin{align*}
 \limsup\frac{h^s\cM_{3,s}(\partial K_m,N)}N&\le C_{s,3}A^{s/3}\sum_j\Big(\frac{\beta_j'}{\sum_i\beta_i'}\Big)^{1+s/3}\beta_j'^{-s/3}\\
 &=C_{s,3}\Big(\frac A{\sum_i\beta_i'}\Big)^{s/3}\le(1-C\delta)^{-s/3}C_{s,3}.
\end{align*}
Letting $\delta\to0$ in Steps 2 and 3 proves the claim, since every subsequence has a further subsequence along which Step~2 applies.
\end{proof}
\begin{corollary}[Identification of the constant \stR, given \textup{(P3)} and \textup{(P3$'$)}]\label{cor:p3-constant}
If \textup{(P3)} and \textup{(P3$'$)} hold for an exponent $s$, then $C_{s,3}=Z_{3,s}$.
\end{corollary}
\begin{proof}
Let $Q$ be a four-cube and $A=\HH^3(\partial Q)$, $v_0=|Q|$. By Theorem~B\,(B3), $\cR^{\infty,+}_s(Q)=0$; with \textup{(P3$'$)}(i) and a diagonal choice, as in the proof of Theorem~B, there are $K_N\in\cK^\infty_{A,v_0}$ with $K_N\to Q$ and $D_N(K_N)\to0$. Then $h^s\cM_{3,s}(\partial K_N,N)=NZ_{3,s}+o(h^{-2})=NZ_{3,s}+o(N)$, and \cref{prop:p3-leading} gives the claim.
\end{proof}
\begin{remark}[The Gaussian premise of the planar theory has no cubic analogue \stR]\label{rem:p3-theta}
For a lattice $\Lambda\subset\R^3$ of covolume one let $\Theta_\Lambda(t)=\sum_{x\in\Lambda}e^{-\pi t|x|^2}$. The dual of $D_3$ is $\Z^3\cup(\Z^3+\frac12(1,1,1))$, so the dual of $L_3=2^{-1/3}D_3$ is the body-centred cubic lattice $L_3^*=2^{1/3}(\Z^3\cup(\Z^3+\frac12(1,1,1)))$. The shortest vectors of $L_3$ have length $2^{1/6}=1.122\ldots$, those of $L_3^*$ have length $2^{1/3}\sqrt3/2=1.091\ldots$. For $t\to\infty$ the theta functions are governed by the shortest vectors, so $\Theta_{L_3}(t)<\Theta_{L_3^*}(t)$ for large $t$. The Poisson summation formula gives $\Theta_\Lambda(t)=t^{-3/2}\Theta_{\Lambda^*}(1/t)$, hence $\Theta_{L_3}(t)>\Theta_{L_3^*}(t)$ for small $t$. No lattice of the two minimises $\Theta$ for all $t$. A sharp Gaussian lower bound that selects the face-centred cubic lattice at every parameter, the analogue of the premise of the planar theory (\cref{sec:particles}), is therefore false in three dimensions. The comparison for steep powers in \cref{sec:p3-W} rests on a different mechanism, the local theorems on sphere packings.
\end{remark}

\subsection{The contact identity on a perfect patch}\label{sec:p3-contact}
This subsection contains the reference computation behind the weighted comparison: on a perfect lattice patch, the first variation of every pair distance, however long, is a combination of the first variations of the nearby contacts, and the pressure in \eqref{eq:p3-row} is exactly the number that cancels the sum of the resulting coefficients. Recognition of lattice patches in an actual configuration is a separate matter (\cref{sec:p3-W}).

The Delaunay cells of $L$ are regular tetrahedra and regular octahedra with edges of length one, the contacts; they fill $\R^3$. Let $u\colon L\to\R^3$ be a displacement. Its \emph{interpolant} is affine on each tetrahedron; on an octahedron the centre receives the mean of the six vertex values, and the interpolant is affine on each of the eight tetrahedra spanned by the centre and a face. It is continuous and piecewise affine. For sites $x\ne y$ the first variation of the distance is $\delta\ell_{xy}=n\cdot(u(y)-u(x))$, $n=(y-x)/|y-x|$.
\begin{lemma}[The two cells are isostatic \stR]\label{lem:p3-isostatic}
On a regular tetrahedron and on a regular octahedron a displacement of the vertices whose first variations $\delta\ell$ vanish on all edges is an infinitesimal rigid motion $x\mapsto c+\Omega x$, $\Omega$ skew. Consequently the symmetric gradient of the interpolant on each tetrahedron, and on each of the eight pieces of an octahedron, is a linear function of the first variations of the edges of the cell, with coefficients bounded by an absolute constant.
\end{lemma}
\begin{proof}
\emph{Tetrahedron.} Let the vertices be $0,a_1,a_2,a_3$ and subtract a translation so that $u(0)=0$; let $B$ be the linear map with $Ba_i=u(a_i)$. The variations of the six edges are the numbers $a_i\cdot Ba_i$ and $(a_i-a_j)\cdot B(a_i-a_j)$. If they vanish, the quadratic form of the symmetric part of $B$ vanishes on $a_i$ and on $a_i-a_j$, hence by polarisation on all pairs $(a_i,a_j)$, so the symmetric part is zero.

\emph{Octahedron.} Let the vertices be $\sigma e_i$, $\sigma=\pm1$, $1\le i\le3$, up to scaling, and write $u(\sigma e_i)=b_i+\sigma w_i$. For $i\ne j$ the edge from $\tau e_j$ to $\sigma e_i$ has variation proportional to
\[
 (\sigma e_i-\tau e_j)\cdot(b_i-b_j+\sigma w_i-\tau w_j)
 =(w_i)_i+(w_j)_j+\sigma(b_i-b_j)_i-\tau(b_i-b_j)_j-\sigma\tau\big((w_i)_j+(w_j)_i\big).
\]
If this vanishes for the four choices of signs, then $(w_i)_i+(w_j)_j=0$, $(b_i-b_j)_i=(b_i-b_j)_j=0$ and $(w_i)_j+(w_j)_i=0$. The three equations of the first kind give $(w_i)_i=0$ for all $i$. The second kind gives $b_1=b_2=b_3=:c$: for instance the third component of $b_1-b_2$ is the sum of those of $b_1-b_3$ and $b_3-b_2$. Hence $u(x)=c+\Omega x$ at the vertices, where $\Omega$ is the matrix with entries $\Omega_{ji}=(w_i)_j$, which is skew.

\emph{Consequence.} The space of vertex displacements modulo infinitesimal rigid motions has dimension $12-6=6$ for the tetrahedron and $18-6=12$ for the octahedron, the numbers of edges. By the first part the linear map to the edge variations is injective on this quotient, hence bijective. The symmetric gradient of the interpolant is a linear function of the vertex displacements which vanishes on rigid motions; for the octahedron this uses that the mean of a rigid motion over the vertices is its value at the centre. So it factors through the edge variations. The cells are congruent, so the coefficients are bounded.
\end{proof}
\begin{lemma}[Long bonds from contacts \stR]\label{lem:p3-bonds}
For sites $x\ne y$ of $L$, with $r=|y-x|$ and $n=(y-x)/r$,
\begin{equation}\label{eq:p3-line}
 \delta\ell_{xy}=\int_{[x,y]}n^\top(\operatorname{sym}\nabla u)\,n\,\dd\HH^1=\sum_c\kappa_{xy,c}\,\delta\ell_c ,
\end{equation}
where $c$ runs through the contacts in the cells met by the segment, and the coefficients, which do not depend on $u$, satisfy $\sum_c|\kappa_{xy,c}|\le Cr$. The coefficients can be chosen equivariant under the symmetry group of $L$. If $W_D$ is a function with $|W_D'|\le C_sD^{-s-1}$ supported in $[D/2,2D]$, $D\ge1$, then
\begin{equation}\label{eq:p3-bandrow}
 \delta\sum_{y\ne x}W_D(\ell_{xy})=\sum_ca^D_{x,c}\,\delta\ell_c,\qquad\sum_c|a^D_{x,c}|\le C_sD^{3-s}.
\end{equation}
\end{lemma}
\begin{proof}
The interpolant is locally Lipschitz, so $t\mapsto n\cdot u(x+tn)$ is absolutely continuous with derivative $n^\top\nabla u\,n=n^\top(\operatorname{sym}\nabla u)n$ wherever the segment is interior to a piece; where it runs inside a face of the decomposition, the derivative along $n$ is the same from both sides by continuity, and either value may be used. This is the first equality. On each piece $\operatorname{sym}\nabla u$ is a bounded linear function of the contact variations of the cell by \cref{lem:p3-isostatic}; summing over the pieces met by the segment, with the lengths of the intersections as weights, gives the second equality and the bound $Cr$. Averaging the coefficients over the finite stabiliser of the configuration and transporting them by the symmetry group gives an equivariant choice. For \eqref{eq:p3-bandrow}, $\delta W_D(\ell_{xy})=W_D'(r)\,\delta\ell_{xy}$, there are at most $CD^3$ sites $y$ with $r\le2D$, and each contributes coefficients of total size at most $C_sD^{-s-1}\cdot CD$.
\end{proof}
The second statement has the following use. If an actual configuration is the image of a lattice patch under a chart whose distance factors lie in $[1-\eta,1+\eta]$, then replacing the true distances by those of the chart changes the row of a band $W_D$ by at most $\#\{y\}\cdot C_sD^{-s-1}\cdot2D\eta\le C_sD^{3-s}\eta$, and the same bound holds when the linear terms are carried back to the physical contacts.
\begin{lemma}[Edge coefficients and the pressure \stR]\label{lem:p3-pressure-edge}
Let $W=\sum_DW_D$ be a locally finite decomposition into bands as in \cref{lem:p3-bonds}. With equivariant coefficients, the number $\alpha_D=\sum_{x\in L}a^D_{x,c}$ does not depend on the contact $c$, and
\[
 6\,\alpha_D=\sum_{y\in L\setminus\{0\}}|y|\,W_D'(|y|).
\]
Likewise the first variation of the volume of a cell is a combination of the variations of its contacts, and the sum of the coefficients of a given contact over all cells is $\beta=v/2$. Consequently
\[
 \tfrac12\sum_D\alpha_D+P_s\,\beta=0 .
\]
\end{lemma}
\begin{proof}
The symmetry group of $L$ maps the decomposition to itself and acts transitively on the contacts, so $\alpha_D$ is independent of $c$ by equivariance. The identity \eqref{eq:p3-bandrow} holds for every displacement of $L$, bounded or not. Apply it at $x=0$ to the dilation $u(x)=\eps x$, for which $\delta\ell_{xy}=\eps|y-x|$ and $\delta\ell_c=\eps$: this gives $\sum_{y\ne0}|y|W_D'(|y|)=\sum_ca^D_{0,c}$. The contacts form six classes under the translations of $L$, one for each pair of opposite shortest vectors. Summing first over a class, $\sum_{z\in L}a^D_{0,c+z}=\sum_za^D_{-z,c}=\alpha_D$, so $\sum_ca^D_{0,c}=6\alpha_D$. The volume of the image of a piece under $\mathrm{id}+u$ has first variation $|\text{piece}|\tr(\operatorname{sym}\nabla u)$, a linear function of the contact variations of the cell; by equivariance the total coefficient $\beta$ of a contact is constant. The cells have volume $v$ per site, and under the dilation the volume per site changes by $3v\eps$; counting six contacts per site gives $6\beta=3v$. Finally $\sum_D\sum_{y\ne0}|y|W_D'(|y|)=\sum_{y\ne0}|y|W'(|y|)=-2s\,e_s$ by \eqref{eq:p3-halfrow}, so $\frac12\sum_D\alpha_D=-\frac{s\,e_s}6=-P_s\frac v2$.
\end{proof}
In words: for the excess row \eqref{eq:p3-row}, which carries the factor $\frac12$ in front of the pair sum, the first-order response to the change of a single contact, summed over all sites, vanishes, when the volumes are accounted through the Delaunay cells, which have the same total as the Voronoi cells. The weighted comparison of the next section tests the rows against a weight $f$; the cancellation then leaves terms that are controlled by the oscillation of $f$. The factor $\frac12$ must be kept apart from the convention of ordered pairs used in $E_s$: confusing the two would produce an error of a factor two in the pressure.

\section{The weighted comparison I: statement, reduction and local credit}\label{sec:p3-W}
The central particle estimate of the source compares, for an arbitrary cut-off weight, the weighted sum of the excess rows \eqref{eq:p3-row} with a weighted sum of nonnegative \emph{charges} that are fixed before the weight is chosen. It is \cite[Thm.~3.1]{OKU}, called there the comparison~W. The scheme of the proof comes from Goel's preprint \cite{Goel} on periodic configurations in flat space, as the source records; \cref{sec:credits} says which steps have their counterparts there. The proof occupies this section and the next two.

\subsection{Statement}
All lengths in \cref{sec:p3-W,sec:p3-W2,sec:p3-W3} are distances of the space in contact units, and volumes are in units of $b^3$. The space $(\mathsf M,d,\mu)$ is a metric space with a Borel measure, taken in contact units. What is assumed of it is the following: closed balls are compact; the measure compares with the Lebesgue measure under bi-Lipschitz maps into $\R^3$ as in \cref{lem:p3-hausdorff}, which is the case whenever $\mu$ is the three-dimensional Hausdorff measure of $d$ (first step of the proof of that lemma); and the conditions \textup{(G1)} and \textup{(G2)} of \cref{sec:p3-counting} hold with the constants \eqref{eq:p3-UK} and with a radius $\mathsf R_\circ\ge\rho_0$, where $\rho_0$ is an absolute constant fixed in the proof. Such a space is called a \emph{comparison space}. By \cref{lem:p3-hausdorff,lem:p3-counting} the following spaces are comparison spaces, in contact units: $\R^3$; the flat tori; the boundaries of the convex bodies in $\R^4$ with interior points, with chords or with the intrinsic distance; and a manifold $M$ as in \cref{lem:p3-geometry}\textup{(a)}, with the geodesic distance or with chords, when the spacing satisfies $h\le h_M:=h_M(\rho_0)$, the number of \eqref{eq:p3-hM}. In all these cases closed balls are compact. For $\R^3$ and for the flat tori the measure is the Hausdorff measure of the distance, because the Lebesgue measure of $\R^3$ is its measure $\HH^3$ and the projection onto a torus is a local isometry; and the comparison of \cref{lem:p3-hausdorff} is not affected by the passage from $(d,\mu)$ to $(d/\lambda,\mu/\lambda^3)$. A set of sites is \emph{$c$-separated} if distinct sites are at distance at least $c$, and \emph{$R$-covering} if every point of the space is within $R$ of a site. Dyadic scales are the numbers $D=2^k$, $k\ge0$. For a function $f$ on a set of sites, $\osc_{B(i,t)}f$ is its oscillation over the sites in $B(i,t)$. Balls are closed unless they are called open.

A \emph{window} at a site $i$ and a dyadic scale $D$, with \emph{padding} $\varkappa\ge1$ and error $\eta\in[0,1)$, is a map $\omega$ from the ball $B(i,\varkappa D)$ into $\R^3$ with
\[
 (1-\eta)\,d(p,p')\le|\omega(p)-\omega(p')|\le(1+\eta)\,d(p,p')\qquad\text{for all }p,p'\in B(i,\varkappa D),
\]
whose image contains the Euclidean ball of radius $\frac12\varkappa D$ about $\omega(i)$. The \emph{window error} $\eta_i(D)$ is the infimum of such $\eta$, and $\eta_i(D)=1$ if there is none. This is the definition used in \cref{sec:p3-recognition}, in contact units. The padding is a constant $\varkappa_0$, which is fixed in the course of the proof before the exponent; every larger padding can be used instead, with other constants. If $\omega$ is a window with error $\eta\le\frac12$ and padding $\varkappa$, its restriction to $B(i,\varkappa'D)$ is a window with padding $\varkappa'$ for every $\varkappa'\le\varkappa$: a point within $\frac12\varkappa'D$ of $\omega(i)$ is the image of a point within $\varkappa'D$ of $i$.
\begin{theorem}[Weighted comparison \stR, given \textup{(K1)--(K6)}]\label{thm:p3-W}
There are absolute constants, a padding $\varkappa_0$, a radius $\rho_0$ and a finite $s_0>18$, with the following property for every $s\ge s_0$ and every comparison space, the window errors being taken with the padding $\varkappa_0$. Let $X$ be a $c_0$-separated and $R_0$-covering set of sites, $c_0\le1\le R_0$. Let $Y$ be the modification of $X$ constructed in \cref{lem:p3-reduction}; it is $\frac12$-separated and $2$-covering. There are bounded numbers $q_i\ge0$, $i\in X\cup Y$, which depend only on the configuration, such that for every weight $0\le f\le1$ on $X\cup Y$, finitely supported if there are infinitely many sites,
\begin{align}
 c_s\sum_if_iq_i-C_s\big(\flux(f)+\cE\big)\ \le\ \sum_{i\in X}f_ir_i\ \le\ C_s\Big(\sum_if_iq_i+\flux(f)+\cE\Big),\label{eq:p3-W}\\
 \flux(f)=\sum_{i\in X\cup Y}\sqrt{q_i}\sum_DD^{14-s}\osc_{B(i,CD)}f,\qquad
 \cE=\sum_DD^{11-s}\sum_{i\in Y}\eta_i(D).\notag
\end{align}
The constants $c_s$, $C_s$ and $C$ depend only on $s$, $c_0$ and $R_0$. In particular the threshold $s_0$ depends neither on the space nor on $c_0$ and $R_0$, and the constants do not depend on the space. The charges control the recognition of lattice patches in both directions (\cref{sec:p3-W2}).
\end{theorem}
Here $\flux(f)$ is the \emph{flux} of the weight and $\cE$ the \emph{window error}. Constants in lower bounds are uniform as $s\to\infty$ unless they carry the subscript $s$; constants in errors that need not be absorbed may depend on all fixed choices. Only finite sums occur: in the applications there are finitely many sites, or the weight is finitely supported. \emph{Whenever the theorem or one of its consequences is applied on a manifold $M$, the spacing is assumed to be at most $h_M$.} This is no restriction for the results of this part, which concern the limit $h\to0$; on $\R^3$, on flat tori and on convex shells there is no such condition.

\checked{The proof occupies \cref{sec:p3-W,sec:p3-W2,sec:p3-W3} and is concluded in \cref{sec:p3-conclusion}. It rests on the local theorems \textup{(K1)--(K6)} from the proof of the Kepler conjecture \cite{Hal}, listed in \cref{sec:p3-hales}; these are cited, not re-proved, and they enter only through \cref{lem:p3-credit}. Everything else is proved here. The values of $s_0$, $\rho_0$ and $\varkappa_0$ are not computed. The space enters the proof only through its hypotheses. Two of them carry no constants: the compactness of closed balls, which gives windows of least error, and the comparison of \cref{lem:p3-hausdorff}, which is used for the volumes of the cells in developments (\cref{lem:p3-chart,lem:p3-devcells}). The conditions \textup{(G1)} and \textup{(G2)} are used at the following places: the counts and the volume bound in \cref{lem:p3-reduction}; the multiplicity of the partition and the bound \eqref{eq:p3-marks}; the bound $u_i\le8\,\mathsf U_\circ$ and the counts of the sites within fixed distances in \cref{sec:p3-chart} and in the proof of \cref{prop:p3-P}, among them \eqref{eq:p3-collar}; the bounds $|r_i|\le C_s$ and \eqref{eq:p3-rowbound} for the rows; and the counts in Step~4 of the proof of \cref{prop:p3-band}. In the counts at a dyadic scale $D$ the factor $\max\{1,(t/\mathsf R_\circ)^{1/2}\}$ of \textup{(G2)} is at most $D^{1/2}$, and the proof of \cref{prop:p3-band} has this power to spare.}

\subsection{First reduction: pruning and filling}
Fix $\zeta\in(0,\frac18)$. In the proof of \cref{thm:p3-W} it is the pruning parameter of \textup{(C5)} in \cref{sec:p3-marks}, which is at most a quarter of the contact parameter $\delta$ of \textup{(C3)}; the lemma itself holds for every $\zeta$ in this interval.
\begin{lemma}[First reduction \stR]\label{lem:p3-reduction}
Let $X$ be $c_0$-separated and $R_0$-covering, with $c_0\le1\le R_0$. Let $X'\subset X$ be a maximal subset whose points are at mutual distance at least $(1+\zeta)^{-1}$, let $F$ be a maximal set of points of the space at distance at least $2$ from one another and from $X'$, and $Y=X'\cup F$. Call the points of $X\setminus X'$ \emph{deletions}, those of $F$ \emph{additions}, and both \emph{edits}. Suppose that \textup{(G1)} and \textup{(G2)} hold with $\mathsf R_\circ\ge2$. Then $Y$ is $(1+\zeta)^{-1}$-separated and $2$-covering, and with the absolute constant $C_\flat=34\,\mathsf K_\circ$ and constants $C_s$ depending only on $s$, $c_0$ and $R_0$ we have for $s\ge19$ and every weight $0\le f\le1$ on $X\cup Y$
\begin{align}
 \sum_{i\in X}f_ir_i^X-\sum_{i\in Y}f_ir_i^Y&\ge\big((1+\zeta)^s-e_s-P_sv\big)\!\!\sum_{x\in X\setminus X'}\!\!f_x+\big(e_s+P_sv-C_\flat2^{3-s}\big)\!\sum_{y\in F}\!f_y-C_s\flux_0(f),\label{eq:p3-red-low}\\
 \Big|\sum_{i\in X}f_ir_i^X-\sum_{i\in Y}f_ir_i^Y\Big|&\ \le\ C_s\Big(\sum_{i\ \mathrm{edit}}f_i+\flux_0(f)\Big),\label{eq:p3-red-up}
\end{align}
where $r^X$, $r^Y$ are the excess rows \eqref{eq:p3-row} of the two sets, their Voronoi cells being defined with the restrictions of one order on $X\cup Y$ for the ties, and $\flux_0(f)=\sum_{i\ \mathrm{edit}}\sum_DD^{4-s}\osc_{B(i,(R_0+2)D)}f$. Both brackets in \eqref{eq:p3-red-low} are positive for $s\ge s_1(\zeta)$: indeed $6\le e_s\le e_{19}<\infty$ and $P_sv=se_s/3$.
\end{lemma}
\begin{proof}
A point of $X\setminus X'$ has a point of $X'$ at distance less than $(1+\zeta)^{-1}$, by maximality; choose one and call it $\nu(x)$. Every point of the space is within $2$ of $Y$, by the maximality of $F$. The additions are at distance at least $2$ from all other points of $Y$. This gives the properties of $Y$. Let $D$ be dyadic. As $\mathsf R_\circ\ge2$, the factor $\max\{1,(2D/\mathsf R_\circ)^{1/2}\}$ in \textup{(G2)} is at most $D^{1/2}$. The set $Y$ is $\frac89$-separated, so by \textup{(G2)} a ball of radius $2D$ contains at most $\mathsf K_\circ D^{1/2}(\frac94D)^3\le12\,\mathsf K_\circ D^{7/2}$ points of $Y$, and at most $8\,\mathsf K_\circ c_0^{-3}D^{7/2}$ points of $X$. In this proof $C$ denotes absolute constants.

The difference of the weighted rows has three parts.

\emph{Pairs.} For a set $Z$ of sites, $\sum_{i\in Z}f_i\,\frac12\sum_{j\ne i}W(\ell_{ij})=\sum_{\{i,j\}\subset Z}W(\ell_{ij})\frac{f_i+f_j}2$. The pairs of $X$ that are not pairs of $Y$ are those with a deleted endpoint; all their terms are nonnegative. Among them are the pairs $\{x,\nu(x)\}$, which are distinct for distinct deletions $x$, and for these
\[
 W(\ell_{x\nu(x)})\,\frac{f_x+f_{\nu(x)}}2\ \ge\ (1+\zeta)^sf_x-\tfrac12c_0^{-s}\osc_{B(x,1)}f .
\]
In the other direction the pairs with a deleted endpoint $x$ contribute at most $\sum_{j\in X}W(\ell_{xj})\big(f_x+\frac12|f_j-f_x|\big)$, and by the count of points of $X$ in dyadic shells $\sum_{j:\ell_{xj}\in[D/2,D)}W(\ell_{xj})\le C_sD^{7/2-s}$, with one further term $C_s$ for $\ell_{xj}<1$. The pairs of $Y$ that are not pairs of $X$ have an added endpoint and length at least $2$. Assign each to one added endpoint $y$. Their total is at most
\[
 \sum_{y\in F}\sum_{j\in Y\setminus\{y\}}W(\ell_{yj})\Big(f_y+\tfrac12|f_j-f_y|\Big)\ \le\ \sum_{y\in F}\Big(C_\flat2^{3-s}f_y+C\sum_{D\ge2}D^{7/2-s}\osc_{B(y,2D)}f\Big),
\]
because the shell $\{D\le\ell<2D\}$ about $y$ contains at most $12\,\mathsf K_\circ D^{7/2}$ points of $Y$, on which $W\le D^{-s}$, and $\sum_{D\ge2}D^{7/2-s}\le2\cdot2^{7/2-s}$ for $s\ge5$; note $24\sqrt2\le34$.

\emph{Constants.} The terms $-e_s-P_sv$ of the rows contribute $-(e_s+P_sv)\big(\sum_{X\setminus X'}f_x-\sum_Ff_y\big)$ to the difference.

\emph{Volumes.} Let $o_X(z)$ and $o_Y(z)$ be the sites of $X$ and of $Y$ whose Voronoi cells contain the point $z$. The volume terms contribute $P_s\int(f_{o_X(z)}-f_{o_Y(z)})\,\dd\mu(z)$. If $o_X(z)\ne o_Y(z)$, one of the two is an edit: two points of $X'$ are both present in $X$ and in $Y$, and the nearer of them to $z$ is the same in both sets. The owners are within $R_0$ and within $2$ of $z$ respectively, hence within $R_0+2$ of each other. The points $z$ with a given deleted owner lie in a ball of radius $R_0$, those with a given added owner in a ball of radius $2$. A ball of radius $R_0\ge2$ is covered by the balls of radius $2$ about the points of a maximal $2$-separated subset, which has at most $\mathsf K_\circ R_0^{7/2}$ points by \textup{(G2)}; so its measure is at most $8\,\mathsf U_\circ\mathsf K_\circ R_0^{7/2}$ by \textup{(G1)}, and for $R_0<2$ it is at most $8\,\mathsf U_\circ$. Therefore the contribution is at most $8P_s\mathsf U_\circ\mathsf K_\circ(R_0+2)^{7/2}\sum_{i\ \mathrm{edit}}\osc_{B(i,R_0+2)}f$ in absolute value.

Adding the three parts gives \eqref{eq:p3-red-low} and \eqref{eq:p3-red-up}. The oscillation terms are collected in $C_s\flux_0(f)$: those of the pairs are oscillations over balls of radius $1$, $D$ or $2D$ about an edit with coefficients $C_sD^{7/2-s}$, and the term of the volumes is an oscillation over the ball of radius $R_0+2$, which is the term $D=1$ of $\flux_0$; all these balls are contained in $B(i,(R_0+2)D)$. For the positivity, $e_s\ge6$ because $L$ has twelve vectors of length one, and $e_s$ decreases in $s$ because all vectors have length at least one; so $(1+\zeta)^s-e_s(1+s/3)>0$ and $e_s(1+s/3)-C_\flat2^{3-s}>0$ for large $s$.
\end{proof}
Every edit receives a charge $q_i\ge1$ (\cref{sec:p3-marks}); then $\flux_0\le\flux$. By \eqref{eq:p3-red-low} and \eqref{eq:p3-red-up}, \cref{thm:p3-W} for $X$ follows from the same statement for $Y$ with the rows $r^Y$. \emph{From here on the sites are those of $Y$}, a $(1+\zeta)^{-1}$-separated and $2$-covering set, and all distances between sites, including those that define neighbourhoods and cut-offs, are in contact units, until the transfer back to the original sites in \cref{sec:p3-W3}.

\paragraph{The use of the counting condition} Let $\rho_0$ be the constant \eqref{eq:p3-rho0}, which is fixed in \cref{sec:p3-conclusion} after all other constants of the proof. It exceeds every radius at which sites are counted at the scale one, and $\mathsf R_\circ\ge\rho_0$ by assumption. Hence \textup{(G2)} gives, for every dyadic $D$,
\begin{equation}\label{eq:p3-G2D}
 \#S\le\mathsf K_\circ\,D^{1/2}\,(t/c)^3\qquad\text{for every $c$-separated set $S$ in a ball of radius $t$, if }0<c\le t\le\rho_0D .
\end{equation}
In particular a ball of radius $t$ with $1\le t\le\rho_0D$ contains at most $2\,\mathsf K_\circ D^{1/2}t^3$ sites, since the sites are $\frac89$-separated. All counts of sites in the proof are instances of \eqref{eq:p3-G2D}: with $D=1$ for the radii that do not depend on a scale, and with the scale $D$ for the radii $2D$, $a_0D$ and $3a_0D$ in \cref{sec:p3-W2,sec:p3-W3}. The constants obtained in this way do not depend on $\rho_0$, so the order of the choices is consistent. From here on, constants denoted by $C$ are absolute unless a dependence is indicated by subscripts.

\subsection{Inputs from the proof of the Kepler conjecture}\label{sec:p3-hales}
The comparison rests on published statements from Hales's proof of the Kepler conjecture \cite{Hal}. They are listed here in the form in which they are used, with the numbering of \cite{Hal}; no other property of the objects of that paper enters. The list of corrections in \cite[Sect.~9]{HalRev} refers to the pages of the version of the proof published in \emph{Discrete Comput.\ Geom.}\ in 2006. The one item of that list which we found to concern the wording of the cited statements is this: in \cite[Lemma~5.10]{Hal}, which is Lemma~7.10 of that version, the word ``$S$-system'' is a misprint for ``$Q$-system''. We did not match all other items of the list with the numbering of \cite{Hal}; none of them is described there as a correction to the content of \textup{(K1)--(K6)}. No numerical evaluation of a score is used, and no statement about the density of packings. What is needed are the \emph{local} theorems: a statement about the maximal average density alone would give no pointwise conclusion.

Hales's unit of length is twice the contact length. \emph{In this subsection, and only here, lengths are in Hales's units}, in which the points of a packing are at mutual distance at least two.

\paragraph{Packings, simplices, cells} A \emph{packing} is a set $\Lambda\subset\R^3$ whose points are at mutual distance at least $2$. It is \emph{saturated} if every point of $\R^3$ is at distance less than $2$ from $\Lambda$. Let $t_0=1.255$. Three points of $\Lambda$ form a \emph{quasi-regular triangle}, and four points a \emph{quasi-regular tetrahedron}, if their mutual distances are at most $2t_0$. Four points form a \emph{quarter} if one of their six distances lies in $[2t_0,\sqrt8]$ and the five others lie in $[2,2t_0]$; the long edge is the \emph{diagonal}, and the quarter is \emph{strict} if the length of the diagonal lies in $(2t_0,\sqrt8)$ \cite[Defs.~2.2, 2.3]{Hal}. For a simplex $S$ with a vertex $w$ let $\operatorname{sol}(S,w)$ be the solid angle of $S$ at $w$, and $\mathrm{VC}(S,w)$ the set of the points of $S$ that are closer to $w$ than to the other three vertices \cite[Sect.~5.1, Def.~5.5]{Hal}; the four sets $\mathrm{VC}(S,w)$ cover $S$ up to a null set. The Voronoi cell of $w\in\Lambda$ is $\Omega(w)$.
\begin{enumerate}[label=\textup{(K\arabic*)}]
\item \emph{The $Q$-system} \cite[Def.~2.8, Thm.~2.9]{Hal}. Every saturated packing $\Lambda$ has a distinguished set $\mathcal Q(\Lambda)$ of simplices with vertices in $\Lambda$. It contains all quasi-regular tetrahedra, its other members are strict quarters, and distinct members have disjoint interiors.
\item \emph{Barriers and $V$-cells} \cite[Defs.~3.2, 3.4--3.6, Rem.~3.7, Lemmas~3.8, 3.9]{Hal}. A \emph{barrier} is a triangle with vertices in $\Lambda$ that is quasi-regular or a face of a member of $\mathcal Q(\Lambda)$. A point $w\in\Lambda$ is \emph{obstructed} at $x\in\R^3$ if the segment $[x,w]$ passes through the relative interior of a barrier. Let $I_w$ be the cube of side $4$ with centre $w$ and edges parallel to the coordinate axes, and $\Lambda_x$ the set of the points $w\in\Lambda$ with $x\in I_w$ that are not obstructed at $x$. Let $\phi(x)$ be the point of $\Lambda_x$ nearest to $x$ if $\Lambda_x\ne\emptyset$, and the point of $\Lambda$ nearest to $x$ otherwise; it is defined outside the null set of the points equidistant from two points of $\Lambda$. The \emph{$V$-cell} $\mathrm{VC}(w)$ is the closure of $\phi^{-1}(w)$. Then $\Omega(w)\subset B(w,2)$ and $\mathrm{VC}(w)\subset I_w\subset B(w,2\sqrt3)$; the $V$-cells cover $\R^3$, their interiors are pairwise disjoint, and each of them is the closure of its interior and a finite union of convex polyhedra.
\item \emph{Simplices and $V$-cells} \cite[Lemma~3.28]{Hal}. A point in the interior of a member $S$ of $\mathcal Q(\Lambda)$ that lies on no bisector plane of an edge of $S$ belongs to the $V$-cell of the vertex of $S$ nearest to it.
\end{enumerate}
By (K2) the boundaries of the $V$-cells are null sets. So the $V$-cells, like the Voronoi cells, partition $\R^3$ up to null sets, and a point in the interior of one $V$-cell belongs to no other.

\paragraph{Scores} Let
\[
 \delta_{\rm oct}=\frac{12\arccos(1/\sqrt3)-3\pi}{\sqrt8}=0.7209\ldots,\qquad\mathrm{pt}=4\arctan\frac{\sqrt2}5-\frac\pi3=0.0553\ldots .
\]
Three elementary identities are used:
\begin{equation}\label{eq:p3-ids}
\begin{gathered}
 8\,\mathrm{pt}=\frac{16\pi}3-16\sqrt2\,\delta_{\rm oct},\qquad
 4\arccos\big(-\tfrac13\big)-2\pi=\frac{4\sqrt2}3\,\delta_{\rm oct},\\
 \mathrm{pt}=-\frac{2\sqrt2}3\,\delta_{\rm oct}+\frac43\Big(3\arccos\frac13-\pi\Big).
\end{gathered}
\end{equation}
With $\theta=\arccos(1/\sqrt3)$, so that $\tan\theta=\sqrt2$, they are equivalent to $3\theta=\pi-\arctan(\sqrt2/5)$, to $2\theta=\arccos(-\frac13)$ and to $\arccos\frac13-\theta=\arctan(\sqrt2/5)$, which follow from $\tan3\theta=(3\sqrt2-2\sqrt2)/(1-6)$, from $\cos2\theta=\frac23-1$ and from $\tan(\arccos\frac13-\theta)=(2\sqrt2-\sqrt2)/(1+4)$. In the second identity $4\arccos(-\frac13)-2\pi$ is the solid angle of the regular octahedron at a vertex, and $8\sqrt2/3$ is its volume for the edge $2$; so $\delta_{\rm oct}$ is the fraction of that octahedron covered by the unit balls about its six vertices. In the third, $3\arccos\frac13-\pi$ is the solid angle of the regular tetrahedron and $2\sqrt2/3$ its volume for the edge $2$.
\begin{enumerate}[label=\textup{(K\arabic*)},resume]
\item \emph{Scores of simplices} \cite[Def.~5.8, (5.5), Lemmas~5.10, 6.10, 6.12]{Hal}. To every $S\in\mathcal Q(\Lambda)$ and every vertex $w$ of $S$ a real number $\sigma(S,w)$ is attached, the \emph{score}. (It is written $\sigma(S,c,w)$ in \cite{Hal}, where $c$ is a combinatorial datum of $S$ in $\Lambda$, its context.) With
\[
 A_1(S,w)=-\vol\mathrm{VC}(S,w)+\frac{\operatorname{sol}(S,w)}{3\,\delta_{\rm oct}}-\frac{\sigma(S,w)}{4\,\delta_{\rm oct}}
\]
the following holds.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\sum_wA_1(S,w)=0$, the sum being over the four vertices of $S$.
\item If $S$ is a quasi-regular tetrahedron of circumradius less than $1.41$, then $\sigma(S,w)$ is the same number for the four vertices $w$.
\item $\sigma(S,w)\le\mathrm{pt}$ if $S$ is a quasi-regular tetrahedron, and $\sigma(S,w)\le0$ if $S$ is a quarter; both hold for each of the four vertices $w$, and they are used below in this form.
\end{enumerate}
\item \emph{Scores of stars} \cite[Defs.~4.1, 4.2, Sect.~4.3, Lemmas~4.6, 5.9, (5.2), Def.~5.12, Thms.~1.7, 1.9]{Hal}. There are a compact space $\mathrm{DS}$ and a continuous function $\sigma\colon\mathrm{DS}\to\R$ with the following properties. A point of $\mathrm{DS}$ is a pair $(\mathsf f,\mathsf t)$ of a map $\mathsf f$ from a finite index set into the ball $B(0,2\sqrt2+4\sqrt3)$ and a datum $\mathsf t$ from a discrete set; a sequence $(\mathsf f_k,\mathsf t_k)$ converges to $(\mathsf f,\mathsf t)$ if and only if eventually $\mathsf t_k=\mathsf t$, the index sets agree, and $\mathsf f_k\to\mathsf f$ pointwise. For a saturated packing $\Lambda$ and $w\in\Lambda$ there is a point $D(w,\Lambda)=(\mathsf f,\mathsf t)$ of $\mathrm{DS}$, the \emph{decomposition star}, for which the values of $\mathsf f$ are the points $w'-w$, $w'\in\Lambda$, of that ball, and
\[
 \sigma\big(D(w,\Lambda)\big)=\frac{16\pi}3-4\,\delta_{\rm oct}\Big(\vol\mathrm{VC}(w)+\sum_{S\in\mathcal Q(\Lambda),\,S\ni w}A_1(S,w)\Big).
\]
On $\mathrm{DS}$, $\sigma\le8\,\mathrm{pt}$. If $\sigma(\mathsf f,\mathsf t)=8\,\mathrm{pt}$, then exactly twelve values of $\mathsf f$ have length in $(0,2t_0]$, and these have length $2$: up to an orthogonal transformation they are the vectors from the centre of a ball to the centres of the twelve balls touching it in the face-centred cubic packing or in the hexagonal close packing.
\item \emph{Standard regions} \cite[Def.~3.24, Lemmas~3.25, 3.26, Defs.~5.15, 5.16, Lemmas~5.17, 6.28]{Hal}. Let $w\in\Lambda$ and let $U(w)$ be the set of the points $u\in\Lambda$ with $0<|u-w|\le2t_0$. On the unit sphere about $w$ join the radial projections of $u_1,u_2\in U(w)$ by the shorter great arc whenever $|u_1-u_2|\le2t_0$. These arcs meet only at end points. The closures of the components of the complement of their union are the \emph{standard regions} of $w$. For a standard region $R$ let $\operatorname{cone}(R)$ be the cone over $R$ with apex $w$, $\operatorname{sol}(R)$ the area of $R$, and
\[
 \sigma_R=4\Big(-\delta_{\rm oct}\vol\big(\mathrm{VC}(w)\cap\operatorname{cone}(R)\big)+\frac{\operatorname{sol}(R)}3\Big)-4\,\delta_{\rm oct}\sum_SA_1(S,w),
\]
where the sum is over the members $S$ of $\mathcal Q(\Lambda)$ with vertex $w$ that are contained in $\operatorname{cone}(R)$; every member of $\mathcal Q(\Lambda)$ with vertex $w$ is contained in the cone of one standard region. Then $\sigma(D(w,\Lambda))=\sum_R\sigma_R$, and $\sigma_R\le0$ for every standard region that is not bounded by exactly three of the arcs.
\end{enumerate}
Two consequences of (K4) are used repeatedly. Summing the definition of $A_1$ over the vertices of $S\in\mathcal Q(\Lambda)$ and using (i),
\begin{equation}\label{eq:p3-G}
 \sum_w\sigma(S,w)=\mathsf G(S):=-4\,\delta_{\rm oct}\vol(S)+\frac43\sum_w\operatorname{sol}(S,w).
\end{equation}
The right-hand side is a smooth function of the vertices of a nondegenerate simplex. By (ii), $\sigma(S,w)=\frac14\mathsf G(S)$ for a quasi-regular tetrahedron of circumradius less than $1.41$. By (iii), for a quarter $\mathsf G(S)\le\sigma(S,w)\le0$, and for a quasi-regular tetrahedron $\mathsf G(S)-3\,\mathrm{pt}\le\sigma(S,w)\le\mathrm{pt}$. The edges of the members of $\mathcal Q(\Lambda)$ have length at most $\sqrt8$, so their volumes are bounded, and
\begin{equation}\label{eq:p3-A1bound}
 |\sigma(S,w)|\le C,\qquad|A_1(S,w)|\le C\qquad\text{for all }S\in\mathcal Q(\Lambda)\text{ and all vertices }w,
\end{equation}
with an absolute constant $C$.
\checked{The items \textup{(K1)--(K6)} were read in the published paper \cite{Hal}, in the copy on the web site of the journal, and the corrections in \cite[Sect.~9]{HalRev}. The reading was done by machine extraction of the text, queried several times with consistent answers, not from a printed copy; a reader who wishes to check the application should compare the six items with the original. In \cite[Lemmas~6.10, 6.12]{Hal} the scores are written $\sigma(S)$ and $\sigma(Q)$, with the convention of \cite[Def.~5.8]{Hal} that the context and the vertex are understood. The proof of Lemma~6.12 there treats the quarters whose distinguished vertex lies on the diagonal and those for which it does not; item (iii) is the statement for an arbitrary vertex. In \textup{(K5)}, the compactness of $\mathrm{DS}$ is asserted in \cite[Sect.~4.2]{Hal} with a short justification, and the continuity of $\sigma$ is the content of \cite[Sect.~4.3, Lemmas~4.6, 5.9]{Hal}; strictly, the points of $\mathrm{DS}$ are classes of the pairs $(\mathsf f,\mathsf t)$ under renumbering of the index set, which does not affect the statements used. The formal verification of the Kepler conjecture \cite{HalF} follows a different text, in which space is partitioned differently; so the items \textup{(K4)(iii)}, \textup{(K5)} and \textup{(K6)} rest on the proof published in \cite{Hal} and its computer calculations, not on the formal verification. The identities \eqref{eq:p3-ids} and the values of the two constants are confirmed numerically in \cref{app:comp}. Goel \cite[footnote~2]{Goel} reports three misprints in the definitions of \cite{Hal}, which are corrected in the Lean text that accompanies his preprint. The list given there was not available for this edition; so we cannot say whether one of them concerns a definition recalled above, and a reader who compares the six items with the original should consult it. The constants and signs in \textup{(K4)--(K6)} pass three tests. For the regular tetrahedron of edge $2$, (i), (ii) and the definition of $A_1$ give $A_1=0$ and, by the third identity in \eqref{eq:p3-ids}, the score $\mathrm{pt}$, the extreme value in (iii). In the face-centred cubic packing $\mathcal Q(\Lambda)$ consists of these tetrahedra, and the $V$-cell of a point is its Voronoi cell, of volume $4\sqrt2$; so the formula in \textup{(K5)} gives $\frac{16\pi}3-16\sqrt2\,\delta_{\rm oct}=8\,\mathrm{pt}$, the extreme value there. The formulas for $\sigma_R$ in \textup{(K6)} add up to the formula for $\sigma(D(w,\Lambda))$ in \textup{(K5)}.}

From here on lengths are again in contact units.

\subsection{The two ideal stars}\label{sec:p3-stars}
Let
\[
 \mathsf S_{\rm c}=\big\{(\pm1,\pm1,0),\ (\pm1,0,\pm1),\ (0,\pm1,\pm1)\big\}/\sqrt2 ,
\]
and, with $e_k=(\cos\frac{k\pi}3,\sin\frac{k\pi}3,0)$ for $k\in\Z/6$, $\gamma_m=\frac13(e_{2m}+e_{2m+1})$ for $m\in\Z/3$ and $e_z=(0,0,1)$,
\[
 \mathsf S_{\rm h}=\{e_0,\dots,e_5\}\cup\{u_m^+,u_m^-:\ m\in\Z/3\},\qquad u_m^\pm=\gamma_m\pm\sqrt{\tfrac23}\,e_z .
\]
These are the sets of the vectors from a point to its twelve neighbours in the lattice $L$ and in the hexagonal close packing; note $|\gamma_m|=1/\sqrt3$. An \emph{ideal star} is a set $Q\mathsf S_{\rm c}$ or $Q\mathsf S_{\rm h}$ with $Q\in\mathrm O(3)$, of \emph{cubic} or of \emph{hexagonal type}; as both sets are invariant under a reflection, $Q$ may be taken to be a rotation. The elements of a star are its \emph{spokes}; two spokes are \emph{adjacent} if their distance is one, that is, if their scalar product is $\frac12$. A plane through the origin is a \emph{hexagonal plane} of a star if it contains six spokes which are the vertices of a regular hexagon.
\begin{lemma}[Ideal stars \stR]\label{lem:p3-stars}
Let $\mathsf S$ be $\mathsf S_{\rm c}$ or $\mathsf S_{\rm h}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every spoke is adjacent to exactly four spokes, and two distinct spokes that are not adjacent have scalar product at most $0$, that is, distance at least $\sqrt2$. Moreover $\sum_{u\in\mathsf S}u\otimes u=4I$. The star $\mathsf S_{\rm h}$ contains two spokes at distance $\sqrt{8/3}$, and $\mathsf S_{\rm c}$ does not.
\item $\mathsf S_{\rm c}$ has four hexagonal planes, the planes orthogonal to the vectors $(\pm1,\pm1,\pm1)$, and every pair of adjacent spokes lies in one of them. $\mathsf S_{\rm h}$ has one hexagonal plane, the plane $e_z^\perp$. Let $w_0,\dots,w_5$ be the spokes in a hexagonal plane, in cyclic order, $n$ a unit normal of the plane and $g_k=\frac13(w_k+w_{k+1})$ the centres of the triangles $0,w_k,w_{k+1}$. Then the six other spokes are $g_k+\sqrt{2/3}\,n$ for the three indices $k$ of one parity and $g_k-\sqrt{2/3}\,n$ for three indices $k$ of one parity: of the other parity for $\mathsf S_{\rm c}$, and of the same parity for $\mathsf S_{\rm h}$.
\item Two adjacent spokes have exactly one common adjacent spoke, with these exceptions in $\mathsf S_{\rm h}$: the pairs $e_{2m},e_{2m+1}$ have two, namely $u_m^+$ and $u_m^-$, and the pairs $e_{2m+1},e_{2m+2}$ have none.
\item If $Q\in\mathrm O(3)$ and $Q\mathsf S_{\rm c}$ contains a spoke $w$ of $\mathsf S_{\rm c}$ together with the four spokes of $\mathsf S_{\rm c}$ adjacent to $w$, then $Q\mathsf S_{\rm c}=\mathsf S_{\rm c}$.
\item \textup{(Supporting inequality.)} Every unit vector has scalar product at least $1/\sqrt2$ with some spoke. Consequently, if $Y\subset\R^3$ is $1$-separated, $\{u_j\}$ is an ideal star, and $y,y_1,\dots,y_{12}\in Y$ satisfy $|y_j-y-u_j|\le\eps\le\frac1{20}$, then $y_1,\dots,y_{12}$ are the only points of $Y\setminus\{y\}$ within $1.255$ of $y$. In particular, a star that is $\eps$-ideal in the sense defined below is $\eps'$-ideal for $\eps\le\eps'\le\frac18$ if $\eps\le\frac1{20}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The group of the signed permutations of the coordinates preserves $\mathsf S_{\rm c}$ and is transitive on it. The scalar products of $(1,1,0)/\sqrt2$ with the other spokes are $\frac12$ for $(1,0,\pm1)/\sqrt2$ and $(0,1,\pm1)/\sqrt2$, zero for $\pm(1,-1,0)/\sqrt2$, $-\frac12$ for $(-1,0,\pm1)/\sqrt2$ and $(0,-1,\pm1)/\sqrt2$, and $-1$ for the opposite spoke. For $\mathsf S_{\rm h}$, which is invariant under the rotation by $2\pi/3$ about $e_z$, under $z\mapsto-z$ and under the reflection that exchanges $e_0$ and $e_1$, it suffices to consider $e_0$, $e_1$ and $u_0^+$. The spokes $u_m^\pm$ have the horizontal parts $(\cos\varphi_m,\sin\varphi_m)/\sqrt3$ with $\varphi_m=\frac\pi6+\frac{2\pi m}3$. Hence $e_k\cdot u_m^\pm=\cos(\frac{k\pi}3-\varphi_m)/\sqrt3\in\{\pm\frac12,0\}$, with the value $\frac12$ exactly for $k\in\{2m,2m+1\}$; $e_k\cdot e_l=\cos\frac{(k-l)\pi}3$; $u_m^\pm\cdot u_{m'}^\pm=\frac13\cos\frac{2\pi}3+\frac23=\frac12$ for $m\ne m'$; $u_m^+\cdot u_m^-=-\frac13$; and $u_m^+\cdot u_{m'}^-=-\frac16-\frac23$ for $m\ne m'$. So the spokes adjacent to $e_{2m}$ are $e_{2m\pm1},u_m^\pm$, those adjacent to $e_{2m+1}$ are $e_{2m},e_{2m+2},u_m^\pm$, and those adjacent to $u_m^+$ are $u_{m\pm1}^+,e_{2m},e_{2m+1}$; all other scalar products are at most zero. The scalar product $-\frac13$ is the distance $\sqrt{8/3}$, which does not occur in $\mathsf S_{\rm c}$. For the sum of the squares: for $\mathsf S_{\rm c}$ the matrix commutes with the signed permutations and has trace $12$; for $\mathsf S_{\rm h}$ the hexagon contributes $3(I-e_z\otimes e_z)$ and the six other spokes contribute $6\cdot\frac13\cdot\frac12(I-e_z\otimes e_z)+6\cdot\frac23\,e_z\otimes e_z$.

(b) A regular hexagon with centre $0$ consists of three pairs of opposite points. By (a) the only spokes of $\mathsf S_{\rm h}$ whose opposite is a spoke are the $e_k$; so $e_z^\perp$ is the only hexagonal plane, and the description of the other spokes is the definition of $u_m^\pm$, with $n=e_z$ and $g_{2m}=\gamma_m$. In $\mathsf S_{\rm c}$ let $a,b$ be adjacent spokes. Then $a-b$ is a spoke: for $a=(1,1,0)/\sqrt2$ and $b=(1,0,1)/\sqrt2$ this is $(0,1,-1)/\sqrt2$, and the stabiliser of $a$ in the group of signed permutations is transitive on the four spokes adjacent to $a$. So $\pm a,\pm b,\pm(a-b)$ are the vertices of a regular hexagon in the plane spanned by $a$ and $b$. In the example this plane is orthogonal to $(1,-1,-1)$; in general it is orthogonal to one of the vectors $(\pm1,\pm1,\pm1)$, which are permuted by the signed permutations. Conversely, a hexagonal plane contains two adjacent spokes, so it is one of these four planes; each of them contains exactly six spokes. For the plane with $n=(1,1,1)/\sqrt3$ the three spokes on the side of $n$ are $(1,1,0)/\sqrt2$ and its cyclic images, and $(1,1,0)/\sqrt2-\sqrt{2/3}\,n=(1,1,-2)/(3\sqrt2)=\frac13\big((1,0,-1)/\sqrt2+(0,1,-1)/\sqrt2\big)$ is the centre of a triangle of the hexagon; the three cyclic images are the centres of alternate triangles. The spokes on the other side are the opposites.

(c) In $\mathsf S_{\rm c}$ the spokes adjacent to $a=(1,1,0)/\sqrt2$ and to $b=(1,0,1)/\sqrt2$ are listed in (a); the only common one is $(0,1,1)/\sqrt2$. By the transitivity used in (b) this holds for all adjacent pairs. In $\mathsf S_{\rm h}$ there are four kinds of adjacent pairs up to the symmetries named in (a), and by the lists in (a): $e_{2m},e_{2m+1}$ have the common adjacent spokes $u_m^\pm$; $e_{2m+1},e_{2m+2}$ have none; $e_{2m},u_m^+$ have $e_{2m+1}$; and $u_m^+,u_{m+1}^+$ have $u_{m+2}^+$.

(d) We may assume $w=-(1,1,0)/\sqrt2$, with the adjacent spokes $(0,-1,\pm1)/\sqrt2$, $(-1,0,\pm1)/\sqrt2$. In $Q\mathsf S_{\rm c}$ these are a spoke and four spokes adjacent to it, hence, by (a), all the spokes adjacent to it. So there is a signed permutation $\mathsf g$ such that $\mathsf gQ^{-1}$ fixes $w$ and maps the set of the four spokes adjacent to $w$ onto itself. These four points are the vertices of a rectangle with the sides $1$ and $\sqrt2$ in a plane orthogonal to $w$. An orthogonal map that fixes $w$ and preserves the rectangle acts on that plane as one of the four symmetries of the rectangle, and each of these is induced by a signed permutation fixing $w$: the identity, $z\mapsto-z$, the exchange of the first two coordinates, and their product. As $w$ and the rectangle span $\R^3$, $\mathsf gQ^{-1}$ is a signed permutation, and so is $Q$.

(e) By (b) the star consists of the six vertices of a regular hexagon in a plane through the origin and of two triples on the two sides of it, whose points lie at the height $\sqrt{2/3}$ over the vertices of an equilateral triangle with the centre at the origin and circumradius $1/\sqrt3$. Let $w$ be a unit vector and $t$ the length of its component in that plane. Some vertex of the hexagon makes an angle of at most $\pi/6$ with this component, and some point of the triple on the side of $w$ has a horizontal part at an angle of at most $\pi/3$ from it. So the largest scalar product of $w$ with a spoke is at least
\[
 \max\Big\{\frac{\sqrt3}2\,t,\ \frac t{2\sqrt3}+\sqrt{\tfrac23}\sqrt{1-t^2}\Big\}\ \ge\ \frac1{\sqrt2} :
\]
the first term is at least $1/\sqrt2$ for $t\ge\sqrt{2/3}$, and the second is concave in $t$, equal to $\sqrt{2/3}$ at $t=0$ and to $1/\sqrt2$ at $t=\sqrt{2/3}$. Now let $z\in Y$ with $\varrho=|z-y|\in[1,1.255]$. There is $j$ with $|z-y-u_j|^2\le\varrho^2+1-\sqrt2\varrho\le1-1.255\,(\sqrt2-1.255)<0.81$, since $\varrho(\sqrt2-\varrho)$ is concave and at least $0.19$ at both ends of the interval. So $|z-y_j|\le0.9+\eps<1$, and $z=y_j$. The last assertion follows: the twelve points of an $\eps$-ideal star lie within $1+\eps$ of $y$, and no other point lies within $1.255$.
\end{proof}

\subsection{Local credit and absolute current}
Recall $v=1/\sqrt2$, the volume of the Voronoi cell of $L$. A \emph{Barlow packing} is a packing obtained by stacking triangular layers in the two possible ways (\cref{sec:p3-W2}). A \emph{two-way fit} of a set $Y$ of sites through the radius $\rho$ about $y\in Y$, with error $\xi$, is a Barlow packing $\Pi$ together with an injective map $\iota\colon Y\cap B(y,\rho)\to\Pi$ which moves every point by at most $\xi$ and whose image contains $\Pi\cap B(y,\rho-\xi)$. For a $1$-separated set $Y\subset\R^3$, a point $y\in Y$ and $\eps>0$, the star of $y$ in $Y$ is \emph{$\eps$-ideal} if exactly twelve points $y_j$ of $Y\setminus\{y\}$ lie within $1+\eps$ of $y$ and there is an ideal star $\{u_j\}$ with $|y_j-y-u_j|\le\eps$ in a suitable numbering.
\begin{lemma}[Local credit and absolute current \stR, given \textup{(K1)--(K6)}]\label{lem:p3-credit}
Let $0<\delta\le\frac18$. There are constants $\beta\in(0,1]$, depending on $\delta$, and $C<\infty$, $\eps_0\in(0,\frac18]$, $\xi_0>0$, which are absolute, with the following property. Let $Y_0\subset\R^3$ be $1$-separated and $3$-covering, and let $A_i$ be the Voronoi cells of its points $y_i$. There are numbers $B_{ij}=-B_{ji}$, which vanish unless $|y_i-y_j|\le11$ and satisfy $\sum_j|B_{ij}|\le C$, and numbers $c_i\ge0$, with
\begin{equation}\label{eq:p3-credit}
 |A_i|-v=c_i-\sum_jB_{ij}\qquad\text{for all }i,
\end{equation}
and such that the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Deficient stars.)} If the star of $y_i$ in $Y_0$ is not $\delta$-ideal, then $c_i\ge\beta$. In particular this holds if fewer than twelve points of $Y_0\setminus\{y_i\}$ lie within $1+\delta$ of $y_i$.
\item \textup{(Short spokes.)} If there are twelve points $y_j\in Y_0$ and an ideal star $\{u_j\}$ with $|y_j-y_i-u_j|\le\eps_0$, then $c_i\ge\frac{\sqrt2}{192}\sum_j(|y_j-y_i|-1)$, the sum being over these twelve points, and no other point of $Y_0\setminus\{y_i\}$ lies within $1.255$ of $y_i$.
\item \textup{(Absolute current.)} If $Y_0$ has a two-way fit with error $\xi\le\xi_0$ through the radius $8$ about $y_i$, then $\sum_j|B_{ij}|\le C\xi$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 0: saturation and units.} By Zorn's lemma $Y_0$ is contained in a maximal $1$-separated set $Y_1\subset\R^3$. A point at distance at least $1$ from $Y_1$ could be added, so $\Lambda=2Y_1$ is a saturated packing in the sense of \cref{sec:p3-hales}, and the statements \textup{(K1)--(K6)} apply to it. We translate them to contact units: lengths are divided by $2$ and volumes by $8$. For $y_i\in Y_1$ let $O_i$ be its Voronoi cell in $Y_1$ and $V^H_i=\frac12\mathrm{VC}(2y_i)$ its modified cell; let $\mathcal Q=\{\frac12S:S\in\mathcal Q(\Lambda)\}$, and for $S\in\mathcal Q$ with vertex $y_i$ let
\[
 a_{Si}=\tfrac18A_1(2S,2y_i),\qquad\sigma_i=\sigma\big(D(2y_i,\Lambda)\big).
\]
We write $i\in S$ if $y_i$ is a vertex of $S$. By (K2), $O_i\subset B(y_i,1)$ and $V^H_i\subset B(y_i,\sqrt3)$, and both families of cells partition $\R^3$ up to null sets. The members of $\mathcal Q$ have edges of length at most $\sqrt2$, and by \eqref{eq:p3-A1bound} the numbers $a_{Si}$ are bounded by an absolute constant. A ball of radius $t\ge1$ contains at most $(2t+1)^3$ points of a $1$-separated set, by disjoint balls of radius $\frac12$; so all sums over sites or simplices within a bounded distance of a site have a bounded number of terms.

\emph{Step 1: the credit on the saturated set.} By (K5) and the first identity in \eqref{eq:p3-ids}, in Hales's units,
\[
 8\,\mathrm{pt}-\sigma_i=4\,\delta_{\rm oct}\Big(\vol\mathrm{VC}(2y_i)+\sum_{S\ni2y_i}A_1(S,2y_i)-4\sqrt2\Big)\ \ge0 .
\]
Division by $32\,\delta_{\rm oct}$ gives, in contact units, where $4\sqrt2/8=v$,
\begin{equation}\label{eq:p3-p}
 p_i:=\frac{8\,\mathrm{pt}-\sigma_i}{32\,\delta_{\rm oct}}=|V^H_i|-v+\sum_{S\ni i}a_{Si}\ \ge0,\qquad\sum_{i\in S}a_{Si}=0\quad(S\in\mathcal Q).
\end{equation}
The second relation is (K4)(i).

\emph{Step 2: the current on the saturated set.} Let $t_{ih}=|O_i\cap V^H_h|$ and
\[
 B^1_{ih}=t_{hi}-t_{ih}+\frac14\sum_{S\supset\{i,h\}}(a_{Si}-a_{Sh}),\qquad B^1_{ii}=0,
\]
the sum being over the members of $\mathcal Q$ that have both $y_i$ and $y_h$ as vertices. This is antisymmetric. Since the cells $O_h$ and the cells $V^H_h$ both partition space, $\sum_ht_{hi}=|V^H_i|$ and $\sum_ht_{ih}=|O_i|$. A simplex $S\ni i$ has three further vertices $h$, and $\sum_{h\in S\setminus\{i\}}(a_{Si}-a_{Sh})=3a_{Si}+a_{Si}=4a_{Si}$ by the cancellation in \eqref{eq:p3-p}; so the last term of $B^1$ has the row sum $\sum_{S\ni i}a_{Si}$. With \eqref{eq:p3-p},
\begin{equation}\label{eq:p3-O}
 |O_i|=v+p_i-\sum_hB^1_{ih}.
\end{equation}
If $t_{ih}\ne0$, then $|y_i-y_h|\le1+\sqrt3$; if $y_i,y_h$ are vertices of a member of $\mathcal Q$, then $|y_i-y_h|\le\sqrt2$. So $B^1_{ih}=0$ unless $|y_i-y_h|<3$. Moreover
\[
 \sum_h|B^1_{ih}|\le|V^H_i|+|O_i|+\frac14\sum_{S\ni i}\sum_{h\in S\setminus\{i\}}\big(|a_{Si}|+|a_{Sh}|\big)\le C_B
\]
with an absolute constant $C_B$, by the bounds of Step~0.

\emph{Step 3: deficient stars.} For every $\delta\in(0,\frac18]$ there is $\gamma_\delta>0$ such that for $y_i\in Y_1$
\begin{equation}\label{eq:p3-stargap}
 p_i<\gamma_\delta\quad\Longrightarrow\quad\begin{minipage}[c]{0.62\textwidth}the star of $y_i$ in $Y_1$ is $\delta$-ideal, and its twelve points are the only points of $Y_1\setminus\{y_i\}$ within $1.255$ of $y_i$.\end{minipage}
\end{equation}
Otherwise there are saturated packings $\Lambda_k$ and points $w_k\in\Lambda_k$ with $\sigma(D(w_k,\Lambda_k))\to8\,\mathrm{pt}$ for which the conclusion fails. By (K5) a subsequence of the points $D(w_k,\Lambda_k)=(\mathsf f_k,\mathsf t_k)$ converges in $\mathrm{DS}$ to some $(\mathsf f,\mathsf t)$, and $\sigma(\mathsf f,\mathsf t)=8\,\mathrm{pt}$ by continuity. For large $k$ the index sets agree and $\mathsf f_k\to\mathsf f$ pointwise. The values of $\mathsf f_k$ are the points $w'-w_k$, one for each $w'\in\Lambda_k$ in the ball of (K5); they are $0$, for $w'=w_k$, and vectors of length at least $2$. So one value of $\mathsf f$ is zero and the others have length at least $2$. By (K5) exactly twelve of them have length at most $2t_0$, and these form the double $\{2u_j\}$ of an ideal star. The finitely many other values have length greater than $2t_0$, and so have the corresponding values of $\mathsf f_k$ for large $k$. Hence, in Hales's units and for large $k$, exactly twelve points of $\Lambda_k\setminus\{w_k\}$ lie within $2t_0$ of $w_k$, and they are within $2\delta$ of the points $w_k+2u_j$. In contact units this is the conclusion of \eqref{eq:p3-stargap}, since $1+\delta\le1.255$: a contradiction.

\emph{Step 4: short spokes.} Let $y_i\in Y_1$, and let $y_1,\dots,y_{12}\in Y_1$ and an ideal star $\{u_j\}$ satisfy $|y_j-y_i-u_j|\le\eps_0$. We show that, if $\eps_0$ is small enough, no other point of $Y_1\setminus\{y_i\}$ lies within $1.255$ of $y_i$, and
\begin{equation}\label{eq:p3-spokes}
 p_i\ \ge\ \frac{\sqrt2}{192}\sum_j\big(|y_j-y_i|-1\big).
\end{equation}
\emph{(i) The star through the cut-off.} By \cref{lem:p3-stars}(e), for $\eps_0\le\frac1{20}$ the points of $Y_1$ within $1.255$ of $y_i$ are $y_i$ and the twelve points $y_j$, which lie within $1+\eps_0$.

\emph{(ii) The standard regions.} By \cref{lem:p3-stars}(a), two distinct vectors of an ideal star are at distance $1$ or at distance at least $\sqrt2$. The $24$ pairs at distance one are the edges of the convex hull of the star, a polyhedron with eight triangular and six square faces which contains the origin in its interior; each of the twelve vertices belongs to exactly two triangles. (For $\mathsf S_{\rm c}$ this is the cuboctahedron. For $\mathsf S_{\rm h}$ the faces are, on each side of the equator, the triangle of the three spokes $u_m^\pm$, the three triangles $e_{2m},e_{2m+1},u_m^\pm$ and the three squares $e_{2m+1},e_{2m+2},u_{m+1}^\pm,u_m^\pm$.) For $2\eps_0<\min\{0.255,\sqrt2-1.255\}$ the pairs $y_j,y_{j'}$ at distance at most $1.255$ are exactly those with $|u_j-u_{j'}|=1$. Hence the arcs of (K6) at $y_i$ are the projections of the $24$ segments $[y_j,y_{j'}]$ with $|u_j-u_{j'}|=1$. By (K6) these arcs meet only at end points, so they are an embedding in the sphere of the graph $\mathsf G_*$ formed by the vertices and edges of the polyhedron. This graph is planar and $3$-connected (\cref{app:comp}), and by Whitney's theorem \cite[Sect.~4.3]{Die} the cycles that bound the faces are the same for all embeddings of such a graph in the sphere. For the projection of the polyhedron itself these are the boundaries of its faces. Hence the standard regions of $y_i$ are eight regions bounded by three arcs and six regions bounded by four arcs, and every $y_j$ is a corner of exactly two of the former. A region bounded by three arcs with the corners $a,b,c$ is one of the two sides of this cycle on the sphere, namely the side that contains none of the nine other projected points. For $\eps_0=0$ these nine points lie outside the projection of the triangle $[a,b,c]$, which is closed; so for small $\eps_0$ the region is the projection of the triangle $[a,b,c]$, and its cone is the cone over that triangle.

\emph{(iii) The triangular regions.} Let $R$ be a standard region bounded by the arcs between the projections of $y_a,y_b,y_c$, and $S$ the simplex with vertices $y_i,y_a,y_b,y_c$. Its six edges have length at most $1.255$, so it belongs to $\mathcal Q$ by (K1), and $\operatorname{cone}(R)$ is the cone over $S$ with apex $y_i$. Another member of $\mathcal Q$ with vertex $y_i$ in this cone would share interior points with $S$ near $y_i$; so $S$ is the only one. By (K6) and the definition of $A_1$, the solid angles cancelling, in Hales's units
\[
 \sigma_R=\sigma(2S,2y_i)+4\,\delta_{\rm oct}\Big(\vol\mathrm{VC}(2S,2y_i)-\vol\big(\mathrm{VC}(2y_i)\cap\operatorname{cone}(R)\big)\Big).
\]
The two volumes are equal. First, $V^H_i\cap S$ is, up to a null set, the set of the points of $S$ nearer to $y_i$ than to $y_a,y_b,y_c$: by (K3) these points belong to $V^H_i$, and the other points of the interior of $S$ belong, outside the bisector planes, to the cells $V^H_a,V^H_b,V^H_c$, which meet $V^H_i$ in null sets. Secondly, $V^H_i$ contains no point of the open cone beyond the face $y_ay_by_c$. Let $x=y_i+\sum_m\lambda_m(y_m-y_i)$ with $\lambda_m>0$, $m\in\{a,b,c\}$, and $\sum_m\lambda_m>1$. The segment $[x,y_i]$ crosses the relative interior of the triangle $y_ay_by_c$, which is quasi-regular, hence a barrier; so $y_i$ is obstructed at $x$. If nevertheless $\phi(x)=y_i$, then by the definition of $\phi$ in (K2) the set $\Lambda_x$ is empty and $y_i$ is the point of $Y_1$ nearest to $x$; in particular $|x-y_i|<1$. But for the regular tetrahedron with $y_i=0$ and unit edges, $|x|^2-|x-y_m|^2=2x\cdot y_m-1=\lambda_m+\sum_n\lambda_n-1$, and the largest of the three numbers is at least $\frac43\sum_n\lambda_n-1\ge\frac13$; for the simplex $S$ the largest of the numbers $|x-y_i|^2-|x-y_m|^2$ is at least $\frac13-C\eps_0>0$, because the $\lambda_m$ are bounded for $|x-y_i|<1$ and the vectors $y_m-y_i$ are within $\eps_0$ of those of a regular tetrahedron. So one of $y_a,y_b,y_c$ is nearer to $x$ than $y_i$, and $\phi(x)\ne y_i$. The open set of these points $x$ does not meet $\phi^{-1}(y_i)$, hence not its closure. Therefore $\sigma_R=\sigma(2S,2y_i)$. The circumradius of $2S$ is close to that of the regular tetrahedron of edge $2$, which is $\sqrt6/2<1.41$. By (K4)(ii) and \eqref{eq:p3-G},
\[
 \sigma_R=\tfrac14\mathsf G(2S)=-\delta_{\rm oct}\vol(2S)+\tfrac13\sum_w\operatorname{sol}(2S,w)=:\Gamma(x_1,\dots,x_6),
\]
a smooth function of the six edge lengths $x_e$ of $S$ near $(1,\dots,1)$. By the third identity in \eqref{eq:p3-ids}, $\Gamma(1,\dots,1)=\mathrm{pt}$. Under a dilation of $S$ by the factor $\lambda$ the solid angles are unchanged and the volume is multiplied by $\lambda^3$; the six partial derivatives of $\Gamma$ at $(1,\dots,1)$ are equal by symmetry. Hence each of them equals $\frac16\cdot(-3\,\delta_{\rm oct})\cdot\frac{2\sqrt2}3=-\frac{\sqrt2}3\,\delta_{\rm oct}$. There is $\eps_1>0$ such that all six partial derivatives are at most $-\frac{\sqrt2}6\,\delta_{\rm oct}$ in the box $|x_e-1|\le\eps_1$. Let $2\eps_0\le\eps_1$. All edges of $S$ have length at least one, and the segment from $(1,\dots,1)$ to $(x_e)$ lies in the box; so, dropping the three edges opposite to $y_i$,
\[
 \sigma_R\ \le\ \mathrm{pt}-\frac{\sqrt2}6\,\delta_{\rm oct}\sum_{m\in\{a,b,c\}}\big(|y_m-y_i|-1\big).
\]
\emph{(iv) Conclusion.} By (K6), $\sigma_i=\sum_R\sigma_R$, and the six regions bounded by four arcs contribute at most zero. Every $y_j$ is a corner of one of the eight triangular regions, so
\[
 \sigma_i\ \le\ 8\,\mathrm{pt}-\frac{\sqrt2}6\,\delta_{\rm oct}\sum_j\big(|y_j-y_i|-1\big),
\]
which is \eqref{eq:p3-spokes} by the definition of $p_i$.

\emph{Step 5: the current in a two-way fit of the saturated set.} Suppose that there are a Barlow packing $\Pi$ and an injective map $\iota\colon Y_1\cap B(y_i,7)\to\Pi$ which moves every point by at most $\xi$ and whose image contains $\Pi\cap B(y_i,7-\xi)$. We show that $\sum_h|B^1_{ih}|\le C\xi$ if $\xi\le\xi_0$.

\emph{(i) Simplices and barriers.} For $y,y'\in Y_1\cap B(y_i,7)$ the distances $|y-y'|$ and $|\iota y-\iota y'|$ differ by at most $2\xi$. By \cref{lem:p3-barlow-cells} the distances between the points of $\Pi$ which are smaller than $\sqrt{8/3}$ are $1$ and $\sqrt2$. Let $2\xi_0<\min\{0.255,\sqrt2-1.255,\sqrt{8/3}-\sqrt2\}$. Then a pair at distance at most $1.255$ has an image at distance $1$, and a pair at a distance in $[1.255,\sqrt2]$ has an image at distance $\sqrt2$. Consider the members of $\mathcal Q$ and the barriers with vertices in $B(y_i,6)$; by (K1) the former are quasi-regular tetrahedra or strict quarters, in contact units simplices with all edges at most $1.255$, respectively with one edge in $(1.255,\sqrt2)$ and five edges at most $1.255$.
\begin{itemize}[nosep]
\item The image of a quasi-regular tetrahedron consists of four points of $\Pi$ at mutual distance one. By \cref{lem:p3-barlow-cells} it is a regular tetrahedron of edge one.
\item The image of a quarter consists of two points $P,P'$ of $\Pi$ at distance $\sqrt2$ and two points at distance one from $P$, from $P'$ and from each other. By \cref{lem:p3-barlow-cells} the latter are two adjacent vertices of the regular octahedron with the diagonal $PP'$. So the image is congruent to the \emph{ideal quarter} with the vertices $\pm e_1/\sqrt2$, $e_2/\sqrt2$, $e_3/\sqrt2$.
\item A barrier is a quasi-regular triangle or a face of a member of $\mathcal Q$ by (K2). Its image is an equilateral triangle of side one, of circumradius $1/\sqrt3$, or, for a face of a quarter that contains the diagonal, a triangle with the sides $1,1,\sqrt2$, of circumradius $1/\sqrt2$.
\end{itemize}
In each case the vertices are within $\xi$ of the vertices of the image. The circumradius is a smooth function of the vertices of a nondegenerate triangle, so every barrier with vertices in $B(y_i,6)$ has circumradius at most $1/\sqrt2+C\xi$.

\emph{(ii) The adjustments.} Let $S\in\mathcal Q$ have its vertices in $B(y_i,6)$; we show $|a_{Sj}|\le C\xi$ for its four vertices. The volume of $\mathrm{VC}(S,w)$ is a Lipschitz function of the vertices near a nondegenerate simplex, since the set is cut out of a bounded region by seven planes which depend smoothly on the vertices; the solid angles and $\mathsf G$ are smooth. Let $S$ be a quasi-regular tetrahedron. Its circumradius is close to $\sqrt6/4$, so in Hales's units it is less than $1.41$, and by (K4)(ii) and \eqref{eq:p3-G}
\[
 A_1(2S,w)=-\vol\mathrm{VC}(2S,w)+\frac{\operatorname{sol}(2S,w)}{3\,\delta_{\rm oct}}-\frac{\mathsf G(2S)}{16\,\delta_{\rm oct}} .
\]
The right-hand side is a Lipschitz function of the vertices. It vanishes at the regular tetrahedron: there, by symmetry, the three terms do not depend on the vertex $w$, and their sum over the four vertices is $-\vol+\sum\operatorname{sol}/(3\delta_{\rm oct})-\mathsf G/(4\delta_{\rm oct})=0$. Hence $|a_{Sj}|\le C\xi$. Let $S$ be a quarter. By \eqref{eq:p3-G} and (K4)(iii), $|\sigma(2S,w)|\le|\mathsf G(2S)|$ for each vertex. At the ideal quarter $\mathsf G$ vanishes, and $\vol\mathrm{VC}=\operatorname{sol}/(3\delta_{\rm oct})$ at each vertex. To see this, take in Hales's units the octahedron with the vertices $\pm\sqrt2e_k$, of volume $8\sqrt2/3$ and with the solid angle $\frac{4\sqrt2}3\delta_{\rm oct}$ at each vertex by \eqref{eq:p3-ids}, and its quarter $\{x_2\ge0,\ x_3\ge0\}$, with the vertices $\pm\sqrt2e_1,\sqrt2e_2,\sqrt2e_3$. The vertex of the octahedron nearest to $x$ is the one for which the corresponding signed coordinate of $x$ is largest; in the quarter the vertices $-\sqrt2e_2$ and $-\sqrt2e_3$ are never nearer than $\sqrt2e_2$ and $\sqrt2e_3$. Divide the octahedron into six congruent pieces according to the nearest vertex, each of volume $\frac16\cdot\frac{8\sqrt2}3$. The four sets $\mathrm{VC}$ of the quarter are its intersections with the pieces of its four vertices, and by the symmetries $x_2\mapsto-x_2$, $x_3\mapsto-x_3$ they are the fractions $\frac14,\frac14,\frac12,\frac12$ of a piece; the solid angles of the quarter are the same fractions of $\frac{4\sqrt2}3\delta_{\rm oct}$. Thus $\vol\mathrm{VC}=\operatorname{sol}/(3\delta_{\rm oct})$ at each vertex, and $\mathsf G=-4\delta_{\rm oct}\cdot\frac{2\sqrt2}3+\frac43\cdot\frac32\cdot\frac{4\sqrt2}3\delta_{\rm oct}=0$. By the Lipschitz bounds, the three terms of $A_1(2S,w)$ add up to at most $C\xi$ in absolute value, and $|a_{Sj}|\le C\xi$.

\emph{(iii) Lost volume.} Let $y_h\in Y_1\cap B(y_i,3)$. A point $x\in O_h$ lies in $B(y_i,4)$; the point of $\Pi$ nearest to $x$ is within $1/\sqrt2$, the covering radius of a Barlow packing (\cref{sec:p3-W2}), and it is the image of a point of $Y_1$. So $O_h\subset B(y_h,1/\sqrt2+\xi)$. Let $x\in O_h$ lie outside the null sets of ties and outside the planes of the barriers with vertex $y_h$, and suppose $x\notin\phi^{-1}(y_h)$. Since $y_h$ is the point of $Y_1$ nearest to $x$ and $x\in B(y_h,1)$ lies in the cube of $y_h$, the definition of $\phi$ in (K2) shows that $y_h$ is obstructed at $x$: the segment $[x,y_h]$ meets the relative interior of a barrier at a point $y=\sum_m\gamma_mu_m$, where $u_m$ are the vertices of the barrier, $\gamma_m>0$ and $\sum_m\gamma_m=1$. No $u_m$ equals $y_h$, since $x$ is not in the plane of the barrier; so $|u_m-y_h|\ge1$. The vertices lie in $B(y_h,1+\sqrt2)\subset B(y_i,6)$. With $\mathsf c$ the circumcentre and $\mathsf R\le1/\sqrt2+C\xi$ the circumradius of the barrier,
\[
 |y-y_h|^2=\sum_m\gamma_m|u_m-y_h|^2-\sum_m\gamma_m|u_m-y|^2\ \ge\ 1-\big(\mathsf R^2-|y-\mathsf c|^2\big)\ \ge\ \tfrac12-C\xi .
\]
As $|x-y_h|\ge|y-y_h|$, the points of $O_h$ outside $V^H_h$ lie, up to a null set, in the shell $(\frac12-C\xi)^{1/2}\le|x-y_h|\le1/\sqrt2+\xi$, and
\[
 |O_h\setminus V^H_h|\le C\xi\qquad\text{for all }y_h\in Y_1\cap B(y_i,3).
\]
A point of $V^H_i\setminus O_i$ lies, up to a null set, in a cell $O_h$ with $h\ne i$ and $|y_h-y_i|\le1+\sqrt3$, and not in $V^H_h$, because the modified cells meet in null sets. So $|V^H_i\setminus O_i|\le\sum_{h}|O_h\setminus V^H_h|\le C\xi$, with boundedly many terms.

\emph{(iv) Conclusion.} Since $\sum_{h\ne i}t_{hi}=|V^H_i\setminus O_i|$ and $\sum_{h\ne i}t_{ih}=|O_i\setminus V^H_i|$, (iii) gives $\sum_h|t_{hi}-t_{ih}|\le C\xi$. The members of $\mathcal Q$ with vertex $y_i$ have their vertices in $B(y_i,\sqrt2)$, so the remaining part of the row is at most $C\xi$ by (ii).

\emph{Step 6: return to $Y_0$.} Let $F=Y_1\setminus Y_0$ be the set of the added points, and
\[
 T_{ih}=\frac{|A_i\cap O_h|}{|O_h|}\qquad(y_i\in Y_0,\ y_h\in Y_1).
\]
Each column sums to one, because the cells $A_i$ partition space. For $y_h\in Y_0$ the column is a coordinate vector, $T_{ih}=\delta_{ih}$: adding points shrinks Voronoi cells, so $O_h\subset A_h$. As $Y_0$ is $3$-covering, $A_i\subset B(y_i,3)$, and $T_{ih}=0$ unless $|y_i-y_h|\le4$. Since the cells $O_h$ partition space, $|A_i|=\sum_hT_{ih}|O_h|$, and by \eqref{eq:p3-O}
\[
 |A_i|-v=\sum_hT_{ih}p_h+v\sum_{h\in F}T_{ih}-\sum_jB^0_{ij},\qquad B^0_{ij}=\sum_{h,g}T_{ih}B^1_{hg}T_{jg} .
\]
Here we used $\sum_hT_{ih}=1+\sum_{h\in F}T_{ih}$ and, for the last term, that the columns of $T$ sum to one: $\sum_jB^0_{ij}=\sum_{h,g}T_{ih}B^1_{hg}$. All sums are finite. The matrix $B^0$ is antisymmetric, it vanishes unless $|y_i-y_j|<4+3+4$, and
\[
 \sum_j|B^0_{ij}|\le\sum_hT_{ih}\sum_g|B^1_{hg}|\le C_B\Big(1+\sum_{h\in F}T_{ih}\Big)\le C .
\]
The first term satisfies $\sum_hT_{ih}p_h\ge T_{ii}p_i=p_i$. The second term is the volume taken from the old cell by the added points; part of it is converted into a current. Let $\mathsf N$ be the set of the points $y_i\in Y_0$ with $p_i<\gamma_\delta$ whose star in $Y_0$ is not $\delta$-ideal. By \eqref{eq:p3-stargap} the star of such a point in $Y_1$ is $\delta$-ideal, and its twelve points are the only points of $Y_1\setminus\{y_i\}$ within $1+\delta$ of $y_i$. If all twelve belonged to $Y_0$, the star in $Y_0$ would be $\delta$-ideal. So one of them is an added point; choose one and call it $\nu(i)$, the point \emph{nominated} by $y_i$. It lies within $1+\delta$ of $y_i$. For $h\in F$ let $\mathsf n_h$ be the number of its nominators; it is at most $(13/4)^3$, the nominators being $1$-separated points of $B(y_h,\frac98)$. For $h\in F$ with $\mathsf n_h\ge1$ let $\omega^h_i=1/\mathsf n_h$ if $\nu(i)=h$ and $\omega^h_i=0$ otherwise, and
\[
 M^h_{ij}=v\big(\omega^h_iT_{jh}-T_{ih}\,\omega^h_j\big).
\]
This matrix is antisymmetric, and since $\sum_jT_{jh}=\sum_j\omega^h_j=1$ its row sums are $v(\omega^h_i-T_{ih})$; that is, $vT_{ih}=v\omega^h_i-\sum_jM^h_{ij}$. Put
\[
 c_i=\sum_hT_{ih}p_h+v\!\!\sum_{h\in F,\ \mathsf n_h=0}\!\!T_{ih}+v\!\!\sum_{h\in F,\ \mathsf n_h\ge1}\!\!\omega^h_i,\qquad B_{ij}=B^0_{ij}+\!\!\sum_{h\in F,\ \mathsf n_h\ge1}\!\!M^h_{ij}.
\]
Then $c_i\ge p_i\ge0$, $B$ is antisymmetric, and \eqref{eq:p3-credit} holds. If $M^h_{ij}\ne0$, then one of $y_i,y_j$ is within $1+\delta$ of $y_h$ and the other within $4$, so $|y_i-y_j|\le6$; and $\sum_j|M^h_{ij}|\le v(\omega^h_i+T_{ih})\le2v$, with boundedly many $h$ for each $i$. Hence $B$ vanishes unless $|y_i-y_j|\le11$, and its absolute row sums are bounded by an absolute constant.

\emph{(a)} Let the star of $y_i$ in $Y_0$ be not $\delta$-ideal. If $p_i\ge\gamma_\delta$, then $c_i\ge p_i\ge\gamma_\delta$. Otherwise $y_i\in\mathsf N$, and $c_i\ge v\,\omega^{\nu(i)}_i\ge v\,(4/13)^3$.

\emph{(b)} The hypothesis of Step~4 holds in $Y_1\supset Y_0$. So $c_i\ge p_i$ satisfies \eqref{eq:p3-spokes}, and no other point of $Y_1$, in particular of $Y_0$, lies within $1.255$ of $y_i$.

\emph{(c)} Let $(\Pi,\iota)$ be a two-way fit of $Y_0$ through the radius $8$ about $y_i$ with error $\xi\le\xi_0<\frac14$. A point $z\in B(y_i,7)$ has a point of $\Pi$ within $1/\sqrt2$, which lies in $B(y_i,8-\xi)$ and is therefore the image of a point of $Y_0$ within $1/\sqrt2+\xi<1$ of $z$. So $F$ does not meet $B(y_i,7)$, the restriction of $\iota$ to $Y_1\cap B(y_i,7)=Y_0\cap B(y_i,7)$ has the properties required in Step~5, and $\sum_g|B^1_{ig}|\le C\xi$. Moreover $T_{ih}=\delta_{ih}$ for all $h$, because $T_{ih}\ne0$ requires $|y_h-y_i|\le4$; and $\omega^h_i=0$ for all $h$, because $y_i$ nominates nobody. Hence $M^h_{ij}=0$ for all $j$ and $h$, $B_{ij}=B^0_{ij}=\sum_gB^1_{ig}T_{jg}$, and $\sum_j|B_{ij}|\le\sum_g|B^1_{ig}|\le C\xi$.

Thus (a) holds with $\beta=\min\{\gamma_\delta,\ v(4/13)^3\}$.
\end{proof}
\checked{The proof uses \textup{(K1)--(K6)}, \cref{lem:p3-stars,lem:p3-barlow-cells}, the covering radius of the Barlow packings, Whitney's theorem on the embeddings of $3$-connected planar graphs and Zorn's lemma, and nothing else from outside. The source \cite[Lemma~3.2]{OKU} argues along the same six steps; the differences are these. The bound for the adjustments in Step~2 and the estimate of the scores of quarters in Step~5 are obtained here from the single identity \eqref{eq:p3-G} and the sign statements (K4)(iii), so that no property of the scoring functions of \cite{Hal} beyond \textup{(K4)} is needed; in particular the branches of the definition of the score of a quarter are never distinguished. The identification of the score of a triangular region with the score of its tetrahedron in Step~4(iii) is derived from \textup{(K2)}, \textup{(K3)} and \textup{(K6)}; it is the case of an empty remainder of \cite[Lemma~5.18]{Hal}. The matrix identity of Step~6, which the source states without derivation, is derived from the fact that the columns of $T$ sum to one. The constants $\gamma_\delta$, $\eps_0$, $\eps_1$, $\xi_0$ and $C$ exist by compactness and continuity and are not computed. The derivative $-\frac{\sqrt2}3\delta_{\rm oct}$, the vanishing of $\mathsf G$ and of the adjustments at the ideal quarter, the supporting inequality and the combinatorics of the two ideal stars are confirmed numerically in \cref{app:comp}.}

\section{The weighted comparison II: recognition, charts and charges}\label{sec:p3-W2}
This section constructs the charges $q_i$ of \cref{thm:p3-W} and proves the part of the comparison that concerns the neighbourhood of the badly ordered sites. It follows \cite[Sect.~3.3, 3.4]{OKU}. The sites are those of the reduced set $Y$ of \cref{lem:p3-reduction}.

\subsection{Barlow packings and their cells}
Let $u,v_0$ be unit vectors in a plane at angle $\pi/3$ and $b_0=(u+v_0)/3$. A \emph{Barlow packing} consists of the translates of the triangular lattice $\Z u+\Z v_0$ to the heights $k\sqrt{2/3}$, $k\in\Z$, with horizontal offsets in $\{0,b_0,2b_0\}$ modulo the lattice, the offsets of successive layers being distinct; every image of such a set under an isometry of $\R^3$ is also called a Barlow packing. It is $1$-separated. A point of space is within $\frac12\sqrt{2/3}$ of a layer and its projection is within $1/\sqrt3$ of a lattice point, so the covering radius is at most $(\frac16+\frac13)^{1/2}=1/\sqrt2$. Three successive layers with three distinct offsets give the face-centred cubic star at the points of the middle layer, three layers with offsets of the form $\mathsf{ABA}$ the hexagonal one.
\begin{lemma}[Cells of a Barlow packing \stR]\label{lem:p3-barlow-cells}
In the slab between two successive layers, with offsets $0$ and $b_0$, consider the tetrahedron with vertices $0,u,v_0$ and the point over $b_0$, its image under $(z,t)\mapsto(b_0-z,\sqrt{2/3}-t)$, and the octahedron with lower vertices $u,v_0,u+v_0$ and upper vertices over $b_0,b_0+u,b_0+v_0$. They are regular with edge one, and their translates by $\Z u+\Z v_0$ tile the slab face to face. These cells are the Delaunay cells of the packing: the closed ball circumscribed to a cell, of squared radius $\frac38$ for a tetrahedron and $\frac12$ for an octahedron, contains no site other than the vertices of the cell. Each site of the packing belongs to eight tetrahedra and six octahedra, each contact to two tetrahedra and two octahedra. The sites at distance $\sqrt2$ from a site are the six opposite vertices of its octahedra; there are no other distances in $(1,\sqrt2)$ or in $(\sqrt2,\sqrt{8/3})$ between sites, and all squared distances lie in $\frac13\Z$. Four sites at mutual distance one are the vertices of a tetrahedron of the tiling. If $P,P'$ are sites at distance $\sqrt2$, the sites at distance one from both are the four other vertices of the octahedron with the diagonal $PP'$.
\end{lemma}
\begin{proof}
The point over $b_0$ is at squared distance $|b_0|^2+\frac23=\frac13+\frac23=1$ from $0$, and likewise from $u$ and $v_0$; this gives the regular tetrahedra. The six vertices of the third cell are at mutual distances $1$, except the three pairs of a lower vertex and the upper vertex that is not adjacent to it, which are at distance $\sqrt2$; it is a regular octahedron. The circumcentres lie over $b_0$ at a quarter of the height, at the image point, and over $2b_0$ at half the height, with squared circumradii $\frac38$, $\frac38$, $\frac12$. In each of the two layers exactly the listed vertices are at the least distance from the circumcentre, and the other layers are farther by their height. So the closed circumscribed balls contain no site other than the vertices, the three cells are Delaunay cells of the packing, and Delaunay cells meet face to face. Their volumes add up to $2\cdot\frac1{6\sqrt2}+\frac{\sqrt2}3=\frac1{\sqrt2}=\frac{\sqrt3}2\sqrt{\frac23}$, the volume of the slab over a period, so no gap remains. The counts follow by inspection. The basal edge from $0$ to $u$ lies, in this slab, in the first tetrahedron and in the octahedron translated by $-v_0$, and in one tetrahedron and one octahedron of the slab below. The sloping edge from $0$ to the point over $b_0$ lies in the first tetrahedron, in its image, and in the octahedra translated by $-u$ and by $-v_0$. The symmetries of the tiling of one slab, namely the translations, the rotation by $2\pi/3$ about the vertical axis through a site and the point reflection used above, carry every contact of the slab into one of these two, and every slab is congruent to this one by a translation or by a translation and the reflection $z\mapsto-z$ of the plane. The eight tetrahedra and six octahedra at a site are four and three in each of the two adjacent slabs: in the slab above the site $0$ these are the translates of the first tetrahedron by $0,-u,-v_0$, the image tetrahedron, and the translates of the octahedron by $-u,-v_0,-u-v_0$. A site of an adjacent layer has horizontal offset $b_0+au+cv_0$ with integers $a,c$, of squared length $A^2+AC+C^2$ with $A=a+\frac13$, $C=c+\frac13$, that is $\frac13,\frac43,\frac73,\dots$; with the squared height $\frac23$ this gives the squared distances $1,2,3,\dots$, the value $2$ being attained at three sites of each adjacent layer. Within a layer the squared distances are $1,3,4,\dots$; two layers apart the squared height is $\frac83$ and the squared horizontal distance is one of $0,1,3,4,\dots$ if the two offsets agree and one of $\frac13,\frac43,\frac73,\dots$ otherwise, so the squared distances are $\frac83,3,\frac{11}3,4,\dots$ and at least $\frac83$. All of them lie in $\frac13\Z$. The six sites at distance $\sqrt2$ from a site are the opposite vertices of its six octahedra: these are at distance $\sqrt2$, and two octahedra at the site with the same opposite vertex would have the same centre, hence the same circumscribed sphere, and would coincide.

\emph{Four sites at mutual distance one.} Sites at distance one lie in the same layer or in adjacent layers, and a layer contains no four points at mutual distance one. So the four sites lie in two adjacent layers. If three of them lie in one layer, they form a triangle of that layer and the fourth lies over its centre in the adjacent layer; this is a translate of the first tetrahedron or of its image. Two sites at distance one in one layer and two in the adjacent layer cannot be at mutual distance one: in the notation above, the sites of the upper layer at distance one from $0$ lie over $b_0,b_0-u,b_0-v_0$, those at distance one from $u$ over $b_0+u,b_0,b_0+u-v_0$, and only one site is common.

\emph{Common neighbours.} Let $|P-P'|=\sqrt2$; then $P'$ is the vertex opposite to $P$ in an octahedron of the tiling. A site at distance one from $P$ and from $P'$ is at distance $(1-\frac12)^{1/2}=1/\sqrt2$ from the midpoint, which is the centre of that octahedron. The sphere of radius $1/\sqrt2$ about the centre contains no sites but the six vertices.
\end{proof}

\subsection{From stars to layers}
\begin{proposition}[Stars determine a Barlow packing \stR]\label{prop:p3-layers}
Let $\Pi\subset\R^3$ be a nonempty $1$-separated set such that for every $y\in\Pi$ the set $\mathsf S(y)=\{z-y:\ z\in\Pi,\ |z-y|=1\}$ is an ideal star. Then $\Pi$ is a Barlow packing.
\end{proposition}
\begin{proof}
\emph{Step 1: a complete layer gives the packing.} Suppose that $\Pi$ contains a \emph{complete layer} $\mathcal L=y+\Z w_1+\Z w_2$, where $|w_1|=|w_2|=1$ and $w_1\cdot w_2=\frac12$. Let $n$ be a unit normal of its plane, $\mathsf h=\sqrt{2/3}$, and $g_0=\frac13(w_1+w_2)$. The triangles of the layer have their centres in the two classes $\mathcal L+g_0$ and $\mathcal L+2g_0$, and the two triangles with a common side belong to different classes, their centres being at distance $1/\sqrt3$. For $x\in\mathcal L$ the six points $x\pm w_1,x\pm w_2,x\pm(w_1-w_2)$ belong to $\Pi$, so the plane of the layer is a hexagonal plane of $\mathsf S(x)$. By \cref{lem:p3-stars}(b) the three spokes on the side of $n$ are $g+\mathsf hn$, where $x+g$ runs through the centres of the three triangles at $x$ of one class; call this class $\chi(x)$. If $x,x'\in\mathcal L$ are adjacent and $\chi(x)\ne\chi(x')$, then for the two triangles with the common side $[x,x']$, with centres $c,c'$, the points $c+\mathsf hn$ and $c'+\mathsf hn$ both belong to $\Pi$; they are at distance $1/\sqrt3<1$, which is impossible. So $\chi$ is constant on $\mathcal L$, and $\Pi$ contains the complete layer $\mathcal L+g+\mathsf hn$, with $g=g_0$ or $g=2g_0$. In the same way $\Pi$ contains a complete layer $\mathcal L+g'-\mathsf hn$ with $g'\in\{g_0,2g_0\}$. Repeating the argument with these layers gives complete layers $\mathcal L_k\subset\Pi$, $k\in\Z$, in the planes at the heights $k\mathsf h$, with $\mathcal L_0=\mathcal L$ and $\mathcal L_{k+1}=\mathcal L_k+g^{(k)}+\mathsf hn$, $g^{(k)}\in\{g_0,2g_0\}$; here the layer found below $\mathcal L_{k+1}$ is $\mathcal L_k$, because the three points of $\mathcal L_k$ at distance one from a point of $\mathcal L_{k+1}$ are its three spokes on that side. The union $\Pi'$ of the layers $\mathcal L_k$ is a Barlow packing, successive offsets differing by $g_0$ or $2g_0$ modulo $\Z w_1+\Z w_2$. Its covering radius is at most $1/\sqrt2$ (\cref{sec:p3-W2}), so every point of $\R^3$ is at distance less than one from $\Pi'$, and the $1$-separated set $\Pi\supset\Pi'$ equals $\Pi'$.

\emph{Step 2: a star of hexagonal type.} Let $\mathsf S(y)=Q\mathsf S_{\rm h}$ for some $y\in\Pi$; we may assume $y=0$ and $Q=I$. We claim that for every $k$ the star $\mathsf S(e_k)$ is of hexagonal type with the hexagonal plane $e_z^\perp$. Let $k\in\{2m,2m+1\}$ and let $a$ be the other one of the points $e_{2m},e_{2m+1}$. By \cref{lem:p3-stars}(c) the four points $0,a,u_m^+,u_m^-$ of $\Pi$ are at distance one from $e_k$, and $u_m^\pm$ are at distance one from $0$ and from $a$. So $-e_k$ and $a-e_k$ are adjacent spokes of $\mathsf S(e_k)$ with two common adjacent spokes, $u_m^\pm-e_k$. By \cref{lem:p3-stars}(c) this does not occur in a star of cubic type, and in a star of hexagonal type the two spokes lie in its hexagonal plane. As $-e_k$ and $a-e_k$ span $e_z^\perp$, the claim follows. Moreover the hexagonal plane of $\mathsf S(e_k)$ contains exactly six spokes, the vertices of a regular hexagon one of which is $-e_k$; so they are the six unit vectors of the lattice $\Z e_0+\Z e_1$. The same reasoning applies at $e_k$ in place of $0$, and by induction along the lattice every point $x$ of $\mathcal L=\Z e_0+\Z e_1$ belongs to $\Pi$, with $\mathsf S(x)$ of hexagonal type and hexagonal plane $e_z^\perp$. So $\Pi$ contains a complete layer, and Step~1 applies.

\emph{Step 3: all stars of cubic type.} Let $y\in\Pi$ with $\mathsf S(y)=Q\mathsf S_{\rm c}$; we may assume $y=0$ and $Q=I$. Let $w\in\mathsf S_{\rm c}$ and let $w_1,\dots,w_4$ be the spokes adjacent to $w$. The points $0,w_1,\dots,w_4$ of $\Pi$ are at distance one from $w$, so $-w$ and $w_k-w$ belong to $\mathsf S(w)$. These are the spoke $-w$ of $\mathsf S_{\rm c}$ and the four spokes of $\mathsf S_{\rm c}$ adjacent to it, as one checks for $w=(1,1,0)/\sqrt2$. By \cref{lem:p3-stars}(d), $\mathsf S(w)=\mathsf S_{\rm c}$. By induction along the lattice $L$, which is generated by $\mathsf S_{\rm c}$, every point of $L$ belongs to $\Pi$. The lattice $L$ contains the complete layer $\Z a+\Z b$ for two adjacent spokes $a,b$, and Step~1 applies.
\end{proof}

\subsection{Finite inference}
\begin{lemma}[Finite inference \stR]\label{lem:p3-inference}
For every radius $\rho\ge1$ and every tolerance $\eps\in(0,\frac14]$ there are an \emph{inference radius} $R_*\ge\rho$ and $\delta_*\in(0,\frac18]$ with the following property. Let $\Pi\subset\R^3$ be $1$-separated with $0\in\Pi$, and suppose that the star of every point of $\Pi\cap B(0,R_*)$ in $\Pi$ is $\delta_*$-ideal. Then $\Pi$ has a two-way fit through the radius $\rho$ about $0$ with error $\eps$.
\end{lemma}
\begin{proof}
If the statement fails for some $\rho$ and $\eps$, there are $1$-separated sets $\Pi_m\ni0$, $m\ge\max\{8,\rho\}$, without such a fit, such that the star of every point of $\Pi_m\cap B(0,m)$ is $\frac1m$-ideal.

\emph{A limit set.} Let $\mathfrak B$ be the countable family of the open balls with rational centres and radii. By a diagonal argument we may pass to a subsequence along which, for every $U\in\mathfrak B$, either $U\cap\Pi_m\ne\emptyset$ for all large $m$ or $U\cap\Pi_m=\emptyset$ for all large $m$. Let $\Pi_\infty$ be the set of the points $x$ such that every $U\in\mathfrak B$ containing $x$ meets $\Pi_m$ for all large $m$. Then: every $x\in\Pi_\infty$ is the limit of a sequence $x_m\in\Pi_m$; every limit of a sequence of points $x_m\in\Pi_m$, $m$ in a subsequence, belongs to $\Pi_\infty$; $0\in\Pi_\infty$; and $\Pi_\infty$ is $1$-separated, since two distinct points of it are limits of distinct points of $\Pi_m$. As a ball of radius $t$ contains at most $(2t+1)^3$ points of a $1$-separated set, it follows that for every $R$ and every $\eps'\in(0,\frac12)$, for large $m$, every point of $\Pi_\infty\cap B(0,R)$ has exactly one point of $\Pi_m$ within $\eps'$, and every point of $\Pi_m\cap B(0,R)$ has exactly one point of $\Pi_\infty$ within $\eps'$: otherwise points $x_m\in\Pi_m\cap B(0,R)$ at distance at least $\eps'$ from $\Pi_\infty$ would have a limit point, which belongs to $\Pi_\infty$.

\emph{The stars of the limit.} Let $y\in\Pi_\infty$ and $y_m\to y$, $y_m\in\Pi_m$. For large $m$ there are ideal stars $Q_m\mathsf S_m$, $\mathsf S_m\in\{\mathsf S_{\rm c},\mathsf S_{\rm h}\}$, and twelve points of $\Pi_m$ within $\frac1m$ of the points $y_m+Q_mu$, $u\in\mathsf S_m$. Along a subsequence $\mathsf S_m=\mathsf S$ is constant and $Q_m\to Q$, and the twelve points converge to the points $y+Qu$, which therefore belong to $\Pi_\infty$. By \cref{lem:p3-stars}(e), applied in $\Pi_\infty$ with $\eps=0$, a point $z\in\Pi_\infty$ with $|z-y|=1$ is one of the points $y+Qu$. So $\mathsf S(y)=Q\mathsf S$ is an ideal star. By \cref{prop:p3-layers}, $\Pi_\infty$ is a Barlow packing.

\emph{The fit.} Let $m$ be so large that every point of $\Pi_m\cap B(0,\rho)$ has exactly one point of $\Pi_\infty$ within $\eps$, and every point of $\Pi_\infty\cap B(0,\rho)$ has a point of $\Pi_m$ within $\eps$. Let $\iota(x)$ be the point of $\Pi_\infty$ within $\eps$ of $x\in\Pi_m\cap B(0,\rho)$. Then $\iota$ moves points by at most $\eps$; it is injective, because two points with the same image are within $2\eps<1$ of each other; and a point $\pi\in\Pi_\infty\cap B(0,\rho-\eps)$ has a point $x\in\Pi_m$ within $\eps$, which lies in $B(0,\rho)$ and has $\iota(x)=\pi$. So $(\Pi_\infty,\iota)$ is a two-way fit of $\Pi_m$ through the radius $\rho$ with error $\eps$, contrary to the choice of $\Pi_m$.
\end{proof}
\begin{remark}[The test by the number of contacts]\label{rem:p3-variant}
In \cite{OKU} a site is called deficient if it has fewer than twelve contacts, and the lemma is stated with the hypothesis that every point of $\Pi\cap B(0,R_*)$ has twelve points of $\Pi$ within $1+2\delta$. The limit set in the proof then has twelve points at distance one from each of its points, and one needs two further published theorems: that no point has a thirteenth \cite{SvW}, and that in a packing in which every point has twelve points at distance one these twelve form an ideal star at every point \cite[Thm.~1]{HalFT}. The latter was a conjecture of L.~Fejes T\'oth; its hypothesis concerns all points of the packing, as is the case for the limit set, and its proof in \cite{HalFT} relies on computer calculations and on an inequality whose proof is given elsewhere. The source records the present convention as a variant, in which a site is deficient unless its star passes the test of being nearly ideal, and notes that either convention may be used if it is fixed throughout. We use the variant: with it the inference rests on \cref{prop:p3-layers} alone, and the credit for the larger set of deficient sites is \cref{lem:p3-credit}(a).
\end{remark}

\subsection{Tables of distances}
\begin{lemma}[From a table to positions \stR]\label{lem:p3-table}
There are $\delta_{\mathsf T}>0$ and $C_{\mathsf T}\ge1$ with the following property. Let $\{u_1,\dots,u_{12}\}$ be an ideal star and $u_0=0$, and let $p_0,\dots,p_{12}\in\R^3$ satisfy $\big||p_a-p_b|-|u_a-u_b|\big|\le\delta'\le\delta_{\mathsf T}$ for all $0\le a,b\le12$. Then there is $Q\in\mathrm O(3)$ with $|p_a-p_0-Qu_a|\le C_{\mathsf T}\delta'$ for all $a$.
\end{lemma}
\begin{proof}
We may assume $p_0=0$ and that the star is $\mathsf S_{\rm c}$ or $\mathsf S_{\rm h}$. All distances are at most $3$, so $\big||p_a-p_b|^2-|u_a-u_b|^2\big|\le6\delta'$, and by polarisation $|p_a\cdot p_b-u_a\cdot u_b|\le9\delta'$ for $a,b\ge1$. Let $u_1,u_2,u_3$ be three linearly independent spokes, for instance $(1,1,0)/\sqrt2,(1,0,1)/\sqrt2,(0,1,1)/\sqrt2$, respectively $e_0,e_1,u_0^+$, and let $\mathsf U$ and $\mathsf P$ be the matrices with the columns $u_1,u_2,u_3$ and $p_1,p_2,p_3$. Then $\mathsf P^\top\mathsf P=\mathsf U^\top\mathsf U+\mathsf E_1$ with $|\mathsf E_1|\le C\delta'$, so $\tilde Q=\mathsf P\mathsf U^{-1}$ satisfies $\tilde Q^\top\tilde Q=I+\mathsf E_2$ with $|\mathsf E_2|\le C\delta'$. For small $\delta'$ the matrix $\tilde Q$ is invertible, $Q=\tilde Q(\tilde Q^\top\tilde Q)^{-1/2}$ is orthogonal, and $|Q-\tilde Q|\le C\delta'$. For every $a$ the vector $\mathsf P^\top p_a$ differs from $\mathsf U^\top u_a$ by at most $C\delta'$, and $\mathsf P^{-\top}\mathsf U^\top=\tilde Q^{-\top}=\tilde Q(\tilde Q^\top\tilde Q)^{-1}$. Hence $p_a=\tilde Q^{-\top}u_a+O(\delta')=Qu_a+O(\delta')$.
\end{proof}

\subsection{Reconstruction of distorted cells}\label{sec:p3-distorted}
A \emph{core} is a finite set $\mathcal K$ of cells of a Barlow packing $\Pi$, in the tiling of \cref{lem:p3-barlow-cells}, any two of which are joined by a chain of cells of $\mathcal K$ in which consecutive cells have a common two-dimensional face. Its union is $|\mathcal K|$. The \emph{edges} of a cell are the pairs of its vertices at distance one, six for a tetrahedron and twelve for an octahedron. For a map $p$ from the vertices of $\mathcal K$ into $\R^3$ let $\Phi_p\colon|\mathcal K|\to\R^3$ be the map which is affine on every tetrahedron of $\mathcal K$ with the values $p$ at the vertices and which, on an octahedron with centre $\mathsf m$, takes at $\mathsf m$ the mean of the values of $p$ at the six vertices and is affine on each of the eight simplices spanned by $\mathsf m$ and a face. All cells that meet an open ball form a core: two such cells have interior points in the ball, which can be chosen so that the segment between them avoids the edges of the tiling, and the consecutive cells along this segment have common faces.
\begin{lemma}[Distorted cells \stR]\label{lem:p3-distorted}
For every $\mathsf N$ there are $\eps_{\mathsf c}>0$, $C_{\mathsf c}<\infty$ and $\kappa_{\mathsf c}>0$ with the following property. Let $\mathcal K$ be a core of at most $\mathsf N$ cells of a Barlow packing $\Pi$, let $\Pi'$ be the set of the points of $\Pi$ within distance $2$ of $|\mathcal K|$, and let $p\colon\Pi'\to\R^3$ satisfy $|p_x-x|\le\eps_{\mathsf c}$ for all $x\in\Pi'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\mathsf E$ be the maximum of $\big||p_x-p_{x'}|-1\big|$ over the edges $\{x,x'\}$ of the cells of $\mathcal K$. There is a proper rigid motion $\mathsf g$ with $|p_x-\mathsf gx|\le C_{\mathsf c}\mathsf E$ for all vertices $x$ of $\mathcal K$.
\item The map $\Phi_p$ is continuous, $|\Phi_p-\mathrm{id}|\le\eps_{\mathsf c}$, and $\big|\Phi_p(x)-\Phi_p(y)-(x-y)\big|\le\frac12|x-y|$ whenever the segment $[x,y]$ lies in $|\mathcal K|$. If a ball $B(x_0,\rho)$ lies in $|\mathcal K|$, then $\Phi_p$ is injective on it and $\Phi_p(B(x_0,\rho))\supset B(x_0,\frac12\rho-\eps_{\mathsf c})$.
\item For every cell $\mathsf C$ of $\mathcal K$, every $x\in\Phi_p(\mathsf C)$ and every $y'\in\Pi'$ that is not a vertex of $\mathsf C$,
\[
 |x-p_{y'}|^2\ \ge\ \min_{y}|x-p_y|^2+\kappa_{\mathsf c},
\]
the minimum being over the vertices $y$ of $\mathsf C$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \emph{One cell.} Let $\mathsf C$ be a cell with $\mathsf n\in\{4,6\}$ vertices, $x_{\mathsf C}\in(\R^3)^{\mathsf n}$ the tuple of its vertices, and $\mathsf F$ the map which assigns to a tuple the lengths of the $3\mathsf n-6$ edges. It is invariant under rigid motions. By \cref{lem:p3-isostatic} the kernel of its differential at $x_{\mathsf C}$ is the six-dimensional space $\mathsf T$ of the infinitesimal rigid motions, the tangent space of the orbit of $x_{\mathsf C}$ under the proper motions. Let $\mathsf N=\mathsf T^\perp$. The restriction of $\mathsf F$ to $x_{\mathsf C}+\mathsf N$ has an invertible differential at $x_{\mathsf C}$, and so has the map $(\mathsf g,q)\mapsto\mathsf gq$ from the product of the group of proper motions and $x_{\mathsf C}+\mathsf N$ at $(\mathrm{id},x_{\mathsf C})$. By the inverse function theorem there are a neighbourhood of $x_{\mathsf C}$ and a constant $C_1$ such that every tuple $p$ in it is $\mathsf gq$ with $q\in x_{\mathsf C}+\mathsf N$ and $|q-x_{\mathsf C}|\le C_1|\mathsf F(q)-\mathsf F(x_{\mathsf C})|$; as $\mathsf F(q)=\mathsf F(p)$, the proper motion $\mathsf g=\mathsf g_{\mathsf C}$ satisfies $|p_x-\mathsf g_{\mathsf C}x|\le C_1\mathsf E$ at the vertices of $\mathsf C$. All tetrahedra, and all octahedra, of the tilings are congruent, so the neighbourhood and $C_1$ are absolute.

\emph{Two cells.} A proper motion $\mathsf h$ which moves the vertices $x_1,x_2,x_3$ of an equilateral triangle of side one by at most $t$ moves every point $x$ by at most $C(1+|x-x_1|)t$: its linear part $\mathsf R$ changes $a=x_2-x_1$ and $b=x_3-x_1$ by at most $2t$, and $a\times b$ by at most $4t$, because $\mathsf R(a\times b)=\mathsf Ra\times\mathsf Rb$. If $\mathsf C,\mathsf C'$ have a common face, then $\mathsf h=\mathsf g_{\mathsf C'}^{-1}\mathsf g_{\mathsf C}$ moves its three vertices by at most $2C_1\mathsf E$. Along a chain of at most $\mathsf N$ cells from a fixed cell $\mathsf C_0$, the motions $\mathsf g_{\mathsf C}$ and $\mathsf g=\mathsf g_{\mathsf C_0}$ therefore differ by at most $C_{\mathsf N}\mathsf E$ at the vertices of $\mathcal K$, whose diameter is at most $2\mathsf N$.

(b) Two cells meet in a common face, edge or vertex, and on a common triangular face both definitions interpolate the three values affinely; so $\Phi_p$ is continuous. On each simplex of the definition $\Phi_p-\mathrm{id}$ is affine with values of norm at most $\eps_{\mathsf c}$ at the four vertices; these simplices are congruent to finitely many, so the gradient of $\Phi_p-\mathrm{id}$ is at most $C\eps_{\mathsf c}\le\frac12$. Along a segment in $|\mathcal K|$ the map $\Phi_p-\mathrm{id}$ is continuous and piecewise affine, which gives the Lipschitz bound and the injectivity on balls. Let $w=\Phi_p-\mathrm{id}$ on $\overline B(x_0,\rho)$ and $|y-x_0|\le\frac12\rho-\eps_{\mathsf c}$. The map $x\mapsto y-w(x)$ is a contraction of $\overline B(x_0,\rho)$ into itself, since $|y-w(x)-x_0|\le|y-x_0|+|w(x_0)|+\frac12|x-x_0|\le\rho$; its fixed point satisfies $\Phi_p(x)=y$.

(c) \emph{Ideal positions.} Let $x=\sum_j\gamma_jy_j$ be a point of a cell $\mathsf C$ with vertices $y_j$, circumcentre $\mathsf c$ and circumradius $\mathsf R$, with weights $\gamma_j\ge0$, $\sum_j\gamma_j=1$, and let $m=\sum_j\gamma_j|y_j-x|^2=\mathsf R^2-|x-\mathsf c|^2$. Then $\min_j|y_j-x|^2\le m\le\mathsf R^2\le\frac12$ by \cref{lem:p3-barlow-cells}. For a point $y'$ of $\Pi$ that is not a vertex of $\mathsf C$, $\sum_j\gamma_j|y_j-y'|^2=|x-y'|^2+m$ and $|y_j-y'|\ge1$; hence
\[
 |x-y'|^2-\min_j|y_j-x|^2\ \ge\ 1-2m\ \ge\ 0 .
\]
Equality requires $m=\frac12$, that is, $\mathsf C$ is an octahedron and $x$ its centre, and $|x-y'|^2=\frac12$; but the sphere of radius $1/\sqrt2$ about the centre of an octahedron contains no sites except its vertices. So the left-hand side is positive on $\mathsf C$. Up to congruence there are finitely many configurations of a cell and of the points of a Barlow packing within distance $2$ of it, since they are determined by the offsets of boundedly many layers; for the points $y'$ farther than $2$ from $\mathsf C$ the left-hand side is at least $4-\frac12$. By compactness it is at least an absolute constant $\kappa_0>0$.

\emph{Distorted positions.} A point $x\in\Phi_p(\mathsf C)$ is within $\eps_{\mathsf c}$ of a point $\tilde x\in\mathsf C$. If $|\tilde x-y'|\ge2$ the assertion is clear, since $\min_y|x-p_y|\le1/\sqrt2+2\eps_{\mathsf c}$. Otherwise all distances involved are at most $3$, and the inequality holds for $x$ and the points $p_y$ with $\kappa_0-C\eps_{\mathsf c}\ge\frac12\kappa_0=:\kappa_{\mathsf c}$.
\end{proof}

\subsection{Constants, contacts, regular sites and marks}\label{sec:p3-marks}
The sites are those of $Y$, a $(1+\zeta)^{-1}$-separated and $2$-covering set in the space $(\mathsf M,d,\mu)$. We write $\hat\ell=(1+\zeta)\ell$ for the \emph{dilated} distances; between distinct sites they are at least one.

\paragraph{Contacts and regular sites} Let $\delta>0$. A pair $e=\{i,j\}$ of sites is a \emph{contact} if $\hat\ell_e\le1+\delta$. For a contact put
\[
 t_e=\hat\ell_e-1\in[0,\delta],\qquad d_e=\ell_e-1\in[-\zeta,\delta];\qquad t_e=d_e+\zeta(1+d_e),\quad|t_e-d_e|\le2\zeta .
\]
A site $i$ is \emph{regular} if it has exactly twelve contacts $\{i,j_a\}$, $1\le a\le12$, and there is an ideal star $\{u_a\}$ such that, with $j_0=i$ and $u_0=0$,
\begin{equation}\label{eq:p3-regular}
 \big|\hat\ell_{j_aj_b}-|u_a-u_b|\big|\le\delta\qquad\text{for all }0\le a,b\le12 .
\end{equation}
Otherwise $i$ is \emph{deficient}. The \emph{type} of a regular site, cubic or hexagonal, is that of the star; for $\delta\le\frac1{40}$ it is well defined, because the table of a star of hexagonal type contains the distance $\sqrt{8/3}$, which differs by more than $\frac1{20}$ from the distances $1,\sqrt2,\sqrt3,2$ that occur in a star of cubic type (proof of \cref{lem:p3-stars}(a)). This is the test of \cref{rem:p3-variant}.

\paragraph{Developments} Let $\omega$ be a window at a dyadic scale $D$ with error $\eta\le\frac18$, defined on a ball $B(i_0,\varkappa D)$ (\cref{sec:p3-W}). In this section $D=1$; larger scales are used in \cref{sec:p3-W3}. Put
\begin{equation}\label{eq:p3-dev}
 \eta'=\frac{2\eta}{1-\eta},\qquad\Psi=\frac{1+\zeta}{1-\eta}\,\omega,\qquad\text{so that}\qquad\hat\ell(x,y)\le|\Psi(x)-\Psi(y)|\le(1+\eta')\,\hat\ell(x,y).
\end{equation}
We call $\Psi$ the \emph{dilated development}. The developed sites $\Psi(j)$ form a $1$-separated set $\mathcal Y_\Psi$, and the image of $\Psi$ contains the ball of radius $\varkappa D/2$ about $\Psi(i_0)$.
\begin{lemma}[Regular sites in a development \stR]\label{lem:p3-regdev}
Let $\delta\le\delta_{\mathsf T}/2$, $2C_{\mathsf T}\delta\le\frac1{20}$ and $\eta'\le\delta/12$, and let $i$ be a site with $B(i,4)\subset B(i_0,\varkappa D)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $i$ is regular, then the star of $\Psi(i)$ in $\mathcal Y_\Psi$ is $2C_{\mathsf T}\delta$-ideal, with an ideal star of the type of $i$; its twelve points are the images of the twelve sites in contact with $i$, and no other point of $\mathcal Y_\Psi\setminus\{\Psi(i)\}$ lies within $1.255$ of $\Psi(i)$.
\item If the star of $\Psi(i)$ in $\mathcal Y_\Psi$ is $\frac\delta4$-ideal, then $i$ is regular.
\end{enumerate}
\end{lemma}
\begin{proof}
All sites $j$ with $\hat\ell_{ij}\le3$ lie in the domain of $\Psi$.

(i) By \eqref{eq:p3-regular} and \eqref{eq:p3-dev} the thirteen points $\Psi(j_a)$ have mutual distances within $\delta+3\eta'\le\frac54\delta$ of the numbers $|u_a-u_b|$. By \cref{lem:p3-table} there is an orthogonal $Q$ with $|\Psi(j_a)-\Psi(i)-Qu_a|\le\frac54C_{\mathsf T}\delta$. Here $u_a$ are the vectors of the ideal star in the table of $i$, which is of the type of $i$, and $\frac54C_{\mathsf T}\delta\le\frac1{20}$. By \cref{lem:p3-stars}(e) no other point of $\mathcal Y_\Psi$ lies within $1.255$ of $\Psi(i)$. So the star is $2C_{\mathsf T}\delta$-ideal.

(ii) Let $\Psi(j_a)$ be the twelve points of the star and $\{u_a\}$ the ideal star, with $|\Psi(j_a)-\Psi(i)-u_a|\le\delta/4$. The mutual distances of the thirteen developed points are within $\delta/2$ of the numbers $|u_a-u_b|$, and by \eqref{eq:p3-dev} the dilated distances $\hat\ell_{j_aj_b}$ are within $\delta/2+3\eta'\le\frac34\delta$ of them; this is \eqref{eq:p3-regular}. The pairs $\{i,j_a\}$ are contacts, since $\hat\ell_{ij_a}\le|\Psi(j_a)-\Psi(i)|\le1+\delta/4$. Another site $j$ with $\hat\ell_{ij}\le1+\delta$ would have $|\Psi(j)-\Psi(i)|\le(1+\delta)(1+\eta')\le1.255$, which contradicts \cref{lem:p3-stars}(e). So $i$ has exactly twelve contacts.
\end{proof}

\paragraph{The order of the constants} The constants of this section and the next are chosen in the following order. All of them are fixed before the exponent $s$, and none depends on the configuration.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item \emph{Absolute constants:} $\eps_0$, $\xi_0$ and $C$ from \cref{lem:p3-credit}; $\delta_{\mathsf T}$, $C_{\mathsf T}$ from \cref{lem:p3-table}; and $\eps_{\mathsf c}$, $C_{\mathsf c}$, $\kappa_{\mathsf c}$ from \cref{lem:p3-distorted} for the cores of all cells meeting a ball of radius $20$, whose number is bounded by an absolute constant; we may and do assume $\eps_{\mathsf c}\le\frac1{20}$ and $C_{\mathsf c}\ge1$. Further, the constants $\eps_\natural$, $\delta_\natural$ of the model cells (\cref{lem:p3-model}) and the number $\delta_\sharp$ of \eqref{eq:p3-deltasharp}; they are absolute as well and are defined in \cref{sec:p3-W3} without reference to the constants that follow.
\item \emph{The tolerance and the inference radius:} $\eps_{\rm fit}=\min\{\frac12\eps_0,\frac12\xi_0,\frac14\eps_{\mathsf c},\eps_\natural,10^{-2}\}$, and $R_*$, $\delta_*$ from \cref{lem:p3-inference} for the radius $\rho=14$ and the tolerance $\eps_{\rm fit}$.
\item \emph{The contact parameter} $\delta>0$, with $2C_{\mathsf T}\delta\le\min\{\delta_*,\eps_0,\frac1{20}\}$, $\delta\le\frac12\delta_{\mathsf T}$, $4C_{\mathsf c}\delta\le\xi_0$, $12\delta\le1$ and $\delta\le\delta_\sharp$. The last condition is used only in \cref{sec:p3-W3}.
\item \emph{The accuracy cut-off} $\eta_*=\delta/30$, so that $\eta'\le\delta/12$ for windows with error at most $\eta_*$.
\item \emph{The pruning parameter} $\zeta$ of \cref{lem:p3-reduction}, with $0<\zeta\le\min\{\frac14\delta,\frac1{28}\eps_{\mathsf c},\frac14\eps_\natural\}$; it is decreased in the conclusion of the proof.
\item \emph{Radii:} $R_0'=R_*+16$ and $r_0=R_*+60$.
\item \emph{The scale of the partition} $L_0\ge100$, chosen in the conclusion of the proof, and the padding $\varkappa=\varkappa_0\ge8L_0+2R_*+400$ of the windows, whose value is fixed in \eqref{eq:p3-bandconst}.
\end{enumerate}
The numbering is not in every case the order of the choices: in \cref{sec:p3-conclusion} the scale $L_0$ is fixed before $\zeta$. This is consistent, because the conditions on $L_0$ do not involve $\zeta$, and those on $\zeta$ involve only $\delta$, $\eps_{\mathsf c}$, $\eps_\natural$ and $K$.

\paragraph{Partition} Choose a maximal $L_0/2$-separated subfamily $\{i_\alpha\}$ of $Y$, let $\varphi_\alpha=(1-d(\cdot,i_\alpha)/L_0)_+$ and $\pi^\alpha=\varphi_\alpha/\sum_\beta\varphi_\beta$ on the sites. Every site is within $L_0/2$ of some $i_\alpha$, so $\sum_\beta\varphi_\beta\ge\frac12$. By \eqref{eq:p3-G2D} with $D=1$, $c=L_0/2$ and $t=2L_0\le\rho_0$, at most $64\,\mathsf K_\circ$ of the points $i_\alpha$ lie within $2L_0$ of a given site; this number does not depend on $L_0$. Hence $(\pi^\alpha)$ is a partition of unity on the sites with $\pi^\alpha=0$ outside $B(i_\alpha,L_0)$, bounded multiplicity, and $|\pi^\alpha_i-\pi^\alpha_j|\le C\,d(i,j)/L_0$. The index $\alpha$ is called a \emph{chart}.

\paragraph{Marks} A chart $\alpha$ is \emph{accurate} if $\eta_\alpha:=\eta_{i_\alpha}(1)\le\eta_*$. A site is \emph{marked} if $\eta_i(1)>\eta_*$, or if it lies within $2L_0$ of the centre $i_\alpha$ of a chart that is not accurate. The set of the marked sites is $Z$. Each site with $\eta_i(1)>\eta_*$, and each centre of a chart that is not accurate, contributes at least $\eta_*$ to $\cE$, in the term $D=1$, and a chart marks at most $CL_0^3$ sites, by \eqref{eq:p3-G2D}; hence
\begin{equation}\label{eq:p3-marks}
 \#Z\le C_{L_0}\,\cE .
\end{equation}
All charts whose support contains a site outside $Z$ are accurate.

\paragraph{Deficiencies} Let $\mathfrak D$ be the set of the deficient sites outside $Z$, and
\[
 \varrho_i=\dist(i,\mathfrak D\cup Z)\in[0,\infty],
\]
infinite if $\mathfrak D\cup Z$ is empty; $\varrho$ is $1$-Lipschitz. (The source writes $r_i$ for $\varrho_i$.) Let
\begin{equation}\label{eq:p3-z}
 z_i=\begin{cases}1&i\in\mathfrak D,\\0&i\in Z,\\\sum_{e\ni i}t_e&\text{otherwise, that is, for regular sites outside }Z;\end{cases}
\end{equation}
then $0\le z_i\le1$, because $12\delta\le1$.

\subsection{Local credit in the charts}\label{sec:p3-chart}
\begin{lemma}[Credit and current in a chart \stR, given \textup{(K1)--(K6)}]\label{lem:p3-chart}
There are constants $\beta\in(0,1]$, depending on $\delta$, and $C$, both independent of $\zeta$, $L_0$ and $\varkappa$, with the following property. For every accurate chart $\alpha$ there are numbers $c^\alpha_i\ge0$ and $\theta^\alpha_i$ for the sites $i\in B(i_\alpha,2L_0)$, and numbers $B^\alpha_{ij}=-B^\alpha_{ji}$ for the sites $i,j\in B(i_\alpha,2L_0+11)$, which vanish unless $d(i,j)\le11$, such that for all sites $i\in B(i_\alpha,2L_0)$
\begin{equation}\label{eq:p3-oldchart}
\begin{aligned}
 (1+\zeta)^3u_i-v&=c^\alpha_i-\sum_jB^\alpha_{ij}+\theta^\alpha_i,\qquad c^\alpha_i\ge\beta z_i,\qquad|\theta^\alpha_i|\le C\eta_\alpha,\\
 \sum_j|B^\alpha_{ij}|&\le C\sum_{k:\,d(i,k)\le R_0'}\big(z_k+\ind_Z(k)\big)+C\eta_\alpha .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1: a Euclidean set.} The infimum in the definition of $\eta_\alpha$ is attained if it is smaller than $\frac12$. Indeed, let $\omega_n$ be windows with errors $\eta_n\downarrow\eta_\alpha$ and $\omega_n(i_\alpha)=0$. They are uniformly Lipschitz on the ball $B(i_\alpha,\varkappa)$, which is compact, so a subsequence converges uniformly, by the Arzel\`a--Ascoli theorem, to a map $\omega$ which satisfies the two-sided bounds with $\eta_\alpha$. A point $y$ with $|y|\le\varkappa/2$ is $\omega_n(p_n)$ with $d(p_n,i_\alpha)\le|y|/(1-\eta_n)$; a limit point $p$ of the sequence $(p_n)$ has $\omega(p)=y$ and $d(p,i_\alpha)\le|y|/(1-\eta_\alpha)<\varkappa$. So the image of $\omega$ contains the ball of radius $\varkappa/2$, and $\omega$ is a window with the error $\eta_\alpha$. Let $\omega$ be a window on $B(i_\alpha,\varkappa)$ with error $\eta=\eta_\alpha\le\eta_*$, $\Psi$ its dilated development, $\mathsf c=\Psi(i_\alpha)$ and $\mathcal Y=\mathcal Y_\Psi$. Let $\rho_1=\varkappa/2-4$ and $\rho_2=\rho_1-3$, let $\mathsf F_0$ be a maximal set of points of $\R^3\setminus B(\mathsf c,\rho_2)$ at distance at least $1$ from each other and from $\mathcal Y\cap B(\mathsf c,\rho_1)$, and
\[
 Y_0=\big(\mathcal Y\cap B(\mathsf c,\rho_1)\big)\cup\mathsf F_0 .
\]
This set is $1$-separated, and $Y_0\cap B(\mathsf c,\rho_2)=\mathcal Y\cap B(\mathsf c,\rho_2)$. It is $3$-covering. Indeed, a point $x\notin B(\mathsf c,\rho_2)$ is within $1$ of $Y_0$ by the maximality of $\mathsf F_0$. A point $x\in B(\mathsf c,\rho_2)$ is $\Psi(p)$ for some $p\in B(i_\alpha,\varkappa/2)$; there is a site $j$ with $d(p,j)\le2$, and $|\Psi(j)-x|\le2(1+\zeta)(1+\eta')<3$ by \eqref{eq:p3-dev}, so $\Psi(j)\in B(\mathsf c,\rho_1)$. We apply \cref{lem:p3-credit} to $Y_0$, with $\delta/4$ in place of $\delta$, and obtain numbers $c_y\ge0$ and $B_{yy'}$. For sites $i,j\in B(i_\alpha,2L_0+11)$ put $c^\alpha_i=c_{\Psi(i)}$ and $B^\alpha_{ij}=B_{\Psi(i)\Psi(j)}$. The images of these sites lie in $B(\mathsf c,3L_0)$, and $\rho_2\ge4L_0+R_*+100$; so all points of $Y_0$ within $R_*+20$ of such an image are developed sites. In particular, for $i\in B(i_\alpha,2L_0)$ the nonzero entries $B_{\Psi(i)y}$ have $y=\Psi(j)$ with $d(i,j)\le|\Psi(i)-\Psi(j)|\le11$.

\emph{Step 2: volumes.} Let $i\in B(i_\alpha,2L_0)$, let $A_i$ be the Voronoi cell of $\Psi(i)$ in $Y_0$, and put $\theta^\alpha_i=(1+\zeta)^3u_i-|A_i|$; the first relation in \eqref{eq:p3-oldchart} is then \eqref{eq:p3-credit}. Let $V_i\subset B(i,2)$ be the Voronoi cell of $i$ in $Y$, and
\begin{align*}
 V_i^-&=\{p\in B(i,3):\ (1+\eta')\,d(p,i)<d(p,j)\text{ for all sites }j\ne i\},\\
 V_i^+&=\{p\in B(i,3):\ d(p,i)\le(1+\eta')\,d(p,j)\text{ for all sites }j\},
\end{align*}
so that $V_i^-\subset V_i\subset V_i^+$, whatever the order used for the ties. We claim
\[
 \Psi(V_i^-)\subset A_i\subset\Psi(V_i^+).
\]
If $p\in V_i^-$ and $x=\Psi(p)$, then by \eqref{eq:p3-dev} $|x-\Psi(i)|\le(1+\eta')(1+\zeta)d(p,i)<(1+\zeta)d(p,j)\le|x-\Psi(j)|$ for every site $j\ne i$ in the window, and the points of $\mathsf F_0$ are farther from $x$ than $\Psi(i)$; so $x\in A_i$. If $x\in A_i$, then $|x-\Psi(i)|\le3$, so $x=\Psi(p)$ with $d(p,i)\le3$; for a site $j$ with $\Psi(j)\in Y_0$ we get $(1+\zeta)d(p,i)\le|x-\Psi(i)|\le|x-\Psi(j)|\le(1+\zeta)(1+\eta')d(p,j)$, and the other sites are at distance more than $6$ from $p$; so $p\in V_i^+$.

By \cref{lem:p3-hausdorff} and \eqref{eq:p3-dev}, for Borel sets $\mathsf G\subset B(i_\alpha,\varkappa)$, with volumes in contact units,
\[
 (1+\zeta)^3\mu(\mathsf G)\le\LL^3(\Psi(\mathsf G))\le(1+\zeta)^3(1+\eta')^3\mu(\mathsf G).
\]
A point of $V_i^+\setminus V_i^-$ lies, for some site $j$ with $d(i,j)\le7$, in the set $\mathsf S_j$ of the points $p\in B(i,3)$ with $d(p,j)\le(1+\eta')d(p,i)$ and $d(p,i)\le(1+\eta')d(p,j)$. For $p\in\mathsf S_j$, $x=\Psi(p)$, $a=\Psi(i)$ and $b=\Psi(j)$, \eqref{eq:p3-dev} gives $|x-a|\le(1+\eta')^2|x-b|$ and $|x-b|\le(1+\eta')^2|x-a|$, hence $\big||x-a|-|x-b|\big|\le15\eta'$, while $|x-a|\le4$ and $|a-b|\ge1$. On this set the function $\mathsf G_{ab}(x)=|x-a|-|x-b|$ has a gradient of norm at least $\frac16$: its square is $2(1-\cos\gamma)$, with $\gamma$ the angle of the triangle $a,b,x$ at $x$, and $2|x-a||x-b|(1-\cos\gamma)=|a-b|^2-(|x-a|-|x-b|)^2\ge\frac34$, while $|x-a||x-b|\le20$. Its level sets are sheets of hyperboloids of revolution or a plane, boundaries of convex sets, and meet $B(a,4)$ in area at most $64\pi$. By the coarea formula $\LL^3(\Psi(\mathsf S_j))\le C\eta'$. There are boundedly many sites $j$, by \eqref{eq:p3-G2D}, so $\mu(V_i^+\setminus V_i^-)\le C\eta'$. Therefore
\[
 (1+\zeta)^3\mu(V_i^-)\le|A_i|\le(1+\zeta)^3(1+\eta')^3\mu(V_i^+),\qquad\mu(V_i^-)\le u_i\le\mu(V_i^+)\le\mu(V_i^-)+C\eta',
\]
and, as $u_i\le\mu(B(i,2))\le8\,\mathsf U_\circ$ by \textup{(G1)}, the sites being $2$-covering, we obtain $|\theta^\alpha_i|\le C\eta'\le C\eta_\alpha$.

\emph{Step 3: the credit.} Let $i\in B(i_\alpha,2L_0)$. The points of $Y_0$ within $2$ of $\Psi(i)$ are developed sites, so the star of $\Psi(i)$ is the same in $Y_0$ and in $\mathcal Y$; by Step~1 the same holds for every developed point within $R_*+18$ of the images of $B(i_\alpha,2L_0)$, since $Y_0$ and $\mathcal Y$ coincide in $B(\mathsf c,\rho_2)$. If $i\in\mathfrak D$, this star is not $\frac\delta4$-ideal by \cref{lem:p3-regdev}(ii), and $c^\alpha_i\ge\beta_1$, the constant of \cref{lem:p3-credit}(a) for $\delta/4$. If $i$ is regular, then by \cref{lem:p3-regdev}(i) the images $\Psi(j_a)$ of the twelve sites in contact with $i$ are within $2C_{\mathsf T}\delta\le\eps_0$ of the points of an ideal star about $\Psi(i)$, and by \cref{lem:p3-credit}(b) and \eqref{eq:p3-dev}
\[
 c^\alpha_i\ \ge\ \frac{\sqrt2}{192}\sum_a\big(|\Psi(j_a)-\Psi(i)|-1\big)\ \ge\ \frac{\sqrt2}{192}\sum_{e\ni i}t_e .
\]
So $c^\alpha_i\ge\beta z_i$ with $\beta=\min\{\beta_1,\sqrt2/192\}$.

\emph{Step 4: the current.} By \cref{lem:p3-credit} the absolute row sums are bounded by an absolute constant. If $\varrho_i\le R_0'$, the ball $B(i,R_0')$ contains a point $k$ of $\mathfrak D\cup Z$, for which $z_k+\ind_Z(k)\ge1$, and the second line of \eqref{eq:p3-oldchart} holds. Let $\varrho_i>R_0'=R_*+16$, and $y=\Psi(i)$. Every site within $R_*+16$ of $i$ is regular and not marked.

\emph{A fit.} The points of $Y_0$ within $R_*$ of $y$ are images of sites $j$ with $d(i,j)\le R_*$. Their stars in $Y_0$ are $2C_{\mathsf T}\delta$-ideal by \cref{lem:p3-regdev}(i), hence $\delta_*$-ideal by \cref{lem:p3-stars}(e). By \cref{lem:p3-inference}, applied to $Y_0-y$, there are a Barlow packing $\Pi$ and an injective map $\iota\colon Y_0\cap B(y,14)\to\Pi$ which moves points by at most $\eps_{\rm fit}$ and whose image contains $\Pi\cap B(y,14-\eps_{\rm fit})$.

\emph{Its improvement.} Let $\mathcal K$ be the core of the cells of $\Pi$ that meet the open ball $B(\iota(y),9.5)$, and $\Pi'$ the set of the points of $\Pi$ within $2$ of $|\mathcal K|$. They lie within $13$ of $\iota(y)$, so each $x\in\Pi'$ is $\iota(p_x)$ for a unique $p_x\in Y_0$, and $|p_x-x|\le\eps_{\rm fit}\le\eps_{\mathsf c}$. By \cref{lem:p3-distorted}(a) there is a proper motion $\mathsf g$ with $|p_x-\mathsf gx|\le C_{\mathsf c}\mathsf E$ at the vertices of $\mathcal K$. Let $\{x,x'\}$ be an edge of a cell of $\mathcal K$. Then $p_x=\Psi(k)$ and $p_{x'}=\Psi(k')$ for sites with $d(i,k)\le12$, and $|p_x-p_{x'}|\le1+2\eps_{\rm fit}\le1.255$. As $k$ is regular, the only points of $\mathcal Y\setminus\{\Psi(k)\}$ within $1.255$ of $\Psi(k)$ are the images of the sites in contact with $k$ (\cref{lem:p3-regdev}(i)); so $e=\{k,k'\}$ is a contact, and by \eqref{eq:p3-dev}
\[
 1+t_e\le|p_x-p_{x'}|\le(1+\eta')(1+t_e)\le1+t_e+2\eta' .
\]
Hence $\xi:=C_{\mathsf c}\mathsf E\le C_{\mathsf c}\big(\sum_{k:\,d(i,k)\le12}z_k+2\eta'\big)$, and $\xi\le2C_{\mathsf c}\delta\le\xi_0$. Now $\mathsf g\Pi$ is a Barlow packing, and $\iota'=\mathsf g\circ\iota$, restricted to $Y_0\cap B(y,8)$, is a two-way fit through the radius $8$ about $y$ with error $\xi$. Indeed, for $p\in Y_0\cap B(y,8)$ the point $\iota(p)$ lies in $B(\iota(y),9.5)$, so it is a vertex of $\mathcal K$ and $|p-\mathsf g\iota(p)|\le\xi$. And if $\pi\in\Pi$ with $|\mathsf g\pi-y|\le8-\xi$, then $|\pi-\iota(y)|=|\mathsf g\pi-\mathsf g\iota(y)|\le8$, so $\pi$ is a vertex of $\mathcal K$, $\pi=\iota(p)$ with $|p-\mathsf g\pi|\le\xi$, and $p\in B(y,8)$. By \cref{lem:p3-credit}(c),
\[
 \sum_j|B^\alpha_{ij}|\le C\xi\le C\sum_{k:\,d(i,k)\le12}z_k+C\eta_\alpha .\qedhere
\]
\end{proof}

\subsection{The cut-off near the bad set and the charges}
For a small $\tau\in(0,1/(2R_0'+40)]$ and $J$ with $\tau J\ge2$ put
\begin{equation}\label{eq:p3-lambda}
 \lambda_i=\frac{\big(e^{-\tau(\varrho_i-r_0)_+}-e^{-\tau J}\big)_+}{1-e^{-\tau J}},\qquad g_i=f_i(1-\lambda_i),\qquad K=1+r_0+J,\qquad M=\sum_if_i\lambda_iz_i,
\end{equation}
and $\lambda\equiv0$ if $\mathfrak D\cup Z=\emptyset$. Thus $\lambda_i=1$ within $r_0$ of the bad set $\mathfrak D\cup Z$ and $\lambda_i=0$ beyond $r_0+J$. Let $R_2=2$, a margin which is used in \cref{sec:p3-W3}, and $Y_*=\{i\in Y:\ \varrho_i>r_0+J+R_2\}$.

\emph{The charges} on $X\cup Y$ are
\begin{equation}\label{eq:p3-charges}
 q_i=\ind_{X\triangle Y}(i)+\ind_{\mathfrak D}(i)+\ind_{Y_*}(i)\Big(\ind_{\rm HCP}(i)+\sum_{e\ni i}d_e^2\Big),
\end{equation}
where $\ind_{\rm HCP}(i)=1$ if the regular site $i$ is of hexagonal type. They do not depend on $f$, and they are bounded by $2+12\delta^2$. Write
\[
 B=\sum_if_i\ind_{\mathfrak D}(i),\qquad H=\sum_{i\in Y_*}f_i\ind_{\rm HCP}(i),\qquad Q=\sum_{i\in Y_*}f_i\sum_{e\ni i}d_e^2,\qquad\mathcal R=\flux(f)+\cE .
\]
For a contact $e$, $g_e$ denotes the mean of $g$ over its two endpoints. In $\flux(f)$ the oscillations are taken over the balls $B(i,C_\flux D)$; the constant $C_\flux$ is fixed at the end of the proof, after $K$, and is at least $K+2R_0'+40$.

\subsection{The pairing estimate near the bad set}
\begin{proposition}[Pressure near the bad set \stR, given \textup{(K1)--(K6)}]\label{prop:p3-P}
With the notation above, there is a constant $C$ independent of $\tau$, $J$, $L_0$, $\zeta$ and $s$ such that
\begin{equation}\label{eq:p3-P}
 \sum_if_i\lambda_i(u_i-v)\ \ge\ \beta M-C\Big\{(\tau+L_0^{-1})M+K^3\big(e^{-\tau J}+\zeta\big)B\Big\}-C_{K,L_0}\mathcal R .
\end{equation}
Moreover $M\ge B$, and for $s\ge19$
\begin{equation}\label{eq:p3-lambda-part}
 -CK^3B-C_{s,K,L_0}\mathcal R+P_s\sum_if_i\lambda_i(u_i-v)\ \le\ \sum_if_i\lambda_ir_i\ \le\ C_{s,K,L_0}(B+\mathcal R).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Step 1: sums over neighbourhoods of the bad set.} Let $K',R\ge0$ with $K'+R\le K+2R_0'+40$. Then
\begin{equation}\label{eq:p3-collar}
 \sum_{i:\,\varrho_i\le K'}f_i\le CK^3B+C_{K,L_0}\mathcal R,\qquad\sum_{i:\,\varrho_i\le K'}\osc_{B(i,R)}f\le C_{K,L_0}\mathcal R .
\end{equation}
Assign each such $i$ to a nearest point $\mathsf b(i)$ of $\mathfrak D\cup Z$; a point receives at most $CK^3$ sites, by \eqref{eq:p3-G2D} with $D=1$ and $t=K'\le3K\le\rho_0$; here $C$ does not depend on $J$, because $K'\le K+2R_0'+40=K+2R_*+72\le3K$ on account of $K\ge r_0=R_*+60$. If $\mathsf b=\mathsf b(i)\in\mathfrak D$, then $f_i\le f_{\mathsf b}+\osc_{B(\mathsf b,K')}f$ and $\osc_{B(i,R)}f\le\osc_{B(\mathsf b,K'+R)}f$, and the latter oscillation is at most the term $D=1$ of $\flux(f)$ at $\mathsf b$, because $q_{\mathsf b}\ge1$ and $C_\flux\ge K'+R$. If $\mathsf b\in Z$, use $f_i\le1$, $\osc f\le1$ and \eqref{eq:p3-marks}.

\emph{Step 2: the cut-off is slowly varying.} Let $i,k$ be sites with $d(i,k)\le R_0'+20$. Then
\[
 \lambda_i\le C(\lambda_k+e^{-\tau J}),\qquad|\lambda_i-\lambda_k|\le C\tau(\lambda_k+e^{-\tau J}).
\]
Indeed, let $\Lambda(\varrho)=e^{-\tau(\varrho-r_0)_+}$. As $\varrho$ is $1$-Lipschitz and $\tau(R_0'+20)\le1$, $\Lambda(\varrho_i)\le e\,\Lambda(\varrho_k)$, and $\Lambda(\varrho_k)\le\lambda_k+e^{-\tau J}$; this gives the first bound, since $1-e^{-\tau J}\ge\frac12$. The function $\varrho\mapsto(\Lambda(\varrho)-e^{-\tau J})_+$ has the Lipschitz constant $\tau\Lambda$ on every interval, so $|\lambda_i-\lambda_k|\le2\tau(R_0'+20)\,e\,\Lambda(\varrho_k)$.

\emph{Step 3: pairing in one chart.} Let $\alpha$ be an accurate chart and $h_i=\pi^\alpha_if_i\lambda_i$, which vanishes outside $B(i_\alpha,L_0)$. Multiply the first relation in \eqref{eq:p3-oldchart} by $h_i$ and sum over the sites:
\[
 \sum_ih_i\big((1+\zeta)^3u_i-v\big)\ \ge\ \beta\sum_ih_iz_i-\sum_{i,j}h_iB^\alpha_{ij}-C\eta_\alpha\sum_ih_i .
\]
By antisymmetry, $\sum_{i,j}h_iB^\alpha_{ij}=\frac12\sum_{i,j}(h_i-h_j)B^\alpha_{ij}$, the sums being over the sites of $B(i_\alpha,L_0+11)$. Let $d(i,j)\le11$. Then
\[
 |h_i-h_j|\le|\pi^\alpha_i-\pi^\alpha_j|\,f_i\lambda_i+\pi^\alpha_j\big(\lambda_i|f_i-f_j|+f_j|\lambda_i-\lambda_j|\big),
\]
and the difference vanishes unless $\lambda_i+\lambda_j>0$, which implies $\varrho_i\le K+11$. By Step~2 and the Lipschitz bound of the partition,
\[
 |h_i-h_j|\le C\,\Theta_i,\qquad\Theta_i=\begin{cases}(\tau+L_0^{-1})f_i(\lambda_i+e^{-\tau J})+\osc_{B(i,11)}f&\text{if }\varrho_i\le K+11,\\0&\text{otherwise.}\end{cases}
\]
With the second line of \eqref{eq:p3-oldchart}, and writing $\mathsf S_i=\sum_{k:\,d(i,k)\le R_0'}(z_k+\ind_Z(k))$,
\[
 \Big|\sum_{i,j}h_iB^\alpha_{ij}\Big|\le C\sum_{i\in B(i_\alpha,L_0+11)}\Theta_i\,(\mathsf S_i+\eta_\alpha).
\]
\emph{Step 4: summation over the charts.} A site lies in $B(i_\alpha,L_0+11)$ for boundedly many $\alpha$. A chart that is not accurate has its support in $Z$, where $z=0$ and $(1+\zeta)^3u_i-v\ge-v$. Since $\sum_\alpha\pi^\alpha=1$,
\[
 \sum_if_i\lambda_i\big((1+\zeta)^3u_i-v\big)\ \ge\ \beta M-C\sum_i\Theta_i\mathsf S_i-C\sum_{\alpha\ \mathrm{accurate}}\eta_\alpha\,\#\big(Y\cap B(i_\alpha,L_0+11)\big)-v\,\#Z .
\]
The last two terms are at most $C_{L_0}\cE$, by the definition of $\cE$ and \eqref{eq:p3-marks}. In the remaining sum exchange the order:
\[
 \sum_i\Theta_i\mathsf S_i=\sum_k\big(z_k+\ind_Z(k)\big)\sum_{i:\,d(i,k)\le R_0'}\Theta_i .
\]
Only the $k$ with $\varrho_k\le K+R_0'+11$ contribute. For $d(i,k)\le R_0'$ we have $f_i\le f_k+\osc_{B(k,R_0')}f$, $\lambda_i\le C(\lambda_k+e^{-\tau J})$ by Step~2, and $\osc_{B(i,11)}f\le\osc_{B(k,R_0'+11)}f$; and there are boundedly many such $i$. Hence, with $z_k+\ind_Z(k)\le1$,
\[
 \sum_i\Theta_i\mathsf S_i\le C(\tau+L_0^{-1})\Big(M+e^{-\tau J}\!\!\!\sum_{k:\,\varrho_k\le K+R_0'+11}\!\!\!f_k\Big)+C\!\!\!\sum_{k:\,\varrho_k\le K+R_0'+11}\!\!\!\osc_{B(k,R_0'+11)}f+C\,\#Z .
\]
By \eqref{eq:p3-collar} with $K'=K+R_0'+11$ and $R=R_0'+11$, and by \eqref{eq:p3-marks},
\[
 \sum_if_i\lambda_i\big((1+\zeta)^3u_i-v\big)\ \ge\ \beta M-C(\tau+L_0^{-1})\big(M+K^3e^{-\tau J}B\big)-C_{K,L_0}\mathcal R .
\]
Finally $0\le((1+\zeta)^3-1)u_i\le C\zeta$, because $u_i\le8\,\mathsf U_\circ$, and $\sum_if_i\lambda_i\le CK^3B+C_{K,L_0}\mathcal R$ by \eqref{eq:p3-collar}, $\lambda$ being supported in $\{\varrho<r_0+J\}$. This proves \eqref{eq:p3-P}.

\emph{Step 5.} $M\ge B$ because $\lambda=z=1$ on $\mathfrak D$. In $\sum_if_i\lambda_ir_i$ the pair terms are nonnegative, the constants contribute $-e_s\sum_if_i\lambda_i\ge-CK^3B-C_{K,L_0}\mathcal R$ by \eqref{eq:p3-collar} and $e_s\le e_{19}$, and the pressure terms are $P_s\sum_if_i\lambda_i(u_i-v)$; this is the lower bound in \eqref{eq:p3-lambda-part}. For the upper bound, $|r_i|\le C_s$: the pair sum is bounded by the counts \eqref{eq:p3-G2D} of the sites in the balls of radius $2D$ at the dyadic scales $D$, which give at most $CD^{7/2}$ sites at distances between $D$ and $2D$, and $u_i\le8\,\mathsf U_\circ$; and \eqref{eq:p3-collar} applies.
\end{proof}

\section{The weighted comparison III: expansion at well-ordered sites}\label{sec:p3-W3}
The weight $f$ was split in \eqref{eq:p3-lambda} as $f=f\lambda+g$. The part $f\lambda$ lives near the bad set and was treated in \cref{prop:p3-P}. This section treats $g=f(1-\lambda)$, which vanishes at the sites with $\varrho_i\le r_0$, and completes the proof of \cref{thm:p3-W}. The plan is that of \cite[Sect.~3.5]{OKU}: the interaction is divided into the two shortest shells, the pairs characteristic of hexagonal stars, and dyadic bands for all longer pairs. The proofs are written out in full. The sites are those of $Y$; the notation and the constants \textup{(C1)--(C7)} are those of \cref{sec:p3-marks}. In this section $C$ denotes absolute constants; where they come from a count of sites, they are obtained from \eqref{eq:p3-G2D}. They do not depend on $s$, $\tau$, $J$, $L_0$, $\zeta$, on the space or on the configuration. Any further dependence is indicated by subscripts.

\subsection{The decomposition of the interaction}\label{sec:p3-split}
Fix the numbers
\[
 T'=\tfrac53,\qquad\rho=\tfrac{17}{10},\qquad\rho'=\tfrac{19}{11};\qquad\sqrt{8/3}<T'<\rho<\rho'<\sqrt3 ,
\]
where $\sqrt{8/3}=1.6329\ldots$, $\rho'=1.7272\ldots$ and $\sqrt3=1.7320\ldots$
Let $p(t)=10t^3-15t^4+6t^5$ on $[0,1]$, extended by $0$ to the left and by $1$ to the right. It is of class $C^2$ and nondecreasing, with $0\le p'\le2$ and $|p''|\le60$, because $p'=30t^2(1-t)^2$ and $p''=60t(1-t)(1-2t)$ on $[0,1]$. Let
\[
 \chi(r)=p\Big(\frac{r-\rho}{\rho'-\rho}\Big),\qquad B_0(r)=1-p(r-1),
\]
a switch from $0$ on $[0,\rho]$ to $1$ on $[\rho',\infty)$, where $\rho'-\rho=\frac3{110}$, and a cut-off equal to $1$ on $[0,1]$ and to $0$ on $[2,\infty)$. The \emph{bands} are
\[
 W_1(r)=\chi(r)W(r)B_0(r),\qquad W_D(r)=\chi(r)W(r)\big(B_0(r/D)-B_0(2r/D)\big)\quad(D=2,4,8,\dots).
\]
They are nonnegative functions of class $C^2$ on $(0,\infty)$; $W_D$ vanishes outside the interval $[\max(\rho,D/2),2D]$; and $\sum_DW_D=\chi W$, the sum being finite at every point. On the support of $W_D$ we have $r\ge r_D:=\max(\rho,D/2)$, hence $W\le r_D^{-s}$, $|W'|\le s\,r_D^{-s}$ and $|W''|\le s(s+1)\,r_D^{-s}$. Moreover $|\chi'|\le74$ and $|\chi''|\le81000$, and the third factor has values in $[0,1]$ and first and second derivatives bounded by $6$ and $300$. By the product rule
\begin{equation}\label{eq:p3-AD}
 |W_D|+|W_D'|+|W_D''|\le A_D:=10^6(1+s)^2\max(\rho,D/2)^{-s}.
\end{equation}
For a site $i$ put
\begin{equation}\label{eq:p3-band-row}
\begin{gathered}
 r^{\rm sh}_i=\frac12\sum_{j\ne i}\big(1-\chi(\ell_{ij})\big)W(\ell_{ij})-6-3\cdot2^{-s/2}+P_s(u_i-v),\\
 r_{iD}=\frac12\sum_{j\ne i}W_D(\ell_{ij})-\frac12\sum_{y\in L\setminus\{0\}}W_D(|y|),\qquad6\bar\alpha_D=\frac12\sum_{y\in L\setminus\{0\}}|y|\,W_D'(|y|).
\end{gathered}
\end{equation}
Thus $\bar\alpha_D=\frac12\alpha_D$ in the notation of \cref{lem:p3-pressure-edge}; the bar records the factor $\frac12$ of the half row. (The source writes $h_{iD}$ and $\alpha_D$.) The lattice $L$ has twelve vectors of length $1$ and six of length $\sqrt2$, on which $\chi$ vanishes, and all its other nonzero vectors have length at least $\sqrt3$, where $\chi=1$. Hence $e_s=6+3\cdot2^{-s/2}+\frac12\sum_D\sum_{y\ne0}W_D(|y|)$, and
\begin{equation}\label{eq:p3-split}
 r_i=r^{\rm sh}_i+\sum_Dr_{iD}.
\end{equation}
All series converge absolutely. Indeed, for every dyadic $D$ a ball of radius $2D$ contains at most $CD^{7/2}$ sites, by \eqref{eq:p3-G2D}, and at most $CD^3$ points of $L$; in particular
\begin{equation}\label{eq:p3-rowbound}
 |r_{iD}|\le CA_DD^{7/2},\qquad|\bar\alpha_D|\le CA_DD^4 .
\end{equation}

\subsection{The local lattice structure}\label{sec:p3-local}
The developments of \cref{sec:p3-marks} are used for windows at all scales. Throughout this section $\omega$ denotes a window at a dyadic scale $D$, defined on a ball $B(i_0,\varkappa D)$, with error $\eta\le\eta_*$; $\Psi$ is its dilated development \eqref{eq:p3-dev}, $\mathcal Y=\mathcal Y_\Psi$ the set of the developed sites, and
\begin{equation}\label{eq:p3-dev0}
 \Psi^0=\frac{\Psi}{1+\zeta}=\frac{\omega}{1-\eta},\qquad\ell(x,y)\le|\Psi^0(x)-\Psi^0(y)|\le(1+\eta')\,\ell(x,y),
\end{equation}
the \emph{undilated development}. Recall that $\eta'\le\delta/12$ by \textup{(C4)}, and that $\zeta\le\delta/4$. The contact parameter is now subjected to the last of its conditions: with the constant $C_{\mathsf c}$ of \textup{(C1)} and the absolute constants $\delta_\natural$, $\delta_0$ of \cref{lem:p3-model} and \eqref{eq:p3-delta0} below,
\begin{equation}\label{eq:p3-deltasharp}
 \delta\le\delta_\sharp:=\min\Big\{\frac{\delta_\natural}2,\ \delta_0,\ \frac1{1000\,C_{\mathsf c}},\ \frac1{40}\Big\}.
\end{equation}
This is the decrease of $\delta$ announced in \textup{(C3)}. The numbers $\delta_\natural$, $\delta_0$ and $C_{\mathsf c}$ do not depend on $\delta$, so the condition is consistent with the order of the constants.
\begin{lemma}[Local fit \stR]\label{lem:p3-local}
Let $j$ be a site such that $B(j,R_*+4)\subset B(i_0,\varkappa D)$ and every site in $B(j,R_*)$ is regular. Let $\mathsf N_j$ be the set of the sites $k$ with $|\Psi(k)-\Psi(j)|\le14$. There are a Barlow packing $\Pi$ and an injective map $\iota\colon\mathsf N_j\to\Pi$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|\Psi(k)-\iota(k)|\le\eps_{\rm fit}$ for all $k\in\mathsf N_j$, and $\iota(\mathsf N_j)\supset\Pi\cap B(\iota(j),13.9)$.
\item Let $k,k'\in\mathsf N_j$ with $|\iota(k)-\iota(j)|\le12$. Then $\{k,k'\}$ is a contact if and only if $|\iota(k)-\iota(k')|=1$, and $\hat\ell_{kk'}\in(1.3,1.5)$ if and only if $|\iota(k)-\iota(k')|=\sqrt2$. The site $k$ is of hexagonal type if and only if the star of $\iota(k)$ in $\Pi$ is.
\item There is a proper rigid motion $\mathsf g$ such that $|\Psi(k)-\mathsf g\iota(k)|\le2C_{\mathsf c}\delta$ for all $k\in\mathsf N_j$ with $|\iota(k)-\iota(j)|<9.5$. If $k,k'$ are two such sites and $|\iota(k)-\iota(k')|\ge\sqrt3$, then $\ell_{kk'}\ge\rho'$.
\item Suppose in addition that all sites in $B(j,R_*)$ are of cubic type. Then there is $Q\in\mathrm O(3)$ with $\Pi\cap B(\iota(j),11)=(\iota(j)+QL)\cap B(\iota(j),11)$. The \emph{labels} $\lambda_j(k)=Q^{-1}(\iota(k)-\iota(j))$ define a bijection from the set of the sites $k\in\mathsf N_j$ with $|\iota(k)-\iota(j)|<9.5$ onto the set of the $z\in L$ with $|z|<9.5$, and there is $U_j\in\mathrm O(3)$ such that for these sites
\begin{equation}\label{eq:p3-loc}
 \big|\Psi^0(k)-\Psi^0(j)-U_j\lambda_j(k)\big|\le2C_{\mathsf c}E_j,\qquad E_j:=\max\{|d_e|:\ e\subset B(j,11)\}+2\eta',
\end{equation}
the maximum being over the contacts with both endpoints in $B(j,11)$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The fit.} Let $y=\Psi(j)$. A point of $\mathcal Y$ within $R_*$ of $y$ is $\Psi(k)$ for a site $k$ with $d(j,k)\le\hat\ell_{jk}\le R_*$. This site is regular and $B(k,4)$ lies in the domain of $\omega$, so by \cref{lem:p3-regdev}(i) its star in $\mathcal Y$ is $2C_{\mathsf T}\delta$-ideal, hence $\delta_*$-ideal by \textup{(C3)} and \cref{lem:p3-stars}(e). By \cref{lem:p3-inference}, applied to the $1$-separated set $\mathcal Y-y$ with the radius $14$ and the tolerance $\eps_{\rm fit}$ of \textup{(C2)}, there are a Barlow packing $\Pi$ and an injective map from $\mathcal Y\cap B(y,14)$ into $\Pi$ which moves points by at most $\eps_{\rm fit}$ and whose image contains $\Pi\cap B(y,14-\eps_{\rm fit})$. We write $\iota(k)$ for the image of $\Psi(k)$. This gives (a), because $|\iota(j)-y|\le\eps_{\rm fit}\le\frac1{100}$.

(b) Let $k,k'$ be as stated. Then $d(j,k)\le|\Psi(k)-\Psi(j)|\le12.02\le R_*$, so $k$ is regular, and by \cref{lem:p3-regdev}(i) and \cref{lem:p3-stars}(e) the points of $\mathcal Y\setminus\{\Psi(k)\}$ within $1.255$ of $\Psi(k)$ are exactly the images of the twelve sites in contact with $k$. If $\{k,k'\}$ is a contact, then $|\Psi(k)-\Psi(k')|\le(1+\eta')(1+\delta)\le1.03$ by \eqref{eq:p3-dev}, so $|\iota(k)-\iota(k')|\le1.05<\sqrt2$; as the distances between the points of $\Pi$ are $1$, $\sqrt2$ or larger (\cref{lem:p3-barlow-cells}), this distance is $1$. If $|\iota(k)-\iota(k')|=1$, then $|\Psi(k)-\Psi(k')|\le1.02<1.255$, so $k'$ is in contact with $k$. If $|\iota(k)-\iota(k')|=\sqrt2$, then $|\Psi(k)-\Psi(k')|\in[1.39,1.44]$ and $\hat\ell_{kk'}\in(1.3,1.5)$ by \eqref{eq:p3-dev}. If $\hat\ell_{kk'}\in(1.3,1.5)$, then $|\iota(k)-\iota(k')|\in(1.28,1.53)$, and the only distance of $\Pi$ in this interval is $\sqrt2$ by \cref{lem:p3-barlow-cells}, since $\sqrt{8/3}>1.63$.

\emph{Types.} By what was shown, the star of $\iota(k)$ in $\Pi$ consists of the images of the twelve sites $k_1,\dots,k_{12}$ in contact with $k$; these lie in $\mathsf N_j$, because $|\Psi(k_a)-\Psi(j)|\le13.1$. If the star is of hexagonal type, two of its points are at distance $\sqrt{8/3}$ (\cref{lem:p3-stars}(a)), so $\hat\ell_{k_ak_b}\in(1.6,1.66)$ for some $a,b$, by (a) and \eqref{eq:p3-dev}. If $k$ were of cubic type, this number would be within $\delta\le\frac1{40}$ of one of $1,\sqrt2,\sqrt3,2$ by \eqref{eq:p3-regular}; so $k$ is of hexagonal type. If the star of $\iota(k)$ is of cubic type, the mutual distances of its points are $1,\sqrt2,\sqrt3$ and $2$, so every $\hat\ell_{k_ak_b}$ is within $0.03$ of one of these numbers and none is within $\delta$ of $\sqrt{8/3}$; then $k$ is not of hexagonal type.

(c) Let $\mathcal K$ be the core of the cells of $\Pi$ that meet the open ball $B(\iota(j),9.5)$, and $\Pi'$ the set of the points of $\Pi$ within $2$ of $|\mathcal K|$. The vertices of $\mathcal K$ lie within $9.5+\sqrt2<11$ of $\iota(j)$ and include all points of $\Pi$ in the open ball; the points of $\Pi'$ lie within $13$ of $\iota(j)$, so each $x\in\Pi'$ is $\iota(k_x)$ for a unique $k_x\in\mathsf N_j$. Put $p_x=\Psi(k_x)$; then $|p_x-x|\le\eps_{\rm fit}\le\eps_{\mathsf c}$. By \cref{lem:p3-distorted}(a) there is a proper motion $\mathsf g$ with $|p_x-\mathsf gx|\le C_{\mathsf c}\mathsf E$ at the vertices of $\mathcal K$, where $\mathsf E$ is the largest of the numbers $\big||p_x-p_{x'}|-1\big|$ over the edges $\{x,x'\}$ of the cells of $\mathcal K$. For such an edge, $e=\{k_x,k_{x'}\}$ is a contact by (b), and $1+t_e\le|p_x-p_{x'}|\le(1+\eta')(1+t_e)\le1+t_e+2\eta'$ by \eqref{eq:p3-dev}. Hence $\mathsf E\le\delta+2\eta'\le\frac76\delta$, which gives the first assertion. For the second, $|\Psi(k)-\Psi(k')|\ge\sqrt3-\frac73C_{\mathsf c}\delta$, and by \eqref{eq:p3-dev}
\[
 \ell_{kk'}=\frac{\hat\ell_{kk'}}{1+\zeta}\ \ge\ \frac{\sqrt3-\frac73C_{\mathsf c}\delta}{(1+\eta')(1+\zeta)}\ \ge\ \sqrt3-\tfrac73C_{\mathsf c}\delta-2(\eta'+\zeta)\ \ge\ \sqrt3-3C_{\mathsf c}\delta\ \ge\ \sqrt3-\tfrac3{1000}>\rho'
\]
by \eqref{eq:p3-deltasharp}, because $\sqrt3-\rho'>0.0047$.

(d) By (b) the star of every point of $\Pi\cap B(\iota(j),12)$ is of cubic type. Let $Q\mathsf S_{\rm c}$ be the star of $\iota(j)$. We claim that for every $z\in L$ with $|z|\le12$ the point $\iota(j)+Qz$ belongs to $\Pi$ and has the star $Q\mathsf S_{\rm c}$. By the supporting inequality (\cref{lem:p3-stars}(e)), every $z\in L\setminus\{0\}$ has a spoke $w\in\mathsf S_{\rm c}$ with $|z-w|^2\le|z|^2-\sqrt2|z|+1<|z|^2$; so $z$ is joined to $0$ by a chain of points of $L$ with decreasing norms in which consecutive points differ by spokes, and it suffices to pass from a point $z'$ with the stated property to $z'+w$, where $w\in\mathsf S_{\rm c}$ and $|z'+w|\le12$. The point $x=\iota(j)+Q(z'+w)$ belongs to the star of $\iota(j)+Qz'$, hence to $\Pi$. Its star is of cubic type and contains the points $\iota(j)+Qz'$ and $\iota(j)+Q(z'+w')$ for the four spokes $w'$ adjacent to $w$; that is, it contains $-Qw$ and the four vectors $Q(w'-w)$, which are a spoke of $Q\mathsf S_{\rm c}$ and the four spokes of $Q\mathsf S_{\rm c}$ adjacent to it, as in Step~3 of the proof of \cref{prop:p3-layers}. By \cref{lem:p3-stars}(d) the star of $x$ is $Q\mathsf S_{\rm c}$. This proves the claim. Conversely, let $x\in\Pi\cap B(\iota(j),11)$. The lattice $\iota(j)+QL$ has covering radius $1/\sqrt2$, so one of its points lies within $1/\sqrt2$ of $x$ and within $12$ of $\iota(j)$; it belongs to $\Pi$ by the claim, and equals $x$, because $\Pi$ is $1$-separated. This proves the first assertion of (d), and the assertion on the labels follows from it and from (a).

For the alignment, let $\mathcal K$, $\Pi'$ and $k_x$ be as in (c), and put $p_x=\iota(j)+\Psi^0(k_x)-\Psi^0(j)$ for $x\in\Pi'$. Since $\Psi^0=\Psi/(1+\zeta)$,
\[
 |p_x-x|\le\big|\Psi(k_x)-\Psi(j)-(x-\iota(j))\big|+\zeta\,|\Psi(k_x)-\Psi(j)|\le2\eps_{\rm fit}+14\zeta\le\eps_{\mathsf c}
\]
by \textup{(C2)} and \textup{(C5)}. By \cref{lem:p3-distorted}(a) there is a proper motion $x\mapsto\mathsf b+\mathsf Rx$ with $|p_x-\mathsf b-\mathsf Rx|\le C_{\mathsf c}\mathsf E^0$ at the vertices of $\mathcal K$, where now, by \eqref{eq:p3-dev0}, the edge $\{x,x'\}$ contributes $\big||p_x-p_{x'}|-1\big|\le|d_e|+2\eta'$ for the contact $e=\{k_x,k_{x'}\}$, whose endpoints lie in $B(j,11)$. So $\mathsf E^0\le E_j$. The point $\iota(j)$ is a vertex of $\mathcal K$ and $p_{\iota(j)}=\iota(j)$. Subtracting the two estimates, $\big|\Psi^0(k_x)-\Psi^0(j)-\mathsf R(x-\iota(j))\big|\le2C_{\mathsf c}E_j$ for all vertices $x$ of $\mathcal K$, which is \eqref{eq:p3-loc} with $U_j=\mathsf RQ$.
\end{proof}
In the situation of (d), let $k$ be a site with $|\lambda_j(k)|\le8$. By (b), a site $k'$ is in contact with $k$ if and only if it has a label and $|\lambda_j(k')-\lambda_j(k)|=1$. In particular
\begin{equation}\label{eq:p3-starlabels}
 \lambda_j\ \text{maps the twelve sites in contact with $k$ bijectively onto }\lambda_j(k)+\mathsf S_{\rm c}\qquad(|\lambda_j(k)|\le8).
\end{equation}

\subsection{Model cells}\label{sec:p3-model}
The regular tetrahedron $\mathsf T$ and the regular octahedron $\mathsf O$ with edges of length one and centre at the origin are the \emph{model cells}. For $\mathsf t\in\{\mathsf T,\mathsf O\}$ let $\mathsf A_{\mathsf t}$ be the set of the vertices, $n_{\mathsf t}\in\{4,6\}$ their number, $x^{\mathsf t}=(x_a)_{a\in\mathsf A_{\mathsf t}}$ the tuple of their positions, $\mathsf I_{\mathsf t}$ the set of the edges, the six or twelve pairs of vertices at distance one, and $V^0_{\mathsf t}$ the volume, $\frac1{6\sqrt2}$ or $\frac{\sqrt2}3$. The octahedron has three \emph{diagonals}, the pairs of opposite vertices, at distance $\sqrt2$. For a tuple $q\in(\R^3)^{\mathsf A_{\mathsf t}}$ let $\mathsf F(q)\in\R^{\mathsf I_{\mathsf t}}$ be the family of the numbers $|q_a-q_b|-1$ over the edges $\{a,b\}$, and let $\mathsf K(q)$ be the \emph{reconstructed cell}: the simplex spanned by $q$ for $\mathsf t=\mathsf T$, and for $\mathsf t=\mathsf O$ the union of the eight simplices spanned by the mean $\bar q$ of the six points and by the triples $q_a,q_b,q_c$ that correspond to the faces. In the notation of \cref{sec:p3-distorted}, $\mathsf K(q)$ is the image of the model cell under the piecewise affine map $\Phi_q$. A \emph{symmetry} of the model is a permutation $\sigma$ of $\mathsf A_{\mathsf t}$ induced by an orthogonal map $S_\sigma$, $S_\sigma x_a=x_{\sigma(a)}$; it acts on $\R^{\mathsf I_{\mathsf t}}$ by $(\sigma d)_{\sigma(e)}=d_e$. The symmetries are transitive on the vertices, on the edges and on the diagonals. A permutation of $\mathsf A_{\mathsf t}$ that maps edges to edges preserves all mutual distances of the vertices, hence is a symmetry.
\begin{lemma}[Model cells \stR]\label{lem:p3-model}
There are absolute constants $\eps_\natural,\delta_\natural\in(0,\frac1{100}]$ and $C_\natural<\infty$, and for each of the two models a map $\mathsf q$ of class $C^\infty$ from a neighbourhood of the box $\mathsf B_{\mathsf t}=[-\delta_\natural,\delta_\natural]^{\mathsf I_{\mathsf t}}$ into $(\R^3)^{\mathsf A_{\mathsf t}}$, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathsf q(0)=x^{\mathsf t}$, $\mathsf F(\mathsf q(d))=d$ and $|\mathsf q(d)_a-x_a|\le\frac12\eps_\natural$ for $d\in\mathsf B_{\mathsf t}$. Every tuple $p$ with $|p_a-x_a|\le\eps_\natural$ for all $a$ and $\mathsf F(p)\in\mathsf B_{\mathsf t}$ is the image of $\mathsf q(\mathsf F(p))$ under a proper rigid motion.
\item For $d\in\mathsf B_{\mathsf t}$ put $q=\mathsf q(d)$ and
\begin{gather*}
 \mathsf{Vol}(d)=\LL^3\big(\mathsf K(q)\big),\qquad\mathsf L_o(d)=|q_a-q_{a'}|,\\
 \mathsf{sh}_a(d)=\LL^3\big\{x\in\mathsf K(q):\ |x-q_a|\le|x-q_b|\text{ for all }b\big\},
\end{gather*}
the last for $\mathsf t=\mathsf O$ and a diagonal $o=\{a,a'\}$. Then $\sum_a\mathsf{sh}_a=\mathsf{Vol}$, and for every symmetry $\sigma$
\[
 \mathsf{Vol}(\sigma d)=\mathsf{Vol}(d),\qquad\mathsf{sh}_{\sigma(a)}(\sigma d)=\mathsf{sh}_a(d),\qquad\mathsf L_{\sigma(o)}(\sigma d)=\mathsf L_o(d).
\]
If $p$ is a tuple as in \textup{(a)}, or the image of such a tuple under an isometry of $\R^3$, then $\LL^3(\mathsf K(p))=\mathsf{Vol}(\mathsf F(p))$, the set of the points of $\mathsf K(p)$ for which $p_a$ is nearest among the points of $p$ has the volume $\mathsf{sh}_a(\mathsf F(p))$, and $|p_a-p_{a'}|=\mathsf L_o(\mathsf F(p))$.
\item \textup{(Homogeneity.)} If $d\in\mathsf B_{\mathsf t}$, $0\le\vartheta\le\frac14\eps_\natural$ and $d'=(1+\vartheta)(1+d)-1$, taken componentwise, belongs to $\mathsf B_{\mathsf t}$, then $\mathsf{Vol}(d')=(1+\vartheta)^3\mathsf{Vol}(d)$, $\mathsf{sh}_a(d')=(1+\vartheta)^3\mathsf{sh}_a(d)$ and $\mathsf L_o(d')=(1+\vartheta)\mathsf L_o(d)$.
\item $\mathsf{Vol}$ and $\mathsf L_o$ are of class $C^\infty$ on $\mathsf B_{\mathsf t}$ with derivatives through order two bounded by $C_\natural$; $\mathsf L_o\ge1.3$; and $|\mathsf{sh}_a(d)-\mathsf{sh}_a(d')|\le C_\natural\max_e|d_e-d'_e|$. At $d=0$,
\[
 \mathsf{sh}_a(0)=\frac{V^0_{\mathsf t}}{n_{\mathsf t}},\qquad\partial_e\mathsf{Vol}(0)=\frac{3V^0_{\mathsf t}}{\#\mathsf I_{\mathsf t}},\qquad\partial_e\Big(\sum_o\mathsf L_o\Big)(0)=\frac{3\sqrt2}{12}\qquad\text{for every edge }e .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Write $x=x^{\mathsf t}$ and $n=n_{\mathsf t}$. Let $\mathsf T_x$ be the six-dimensional space of the infinitesimal rigid motions at $x$ and $\mathsf N$ its orthogonal complement in $(\R^3)^{\mathsf A_{\mathsf t}}$; its dimension is $3n-6=\#\mathsf I_{\mathsf t}$. By \cref{lem:p3-isostatic} the differential of $\mathsf F$ at $x$ has the kernel $\mathsf T_x$, so its restriction to $\mathsf N$ is an isomorphism onto $\R^{\mathsf I_{\mathsf t}}$. The map $(\mathsf g,q)\mapsto\mathsf gq$ from the product of the group of the proper motions and $x+\mathsf N$ into $(\R^3)^{\mathsf A_{\mathsf t}}$ has at $(\mathrm{id},x)$ the differential $\mathsf T_x\oplus\mathsf N\to(\R^3)^{\mathsf A_{\mathsf t}}$, which is an isomorphism. By the inverse function theorem there are a neighbourhood $\mathsf V$ of $x$ in $x+\mathsf N$ which $\mathsf F$ maps diffeomorphically onto a neighbourhood $\mathsf W$ of $0$, and a number $\eps_\natural\in(0,\frac1{100}]$ such that every tuple $p$ with $|p_a-x_a|\le\eps_\natural$ for all $a$ is $\mathsf gq$ with a proper motion $\mathsf g$ and $q\in\mathsf V$. The number $\eps_\natural$ may be decreased; one further condition of this kind is imposed in the proof of (d). Let $\mathsf q$ be the inverse of $\mathsf F|_{\mathsf V}$, and then choose $\delta_\natural\in(0,\frac1{100}]$ so small that the box with the sides $[-2\delta_\natural,2\delta_\natural]$ lies in $\mathsf W$ and $|\mathsf q(d)_a-x_a|\le\frac12\eps_\natural$ on $\mathsf B_{\mathsf t}$. If $p=\mathsf gq$ as above, then $\mathsf F(q)=\mathsf F(p)$, so $q=\mathsf q(\mathsf F(p))$.

(b) Every point of $\mathsf K(q)$ has a nearest point among the $q_a$, and the points with two nearest ones lie in finitely many planes; so $\sum_a\mathsf{sh}_a=\mathsf{Vol}$. The construction of $\mathsf K$, the regions of the nearest points and the distances commute with isometries of $\R^3$; with (a) this gives the last assertion. For the symmetries, let $d\in\mathsf B_{\mathsf t}$, $q=\mathsf q(d)$, and let $p$ be the tuple with $p_{\sigma(a)}=S_\sigma q_a$. Then $|p_{\sigma(a)}-x_{\sigma(a)}|=|S_\sigma(q_a-x_a)|\le\frac12\eps_\natural$ and $\mathsf F(p)=\sigma d\in\mathsf B_{\mathsf t}$, so $p=\mathsf g\,\mathsf q(\sigma d)$ by (a). Hence the isometry $\mathsf g^{-1}S_\sigma$ maps $q_a$ to $\mathsf q(\sigma d)_{\sigma(a)}$ for every $a$. As $\sigma$ maps faces to faces and diagonals to diagonals, this isometry maps $\mathsf K(q)$ onto $\mathsf K(\mathsf q(\sigma d))$, and the three identities follow.

(c) Let $q=\mathsf q(d)$ and $p=(1+\vartheta)q$. Then $|p_a-x_a|\le\vartheta|q_a|+\frac12\eps_\natural\le\eps_\natural$, because $|q_a|\le2$, and $\mathsf F(p)=d'$. By (b) the quantities formed with $p$, which are those of $q$ multiplied by $(1+\vartheta)^3$, $(1+\vartheta)^3$ and $1+\vartheta$, are the values of the three functions at $d'$.

(d) On each of the one or eight simplices of the model cell the map $\Phi_q$ is affine, it is the identity for $q=x$, and its gradient is a linear function of $q$; so $|\nabla\Phi_q-I|\le C\max_a|q_a-x_a|\le C\eps_\natural$ for the tuples within $\eps_\natural$ of $x$, and we choose $\eps_\natural$ so small that this is at most $\frac12$. Then $\Phi_q$ is injective on the convex model cell, each simplex is mapped to a simplex of the same orientation, and $\LL^3(\mathsf K(q))$ is the sum of the volumes of the image simplices, a polynomial in $q$. So $\mathsf{Vol}$ is of class $C^\infty$, and so is $\mathsf L_o$, which is at least $\sqrt2-\eps_\natural\ge1.3$. The bounds for the derivatives hold by compactness.

\emph{The shares are Lipschitz.} Let $q=\mathsf q(d)$, $q'=\mathsf q(d')$ and $t=\max_a|q_a-q'_a|\le C\max_e|d_e-d'_e|$. The map $T=\Phi_{q'}\circ\Phi_q^{-1}$ is a piecewise affine bijection from $\mathsf K(q)$ onto $\mathsf K(q')$ with $|Tx-x|\le t$ and $|\det\nabla T-1|\le Ct$. Let $\mathsf N_a(q)$ be the set of the points for which $q_a$ is nearest among the points of $q$. By the change of variables $x'=Tx$,
\[
 \big|\mathsf{sh}_a(d')-\mathsf{sh}_a(d)\big|\le Ct+\LL^3\big\{x\in\mathsf K(q):\ \text{exactly one of }x\in\mathsf N_a(q),\ Tx\in\mathsf N_a(q')\text{ holds}\big\}.
\]
For a point $x$ of the last set there is $b$ such that the numbers $F_b(x,q)=|x-q_a|^2-|x-q_b|^2$ and $F_b(Tx,q')$ are not both positive and not both nonpositive. All points in question lie in $B(0,2)$, so $|F_b(Tx,q')-F_b(x,q)|\le Ct$, and therefore $|F_b(x,q)|\le Ct$. As $F_b(\cdot,q)$ is an affine function with gradient $2(q_b-q_a)$ of norm at least $1.8$, the set of such $x$ in $B(0,2)$ is a slab of width at most $Ct$ and has volume at most $Ct$.

\emph{The values at $0$.} $\mathsf K(x)$ is the model cell, whose symmetries permute the vertices transitively; so the shares at $d=0$ are equal. By (b), $\partial_{\sigma(e)}\mathsf{Vol}(0)=\partial_e\mathsf{Vol}(0)$ for every symmetry, so all partial derivatives at $0$ are equal, the symmetries being transitive on the edges; and by (c) with $d=0$, $\mathsf{Vol}(\vartheta,\dots,\vartheta)=(1+\vartheta)^3V^0_{\mathsf t}$, so their sum is $3V^0_{\mathsf t}$. In the same way the function $\sum_o\mathsf L_o$ is invariant under the symmetries and equals $3\sqrt2(1+\vartheta)$ at $(\vartheta,\dots,\vartheta)$, and there are twelve edges.
\end{proof}
The constant $\eps_\natural$ enters the tolerance $\eps_{\rm fit}$ in \textup{(C2)} and the bound for $\zeta$ in \textup{(C5)}. By \eqref{eq:p3-deltasharp}, all numbers $d_e\in[-\zeta,\delta]$, $t_e\in[0,\delta]$, and all numbers between $t_e$ and $t_e+2\eta'$, lie in $[-\delta_\natural,\delta_\natural]$.

\subsection{Cells at a site}\label{sec:p3-cells}
Let $i$ be a site with $\varrho_i>R_*$. Then $i\notin Z$, so $\eta_i(1)\le\eta_*$, and all sites in $B(i,R_*)$ are regular. Let $\omega_i$ be a window at scale one on $B(i,\varkappa)$ with the error $\eta_i(1)$; the infimum in the definition of $\eta_i(1)$ is attained, as in Step~1 of the proof of \cref{lem:p3-chart}. \Cref{lem:p3-local} applies to $\omega_i$ and $j=i$; let $\Pi_i$, $\iota_i$ be a packing and a map as provided by it. A \emph{cell at $i$} is a set $\mathsf C$ of sites which contains $i$ and whose image under $\iota_i$ is the set of the vertices of a cell of $\Pi_i$, in the tiling of \cref{lem:p3-barlow-cells}; it is \emph{tetrahedral} or \emph{octahedral} accordingly. An \emph{edge} of $\mathsf C$ is a pair of its sites that is a contact, and a \emph{diagonal} of an octahedral cell is a pair of its sites that is not an edge.
\begin{lemma}[Cells are intrinsic \stR]\label{lem:p3-cells}
Let $i$ be a site with $\varrho_i>R_*$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A set of four sites containing $i$ is a tetrahedral cell at $i$ if and only if its six pairs are contacts. A set $\mathsf C$ of six sites containing $i$ is an octahedral cell at $i$ if and only if there is $k\in\mathsf C$ with $\hat\ell_{ik}\in(1.3,1.5)$ such that $\mathsf C\setminus\{i,k\}$ is the set of the sites that are in contact with both $i$ and $k$. In particular the cells at $i$ do not depend on the choice of $\omega_i$, $\Pi_i$ and $\iota_i$.
\item There are eight tetrahedral and six octahedral cells at $i$. Every contact $\{i,j\}$ is an edge of exactly two tetrahedral and two octahedral cells at $i$. An octahedral cell has twelve edges and three disjoint diagonals, and $\hat\ell_o\in(1.3,1.5)$ for each diagonal $o$. The sites $k$ with $\hat\ell_{ik}\in(1.3,1.5)$ are six in number, and each of them forms with $i$ a diagonal of exactly one octahedral cell at $i$. For every cell $\mathsf C$ at $i$ of the kind $\mathsf t$ there is a bijection $\mathsf a\colon\mathsf C\to\mathsf A_{\mathsf t}$ which maps the edges of $\mathsf C$ onto $\mathsf I_{\mathsf t}$, and it is unique up to the symmetries of the model.
\item If $\mathsf C$ is a cell at $i$ and $k\in\mathsf C$ is a site with $\varrho_k>R_*$, then $\mathsf C$ is a cell at $k$.
\item Let $j\ne i$ be a site with $\ell_{ij}<\rho'$. Then either $\{i,j\}$ is a contact; or $\hat\ell_{ij}\in(1.3,1.5)$, and then $\ell_{ij}\le\frac32$; or $\ell_{ij}\in(\frac32,\frac53)$ and $i$ is in contact with a site of hexagonal type. There are at most two sites $j$ of the third kind.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\iota=\iota_i$ and $\Pi=\Pi_i$. All sites that occur below lie within $4$ of $i$, so \cref{lem:p3-local}(b) applies to all pairs of them.

(a) If $\iota(\mathsf C)$ is a tetrahedron of the tiling, its points are at mutual distance one and the six pairs of $\mathsf C$ are contacts. Conversely, four sites in mutual contact have images at mutual distance one, which are the vertices of a tetrahedron of the tiling by \cref{lem:p3-barlow-cells}. Let $\iota(\mathsf C)$ be an octahedron of the tiling and $k\in\mathsf C$ the site whose image is opposite to $\iota(i)$. Then $|\iota(i)-\iota(k)|=\sqrt2$, so $\hat\ell_{ik}\in(1.3,1.5)$; the four other sites of $\mathsf C$ are in contact with $i$ and with $k$; and a site in contact with both has its image at distance one from $\iota(i)$ and $\iota(k)$, so it is one of the four, by the last assertion of \cref{lem:p3-barlow-cells}. Conversely, let $\hat\ell_{ik}\in(1.3,1.5)$. Then $|\iota(i)-\iota(k)|=\sqrt2$, and by \cref{lem:p3-barlow-cells} the point $\iota(k)$ is the vertex opposite to $\iota(i)$ in an octahedron of the tiling, whose four other vertices are the points of $\Pi$ at distance one from both. By \cref{lem:p3-local}(a),(b) these are the images of the sites in contact with $i$ and $k$. So the set $\mathsf C$ described in (a) is the preimage of the vertices of this octahedron.

(b) The counts are those of \cref{lem:p3-barlow-cells} for the point $\iota(i)$, transported by $\iota$: a site of the packing lies in eight tetrahedra and six octahedra, a contact in two and two, and the six points at distance $\sqrt2$ are the opposite vertices of the six octahedra. Two vertices of an octahedron of the tiling are at distance $1$ or $\sqrt2$, which gives the edges and the diagonals. The composition of $\iota$ with an isometry of the cell $\iota(\mathsf C)$ onto the model is a bijection $\mathsf a$ as stated, and two such bijections differ by a permutation of $\mathsf A_{\mathsf t}$ that maps edges to edges, which is a symmetry.

(c) For a tetrahedral cell this is clear from (a). Let $\mathsf C$ be octahedral, and let $k'\in\mathsf C$ be the site for which $\iota(k')$ is opposite to $\iota(k)$. As in the proof of (a), $\hat\ell_{kk'}\in(1.3,1.5)$, and the sites in contact with $k$ and $k'$ are the four other sites of $\mathsf C$. By (a), applied at the site $k$, $\mathsf C$ is a cell at $k$.

(d) By \eqref{eq:p3-dev}, $|\Psi(j)-\Psi(i)|\le(1+\eta')(1+\zeta)\rho'\le1.75$, so $j\in\mathsf N_i$ and $|\iota(j)-\iota(i)|\le1.77$. In a Barlow packing the squared distance of two points is $1,3,4,\dots$ if they lie in one layer, an integer if they lie in adjacent layers, $\frac83+h^2$ with $h^2\in\{0,\frac13,1,\frac43,\dots\}$ if they are two layers apart, where $h$ is the horizontal distance, and at least $6$ otherwise (proof of \cref{lem:p3-barlow-cells}). So the distances below $\sqrt{11/3}=1.91\ldots$ are $1$, $\sqrt2$, $\sqrt{8/3}$ and $\sqrt3$, and the distance $\sqrt{8/3}$ occurs only between two points two layers apart of which one lies vertically above the other. By \cref{lem:p3-local}(c) the distance $\sqrt3$ is excluded. If the distance is $1$ or $\sqrt2$, we have the first or the second case by \cref{lem:p3-local}(b), and $\ell_{ij}\le\hat\ell_{ij}$. Let it be $\sqrt{8/3}$. Then $\ell_{ij}\in(\frac32,\frac53)$ by \cref{lem:p3-local}(a) and \eqref{eq:p3-dev}. The two layers of $\iota(i)$ and $\iota(j)$ have the same offset, so the points of the layer between them have stars of hexagonal type; three of these points are at distance one from $\iota(i)$, and by \cref{lem:p3-local}(b) they are the images of sites of hexagonal type in contact with $i$. There is at most one such point $\iota(j)$ above and one below $\iota(i)$.
\end{proof}
Let $\mathsf C$ be a cell at $i$, of the kind $\mathsf t$, with a bijection $\mathsf a$ as in (b). The families $d_{\mathsf C}=(d_e)$ and $t_{\mathsf C}=(t_e)$ over the edges of $\mathsf C$ are regarded as points of $\mathsf B_{\mathsf t}$ by means of $\mathsf a$. Put
\begin{equation}\label{eq:p3-cellquant}
 V_{\mathsf C}=\mathsf{Vol}(d_{\mathsf C}),\qquad v_{k\mathsf C}=\mathsf{sh}_{\mathsf a(k)}(d_{\mathsf C})\quad(k\in\mathsf C),\qquad L_o=\mathsf L_{\mathsf a(o)}(d_{\mathsf C})\quad(o\text{ a diagonal of }\mathsf C).
\end{equation}
By \cref{lem:p3-model}(b) these numbers do not depend on the choice of $\mathsf a$. They are the \emph{reconstructed} volume, shares and diagonals; they depend only on the lengths of the edges of $\mathsf C$, and $\sum_{k\in\mathsf C}v_{k\mathsf C}=V_{\mathsf C}$.
\begin{lemma}[Volumes and diagonals \stR]\label{lem:p3-devcells}
Let $i$ be a site with $\varrho_i>R_*$. Then
\begin{equation}\label{eq:p3-shares}
 \Big|u_i-\sum_{\mathsf C}v_{i\mathsf C}\Big|\le C\,\eta_i(1),
\end{equation}
the sum being over the fourteen cells at $i$; and for every diagonal $o=\{i,k\}$ of an octahedral cell at $i$,
\begin{equation}\label{eq:p3-diag}
 |\ell_{ik}-L_o|\le C\,\eta_i(1).
\end{equation}
\end{lemma}
\begin{proof}
Let $\omega=\omega_i$, $\eta=\eta_i(1)$, and let $\Psi$, $\Pi$, $\iota$ be as above. For $x\in\Pi\cap B(\iota(i),13)$ let $k_x$ be the site with $\iota(k_x)=x$ and $p_x=\Psi(k_x)$, so that $|p_x-x|\le\eps_{\rm fit}$.

\emph{The developed cells.} Let $\mathsf C$ be a cell at $i$ and $p_{\mathsf C}$ the tuple of the points $\Psi(k)$, $k\in\mathsf C$. An isometry of the cell $\iota(\mathsf C)$ onto the model maps $p_{\mathsf C}$ to a tuple within $\eps_{\rm fit}\le\eps_\natural$ of $x^{\mathsf t}$, and for an edge $e=\{k,k'\}$ of $\mathsf C$ the number $t^\Psi_e:=|\Psi(k)-\Psi(k')|-1$ lies in $[t_e,t_e+2\eta']$ by \eqref{eq:p3-dev}. By \cref{lem:p3-model}(b), the reconstructed cell $\mathsf K(p_{\mathsf C})$, the set $\mathsf A_{i\mathsf C}$ of its points for which $\Psi(i)$ is nearest among the points of $p_{\mathsf C}$, and the diagonals satisfy
\[
 \LL^3(\mathsf A_{i\mathsf C})=\mathsf{sh}_{\mathsf a(i)}(t^\Psi_{\mathsf C}),\qquad|\Psi(i)-\Psi(k)|=\mathsf L_{\mathsf a(o)}(t^\Psi_{\mathsf C})\quad\text{for a diagonal }o=\{i,k\}.
\]
By \cref{lem:p3-model}(c),(d), with $1+\vartheta=1+\zeta$ and $1+t_e=(1+\zeta)(1+d_e)$,
\begin{equation}\label{eq:p3-devcell}
 \big|\LL^3(\mathsf A_{i\mathsf C})-(1+\zeta)^3v_{i\mathsf C}\big|\le2C_\natural\eta',\qquad\big||\Psi(i)-\Psi(k)|-(1+\zeta)L_o\big|\le24C_\natural\eta' .
\end{equation}
The second estimate, with $\hat\ell_{ik}\le|\Psi(i)-\Psi(k)|\le(1+\eta')\hat\ell_{ik}$ and $\hat\ell_{ik}\le\frac32$, gives \eqref{eq:p3-diag}.

\emph{The Voronoi cell.} We apply Steps~1 and~2 of the proof of \cref{lem:p3-chart} to the window $\omega_i$, with the centre $i$ in place of $i_\alpha$. They provide a $1$-separated set $Y_0\subset\R^3$ which coincides with $\mathcal Y$ in the ball $B(\Psi(i),\varkappa/2-7)$, and they show that the Voronoi cell $A_i$ of $\Psi(i)$ in $Y_0$ satisfies
\[
 \big|(1+\zeta)^3u_i-|A_i|\big|\le C\eta' .
\]
In view of \eqref{eq:p3-devcell} it remains to show that $A_i$ is the union of the fourteen sets $\mathsf A_{i\mathsf C}$ and that these overlap in null sets. Let $\mathcal K$ be the core of the cells of $\Pi$ that meet the open ball $B(\iota(i),3)$. The points of $\Pi$ within $2$ of $|\mathcal K|$ lie within $7$ of $\iota(i)$ and include all points of $\Pi$ in $B(\iota(i),5)$. By \cref{lem:p3-distorted}(b) the map $\Phi_p$ is injective on $B(\iota(i),3)$, and $\Phi_p(B(\iota(i),3))\supset B(\iota(i),\frac32-\eps_{\mathsf c})\supset B(\Psi(i),1.4)$; moreover $|\Phi_p-\mathrm{id}|\le\eps_{\rm fit}$, the values of $\Phi_p-\mathrm{id}$ being convex combinations of the vectors $p_x-x$. On a cell $\mathsf C'$ of $\mathcal K$ the map $\Phi_p$ depends only on the values of $p$ at the vertices, and $\Phi_p(\mathsf C')$ is the reconstructed cell of this tuple.

Every point $x'$ of $B(\Psi(i),1.4)$ has a point of $Y_0$ within $0.73$: it is $\Phi_p(\tilde x)$ for a point $\tilde x$ of a cell of $\mathcal K$, some vertex $y$ of this cell is within $1/\sqrt2$ of $\tilde x$, by the first inequalities in the proof of \cref{lem:p3-distorted}(c), and $|x'-p_y|\le2\eps_{\rm fit}+1/\sqrt2<0.73$; the point $p_y$ is a developed site within $5$ of $\Psi(i)$ and belongs to $Y_0$. The cell $A_i$ is convex and contains $\Psi(i)$. If it contained a point at distance more than $0.75$ from $\Psi(i)$, it would contain a point $x'$ at distance exactly $0.75$, for which $\Psi(i)$ would be a nearest point of $Y_0$, a contradiction. So $A_i\subset B(\Psi(i),0.75)\subset\Phi_p(B(\iota(i),3))$.

Let $x'\in A_i$, and let $\mathsf C'$ be a cell of $\mathcal K$ with $x'\in\Phi_p(\mathsf C')$. By \cref{lem:p3-distorted}(c) every point $p_{y'}$, $y'\in\Pi\cap B(\iota(i),5)$, for which $y'$ is not a vertex of $\mathsf C'$ is farther from $x'$ than the nearest of the points $p_y$ at the vertices $y$ of $\mathsf C'$. As $\Psi(i)=p_{\iota(i)}$ is a nearest point of $Y_0$ to $x'$, the point $\iota(i)$ is a vertex of $\mathsf C'$, so $\mathsf C'=\iota(\mathsf C)$ for a cell $\mathsf C$ at $i$, and $x'\in\mathsf A_{i\mathsf C}$. Conversely, let $x'\in\mathsf A_{i\mathsf C}$ for a cell $\mathsf C$ at $i$. Then $|x'-\Psi(i)|\le0.73$ by the argument above. By \cref{lem:p3-distorted}(c) the points $p_{y'}$ with $y'\in\Pi\cap B(\iota(i),5)$ are not nearer to $x'$ than $\Psi(i)$; and a point of $Y_0$ which is not of this form is at distance more than $4.9$ from $\Psi(i)$, because the points of $Y_0$ within $4.9$ of $\Psi(i)$ are developed sites whose images under $\iota$ lie in $B(\iota(i),5)$. So $x'\in A_i$. Finally, for two different cells at $i$ the sets $\Phi_p(\iota(\mathsf C))$ meet in the image of a common face, edge or vertex, by the injectivity of $\Phi_p$ on $B(\iota(i),3)$. Therefore $|A_i|=\sum_{\mathsf C}\LL^3(\mathsf A_{i\mathsf C})$, and \eqref{eq:p3-shares} follows from \eqref{eq:p3-devcell}.
\end{proof}

\subsection{The short shells}\label{sec:p3-short}
\paragraph{The remainder of a contact}
\begin{lemma}[Contact remainder \stR]\label{lem:p3-contact-remainder}
For $s>0$, $\delta_0>0$ and $-1<d\le\delta_0$,
\[
 W(1+d)-1+sd\ \ge\ \frac{s^2d^2}{2(1+s\delta_0)} .
\]
\end{lemma}
\begin{proof}
Since $\log(1+d)\le d$, $W(1+d)\ge e^{-sd}$. Put $z=sd$. For $z\ge0$, $e^{-z}-1+z=\int_0^z(1-e^{-t})\,\dd t\ge\int_0^z\frac t{1+t}\,\dd t\ge\frac{z^2}{2(1+z)}$, because $e^t\ge1+t$. For $z<0$, $e^{-z}-1+z\ge z^2/2$.
\end{proof}
\paragraph{The function of a cell and the constants $\delta_0$, $s_\sharp$} For the two models put, on $\mathsf B_{\mathsf t}$,
\[
 \Phi_{\mathsf T}(d)=P_s\big(\mathsf{Vol}(d)-V^0_{\mathsf T}\big),\qquad\Phi_{\mathsf O}(d)=P_s\big(\mathsf{Vol}(d)-V^0_{\mathsf O}\big)+\sum_o\big(W(\mathsf L_o(d))-W(\sqrt2)\big).
\]
By \cref{lem:p3-model}(d) and the chain rule,
\begin{equation}\label{eq:p3-dPhi}
 \partial_e\Phi_{\mathsf T}(0)=\frac{P_s}{12\sqrt2},\qquad\partial_e\Phi_{\mathsf O}(0)=\frac{\sqrt2}{12}\,P_s+\frac{\sqrt2}4\,W'(\sqrt2)\qquad\text{for every edge }e,
\end{equation}
since $3V^0_{\mathsf T}/6=\frac1{12\sqrt2}$ and $3V^0_{\mathsf O}/12=\frac{\sqrt2}{12}$. The second derivatives of $W\circ\mathsf L_o$ are bounded by $s(s+1)1.3^{-s-2}C_\natural^2+s\,1.3^{-s-1}C_\natural$, which is bounded independently of $s$, and $P_s\ge2\sqrt2\,s$ because $e_s\ge6$. Hence there is an absolute constant $C_{\rm Tay}$ such that for $s\ge19$ and $d\in\mathsf B_{\mathsf t}$
\begin{equation}\label{eq:p3-taylor}
 \Phi_{\mathsf t}(d)=\sum_e\partial_e\Phi_{\mathsf t}(0)\,d_e+\mathrm{Rem}_{\mathsf t}(d),\qquad|\mathrm{Rem}_{\mathsf t}(d)|\le C_{\rm Tay}P_s\sum_ed_e^2 .
\end{equation}
With this constant put
\begin{equation}\label{eq:p3-delta0}
 \delta_0=\min\Big\{\delta_\natural,\ \frac{3v}{4(4C_{\rm Tay}+1)e_{19}}\Big\},\qquad s_\sharp=\max\{19,\ 1/\delta_0\}.
\end{equation}
For $s\ge s_\sharp$ we have $P_s\le s\,e_{19}/(3v)$ and $1+s\delta_0\le2s\delta_0$, hence
\begin{equation}\label{eq:p3-quadcoef}
 \frac{s^2}{2(1+s\delta_0)}\ \ge\ \frac s{4\delta_0}\ \ge\ (4C_{\rm Tay}+1)P_s .
\end{equation}
Put
\begin{equation}\label{eq:p3-k}
 k=W'(1)+\frac{\sqrt2}2\,W'(\sqrt2)+\frac{P_sv}2 .
\end{equation}
By \eqref{eq:p3-dPhi}, $k-W'(1)=2\,\partial_e\Phi_{\mathsf T}(0)+2\,\partial_e\Phi_{\mathsf O}(0)$: this is the total coefficient of a contact that is an edge of two tetrahedral and two octahedral cells, and its volume part is $\frac v2$, in agreement with \cref{lem:p3-pressure-edge}.

\paragraph{Cells and weights} From now on the margin in the definition of $Y_*$ is $R_2=2$. Let $\mathcal C$ be the family of the sets $\mathsf C$ of sites which are cells at each of their vertices and all of whose vertices have $\varrho>R_*$. If $\varrho_i>R_*+2$, every cell at $i$ belongs to $\mathcal C$, by \cref{lem:p3-cells}(c), its vertices being within $\frac32$ of $i$; this is the case if $g_i\ne0$, because then $\varrho_i>r_0=R_*+60$. For $\mathsf C\in\mathcal C$ let $\bar g_{\mathsf C}$ be the mean of $g$ over the vertices and $\osc_{\mathsf C}g$ its oscillation over them. For a contact $e$ and for a diagonal $o$, $g_e$ and $g_o$ are the means of $g$ over the two endpoints. Let $\mathsf E_g$ be the set of the contacts $e$ with $g_e\ne0$; their endpoints have $\varrho>r_0-2$.
\begin{proposition}[The short shells \stR]\label{prop:p3-short}
Let $s\ge s_\sharp$. There is a constant $C$, independent of $s$, $\tau$, $J$, $L_0$ and $\zeta$, such that
\begin{align}
 \sum_ig_ir^{\rm sh}_i&\ \ge\ k\sum_{e\in\mathsf E_g}g_ed_e+\tfrac12P_sQ+\tfrac14(T')^{-s}H-CP_s\,\tau\Big\{M+K^3\big(e^{-\tau J}+\zeta\big)B\Big\}-C_{s,K,L_0}\mathcal R,\label{eq:p3-short-low}\\
 \sum_ig_ir^{\rm sh}_i&\ \le\ k\sum_{e\in\mathsf E_g}g_ed_e+C_s(Q+H)+C_{s,K}B+C_{s,K,L_0}\mathcal R .\label{eq:p3-short-up}
\end{align}
\end{proposition}
\begin{proof}
\emph{Step 1: the short pairs.} Let $g_i\ne0$. By \cref{lem:p3-cells}(d) the sites $j$ with $\chi(\ell_{ij})<1$, that is $\ell_{ij}<\rho'$, are the twelve sites in contact with $i$, the six sites that form a diagonal with $i$, and the set $\mathsf A_i$ of at most two sites of the third kind; and $\chi(\ell_{ij})=0$ for all of them, because $\ell_{ij}<\frac53<\rho$. The fourteen cells at $i$ have the ideal shares $8\cdot\frac1{24\sqrt2}+6\cdot\frac{\sqrt2}{18}=v$. Therefore
\begin{equation}\label{eq:p3-rsh}
\begin{aligned}
 r^{\rm sh}_i={}&\frac12\sum_{e\ni i}\big(W(1+d_e)-1\big)+\frac12\sum_{o\ni i}\big(W(\ell_o)-W(\sqrt2)\big)+P_s\sum_{\mathsf C\ni i}\Big(v_{i\mathsf C}-\frac{V^0_{\mathsf C}}{n_{\mathsf C}}\Big)\\
 &+P_s\Big(u_i-\sum_{\mathsf C\ni i}v_{i\mathsf C}\Big)+\frac12\sum_{j\in\mathsf A_i}W(\ell_{ij}),
\end{aligned}
\end{equation}
where $e$, $o$ and $\mathsf C$ run through the contacts at $i$, the diagonals at $i$ and the cells at $i$, and $V^0_{\mathsf C}$, $n_{\mathsf C}$ are the ideal volume and the number of the vertices of $\mathsf C$.

\emph{Step 2: summation by cells.} Multiply \eqref{eq:p3-rsh} by $g_i$ and sum. A contact $e=\{i,j\}$ receives $\frac12g_i$ from $i$ and $\frac12g_j$ from $j$, so the first terms add up to $\sum_{e\in\mathsf E_g}g_e(W(1+d_e)-1)$. By \cref{lem:p3-cells}(b),(c) the diagonals at the sites with $g\ne0$ are the diagonals of the octahedral cells of $\mathcal C$, each counted from both of its endpoints, and the cells at these sites belong to $\mathcal C$. So the second and third terms add up to
\[
 \sum_{\mathsf C\in\mathcal C}\bigg[\sum_{o\subset\mathsf C}g_o\big(W(\ell_o)-W(\sqrt2)\big)+P_s\sum_{i\in\mathsf C}g_i\Big(v_{i\mathsf C}-\frac{V^0_{\mathsf C}}{n_{\mathsf C}}\Big)\bigg],
\]
the first sum being empty for tetrahedral cells. We replace $\ell_o$ by the reconstructed diagonal $L_o$ of \eqref{eq:p3-cellquant}. Both numbers are at least $1.25$, and $|W'|\le s\,1.25^{-s-1}\le C$ there; by \eqref{eq:p3-diag}, applied at both endpoints, the change is at most $C\sum_ig_i\eta_i(1)\le C\cE$ in total. By \eqref{eq:p3-shares} the fourth terms of \eqref{eq:p3-rsh} contribute at most $CP_s\sum_ig_i\eta_i(1)\le CP_s\cE$ in absolute value. Now split, in each cell,
\begin{equation}\label{eq:p3-cellsplit}
 \sum_{i\in\mathsf C}g_i\Big(v_{i\mathsf C}-\frac{V^0_{\mathsf C}}{n_{\mathsf C}}\Big)=\bar g_{\mathsf C}\,(V_{\mathsf C}-V^0_{\mathsf C})+\sum_{i\in\mathsf C}(g_i-\bar g_{\mathsf C})\Big(v_{i\mathsf C}-\frac{V^0_{\mathsf C}}{n_{\mathsf C}}\Big),
\end{equation}
and likewise $\sum_og_o(W(L_o)-W(\sqrt2))=\bar g_{\mathsf C}\sum_o(W(L_o)-W(\sqrt2))+\sum_o(g_o-\bar g_{\mathsf C})(W(L_o)-W(\sqrt2))$, where we used that the three diagonals are disjoint, so that the mean of the three numbers $g_o$ is $\bar g_{\mathsf C}$. By \cref{lem:p3-model}(d), $|v_{i\mathsf C}-V^0_{\mathsf C}/n_{\mathsf C}|$ and $|W(L_o)-W(\sqrt2)|$ are at most $C\max_{e\subset\mathsf C}|d_e|$. With the functions $\Phi_{\mathsf t}$ we have obtained
\begin{equation}\label{eq:p3-main1}
\begin{gathered}
 \sum_ig_i\Big(r^{\rm sh}_i-\frac12\sum_{j\in\mathsf A_i}W(\ell_{ij})\Big)=\sum_{e\in\mathsf E_g}g_e\big(W(1+d_e)-1\big)+\sum_{\mathsf C\in\mathcal C}\bar g_{\mathsf C}\,\Phi_{\mathsf C}(d_{\mathsf C})+\mathsf R_1,\\
 |\mathsf R_1|\le CP_s(\mathcal X+\cE),
\end{gathered}
\end{equation}
where $\Phi_{\mathsf C}$ is $\Phi_{\mathsf T}$ or $\Phi_{\mathsf O}$ according to the kind of $\mathsf C$, and
\[
 \mathcal X=\sum_{\mathsf C\in\mathcal C}\osc_{\mathsf C}(g)\sum_{e\subset\mathsf C}|d_e| .
\]

\emph{Step 3: the expansion.} Insert \eqref{eq:p3-taylor} and replace $\bar g_{\mathsf C}$ by $g_e$ in the linear terms; the error is at most $CP_s\mathcal X$, because $|\bar g_{\mathsf C}-g_e|\le\osc_{\mathsf C}g$ and $|\partial_e\Phi_{\mathsf C}(0)|\le CP_s$. A contact $e\in\mathsf E_g$ has an endpoint $i$ with $g_i\ne0$; the cells of $\mathcal C$ of which it is an edge are cells at $i$, two tetrahedral and two octahedral ones by \cref{lem:p3-cells}(b), and all of these belong to $\mathcal C$. So the linear terms add up to $(k-W'(1))\sum_{e\in\mathsf E_g}g_ed_e$, by the remark after \eqref{eq:p3-k}. In the same way
\[
 \sum_{\mathsf C\in\mathcal C}\bar g_{\mathsf C}\sum_{e\subset\mathsf C}d_e^2\le4\sum_{e\in\mathsf E_g}g_ed_e^2+\mathcal X ,
\]
since $d_e^2\le|d_e|$. With $W'(1)=-s$, \eqref{eq:p3-main1} becomes
\begin{equation}\label{eq:p3-main2}
\begin{gathered}
 \sum_ig_i\Big(r^{\rm sh}_i-\frac12\sum_{j\in\mathsf A_i}W(\ell_{ij})\Big)=k\sum_{e\in\mathsf E_g}g_ed_e+\sum_{e\in\mathsf E_g}g_e\big(W(1+d_e)-1+sd_e\big)+\mathsf R_2,\\
 |\mathsf R_2|\le4C_{\rm Tay}P_s\sum_{e\in\mathsf E_g}g_ed_e^2+CP_s(\mathcal X+\cE).
\end{gathered}
\end{equation}

\emph{Step 4: the exchange losses.} We claim
\begin{equation}\label{eq:p3-X}
 \mathcal X\ \le\ C\tau\Big\{M+K^3\big(e^{-\tau J}+\zeta\big)B\Big\}+C_{K,L_0}\mathcal R .
\end{equation}
Only the cells with $\osc_{\mathsf C}g\ne0$ contribute; their vertices have $\varrho>r_0-2$, so they are regular and not marked. For an edge $e$ of such a cell and an endpoint $k_e$ of $e$ we have $\osc_{\mathsf C}g\le\osc_{B(k_e,2)}g$, and $e$ is an edge of at most four cells of $\mathcal C$. Since $g=f(1-\lambda)$ and $0\le f,\lambda\le1$,
\[
 \osc_{B(k,2)}g\le\osc_{B(k,2)}f+\sup_{B(k,2)}f\cdot\osc_{B(k,2)}\lambda\le2\osc_{B(k,2)}f+f_k\osc_{B(k,2)}\lambda .
\]
So $\mathcal X\le4\sum_e|d_e|\big(2\osc_{B(k_e,2)}f+f_{k_e}\osc_{B(k_e,2)}\lambda\big)$, the sum being over the contacts between sites with $\varrho>r_0-2$. Choose $k_e$ in $Y_*$ if $e$ has an endpoint there. A site is chosen for at most twelve contacts.

\emph{The oscillation of $f$.} If $k_e\in Y_*$, then $|d_e|\le\sqrt{q_{k_e}}$ by \eqref{eq:p3-charges}, and $\sqrt{q_k}\osc_{B(k,2)}f$ is at most the term $D=1$ of $\flux(f)$ at $k$. Otherwise $\varrho_{k_e}\le r_0+J+R_2=K+1$ and $|d_e|\le1$, and \eqref{eq:p3-collar} applies with $K'=K+1$ and $R=2$. Together these terms are at most $C\flux(f)+C_{K,L_0}\mathcal R$.

\emph{The oscillation of $\lambda$.} The cut-off is constant on $\{\varrho\le r_0\}$ and on $\{\varrho\ge r_0+J\}$, so $\osc_{B(k,2)}\lambda=0$ unless $\varrho_k<K+1$; and $\osc_{B(k,2)}\lambda\le C\tau(\lambda_k+e^{-\tau J})$ by Step~2 of the proof of \cref{prop:p3-P}. For a regular site $k$ outside $Z$ we have $\sum_{e\ni k}|d_e|\le\sum_{e\ni k}(t_e+2\zeta)=z_k+24\zeta$ by \eqref{eq:p3-z}. Hence, with $z_k\le1$, $\lambda_k\le1$ and \eqref{eq:p3-collar},
\begin{align*}
 \sum_e|d_e|f_{k_e}\osc_{B(k_e,2)}\lambda&\le C\tau\!\!\sum_{k:\,\varrho_k\le K+1}\!\!f_k(\lambda_k+e^{-\tau J})(z_k+24\zeta)\\
 &\le C\tau\Big\{M+\big(e^{-\tau J}+\zeta\big)\big(K^3B+C_{K,L_0}\mathcal R\big)\Big\}.
\end{align*}
This proves \eqref{eq:p3-X}.

\emph{Step 5: the quadratic gain.} By \eqref{eq:p3-deltasharp} and \textup{(C5)}, $-1<-\zeta\le d_e\le\delta\le\delta_0$ for all contacts. By \cref{lem:p3-contact-remainder} and \eqref{eq:p3-quadcoef}, for $s\ge s_\sharp$ the second sum in \eqref{eq:p3-main2} is at least $(4C_{\rm Tay}+1)P_s\sum_{e\in\mathsf E_g}g_ed_e^2$. Moreover
\begin{equation}\label{eq:p3-gain}
 \sum_{e\in\mathsf E_g}g_ed_e^2=\frac12\sum_ig_i\sum_{e\ni i}d_e^2\ \ge\ \frac12\sum_{i\in Y_*}f_i\sum_{e\ni i}d_e^2=\frac12\,Q ,
\end{equation}
because $g=f$ on $Y_*$. With \eqref{eq:p3-main2} and \eqref{eq:p3-X},
\[
 \sum_ig_i\Big(r^{\rm sh}_i-\frac12\sum_{j\in\mathsf A_i}W(\ell_{ij})\Big)\ \ge\ k\sum_{e\in\mathsf E_g}g_ed_e+\tfrac12P_sQ-CP_s\,\tau\Big\{M+K^3\big(e^{-\tau J}+\zeta\big)B\Big\}-C_{s,K,L_0}\mathcal R .
\]

\emph{Step 6: the pairs that distinguish hexagonal stars.} Let $i\in Y_*$ be of hexagonal type, with the twelve contacts $\{i,j_a\}$ and an ideal star $\{u_a\}$ of hexagonal type as in \eqref{eq:p3-regular}. The star contains exactly three pairs of spokes at distance $\sqrt{8/3}$, the pairs $u_m^+,u_m^-$ (proof of \cref{lem:p3-stars}(a)); the corresponding three pairs $\{j_a,j_b\}$ are \emph{nominated} by $i$. By \eqref{eq:p3-regular},
\begin{equation}\label{eq:p3-hcp}
 \tfrac32<\frac{\sqrt{8/3}-\delta}{1+\zeta}\le\ell_{j_aj_b}\le\hat\ell_{j_aj_b}\le\sqrt{8/3}+\delta<T' .
\end{equation}
A nominated pair $\{a,b\}$ is therefore neither a contact nor a diagonal at $a$, and $b\in\mathsf A_a$ if $g_a\ne0$. The sites $a,b$ are within $1+\delta$ of $i$, so $\varrho>r_0+J$ at both, by the margin $R_2=2$, and $g=f$ there. A pair is nominated by at most twelve sites, since a nominating site is in contact with $a$. All terms being nonnegative,
\begin{align*}
 \sum_ig_i\,\frac12\sum_{j\in\mathsf A_i}W(\ell_{ij})&\ \ge\ \sum_{\{a,b\}\ \mathrm{nominated}}\frac{f_a+f_b}2\,(T')^{-s}\\
 &\ \ge\ \frac{(T')^{-s}}{12}\sum_{i\in Y_*\ \mathrm{hexagonal}}3\big(f_i-\osc_{B(i,2)}f\big)\ \ge\ \tfrac14(T')^{-s}\big(H-\flux(f)\big),
\end{align*}
because $q_i\ge1$ at these sites. Together with Step~5 this proves \eqref{eq:p3-short-low}.

\emph{Step 7: the upper bound.} For $-\frac18\le d\le\delta$, $W(1+d)-1+sd\le C_sd^2$. By \eqref{eq:p3-gain} and \eqref{eq:p3-collar},
\[
 \sum_{e\in\mathsf E_g}g_ed_e^2\le\frac12Q+6\delta^2\!\!\sum_{i\notin Y_*,\ g_i\ne0}\!\!f_i\le\frac12Q+CK^3B+C_{K,L_0}\mathcal R ,
\]
since the sites of the last sum have $\varrho_i\le K+1$. A site of $\mathsf A_i$ contributes at most $\frac12$ to $r^{\rm sh}_i$, because $\ell_{ij}>1$; there are at most two of them; and $\mathsf A_i$ is empty unless $i$ is in contact with a site $h$ of hexagonal type, for which $\varrho_h>r_0-2$. Hence
\[
 \sum_ig_i\,\frac12\sum_{j\in\mathsf A_i}W(\ell_{ij})\le\sum_h12\big(f_h+\osc_{B(h,2)}f\big)\le12\big(H+\flux(f)\big)+CK^3B+C_{K,L_0}\mathcal R ,
\]
the sum being over the sites $h$ of hexagonal type with $\varrho_h>r_0-2$: those in $Y_*$ give the first term, and the others have $\varrho_h\le K+1$ and are estimated by \eqref{eq:p3-collar}. The remainder $R_2$ contains the term $CP_s\mathsf X$, and the bound \eqref{eq:p3-X} for $\mathsf X$ contains $M=\sum_if_i\lambda_iz_i$. Since $\lambda_i=0$ for $\varrho_i\ge r_0+J$ and $z_i\le1$, we have $M\le\sum_{i:\,\varrho_i\le K}f_i\le CK^3B+C_{K,L_0}\mathcal R$ by \eqref{eq:p3-collar} with $K'=K$ and $R=0$. With \eqref{eq:p3-main2} and \eqref{eq:p3-X} this gives \eqref{eq:p3-short-up}.
\end{proof}

\subsection{Large lattice patches}\label{sec:p3-patch}
The bands of scale $D$ require a correspondence between the sites and the points of $L$ over distances of order $D$, with errors that are controlled by powers of $D$. A compactness argument cannot give this; the labels of \cref{lem:p3-local} are transported along chains of contacts instead.

Let $\mathsf G$ be the group of the $48$ signed permutation matrices. It preserves $L$ and $\mathsf S_{\rm c}$. Two spokes are \emph{adjacent} if their distance is one.
\begin{lemma}[The graph of a cubic star \stR]\label{lem:p3-stargraph}
Every bijection of $\mathsf S_{\rm c}$ onto itself that maps adjacent spokes to adjacent spokes is the restriction of a unique element of $\mathsf G$. An orthogonal map that preserves $L$ belongs to $\mathsf G$.
\end{lemma}
\begin{proof}
For $\epsilon\in\{\pm1\}^3$ let $\mathsf T_\epsilon$ be the set of the three spokes $(\epsilon_1,\epsilon_2,0)/\sqrt2$, $(\epsilon_1,0,\epsilon_3)/\sqrt2$, $(0,\epsilon_2,\epsilon_3)/\sqrt2$. Each spoke lies in exactly two of these sets, those for the two $\epsilon$ that agree with it in its two nonzero coordinates. Two spokes with the same vanishing coordinate have the scalar product $0$ or $\pm1$, and two spokes with different vanishing coordinates have the scalar product $\frac12$ if their common nonzero coordinate has the same sign, and $-\frac12$ otherwise. So two spokes are adjacent if and only if they lie in a common set $\mathsf T_\epsilon$. In other words: the spokes are the edges of the cube with the vertices $\epsilon$, in which two vertices are joined if they differ in one coordinate; $\mathsf T_\epsilon$ is the set of the three edges at the vertex $\epsilon$; and two spokes are adjacent if and only if the two edges have a common vertex. Three mutually adjacent spokes are three edges of which any two have a common vertex; as the graph of the cube contains no triangle, they are the three edges at one vertex.

Let $\pi$ be a bijection as in the statement. It permutes the eight sets $\mathsf T_\epsilon$ and so induces a permutation $\pi_{\mathsf V}$ of the vertices. Two vertices are joined if and only if their sets have a common spoke, so $\pi_{\mathsf V}$ is an automorphism of the graph of the cube; and $\pi$ is determined by $\pi_{\mathsf V}$, a spoke being the common element of two sets. An automorphism of the graph of the cube is determined by the images of a vertex and of its three neighbours: a vertex at distance two is the second common neighbour of two of these, and the antipode is the common neighbour of the three vertices at distance two. So there are at most $8\cdot6=48$ automorphisms. The elements of $\mathsf G$ act on the vertices $\epsilon$ as automorphisms, different elements act differently, and $A\in\mathsf G$ maps $\mathsf T_\epsilon$ onto $\mathsf T_{A\epsilon}$. Hence $\pi_{\mathsf V}$ is induced by a unique $A\in\mathsf G$, and $\pi(u)=Au$ for all spokes. Finally, an orthogonal map that preserves $L$ preserves $\mathsf S_{\rm c}$, the set of the vectors of $L$ of length one, and the scalar products; so it coincides on $\mathsf S_{\rm c}$ with an element of $\mathsf G$, and is equal to it.
\end{proof}
\begin{lemma}[Lattice patches \stR]\label{lem:p3-patch}
Let $\omega$ be a window at a dyadic scale $D$ on $B(i_0,\varkappa D)$ with error $\eta\le\eta_*$, and $n\ge9$ an integer with $2n+R_*+4\le\varkappa D$. Suppose that every site in $B(i_0,2n+R_*)$ is regular and of cubic type, and that
\begin{equation}\label{eq:p3-patchsmall}
 10\,C_{\mathsf c}\,n^2E\le\tfrac1{100},\qquad E:=\max\{|d_e|:\ e\subset B(i_0,2n+11)\}+2\eta' .
\end{equation}
For $0\le r\le n$ let $\mathcal S_r$ be the set of the sites that are joined to $i_0$ by a chain of at most $r$ contacts, and $\mathcal S=\mathcal S_n$. There are $U\in\mathrm O(3)$ and an injective map $\mathsf z\colon\mathcal S\to L$ with $\mathsf z(i_0)=0$ and the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\big|\Psi^0(k)-\Psi^0(i_0)-U\mathsf z(k)\big|\le10\,C_{\mathsf c}\,n^2E$ for all $k\in\mathcal S$.
\item Let $k\in\mathcal S_{n-1}$. A site $k'$ is in contact with $k$ if and only if $k'\in\mathcal S$ and $|\mathsf z(k')-\mathsf z(k)|=1$; and $\mathsf z$ maps the twelve sites in contact with $k$ onto $\mathsf z(k)+\mathsf S_{\rm c}$.
\item $\mathsf z(\mathcal S_r)\supset L\cap B(0,r/3)$ for $0\le r\le n$, and $\mathcal S$ contains every site $k$ with $d(i_0,k)\le\frac{n-6}3-1$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1: local data.} A chain of $r$ contacts has length at most $(1+\delta)r$, so $\mathcal S\subset B(i_0,2n)$. Every site $j\in B(i_0,2n)$ satisfies the hypotheses of \cref{lem:p3-local}(d), and $E_j\le E$. We fix for each such $j$ labels $\lambda_j$ and a frame $U_j$ as provided there; \eqref{eq:p3-loc} holds with the error $2C_{\mathsf c}E=:\eps_1$, and $\eps_1\le10^{-4}$ by \eqref{eq:p3-patchsmall}.

\emph{Step 2: two sites in contact.} Let $j,j'\in B(i_0,2n)$ be in contact, and $w=\lambda_j(j')$, a spoke by \eqref{eq:p3-starlabels}. We claim that there is $A\in\mathsf G$ with
\begin{equation}\label{eq:p3-transition}
 \lambda_{j'}(k)=A\big(\lambda_j(k)-w\big)\quad\text{for all sites $k$ with }|\lambda_j(k)|\le7,\qquad\|U_j-U_{j'}A\|\le9\eps_1 .
\end{equation}
Let $k$ be such a site. Then $|\Psi(k)-\Psi(j')|\le8.1$, so $k$ has a label at $j'$. By \eqref{eq:p3-loc} at $j$, for $k$ and for $j'$, and at $j'$ for $k$,
\[
 \big|U_j(\lambda_j(k)-w)-U_{j'}\lambda_{j'}(k)\big|\le3\eps_1 .
\]
So the map $\varphi=\lambda_{j'}\circ\lambda_j^{-1}$, defined on $L\cap B(0,7)$ with values in $L\cap B(0,9.5)$, changes the distance of two points by at most $6\eps_1$. The squared distances of the points of $L=2^{-1/2}D_3$ are integers, and the sum of the two distances in question is at most $33$; as $6\cdot33\,\eps_1<1$, the map $\varphi$ preserves distances. Its domain contains four affinely independent points, so it is the restriction of a unique isometry of $\R^3$, and $\varphi(w)=\lambda_{j'}(j')=0$; that is, $\varphi(z)=A(z-w)$ with $A\in\mathrm O(3)$. For every spoke $u$ the point $u+w$ lies in the domain, so $Au\in L$; hence $A\mathsf S_{\rm c}=\mathsf S_{\rm c}$, $AL=L$, and $A\in\mathsf G$ by \cref{lem:p3-stargraph}. The displayed estimate now reads $|(U_j-U_{j'}A)u|\le3\eps_1$ for all spokes $u$. Every unit vector is a combination of the spokes $(1,1,0)/\sqrt2$, $(1,0,1)/\sqrt2$, $(0,1,1)/\sqrt2$ with coefficients of absolute sum at most $\sqrt6$, because the inverse of the matrix with these columns has the norm $\sqrt2$. This gives \eqref{eq:p3-transition}.

\emph{Step 3: transport along a chain.} Let $j_0=i_0,j_1,\dots,j_r$ be sites with $r\le n$ in which consecutive ones are in contact, and let $A_m$, $w_m$ be the data of Step~2 for the pair $j_{m-1},j_m$. Put $P_0=I$, $P_m=A_mP_{m-1}\in\mathsf G$, $z_0=0$ and $z_m=z_{m-1}+P_{m-1}^{-1}w_m\in L$. Then
\begin{equation}\label{eq:p3-drift}
 \|U_{j_m}P_m-U_{i_0}\|\le9m\,\eps_1,\qquad\big|\Psi^0(j_m)-\Psi^0(i_0)-U_{i_0}z_m\big|\le5m^2\eps_1 .
\end{equation}
The first bound follows by induction from $\|U_{j_m}A_mP_{m-1}-U_{j_{m-1}}P_{m-1}\|=\|U_{j_m}A_m-U_{j_{m-1}}\|\le9\eps_1$. For the second, \eqref{eq:p3-loc} at $j_{m-1}$ gives $\Psi^0(j_m)-\Psi^0(j_{m-1})=U_{j_{m-1}}w_m+\epsilon_m$ with $|\epsilon_m|\le\eps_1$, and $U_{j_{m-1}}w_m=U_{j_{m-1}}P_{m-1}(z_m-z_{m-1})$ differs from $U_{i_0}(z_m-z_{m-1})$ by at most $9(m-1)\eps_1$; the sum of these errors over the steps is at most $(r+\frac92r(r-1))\eps_1\le5r^2\eps_1$.

\emph{Step 4: the labelling.} If two chains of at most $n$ contacts lead from $i_0$ to the same site, their end labels $z_r$, $z'_{r'}$ satisfy $|z_r-z'_{r'}|\le10n^2\eps_1\le\frac1{50}$ by \eqref{eq:p3-drift} and \eqref{eq:p3-patchsmall}, so they are equal, the points of $L$ being $1$-separated. Let $\mathsf z(k)$ be the common end label of the chains from $i_0$ to $k\in\mathcal S$, and $U=U_{i_0}$. Then (a) is \eqref{eq:p3-drift}. If $\mathsf z(k)=\mathsf z(k')$, then $|\Psi^0(k)-\Psi^0(k')|\le\frac1{50}$ by (a), so $k=k'$, the developed sites being $(1+\zeta)^{-1}$-separated.

(b) Let a chain of $r\le n-1$ contacts lead from $i_0$ to $k$, with the matrix $P_r$. If $k'$ is in contact with $k$, the chain extended by $k'$ shows that $k'\in\mathcal S$ and $\mathsf z(k')=\mathsf z(k)+P_r^{-1}\lambda_k(k')$. By \eqref{eq:p3-starlabels}, $\lambda_k$ maps the twelve sites in contact with $k$ onto $\mathsf S_{\rm c}$, and $P_r^{-1}\mathsf S_{\rm c}=\mathsf S_{\rm c}$. So $\mathsf z$ maps these twelve sites onto $\mathsf z(k)+\mathsf S_{\rm c}$. If $k'\in\mathcal S$ and $|\mathsf z(k')-\mathsf z(k)|=1$, then $\mathsf z(k')=\mathsf z(k'')$ for one of the twelve, and $k'=k''$ by injectivity.

(c) Let $z\in L$ with $|z|\le r/3$. The three spokes named in Step~2 form a basis of $L$, and $z$ is a combination of them with integers of absolute sum at most $\sqrt6|z|\le r$. So there is a chain $0=z_0,z_1,\dots,z_{r'}=z$ in $L$ with $r'\le r$ in which consecutive points differ by spokes. By (b) and induction there are sites $k_0=i_0,k_1,\dots,k_{r'}$, consecutive ones in contact, with $\mathsf z(k_m)=z_m$. So $z\in\mathsf z(\mathcal S_r)$.

Let $k$ be a site with $d(i_0,k)\le\frac{n-6}3-1$. By \eqref{eq:p3-patchsmall}, $\eta'n^2\le1$, so $\mathsf d_0:=|\Psi^0(k)-\Psi^0(i_0)|\le\frac{n-6}3$ by \eqref{eq:p3-dev0}. We construct sites $k_0=k,k_1,\dots$, consecutive ones in contact, whose distances $\mathsf d_m=|\Psi^0(k_m)-\Psi^0(i_0)|$ decrease; they lie in $B(i_0,2n)$. Let $\mathsf d_m\ge2$ and let $\nu$ be the unit vector from $\Psi^0(k_m)$ to $\Psi^0(i_0)$. By the supporting inequality (\cref{lem:p3-stars}(e)) there is a spoke $u$ with $U_{k_m}u\cdot\nu\ge1/\sqrt2$. Let $k_{m+1}$ be the site in contact with $k_m$ with $\lambda_{k_m}(k_{m+1})=u$. By \eqref{eq:p3-loc}, $\Psi^0(k_{m+1})-\Psi^0(k_m)=U_{k_m}u+\epsilon$ with $|\epsilon|\le\eps_1$, and
\[
 \mathsf d_{m+1}^2=|\mathsf d_m\nu-U_{k_m}u-\epsilon|^2\le\mathsf d_m^2-2\mathsf d_m\big(\tfrac1{\sqrt2}-\eps_1\big)+(1+\eps_1)^2\le\big(\mathsf d_m-\tfrac13\big)^2 ,
\]
the last inequality because $\mathsf d_m\ge2$. After at most $3\mathsf d_0$ steps we arrive at a site $k_m$ with $\mathsf d_m<2$. Then $i_0$ has a label $z'=\lambda_{k_m}(i_0)$ with $|z'|\le2+\eps_1$, and as in the first part $z'$ is the end of a chain in $L$ of at most six steps from $0$ whose points have norm at most $6$. By \eqref{eq:p3-starlabels} the sites with these labels at $k_m$ form a chain of contacts from $k_m$ to $i_0$. Altogether $k$ is joined to $i_0$ by at most $3\mathsf d_0+6\le n$ contacts.
\end{proof}
\begin{lemma}[Uniqueness of the labels \stR]\label{lem:p3-relabel}
Let $R\ge1$, let $\mathcal T$ be a set of sites, $\mathsf z\colon\mathcal T\to L\cap B(0,R+1)$ a bijection and $\mathsf z'\colon\mathcal T\to L$ an injective map, such that for all $k,k'\in\mathcal T$
\[
 |\mathsf z(k)-\mathsf z(k')|=1\iff\{k,k'\}\text{ is a contact}\iff|\mathsf z'(k)-\mathsf z'(k')|=1 .
\]
Then there is $A\in\mathsf G$ such that $\mathsf z'(k)=\mathsf z'(k_0)+A\,\mathsf z(k)$ for all $k\in\mathcal T$ with $|\mathsf z(k)|\le R$, where $\mathsf z(k_0)=0$.
\end{lemma}
\begin{proof}
The map $\varphi=\mathsf z'\circ\mathsf z^{-1}$ from $L\cap B(0,R+1)$ into $L$ is injective, and $|\varphi(z)-\varphi(z')|=1$ if and only if $|z-z'|=1$. Let $|z|\le R$. Then $\varphi$ maps the twelve points $z+u$, $u\in\mathsf S_{\rm c}$, to twelve different points of $\varphi(z)+\mathsf S_{\rm c}$, and $u\mapsto\varphi(z+u)-\varphi(z)$ is a bijection of $\mathsf S_{\rm c}$ which maps adjacent spokes to adjacent spokes. By \cref{lem:p3-stargraph} it is $u\mapsto A_zu$ with $A_z\in\mathsf G$.

Let $w$ be a spoke with $|z+w|\le R$. Then $\varphi(z)=\varphi(z+w)+A_{z+w}(-w)$ and $\varphi(z+w)=\varphi(z)+A_zw$, so $A_{z+w}w=A_zw$. If $w'$ is a spoke adjacent to $w$, then $w'-w$ is a spoke, and $\varphi(z+w')$ equals both $\varphi(z)+A_zw'$ and $\varphi(z+w)+A_{z+w}(w'-w)$; so $A_{z+w}(w'-w)=A_z(w'-w)$. For $w=(1,1,0)/\sqrt2$ the vectors $w$, $w'-w$, $w''-w$ with $w'=(1,0,1)/\sqrt2$ and $w''=(0,1,1)/\sqrt2$ are linearly independent, and $\mathsf G$ is transitive on the spokes; hence $A_{z+w}=A_z$. By the supporting inequality, as in the proof of \cref{lem:p3-local}(d), every point of $L\cap B(0,R)$ is joined to $0$ by a chain of points of decreasing norms in which consecutive points differ by spokes. So $A_z=A_0=:A$ for all $|z|\le R$, and, by induction along such a chain, $\varphi(z)=\varphi(0)+Az$.
\end{proof}

\subsection{The band estimate}\label{sec:p3-bands}
The following constants are fixed, after $J$ and $L_0$ and before $s$:
\begin{equation}\label{eq:p3-bandconst}
 m=60,\qquad a_0=2m+R_*+20,\qquad\varkappa_0=8L_0+2R_*+400+2m,\qquad c=\min\Big\{\eta_*,\ \frac1{7000\,C_{\mathsf c}m^2}\Big\}.
\end{equation}
The number $\varkappa_0$ is the padding of the windows in \cref{thm:p3-W}; it satisfies \textup{(C7)}, and $2mD+R_*+4\le\varkappa_0D$ for all $D\ge1$. The infimum in the definition of $\eta_i(D)$ is attained, as for $D=1$.

\paragraph{Marks at the scale $D$} Let $D$ be dyadic. The following sites are \emph{marks}:
\begin{enumerate}[label=\textup{(m\arabic*)}]
\item the sites of the collar $Y\setminus Y_*$, that is, the sites with $\varrho_i\le r_0+J+2=K+1$;
\item the sites of $Y_*$ of hexagonal type;
\item the sites of $Y_*$ that have a contact $e$ with $|d_e|>cD^{-3}$;
\item the sites with $\eta_i(D)>cD^{-3}$.
\end{enumerate}
A site $i$ is \emph{retained} at the scale $D$ if no mark lies in $B(i,a_0D)$, and \emph{rejected} otherwise. A contact is \emph{far} if at least one of its endpoints has no mark within $2a_0D$, and \emph{near} otherwise. If $B(i,tD)$ contains no mark, then all sites in it belong to $Y_*$, so they are regular with $\varrho>r_0+J$ and $g=f$ there; they are of cubic type; and all contacts with an endpoint in it have $|d_e|\le cD^{-3}$.
\begin{proposition}[Band estimate \stR]\label{prop:p3-band}
For every dyadic $D$ and every $s\ge19$,
\begin{equation}\label{eq:p3-band}
\begin{aligned}
 \Big|\sum_ig_ir_{iD}-\bar\alpha_D\sum_{e\in\mathsf E_g}g_ed_e\Big|\ \le\ &C_{\rm band}\,A_D\Big[D^{14}(B+H+Q)+D^{11}\sum_i\eta_i(D)+D^8\,\#Z\Big]\\
 &+C_{\rm band}\,A_D\,D^{14}\sum_i\sqrt{q_i}\,\osc_{B(i,C_\flux D)}f ,
\end{aligned}
\end{equation}
where
\begin{equation}\label{eq:p3-Cband}
 C_{\rm band}=C\,a_0^3\big(K^3+c^{-2}\big)
\end{equation}
does not depend on $s$, and $C_\flux\ge3a_0+K+3$. Moreover
\begin{equation}\label{eq:p3-bandsum}
 \sum_DD^{14}A_D\le10^6\,2^{30}(1+s)^2\Big(\frac{17}{10}\Big)^{-s},\qquad A_D\le10^6(1+s)^2\,2^s\,D^{-s}.
\end{equation}
\end{proposition}
The proof gives the exponents $\frac{27}2$, $\frac{21}2$ and $\frac{15}2$ in place of $14$, $11$ and $8$; the statement uses those of the source, which are the ones in \cref{thm:p3-W}. The half power is the factor $D^{1/2}$ of the counts \eqref{eq:p3-G2D} at the scale $D$; on a space with $\mathsf R_\circ=\infty$ it is absent. The term with $\#Z$ is kept separate, so that a failure at scale one is not counted again as a failure of every larger window. For a finitely supported weight all sums are finite.
\begin{proof}
Fix $D$ and put $n=mD$.

\emph{Step 1: patches.} Let $i$ be a retained site and $\omega$ a window at the scale $D$ about $i$ with the error $\eta=\eta_i(D)\le cD^{-3}$. We verify the hypotheses of \cref{lem:p3-patch} for $i_0=i$. The domain is $B(i,\varkappa_0D)$, and $2n+R_*+4\le\varkappa_0D$. The ball $B(i,2n+R_*)$ lies in $B(i,a_0D)$, so its sites are regular and of cubic type. The contacts in $B(i,2n+11)$ have $|d_e|\le cD^{-3}$, and $\eta'\le3\eta$, so $E\le7cD^{-3}$ and $10C_{\mathsf c}n^2E\le70C_{\mathsf c}m^2c\le\frac1{100}$ by \eqref{eq:p3-bandconst}. Let $\mathcal S^i$, $\mathsf z_i$, $U$ be as provided by the lemma, and
\begin{equation}\label{eq:p3-epsn}
 \eps:=10C_{\mathsf c}n^2E\le\tfrac1{100},\qquad\eps\le CD^2(U_i+\eta'),\qquad U_i:=\max\{|d_e|:\ e\subset B(i,a_0D)\}.
\end{equation}
We note two consequences of (c), in which $n=60D$. First, every $z\in L$ with $|z|\le\frac{n-1}3$, in particular with $|z|\le2D+5$, is the label of a site $k_z\in\mathcal S^i_{n-1}$. Secondly, every site within $4D+12$ of $i$ belongs to $\mathcal S^i$, because $4D+12\le\frac{n-6}3-1$; by (a) and \eqref{eq:p3-dev0} its label has norm at most $(1+\eta')(4D+12)+\eps\le\frac{n-1}3$, so it belongs to $\mathcal S^i_{n-1}$, the labelling being injective. The same holds for a window at the scale $D$ about an endpoint $k$ of a far contact, with $i_0=k$: then $B(k,2a_0D)$ contains no mark, and $\eta_k(D)\le cD^{-3}$.

\emph{Step 2: the expansion of a retained row.} Let $i$ be retained. For a pair $c=\{z,z'\}$ of points of $L\cap B(0,2D+4)$ at distance one, the sites $k_z,k_{z'}$ are in contact by (b); let $e(c)$ be this contact. We fix equivariant coefficients $\kappa_{xy,c}$ as in \cref{lem:p3-bonds}, and put
\begin{equation}\label{eq:p3-cie}
 c_{ie}=\frac12\sum_{y\in L,\ 0<|y|<2D}W_D'(|y|)\,\kappa_{0y,c}\quad\text{if }e=e(c)\text{ with }c\subset B(0,2D+3),
\end{equation}
and $c_{ie}=0$ for all other contacts $e$.
We claim
\begin{equation}\label{eq:p3-rowexp}
 r_{iD}=\sum_ec_{ie}d_e+\mathrm{Rem}_{iD},\qquad\sum_e|c_{ie}|\le CA_DD^4,\qquad|\mathrm{Rem}_{iD}|\le CA_D\big(D^8U_i^2+D^5\eta_i(D)\big).
\end{equation}
The bound for the coefficients follows from $\sum_c|\kappa_{0y,c}|\le C|y|$. Define a displacement of $L$ by $u(z)=U^{-1}(\Psi^0(k_z)-\Psi^0(i))-z$ for $|z|\le2D+4$ and $u(z)=0$ otherwise; $|u|\le\eps$ by \cref{lem:p3-patch}(a). We use that for vectors $|\mathsf v|\ge1$ and $|\mathsf w|\le\frac12$
\[
 \Big||\mathsf v+\mathsf w|-|\mathsf v|-\frac{\mathsf v}{|\mathsf v|}\cdot\mathsf w\Big|=\frac{\big||\mathsf w|^2-\frac{\mathsf v}{|\mathsf v|}\cdot\mathsf w\,(|\mathsf v+\mathsf w|-|\mathsf v|)\big|}{|\mathsf v+\mathsf w|+|\mathsf v|}\le2|\mathsf w|^2 .
\]
Let $y\in L$ with $0<|y|\le2D+1$, $j=k_y$ and $\mathsf n=y/|y|$. Then $|\Psi^0(j)-\Psi^0(i)|=|y+u(y)|$, and by \eqref{eq:p3-dev0}
\[
 \big|\ell_{ij}-|y|-\mathsf n\cdot u(y)\big|\le2\eps^2+\eta'(2D+2),\qquad\big|\ell_{ij}-|y|\big|\le\eps+\eta'(2D+2).
\]
For a pair $c=\{z,z'\}$ as above, with $\hat c=z'-z$ and $e=e(c)$, the developed length is $|\hat c+u(z')-u(z)|\in[1+d_e,(1+\eta')(1+d_e)]$, so the first variation $\delta\ell_c=\hat c\cdot(u(z')-u(z))$ satisfies $|\delta\ell_c-d_e|\le8\eps^2+2\eta'$. By \eqref{eq:p3-line}, $\mathsf n\cdot u(y)=\sum_c\kappa_{0y,c}\,\delta\ell_c$, where the pairs $c$ are edges of cells that meet the segment $[0,y]$ and therefore lie in $B(0,2D+3)$. Hence
\[
 \Big|\ell_{ij}-|y|-\sum_c\kappa_{0y,c}\,d_{e(c)}\Big|\le CD(\eps^2+\eta').
\]
The sites $j$ with $W_D(\ell_{ij})\ne0$ have $\ell_{ij}<2D$; by Step~1 they belong to $\mathcal S^i$, with labels of norm at most $(1+\eta')2D+\eps\le2D+1$. So $r_{iD}=\frac12\sum_{0<|y|\le2D+1}\big(W_D(\ell_{ik_y})-W_D(|y|)\big)$. By Taylor's formula for the function $W_D$, which is of class $C^2$ on $(0,\infty)$ with $|W_D'|,|W_D''|\le A_D$, and by the two estimates,
\[
 |\mathrm{Rem}_{iD}|\le CD^3A_D\Big(D(\eps^2+\eta')+(\eps+D\eta')^2\Big)\le CA_DD^3\big(D^5U_i^2+D^2\eta'\big),
\]
where we used \eqref{eq:p3-epsn} and $\eta'\le3cD^{-3}$, so that $D^5\eta'^2\le D^2\eta'$. This is \eqref{eq:p3-rowexp}.

\emph{Step 3: the coefficient of a far contact.} Let $e=\{k,k'\}$ be a far contact. We claim
\begin{equation}\label{eq:p3-farsum}
 \sum_{i\ \mathrm{retained}}c_{ie}=\bar\alpha_D,\qquad\sum_{i\ \mathrm{retained}}|c_{ie}|\le CA_DD^4,\qquad c_{ie}=0\ \text{unless }d(i,k)\le2D+6 .
\end{equation}
The last assertion holds because the endpoints of a contact $e(c)$ in \eqref{eq:p3-cie} are within $2D+3+\eps$ of $i$. Let $\mathcal S^e$, $\mathsf z_e$ be the patch of Step~1 about $k$, and $e_0=\{0,\mathsf z_e(k')\}$, a pair of points of $L$ at distance one. For $x\in L$ put
\[
 c^0(x)=\frac12\sum_{0<|y|<2D}W_D'(|y|)\,\kappa_{x,x+y;e_0} .
\]
Let $i$ be a site with $d(i,k)\le2D+6$. It is retained, because a mark in $B(i,a_0D)$ would lie within $2a_0D$ of $k$. Let $x_i=\mathsf z_e(i)$. We show $c_{ie}=c^0(x_i)$. Let $R=2D+3$ and $\mathcal T=\{\kappa\in\mathcal S^i:\ |\mathsf z_i(\kappa)|\le R+1\}$. The sites of $\mathcal T$ are within $2D+5$ of $i$, hence within $4D+11$ of $k$, and by Step~1 they belong to $\mathcal S^i_{n-1}$ and to $\mathcal S^e_{n-1}$. By \cref{lem:p3-patch}(b) for the two patches, the hypotheses of \cref{lem:p3-relabel} hold for $\mathsf z_i$ and $\mathsf z_e$ on $\mathcal T$. So there is $A\in\mathsf G$ with
\[
 \mathsf z_e(\kappa)=x_i+A\,\mathsf z_i(\kappa)\qquad\text{for all }\kappa\text{ with }|\mathsf z_i(\kappa)|\le2D+3 .
\]
If both endpoints of $e$ have labels $\mathsf z_i$ of norm at most $2D+3$, then $e=e(c)$ with $e_0=x_i+Ac$, and by the equivariance of the coefficients under the symmetry $z\mapsto x_i+Az$ of $L$,
\[
 c_{ie}=\frac12\sum_yW_D'(|y|)\,\kappa_{0y,c}=\frac12\sum_yW_D'(|y|)\,\kappa_{x_i,x_i+Ay;e_0}=c^0(x_i).
\]
Otherwise $c_{ie}=0$, and also $c^0(x_i)=0$: if $\kappa_{x_i,x_i+y;e_0}\ne0$ for some $|y|<2D$, then $e_0$ is an edge of a cell that meets the segment, so the labels $\mathsf z_e$ of both endpoints of $e$ are within $2D+\sqrt2$ of $x_i$; by \cref{lem:p3-patch}(a) for the patch about $k$, whose labels are $\mathsf z_e$, the endpoints are then within $2D+1.5$ of $i$, and by \cref{lem:p3-patch}(a) for the patch about $i$ they have labels $\mathsf z_i$ of norm at most $2D+2$, contrary to the assumption.

The map $i\mapsto x_i$ is injective on the sites with $d(i,k)\le2D+6$, and its image contains every $x\in L$ with $c^0(x)\ne0$: such an $x$ has norm at most $2D+\sqrt2$, so $x=\mathsf z_e(i)$ for a site $i$ with $d(i,k)\le2D+2$. Therefore, by \cref{lem:p3-pressure-edge},
\[
 \sum_{i\ \mathrm{retained}}c_{ie}=\sum_{x\in L}c^0(x)=\frac12\sum_{x\in L}a^D_{x,e_0}=\frac12\alpha_D=\bar\alpha_D,
\]
and, using the equivariance under translations, $\sum_x|c^0(x)|\le\frac12A_D\sum_{|y|<2D}\sum_x|\kappa_{0,y;e_0-x}|\le\frac12A_D\sum_{|y|<2D}\sum_c|\kappa_{0y,c}|\le CA_DD^4$.

\emph{Step 4: bookkeeping.} For retained sites $g_i=f_i$. By \eqref{eq:p3-rowexp},
\begin{equation}\label{eq:p3-bandsplit}
 \sum_ig_ir_{iD}-\bar\alpha_D\sum_{e\in\mathsf E_g}g_ed_e=\sum_{i\ \mathrm{rejected}}g_ir_{iD}+\sum_{i\ \mathrm{retained}}f_i\,\mathrm{Rem}_{iD}+\sum_ed_e\Big(\sum_{i\ \mathrm{retained}}f_ic_{ie}-\bar\alpha_Dg_e\Big),
\end{equation}
the last sum being over the contacts that belong to $\mathsf E_g$ or have $c_{ie}\ne0$ for some retained $i$. We estimate the four kinds of terms.

\emph{Far contacts.} Let $e=\{k,k'\}$ be far. Then $g_e=f_e$, and by \eqref{eq:p3-farsum} the bracket in \eqref{eq:p3-bandsplit} is $\sum_i(f_i-f_e)c_{ie}$, of absolute value at most $CA_DD^4\osc_{B(k,2D+7)}f$. As $k\in Y_*$, $|d_e|\le\sqrt{q_k}$, and a site has twelve contacts. So the far contacts contribute at most $CA_DD^4\sum_k\sqrt{q_k}\osc_{B(k,C_\flux D)}f$.

\emph{Remainders.} If $i$ is retained, the contacts in $B(i,a_0D)$ have their endpoints in $Y_*$, and $U_i^2\le\sum_{e\subset B(i,a_0D)}d_e^2$. A ball of radius $a_0D$ contains at most $Ca_0^3D^{7/2}$ sites, by \eqref{eq:p3-G2D}. Exchanging the order of summation and using $\sum_{e\ni k}d_e^2\le q_k\le\sqrt3\sqrt{q_k}$ for $k\in Y_*$,
\begin{align*}
 \sum_{i\ \mathrm{retained}}f_iU_i^2&\le Ca_0^3D^{7/2}\sum_{k\in Y_*}\Big(\sum_{e\ni k}d_e^2\Big)\big(f_k+\osc_{B(k,a_0D)}f\big)\\
 &\le Ca_0^3D^{7/2}\Big(Q+\sum_k\sqrt{q_k}\osc_{B(k,C_\flux D)}f\Big).
\end{align*}
With \eqref{eq:p3-rowexp} the remainders contribute at most $Ca_0^3A_DD^{23/2}\big(Q+\sum_k\sqrt{q_k}\osc_{B(k,C_\flux D)}f\big)+CA_DD^5\sum_i\eta_i(D)$.

\emph{Rejected sites and near contacts.} Assign every rejected site to a mark within $a_0D$ of it, and every near contact to a mark $\mu(e)$ within $2a_0D$ of one of its endpoints. By \eqref{eq:p3-G2D} a ball of radius $3a_0D$ contains at most $Ca_0^3D^{7/2}$ sites, and a site belongs to at most $C$ contacts; so a mark $\mu$ receives at most $Ca_0^3D^{7/2}$ sites and contacts. By \eqref{eq:p3-rowbound} the rejected sites assigned to $\mu$ contribute at most $Ca_0^3A_DD^7\sup_{B(\mu,a_0D)}f$. For a near contact we use $|d_e|\le1$. The terms $|\bar\alpha_D|g_e$ of the contacts assigned to $\mu$ add up to at most $Ca_0^3A_DD^{15/2}\sup_{B(\mu,3a_0D)}f$ by \eqref{eq:p3-rowbound}. If $c_{ie}\ne0$, then $i$ is within $2D+4$ of the endpoints of $e$, hence within $3a_0D$ of $\mu(e)$; so, summing the whole coefficient mass of every retained site once,
\[
 \sum_{e\ \mathrm{near}}\ \sum_{i\ \mathrm{retained}}f_i|c_{ie}|\le\sum_\mu\ \sum_{i\in B(\mu,3a_0D)}f_i\sum_e|c_{ie}|\le Ca_0^3A_DD^{15/2}\sum_\mu\sup_{B(\mu,3a_0D)}f
\]
by \eqref{eq:p3-rowexp}. Altogether these terms are at most $Ca_0^3A_DD^{15/2}\sum_\mu\sup_{B(\mu,3a_0D)}f$, the sum being over the marks.

\emph{The marks.} Each mark is counted in the first of the classes \textup{(m1)--(m4)} to which it belongs. A mark $\mu$ of the collar has a nearest point $\mathsf b$ of $\mathfrak D\cup Z$ within $K+1$, and a point receives at most $CK^3$ marks, by \eqref{eq:p3-G2D} with $D=1$; $\sup_{B(\mu,3a_0D)}f$ is at most $f_{\mathsf b}+\osc_{B(\mathsf b,C_\flux D)}f$ if $\mathsf b\in\mathfrak D$, where $q_{\mathsf b}\ge1$, and at most $1$ if $\mathsf b\in Z$. For a mark of the class \textup{(m2)}, $\sup f\le f_\mu+\osc_{B(\mu,C_\flux D)}f$ and $q_\mu\ge1$. For a mark of the class \textup{(m3)}, with a contact $e\ni\mu$ such that $1<c^{-2}D^6d_e^2$,
\[
 \sup_{B(\mu,3a_0D)}f\le c^{-2}D^6\Big(\sum_{e\ni\mu}d_e^2\Big)\big(f_\mu+\osc_{B(\mu,C_\flux D)}f\big)\le c^{-2}D^6\Big(f_\mu\sum_{e\ni\mu}d_e^2+\sqrt3\sqrt{q_\mu}\osc_{B(\mu,C_\flux D)}f\Big).
\]
For a mark of the class \textup{(m4)}, $\sup f\le1<c^{-1}D^3\eta_\mu(D)$. Hence
\begin{align*}
 \sum_\mu\sup_{B(\mu,3a_0D)}f\le{}&CK^3(B+\#Z)+H+c^{-2}D^6Q+c^{-1}D^3\sum_i\eta_i(D)\\
 &+C\big(K^3+c^{-2}D^6\big)\sum_i\sqrt{q_i}\osc_{B(i,C_\flux D)}f .
\end{align*}
Collecting the four contributions gives \eqref{eq:p3-band}, with the exponents $\frac{27}2$, $\frac{21}2$, $\frac{15}2$ and the constant \eqref{eq:p3-Cband}: the products of $D^{15/2}$ with $D^6$, $D^3$ and $1$ give these exponents, and the remainders and the far contacts carry the smaller powers $D^{23/2}$, $D^5$ and $D^4$.

\emph{Step 5: the sums \eqref{eq:p3-bandsum}.} After the factor $10^6(1+s)^2\rho^{-s}$ is taken out, the bands $D=1,2$ contribute $1+2^{14}$, and the bands $D=2^j$, $j\ge2$, contribute $2^{14j}(2^{j-1}/\rho)^{-s}\le2^{14j}2^{-(j-2)s}$, since $\rho<2$; for $s\ge19$ this is at most $2^{28}2^{-5(j-2)}$. The sum is less than $2^{30}$. The second bound holds because $\max(\rho,D/2)\ge D/2$.
\end{proof}

\subsection{Conclusion of the comparison}\label{sec:p3-conclusion}
\begin{lemma}[Exact cancellation \stR]\label{lem:p3-cancel}
With $k$ from \eqref{eq:p3-k} and $\bar\alpha_D$ from \eqref{eq:p3-band-row}, $k+\sum_D\bar\alpha_D=0$.
\end{lemma}
\begin{proof}
The switch $\chi$ vanishes on the two shortest shells of $L$, of lengths $1$ and $\sqrt2$ with $12$ and $6$ vectors, and equals one on all others, since $\sqrt2<\rho<\rho'<\sqrt3$. Hence $6\sum_D\bar\alpha_D=\frac12\sum_{|y|>\sqrt2}|y|W'(|y|)$ and $6k=\frac12\big(12\,W'(1)+6\sqrt2\,W'(\sqrt2)\big)+3P_sv$. The sum is $\frac12\sum_{y\ne0}|y|W'(|y|)+3P_sv=-s\,e_s+3P_sv=0$ by \eqref{eq:p3-halfrow}. The series converges absolutely by \eqref{eq:p3-rowbound}.
\end{proof}
\begin{proof}[Proof of \cref{thm:p3-W}]
\emph{The order of the constants.} All constants are fixed before $s$, in the following order.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The absolute constants of \textup{(C1)--(C4)}, with $\delta$ subject to \eqref{eq:p3-deltasharp}; then $\beta$ of \cref{lem:p3-chart}, the constant $C_{\mathsf P}$ of \eqref{eq:p3-P} and the constant $C_{\mathsf X}$ in front of the braces in \eqref{eq:p3-short-low}. These do not depend on $\tau$, $J$, $L_0$, $\zeta$ and $s$.
\item $\tau\in(0,1/(2R_0'+40)]$ with $(C_{\mathsf P}+C_{\mathsf X})\tau\le\beta/8$, and $L_0\ge100$ with $C_{\mathsf P}/L_0\le\beta/8$.
\item $J$ with $\tau J\ge2$ and $(C_{\mathsf P}+C_{\mathsf X})K^3e^{-\tau J}\le\beta/8$, where $K=1+r_0+J$; this is possible because $K^3e^{-\tau J}\to0$ as $J\to\infty$.
\item $\zeta$ as in \textup{(C5)} with $(C_{\mathsf P}+C_{\mathsf X})K^3\zeta\le\beta/8$. This fixes the set $Y$ of \cref{lem:p3-reduction}.
\item The constants \eqref{eq:p3-bandconst}, the constant $C_{\rm band}$ of \eqref{eq:p3-Cband}, and $C_\flux=\max\{K+2R_0'+40,\ 3a_0+K+3,\ R_0+2\}$.
\item The radius of the counting condition,
\begin{equation}\label{eq:p3-rho0}
 \rho_0=\varkappa_0+3a_0+3K .
\end{equation}
\end{enumerate}
The radius $\rho_0$ is at least $2L_0$, $3K$ and $3a_0$. Sites of the space were counted in balls of radius at most $\max\{2L_0,3K\}$ in \cref{sec:p3-W2} and at the collar in the proof of \cref{prop:p3-band}, and in balls of the radii $2D$, $a_0D$ and $3a_0D$ at the scale $D$, the radius $2D$ also for the bound $|r_i|\le C_s$ in the proof of \cref{prop:p3-P}; so all these counts were instances of \eqref{eq:p3-G2D}. The counts in developments and in the lattice are counts in $\R^3$ and do not involve the space. None of the choices \textup{(1)--(6)} involves the space, the numbers $c_0$, $R_0$ or the configuration, with the one exception of the term $R_0+2$ in $C_\flux$, which enters only the radius of the oscillations in $\flux(f)$. Hence $\varkappa_0$, $\rho_0$ and the thresholds below are absolute constants. The padding of the windows is $\varkappa_0$. The marks $Z$, the deficiencies, the cut-off $\lambda$ and the charges \eqref{eq:p3-charges} are then determined by the configuration; they do not depend on $f$ or on $s$.

\emph{The lower bound on $Y$.} Let $s\ge s_\sharp$. By \eqref{eq:p3-split}, $\sum_if_ir_i=\sum_if_i\lambda_ir_i+\sum_ig_ir^{\rm sh}_i+\sum_D\sum_ig_ir_{iD}$; the weight is finitely supported or the set of the sites is finite, and the series over $D$ converges absolutely. By \eqref{eq:p3-lambda-part} and \eqref{eq:p3-P},
\[
 \sum_if_i\lambda_ir_i\ \ge\ P_s\Big(\beta M-C_{\mathsf P}\big\{(\tau+L_0^{-1})M+K^3(e^{-\tau J}+\zeta)B\big\}\Big)-CK^3B-C_{s,K,L_0}\mathcal R .
\]
Add \eqref{eq:p3-short-low} and the lower bounds of \eqref{eq:p3-band} for all $D$. The linear terms are $\big(k+\sum_D\bar\alpha_D\big)\sum_{e\in\mathsf E_g}g_ed_e=0$ by \cref{lem:p3-cancel}. By the choices (2)--(4) and $B\le M$ (\cref{prop:p3-P}), the losses proportional to $P_s$ are at most $P_s(\frac\beta4M+\frac\beta4B)\le\frac\beta2P_sM$. By \eqref{eq:p3-bandsum}, the terms of \eqref{eq:p3-band} with $\eta_i(D)$, with $\#Z$ and with the oscillations add up to at most $C_s\big(\cE+\#Z+\flux(f)\big)\le C_{s,L_0}\mathcal R$, where \eqref{eq:p3-marks} was used. With $M\ge B$ we obtain
\begin{gather*}
 \sum_if_ir_i\ \ge\ \Big(\frac\beta2P_s-CK^3\Big)B+\frac12P_sQ+\frac14(T')^{-s}H-\gamma_s\,(B+H+Q)-C_s\mathcal R,\\
 \gamma_s:=C_{\rm band}\,10^6\,2^{30}(1+s)^2\Big(\frac{17}{10}\Big)^{-s}.
\end{gather*}
Since $P_s\ge2\sqrt2\,s$ and $T'<\frac{17}{10}$, there is $s_0'$ such that for $s\ge s_0'$
\[
 CK^3\le\frac\beta4P_s,\qquad\gamma_s\le\min\Big\{\frac\beta8P_s,\ \frac14P_s,\ \frac18(T')^{-s}\Big\}.
\]
For these $s$,
\begin{equation}\label{eq:p3-W-Y}
\begin{aligned}
 \sum_{i\in Y}f_ir_i&\ \ge\ \frac\beta8P_sB+\frac14P_sQ+\frac18(T')^{-s}H-C_s\mathcal R\\
 &\ \ge\ c_s\sum_{i\in Y}f_i\Big(\ind_{\mathfrak D}(i)+\ind_{Y_*}(i)\Big(\ind_{\rm HCP}(i)+\sum_{e\ni i}d_e^2\Big)\Big)-C_s\big(\flux(f)+\cE\big),
\end{aligned}
\end{equation}
with $c_s=\frac18(T')^{-s}\min\{1,\beta\}$.

\emph{The upper bound on $Y$.} By \eqref{eq:p3-lambda-part}, \eqref{eq:p3-short-up}, \eqref{eq:p3-band}, \eqref{eq:p3-bandsum} and \cref{lem:p3-cancel}, $\sum_{i\in Y}f_ir_i\le C_s(B+H+Q)+C_s\mathcal R$.

\emph{Transfer to $X$.} Let $s_0=\max\{s_\sharp,s_0',s_1\}$, where $s_1=s_1(\zeta)$ is the threshold of \cref{lem:p3-reduction}; the lemma applies because $\mathsf R_\circ\ge\rho_0\ge2$. The three numbers are absolute constants. The sites of $X\triangle Y$ are the edits and carry the charge $\ind_{X\triangle Y}$, so $\flux_0(f)\le\flux(f)$, the radius $C_\flux$ being at least $R_0+2$. By \eqref{eq:p3-red-low}, whose two brackets are positive constants $c'_s$, and \eqref{eq:p3-W-Y},
\[
 \sum_{i\in X}f_ir^X_i\ \ge\ \sum_{i\in Y}f_ir^Y_i+c'_s\sum_{i\in X\triangle Y}f_i-C_s\flux_0(f)\ \ge\ \min\{c_s,c'_s\}\sum_{i\in X\cup Y}f_iq_i-C_s\big(\flux(f)+\cE\big),
\]
and \eqref{eq:p3-red-up} with the upper bound on $Y$ gives the upper bound in \eqref{eq:p3-W}. The numbers $q_i$ are bounded by $3$.
\end{proof}
\checked{The proof of \cref{thm:p3-W} given in \cref{sec:p3-W,sec:p3-W2,sec:p3-W3} is complete. Its only inputs from outside this manuscript are the six published statements \textup{(K1)--(K6)} of \cite{Hal}, which enter through \cref{lem:p3-credit}, and standard analysis. It differs from the argument of the source in the following points, none of which changes the statement: the deficiency of a site is tested on its table of distances (\cref{rem:p3-variant}); the cells and their shares are defined intrinsically (\cref{lem:p3-cells,lem:p3-devcells}); the labels of large patches are constructed and compared by \cref{lem:p3-patch,lem:p3-relabel}; and the constants of the band estimate are not made explicit. The value of $s_0$ is not computed: it depends on the constants of \cref{lem:p3-inference}, which come from a compactness argument, and on the constants of \cite{Hal}.}

\section{The weighted comparison IV: positive rows, recognition and windows}\label{sec:p3-W4}
This section draws the consequences of \cref{thm:p3-W} that the later sections use: a nonnegative representative of the rows, the recognition of lattice patches, and the smallness of the window error on a fixed manifold and on converging convex shells. It follows \cite[Sect.~3.6, 3.7]{OKU}. The last statement, \cref{prop:p3-window}, is proved here in full by a self-contained argument.

\subsection{Positive rows}
Rows are again taken in spacing units, $w_i=2v^{s/3}r_i$ as in \eqref{eq:p3-row}, with $w_i=0$ for $i\in Y\setminus X$.
\begin{proposition}[Positive representative \stR, given \cref{thm:p3-W}]\label{prop:p3-positive}
In the situation of \cref{thm:p3-W}, with finitely many sites, there are numbers $\widetilde w_i$, $i\in X\cup Y$, with
\[
 c_sq_i\le\widetilde w_i\le C_sq_i\qquad\text{and}\qquad\Big|\sum_if_i(w_i-\widetilde w_i)\Big|\le C_s\big(\flux(f)+\cE\,\|f\|_\infty\big)
\]
for every real function $f$ on $X\cup Y$. If the charges satisfy $h^2\sum_iq_i\le C$ on a space of the admissible kind and $s>15$, then $h^2\flux(f)\le C_s\sqrt h\,\Lip(f)$ for every Lipschitz function $f$.
\end{proposition}
\begin{proof}
Let $f$ be real and $\|f\|_\infty=1$. Apply \eqref{eq:p3-W} to $f^+$ and to $f^-$, which take values in $[0,1]$ and have oscillations not larger than those of $f$:
\[
 \sum_if_iw_i\le C_s\sum_if_i^+q_i-c_s\sum_if_i^-q_i+2C_s\big(\flux(f)+\cE\big).
\]
By homogeneity $\sum_if_iw_i\le\sigma_{\mathsf B}(f)+\sigma_{\mathsf S}(f)$ for all real $f$, where $\sigma_{\mathsf B}(f)=C_s\sum f_i^+q_i-c_s\sum f_i^-q_i$ is the support function of the box $\mathsf B=\prod_i[c_sq_i,C_sq_i]$ and $\sigma_{\mathsf S}(f)=2C_s(\flux(f)+\cE\|f\|_\infty)$. The latter is the support function of a compact convex symmetric set $\mathsf S$: the oscillation over a ball is the support function of the convex hull of the differences $e_j-e_k$ of coordinate vectors of sites of the ball, the supremum norm is the support function of the unit ball of $\ell^1$, and positive combinations of support functions are support functions of Minkowski combinations. Thus the linear form $w$ is dominated by the support function of the compact convex set $\mathsf B+\mathsf S$, and by the separation theorem $w\in\mathsf B+\mathsf S$. Write $w=\widetilde w+\sigma$ with $\widetilde w\in\mathsf B$, $\sigma\in\mathsf S$; then $|\sum_if_i(w_i-\widetilde w_i)|\le\sigma_{\mathsf S}(f)$ by the symmetry of $\mathsf S$.

For the second assertion, a ball of radius $CD$ in contact units has diameter at most $2CDb$, so $\flux(f)\le C\,b\Lip(f)\sum_DD^{15-s}\sum_i\sqrt{q_i}$, and by the Cauchy--Schwarz inequality $\sum_i\sqrt{q_i}\le(N\sum_iq_i)^{1/2}\le C(h^{-3}h^{-2})^{1/2}$.
\end{proof}
For infinitely many sites the source applies the proposition to every finite set of sites supporting the tests and uses the finite intersection property of the compact sets of admissible $\widetilde w$.

\subsection{Recognition}\label{sec:p3-recognition}
The charges control how well the configuration is matched by the lattice. The notation and the constants are those of the proof of \cref{thm:p3-W}; in particular $Y$ is the modified set, $Z$ the set of the marked sites, $K=1+r_0+J$, and $\varkappa_0$ is the padding of the windows. Let $\mathsf r\ge2$ be a radius in contact units, the \emph{matching radius}, and put
\[
 n_{\mathsf r}=\lceil3\mathsf r\rceil+9,\qquad\rho_{\mathsf r}=2n_{\mathsf r}+R_*+11,\qquad\eps_{\mathsf r}=\min\Big\{\eta_*,\ \frac1{6000\,C_{\mathsf c}\,n_{\mathsf r}^2}\Big\},
\]
and let $D_{\mathsf r}$ be the least dyadic number with $\varkappa_0D_{\mathsf r}\ge\rho_{\mathsf r}$. The \emph{padded neighbourhood} of an original site $i\in X$ is the ball $B(i,\rho_{\mathsf r}+K+1)$: the matching radius is enlarged by the range of \cref{lem:p3-patch}, by the collar of \cref{sec:p3-marks} and by the margin $R_2$. The \emph{site error} $t_i\in[0,1]$ is defined as follows. If the padded neighbourhood contains a site $k\in X\cup Y$ with $q_k\ge1$, that is, an edit, a deficient site outside $Z$ or a site of $Y_*$ of hexagonal type, or if it contains a marked site, then $t_i=1$. Otherwise let $\mathsf U_i$ be the largest strain $|d_e|$ of a contact $e\subset B(i,\rho_{\mathsf r})$, and put $t_i=\mathsf U_i$ if $\mathsf U_i\le\eps_{\mathsf r}$, and $t_i=1$ if $\mathsf U_i>\eps_{\mathsf r}$.

The \emph{observed orientation} at a point of the space is the class in $\mathrm O(3)/\mathsf G\cong\SO(3)/G_3$ of the frame $U$ of part (b) below at the nearest original site, nearest for the distance of the space in question, and a fixed class where (b) does not apply; here $\mathsf G$ is the group of the signed permutations (\cref{lem:p3-stargraph}). The frame $U$ refers to the window used at that site. On a Riemannian manifold the definition is made precise in \cref{sec:p3-measured}: the window is that of the normal coordinates at the site, the frame is transported to the tangent space by its differential, and to the neighbouring points by parallel transport. The frame provided by \cref{lem:p3-patch} is determined up to an error of the order of $t_i+h^2$ and up to $\mathsf G$; all statements about the observed orientation below are insensitive to such changes.
\begin{proposition}[Recognition from the charges \stR, given \cref{thm:p3-W}]\label{prop:p3-recognition}
Let $\mathsf r\ge2$. There is a constant $C_{\mathsf r}$, which depends on $\mathsf r$, on $c_0$ and on the constants fixed in the proof of \cref{thm:p3-W}, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every set $U$ of original sites, with $U^+$ the set of the sites of $X\cup Y$ within $\rho_{\mathsf r}+K+1$ of $U$,
\[
 \sum_{i\in U}t_i^2\le C_{\mathsf r}\Big(\sum_{k\in U^+}q_k+\#(Z\cap U^+)\Big).
\]
\item \textup{(Two-way recognition.)} Let $i\in X$ with $t_i+\eta_i(D_{\mathsf r})\le\eps_{\mathsf r}$. Then $i\in Y$, the sets $X$ and $Y$ have the same sites in $B(i,\rho_{\mathsf r})$, and for a window $\omega$ at the scale $D_{\mathsf r}$ about $i$ with the error $\eta=\eta_i(D_{\mathsf r})$ and its development $\Psi^0=\omega/(1-\eta)$ there are $U\in\mathrm O(3)$ and an injective map $\mathsf z$ from a set $\mathcal S$ of sites into $L$ such that: $\mathcal S$ contains all sites in $B(i,\mathsf r)$; $\mathsf z(i)=0$ and $\mathsf z(\mathcal S)\supset L\cap B(0,\mathsf r+1)$; two sites $k,k'\in B(i,\mathsf r)$ are in contact if and only if $|\mathsf z(k)-\mathsf z(k')|=1$; and
\[
 \big|\Psi^0(k)-\Psi^0(i)-U\mathsf z(k)\big|\le C_{\mathsf r}\big(t_i+\eta_i(D_{\mathsf r})\big)\qquad\text{for all }k\in\mathcal S .
\]
Thus the sites in $B(i,\mathsf r)$ and the points of the lattice $\Psi^0(i)+UL$ correspond in both directions, with a developed positional error of at most $C_{\mathsf r}(t_i+\eta_i(D_{\mathsf r}))$.
\item In Euclidean space $\cE=0$ and $Z=\emptyset$. On a compact Riemannian three-manifold with the geodesic distance, or on its image under a smooth isometric embedding with the chord distance, $\eta_i(D)\le C\min\{1,(hD)^2\}$ for all sites and scales, with $C$ depending on the manifold, the embedding and $\varkappa_0$; hence $Z=\emptyset$ for small $h$, the error in \textup{(b)} is at most $C_{\mathsf r}(t_i+Ch^2)$, and
\begin{equation}\label{eq:p3-E-smooth}
 \cE\le C_s\,h^{-1}\qquad(s>13).
\end{equation}
\item For the lattice $X=L$ in $\R^3$ we have $Y=X$, and all charges and all site errors vanish.
\end{enumerate}
\end{proposition}
\begin{lemma}[Windows on a smooth manifold \stR]\label{lem:p3-normal}
Let $M$ be a compact Riemannian three-manifold and $\Phi\colon M\to\R^m$ a smooth isometric embedding. There are $r_M>0$ and $C_M$ such that for every $x\in M$ and every $0<r\le r_M$ there is a map $\omega$ from the geodesic ball $B(x,2r)$ into $\R^3$ with $\omega(B(x,r))=B(\omega(x),r)$ and, for all $p,p'\in B(x,2r)$,
\begin{gather*}
 (1-C_Mr^2)\,d(p,p')\le|\omega(p)-\omega(p')|\le(1+C_Mr^2)\,d(p,p'),\\
 \big(1-C_Mr^2\big)\,d(p,p')\le|\Phi(p)-\Phi(p')|\le d(p,p').
\end{gather*}
Consequently, for the geodesic distance and for the chord distance, every ball of radius $r\le r_M$ about $x$ carries a window with error at most $3C_Mr^2$ whose image contains the ball of radius $\frac r2$ about the image of $x$.
\end{lemma}
\begin{proof}
Let $\iota_M>0$ be the injectivity radius and $6r_M<\iota_M$. Fix $x$ and an orthonormal frame at $x$, and let $u=(u^1,u^2,u^3)$ be the normal coordinates on $B(x,6r_M)$, that is, $u=\exp_x^{-1}$ in this frame, and $\omega=u$. The geodesics through $x$ are the lines $t\mapsto t\mathsf v$, and $d(x,p)=|u(p)|$; so $\omega(B(x,r))=B(0,r)$. The metric coefficients satisfy $g_{ij}(0)=\delta_{ij}$. The geodesic equation for the lines $t\mathsf v$ reads $\Gamma^k_{ij}(t\mathsf v)\mathsf v^i\mathsf v^j=0$; at $t=0$ this gives $\Gamma^k_{ij}(0)=0$, by the symmetry in $i,j$, and therefore $\partial_kg_{ij}(0)=0$. By Taylor's formula $|g_{ij}(u)-\delta_{ij}|\le C|u|^2$ for $|u|\le6r_M$, where $C$ bounds the second derivatives of the coefficients; these depend smoothly on $x$, on the frame and on $u$, and the set of these data is compact, so $C$ can be chosen independent of $x$. Hence, for a curve $\gamma$ in $B(x,6r)$, $r\le r_M$, the length in $M$ and the Euclidean length of $u\circ\gamma$ differ by a factor in $[1-C'r^2,1+C'r^2]$. Let $p,p'\in B(x,2r)$. The preimage of the segment from $u(p)$ to $u(p')$ is a curve in $B(x,2r)$, so $d(p,p')\le(1+C'r^2)|u(p)-u(p')|$. A shortest geodesic from $p$ to $p'$ has length at most $4r$; each of its points is within $2r$ of $p$ or of $p'$, hence within $4r$ of $x$; so its image has Euclidean length at least $|u(p)-u(p')|$, and $d(p,p')\ge(1-C'r^2)|u(p)-u(p')|$. This gives the first pair of inequalities after a change of the constant, $r_M$ being decreased so that $C'r_M^2\le\frac12$.

Let $\mathsf c\colon[0,\ell]\to\R^m$ be the image under $\Phi$ of a shortest geodesic from $p$ to $p'$, parametrised by arc length, $\ell=d(p,p')\le4r$. Its acceleration is the second fundamental form of the embedding, applied to the velocity, and is bounded by a constant $C_{\rm II}$. So $|\mathsf c'(t)-\mathsf c'(0)|\le C_{\rm II}t$, $\mathsf c'(t)\cdot\mathsf c'(0)=1-\frac12|\mathsf c'(t)-\mathsf c'(0)|^2\ge1-\frac12C_{\rm II}^2t^2$, and
\[
 |\Phi(p')-\Phi(p)|\ge\big(\mathsf c(\ell)-\mathsf c(0)\big)\cdot\mathsf c'(0)\ge\ell\big(1-\tfrac16C_{\rm II}^2\ell^2\big).
\]
The upper bound holds because $\Phi$ preserves the length of curves.

For the geodesic distance the restriction of $\omega$ to $B(x,r)$ is the window. For the chord distance, the chord ball of radius $r$ about $x$ contains the geodesic ball $B(x,r)$ and, by the second pair of inequalities and \cref{lem:p3-geometry}(a), is contained in $B(x,2r)$ if $r_M$ is small; on it $\omega$ distorts the chord distances by factors in $[1-C_Mr^2,(1+C_Mr^2)(1-C_Mr^2)^{-1}]\subset[1-3C_Mr^2,1+3C_Mr^2]$, where $C_Mr_M^2\le\frac13$ may be assumed, and its image contains $B(\omega(x),r)$.
\end{proof}
\begin{proof}[Proof of \cref{prop:p3-recognition}]
(a) Let $i\in U$. If the padded neighbourhood of $i$ contains a site $k$ with $q_k\ge1$ or $k\in Z$, then $t_i^2\le1\le q_k+\ind_Z(k)$. Otherwise no point of $\mathfrak D\cup Z$ lies within $\rho_{\mathsf r}+K+1$ of $i$, so every site $k\in Y\cap B(i,\rho_{\mathsf r})$ has $\varrho_k>K+1=r_0+J+R_2$ and belongs to $Y_*$. If $\mathsf U_i=0$, then $t_i=0$. Otherwise let $e\subset B(i,\rho_{\mathsf r})$ be a contact with $|d_e|=\mathsf U_i$ and $k$ one of its endpoints; then $d_e^2\le q_k$ by \eqref{eq:p3-charges}, and $t_i^2\le\max\{1,\eps_{\mathsf r}^{-2}\}\,d_e^2\le\eps_{\mathsf r}^{-2}q_k$. In both cases $k\in U^+$, and a site $k$ is used for at most $C(1+(\rho_{\mathsf r}+K+1)/c_0)^3$ sites $i$, the original sites being $c_0$-separated.

(b) As $t_i<1$, the padded neighbourhood contains no edit and no marked site. Hence $i\in Y$, and $X$ and $Y$ have the same sites in $B(i,\rho_{\mathsf r})$. As in (a), these sites belong to $Y_*$; they are regular, and of cubic type because $q_k<1$. The window error $\eta=\eta_i(D_{\mathsf r})$ is at most $\eps_{\mathsf r}\le\eta_*$, and it is attained. We apply \cref{lem:p3-patch} with $i_0=i$, $D=D_{\mathsf r}$ and $n=n_{\mathsf r}$: the domain of the window is $B(i,\varkappa_0D_{\mathsf r})\supset B(i,\rho_{\mathsf r})$; $2n+R_*+4\le\rho_{\mathsf r}$; the contacts in $B(i,2n+11)$ have strain at most $t_i$; and $\eta'\le3\eta$, so that $E\le t_i+6\eta$ and $10C_{\mathsf c}n^2E\le60C_{\mathsf c}n^2\eps_{\mathsf r}\le\frac1{100}$. Let $\mathcal S$, $\mathsf z$, $U$ be as provided by the lemma. By its part (c), $\mathcal S$ contains the sites within $\frac{n-6}3-1\ge\mathsf r$ of $i$, and $\mathsf z(\mathcal S_{n-1})\supset L\cap B(0,\frac{n-1}3)\supset L\cap B(0,\mathsf r+2)$. By (a) of the lemma the sites in $B(i,\mathsf r)$ have labels of norm at most $\mathsf r+1$, so they belong to $\mathcal S_{n-1}$, and the assertion on the contacts is part (b) of the lemma. The estimate is its part (a), with $C_{\mathsf r}\ge60C_{\mathsf c}n_{\mathsf r}^2$.

(c) In Euclidean space the identity is a window with error $0$ at every site and every scale, so $\cE=0$, all charts are accurate and $Z=\emptyset$. On a manifold, the ball of radius $\varkappa_0D$ in contact units about a site is the ball of radius $r=\varkappa_0Db$ of the distance in question, and $b=hv^{-1/3}$. If $r\le r_M$, \cref{lem:p3-normal} gives $\eta_i(D)\le3C_Mr^2\le C(hD)^2$; and $\eta_i(D)\le1$ always. For small $h$ we have $\eta_i(1)\le Ch^2\le\eta_*$ at all sites, so no site is marked. The set $Y$ is $\frac12$-separated in contact units, so it has at most $CN$ sites by \eqref{eq:p3-ahlfors}, and
\[
 \cE\le\sum_DD^{11-s}\,CN\min\{1,h^2D^2\}\le CNh^2\sum_DD^{13-s}=C_s\,\frac Ah\qquad(s>13).
\]

(d) The lattice $L$ is $1$-separated and its covering radius is $1/\sqrt2<2$, so no site is deleted and none is added: $Y=X$. The dilated distances are $1+\zeta$ for the pairs at distance one and at least $\sqrt2$ for all others, so the contacts are the pairs at distance one, with $d_e=0$ and $t_e=\zeta$. Every site has twelve contacts, and the table of the dilated distances of its star differs from that of $\mathsf S_{\rm c}$ by at most $2\zeta\le\delta$; so all sites are regular and of cubic type. By (c) no site is marked. Hence $\mathfrak D=\emptyset$, $Y_*=Y$, and all terms of \eqref{eq:p3-charges} vanish. Then $t_i=\mathsf U_i=0$ for all $i$.
\end{proof}
The statement (b) with $Z=\emptyset$, together with (a), is what the source calls hypothesis~R in its treatment of a fixed manifold.

\subsection{Window errors on converging shells}
On converging convex shells the windows are not uniformly accurate, and one needs $h^2\cE\to0$. Let $K_n\to K$ be convex bodies in $\R^4$, $K$ with nonempty interior, $b_n\downarrow0$, and let $Y_n\subset\partial K_n$ be sets of sites whose mutual intrinsic distances are at least $c\,b_n$, $c>0$. Fix a padding factor $\varkappa\ge1$. A \emph{window} at $x\in Y_n$ and scale $D$ with error $\eta\in[0,1)$ is a map $\omega$ from the intrinsic ball of radius $\varkappa Db_n$ about $x$ in $\partial K_n$ into $\R^3$ with
\[
 (1-\eta)\,d_{\partial K_n}(p,p')\le|\omega(p)-\omega(p')|\le(1+\eta)\,d_{\partial K_n}(p,p')
\]
whose image contains the ball of radius $\frac12\varkappa Db_n$ about $\omega(x)$; $\eta_x(D)$ denotes the infimum of such $\eta$, and $\eta_x(D)=1$ if there is none.
\begin{proposition}[Window errors \stR]\label{prop:p3-window}
There is a constant $C$, depending on $K$, $c$ and $\varkappa$, such that for all large $n$ and all dyadic $D$
\begin{equation}\label{eq:p3-window}
 b_n^2\sum_{x\in Y_n}\eta_x(D)\le C\,D,\qquad\text{and}\qquad\lim_{n\to\infty}b_n^2\sum_{x\in Y_n}\eta_x(D)=0\quad\text{for every fixed }D.
\end{equation}
\end{proposition}
The proof uses two lemmas on concave functions of three variables.
\begin{lemma}[Tilt \stR]\label{lem:p3-tilt}
Let $u\ge0$ be a convex function on a neighbourhood of the closed ball $\overline B_R\subset\R^3$ with $u(0)=0$, and $\Delta u$ its Laplacian, a nonnegative Radon measure. Every subgradient $p$ of $u$ at a point of $B_{R/4}$ satisfies $|p|\le C_0\,\Delta u(\overline B_R)/R^2$ with $C_0=1536/\pi$.
\end{lemma}
\begin{proof}
Let $u$ be smooth first. By convexity $0=u(0)\ge u(y)-y\cdot\nabla u(y)$, hence
\[
 \int_{B_R}u\,\dd y\le\int_{B_R}y\cdot\nabla u\,\dd y=\int_0^Rt\int_{\partial B_t}\partial_ru\,\dd\HH^2\,\dd t=\int_0^Rt\,\Delta u(B_t)\,\dd t\le\frac{R^2}2\,\Delta u(B_R).
\]
For general $u$ apply this to mollifications, which are convex, nonnegative, and tend to $u$ uniformly on $\overline B_R$, with $\limsup\Delta u_\eps(\overline B_R)\le\Delta u(\overline B_R)$ and $u_\eps(0)\to0$; the inequality $\int_{B_R}u\le\frac{R^2}2\Delta u(\overline B_R)$ follows. Now let $p\ne0$ be a subgradient at $y_0\in B_{R/4}$. On the ball of radius $R/8$ about $y_0+\frac R4\frac p{|p|}$, which lies in $B_R$, $u(y)\ge u(y_0)+p\cdot(y-y_0)\ge|p|R/8$. Hence $\int_{B_R}u\ge\frac{4\pi}3(\frac R8)^3\,\frac{|p|R}8$, and the claim follows.
\end{proof}
\begin{lemma}[Straightening \stR]\label{lem:p3-straight}
Let $I\subset\R_t$ be a compact interval with $0\in I$ and $B\subset\R^2_z$ a compact convex set. Let $g$ be a concave function on a convex neighbourhood of the box $I\times B$ all of whose supergradients $(q_t,q_z)$, at all points of that neighbourhood, satisfy $|q_t|\le\Lambda$ and $|q_z|\le\delta\le1$, and let $e$ be the unit vector orthogonal to $\R_t\times\R^2_z$ in $\R^4$. Let
\[
 s(t,z)=\int_0^t\big(1+\partial_tg(\tau,z)^2\big)^{1/2}\,\dd\tau,\qquad S(t,z)=(s(t,z),z).
\]
Then $|s(t,z)-s(t,z')|\le4\delta|z-z'|$, and for every Lipschitz curve $\gamma$ in the box the curve $\tau\mapsto\gamma(\tau)+g(\gamma(\tau))e$ on the graph of $g$ and the curve $S\circ\gamma$ have speeds that differ by at most $5\delta|z'(\tau)|$ for almost every $\tau$. Consequently their lengths $\ell_{\rm gr}$, $\ell_S$ satisfy $\ell_S\le(1+5\delta)\ell_{\rm gr}$ and $\ell_{\rm gr}\le(1+5\delta)\ell_S$.
\end{lemma}
\begin{proof}
\emph{The bound for $s$.} Let $g$ be smooth. With $\vartheta=\partial_tg/(1+\partial_tg^2)^{1/2}$,
\[
 \partial_zs(t,z)=\int_0^t\vartheta\,\partial_\tau(\partial_zg)\,\dd\tau=\big[\vartheta\,\partial_zg\big]_0^t-\int_0^t\partial_zg\,\dd\vartheta(\tau).
\]
Here $|\vartheta|\le1$, and $\vartheta$ is monotone in $\tau$ because $\partial_tg$ is nonincreasing in $t$ by concavity. So $|\partial_zs|\le2\delta+\delta\,|\vartheta(t)-\vartheta(0)|\le4\delta$. For general $g$ let $g_\eps$ be mollifications; they are concave with $|\partial_zg_\eps|\le\delta$ on the box. For fixed $z$ the concave functions $g_\eps(\cdot,z)$ converge uniformly to $g(\cdot,z)$, so their derivatives converge at every point where $g(\cdot,z)$ is differentiable, that is, for almost every $\tau$. By dominated convergence $s_\eps\to s$ pointwise, and the bound passes to the limit.

\emph{Speeds.} Let $\gamma(\tau)=(t(\tau),z(\tau))$ and let $\tau$ be a point where $\gamma$, $g\circ\gamma$ and $s\circ\gamma$ are differentiable. Write the increment of $g\circ\gamma$ from $\tau$ to $\tau+\eps$ as the increment in $z$ at the new value of $t$, which is at most $\delta|z(\tau+\eps)-z(\tau)|$, plus the increment in $t$ at the fixed value $z(\tau)$, which is $\int_{t(\tau)}^{t(\tau+\eps)}\partial_tg(\sigma,z(\tau))\,\dd\sigma$. Do the same for $s\circ\gamma$, with the bound $4\delta|z(\tau+\eps)-z(\tau)|$ and the integral of $(1+\partial_tg^2)^{1/2}$. Let $a$ be the right derivative of the concave function $g(\cdot,z(\tau))$ at $t(\tau)$ if $t'(\tau)>0$, the left derivative if $t'(\tau)<0$. Dividing by $\eps$ and letting $\eps\downarrow0$, the one-sided continuity of one-sided derivatives of concave functions gives
\[
 (g\circ\gamma)'=t'a+\eps_1,\qquad(s\circ\gamma)'=t'(1+a^2)^{1/2}+\eps_2,\qquad|\eps_1|\le\delta|z'|,\quad|\eps_2|\le4\delta|z'| ,
\]
also when $t'(\tau)=0$. The speed on the graph is $|(t',z',t'a+\eps_1)|$ and the speed of $S\circ\gamma$ is $|(t'(1+a^2)^{1/2}+\eps_2,z')|$. Since $|(t',z',t'a)|=|(t'(1+a^2)^{1/2},z')|$, the two differ by at most $|\eps_1|+|\eps_2|\le5\delta|z'|$. Both speeds are at least $|z'|$, which gives the statement on lengths.
\end{proof}
\begin{proof}[Proof of \cref{prop:p3-window}]
\emph{Step 0: charts.} As in \cref{lem:p3-geometry}(b), for large $n$ the bodies $K_n$ contain a fixed ball and lie in a fixed ball, so that their boundaries are uniformly bi-Lipschitz to a sphere, chords and intrinsic distances are uniformly comparable, and a set of sites as in the statement has at most $Ct^3$ points in an intrinsic ball of radius $tb_n$, $t\ge1$. There are finitely many graph charts $(e_k,\overline D_{1,k},D_k)$, $k\le k_0$, in the sense of \cref{sec:closure}, whose sets $\psi_K(D_k)$ cover $\partial K$; for large $n$ the sets $\psi_n(D_k)$ cover $\partial K_n$, where $\psi_n(z)=z+g_{k,n}(z)e_k$, the functions $g_{k,n}$ are concave on $\overline D_{1,k}$ with supergradients bounded by a constant $\Lambda_0$, and $g_{k,n}\to g_k=g_K$ uniformly (the proof of \cref{lem:charts}(a) applies to arbitrary convex bodies converging to $K$, with supergradients in place of gradients). The measures $\mu_{k,n}=-\Delta g_{k,n}$ converge weakly to $\mu_k=-\Delta g_k$ on the interior of $\overline D_{1,k}$, and by the divergence theorem
\begin{equation}\label{eq:p3-mu-ball}
 \mu_{k,n}(B)\le4\pi\Lambda_0\,t^2\quad\text{for balls $B$ of radius $t$ in the interior of $\overline D_{1,k}$,}\qquad\mu_{k,n}(\overline D_k)\le C .
\end{equation}
Let $r_*>0$ be so small that for every $x\in\partial K_n$, $n$ large, there is $k=k(x)$ with $x\in\psi_n(D_k)$ and such that the ball of radius $r_*$ about $\pi_k(x)$ in $e_k^\perp$ lies in $D_k$.

\emph{Step 1: a window from the tilt.} Let $x\in Y_n$, $r=\varkappa Db_n\le r_*/8$, $k=k(x)$, $z_0=\pi_k(x)$, and let $q_0$ be a supergradient of $g=g_{k,n}$ at $z_0$. The function $u(z)=g(z_0)+q_0\cdot(z-z_0)-g(z)$ is convex and nonnegative with $u(z_0)=0$ and $\Delta u=\mu_{k,n}$. Put
\[
 m_x=\frac{\mu_{k,n}(\overline B(z_0,8r))}{(8r)^2}\le4\pi\Lambda_0 .
\]
By \cref{lem:p3-tilt}, $u$ is Lipschitz with constant $C_0m_x$ on $B(z_0,2r)$. Let $T$ be the hyperplane through $x$ which is the graph of $z\mapsto g(z_0)+q_0\cdot(z-z_0)$, $A(z)$ the point of $T$ over $z$, and $P_T$ the orthogonal projection onto $T$. Then $\psi_n(z)=A(z)-u(z)e_k$ and $|A(z)-A(z')|\ge|z-z'|$. Suppose $C_0m_x\le\frac14$. For $z,z'\in B(z_0,2r)$ the vector $\psi_n(z)-\psi_n(z')$ has tangential part $\tau=A(z)-A(z')-(u(z)-u(z'))P_Te_k$ and normal part of length at most $|u(z)-u(z')|\le C_0m_x|z-z'|$, so that
\[
 |\tau|\ge(1-C_0m_x)|A(z)-A(z')|,\qquad|\tau|\le|\psi_n(z)-\psi_n(z')|\le\big(1+4C_0^2m_x^2\big)^{1/2}|\tau| .
\]
In particular $P_T\circ\psi_n$ is a bi-Lipschitz perturbation of the affine map $A$ on $B(z_0,2r)$, its image contains the ball of radius $\frac32r$ about $x$ in $T$ by the contraction principle, and over this ball $\partial K_n$ is the graph of a function on $T$ with Lipschitz constant at most $2C_0m_x$. Let $\omega$ be the restriction of $P_T$ to the intrinsic ball of radius $r$ about $x$. It does not increase distances. If $p,p'$ are in this ball, the segment $[\omega(p),\omega(p')]$ lies in the ball of radius $r$ about $x$ in $T$, and its lift to the graph is a curve in $\partial K_n$ of length at most $(1+4C_0^2m_x^2)^{1/2}|\omega(p)-\omega(p')|$. Hence
\[
 |\omega(p)-\omega(p')|\le d_{\partial K_n}(p,p')\le\big(1+2C_0^2m_x^2\big)|\omega(p)-\omega(p')| ,
\]
and the image of $\omega$ contains the ball of radius $r/(1+2C_0^2m_x^2)\ge\frac r2$ about $x$. Therefore
\begin{equation}\label{eq:p3-eta-m}
 \eta_x(D)\le2C_0^2m_x^2\quad\text{if }C_0m_x\le\tfrac14,\qquad\text{and always}\qquad\eta_x(D)\le\min\{1,4C_0m_x\}.
\end{equation}

\emph{Step 2: the uniform bound.} If $\varkappa Db_n\le r_*/8$, then by \eqref{eq:p3-eta-m}
\[
 \sum_{x\in Y_n}\eta_x(D)\le\frac{4C_0}{(8r)^2}\sum_k\sum_{x:\,k(x)=k}\mu_{k,n}\big(\overline B(\pi_kx,8r)\big)\le\frac{4C_0}{(8r)^2}\,C(\varkappa D)^3\sum_k\mu_{k,n}(\overline D_k),
\]
because a point of $D_k$ lies in the balls $\overline B(\pi_kx,8r)$ of at most $C(\varkappa D)^3$ sites: the projections $\pi_kx$ of the sites are $c'b_n$-separated, the graphs having bounded slope. With \eqref{eq:p3-mu-ball} this is at most $C\varkappa D\,b_n^{-2}$. If $\varkappa Db_n>r_*/8$, use $\eta_x\le1$ and $\#Y_n\le Cb_n^{-3}\le C(8\varkappa D/r_*)\,b_n^{-2}$. This is the first assertion of \eqref{eq:p3-window}.

\emph{Step 3: points with a normal cone of dimension at most two.} Let $\mathcal S\subset\partial K$ be the set of points whose normal cone has dimension at least three. It has $\sigma$-finite one-dimensional Hausdorff measure \cite[Sect.~2.2]{Sch}, and so have its projections; by \eqref{eq:p3-mu-ball} for $K$, a set of finite $\HH^1$-measure, covered by balls of radii $t_j\le t$ with $\sum_jt_j$ bounded, has $\mu_k$-measure at most $4\pi\Lambda_0t\sum_jt_j\to0$. So $\mu_k(\pi_k(\mathcal S))=0$ for all $k$.

Let $x\in\partial K\setminus\mathcal S$ and $\delta\in(0,\frac1{25}]$. The unit normals of $K$ at $x$ form a point or an arc of a great circle; let $\Pi$ be a two-plane containing them, $e_k$ the axis of a chart at $x$, and $e'$ the normalised orthogonal projection of $e_k$ to $\Pi$. Every unit normal $n$ at $x$ satisfies $n\cdot e'\ge n\cdot e_k\ge\kappa_0$. Over $e'^\perp=\R t\oplus\Pi^\perp$, with $t$ the coordinate along $\Pi\cap e'^\perp$, the supergradients of the graph function of $K$ at the point under $x$ are multiples of the unit vector along $t$. By \cref{lem:normals} there are a neighbourhood $\mathcal U_x$ of $x$ in $\R^4$ and $n_x$ such that for $n\ge n_x$ the part of $\partial K_n$ in $\mathcal U_x$ is the graph over a box in $e'^\perp$ of a concave function whose supergradients satisfy $|q_t|\le2/\kappa_0$ and $|q_z|\le\delta$. By \cref{lem:p3-straight} the map $S\circ\pi_{e'}$ changes the lengths of curves in $\partial K_n\cap\mathcal U_x$ by factors in $[(1+5\delta)^{-1},1+5\delta]$; $S$ is a homeomorphism of the box onto its image, increasing in $t$ for fixed $z$. Let $x'\in Y_n$, $r=\varkappa Db_n$, and suppose that the intrinsic ball of radius $4r$ about $x'$ lies in $\mathcal U_x$. A shortest curve in $\partial K_n$ between two points $p,p'$ of the ball of radius $r$ stays within $3r$ of $x'$, so $|S\pi_{e'}p-S\pi_{e'}p'|\le(1+5\delta)\,d_{\partial K_n}(p,p')$. Conversely the segment from $S\pi_{e'}p$ to $S\pi_{e'}p'$ has a preimage curve starting at $p$: it exists by continuation, because its length is at most $(1+5\delta)^2\,2r\le3r$, so that it cannot leave $\mathcal U_x$; hence $d_{\partial K_n}(p,p')\le(1+5\delta)|S\pi_{e'}p-S\pi_{e'}p'|$. The same continuation shows that the image of the ball of radius $r$ contains the Euclidean ball of radius $r/(1+5\delta)\ge r/2$. Hence $S\circ\pi_{e'}$ is a window at $x'$, and
\begin{equation}\label{eq:p3-eta-delta}
 \eta_{x'}(D)\le5\delta .
\end{equation}

\emph{Step 4: the limit.} Fix $D$, $\eps>0$ and $\delta\in(0,\frac1{25}]$. By Step~3 and the inner regularity of $\mu_k$ there are compact sets $C_k\subset\overline D_k\setminus\pi_k(\mathcal S)$ with $\mu_k(\overline D_k\setminus C_k)\le\eps/k_0$; let $\mathcal C=\bigcup_k\psi_K(C_k)$, a compact subset of $\partial K\setminus\mathcal S$. Cover $\mathcal C$ by finitely many of the neighbourhoods $\mathcal U_x$ of Step~3 and let $\mathcal U''\Subset\mathcal U'$ be open neighbourhoods of $\mathcal C$ whose closures lie in the union. For large $n$, every site $x'\in\mathcal U'$ has its intrinsic ball of radius $4\varkappa Db_n$ inside one $\mathcal U_x$, so that by \eqref{eq:p3-eta-delta} and \eqref{eq:p3-eta-m}
\[
 \eta_{x'}(D)\le20\,C_0\sqrt\delta\;m_{x'} :
\]
if $C_0m_{x'}\le\frac14$, then $\eta_{x'}(D)\le\min\{5\delta,2C_0^2m_{x'}^2\}\le(10\,C_0^2\delta\,m_{x'}^2)^{1/2}$, and otherwise $\eta_{x'}(D)\le5\delta\le20\,C_0\delta\,m_{x'}$. The sum over these sites is at most $C\sqrt\delta\,\varkappa D\,b_n^{-2}$ by Step~2. For a site $x'\notin\mathcal U'$ and large $n$ the ball $\overline B(\pi_kx',8r)$ lies in the compact set $F_k=\{z\in\overline D_k:\ \psi_K(z)\notin\mathcal U''\}$, and as in Step~2
\[
 b_n^2\sum_{x'\notin\mathcal U'}\eta_{x'}(D)\le C\varkappa D\sum_k\mu_{k,n}(F_k),\qquad\limsup_{n\to\infty}\mu_{k,n}(F_k)\le\mu_k(F_k)\le\mu_k\big(\overline D_k\setminus C_k\big).
\]
Hence $\limsup_nb_n^2\sum_x\eta_x(D)\le C\varkappa D(\sqrt\delta+\eps)$, and $\delta,\eps$ are arbitrary.
\end{proof}

\subsection{The comparison on minimisers of converging shells}
\begin{corollary}[Null sequences \stR, given \cref{thm:p3-W}]\label{cor:p3-null}
Let $s\ge s_0$, let $K_N\in\cK_{A,v_0}$ converge to $K$, and let $X_N\subset\partial K_N$ be sets of $N$ sites which are uniformly separated and covering in spacing units, for instance minimisers of the chord energy (\cref{lem:p3-net}). With the charges $q_i$ of \cref{thm:p3-W} for the intrinsic distance,
\begin{equation}\label{eq:p3-null}
 h^2\big(h^sE^{\rm ch}_s(X_N)-NZ_{3,s}\big)\ \ge\ c_s\,h^2\sum_iq_i+h^{2+s}\big(E^{\rm ch}_s(X_N)-E^{\rm int}_s(X_N)\big)-o(1),
\end{equation}
and both terms on the right are nonnegative up to the error. If the left-hand side tends to zero, then $h^2\sum_iq_i\to0$ and $h^{2+s}(E^{\rm ch}_s-E^{\rm int}_s)(X_N)\to0$.
\end{corollary}
\begin{proof}
By \cref{lem:p3-geometry}(b) the sites are separated and covering for the intrinsic distance as well, uniformly, so \cref{thm:p3-W} applies to the intrinsic rows. Take $f\equiv1$: the flux vanishes, and $\sum_iw_i=h^sE^{\rm int}_s(X_N)-NZ_{3,s}$ by \eqref{eq:p3-sumrows}, since the cells of all sites exhaust $\partial K_N$. Hence $h^sE^{\rm int}_s(X_N)-NZ_{3,s}\ge c_s\sum_iq_i-C_s\cE$. By \cref{prop:p3-window}, applied to the modified sites with $b_n=b$, and dominated convergence in $D$, $h^2\cE\le C\sum_DD^{11-s}\,b^2\sum_i\eta_i(D)\to0$, because $\sum_DD^{12-s}<\infty$. Adding $h^{2+s}(E^{\rm ch}_s-E^{\rm int}_s)$, which is nonnegative because chords are not longer than intrinsic distances, gives \eqref{eq:p3-null}.
\end{proof}
The corollary rests on \cref{thm:p3-W} and \cref{prop:p3-window} alone. The constants of the theorem are the same along the sequence: the boundaries of convex bodies are comparison spaces (\cref{lem:p3-counting}(b)), the constants of the theorem do not depend on the space, and the sets are uniformly separated and covering.

\subsection{Two tests of the hypotheses}
The source records two examples which show that two natural strengthenings are false even in a flat crystal. Neither contradicts \cref{thm:p3-W}.
\begin{example}[Truncation with the full pressure \stR]\label{ex:p3-truncation}
Dilate the lattice $L$ by $1+t$ and keep only the two shortest shells in the half row, with half row $e_2=6+3\cdot2^{-s/2}$, but the full pressure. The increment is
\[
 H_2(t)=e_2\big((1+t)^{-s}-1\big)+P_sv\big((1+t)^3-1\big),\qquad H_2'(0)=-se_2+3P_sv=s(e_s-e_2)>0 .
\]
So $H_2(t)<0$ for small compressions, for every $s>3$; as $H_2$ is strictly convex on $(-1,\infty)$ and tends to infinity at $-1$, this holds exactly for $-t_*<t<0$ with a small $t_*>0$; to leading order, $t_*\approx2(e_s-e_2)/((s+1)e_2+2e_s)$. Thus the truncated expression has no nonnegative lower bound near the lattice. For the complete row, $H(t)=e_s((1+t)^{-s}-1)+P_sv((1+t)^3-1)$ has $H'(0)=0$ and $H''(0)=s(s+1)e_s+6P_sv=s(s+3)e_s>0$. The missing derivative $-s(e_s-e_2)$ is exactly what the bands of \cref{sec:p3-W3} supply.
\end{example}
\begin{example}[Vanishing excess does not imply separation \stR]\label{ex:p3-pair}
On the flat torus $\R^3/L_3$ take the $N=n^3$ sites $\frac1nL_3/L_3$, so $h=\frac1n$. In spacing units a site sees one representative of every class of $L_3/nL_3$ at its shortest distance; all vectors of length below $cn$ occur with their length, and the others, at most $n^3$ in number, have length at least $cn$. So each row differs from $Z_{3,s}$ by $O_s(n^{3-s})$ and $h^sE_s-NZ_{3,s}=O_s(n^{6-s})$. Now move one site to distance $h^{1+1/s}$ from another one. The new pair contributes $2h^{-1}$, and all other changes are $O_s(1)$ in total. Hence
\[
 h^2\,\big|h^sE_s-NZ_{3,s}\big|\le C_s\big(h^{s-4}+h\big)\to0\quad(s>4),\qquad\text{while}\quad\min_{i\ne j}\frac{\dist(x_i,x_j)}h\le h^{1/s}\to0 .
\]
A vanishing scaled excess alone does not give separation. For minimisers the relocation argument of \cref{lem:p3-net} does.
\end{example}

\section{Fixed geometry I: from recognition to the coframe limit}\label{sec:p3-coframe}
On a fixed manifold the charges of \cref{thm:p3-W} are bounded after scaling, $h^2\sum_iq_i\le C$, along sequences of bounded scaled excess. This section turns the recognition of lattice patches (\cref{prop:p3-recognition}) into a limiting orientation field: compactness, vanishing of the diffuse covariant derivative, and a logarithmic lower bound for the measure of the jumps. It follows \cite[Sect.~4]{OKU}. The logarithmic gain comes from a ball construction, a method of Jerrard \cite{Jer} and Sandier \cite{San} which Lauteri and Luckhaus \cite{LaL} introduced for dislocations and which is also used in \cite{FGS,CoS}. The argument is local, in a coordinate cube.

\subsection{Statement}
Throughout, $Q_l(x)=x+(-l,l)^3$, $Q_l=Q_l(0)$, $\Phi(D)=D/\log(e/D)$, and $P(R)=\sum_j(R^\top e_j)^{\otimes4}$ is the tensor of the class of a rotation $R$; $P$ is a finite covering of $\SO(3)$ onto its image, the orbit $\cO_3$, with group $G_3$ (\cref{lem:stab}). A number $\mathsf h\ge1$ and a lattice $\Lambda\subset\R^3$ are fixed. Matrices carry the Euclidean norm, $|A|^2=\sum A_{\alpha j}^2$.

Let $Q$ be an open cube with edges parallel to the axes and $\delta>0$. A \emph{pair with spacing $\delta$} on $Q$ consists of matrix fields $A\in L^2(Q;\R^{3\times3})$ and $B\in BV(Q;\R^{3\times3})\cap L^\infty$ and of finitely many points $z_i\in\R^3$ with the following properties. The rows of $A$ are regarded as one-forms.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The exterior derivative $\dd A$ of the rows, with the components $\partial_iA_{\cdot j}-\partial_jA_{\cdot i}$, is a measure of finite total variation.
\item For each coordinate direction $k$ and almost every $s$, on the section $Q\cap\{x_k=s\}$ the curl of the tangential part of $A$ (the field of the two columns of $A$ other than the $k$-th, as a function of the two other coordinates) is a measure of finite total variation, concentrated on the union of the closed discs of radius $\mathsf h\delta$ about the projections of the points $z_i$ with $|z_{i,k}-s|<\mathsf h\delta$.
\item \textup{(Quantisation.)} For each such section and every disc in it whose closure lies in the section and whose boundary does not meet these closed discs, the curl of the disc lies in $\delta\Lambda$. It suffices that this holds for almost every radius about every centre.
\end{enumerate}
The \emph{measure of the pair} is
\begin{equation}\label{eq:p3-lambda-eps}
 \lambda_\delta=|DB|+|\dd A|+\delta^{-1}|A-B|^2\,\dd x+\delta^2\sum_i\delta_{z_i},
\end{equation}
where $D$ is the full derivative. For a smooth metric $g$ with Christoffel symbols $\Gamma^k_{ij}$ and a matrix field $A$ of bounded variation, the \emph{covariant derivative} of the rows is the matrix-valued measure $(\nabla^g_iA)_{\alpha j}=\partial_iA_{\alpha j}-\sum_k\Gamma^k_{ij}A_{\alpha k}\,\LL^3$.
\begin{theorem}[Coframe limit \stR]\label{thm:p3-coframe}
In a coordinate cube $\Omega$ let $g=E^\top E$ be a smooth metric with $E$ a smooth field of matrices of positive determinant, bounded with its inverse and its derivatives. Let $\eps\downarrow0$, and for each $\eps$ let $A_\eps$, $B_\eps=R_\eps E$ with $R_\eps\in BV_{\rm loc}(\Omega;\SO(3))$, and finitely many points be given which form a pair with spacing $\eps$ on every open cube whose closure lies in $\Omega$, and whose measures $\lambda_\eps$ are bounded on compact subsets of $\Omega$ uniformly in $\eps$. Then, along a subsequence with $\lambda_\eps\rightharpoonup\lambda$ locally:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A_\eps$ and $B_\eps$ converge in $L^1_{\rm loc}$ to a common limit $A=RE$, $R\in BV_{\rm loc}(\Omega;\SO(3))$;
\item the covariant derivative $\nabla^gA$ is concentrated on the jump set $J_A$: its absolutely continuous part and its Cantor part vanish, that is, $D^{\rm a}A=\Gamma\cdot A\,\LL^3$ and $D^{\rm c}A=0$;
\item for every constant $C_*\ge2\sup|A|$, which is at least as large as all possible jumps,
\begin{equation}\label{eq:p3-jump-log}
 \Psi(|[A]|)\,\HH^2\res J_A\le C\lambda,\qquad\Psi(q)=q\log(eC_*/q),\quad\Psi(0)=0;
\end{equation}
\item \textup{(finite scale)} if, for one $\eps$, the fields and the points form a pair with spacing $\eps$ on the cube $Q_4$, $\|E-I\|_{C^1(Q_4)}\le C_Er^2$ and $d_0=\lambda_\eps(Q_4)+r+\eps$ is small, then
\begin{equation}\label{eq:p3-finite-scale}
 \inf_{R_*\in\SO(3)}\frac1{|Q_1|}\int_{Q_1}|A_\eps-R_*|\,\dd x\le C\big(\Phi(d_0)+\sqrt{\eps d_0}+r^2\big).
\end{equation}
\end{enumerate}
The constants depend on $\mathsf h$, $\Lambda$, on the bounds for $E$ and, in \textup{(iii)}, on $C_*$.
\end{theorem}
The statement concerns the representatives $R_\eps$ themselves, before the quotient by $G_3$ is taken. The proof consists of an estimate for discs (\cref{prop:p3-disc}), a local estimate against an affine comparison field (\cref{prop:p3-localA}) and a blow-up argument (\cref{sec:p3-blowup}). That pairs with these properties can be measured from a configuration is \cref{prop:p3-measured}, which rests on a splitting lemma for functions whose gradient is a measure plus a divergence (\cref{lem:p3-splitting}).

\subsection{A splitting lemma}\label{sec:p3-splitting}
For a matrix field $V$ the divergence is taken along the rows, $(\operatorname{div}V)_i=\sum_k\partial_kV_{ik}$. The part of bounded variation in the following lemma is denoted by $\mathsf q$.
\begin{lemma}[Splitting \stR]\label{lem:p3-splitting}
There is an absolute constant $C$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $u\in L^2(\R^3)$ satisfy $\nabla u=\mu+\operatorname{div}V$ in the sense of distributions, where $\mu$ is an $\R^3$-valued measure of finite total variation $M$ and $V\in L^2(\R^3;\R^{3\times3})$, $N=\|V\|_2$. Then $u=\mathsf q+e$ with $\mathsf q,e\in L^2(\R^3)$ and
\[
 |D\mathsf q|(\R^3)\le CM,\qquad\|e\|_2\le CN .
\]
\item Let $l>0$, let $u\in L^2(Q_{2l})$ satisfy $\nabla u=\mu+\operatorname{div}V$ in $Q_{2l}$, with $\mu$ a measure on $Q_{2l}$ of total variation $M$ and $V\in L^2(Q_{2l})$, $N=\|V\|_2$, and let $\bar u$ be the mean of $u$ over $Q_{2l}$. Then $u=\bar u+\mathsf q+e$ on $Q_l$ with $|D\mathsf q|(Q_l)\le CM$ and $\|e\|_{L^2(Q_l)}\le CN$.
\end{enumerate}
\end{lemma}
\noindent Under the dilation $x\mapsto lx$ the variation of the measure and of $\mathsf q$ scale with $l^2$ and the two $L^2$ norms with $l^{3/2}$; so in \textup{(b)} it suffices to treat $l=1$. The two bounds scale differently, and the decomposition is not obtained by a linear operation: the gradient part of a measure is in general not a measure. The lemma says that the part of $\mu$ which cannot be a gradient is paid for by $V$.
\begin{proof}
Until Step~6 we prove, under the assumptions of \textup{(a)},
\begin{equation}\label{eq:p3-split-comb}
 |D\mathsf q|(\R^3)+\|e\|_2^2\le C\,\mathcal B,\qquad\mathcal B=M+N^2 .
\end{equation}
In this proof $C$, $c$ denote absolute constants, and $B_\rho(x)$ is the open ball.

\emph{Step 1: scales.} Let $b\in(0,10^{-4}]$ be a number to be fixed in Step~3, and $r_j=b^j$ for $j\in\Z$. Let $\kappa\in C^\infty_c(B_1(0))$ be a radial probability density with $\kappa\ge c_\kappa>0$ on $B_{1/2}(0)$, and $\kappa_r(x)=r^{-3}\kappa(x/r)$. Since $|1-\hat\kappa(\xi)|\le C|\xi|^2$ and $\sum_kr_k^2<\infty$ at the fine end, the products $\prod_{j<k\le n}\hat\kappa(r_k\xi)$ converge locally uniformly as $n\to\infty$; the convolutions $\kappa_{r_{j+1}}*\dots*\kappa_{r_n}$ are probability densities supported in the ball of radius $\sum_{k>j}r_k\le2br_j$, and they converge weakly to a probability measure $P_j$ supported in $\overline B_{2br_j}(0)$. It satisfies $P_j=\kappa_{r_{j+1}}*P_{j+1}$; so $P_j$ is a smooth density, $P_j(x)=r_j^{-3}P_0(x/r_j)$, and $|\widehat{P_0}(\xi)|\le\min\{1,C_b|\xi|^{-2}\}$. Put
\[
 v_j=P_j*\mu,\qquad\tau_j=|v_j|\,\dd x,\qquad V_j=P_j*V,\qquad u_j=P_j*u .
\]
The fields $v_j$, $V_j$, $u_j$ are smooth, the density $|v_j|$ is Lipschitz, $\nabla u_j=v_j+\operatorname{div}V_j$ pointwise, $v_j=\kappa_{r_{j+1}}*v_{j+1}$ and $u_j=\kappa_{r_{j+1}}*u_{j+1}$. We write $\tau_j$ also for the density $|v_j|$ and $\|\tau_j\|$ for its mass. Since $|v_j|\le\kappa_{r_{j+1}}*|v_{j+1}|$, the measures
\[
 \delta_j=\kappa_{r_{j+1}}*\tau_{j+1}-\tau_j
\]
are nonnegative, the masses $\|\tau_j\|\le M$ are nondecreasing in $j$, and by telescoping
\begin{equation}\label{eq:p3-split-1}
 \sum_j\|\delta_j\|\le M .
\end{equation}
Moreover, for every fixed integer $k$,
\begin{equation}\label{eq:p3-split-2}
 \sum_jr_j^2\|\nabla V_{j+k}\|_2^2\le C_{b,k}N^2 .
\end{equation}
Indeed, by Plancherel's theorem the left-hand side is $\int\sum_jr_j^2|\xi|^2|\widehat{P_0}(r_{j+k}\xi)|^2|\hat V(\xi)|^2\dd\xi$, and with $t_j=r_{j+k}|\xi|$ the sum is at most $b^{-2k}\sum_j\min\{t_j^2,C_b^2t_j^{-2}\}\le C_{b,k}$, the $t_j$ forming a geometric sequence.

\emph{Step 2: a concentration functional.} For a finite positive measure $\nu$ and $r>0$ let
\[
 D_r\nu(x)=\frac1r\int e^{-|x-y|/r}\,\dd\nu(y),\qquad F(t)=1-(1+t)^{-1/2},\qquad w(t)=t(1+t)^{-3/2},
\]
and $I^G_r(\nu)=\int G(D_r\nu)\,\dd\nu$ for $G\in\{F,w\}$. We use the following elementary facts. For all $x,x'$ and $\rho>0$,
\begin{equation}\label{eq:p3-split-3}
 D_r\nu(x)\le e^{|x-x'|/r}D_r\nu(x'),\qquad\nu(B_\rho(x))\le e^{\rho/r}\,rD_r\nu(x),\qquad\nu(K)\le e^{\sqrt3}\,rD_r\nu(x)\ \ (x\in K),
\end{equation}
where $K$ is a cube of side $r$; and for the cubes $K$ of a grid of side $r$ and every $y$, $\sum_K\sup_{x\in K}e^{-|x-y|/r}\le C_0$. The functions $F$ and $w$ have values in $[0,1]$, $F$ is increasing, $F'(t)=\frac12(1+t)^{-3/2}$, $w'(t)=(1-\frac t2)(1+t)^{-5/2}$, so that
\[
 |G'(t)|\le(1+t)^{-3/2}=\frac{w(t)}t,\qquad F(t)-F(\tfrac t2)\ge\tfrac14w(t),\qquad F(\tfrac tb)-F(t)\le\frac{w(t)}{2b},
\]
the last two by integration of $F'$, which is decreasing. Further $|G(T)-G(t)|\le2(T-t)/T$ for $0\le t\le T$, $T>0$: for $t\ge T/2$ the difference is at most $(T-t)(1+T/2)^{-3/2}\le(T-t)\,2w(T/2)/T$, and for $t<T/2$ it is at most $1$.

\emph{\textup{(a)} Removal of mass.} If $0\le\nu'\le\nu$ and $\nu-\nu'$ has mass $m$, then $|I^G_r(\nu)-I^G_r(\nu')|\le C_2m$. Indeed, we may assume $\nu\ne0$, so that $D_r\nu>0$; the difference is $\int G(D_r\nu)\,\dd(\nu-\nu')+\int\big(G(D_r\nu)-G(D_r\nu')\big)\dd\nu'$. The first integral is at most $m$. In the second, $D_r\nu'\le D_r\nu$, and by the last inequality for $G$ it is at most
\[
 2\iint\frac{e^{-|x-y|/r}}{rD_r\nu(x)}\,\dd(\nu-\nu')(y)\,\dd\nu(x)\le2m\,\sup_y\sum_K\int_K\frac{e^{-|x-y|/r}}{rD_r\nu(x)}\,\dd\nu(x)\le2e^{\sqrt3}C_0\,m,
\]
because $rD_r\nu\ge e^{-\sqrt3}\nu(K)$ on each cube $K$ of the grid, by \eqref{eq:p3-split-3}.

\emph{\textup{(b)} Transport.} Let $\gamma$ be a positive measure on $\R^3\times\R^3$ with marginals $\nu$ and $\tilde\nu$, concentrated on $\{|x-x'|\le ar\}$ with $a\le1$. Then $|I^G_r(\tilde\nu)-I^G_r(\nu)|\le C_3a\,I^w_r(\nu)$. Indeed, $D_r\tilde\nu(x')=r^{-1}\int e^{-|x'-y'|/r}\dd\gamma(y,y')$, and $\big||x'-y'|-|x-y|\big|\le2ar$ for $(x,x')$ and $(y,y')$ in the support; so $T=D_r\nu(x)$ and $\tilde T=D_r\tilde\nu(x')$ satisfy $e^{-2a}T\le\tilde T\le e^{2a}T$ for $\gamma$-almost every $(x,x')$. For $s$ between them $T|G'(s)|\le T(1+e^{-2a}T)^{-3/2}\le e^{3a}w(T)$, hence $|G(\tilde T)-G(T)|\le(e^{2a}-1)e^{3a}w(T)$, and the claim follows by integration against $\gamma$.

\emph{\textup{(c)} One step.} Fix $j$ and let $\nu=\tau_{j+3}$, $r=r_j$, $D=D_r\nu$, $D'=D_{br}\nu$ and $X_j=\{D'>D/2\}$. We have $\tau_{j+2}=\kappa_{r_{j+3}}*\nu-\delta_{j+2}$, and $\kappa_{r_{j+3}}*\nu$ is a transport of $\nu$ over distances at most $r_{j+3}=b^3r$. By \textup{(a)} and \textup{(b)},
\[
 I^F_{r_j}(\tau_{j+2})\ge I^F_r(\nu)-C_3b^3I^w_r(\nu)-C_2\|\delta_{j+2}\|,\qquad I^w_{r_j}(\tau_{j+2})\le(1+C_3b^3)I^w_r(\nu)+C_2\|\delta_{j+2}\| .
\]
Next, $I^F_r(\nu)-I^F_{br}(\nu)=\int\big(F(D)-F(D')\big)\dd\nu$. Outside $X_j$ the integrand is at least $F(D)-F(D/2)\ge\frac14w(D)$. On $X_j$ we use $D'\le D/b$, which holds because $e^{-|x-y|/(br)}\le e^{-|x-y|/r}$; so the integrand is at least $-w(D)/(2b)$. Altogether, with $\Phi_j=I^F_{r_j}(\tau_{j+2})$, so that $\Phi_{j+1}=I^F_{br}(\nu)$,
\[
 \Phi_j-\Phi_{j+1}\ \ge\ \big(\tfrac14-C_3b^3\big)I^w_{r_j}(\tau_{j+3})-\frac1b\int_{X_j}w(D)\,\dd\tau_{j+3}-C_2\|\delta_{j+2}\| .
\]
Now $0\le\Phi_j\le M$ and $C_3b^3\le\frac18$. Summing over $j$ in a finite interval, then using \eqref{eq:p3-split-1} and the second inequality of the preceding display, we obtain for
\[
 d_j=D_{r_j}\tau_{j+2},\qquad S=\sum_j\int w(d_j)\,\dd\tau_{j+2}=\sum_jI^w_{r_j}(\tau_{j+2})
\]
the bound
\begin{equation}\label{eq:p3-split-4}
 S\le C\Big(M+\frac1b\sum_j\Xi_j\Big),\qquad\Xi_j=\int_{X_j}w\big(D_{r_j}\tau_{j+3}\big)\,\dd\tau_{j+3}.
\end{equation}

\emph{Step 3: the exceptional sets.} We show $\sum_j\Xi_j\le C_b\mathcal B$. Fix $j$, with $\nu,r,D,D'$ as in \textup{(c)}, and a grid of half-open cubes of side $r$. In each cube $K$ that meets $X_j$ choose a point $x\in X_j\cap K$ and put $m=rD(x)$. By \eqref{eq:p3-split-3}, $\nu(K)\le e^{\sqrt3}m$ and $D$ varies on $K$ by factors at most $e^{\sqrt3}$, so
\[
 \int_Kw(D)\,\dd\nu\le C\,m\,w(m/r)\le C\min\{m,\ m^2/r\}.
\]
Let $\ell=2b\log(4/b)$; then $\ell\le\frac1{100}$. From $D'(x)>D(x)/2$ we get $\int e^{-|x-y|/(br)}\dd\nu(y)>\frac12bm$. The part of this integral over $|x-y|\ge\ell r$ is at most $e^{-\ell(1/b-1)}\int e^{-|x-y|/r}\dd\nu\le\frac b4m$, because $\ell(\frac1b-1)\ge\log\frac4b$. Hence
\begin{equation}\label{eq:p3-split-5}
 \nu(B_{\ell r}(x))\ge\tfrac14bm,\qquad\nu(B_{r/10}(x))\le2m .
\end{equation}
Let $\mathsf K=\kappa_{r_j}*\kappa_{r_{j+1}}*\kappa_{r_{j+2}}*\kappa_{r_{j+3}}$, so that $v_{j-1}=\mathsf K*v_{j+3}$. The last three factors form a probability density supported in $B_{r/4}(0)$, and $\kappa_r\ge c_\kappa r^{-3}$ on $B_{r/2}(0)$; so $\mathsf K\ge c_\kappa r^{-3}$ on $B_{r/4}(0)$. The \emph{deficit} $\mathsf d=\mathsf K*\tau_{j+3}-\tau_{j-1}$ is a nonnegative function with integral $\|\tau_{j+3}\|-\|\tau_{j-1}\|$. Let $E_x=\int_{B_{r/10}(x)}\mathsf d$. A point lies in at most eight of the balls $B_{r/10}(x)$ belonging to one grid, so the sum of the numbers $E_x$ over all cubes and all $j$ is at most $8\sum_j(\|\tau_{j+3}\|-\|\tau_{j-1}\|)\le32M$.

Choose $z_0\in B_{r/10}(x)$ with $\mathsf d(z_0)\le E_x/|B_{r/10}|$, and a unit vector $p$ with $v_{j-1}(z_0)=|v_{j-1}(z_0)|\,p$. Then $\mathsf d(z_0)=\int\mathsf K(z_0-y)\big(|v_{j+3}(y)|-p\cdot v_{j+3}(y)\big)\dd y$ with a nonnegative integrand, and $B_{r/10}(x)\subset B_{r/4}(z_0)$. With the lower bound for $\mathsf K$, the identity $\big|v-|v|p\big|^2=2|v|(|v|-p\cdot v)$, the Cauchy--Schwarz inequality and \eqref{eq:p3-split-5},
\begin{equation}\label{eq:p3-split-6}
 \int_{B_{r/10}(x)}\big|v_{j+3}-|v_{j+3}|\,p\big|\,\dd y\le\Big(2\nu(B_{r/10}(x))\Big)^{1/2}\Big(\int_{B_{r/10}(x)}(|v_{j+3}|-p\cdot v_{j+3})\Big)^{1/2}\le C\sqrt{mE_x}.
\end{equation}
Let $c_*>0$ be a small absolute constant, fixed below. If $E_x\ge c_*b^2m$, then $\int_Kw(D)\,\dd\nu\le Cm\le C_bE_x$, and the sum of these contributions is at most $C_bM$.

Let $E_x<c_*b^2m$. Use coordinates $y=x+r(tp+z)$ with $t\in\R$ and $z\perp p$. Let $\psi\in C^\infty_c((-0.04,0.04))$ with $0\le\psi\le1$ and $\psi=1$ on $[-0.01,0.01]$. Let $\chi_0(\rho)=\bar\chi(\rho/\ell)$ with a fixed smooth nonincreasing $\bar\chi$ which is one on $[0,1]$ and zero on $[2,\infty)$, let $\beta\ge0$ be a fixed smooth radial function on the plane, supported in $\{0.02<|z|<0.04\}$, with integral one, and
\[
 \chi=\chi_0-c_\ell\beta,\qquad c_\ell=\int_{\R^2}\chi_0(|z|)\,\dd z\le4\pi\ell^2,\qquad\mathsf g(\rho)=\int_0^\rho\sigma\chi(\sigma)\,\dd\sigma .
\]
Then $\mathsf g(\rho)=\rho^2/2$ for $\rho\le\ell$ and $\mathsf g(\rho)=0$ for $\rho\ge0.04$, since the planar integral of $\chi$ vanishes. The field
\[
 \Phi_x(y)=\psi(t)\chi(|z|)\,p-\psi'(t)\,\frac{\mathsf g(|z|)}{|z|^2}\,z
\]
is smooth, supported in $B_{r/10}(x)$, bounded by an absolute constant $C_5$, and divergence-free: the planar divergence of $z\,\mathsf g(|z|)/|z|^2$ is $\mathsf g'(\rho)/\rho=\chi(\rho)$. Its component along $p$ is $\psi\chi$; it is one on $B_{\ell r}(x)$ and at least $-C_\beta\ell^2$ everywhere, since $\psi\chi_0\ge0$. As $u_{j+3}\in L^2$ is smooth and $\Phi_x$ is divergence-free with compact support, $\int\nabla u_{j+3}\cdot\Phi_x=0$, that is,
\[
 \int v_{j+3}\cdot\Phi_x\,\dd y=-\int(\operatorname{div}V_{j+3})\cdot\Phi_x\,\dd y\le Cr^{3/2}\|\nabla V_{j+3}\|_{L^2(B_{r/10}(x))} .
\]
On the other hand $v\cdot\Phi_x=|v|\,\psi\chi+(v-|v|p)\cdot\Phi_x$ for $v=v_{j+3}$, so by \eqref{eq:p3-split-5} and \eqref{eq:p3-split-6}
\[
 \int v_{j+3}\cdot\Phi_x\,\dd y\ge\nu(B_{\ell r}(x))-C_\beta\ell^2\nu(B_{r/10}(x))-C_5C\sqrt{mE_x}\ge\Big(\frac b4-2C_\beta\ell^2-C\sqrt{c_*}\,b\Big)m\ge\frac b8\,m,
\]
provided that $b$ is so small that $2C_\beta\ell^2=8C_\beta b^2\log^2(4/b)\le b/16$, and $C\sqrt{c_*}\le\frac1{16}$. This fixes $b$ and $c_*$ as absolute constants. Therefore $m\le C_br^{3/2}\|\nabla V_{j+3}\|_{L^2(B_{r/10}(x))}$ and
\[
 \int_Kw(D)\,\dd\nu\le C\frac{m^2}r\le C_b\,r_j^2\,\|\nabla V_{j+3}\|^2_{L^2(B_{r/10}(x))} .
\]
By the bounded overlap of the balls and \eqref{eq:p3-split-2} with $k=3$, the sum of these contributions over all cubes and all $j$ is at most $C_bN^2$. Thus $\sum_j\Xi_j\le C_b\mathcal B$, and by \eqref{eq:p3-split-4}
\begin{equation}\label{eq:p3-split-S}
 S\le C\,\mathcal B .
\end{equation}
From here on $b$ is fixed and the constants $C_b$ are absolute.

\emph{Step 4: consequences.} Fix $j$ and write $r=r_j$, $d=d_j$, $\tau=\tau_{j+2}$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $|\{d_j\ge1\}|\le Cr_j^2\int w(d_j)\,\dd\tau_{j+2}$. Let $\eta$ be an absolute constant with $C_0e^{\sqrt3}\eta\le\frac12$, and $\tau^{\rm lo}$ the restriction of $\tau$ to $\{d\le\eta\}$. A grid cube $K$ that meets this set has $\tau(K)\le e^{\sqrt3}r\eta$ by \eqref{eq:p3-split-3}; hence $D_r\tau^{\rm lo}\le C_0e^{\sqrt3}\eta\le\frac12$ everywhere. If $d(x)\ge1$, then $D_r(\tau-\tau^{\rm lo})(x)\ge d(x)/2$, that is,
\begin{gather*}
 1\le\frac2r\int_{\{d>\eta\}}\frac{e^{-|x-y|/r}}{d(x)}\,\dd\tau(y),\\
 \frac1{d(x)}\le d(x)^{-1/2}\le e^{|x-y|/(2r)}d(y)^{-1/2}\le C_\eta\,e^{|x-y|/(2r)}w(d(y)),
\end{gather*}
where \eqref{eq:p3-split-3} and $t^{-1/2}\le(1+\eta^{-1})^{3/2}w(t)$ for $t>\eta$ were used. Integration over $x$ gives the claim, since $\int e^{-|x|/(2r)}\dd x=64\pi r^3$.
\item $|v_{j+1}|\le Cr_j^{-2}d_j$ and $|v_j|\le Cr_j^{-2}\min\{d_{j-1},d_j\}$. Indeed $|v_{j+1}|\le\kappa_{r_{j+2}}*\tau_{j+2}\le Cr_{j+2}^{-3}\tau_{j+2}(B_{r_{j+2}}(x))\le Cr_j^{-2}d_j(x)$ by \eqref{eq:p3-split-3}; in the same way $|v_j|\le\kappa_{r_{j+1}}*\kappa_{r_{j+2}}*\tau_{j+2}\le Cr_j^{-2}d_j$ and $|v_j|\le\kappa_{r_{j+1}}*\tau_{j+1}\le Cr_{j+1}^{-3}\,e\,r_{j-1}d_{j-1}$.
\item $\int w(d_j)\,\dd\tau_{j+1}\le C\int w(d_j)\,\dd\tau_{j+2}$, because $\tau_{j+1}\le\kappa_{r_{j+2}}*\tau_{j+2}$ and $w(d_j(x'))\le e^{5/2}w(d_j(x))$ for $|x-x'|\le r_j$.
\end{enumerate}
By \textup{(i)} and \eqref{eq:p3-split-S}, $\sum_jr_j^{-2}|\{d_j\ge1\}|\le C\mathcal B$.

\emph{Step 5: reconstruction.} Let $\mathsf h_j=r_{j+1}$, let $\Gamma(x)=-1/(4\pi|x|)$ and $M_{\mathsf h}=\Gamma-\Gamma*\kappa_{\mathsf h}$. Then $\Delta M_{\mathsf h}=\delta_0-\kappa_{\mathsf h}$, and $M_{\mathsf h}$ vanishes outside $\overline B_{\mathsf h}(0)$ because $\kappa$ is radial with integral one; $|\nabla M_{\mathsf h}(x)|\le C|x|^{-2}$, and $D^2M_{\mathsf h}=\mathrm{p.v.}\,\mathsf k_{\mathsf h}+\frac13\delta_0I$ with a kernel supported in $\overline B_{\mathsf h}(0)$ and $|\mathsf k_{\mathsf h}(x)|\le C|x|^{-3}$. Since $u_j=\kappa_{\mathsf h_j}*u_{j+1}$,
\[
 u_{j+1}-u_j=\Delta M_{\mathsf h_j}*u_{j+1}=\nabla M_{\mathsf h_j}*\!\cdot\,v_{j+1}+D^2M_{\mathsf h_j}*\!:V_{j+1},
\]
where the vector and the matrix are contracted with the derivatives. Let $\zeta$ be a smooth nondecreasing function, zero on $(-\infty,1]$ and one on $[2,\infty)$, and $\chi_j=\zeta(d_j)$. For integers $j_1<j_2$ we sum over $j_1\le j<j_2$:
\[
 u_{j_2}-u_{j_1}=\mathsf q_{j_1,j_2}+e'_{j_1,j_2}+e''_{j_1,j_2},
\]
\begin{gather*}
 \mathsf q_{j_1,j_2}=\sum_j\nabla M_{\mathsf h_j}*\!\cdot(\chi_jv_{j+1}),\qquad e'_{j_1,j_2}=\sum_j\nabla M_{\mathsf h_j}*\!\cdot\big((1-\chi_j)v_{j+1}\big),\\
 e''_{j_1,j_2}=\sum_jD^2M_{\mathsf h_j}*\!:V_{j+1}.
\end{gather*}
\emph{The term $e''$.} The Fourier multiplier of $D^2M_{\mathsf h}*$ is $\frac{\xi\otimes\xi}{|\xi|^2}(1-\hat\kappa(\mathsf h\xi))$, and $(1-\hat\kappa(r_{j+1}\xi))\widehat{P_{j+1}}=\widehat{P_{j+1}}-\widehat{P_j}$. So the sum telescopes: $\widehat{e''_{j_1,j_2}}=\frac{\xi\otimes\xi}{|\xi|^2}:\hat V\,(\widehat{P_{j_2}}-\widehat{P_{j_1}})$. Hence $\|e''_{j_1,j_2}\|_2\le2N$, and $e''_{j_1,j_2}$ converges in $L^2$ as $j_2\to\infty$, $j_1\to-\infty$, since $\widehat{P_j}(\xi)=\widehat{P_0}(r_j\xi)$ tends to $1$, respectively to $0$ for $\xi\ne0$, boundedly.

\emph{The term $e'$.} The fields $\mathsf g_j=(1-\chi_j)v_{j+1}$ vanish where $d_j\ge2$. By Step~4\,(ii),\,(iii) and $t\le3^{3/2}w(t)$ on $[0,2]$,
\[
 \mathsf h_j^2\|\mathsf g_j\|_2^2\le C\int_{\{d_j<2\}}d_j\,\dd\tau_{j+1}\le C\int w(d_j)\,\dd\tau_{j+2},\qquad\text{so}\qquad\sum_j\mathsf h_j^2\|\mathsf g_j\|_2^2\le CS .
\]
The multiplier of $\nabla M_{\mathsf h}*$ has modulus $|1-\hat\kappa(\mathsf h\xi)|/|\xi|\le\mathsf h\,a(\mathsf h|\xi|)$ with $a(t)=C\min\{t,t^{-1}\}$, and $\sum_ja(\mathsf h_j|\xi|)\le C$. By the Cauchy--Schwarz inequality in $j$ at each frequency, $\big|\sum_j\widehat{\nabla M_{\mathsf h_j}}\cdot\hat{\mathsf g}_j\big|^2\le C\sum_j\mathsf h_j^2|\hat{\mathsf g}_j|^2$. So $\|e'_{j_1,j_2}\|_2^2\le CS$, and the same estimate for the tails shows that $e'_{j_1,j_2}$ converges in $L^2$.

\emph{The term $\mathsf q$.} We bound $\|\nabla\mathsf q_{j_1,j_2}\|_1$. The gradient of the $j$-th summand is $D^2M_{\mathsf h}*(\chi_jv_{j+1})$, $\mathsf h=\mathsf h_j$, contracted in one index. We commute $\chi_j$ with the convolution:
\[
 D^2M_{\mathsf h}*(\chi_jv_{j+1})(x)=\chi_j(x)\,\big(D^2M_{\mathsf h}*v_{j+1}\big)(x)+\int\mathsf k_{\mathsf h}(x-y)\big(\chi_j(y)-\chi_j(x)\big)v_{j+1}(y)\,\dd y ;
\]
the point mass in $D^2M_{\mathsf h}$ cancels. By \eqref{eq:p3-split-3}, $|\nabla d_j|\le d_j/r_j$, so $|\nabla\chi_j|\le C/r_j$, and $\nabla\chi_j=0$ outside $\{1\le d_j\le2\}$. If $|x-y|\le\mathsf h$ and $\chi_j(y)\ne\chi_j(x)$, the segment from $x$ to $y$ meets that set, so $\frac12\le d_j(y)\le4$. Hence the commutator is at most $\int_{|x-y|\le\mathsf h}\frac C{r_j|x-y|^2}\ind_{\{\frac12\le d_j\le4\}}(y)|v_{j+1}(y)|\,\dd y$ in modulus, and its $L^1$ norm is at most
\[
 \frac C{r_j}\,4\pi\mathsf h_j\,\tau_{j+1}\big(\{\tfrac12\le d_j\le4\}\big)\le C\int w(d_j)\,\dd\tau_{j+1}\le C\int w(d_j)\,\dd\tau_{j+2},
\]
because $w$ is bounded below on $[\frac12,4]$. The sum over $j$ is at most $CS$.

For the main term let $\mathcal P=\nabla\Delta^{-1}\operatorname{div}$ be the orthogonal projection of $L^2(\R^3;\R^3)$ onto gradients. Then $D^2M_{\mathsf h}*=\mathcal P(I-\kappa_{\mathsf h}*)$ on vector fields. Since $v_{j+1}=\nabla u_{j+1}-\operatorname{div}V_{j+1}$, $\mathcal P\nabla u_{j+1}=\nabla u_{j+1}$ and $\kappa_{\mathsf h_j}*v_{j+1}=v_j$,
\[
 D^2M_{\mathsf h_j}*v_{j+1}=(I-\kappa_{\mathsf h_j}*)\nabla u_{j+1}-\mathcal P(I-\kappa_{\mathsf h_j}*)\operatorname{div}V_{j+1}=(v_{j+1}-v_j)+(I-\mathcal P)(I-\kappa_{\mathsf h_j}*)\operatorname{div}V_{j+1}.
\]
The last term, multiplied by $\chi_j$, has $L^1$ norm at most $|\{d_j\ge1\}|^{1/2}\,2\sqrt3\,\|\nabla V_{j+1}\|_2$; by Step~4\,(i), \eqref{eq:p3-split-2} and the Cauchy--Schwarz inequality the sum over $j$ is at most $C\big(\sum_jr_j^{-2}|\{d_j\ge1\}|\big)^{1/2}\big(\sum_jr_j^2\|\nabla V_{j+1}\|_2^2\big)^{1/2}\le CS^{1/2}N$. Finally, by summation by parts,
\[
 \sum_{j=j_1}^{j_2-1}\chi_j(v_{j+1}-v_j)=\chi_{j_2-1}v_{j_2}-\chi_{j_1}v_{j_1}+\sum_{j=j_1+1}^{j_2-1}(\chi_{j-1}-\chi_j)\,v_j .
\]
The two end terms have $L^1$ norms at most $M$ each. Where $\chi_{j-1}\ne\chi_j$, one of $d_{j-1},d_j$ is at least $1$ and one is at most $2$; so $|v_j|\le Cr_j^{-2}$ there by Step~4\,(ii), and the $L^1$ norm of the $j$-th switch is at most $Cr_j^{-2}\big(|\{d_{j-1}\ge1\}|+|\{d_j\ge1\}|\big)$. As $r_j^{-2}=b^{-2}r_{j-1}^{-2}$, the sum is at most $CS$ by Step~4\,(i). Altogether
\[
 \|\nabla\mathsf q_{j_1,j_2}\|_1\le2M+CS+CS^{1/2}N\le C\mathcal B\qquad\text{for all }j_1<j_2 .
\]
\emph{The limit.} As $j_2\to\infty$ and $j_1\to-\infty$ we have $u_{j_2}\to u$ and $u_{j_1}\to0$ in $L^2$, by Plancherel's theorem and dominated convergence. Let $e$ be the limit of $e'_{j_1,j_2}+e''_{j_1,j_2}$ and $\mathsf q=u-e$. Then $\mathsf q_{j_1,j_2}\to\mathsf q$ in $L^2$, $|D\mathsf q|(\R^3)\le C\mathcal B$ by the lower semicontinuity of the total variation, and $\|e\|_2^2\le2(CS+4N^2)\le C\mathcal B$. This is \eqref{eq:p3-split-comb}.

\emph{Step 6: separate bounds; cubes.} \textup{(a)} If $N=0$, take $\mathsf q=u$, whose gradient is $\mu$. If $M=0$, then $\hat u=\frac{\xi\otimes\xi}{|\xi|^2}:\hat V$ because $u\in L^2$, so $\|u\|_2\le N$; take $\mathsf q=0$. If $MN>0$, apply \eqref{eq:p3-split-comb} to $tu$, $t\mu$, $tV$ with $t=M/N^2$, for which $\mathcal B=2M^2/N^2$, and divide the decomposition by $t$: $|D\mathsf q|\le2CM$ and $\|e\|_2^2\le2CN^2$.

\textup{(b)} Let $l=1$. For $f\in L^6(Q_2)$ with mean $\bar f$ there is $X\in W^{1,6}_0(Q_2;\R^3)$ with $\operatorname{div}X=f-\bar f$ and $\|X\|_{W^{1,6}}\le C\|f\|_6$ \cite[Sect.~III.3]{Gal}. By Morrey's embedding $X$ is continuous with $\|X\|_\infty\le C\|f\|_6$, and it is a limit of test fields uniformly and in $W^{1,2}$. Hence
\[
 \int_{Q_2}(u-\bar u)f=\int_{Q_2}(u-\bar u)\operatorname{div}X=-\int X\cdot\dd\mu+\int V:\nabla X\le C(M+N)\|f\|_6,
\]
so $\|u-\bar u\|_{L^{6/5}(Q_2)}\le C(M+N)$. Let $\chi\in C^\infty_c(Q_2)$ with $\chi=1$ on $Q_1$ and $\tilde u=\chi(u-\bar u)$, extended by zero. Then $\tilde u\in L^2(\R^3)$ and
\[
 \nabla\tilde u=\chi\mu+\operatorname{div}(\chi V)+\mathsf f,\qquad\mathsf f=(u-\bar u)\nabla\chi-V\nabla\chi,\qquad\|\mathsf f\|_1+\|\mathsf f\|_{6/5}\le C(M+N).
\]
If $M\ge N$, apply \textup{(a)} with the measure $\chi\mu+\mathsf f\,\dd x$, of total variation at most $CM$, and the field $\chi V$. If $M<N$, write $\mathsf f=\operatorname{div}W$ with $W=\nabla\Delta^{-1}\mathsf f$ and $\|W\|_2\le C\|\mathsf f\|_{6/5}\le CN$, by the Sobolev inequality in its dual form, and apply \textup{(a)} with the measure $\chi\mu$ and the field $\chi V+W$. In both cases $\tilde u=\mathsf q+e$ with $|D\mathsf q|(\R^3)\le CM$ and $\|e\|_2\le CN$, and $u=\bar u+\tilde u$ on $Q_1$.
\end{proof}
\checked{The proof follows the argument of \cite[Sect.~4]{OKU}, with the constants and the intermediate inequalities written out. The lemma is equivalent, by duality, to the solvability of $\operatorname{div}\psi=\operatorname{div}g$ with $\psi$ bounded and of square-integrable gradient for bounded $g$ with square-integrable divergence, a statement of the type of the theorems of Bourgain and Brezis; no reference for the present form is known to us, and the proof above does not use those theorems.}

\subsection{The estimate for discs}\label{sec:p3-disc}
This subsection is planar. Let $\delta>0$, $\mathsf h\ge1$, and let $\Lambda\subset\R^3$ be a lattice whose nonzero vectors have length at least $c_0>0$. For a field $A$ of $3\times2$ matrices on a planar domain, with columns $A_{\cdot1},A_{\cdot2}$, the \emph{curl} is the $\R^3$-valued distribution $\partial_1A_{\cdot2}-\partial_2A_{\cdot1}$; for a test function $\phi$,
\begin{equation}\label{eq:p3-curl-pair}
 \langle\operatorname{curl}A,\phi\rangle=\int A\,\mathsf J\nabla\phi\,\dd x,\qquad\mathsf J(a,b)=(b,-a).
\end{equation}
Let $D_t(y)$ be the open disc of radius $t$ about $y$ and $D_t=D_t(0)$. On $D_{\mathsf b}$ we are given: a field $A\in L^2(D_{\mathsf b};\R^{3\times2})$ whose curl $\nu$ is an $\R^3$-valued measure of finite total variation; a field $B\in BV(D_{\mathsf b};\R^{3\times2})$; and finitely many points $y_i$ of the plane, with the \emph{marks} $\overline D_{\mathsf h\delta}(y_i)$. We assume:
\begin{enumerate}[label=\textup{(\alph*)},start=2,nosep]
\item $\nu$ is concentrated on the union of the marks;
\item \textup{(quantisation)} $\nu(D)\in\delta\Lambda$ for every disc $D$, open or closed, with $\overline D\subset D_{\mathsf b}$ whose boundary does not meet the marks.
\end{enumerate}
In \textup{(c)} it suffices that the statement holds for almost every radius about every centre: if the boundary of $D_\rho(y)$ does not meet the marks, which are compact, then $\nu(D_{\rho'}(y))$ does not depend on $\rho'$ near $\rho$. The planar measure is
\[
 \mathsf M=|\nu|+|DB|+\delta^{-1}|A-B|^2\,\dd x+\delta\sum_i\delta_{y_i}.
\]
\begin{proposition}[Disc estimate \stR]\label{prop:p3-disc}
There is a constant $C$, depending only on $\mathsf h$ and $c_0$, with the following property. If $m=\mathsf M(D_{\mathsf b})\le\mathsf b$ and $\mathsf h\delta<\mathsf b/32$, then
\[
 |\nu(D_t)|\le C\,\frac m{\log(e\mathsf b/m)}\qquad\text{for all }t\in(\tfrac{\mathsf b}2,\tfrac{5\mathsf b}8)\text{ outside a set of length at most }C\sqrt{\mathsf bm}.
\]
\end{proposition}
\noindent The trivial bound is $|\nu(D_t)|\le m$. The gain of the logarithm expresses that a net curl $q$ in a disc forces the field $A-B$, or the variation of $B$, to be of size $|q|/\rho$ on the circles of all radii $\rho$ between the size of the group of marks that carries it and $\mathsf b$. The proof is a growth argument for discs of the kind used for vortices, with vector-valued weights.
\begin{proof}
Let $C_{\mathsf h}=\max\{2\mathsf h,1\}$. If $m=0$ then $\nu=0$ on $D_{\mathsf b}$. If $m\ge\mathsf b/(256C_{\mathsf h}^2)$, the trivial bound suffices. So let $0<m<\mathsf b/(256C_{\mathsf h}^2)$. Constants $C$ depend on $\mathsf h$ and $c_0$ only. We fix the numbers $\mathsf k=64$ and $\mathsf l=2^{15}$.

\emph{Step 1: a test on a perforated annulus.} Let $y\in D_{\mathsf b}$ and $s>0$ with $\overline D_{7s/4}(y)\subset D_{\mathsf b}$, and let finitely many closed discs be given such that the set of the radii $t\in(\frac54s,\frac74s)$ for which the circle $\partial D_t(y)$ meets one of them has measure at most $s/4$. Let $\mathsf U$ be the complementary set of radii in $(\frac54s,\frac74s)$; it is open and of measure at least $s/4$. Choose a smooth $\theta\ge0$ with compact support in $\mathsf U$, integral one and $\theta\le8/s$, and let
\[
 \phi(x)=1-\int_0^{|x-y|}\theta(t)\,\dd t,\qquad W=\{x:\ |x-y|\in\mathsf U\}.
\]
Then $\phi$ is smooth with values in $[0,1]$, $\phi=1$ on $D_{5s/4}(y)$, $\phi=0$ outside $D_{7s/4}(y)$, $|\nabla\phi|\le8/s$, $\nabla\phi$ vanishes outside $W$, and $\phi$ is constant on each of the given discs, because it is constant on every interval of radii that contains no point of $\mathsf U$. We claim that for every $\eta>0$
\begin{equation}\label{eq:p3-annulus}
 \Big|\int\phi\,\dd\nu\Big|\le C_\eta\,\mathsf M(W)+\eta\,\delta,\qquad C_\eta=14+\frac{24\pi}\eta .
\end{equation}
By \eqref{eq:p3-curl-pair}, $\int\phi\,\dd\nu=\int(A-B)\,\mathsf J\nabla\phi\,\dd x+\int B\,\mathsf J\nabla\phi\,\dd x$. Since $\|\nabla\phi\|_2^2\le(8/s)^2\pi\big((\frac74)^2-(\frac54)^2\big)s^2=96\pi$, the first integral is at most $(96\pi)^{1/2}\|A-B\|_{L^2(W)}\le\eta\delta+\frac{24\pi}\eta\,\delta^{-1}\!\int_W|A-B|^2$. For the second, consider the field $\mathsf G(x)=B(x)(x-y)$ of bounded variation, whose derivative is $\partial_k\mathsf G=B_{\cdot k}+\sum_l(x-y)_l\,\partial_kB_{\cdot l}$. The field $\mathsf J\nabla\phi$ is smooth, compactly supported and divergence-free, so $\sum_k\int(\mathsf J\nabla\phi)_k\,\dd(\partial_k\mathsf G)=0$. Therefore
\begin{gather*}
 \int B\,\mathsf J\nabla\phi\,\dd x=-\sum_{k,l}\int(\mathsf J\nabla\phi)_k\,(x-y)_l\,\dd(\partial_kB_{\cdot l}),\\
 \Big|\int B\,\mathsf J\nabla\phi\,\dd x\Big|\le\frac{7s}4\cdot\frac8s\,|DB|(W)=14\,|DB|(W).
\end{gather*}
This proves \eqref{eq:p3-annulus}. No inequality of Poincar\'e type on the perforated annulus is used.

\emph{Step 2: families of discs.} Two closed discs $\overline D_{\rho_1}(x_1)$ and $\overline D_{\rho_2}(x_2)$ that intersect are contained in the closed disc of radius $\rho_1+\rho_2$ about $(\rho_1x_1+\rho_2x_2)/(\rho_1+\rho_2)$. \emph{Merging} a finite collection of closed discs means: as long as two of its discs intersect, replace them by this disc. The result is a collection of pairwise disjoint closed discs; each of the original discs lies in exactly one of them, two original discs that intersect lie in the same one, and the radius of a new disc is the sum of the radii of the original discs in it.

Let $\mathsf N^0$ be the union of the marks with $y_i\in\overline D_{3\mathsf b/4}$, and let $\mathcal D_0$ be obtained by merging the discs $\overline D_{2\mathsf h\delta}(y_i)$ with $y_i\in\overline D_{3\mathsf b/4}$. To every closed disc $\Delta$ we attach its radius $r_\Delta$, its centre $x_\Delta$ and the vector $q_\Delta=\nu(\Delta\cap\mathsf N^0)$. The families $\mathcal D_1,\mathcal D_2,\dots$ are defined in Step~3; each $\mathcal D_k$ consists of pairwise disjoint closed discs, and each disc of $\mathcal D_k$ lies in a disc of $\mathcal D_{k+1}$. Let
\[
 R_k=\sum_{\Delta\in\mathcal D_k}r_\Delta,\qquad Q_k=\sum_{\Delta\in\mathcal D_k}|q_\Delta| .
\]
Then $R_0\le2\mathsf h\delta\,\#\{i:y_i\in\overline D_{3\mathsf b/4}\}\le2\mathsf hm$ and $Q_k\le|\nu|(D_{\mathsf b})\le m$ for all $k$. We note two properties, which hold for every $k$ for which all discs of $\mathcal D_k$ lie in $D_{\mathsf b}$:
\begin{enumerate}[nosep]
\item[\textup{($\alpha$)}] A mark that meets a disc $\Delta\in\mathcal D_k$ with $\Delta\subset D_{5\mathsf b/8}$ is contained in $\Delta$ and has distance at least $\mathsf h\delta$ from its boundary. Indeed, its centre $y_i$ is within $\mathsf h\delta<\mathsf b/32$ of $D_{5\mathsf b/8}$, so $\overline D_{2\mathsf h\delta}(y_i)$ lies in a disc of $\mathcal D_k$, which meets $\Delta$ and therefore is $\Delta$.
\item[\textup{($\beta$)}] Consequently, for $\Delta\in\mathcal D_k$ with $\Delta\subset D_{5\mathsf b/8}$, the measure $\nu$ is concentrated in $\Delta$ on $\mathsf N^0$, $q_\Delta=\nu(\Delta)$, and $q_\Delta\in\delta\Lambda$ by \textup{(c)}. In particular $|q_\Delta|\ge c_0\delta$ if $q_\Delta\ne0$.
\end{enumerate}

\emph{Step 3: one generation.} Let $\mathcal D_k$ be given; its discs are called \emph{children} and are numbered by $j$, with radii $r_j$, centres $x_j$ and vectors $q_j$. The \emph{weight} of a child is $w_j=r_j+\mathsf l^k|q_j|$. For a child $i$ with $q_i\ne0$ let
\[
 \mathsf W_i(s)=\sum_{j:\,|x_j-x_i|\le s}w_j,\qquad s_i=\max\{s>0:\ \mathsf W_i(s)\ge s/\mathsf k\}.
\]
The maximum exists because $\mathsf W_i$ is nondecreasing and bounded; and since $\mathsf W_i$ is continuous from the right, $s_i\ge\mathsf kw_i>0$ and
\begin{equation}\label{eq:p3-si}
 \mathsf W_i(s_i)=\frac{s_i}{\mathsf k},\qquad\mathsf W_i(s)<\frac s{\mathsf k}\quad\text{for }s>s_i .
\end{equation}
Go through the children with $q_i\ne0$ in the order of decreasing $s_i$ and \emph{retain} $i$ if $\overline D_{2s_i}(x_i)$ meets none of the discs $\overline D_{2s_{i'}}(x_{i'})$ of the indices $i'$ retained before. Let $\mathcal D_{k+1}$ be the result of merging the children together with the discs $\overline D_{5s_i}(x_i)$ of the retained indices. Its discs are called \emph{parents}; the children of a parent are the discs of $\mathcal D_k$ contained in it, and $q_P=\sum q_j$ over the children of $P$: every mark of $\mathsf N^0$ lies in exactly one disc of $\mathcal D_0$, hence in exactly one child, and each child lies in exactly one parent, so $P\cap\mathsf N^0$ is the disjoint union of the sets $\Delta_j\cap\mathsf N^0$ over the children of $P$. The following holds.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item If $i$ is not retained, there is a retained $i'$ with $s_{i'}\ge s_i$ and $|x_i-x_{i'}|\le2s_i+2s_{i'}\le4s_{i'}$.
\item A child whose centre is within $5s_i$ of a retained centre $x_i$ meets $\overline D_{5s_i}(x_i)$, so it belongs to the same parent as the child $i$. In particular this holds for the children with centre in the \emph{core} $\overline D_{s_i}(x_i)$, and by \textup{(1)} every child $j$ with $q_j\ne0$ has its centre within $4s_i$ of a retained centre $x_i$ of its own parent.
\item The discs $\overline D_{2s_i}(x_i)$ of the retained indices are pairwise disjoint.
\end{enumerate}
Fix a parent $P$, and let $R=\sum r_j$, $Q=\sum|q_j|$ over its children, $R'=r_P$, and let the sums $\sum_i$ run over the retained indices $i$ whose child belongs to $P$. By \textup{(3)} the cores are disjoint, and by \textup{(2)} the children with centres in them belong to $P$; with \eqref{eq:p3-si},
\[
 \sum_i\frac{s_i}{\mathsf k}=\sum_i\mathsf W_i(s_i)\le R+\mathsf l^kQ .
\]
By \textup{(2)} and \eqref{eq:p3-si}, $\mathsf l^kQ\le\sum_i\mathsf W_i(4s_i)<\sum_i4s_i/\mathsf k$. Hence, with $Q_{\rm core}$ the sum of $|q_j|$ over the children of $P$ with centre in one of the cores,
\begin{equation}\label{eq:p3-gen}
 R'\le R+5\sum_is_i\le(1+5\mathsf k)\big(R+\mathsf l^kQ\big),\qquad\mathsf l^kQ_{\rm core}\ge\sum_i\frac{s_i}{\mathsf k}-R\ge\frac{\mathsf l^kQ}4-R .
\end{equation}
Summing the first inequality over the parents, $R_{k+1}\le(1+5\mathsf k)(R_k+\mathsf l^km)$; as $(1+5\mathsf k)/\mathsf l<\frac1{100}$ and $R_0\le C_{\mathsf h}m$, induction gives
\begin{equation}\label{eq:p3-Rk}
 R_k\le C_{\mathsf h}\,\mathsf l^k\,m\qquad\text{for all }k\ge0 .
\end{equation}
Next, let $i$ be retained and $s=s_i$. A child $j$ that meets $\overline D_{2s}(x_i)$ has $|x_j-x_i|\le2s+r_j$, so $r_j\le\mathsf W_i(2s+r_j)<(2s+r_j)/\mathsf k$ by \eqref{eq:p3-si}, hence $r_j<2s/63$ and $|x_j-x_i|<3s$. The radii of these children add up to at most $\mathsf W_i(3s)<3s/\mathsf k$. Therefore:
\begin{enumerate}[label=\textup{(\arabic*)},nosep,resume]
\item the children that meet the closed annulus $\frac54s\le|x-x_i|\le\frac74s$ block a set of radii of measure less than $6s/\mathsf k<s/4$; and the children with centre in the core lie in $D_{5s/4}(x_i)$.
\end{enumerate}

\emph{Step 4: contraction.} Let $P\in\mathcal D_{k+1}$ be a parent with $P\subset D_{5\mathsf b/8}$. For each retained $i$ of $P$ the disc $\overline D_{5s_i}(x_i)$ lies in $P$, and by \textup{(4)} Step~1 applies with $y=x_i$, $s=s_i$ and the children that meet the closed annulus. Let $\phi_i$ and $W_i$ be the cut-off and the set obtained. The function $\phi_i$ is constant on every child: on those that meet the annulus by Step~1, and on the others because they lie inside $D_{5s/4}(x_i)$ or outside $D_{7s/4}(x_i)$. It equals one on the children with centre in the core, by \textup{(4)}. The supports of the functions $\phi_i$ are disjoint by \textup{(3)}. By \textup{($\alpha$)}, applied to the disc $P$ of $\mathcal D_{k+1}$, a mark that meets $P$ is one of the marks of $\mathsf N^0$; the disc $\overline D_{2\mathsf h\delta}(y_i)$ about its centre lies in a disc of $\mathcal D_0$, hence in a child, and this child meets $P$, so it is a child of $P$. With \textup{($\beta$)} for $P$ and for its children, the measure $\nu$ is concentrated in $P$ on the union of the children, and $\nu(\Delta_j)=q_j$. Hence $\int\phi_i\,\dd\nu=\sum_j\phi_i(\Delta_j)\,q_j$, and
\[
 q_P=\sum_jq_j=\sum_i\int\phi_i\,\dd\nu+\sum_j\Big(1-\sum_i\phi_i(\Delta_j)\Big)q_j .
\]
The last sum has norm at most $Q-Q_{\rm core}$. In the first, each $i$ is a child with $q_i\ne0$, so $|q_i|\ge c_0\delta$ by \textup{($\beta$)}; by \eqref{eq:p3-annulus} with $\eta=c_0/20$,
\[
 \Big|\int\phi_i\,\dd\nu\Big|\le C\,\mathsf M(W_i)+\frac{|q_i|}{20},\qquad\sum_i|q_i|\le Q .
\]
With \eqref{eq:p3-gen} we obtain $|q_P|\le\frac45Q+\frac R{\mathsf l^k}+C\,\mathsf M(W_P)$, where $W_P=\bigcup_iW_i$, and then, since $2(1+5\mathsf k)/\mathsf l=\frac{642}{32768}<\frac1{50}$,
\begin{equation}\label{eq:p3-contraction}
 |q_P|+\frac{2r_P}{\mathsf l^{k+1}}\le\Big(\frac45+\frac1{50}\Big)Q+\Big(1+\frac1{50}\Big)\frac R{\mathsf l^k}+C\,\mathsf M(W_P)\le\frac78\sum_j\Big(|q_j|+\frac{2r_j}{\mathsf l^k}\Big)+C\,\mathsf M(W_P),
\end{equation}
the sum being over the children of $P$. On the left is the norm of a sum of vectors, on the right the sum of the norms; so the inequality allows arbitrary cancellation at later merges. If $P$ has no retained index, all its children have $q_j=0$, $P$ is one of them, and \eqref{eq:p3-contraction} holds trivially.

The sets $W_i$ of all retained indices of all generations are pairwise disjoint. Within one generation this follows from \textup{(3)}, because $W_i\subset D_{2s_i}(x_i)$. A set $W_i$ of the generation $k$ lies in $\overline D_{5s_i}(x_i)$, hence in a disc of $\mathcal D_{k+1}$ and of every later family; and a set $W_{i'}$ of a later generation $k'$ meets no disc of $\mathcal D_{k'}$, by its definition in Step~1.

\emph{Step 5: conclusion.} Let $n=\lfloor\log(\mathsf b/m)/(2\log\mathsf l)\rfloor$, so that $\mathsf l^n\le\sqrt{\mathsf b/m}$. By \eqref{eq:p3-Rk}, $R_k\le C_{\mathsf h}\sqrt{\mathsf bm}<\mathsf b/16$ for $k\le n$. Every disc of $\mathcal D_k$ contains a disc of $\mathcal D_0$ (a disc $\overline D_{5s_i}(x_i)$ contains the centre of the child $i$ and is merged with it), hence a point of $\overline D_{3\mathsf b/4}$, and has diameter at most $2R_k$; so all discs of $\mathcal D_k$, $k\le n$, lie in $D_{7\mathsf b/8}$, and \textup{($\alpha$)}, \textup{($\beta$)} are available. The set of the radii $t$ for which $\partial D_t$ meets a disc of $\mathcal D_n$ has measure at most $2R_n\le2C_{\mathsf h}\sqrt{\mathsf bm}$. Let $t\in(\frac{\mathsf b}2,\frac{5\mathsf b}8)$ be outside this set. Every disc of $\mathcal D_n$ lies in $D_t$ or outside $\overline D_t$. A mark that meets $D_t$ has its centre in $D_{3\mathsf b/4}$, so it lies in a disc of $\mathcal D_n$, which lies in $D_t$. Let $\mathcal T_k$ be the set of the discs of $\mathcal D_k$ that lie in a disc of $\mathcal D_n$ contained in $D_t$. Then $\nu(D_t)=\sum_{\Delta\in\mathcal T_k}q_\Delta$ for every $k\le n$, and
\[
 |\nu(D_t)|\le\Pi_k:=\sum_{\Delta\in\mathcal T_k}\Big(|q_\Delta|+\frac{2r_\Delta}{\mathsf l^k}\Big)\qquad(0\le k\le n).
\]
The discs of $\mathcal T_{k+1}$ are parents contained in $D_{5\mathsf b/8}$ whose children are the discs of $\mathcal T_k$. Summing \eqref{eq:p3-contraction} over them gives $\Pi_{k+1}\le\frac78\Pi_k+C\mathsf m_k$ with $\mathsf m_k$ the $\mathsf M$-measure of the union of their sets $W_P$; these sets are disjoint subsets of $D_{\mathsf b}$, so $\sum_k\mathsf m_k\le m$. Adding the inequalities, $\sum_{k=1}^n\Pi_k\le\frac78\sum_{k=0}^n\Pi_k+Cm$, that is,
\[
 (n+1)\,|\nu(D_t)|\le\sum_{k=0}^n\Pi_k\le8\,\Pi_0+Cm\le8\,(m+4\mathsf hm)+Cm .
\]
Finally $n+1\ge\log(\mathsf b/m)/(2\log\mathsf l)\ge c\log(e\mathsf b/m)$, because $\mathsf b/m\ge e$.
\end{proof}
\checked{The proof follows \cite[Sect.~4]{OKU}. Written out here are: the construction of the cut-off of Step~1 and the two constants of \eqref{eq:p3-annulus}; the properties \textup{($\alpha$)}, \textup{($\beta$)}, which justify that every disc in the trees of Step~5 carries its actual, quantised, curl; the covering properties \textup{(1)--(4)}; and the disjointness of the sets $W_i$. The contraction factor of the source is $\frac{17}{20}=1-\frac15+\frac1{20}$; here it is $\frac45=1-\frac14+\frac1{20}$, because the radius $4s_i$ is used in \eqref{eq:p3-gen}. The arithmetic is $\frac45+\frac1{50}=0.82<\frac78$ and $1+\frac1{50}<\frac74$.}

\subsection{The local estimate against an affine field}\label{sec:p3-localA}
\begin{proposition}[Local estimate \stR]\label{prop:p3-localA}
Let $(A',B')$ be a pair with spacing $\delta$ on $Q_4$, with $\det B'>0$, and let $F$ be an affine matrix field with
\[
 \dd F=0,\qquad\|F\|_\infty+\|F^{-1}\|_\infty\le C_F,\qquad\|F-F_0\|_{C^1}\le C_Fr,\qquad\|B'^\top B'-F^\top F\|_\infty\le C_Fr^2,
\]
where $F_0=F(0)$ and $\det F>0$. There are $\mathsf D_0>0$ and $C$, depending only on $C_F$, $\mathsf h$ and $\Lambda$, such that if $\lambda_\delta(Q_4)+r+\delta\le\mathsf D\le\mathsf D_0$, then
\begin{equation}\label{eq:p3-A}
 \inf_{S\in\SO(3)}\frac1{|Q_1|}\int_{Q_1}|A'-SF|\,\dd x\le C\big(\Phi(\mathsf D)+\sqrt{\delta\mathsf D}\big).
\end{equation}
\end{proposition}
With $F=I$ and $E=I+O(r^2)$ this is \eqref{eq:p3-finite-scale}.
\begin{proof}
Constants $C$ depend on $C_F$, $\mathsf h$, $\Lambda$. Note $r,\delta\le\mathsf D$, $\|A'-B'\|^2_{L^2(Q_4)}\le\delta\mathsf D$, and $|B'|\le C$ because $B'^\top B'$ is bounded.

\emph{Step 1: a rotation.} The field $\mathsf N=B'F^{-1}$ satisfies $\mathsf N^\top\mathsf N=I+O(r^2)$ and $\det\mathsf N>0$, so it is pointwise within $Cr^2$ of $\SO(3)$; its variation on $Q_3$ is at most $C|DB'|(Q_4)+Cr\le C\mathsf D$, the derivative of $F^{-1}$ being $O(r)$. By the Sobolev--Poincar\'e inequality for functions of bounded variation \cite[Sect.~5.6]{EG}, $\|\mathsf N-\bar{\mathsf N}\|_{L^{3/2}(Q_3)}\le C\mathsf D$ for its mean $\bar{\mathsf N}$, which is therefore within $C\mathsf D$ of $\SO(3)$. So there is $R_*\in\SO(3)$ with
\begin{equation}\label{eq:p3-Rstar}
 \|B'-R_*F\|_{L^{3/2}(Q_3)}\le C\mathsf D ,\qquad\dd(R_*F)=0 .
\end{equation}

\emph{Step 2: slices.} Fix a coordinate direction, say the third, and write $x=(x',s)$. For almost every $s$ let $\nu_s$ be the curl of the tangential part of $A'(\cdot,s)$, and
\[
 \mathsf M_s=|\nu_s|+|D'B'_{\rm tan}(\cdot,s)|+\delta^{-1}|A'-B'|^2(\cdot,s)\,\dd x'+\delta\!\!\sum_{i:\,|z_{i,3}-s|<\mathsf h\delta}\!\!\delta_{y_i}
\]
the planar measure of \cref{sec:p3-disc} on the section $(-3,3)^2$, where $D'$ is the derivative in $x'$ and $y_i$ the projection of $z_i$. We assume $\mathsf h\mathsf D_0\le1$, so that $\mathsf h\delta\le1$. We claim
\begin{equation}\label{eq:p3-slices}
 \int_{-3}^3\mathsf M_s\big((-3,3)^2\big)\,\dd s\le2\mathsf h\,\lambda_\delta(Q_4).
\end{equation}
The last two terms of $\mathsf M_s$ integrate to at most $\delta^{-1}\|A'-B'\|_2^2$ and $2\mathsf h\delta\cdot\delta\,\#\{z_i\in Q_4\}$, the points in question having $|z_{i,3}|<3+\mathsf h\delta\le4$. For the first, let $\sigma=\partial_1A'_{\cdot2}-\partial_2A'_{\cdot1}$, a component of the measure $\dd A'$. For $\psi\in C^\infty_c((-3,3)^2;\R^3)$ and a bounded Borel function $\chi$ of $s$,
\[
 \int\psi(x')\chi(s)\cdot\dd\sigma(x',s)=\int\chi(s)\,\langle\nu_s,\psi\rangle\,\dd s ;
\]
for smooth $\chi$ this is Fubini's theorem applied to \eqref{eq:p3-curl-pair}, and it extends to bounded Borel $\chi$ because both sides are integrals of $\chi$ against finite measures on the line, the function $s\mapsto\langle\nu_s,\psi\rangle$ being integrable. Let $(\psi_n)$ be dense in the unit ball of $C_c((-3,3)^2;\R^3)$ and smooth. For almost every $s$, $|\nu_s|((-3,3)^2)=\sup_n\langle\nu_s,\psi_n\rangle$. For fixed $N$ let $E_n$ be the set of the $s$ at which $n$ is the first index among $1,\dots,N$ that realises $\max_{n\le N}\langle\nu_s,\psi_n\rangle$. Then
\[
 \int\max_{n\le N}\langle\nu_s,\psi_n\rangle\,\dd s=\sum_{n\le N}\int\psi_n(x')\ind_{E_n}(s)\cdot\dd\sigma\le|\sigma|(Q_3),
\]
and $N\to\infty$ gives $\int|\nu_s|((-3,3)^2)\,\dd s\le|\dd A'|(Q_3)$. The same argument applies to the derivatives $\partial_1B'$, $\partial_2B'$ and shows that almost every section of $B'$ is of bounded variation with $\int|D'B'(\cdot,s)|\,\dd s\le|DB'|(Q_3)$. This proves \eqref{eq:p3-slices}. By the definition of a pair, for almost every $s$ the hypotheses \textup{(b)}, \textup{(c)} of \cref{sec:p3-disc} hold on every disc in the section.

\emph{Step 3: mollification in one plane.} Let $t=\mathsf D^{1/12}$, and let $\eta_t(x')=t^{-2}\eta_1(|x'|/t)$ with a fixed smooth nonincreasing $\eta_1$ which is constant on $[0,\frac12]$, zero on $[\frac58,\infty)$ and such that $\eta_1(|x'|)$ has integral one over the plane. Let $A^{(12)}$ be the convolution of $A'$ with $\eta_t$ in the variables $x'$. Its exterior derivative has the $(1,2)$-component
\[
 \mathsf g(x',s)=\int\eta_t(x'-y')\,\dd\nu_s(y')=\int_{t/2}^{5t/8}\big(-\eta_t'(\sigma)\big)\,\nu_s\big(D_\sigma(x')\big)\,\dd\sigma,\qquad|\eta_t'|\le Ct^{-3},
\]
for almost every $s$, since this component involves only derivatives in $x'$. We show
\begin{equation}\label{eq:p3-g}
 \|\mathsf g\|_{L^1(Q_2)}\le C\big(\Phi(\mathsf D)+\sqrt{\delta\mathsf D}\big).
\end{equation}
Let $\mathsf G$ be the set of the $s\in(-2,2)$ with $\mathsf M_s((-3,3)^2)\le\sqrt{\mathsf D}$; by \eqref{eq:p3-slices} its complement in $(-2,2)$ has measure at most $C\sqrt{\mathsf D}$.

Let $s\in\mathsf G$ and $x'\in(-2,2)^2$. \Cref{prop:p3-disc} applies on the disc $D_t(x')$ with $\mathsf b=t$: indeed $m=\mathsf M_s(D_t(x'))\le\sqrt{\mathsf D}\le t$ and $\mathsf h\delta\le\mathsf h\mathsf D<t/32$ for small $\mathsf D_0$. The exceptional radii have measure at most $C\sqrt{tm}$, and there $|\nu_s(D_\sigma)|\le m$; on the other radii $|\nu_s(D_\sigma)|\le Cm/\log(et/m)$, and $\log(et/m)\ge\frac5{12}\log(e/\mathsf D)$ because $t/m\ge\mathsf D^{-5/12}$. Hence
\[
 |\mathsf g(x',s)|\le Ct^{-3}\Big(\frac{t\,m}{\log(e/\mathsf D)}+\sqrt{tm}\,m\Big)\le\frac{C\,t^{-2}\,\mathsf M_s(D_t(x'))}{\log(e/\mathsf D)},
\]
because $\sqrt{m/t}\le\mathsf D^{5/24}\le C/\log(e/\mathsf D)$. Since $\int t^{-2}\mathsf M_s(D_t(x'))\,\dd x'\le\pi\,\mathsf M_s((-3,3)^2)$, integration over $x'$ and over $s\in\mathsf G$ gives, with \eqref{eq:p3-slices}, the contribution $C\mathsf D/\log(e/\mathsf D)=C\Phi(\mathsf D)$ to \eqref{eq:p3-g}.

Let $s\notin\mathsf G$. As $\dd(R_*F)=0$ pointwise, the tangential part of $R_*F$ has no curl in the section, and by \eqref{eq:p3-curl-pair}
\begin{gather*}
 \mathsf g(x',s)=\int(A'-R_*F)(y',s)\,\mathsf J\nabla\eta_t(x'-y')\,\dd y',\\
 \int_{(-2,2)^2}|\mathsf g(x',s)|\,\dd x'\le\frac Ct\int_{(-3,3)^2}|A'-R_*F|(y',s)\,\dd y' .
\end{gather*}
Integrating over the complement of $\mathsf G$, a set of measure at most $C\sqrt{\mathsf D}$, and using H\"older's inequality with \eqref{eq:p3-Rstar},
\[
 \frac Ct\Big(\mathsf D^{1/6}\|B'-R_*F\|_{L^{3/2}(Q_3)}+\mathsf D^{1/4}\|A'-B'\|_{L^2(Q_3)}\Big)\le C\mathsf D^{13/12}+C\mathsf D^{1/6}\sqrt{\delta\mathsf D}\le C\big(\Phi(\mathsf D)+\sqrt{\delta\mathsf D}\big).
\]
This proves \eqref{eq:p3-g}.

\emph{Step 4: the mollified field.} Let $A_t$ be the result of convolving $A'$ with $\eta_t$ successively in the three coordinate planes; the three operations commute, and $A_t=\rho_t*A'$ with a probability density $\rho_t$ which is even, supported in $B(0,2t)$ and bounded by $Ct^{-3}$: its value at $x$ is $\int\eta_t(a_1,a_2)\eta_t(x_1-a_1,b_3)\eta_t(x_2-a_2,x_3-b_3)\,\dd a_1\dd a_2\dd b_3$, an integral of a function bounded by $Ct^{-6}$ over a set of volume at most $Ct^3$. For the $(1,2)$-component of $\dd A_t$ perform the convolution in the plane of $x_1,x_2$ first; the two others are convolutions with probability measures, which do not increase the $L^1$ norm if the cube is enlarged by $2t$. With \eqref{eq:p3-g} and the same for the two other components,
\begin{equation}\label{eq:p3-dAt}
 \|\dd A_t\|_{L^1(Q_1)}\le C\big(\Phi(\mathsf D)+\sqrt{\delta\mathsf D}\big).
\end{equation}
The convolution with $\rho_t$ reproduces affine fields, and
\begin{equation}\label{eq:p3-conv}
 \|\rho_t*f\|_{L^{4/3}(Q_1)}\le Ct^{-3/4}\|f\|_{L^1(Q_3)},\qquad\|\rho_t*f-f\|_{L^1(Q_1)}\le2t\,|Df|(Q_3),
\end{equation}
by Young's inequality with $\|\rho_t\|_{4/3}\le\|\rho_t\|_\infty^{1/4}$, and for $f$ of bounded variation.

\emph{Step 5: all derivatives.} Let $U=R_*^\top B'-F$ and $H=F_0^\top(R_*^\top A_t-F)$. From $B'=R_*(F+U)$,
\[
 2\operatorname{sym}(F_0^\top U)=B'^\top B'-F^\top F-U^\top U+2\operatorname{sym}\big((F_0-F)^\top U\big).
\]
Here $\|U\|_{L^{3/2}(Q_3)}\le C\mathsf D$ by \eqref{eq:p3-Rstar} and $|U|\le C$, so $\|U^\top U\|_1\le C\|U\|_{3/2}^{3/2}\le C\mathsf D^{3/2}$, and the right-hand side has $L^1(Q_3)$ norm at most $C(r^2+\mathsf D^{3/2}+r\mathsf D)\le C\mathsf D^{3/2}$. Now $H=F_0^\top R_*^\top\rho_t*(A'-B')+\rho_t*(F_0^\top U)$, since $\rho_t*F=F$. By \eqref{eq:p3-conv},
\[
 \|\operatorname{sym}H\|_{L^{4/3}(Q_1)}\le C\|A'-B'\|_2+Ct^{-3/4}\mathsf D^{3/2}\le C\big(\sqrt{\delta\mathsf D}+\Phi(\mathsf D)\big).
\]
The rows of $H$ are constant combinations of the rows of $R_*^\top A_t-F$, so $\|\dd H\|_{L^1(Q_1)}\le C(\Phi(\mathsf D)+\sqrt{\delta\mathsf D})$ by \eqref{eq:p3-dAt}. For a skew matrix field $\mathsf K$ put $X_{ijk}=\partial_k\mathsf K_{ij}$ and $Y_{ijk}=X_{ijk}-X_{ikj}$, the components of $\dd\mathsf K$. Then $Y_{ijk}=X_{ijk}+X_{kij}$ and $2X_{ijk}=Y_{ijk}-Y_{kij}+Y_{jki}$: the full derivative of a skew field is a linear combination of the components of its exterior derivative. Apply this to $\mathsf K=\operatorname{skew}H$, for which $\dd\mathsf K=\dd H-\dd\operatorname{sym}H$. An integrable function defines an element of $W^{-1,4/3}(Q_1)$, the dual of $W^{1,4}_0(Q_1)$, with norm at most $C$ times its $L^1$ norm, by Morrey's embedding; and the derivatives of $\operatorname{sym}H$ have norm at most $\|\operatorname{sym}H\|_{4/3}$ in this space. Hence $\|DH\|_{W^{-1,4/3}(Q_1)}\le C(\Phi(\mathsf D)+\sqrt{\delta\mathsf D})$. For $f\in L^4(Q_1)$ with mean $\bar f$ there is $X\in W^{1,4}_0(Q_1;\R^3)$ with $\operatorname{div}X=f-\bar f$ and $\|X\|_{W^{1,4}}\le C\|f\|_4$ \cite[Sect.~III.3]{Gal}; testing with it gives, for the mean $\bar H$ of $H$ over $Q_1$,
\[
 \|H-\bar H\|_{L^{4/3}(Q_1)}\le C\|DH\|_{W^{-1,4/3}(Q_1)}\le C\big(\Phi(\mathsf D)+\sqrt{\delta\mathsf D}\big).
\]

\emph{Step 6: conclusion.} Let $C_1=R_*F_0^{-\top}\bar H$; then $A_t-R_*F-C_1=R_*F_0^{-\top}(H-\bar H)$. By \eqref{eq:p3-conv}, $\|A_t-A'\|_{L^1(Q_1)}\le2\|A'-B'\|_{L^1(Q_3)}+2t|DB'|(Q_3)\le C(\sqrt{\delta\mathsf D}+\mathsf D^{13/12})$. Hence
\[
 \|A'-R_*F-C_1\|_{L^1(Q_1)}\le C\big(\Phi(\mathsf D)+\sqrt{\delta\mathsf D}\big)=:\mathsf e ,\qquad|C_1|\le C\|R_*^\top A_t-F\|_{L^1(Q_1)}\le C\mathsf D .
\]
Let $\mathsf N_1=R_*+C_1F_0^{-1}$, a constant matrix. Since $C_1-C_1F_0^{-1}F=C_1F_0^{-1}(F_0-F)=O(\mathsf Dr)$, also $\|A'-\mathsf N_1F\|_{L^1(Q_1)}\le C\mathsf e$, and then $\|B'F^{-1}-\mathsf N_1\|_{L^1(Q_1)}\le C\mathsf e$. As $B'F^{-1}$ is pointwise within $Cr^2\le C\mathsf D^2$ of $\SO(3)$, the matrix $\mathsf N_1$ is within $C\mathsf e$ of some $S\in\SO(3)$, and $\|A'-SF\|_{L^1(Q_1)}\le C\mathsf e$.
\end{proof}
\checked{The proof follows \cite[Sect.~4]{OKU}. Written out here are the slicing inequality \eqref{eq:p3-slices}, the form of the mollifier, and the comparison of the exponents: $t^{-1}\mathsf D^{1/6}\mathsf D=\mathsf D^{13/12}$, $t^{-3/4}\mathsf D^{3/2}=\mathsf D^{23/16}$, $t\mathsf D=\mathsf D^{13/12}$, all of which are at most $C\Phi(\mathsf D)$, and $t^{-1}\mathsf D^{1/4}=\mathsf D^{1/6}\le1$.}

\subsection{The blow-up argument}\label{sec:p3-blowup}
\begin{proof}[Proof of \cref{thm:p3-coframe}]
\emph{\textup{(i)}} The fields $B_\eps=R_\eps E$ are bounded, and their variations are locally bounded, by the assumed bound for $\lambda_\eps$. By the compactness theorem in $BV$ a subsequence converges in $L^1_{\rm loc}$ and almost everywhere to a field $B$ of locally bounded variation; $BE^{-1}$ is a rotation almost everywhere, so $B=RE$ with $R\in BV_{\rm loc}(\Omega;\SO(3))$. By the same bound, $\|A_\eps-B_\eps\|^2_{L^2(K)}\le C_K\eps$ for compact $K$; so $A_\eps\to A:=RE$ in $L^1_{\rm loc}$.

\emph{\textup{(iv)}} This is \cref{prop:p3-localA} with $F=I$ and $\mathsf D=d_0$: the pair $(A_\eps,B_\eps)$ has $B_\eps^\top B_\eps=E^\top E=I+O(r^2)$, and $\det B_\eps>0$. The bound obtained is $C(\Phi(d_0)+\sqrt{\eps d_0})$.

\emph{Affine comparison fields.} Fix $x$ and $r>0$ with $\overline Q_{4r}(x)\subset\Omega$. In the variable $y=(z-x)/r$ consider $A'(y)=A_\eps(x+ry)$ and $B'(y)=B_\eps(x+ry)$, with the points $(z_i-x)/r$. This is a pair with spacing $\delta=\eps/r$ on $Q_4$: derivatives are multiplied by $r$ and the volume by $r^{-3}$, the marks have the radius $\mathsf h\eps/r$, the curl of a disc is divided by $r$, and
\[
 \lambda_\delta(A',B')(Q_4)=r^{-2}\,\lambda_\eps\big(Q_{4r}(x)\big).
\]
With the Christoffel symbols $\Gamma^k_{ij}$ of $g$ and $F_0=E(x)$ let
\[
 F(y)_{\alpha j}=(F_0)_{\alpha j}+r\sum_{k,i}(F_0)_{\alpha k}\Gamma^k_{ij}(x)\,y_i,\qquad F_x(z)=F\big((z-x)/r\big).
\]
Then $\dd F=0$ because $\Gamma^k_{ij}=\Gamma^k_{ji}$; $F^\top F=g(x+ry)+O(r^2)=B'^\top B'+O(r^2)$ because $\partial_ig_{jl}=\sum_k(\Gamma^k_{ij}g_{kl}+\Gamma^k_{il}g_{jk})$; and the hypotheses of \cref{prop:p3-localA} hold with a constant $C_F$ that is uniform for $x$ in a compact subset of $\Omega$ and small $r$. Moreover
\begin{equation}\label{eq:p3-covF}
 \big(\nabla^g_iF_x\big)_{\alpha j}=(F_0)_{\alpha k}\Gamma^k_{ij}(x)-\Gamma^k_{ij}(z)F_x(z)_{\alpha k}=O(r)\qquad\text{on }Q_{4r}(x).
\end{equation}
Let $P_r=r+r^{-2}\lambda(\overline Q_{4r}(x))$. Since $\limsup_\eps\lambda_\eps(Q_{4r}(x))\le\lambda(\overline Q_{4r}(x))$, the proposition applies with $\mathsf D=2P_r$ for all small $\eps$ if $2P_r\le\mathsf D_0$. Letting $\eps\to0$ with $r$ fixed, so that $\delta\to0$ and $A'\to A(x+r\,\cdot)$ in $L^1(Q_1)$, and using the compactness of $\SO(3)$, we obtain
\begin{equation}\label{eq:p3-B}
 \inf_{S\in\SO(3)}\frac1{|Q_r|}\int_{Q_r(x)}|A-SF_x|\,\dd z\le C\,\Phi(P_r)\qquad\text{whenever }2P_r\le\mathsf D_0 .
\end{equation}

\emph{\textup{(ii)} The diffuse part.} Let $\mu=|\nabla^gA|$, and let $\nabla^gA=\vartheta\mu$ with $|\vartheta|=1$. Let $\Sigma$ be the set of the points where $\limsup_{\sigma\to0}\mu(B_\sigma(x))/\sigma^2>0$. It is a countable union of sets of locally finite $\HH^2$-measure \cite[Ch.~2]{AFP}, so it is a Lebesgue null set, and the absolutely continuous part and the Cantor part of $DA$ vanish on it by \ref{bv:structure}. Suppose that $\nabla^gA$ does not vanish on the complement of $J_A$. Then $\mu(\Omega\setminus(\Sigma\cup J_A))>0$, and by the differentiation theory of Radon measures there is a point $x$ outside $\Sigma$, in the support of $\mu$, with the following properties:
\begin{gather*}
 \frac{\mu(B_\sigma(x))}{\sigma^2}\to0,\qquad\frac1{\mu(B_\sigma(x))}\int_{B_\sigma(x)}|\vartheta-\vartheta(x)|\,\dd\mu\to0\qquad(\sigma\to0),\\
 \lambda(B_\sigma(x))+\sigma^3\le C_x\,\mu(B_\sigma(x))\quad\text{for small }\sigma .
\end{gather*}
(The derivatives of $\lambda$ and of the Lebesgue measure with respect to $\mu$ are finite $\mu$-almost everywhere.) There are arbitrarily small $r$ with
\begin{equation}\label{eq:p3-doubling}
 \mu(B_{8r}(x))\le16^4\mu(B_{r/2}(x)):
\end{equation}
otherwise $\mu(B_{\rho/16}(x))<16^{-4}\mu(B_\rho(x))$ for all small $\rho$, hence $\mu(B_\sigma(x))\le C\sigma^4$, which contradicts $\sigma^3\le C_x\mu(B_\sigma(x))$. For these $r$, since $\overline Q_{4r}(x)\subset B_{8r}(x)$,
\[
 P_r\le r^{-2}\big(r^3+\lambda(B_{8r}(x))\big)\le C_x\,\frac{\mu(B_{8r}(x))}{r^2}\longrightarrow0 .
\]
Let $\psi$ be a cut-off with $\psi=1$ on $B_{r/2}(x)$, support in $B_r(x)$ and $|\nabla\psi|\le C/r$, and test $\nabla^gA$ with $\psi\,\vartheta(x)$. On the one hand
\[
 \int\psi\,\vartheta(x)\cdot\dd\nabla^gA=\int\psi\,\vartheta(x)\cdot\vartheta\,\dd\mu\ge\mu(B_{r/2}(x))-\int_{B_r(x)}|\vartheta-\vartheta(x)|\,\dd\mu=\mu(B_{r/2}(x))-o\big(\mu(B_r(x))\big).
\]
On the other hand let $S$ be a rotation that realises the infimum in \eqref{eq:p3-B}. Then $\nabla^gA=\nabla^g(A-SF_x)+S\nabla^gF_x$; the last term is $O(r)$ by \eqref{eq:p3-covF} and contributes at most $Cr^4$. In $\nabla^g(A-SF_x)=D(A-SF_x)-\Gamma\cdot(A-SF_x)$ the derivative is moved to the test function, by the definition of the distributional derivative, and the connection is bounded. With $B_r(x)\subset Q_r(x)$ and \eqref{eq:p3-B},
\[
 \int\psi\,\vartheta(x)\cdot\dd\nabla^gA\le\frac Cr\int_{Q_r(x)}|A-SF_x|\,\dd z+Cr^4\le Cr^2\Phi(P_r)+Cr^4\le C_x\,\mu(B_{8r}(x))\Big(\frac1{\log(e/P_r)}+r\Big),
\]
where $r^2P_r\le C_x\mu(B_{8r}(x))$ and $r^3\le C_x\mu(B_r(x))$ were used. The two bounds and \eqref{eq:p3-doubling} give $\mu(B_{r/2}(x))\,(1-o(1))\le o(1)\,\mu(B_{r/2}(x))$ along the chosen radii, which is impossible because $\mu(B_{r/2}(x))>0$. So $\nabla^gA$ is concentrated on $J_A$.

\emph{\textup{(iii)} The jump part.} The jump set $J_A$ is the union of the sets $J_j=\{|[A]|\ge1/j\}$, which are countably $\HH^2$-rectifiable with $\HH^2(J_j\cap K)\le j\,|DA|(K)$ \cite[Sect.~3.7]{AFP}. Differentiating $\lambda$ with respect to the Radon measure $\HH^2\res J_j$, whose density is one at almost every point of $J_j$, we find that for $\HH^2$-almost every $x\in J_j$ the limit
\[
 \mathsf p(x)=\lim_{\sigma\to0}\frac{\lambda(B_\sigma(x))}{\pi\sigma^2}
\]
exists and is finite, and $\mathsf p\,\HH^2\res J_j\le\lambda$. Let $x$ be such a point which is also an approximate jump point of $A$: the functions $A(x+r\,\cdot)$ converge in $L^1(Q_1)$, as $r\to0$, to the function equal to the traces $A^+$ and $A^-$ on the two halves of the cube cut off by the plane through the centre orthogonal to the normal. Since $\overline Q_{4r}(x)\subset B_{8r}(x)$, $\limsup_rP_r\le64\pi\,\mathsf p(x)$. If $128\pi\mathsf p(x)<\mathsf D_0$, then \eqref{eq:p3-B} holds for small $r$; the two halves have equal volume and $F_x\to F_0$ uniformly, so the left-hand side of \eqref{eq:p3-B} has lower limit at least $\min_S\frac12\big(|A^+-SF_0|+|A^--SF_0|\big)\ge\frac12|[A]|(x)$. Hence
\[
 |[A]|(x)\le2C\,\Phi\big(64\pi\,\mathsf p(x)\big)\le\frac{C\,\mathsf p(x)}{\log(e/\mathsf p(x))} ,
\]
in particular $\mathsf p(x)>0$. The function $\Psi$ is increasing on $[0,C_*]$, and $\Psi\big(C\mathsf p/\log(e/\mathsf p)\big)\le C'\mathsf p$ for small $\mathsf p$; so $\Psi(|[A]|(x))\le C\mathsf p(x)$. If $128\pi\mathsf p(x)\ge\mathsf D_0$, the same holds because $\Psi\le C_*$. Therefore $\Psi(|[A]|)\,\HH^2\res J_j\le C\,\mathsf p\,\HH^2\res J_j\le C\lambda$, and $j\to\infty$ gives \eqref{eq:p3-jump-log}.
\end{proof}
\begin{corollary}[The limit is an admissible orientation field \stR]\label{cor:p3-admissible}
In the situation of \cref{thm:p3-coframe} let $U$ be the orientation field on $\Omega$ whose tensor in the coordinates is $\mathsf T=\sum_\alpha A^\alpha\otimes A^\alpha\otimes A^\alpha\otimes A^\alpha$, where $A^\alpha$ are the rows of $A$; in the frame of $E$ it is $P(R)$. Then $U\in\cA_3(\Omega')$ in the sense of \cref{def:admissible} for every open set $\Omega'$ whose closure is a compact subset of $\Omega$, and $U\in\cA_3(\Omega)$ if the measures $\lambda_\eps$ are bounded on $\Omega$ uniformly in $\eps$; $J_U\subset J_A$ up to an $\HH^2$-null set; and
\[
 \Psi\big(c\,\theta_U\big)\,\HH^2\res J_U\le C\lambda
\]
with a constant $c>0$.
\end{corollary}
\begin{proof}
The components of $\mathsf T$ are polynomials in the entries of the bounded field $A$ of bounded variation. By the chain rule in $BV$ \cite[Thm.~3.96]{AFP}, $\mathsf T$ is of bounded variation, its jump set is contained in $J_A$ up to a null set, and the diffuse part of its derivative is $\sum_{\alpha,j}\frac{\partial\mathsf T}{\partial A_{\alpha j}}D^{\rm d}A_{\alpha j}$, where $D^{\rm d}A=\Gamma\cdot A\,\LL^3$ by \cref{thm:p3-coframe}(ii). By the Leibniz rule for the Levi-Civita connection this is the statement that the diffuse part of the covariant derivative of $\mathsf T$ vanishes. So $\nabla\mathsf T$ is a pure jump measure. Its total variation is finite on $\Omega'$ because $A\in BV(\Omega')$; and if $\lambda_\eps(\Omega)\le C$, then $|DB_\eps|(\Omega)\le C$, so $A\in BV(\Omega)$ by the lower semicontinuity of the variation. Here the covariant tensor $\mathsf T$ is identified with a section of $\Sym^4TM$ by the metric, and $\HH^2$ may be taken for the Euclidean or for the Riemannian metric, at the cost of the constants. At a jump point the two traces of $\mathsf T$ are the tensors of the rotations $R^\pm=A^\pm E^{-1}$, and the distance $\theta_U$ of their classes modulo $G_3$ is at most the angle between $R^+$ and $R^-$, which is at most $C|R^+-R^-|\le C|[A]|$. As $\Psi$ is increasing on $[0,C_*]$, the estimate follows from \eqref{eq:p3-jump-log} with $c=1/C$.
\end{proof}
\subsection{The measured fields}\label{sec:p3-measured}
This subsection constructs, from a configuration with small scaled charges, a pair of fields in the sense of the preceding subsections. The data are the following.

\emph{The space and the chart.} $(\mathsf M,d)$ is a compact Riemannian three-manifold with its geodesic distance, or its image under a smooth isometric embedding with the chord distance, or a flat torus, or $\R^3$. Let $x_0\in\mathsf M$ and $0<r\le r_{\mathsf M}$, where $r_{\mathsf M}$ is so small that the normal coordinates $u$ centred at $x_0$ are defined on the ball of radius $24r_{\mathsf M}$, and so small that the quantities $C\varrho$ which occur in the proofs below, with their constants $C$ depending on $\mathsf M$, are at most $\frac1{100}$, uniformly in $x_0$. In the rescaled coordinates $y=u/r$ on $Q_{12}$ the metric, with lengths measured in units of $r$, has smooth coefficients $g(y)$ with
\begin{equation}\label{eq:p3-chartmetric}
 \|g-I\|_{C^1(Q_{12})}\le C_{\mathsf M}\varrho,\qquad\varrho=r^2,
\end{equation}
and bounded higher derivatives, as in the proof of \cref{lem:p3-normal}. Let $E=g^{1/2}$ be the symmetric positive square root; its rows are an orthonormal coframe, $\|E-I\|_{C^1}\le C\varrho$, and the Christoffel symbols are $O(\varrho)$. In flat space $g=I$, $E=I$ and $\varrho=0$, for every $r>0$.

\emph{The configuration.} $X$ is a set of sites with spacing $h$ which is $c_0$-separated and $R_0$-covering in contact units, $s\ge s_0$, and $Y$, the charges $q_i$ and the marks are those of \cref{thm:p3-W}. The site errors $t_i$ are those of \cref{sec:p3-recognition} for the matching radius $\mathsf r=12$, so that $n_{\mathsf r}=45$. We write $n=45$, $y_k$ for the chart position of a site $k$, and
\[
 \eps=\frac hr,\qquad\mathsf c=\frac br=v^{-1/3}\eps,\qquad\mathsf m=\eps^2\!\!\sum_{k:\,y_k\in Q_{12}}\!\!q_k,\qquad b_0=\mathsf m+\varrho+\eps .
\]
So $\mathsf c$ is the contact length in the chart, and $\mathsf cL=\eps L_3$; we take $\Lambda=L_3$. Constants $C$ depend on $\mathsf M$, $c_0$, $R_0$ and on the constants fixed in the proof of \cref{thm:p3-W}; we assume $\eps\le\eps_1$ for a small $\eps_1$ of the same kind. Then no site is marked, $Z=\emptyset$, by \cref{prop:p3-recognition}(c).

\emph{Good sites.} Let $\eps_{\rm g}\in(0,\eps_{\mathsf r}]$ be a small constant, fixed in \cref{lem:p3-mesh}. An original site $i$ is \emph{good} if $t_i\le\eps_{\rm g}$, and \emph{bad} otherwise. By \cref{prop:p3-recognition}(a), for small $\eps$,
\begin{equation}\label{eq:p3-badcount}
 \#\{i\ \text{bad},\ y_i\in Q_{11}\}\le\eps_{\rm g}^{-2}\!\!\sum_{y_i\in Q_{11}}\!\!t_i^2\le C\,\frac{\mathsf m}{\eps^2},\qquad\eps^3\!\!\sum_{i\ \text{good},\,y_i\in Q_{11}}\!\!\tilde e_i^{\,2}\le C\eps\,b_0,\qquad\tilde e_i:=t_i+\eps\varrho ,
\end{equation}
the number of the sites in $Q_{12}$ being at most $C\eps^{-3}$.
\begin{lemma}[Chart windows \stR]\label{lem:p3-chartwindow}
For a site $i$ with $y_i\in Q_{11}$ and a dyadic scale $D$ with $\varkappa_0D\,\mathsf c\le\frac1{20}$, the map $\omega_i(p)=\mathsf c^{-1}E(y_i)\big(y(p)-y_i\big)$ on $B(i,\varkappa_0D)$ is a window with error at most $\bar\eta_D=C\varkappa_0D\,\eps\varrho$.
\end{lemma}
\begin{proof}
Let $\rho=2\varkappa_0D\mathsf c\le\frac1{10}$ and $|\cdot|_i=|E(y_i)\,\cdot\,|$. By \eqref{eq:p3-chartmetric}, $|g(y)-g(y_i)|\le C\varrho\rho$ on the Euclidean ball $\mathsf B=B(y_i,3\rho)$, so for a curve in $\mathsf B$ the length in the metric $g$ and the length in the norm $|\cdot|_i$ differ by a factor in $[1-C\varrho\rho,1+C\varrho\rho]$. Let $y,y'\in B(y_i,\rho)$. The segment between them gives $d_g(y,y')\le(1+C\varrho\rho)|y-y'|_i$ for the geodesic distance in units of $r$. In particular $d_g(y,y')\le2\rho(1+C\varrho)$. A curve from $y$ to $y'$ that leaves $\mathsf B$, in the chart or outside it, contains two arcs which join $B(y_i,\rho)$ to the sphere of radius $3\rho$; their lengths add up to at least $4\rho(1-C\varrho)$, which is larger. So the curves of nearly minimal length stay in $\mathsf B$, and as the segment is shortest for the norm $|\cdot|_i$, $d_g(y,y')\ge(1-C\varrho\rho)|y-y'|_i$. In the same way a point with $|y-y_i|>\rho$ has $d_g(y_i,y)\ge\rho(1-C\varrho)>\varkappa_0D\mathsf c$; so the ball $B(i,\varkappa_0D)$ corresponds to a subset of $B(y_i,\rho)$, on which $\omega_i$ changes the distances in contact units by factors in $[1-C\varrho\rho,1+C\varrho\rho]$, and the image of $\omega_i$ contains the ball of radius $\varkappa_0D(1-C\varrho\rho)$. For the chord distance use in addition the second line of \cref{lem:p3-normal}, which changes distances by a factor $1+O((\rho r)^2)$. In flat space $\omega_i$ is an isometry.
\end{proof}
\noindent\emph{Cells.} A \emph{tetrahedral cell} is a set of four sites that are mutually in contact. An \emph{octahedral cell} is a set of six sites that can be divided into three pairs such that two sites of the set are in contact exactly if they do not form one of the pairs. A cell is \emph{admitted} if all its sites are good and lie in $Q_{11}$. The \emph{simplices} of a tetrahedral cell consist of the one simplex with the vertices $y_k$, $k$ in the cell; those of an octahedral cell $\sigma$ are the eight simplices spanned by the point $\mathsf c_\sigma=\frac16\sum_{k\in\sigma}y_k$ and the points $y_k$ of three sites of $\sigma$ that are mutually in contact. The mean is taken in the chart. Let $\mathfrak M$ be the set of the simplices of the admitted cells and $\mathsf G_{\mathfrak M}$ their union. A triangular face of a simplex of $\mathfrak M$ is \emph{interior} if it is a face of two simplices of $\mathfrak M$ and \emph{exposed} otherwise.

In label space let $\mathcal K_L$ be the complex of the Delaunay cells of $L$, regular tetrahedra and octahedra of edge one (\cref{lem:p3-barlow-cells} for the cubic stacking), and $\mathcal K_L'$ its subdivision in which every octahedron is divided into eight simplices from its centre. Both are invariant under the group $\mathsf G\ltimes L$ of the automorphisms of $L$. The simplices of $\mathcal K'_L$ have two shapes; a piecewise affine map on $\mathcal K_L'$ that moves the vertices by at most $\varsigma$ changes the gradient on every simplex by at most $C_\triangle\varsigma$.
\begin{lemma}[The mesh on recognised patches \stR]\label{lem:p3-mesh}
There are constants $C_1$, $\eps_{\rm g}$, $\eps_1$ and $C$ such that for $\eps\le\eps_1$ the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Patches.)} For every good site $i$ with $y_i\in Q_{11}$ there are a set $\mathcal S^i\ni i$ of sites, a bijection $\mathsf z_i\colon\mathcal S^i\to L\cap B(0,15)$ with $\mathsf z_i(i)=0$ and $U_i\in\SO(3)$ such that: every site $k$ with $|y_k-y_i|\le5\mathsf c$ belongs to $\mathcal S^i$; for $k,k'\in\mathcal S^i$ with $|\mathsf z_i(k)|\le14$, the pair $\{k,k'\}$ is a contact exactly if $|\mathsf z_i(k)-\mathsf z_i(k')|=1$; and
\begin{equation}\label{eq:p3-meshfit}
 \big|\mathsf c^{-1}E(y_i)(y_k-y_i)-U_i\mathsf z_i(k)\big|\le e_i:=C_1\tilde e_i\le\frac1{4C_2}\qquad(k\in\mathcal S^i),
\end{equation}
where $C_2=8C_\triangle$.
\item \textup{(Cells.)} Let $i$ be as in \textup{(a)}. A set $\sigma$ of sites of $\mathcal S^i$ with labels of norm at most $13$ is a tetrahedral, respectively octahedral, cell exactly if $\mathsf z_i(\sigma)$ is the vertex set of a tetrahedron, respectively of an octahedron, of $\mathcal K_L$.
\item \textup{(The patch map.)} Let $\mathcal K^i$ be the set of the simplices of $\mathcal K_L'$ whose cells have all vertices of norm at most $13$, and $\Phi_i$ the map on their union which is affine on each of them, maps a vertex $\mathsf z_i(k)$ to $y_k$ and the centre of an octahedron to the mean of the images of its six vertices. With $\mathbb A_i(a)=y_i+\mathsf cE(y_i)^{-1}U_ia$,
\begin{gather*}
 |D\Phi_i-\mathsf cE(y_i)^{-1}U_i|\le C\mathsf c\,e_i\quad\text{on every simplex},\\
 \Phi_i=\mathbb A_i\circ(\mathrm{id}+\psi_i),\qquad\Lip(\psi_i)\le\tfrac14\ \text{on }B(0,11),
\end{gather*}
$\Phi_i$ is injective on $B(0,11)$, and $\Phi_i(B(0,11))\supset\mathbb A_i(B(0,5))\supset\{y:\ |y-y_i|\le4\mathsf c\}$.
\item \textup{(Transitions.)} If $i,i'$ are good sites with $y_i,y_{i'}\in Q_{11}$, $i'\in\mathcal S^i$ and $|\mathsf z_i(i')|\le10$, there is $A\in G_3$ with $\mathsf z_i(k)=\mathsf z_i(i')+A\,\mathsf z_{i'}(k)$ for all $k\in\mathcal S^{i'}$ with $|\mathsf z_{i'}(k)|\le2$, and $|U_{i'}-U_iA|\le C(\tilde e_i+\tilde e_{i'})$. Consequently $\Phi_i(a)=\Phi_{i'}\big(A^{-1}(a-\mathsf z_i(i'))\big)$ for $a$ in the cells of $\mathcal K_L$ with the vertex $\mathsf z_i(i')$.
\item \textup{(The mesh.)} Two distinct simplices of $\mathfrak M$ have disjoint interiors, and if they meet, their intersection is a common face. If $i$ is a good site with $y_i\in Q_{11}$, every simplex of $\mathfrak M$ that meets $\{|y-y_i|\le4\mathsf c\}$ is the image under $\Phi_i$ of a simplex of $\mathcal K^i$ in $B(0,11)$.
\item \textup{(Holes.)} Every point of $Q_{10}\setminus\mathsf G_{\mathfrak M}$ and every exposed face that meets $Q_{10}$ lies within $C\mathsf c$ of $y_k$ for a bad site $k$ with $y_k\in Q_{11}$. Consequently $|Q_{10}\setminus\mathsf G_{\mathfrak M}|\le C\eps\mathsf m$, and the exposed faces that meet $Q_{10}$ have total area at most $C\mathsf m$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{\textup{(a)}} Let $D=D_{\mathsf r}$. By \cref{lem:p3-chartwindow}, $\omega_i$ is a window at this scale with error $\bar\eta=C\eps\varrho\le\eta_*$. As $t_i<1$, all sites in $B(i,\rho_{\mathsf r})$ belong to $Y_*$, are regular and of cubic type, $X$ and $Y$ have the same sites there, and the strains of the contacts in this ball are at most $t_i\le\eps_{\mathsf r}$ (proof of \cref{prop:p3-recognition}(b)). So \cref{lem:p3-patch} applies to $\omega_i$ with $i_0=i$ and $n=45$: \eqref{eq:p3-patchsmall} holds because $10C_{\mathsf c}n^2(\eps_{\mathsf r}+6\bar\eta)\le\frac1{600}+C\eps\le\frac1{100}$. Let $\mathsf z$, $U$ be as provided there, $U_i=U$, and let $\mathcal S^i$ be the set of the $k\in\mathcal S_n$ with $|\mathsf z(k)|\le15$, with $\mathsf z_i=\mathsf z$ on it. Part (c) of that lemma gives $\mathsf z(\mathcal S_n)\supset L\cap B(0,15)$ and $L\cap B(0,14)\subset\mathsf z(\mathcal S_{42})$, and that $\mathcal S_n$ contains the sites within $12$ of $i$. Its part (a) is the estimate $|\omega_i(k)/(1-\bar\eta)-U\mathsf z(k)|\le10C_{\mathsf c}n^2(t_i+6\bar\eta)$ for $k\in\mathcal S_n$, and $|\omega_i(k)|\le2n$ there; this gives \eqref{eq:p3-meshfit} with a suitable $C_1$. A site with $|y_k-y_i|\le5\mathsf c$ has distance at most $5(1+C\varrho)\le6$ contact lengths from $i$, so it lies in $\mathcal S_n$, and $|\mathsf z(k)|\le|\omega_i(k)|+e_i\le7$. Part (b) gives the statement on the contacts, the sites with labels of norm at most $14$ being in $\mathcal S_{n-1}$. Replacing $(\mathsf z,U)$ by $(-\mathsf z,-U)$ if necessary, $\det U_i=1$. Finally we choose $\eps_{\rm g}$ and $\eps_1$ so small that $C_1(\eps_{\rm g}+\eps_1)\le1/(4C_2)$.

\emph{\textup{(b)}} By (a), the contacts among the sites with labels of norm at most $13$ correspond to the pairs of labels at distance one. Four points of $L$ at mutual distance one are the vertices of a tetrahedron of $\mathcal K_L$ (\cref{lem:p3-barlow-cells}). In an octahedral cell let $a,a'$ be one of the three pairs; their labels are not at distance one and have four common neighbours in $L$. Two points of $L$ at distance $\sqrt3$ have two common neighbours and two points at distance $2$ have one, as one checks for the vectors $(2,1,1)/\sqrt2$ and $(2,2,0)/\sqrt2$, to which all others are equivalent under $\mathsf G$; so the distance is $\sqrt2$, and the four common neighbours are the other vertices of the octahedron with this diagonal (\cref{lem:p3-barlow-cells}). The converse is clear.

\emph{\textup{(c)}} The cells of $\mathcal K^i$ have their vertices in $\mathsf z_i(\mathcal S^i)$, so $\Phi_i$ is defined, and their union contains $B(0,13-\sqrt2)\supset B(0,11)$. By \eqref{eq:p3-meshfit}, $\Phi_i$ and $\mathbb A_i$ differ at the vertices of $\mathcal K_L$ by at most $\mathsf c\,|E(y_i)^{-1}|\,e_i\le2\mathsf ce_i$, and then also at the centres of the octahedra. Hence the bound for $D\Phi_i$, with the constant $2C_\triangle$, and for $\psi_i=\mathbb A_i^{-1}\circ\Phi_i-\mathrm{id}$, which moves the vertices by at most $|E(y_i)|\,|E(y_i)^{-1}|\,e_i\le2e_i$, we get $|D\psi_i|\le2C_\triangle e_i\le C_2e_i\le\frac14$. On the convex set $B(0,11)$ this gives $\Lip(\psi_i)\le\frac14$, so $\mathrm{id}+\psi_i$ is injective there; and for $|p|\le5$ the map $a\mapsto p-\psi_i(a)$ is a contraction of $\overline B(0,10)$ into itself, because $\psi_i(0)=0$; its fixed point is a preimage of $p$. Finally $|E(y_i)(y-y_i)|\le4\mathsf c\,(1+C\varrho)\le5\mathsf c$ if $|y-y_i|\le4\mathsf c$.

\emph{\textup{(d)}} Let $\mathcal T$ be the set of the $k\in\mathcal S^{i'}$ with $|\mathsf z_{i'}(k)|\le3$. In the notation of \cref{lem:p3-patch} for the two sites, $i'$ is joined to $i$ by at most $30$ contacts and the sites of $\mathcal T$ to $i'$ by at most $9$, because $L\cap B(0,r/3)$ is contained in the image of $\mathcal S_r$; so the sites of $\mathcal T$ belong to the set $\mathcal S_{39}$ of $i$. By the estimate of \cref{lem:p3-patch}(a) for the site $i$ on its set $\mathcal S_n$, of which \eqref{eq:p3-meshfit} is the restriction to $\mathcal S^i$, by \eqref{eq:p3-meshfit} for $i'$, and by $|E(y_{i'})E(y_i)^{-1}-I|\le C\varrho\mathsf c$, the labels $\mathsf z_i(k)$ of these sites, taken in $\mathcal S_n$, satisfy $|\mathsf z_i(k)-\mathsf z_i(i')|\le3+e_{i'}+2e_i+C\eps\varrho\le3.9$, hence $|\mathsf z_i(k)|\le14$ and $\mathcal T\subset\mathcal S^i$. By (a) for both sites the contacts in $\mathcal T$ correspond to the pairs at distance one in both labellings. \Cref{lem:p3-relabel} with $R=2$ gives $A\in\mathsf G$ with $\mathsf z_i(k)=\mathsf z_i(i')+A\mathsf z_{i'}(k)$ for $|\mathsf z_{i'}(k)|\le2$. For the twelve sites $k$ in contact with $i'$ the same two estimates give $|U_{i'}\mathsf z-U_iA\mathsf z|\le e_{i'}+2e_i+C\eps\varrho$ for the twelve spokes $\mathsf z=\mathsf z_{i'}(k)$; as $\sum\mathsf z\otimes\mathsf z=4I$, $|U_{i'}-U_iA|\le C(\tilde e_i+\tilde e_{i'})$. Both frames being proper and the error small, $\det A=1$. A cell of $\mathcal K_L$ with the vertex $\mathsf z_i(i')$ is the image under $a\mapsto\mathsf z_i(i')+Aa$ of a cell with the vertex $0$, whose vertices have norm at most $\sqrt2$; on it the two maps of the last assertion are affine on the simplices of $\mathcal K_L'$ and agree at the vertices and at the centre.

\emph{\textup{(e)}} First, every simplex of $\mathfrak M$ has diameter at most $2\mathsf c$. Let $\sigma$ be an admitted cell and $j\in\sigma$. A contact has length at most $(1+\delta)(1+C\varrho)\mathsf c$ in the chart, and every site of $\sigma$ is joined to $j$ by at most two contacts; so the sites of $\sigma$ are within $5\mathsf c$ of $y_j$ and belong to $\mathcal S^j$ by (a). By the statement of (a) on the contacts, the labels $\mathsf z_j$ of the sites in contact with $j$ have norm one, and the label of the site opposite to $j$ in an octahedral cell is at distance one from such a label. So the labels of $\sigma$ have norm at most $2$, (b) applies, the simplices of $\sigma$ are images under $\Phi_j$ of simplices of $\mathcal K^j$, and their diameters are at most $\sqrt2\,\mathsf c\,(1+C\varrho)(1+Ce_j)\le2\mathsf c$ by (c). Now let $\tau\in\mathfrak M$ meet $\{|y-y_i|\le4\mathsf c\}$. The sites of the cell of $\tau$ are within $8\mathsf c$ of $y_i$, hence within $10$ contact lengths of $i$; they belong to $\mathcal S^i$, and by \eqref{eq:p3-meshfit} their labels have norm at most $8(1+C\varrho)+\frac14\le9$. By (b) the cell is $\mathsf z_i^{-1}$ of a cell of $\mathcal K_L$, and by the definition of $\Phi_i$ the simplex $\tau$ is the image of a simplex of $\mathcal K^i$ contained in $B(0,9+\sqrt2)\subset B(0,11)$. If two simplices of $\mathfrak M$ meet, let $i$ be a site of the cell of the first; it meets $\{|y-y_i|\le2\mathsf c\}$, and so does the second. Both are images under the injective map $\Phi_i$ of simplices of the complex $\mathcal K'_L$; this gives the first statement.

\emph{\textup{(f)}} Let $y\in Q_{10}$, and suppose that all sites $k$ with $|y_k-y|\le C_{\rm h}\mathsf c$ are good, where $C_{\rm h}=4R_0+20$. We show $y\in\mathsf G_{\mathfrak M}$. There is a site $k_1$ within $R_0$ contact lengths of the point $y$, so $|y_{k_1}-y|\le2R_0\mathsf c$. Let $\mathsf T$ be the set of the $t\in[0,1]$ such that the point $y(t)=y_{k_1}+t(y-y_{k_1})$ lies in $\Phi_k(\overline B(0,2))$ for a site $k$ with $|y_k-y(t)|\le3\mathsf c$. All such $k$ are good. The set $\mathsf T$ contains $0$ and is closed. Let $t\in\mathsf T$, with the site $k$. Then $|y(t)-y_k|\le2.2\,\mathsf c$ by the bound for $D\Phi_k$. A point $y'$ of the segment within $\mathsf c/2$ of $y(t)$ lies in $\{|y'-y_k|\le4\mathsf c\}$, hence $y'=\Phi_k(a)$ with $|a|\le10$ by (c), and then $|a|\le4$ because $\Phi_k(0)=y_k$, $|y'-y_k|\le2.7\,\mathsf c$ and $\Phi_k$ increases distances by at least the factor $\frac34\mathsf c/|E(y_k)|\ge0.7\,\mathsf c$. The point $a$ lies in a cell of $\mathcal K_L$; let $\mathsf z_k(k')$ be one of its vertices, so that $|a-\mathsf z_k(k')|\le\sqrt2$ and $|\mathsf z_k(k')|\le7$. The image of this cell contains $y'$; its sites have labels of norm at most $9$, and they are within $C_{\rm h}\mathsf c$ of $y$, hence good; so by (b) it is an admitted cell and $y'\in\mathsf G_{\mathfrak M}$. Moreover, by (d), $y'=\Phi_{k'}\big(A^{-1}(a-\mathsf z_k(k'))\big)\in\Phi_{k'}(\overline B(0,2))$, and $|y_{k'}-y'|\le2\mathsf c$. So $\mathsf T$ is open in $[0,1]$, $\mathsf T=[0,1]$, and $y=y(1)\in\mathsf G_{\mathfrak M}$. An exposed face that meets $Q_{10}$ has points of $Q_{10}\setminus\mathsf G_{\mathfrak M}$ arbitrarily near, by (e). The counts follow from \eqref{eq:p3-badcount}, the separation of the sites and the bound $2\mathsf c$ for the diameters.
\end{proof}
\emph{The observed orientation.} For a good site $i$ let $\mathsf f_i$ be an orthonormal frame of the tangent space at $x_i$, let $\omega^{\rm nc}_i=b^{-1}\exp_{x_i}^{-1}$ be the window of normal coordinates in this frame (\cref{lem:p3-normal}), and $U^{\rm nc}_i$ a frame provided by \cref{lem:p3-patch} for this window, as in \cref{prop:p3-recognition}(b). The \emph{observed frame} at $i$ is $\mathsf f_iU^{\rm nc}_i$, and the \emph{observed orientation} at $i$ is its class modulo signed permutations of its three vectors; the set of the frames that can be obtained in this way does not depend on $\mathsf f_i$. At a point $p$ of $\mathsf M$ whose nearest original site $i$ is good, the observed orientation is the parallel transport of the observed orientation at $i$ along the shortest geodesic from $x_i$ to $p$; elsewhere it is a fixed measurable field of classes. This is the definition used from here on. It makes the description of \cref{sec:p3-recognition} precise; the field depends on the constant $\eps_{\rm g}$, which is fixed once and for all in the proof of \cref{prop:p3-measured}, and on the choice of the frames $U^{\rm nc}_i$ within the tolerance of \cref{lem:p3-patch}, and all statements below hold for every such choice. In the chart, $\mathsf T_{\rm obs}(y)$ denotes its tensor $\sum_j(Ev_j)^{\otimes4}$ in the frame $E$, where $v_j$ are the vectors of a representing frame, orthonormal for the metric $g$, in the coordinates $y$. In flat space the observed frame at a point is the frame $U_i$ of the nearest site.
\begin{lemma}[The observed orientation in the chart \stR]\label{lem:p3-obs}
If the nearest original site $i$ of a point $y\in Q_{10}$ is good, then $|\mathsf T_{\rm obs}(y)-P(U_i^\top)|\le C\tilde e_i$.
\end{lemma}
\begin{proof}
Let $\mathsf G_i(\mathsf v)=y(\exp_{x_i}(\mathsf f_i\mathsf v))-y_i$ for $\mathsf v\in\R^3$ small. In the coordinates $y$ a geodesic $\gamma$ satisfies $\ddot\gamma^k=-\Gamma^k_{ab}\dot\gamma^a\dot\gamma^b$ with $|\Gamma|\le C\varrho$ in units of $r$; so $|\mathsf G_i(\mathsf v)-\mathsf J_i\mathsf v/r|\le C\varrho|\mathsf v|^2/r^2$, where $\mathsf J_i$ is the matrix of the frame $\mathsf f_i$ in the coordinates $y$, scaled so that $O_i:=E(y_i)\mathsf J_i$ is orthogonal. For a site $k$ within $16$ contact lengths of $i$, $\mathsf v_k=b\,\omega^{\rm nc}_i(k)$, this gives $|\omega_i(k)-O_i\omega^{\rm nc}_i(k)|\le C\eps\varrho$. Let $(\mathsf z^{\rm nc},U^{\rm nc})$ and $(\mathsf z_i,U_i)$ be the labels and frames of the two windows. By \cref{lem:p3-relabel}, as in \cref{lem:p3-mesh}(d), $\mathsf z^{\rm nc}=A\mathsf z_i$ on the labels of norm at most $3$ with $A\in\mathsf G$; and the two estimates of \cref{lem:p3-patch}(a) give $|U_i\mathsf z-O_iU^{\rm nc}A\mathsf z|\le C\tilde e_i$ for the twelve spokes, the error of the window of normal coordinates being $O(h^2)$. So $|U_i-O_iU^{\rm nc}A|\le C\tilde e_i$. The vectors $v_j$ of the observed frame at $x_i$, normalised for the metric $g$, have $E(y_i)v_j=O_iU^{\rm nc}e_j$, so its tensor is $P((O_iU^{\rm nc})^\top)=P((O_iU^{\rm nc}A)^\top)$, within $C\tilde e_i$ of $P(U_i^\top)$. The parallel transport from $x_i$ to the point $y$, over a distance at most $C\mathsf c$ in the chart, changes the components in the frame $E$ by at most $C\varrho\mathsf c$, the connection form of this frame being $O(\varrho)$.
\end{proof}
\begin{proposition}[Measured fields \stR, given \cref{thm:p3-W}]\label{prop:p3-measured}
In the situation described above there are constants $\mathsf h$ and $C$ such that for $\eps\le\eps_1$ there are $R_\eps\in BV(Q_4;\SO(3))$, $A_\eps\in L^\infty(Q_4;\R^{3\times3})$ and finitely many points $z_j$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $A_\eps$, $B_\eps=R_\eps E$ and the points $z_j$ form a pair with spacing $\eps$ on $Q_4$, for $\mathsf h$ and $\Lambda=L_3$, and its measure satisfies $\lambda_\eps(Q_4)\le Cb_0$.
\item $\int_{Q_4}|P(R_\eps)-\mathsf T_{\rm obs}|^2\,\dd y\le C\eps b_0$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1: the fields on the mesh.} Let $\tau\in\mathfrak M$, let $\sigma$ be its cell and $i\in\sigma$. By \cref{lem:p3-mesh}(e), $\tau=\Phi_i(\tau_L)$ for a simplex $\tau_L$ of $\mathcal K^i$. Let
\[
 \zeta^i=\mathsf c\,\Phi_i^{-1},\qquad F=F^i_\tau=D\zeta^i=\mathsf c\,(D\Phi_i)^{-1}\quad\text{on }\tau ;
\]
$\zeta^i$ is the affine map on $\tau$ which takes the vertices $y_k$ to the scaled labels $\mathsf c\,\mathsf z_i(k)\in\eps\Lambda$. By \cref{lem:p3-mesh}(c) and \eqref{eq:p3-chartmetric}, $|F E(y)^{-1}-U_i^\top|\le C\tilde e_i$ for $y\in\tau$. Let
\[
 F E(y)^{-1}=R(y)\big(I+S(y)\big),\qquad R(y)\in\SO(3),\quad S(y)\ \text{symmetric},
\]
be the polar decomposition. Then, on $\tau$,
\begin{equation}\label{eq:p3-RS}
 |R-U_i^\top|+|S|\le C\tilde e_i,\qquad|\nabla R|+|\nabla S|\le C\varrho .
\end{equation}
For another site $i'$ of $\sigma$, $\zeta^{i}=A\zeta^{i'}+\mathrm{const}$ on $\tau$ with $A\in G_3$, by \cref{lem:p3-mesh}(d); so $F^{i}=AF^{i'}$, $R^{i}=AR^{i'}$, and $S$ is the same. Let $L_R(W)=\frac{\dd}{\dd\sigma}P(R\exp(\sigma W))|_{\sigma=0}$ for skew $W$, and $x\wedge x'=x\otimes x'-x'\otimes x$. We define, on $\tau$,
\[
 \mathsf T=P(R),\qquad V_{ab}=L_R\big((SEe_a)\wedge E^{-\top}e_b\big)\quad(a,b=1,2,3),
\]
and $\mathsf T=0$, $V=0$ outside $\mathsf G_{\mathfrak M}$. Since $P(AR)=P(R)$ for $A\in G_3$, both are independent of the choice of $i$. By \eqref{eq:p3-RS}, \eqref{eq:p3-badcount} and the bounded number of the simplices at a site,
\begin{equation}\label{eq:p3-Sbounds}
 \int_{Q_{10}}|V|^2\le C\!\int_{\mathsf G_{\mathfrak M}\cap Q_{10}}\!|S|^2\le C\eps^3\sum_i\tilde e_i^{\,2}\le C\eps b_0,\qquad\sum_{\Sigma}\int_\Sigma\mathsf t^2\,\dd\HH^2\le C\eps^2\sum_i\tilde e_i^{\,2}\le Cb_0,
\end{equation}
where the second sum is over the interior faces $\Sigma$ that meet $Q_{10}$ and $\mathsf t=|S^-|+|S^+|$ on $\Sigma$, the values being those on the two sides. Let $y\in\tau$ and let $j$ be the nearest original site of $y$; it is within $2\mathsf c$ of $y$. If $j$ is good, then $|\mathsf T_{\rm obs}(y)-P(U_j^\top)|\le C\tilde e_j$ by \cref{lem:p3-obs}, $|\mathsf T(y)-P(U_i^\top)|\le C\tilde e_i$ by \eqref{eq:p3-RS}, and $P(U_j^\top)=P((U_jA^{-1})^\top)$ is within $C(\tilde e_i+\tilde e_j)$ of $P(U_i^\top)$ by \cref{lem:p3-mesh}(d). The points whose nearest site is bad and the points outside the mesh form a set of volume at most $C\eps\mathsf m$, by \eqref{eq:p3-badcount} and \cref{lem:p3-mesh}(f). Hence
\begin{equation}\label{eq:p3-TTobs}
 \int_{Q_{10}}|\mathsf T-\mathsf T_{\rm obs}|^2\le C\eps^3\sum_i\tilde e_i^{\,2}+C\eps\mathsf m\le C\eps b_0 .
\end{equation}

\emph{Step 2: the flux identity.} We claim that in $Q_{10}$, for every component of the tensor,
\begin{equation}\label{eq:p3-DT}
 \partial_a\mathsf T=\sum_b\partial_bV_{ab}+\mu_a,\qquad|\mu|(Q_{10})\le Cb_0 .
\end{equation}
Both fields are smooth on each simplex and vanish outside the mesh; so $\mu$ consists of an absolutely continuous part, which is $O(\varrho)$ by \eqref{eq:p3-RS}, of a part on the exposed faces, which is bounded by $C$ times their area, at most $C\mathsf m$ by \cref{lem:p3-mesh}(f), and of the part $\big(\xi_a[\mathsf T]-\sum_b\xi_b[V_{ab}]\big)\HH^2$ on the interior faces, where $\xi$ is the unit conormal and $[\cdot]$ the jump. Let $\Sigma$ be an interior face of $\tau^-$ and $\tau^+$. It has at least two sites among its vertices; let $i$ be one of them. By \cref{lem:p3-mesh}(e) both simplices are images under $\Phi_i$, and $\zeta^i$ is continuous across $\Sigma$. So the tangential derivatives of $\zeta^i$ agree, $[F]=\mathsf a\otimes\xi$ for a vector $\mathsf a$, and
\[
 R^+(I+S^+)-R^-(I+S^-)=[FE^{-1}]=\mathsf a\otimes\mathsf n,\qquad\mathsf n=E^{-\top}\xi .
\]
On the plane $\mathsf n^\perp$ the rotations $R^\pm$ differ by at most $\mathsf t$; as they are proper, $|R^+-R^-|\le C\mathsf t$, by the cross product; and then $|\mathsf a|\le C\mathsf t$. Write $R^+=R^-\exp W$ with $W$ skew, $|W|\le C\mathsf t$, and $\mathsf v=(R^-)^\top\mathsf a$. Expanding, $W+S^+-S^-=\mathsf v\otimes\mathsf n+O(\mathsf t^2)$, whose symmetric and skew parts are
\[
 [S]=\operatorname{sym}(\mathsf v\otimes\mathsf n)+O(\mathsf t^2),\qquad W=\operatorname{skew}(\mathsf v\otimes\mathsf n)+O(\mathsf t^2),\qquad[\mathsf T]=L_{R^-}(W)+O(\mathsf t^2).
\]
On the other hand $\sum_b\xi_bV_{ab}=L_R\big((SEe_a)\wedge\mathsf n\big)$, and $|L_{R^+}-L_{R^-}|\le C\mathsf t$, so
\begin{align*}
 \sum_b\xi_b[V_{ab}]&=L_{R^-}\big(([S]Ee_a)\wedge\mathsf n\big)+O(\mathsf t^2)=L_{R^-}\big(\tfrac12(\mathsf n\cdot Ee_a)\,\mathsf v\wedge\mathsf n\big)+O(\mathsf t^2)\\
 &=\xi_a\,L_{R^-}\big(\operatorname{skew}(\mathsf v\otimes\mathsf n)\big)+O(\mathsf t^2),
\end{align*}
because $(\operatorname{sym}(\mathsf v\otimes\mathsf n)x)\wedge\mathsf n=\frac12(\mathsf n\cdot x)\,\mathsf v\wedge\mathsf n$, $\mathsf n\cdot Ee_a=\xi_a$ and $\mathsf v\wedge\mathsf n=2\operatorname{skew}(\mathsf v\otimes\mathsf n)$. Hence the density on $\Sigma$ is $O(\mathsf t^2)$, and \eqref{eq:p3-DT} follows from \eqref{eq:p3-Sbounds}.

\emph{Step 3: a rotation field of bounded variation.} By \eqref{eq:p3-DT}, \eqref{eq:p3-Sbounds} and \cref{lem:p3-splitting}(b), applied on $Q_{10}$ to the components of $\mathsf T$ with $l=5$, there is a tensor field $\mathsf T_1$ on $Q_5$ with
\[
 |D\mathsf T_1|(Q_5)\le Cb_0,\qquad\|\mathsf T-\mathsf T_1\|^2_{L^2(Q_5)}\le C\eps b_0 .
\]
Let $\rho_0>0$ be such that the nearest point projection $\pi$ onto the compact orbit $\cO_3$ is smooth on its neighbourhood of radius $2\rho_0$, and $\mathsf f=\dist(\mathsf T_1,\cO_3)$, a function of bounded variation with $|D\mathsf f|\le|D\mathsf T_1|$. Since $\mathsf T\in\cO_3$ on the mesh, $|\{\mathsf f>\rho_0\}|\le\rho_0^{-2}\|\mathsf T-\mathsf T_1\|_2^2+|Q_5\setminus\mathsf G_{\mathfrak M}|\le C\eps b_0$. By the coarea formula there is $\rho\in(\rho_0,2\rho_0)$ such that $\{\mathsf f>\rho\}$ has perimeter at most $Cb_0$ in $Q_5$. Let $\mathsf T_2=\pi(\mathsf T_1)$ on $\{\mathsf f\le\rho\}$ and $\mathsf T_2=\tau_3$ on $\{\mathsf f>\rho\}$. Here $\pi$ may be replaced by a smooth bounded map on the whole space of tensors that agrees with it on the neighbourhood of radius $\rho$. By the chain rule \cite[Thm.~3.96]{AFP} and \ref{bv:glue}, $\mathsf T_2\in BV(Q_5;\cO_3)$ with $|D\mathsf T_2|\le Cb_0$; and $\|\mathsf T_2-\mathsf T\|_2^2\le C\eps b_0$, because $|\pi(\mathsf T_1)-\mathsf T|\le2|\mathsf T_1-\mathsf T|$ where $\mathsf T\in\cO_3$.

The map $P\colon\SO(3)\to\cO_3$ is a covering with $24$ sheets: its fibres are the cosets of $G_3$ (\cref{lem:stab}), and it is an immersion (proof of \cref{lem:compare}). Cover $\cO_3$ by finitely many balls $\mathfrak B_1,\dots,\mathfrak B_m$ of a radius $\bar\rho$, with centres $\tau^{(a)}\in\cO_3$, such that on the concentric balls of radius $2\bar\rho$ there are smooth maps $\mathsf s_a$ into $\SO(3)$ with $P\circ\mathsf s_a=\mathrm{id}$ on $\cO_3$. By the coarea formula for the functions $|\mathsf T_2-\tau^{(a)}|$ there are $\rho_a\in(\bar\rho,2\bar\rho)$ such that the sets $\{|\mathsf T_2-\tau^{(a)}|<\rho_a\}$ have perimeter at most $Cb_0$. Let $\mathsf E_a$ be the set where $a$ is the first index with $|\mathsf T_2-\tau^{(a)}|<\rho_a$, and $R_\eps=\mathsf s_a(\mathsf T_2)$ on $\mathsf E_a$; every point belongs to one of these sets, which have finite perimeter. Then, by the chain rule and \ref{bv:glue} again, the maps $\mathsf s_a$ being extended as before,
\begin{equation}\label{eq:p3-Reps}
 R_\eps\in BV(Q_5;\SO(3)),\qquad P(R_\eps)=\mathsf T_2,\qquad|DR_\eps|(Q_5)+\eps^{-1}\|P(R_\eps)-\mathsf T\|^2_{L^2(Q_5)}\le Cb_0 .
\end{equation}
With \eqref{eq:p3-TTobs} this proves \textup{(ii)}.

\emph{Step 4: selection of the labels.} Let $\mathsf w$ be the measure $|DR_\eps|+\eps^{-1}\big(|P(R_\eps)-\mathsf T|^2+|S|^2\ind_{\mathsf G_{\mathfrak M}}\big)\dd y$ on $Q_5$; $\mathsf w(Q_5)\le Cb_0$ by \eqref{eq:p3-Reps} and \eqref{eq:p3-Sbounds}. Let $\alpha>0$ be a small constant, fixed below. For a simplex $\tau\in\mathfrak M$ with barycentre $\mathsf c_\tau$ let $\mathfrak B_\tau$ be the ball of radius $2\mathsf c$ about $\mathsf c_\tau$; it contains $\tau$, and $|\mathsf c_\tau-y_i|\le\mathsf c$ for the sites $i$ of $\tau$, the diameter of $\tau$ being at most $1.2\,\mathsf c$. The simplex \emph{survives} if $\mathfrak B_\tau\subset Q_5\cap\mathsf G_{\mathfrak M}$ and $\mathsf w(\mathfrak B_\tau)\le\alpha\eps^2$. Let $\tau$ survive, let $i$ be a site of $\tau$ and $\mathsf m_\tau$ the mean of $R_\eps$ over $\mathfrak B_\tau$. By the Poincar\'e inequality \ref{bv:compact},
\begin{equation}\label{eq:p3-ballmean}
 \frac1{|\mathfrak B_\tau|}\int_{\mathfrak B_\tau}|R_\eps-\mathsf m_\tau|\le C\alpha,\qquad\frac1{|\mathfrak B_\tau|}\int_{\mathfrak B_\tau}|P(R_\eps)-\mathsf T|\le C\sqrt\alpha .
\end{equation}
Every simplex $\tau'$ that meets $\mathfrak B_\tau$ is the image under $\Phi_i$ of a simplex of $\mathcal K^i$ (\cref{lem:p3-mesh}(e)). Let $F^i_{\tau'}=\mathsf c\,(D\Phi_i)^{-1}$ on $\tau'$ and $R^i_{\tau'}$ its polar rotation as in Step~1; then $|R^i_{\tau'}-U_i^\top|\le C\tilde e_i$ by \cref{lem:p3-mesh}(c). For a site $i''$ of the cell of $\tau'$, \cref{lem:p3-mesh}(d) gives $F^i_{\tau'}=A''F^{i''}_{\tau'}$ with $A''\in G_3$, so $\mathsf T=P(R^i_{\tau'})$ on $\tau'$. Hence $|\mathsf T-P(U_i^\top)|\le C\tilde e_i$ on $\mathfrak B_\tau$. By \eqref{eq:p3-ballmean} there is a point of $\mathfrak B_\tau$ at which $|R_\eps-\mathsf m_\tau|\le C\alpha$ and $|P(R_\eps)-P(U_i^\top)|\le C(\sqrt\alpha+\tilde e_i)$. By \cref{lem:compare} there is $A\in G_3$ with $|R_\eps-AU_i^\top|\le C(\sqrt\alpha+\tilde e_i)$ at this point, and therefore
\begin{equation}\label{eq:p3-select}
 |\mathsf m_\tau-A\,U_i^\top|\le C_3\big(\sqrt\alpha+\eps_{\rm g}+\eps_1\big).
\end{equation}
Let $\mathsf g_0>0$ be the least distance of two distinct elements of $G_3$; for $A\ne A'$ in $G_3$ and a rotation $U$, $|AU-A'U|=|A-A'|\ge\mathsf g_0$. We fix $\alpha$, and decrease $\eps_{\rm g}$ and $\eps_1$, so that the right-hand side of \eqref{eq:p3-select} is at most $\mathsf g_0/8$ and $C\alpha\le\mathsf g_0/8$ in \eqref{eq:p3-ballmean}. Then $A=A_{\tau,i}$ is unique. We put
\[
 A_\eps=A_{\tau,i}\,F^i_\tau\quad\text{on a surviving simplex }\tau,\qquad A_\eps=0\quad\text{on the rest of }Q_4 .
\]
This does not depend on $i$: for another site $i'$ of $\tau$, $F^{i'}=A'^{-1}F^i$ and $|U_{i'}^\top-A'^{-1}U_i^\top|\le C(\tilde e_i+\tilde e_{i'})$ with $A'\in G_3$ by \cref{lem:p3-mesh}(d), so $A_{\tau,i}A'$ satisfies \eqref{eq:p3-select} for $i'$ with the right-hand side $\mathsf g_0/8+C(\eps_{\rm g}+\eps_1)\le\mathsf g_0/4$, and $A_{\tau,i'}=A_{\tau,i}A'$ because distinct elements of $G_3$ are at distance at least $\mathsf g_0$. The constants are fixed in this order: $C_1$, $C_\triangle$ and $C_3$ do not depend on $\alpha$, $\eps_{\rm g}$, $\eps_1$; then $\alpha$ is chosen; then $\eps_{\rm g}$ and $\eps_1$, on which the constants of \eqref{eq:p3-badcount} and of \cref{lem:p3-mesh}(f) depend; then $\mathsf g_1$ and $\mathsf h$ below. Let $\tau,\tau'$ be surviving simplices with a common site $i$. The balls $\mathfrak B_\tau,\mathfrak B_{\tau'}$ have the radius $2\mathsf c$ and centres at distance at most $2\mathsf c$, so their intersection has at least a fixed fraction of their volume, and \eqref{eq:p3-ballmean} gives $|\mathsf m_\tau-\mathsf m_{\tau'}|\le C\alpha$. With \eqref{eq:p3-select} for both, in the labels of $i$, $|A_{\tau,i}-A_{\tau',i}|<\mathsf g_0$ if $\alpha$ is small, hence
\begin{equation}\label{eq:p3-consistent}
 A_{\tau,i}=A_{\tau',i}\qquad\text{for surviving simplices }\tau,\tau'\text{ with a common site }i .
\end{equation}

\emph{Step 5: the pair.} Let $\mathcal N$ be the complement in $Q_4$ of the union of the surviving simplices. A simplex of $\mathfrak M$ that meets $Q_4$ and does not survive lies within $C\mathsf c$ of a bad site, or its ball has $\mathsf w$-measure larger than $\alpha\eps^2$; the balls having bounded overlap, the number of these simplices is at most $C\mathsf m/\eps^2+C\mathsf w(Q_5)/(\alpha\eps^2)\le Cb_0/\eps^2$. With \cref{lem:p3-mesh}(f), there are a constant $\mathsf h$ and at most $Cb_0/\eps^2$ balls $B(z_j,\frac12\mathsf h\eps)$ which cover the closed simplices that meet $Q_4$ and do not survive, the set $Q_4\setminus\mathsf G_{\mathfrak M}$ and the exposed faces that meet $Q_4$. Hence
\[
 \eps^2\,\#\{z_j\}\le Cb_0,\qquad|\mathcal N|\le C\eps b_0 .
\]
\emph{The exterior derivative.} $A_\eps$ is constant on each surviving simplex. Let $\Sigma$ be a common triangular face of two surviving simplices and $i$ a site of $\Sigma$. By \eqref{eq:p3-consistent}, $A_\eps=D(A\zeta^i)$ on both, with the same $A$, and $\zeta^i=\mathsf c\,\Phi_i^{-1}$ is continuous across $\Sigma$; so the jump of $A_\eps$ is of the form $\mathsf a\otimes\xi$ and contributes nothing to $\dd A_\eps$. Therefore $\dd A_\eps$ is a measure carried by those faces of surviving simplices that are not faces of two surviving simplices; these lie in the balls $B(z_j,\frac12\mathsf h\eps)$, their number is at most $Cb_0/\eps^2$, and the total variation is at most $C\eps^2\cdot b_0/\eps^2=Cb_0$. This is \textup{(a)} of the definition of a pair. On a plane $\{y_k=s\}$ that contains no vertex and no edge of the mesh, which is the case for all but finitely many $s$, the tangential part of $A_\eps$ is piecewise constant on polygons, its curl is carried by the sections of the faces, and by the same argument only the faces just described contribute. Their sections lie in the sections of the balls $B(z_j,\frac12\mathsf h\eps)$, hence in the discs of \textup{(b)}.

\emph{Quantisation.} Fix such a plane and a disc $\mathsf D$ in it as in \textup{(c)}. Its boundary does not meet the closed discs of radius $\mathsf h\eps$ about the projections of the points $z_j$; so every point of the circle lies in a surviving simplex and in no simplex of $\mathfrak M$ that does not survive, and the faces which the circle crosses are common faces of two surviving simplices. For all but finitely many radii about a given centre the circle avoids the sections of the edges and crosses the sections of the faces transversally. Then it runs through a cyclic sequence of surviving simplices $\tau_1,\dots,\tau_N$, $\tau_{N+1}=\tau_1$, passing from $\tau_j$ to $\tau_{j+1}$ at a point $p_j$ of a common face $\Sigma_j$. By Green's formula on the pieces of the disc in the polygons, on each of which the tangential part of $A_\eps$ is constant, the curl of $\mathsf D$ is the circulation of $A_\eps$ along the circle. On $\tau_j$ let $\zeta_j=A_{\tau_j,i_j}\zeta^{i_j}$ with a site $i_j$ of $\tau_j$; it is an affine map with $D\zeta_j=A_\eps$ which takes the sites of $\tau_j$ into $\mathsf c\,L=\eps\Lambda$. Let $i$ be a site of $\Sigma_j$. By the independence of the choice of the site and by \eqref{eq:p3-consistent}, $\zeta_j$ and $\zeta_{j+1}$ differ from $A_{\tau_j,i}\zeta^i$, a continuous map on $\tau_j\cup\tau_{j+1}$, by constants; so $\zeta_{j+1}-\zeta_j$ is a constant $\mathsf k_j$ on $\Sigma_j$, and $\mathsf k_j\in\eps\Lambda$ because both maps take the site $i$ into $\eps\Lambda$. The circulation is
\[
 \sum_{j=1}^N\big(\zeta_j(p_j)-\zeta_j(p_{j-1})\big)=\sum_{j=1}^N\big(\zeta_j(p_j)-\zeta_{j+1}(p_j)\big)=-\sum_{j=1}^N\mathsf k_j\in\eps\Lambda,
\]
with $p_0=p_N$. This is \textup{(c)}, for all but finitely many radii about every centre, which suffices.

\emph{The measure.} $|DB_\eps|\le C|DR_\eps|+C\varrho\le Cb_0$, $|\dd A_\eps|\le Cb_0$ and $\eps^2\#\{z_j\}\le Cb_0$. Let $\tau$ survive, with a site $i$ and $A=A_{\tau,i}$. Let $\mathsf g_1\le\mathsf g_0/8$ be such that $P$ is injective on the ball of radius $2\mathsf g_1$ about any rotation, with $|R'-R''|\le C|P(R')-P(R'')|$ there (\cref{lem:compare}). At the points of $\tau$ with $|R_\eps-\mathsf m_\tau|\le\mathsf g_1$, both $R_\eps$ and $AR^i$ are within $2\mathsf g_1$ of $AU_i^\top$, for a suitable choice of $\alpha$, $\eps_{\rm g}$, $\eps_1$ in \eqref{eq:p3-select}; so $|R_\eps-AR^i|\le C|P(R_\eps)-\mathsf T|$ and
\[
 |A_\eps-R_\eps E|=|AR^i(I+S)E-R_\eps E|\le C\big(|S|+|P(R_\eps)-\mathsf T|\big).
\]
The other points of $\tau$ form a set of volume at most $\mathsf g_1^{-1}\int_{\mathfrak B_\tau}|R_\eps-\mathsf m_\tau|\le C\eps\,|DR_\eps|(\mathfrak B_\tau)$, on which $|A_\eps-R_\eps E|\le C$. Summing over the surviving simplices, with the bounded overlap of the balls, and adding the set $\mathcal N$, on which $A_\eps=0$,
\[
 \int_{Q_4}|A_\eps-R_\eps E|^2\le C\eps\,\mathsf w(Q_5)+C|\mathcal N|\le C\eps b_0 .
\]
Altogether $\lambda_\eps\le Cb_0$.
\end{proof}
\checked{The construction is that of \cite[Sect.~4]{OKU}. The cells are defined here by the contacts, so that the mesh does not depend on the choice of labels, and the relabelling on overlaps is \cref{lem:p3-relabel}; the windows are those of the chart (\cref{lem:p3-chartwindow}), so that one system of coordinates is used from the beginning, and the comparison with normal coordinates at the sites enters only in \cref{lem:p3-obs}. The flux identity of Step~2 is verified to first order as in the source.}
\begin{corollary}[Compactness and the estimate for small charges \stR, given \cref{thm:p3-W}]\label{cor:p3-I3}
Let $\mathsf M$ be as above and $s\ge s_0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In the chart of a point $x_0$ at a radius $r\le r_{\mathsf M}$, with $\eps=h/r$ and $\mathsf b=\mathsf m+r+\eps$ small, there is a rotation $R_*$ such that the mean over $Q_1$ of the distance $\dG$ between the observed orientation and the field with the constant tensor $P(R_*)$ in the frame $E$ is at most
\[
 C\Big[\frac{\mathsf b}{\log(e/\mathsf b)}+\sqrt{\eps\mathsf b}+r^2\Big];
\]
in flat space the terms $r$ and $r^2$ are omitted.
\item Let $\mathsf M$ be compact and oriented, a manifold or a flat torus, and let $X_h$ be configurations on $\mathsf M$ with $h\to0$, uniformly separated and covering in contact units, with $h^2\sum_iq_i\le C$. Then a subsequence of their observed orientation fields converges in $L^1(\mathsf M)$, for the distance $\dG$, to an admissible field $U\in\cA_3(\mathsf M)$. If moreover the measures $h^2\sum_iq_i\delta_{x_i}$ converge weakly to $\vartheta$, then $\Psi(c\,\theta_U)\,\HH^2\res J_U\le C\vartheta$ with constants $c,C>0$, where $\Psi(q)=q\log(eC_*/q)$ for a fixed constant $C_*$ that bounds $2\sup|RE|$ in all charts.
\item \textup{(Flat configurations.)} Let $X_n\subset\R^3$ be sets of sites with spacings $\eps_n\to0$, uniformly separated and covering in contact units, and let $O\subset\R^3$ be a bounded open set such that the scaled charges $\eps_n^2\sum_{x_i\in O}q_i$ are bounded. Then a subsequence of the observed orientation fields converges in $L^1_{\rm loc}(O)$, for the distance $\dG$, to a field $V$ which belongs to $\cA_3(O')$ for every open set $O'$ whose closure is a compact subset of $O$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) By \cref{prop:p3-measured} and \cref{thm:p3-coframe}(iv), with $d_0=\lambda_\eps(Q_4)+r+\eps\le C\mathsf b$, there is $R_*\in\SO(3)$ with $\int_{Q_1}|A_\eps-R_*|\le C(\Phi(C\mathsf b)+\sqrt{\eps\mathsf b})$. Further $\int_{Q_1}|A_\eps-R_\eps E|\le C\sqrt{\eps b_0}$, $|E-I|\le Cr^2$, and $\int_{Q_1}|P(R_\eps)-\mathsf T_{\rm obs}|\le C\sqrt{\eps b_0}$. Hence the mean of $|\mathsf T_{\rm obs}-P(R_*)|$ over $Q_1$ is at most the asserted bound, and \cref{lem:compare} converts it into the distance of the classes.

(b) Cover $\mathsf M$ by finitely many charts of a fixed radius $r$ whose cubes $Q_1$ still cover; the closure of $Q_1$ is a compact subset of $Q_4$, so that \cref{cor:p3-admissible} applies on $Q_1$, and the estimate \eqref{eq:p3-jump-log} holds with one constant $C_*$ for all charts, with a constant $C$ depending on it, because $\log(eC'/q)\le(1+\log(C'/C_*))\log(eC_*/q)$ for $q\le C_*\le C'$. In each of them $b_0\le C(r)$, the pairs of \cref{prop:p3-measured} have bounded measures on $Q_4$, and \cref{thm:p3-coframe}(i),(ii) and \cref{cor:p3-admissible} give a subsequence along which $R_\eps E\to A$ in $L^1$ with an admissible limit, while $P(R_\eps)-\mathsf T_{\rm obs}\to0$ in $L^2$ by \cref{prop:p3-measured}(ii). So the observed orientation fields converge in each chart to the admissible field with the tensor $\sum_\alpha(A^\alpha)^{\otimes4}$; these limits agree on overlaps, being limits of one field, and define $U\in\cA_3(\mathsf M)$.

For the last assertion let $x\in\mathsf M$ and $r$ be small, and use the chart of $x$ at the radius $r$. There $\mathsf m=r^{-2}h^2\sum q_k$ over the sites in the chart cube $Q_{12}$, which lies in the ball $B(x,Cr)$, and $\lambda_\eps(Q_4)\le C(\mathsf m+r^2+\eps)$. Along a further subsequence the measures $\lambda_\eps$ converge to a measure $\lambda$ on $Q_4$ with $\lambda(Q_2)\le C\big(r^{-2}\vartheta(\overline B(x,Cr))+r^2\big)$. By \cref{cor:p3-admissible} on the subcube $\overline Q_1$, and since areas in the chart are areas in $\mathsf M$ divided by $r^2$,
\[
 \int_{J_U\cap B(x,r)}\Psi(c\,\theta_U)\,\dd\HH^2\le C\big(\vartheta(\overline B(x,Cr))+r^4\big).
\]
Let $K\subset\mathsf M$ be compact and cover it by balls $B(x_j,r)$ such that the balls $B(x_j,Cr)$ have bounded overlap; their number is at most $C r^{-3}$. Summing, $\int_{J_U\cap K}\Psi(c\,\theta_U)\,\dd\HH^2\le C\vartheta(K_{Cr})+Cr$, where $K_{Cr}$ is the closed neighbourhood of radius $Cr$, and $r\to0$ gives the claim for $K$, hence for all Borel sets.

(c) Let $O'$ be as in the statement, and let $r>0$ be so small that the cube of side $24r$ about every point $x$ of the closure of $O'$ lies in $O$. In the chart of $x$ at the radius $r$, in which $g=I$, $E=I$ and $\varrho=0$, we have $\mathsf m\le r^{-2}\eps_n^2\sum_{x_i\in O}q_i$ and $b_0=\mathsf m+\eps_n/r$; so the pairs of \cref{prop:p3-measured} have bounded measures on $Q_4$, and as in (b) a subsequence of the observed orientation fields converges in $L^1$ on the cube of side $2r$ about $x$ to a field which is admissible there. Finitely many of these cubes cover the closure of $O'$; the limits agree on the overlaps, and a field whose tensor is of bounded variation with a pure jump derivative on each of finitely many open sets has these properties on their union. An exhaustion of $O$ by such sets $O'$ and a diagonal sequence give the convergence in $L^1_{\rm loc}(O)$.
\end{proof}
\noindent \Cref{cor:p3-I3} is the property \textup{(I3)} of \cref{sec:p3-plate}. The inequality in its part \textup{(b)} is the lower bound $c\,\omega(\theta)$ for the density of the limiting energy on the jump set, up to the comparison of the charges with the energy (\cref{prop:p3-positive}). A lower bound with the sharp constant for the energies of cut domains, and the matching construction, are separate; they are the subject of the next section.

\section{Fixed geometry II: the plate problem and the upper bound}\label{sec:p3-plate}
This section and the next contain the argument of \cite[Sect.~5]{OKU} for the input \textup{(P3)}: on a fixed manifold the scaled excess converges to the minimum of an interface energy whose density is defined by a cell problem for two lattices separated by a plate. The present section defines the density, proves its elementary properties and the upper bound, and proves the lower bound in flat space; \cref{sec:p3-lower} contains the lower bound on a manifold and the proof of the theorem.

\subsection{Statement and the cell problem}
Rows are in spacing units, $w_i$ as in \eqref{eq:p3-row}; $H=1/h$ denotes the number of spacings per unit length, and auxiliary points carry the row zero.

\emph{The cell problem.} Let $c^\pm$ be two classes of oriented orthonormal frames modulo $G_3$, with representatives $A^\pm\in\SO(3)$, and $\nu$ a unit vector; use orthonormal coordinates with last axis $\nu$ and height $z$. For $L,W>0$ let $P_{L,W}=[0,L)^2\times[-W,W)$. For $0<q<Q<\infty$ and an integer $k$ let
\begin{equation}\label{eq:p3-plate-inf}
 S^k_{q,Q}(c^-,c^+,\nu)=\inf_{L,W,X}\ \frac1{L^2}\sum_{x_i\in P_{L,W}}w_i(X),\qquad\tau_{3,s}(c^-,c^+,\nu)=\inf_{q,Q}\ \lim_{k\to\infty}S^k_{q,Q},
\end{equation}
where the infimum is over $L,W\ge k$ with $W/L\le1/k$ and over all sets $X\subset\R^3$ that are $q$-separated and $Q$-covering and coincide with $A^\pm L_3+\mathsf t^\pm$ on $\{\pm z\ge W/2\}$, the translations $\mathsf t^\pm$ being free. The rows are those of the whole set $X$. The limit in $k$ exists by monotonicity. (The source writes $\sigma_s$ for $\tau_{3,s}$.)
\begin{theorem}[Plate identification \stR, given \cref{thm:p3-W}]\label{thm:p3-plate}
Let $s\ge s_0$, the absolute threshold of \cref{thm:p3-W}. On a smooth compact connected oriented Riemannian three-manifold $M$ without boundary, with the geodesic distance or with the chords of a fixed smooth isometric embedding,
\[
 \lim_{N\to\infty}D_{3,s,N}(M)=\min_{U\in\cA_3(M)}\int_{J_U}\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2,\qquad c_s\,\omega(\theta)\le\tau_{3,s}\le C_s\,\omega(\theta),
\]
where $\theta=\dG(c^-,c^+)$. No finiteness of the area of $J_U$ and no lower semicontinuity of the integral is assumed.
\end{theorem}
This is the assertion of the input \textup{(P3)}: the threshold is that of \cref{thm:p3-W}, which does not depend on the manifold. The proof is completed in \cref{sec:p3-plateproof}. It rests on three properties of configurations with fixed separation and covering bounds, established in the preceding sections:
\begin{enumerate}[label=\textup{(I\arabic*)}]
\item \emph{Positive rows} (\cref{prop:p3-positive}): there are $\widetilde w_i$ with $c_sq_i\le\widetilde w_i\le C_sq_i$, $q_i\ge0$ bounded, and
\[
 \Big|\sum_if_i(w_i-\widetilde w_i)\Big|\le C\sum_i\sqrt{q_i}\sum_DD^{14-s}\osc_{B(x_i,CDh)}f+\mathsf e_h\|f\|_\infty,
\]
with $\mathsf e_h=O(h^{-1})$ on $M$ by \eqref{eq:p3-E-smooth} and $\mathsf e_h=0$ in flat space; a perfect lattice deep inside an exterior phase has zero charges.
\item \emph{Recognition} (\cref{prop:p3-recognition}): site errors $t_i$ with $\sum t_i^2\le C\sum q_i$ on fixed microscopic enlargements, and two-way local matches with error $O(t_i+h)$, without the term $h$ for flat arrays.
\item \emph{Compactness and the small-charge estimate} (\cref{thm:p3-coframe,prop:p3-measured}): for bounded scaled charges the observed orientations are locally compact with limits in $\cA_3$, and on a box of diameter comparable to $r$ in centred normal coordinates the mean distance of the observed orientation to one class is at most
\begin{equation}\label{eq:p3-small-charge}
 C\Big[\frac{\mathsf b}{\log(e/\mathsf b)}+\sqrt{\eps\mathsf b}+r^2\Big],\qquad\mathsf b=\mathsf m+r+\eps,\quad\mathsf m=\eps^2\sum_{\rm buffer}q_i,\quad\eps=\frac hr,
\end{equation}
for small $\mathsf b$; in flat geometry the terms $r$ and $r^2$ are omitted.
\end{enumerate}
\checked{The three properties rest on \cref{thm:p3-W,prop:p3-recognition}, which are proved in \cref{sec:p3-W,sec:p3-W2,sec:p3-W3,sec:p3-W4} from the statements \textup{(K1)--(K6)}, and on \cref{thm:p3-coframe,prop:p3-measured,cor:p3-I3}, which are proved in \cref{sec:p3-coframe}. The upper bound of \cref{thm:p3-plate} is \cref{prop:p3-upper}, proved in \cref{sec:p3-upper,sec:p3-gridfield,sec:p3-leaves,sec:p3-gridrows,sec:p3-count}; the properties of the tension are proved in \cref{prop:p3-tension}; and the lower bound is \cref{prop:p3-lower}, proved in \cref{sec:p3-flatlower,sec:p3-complements,sec:p3-lower}. So the theorem is proved, given \textup{(K1)--(K6)}.}

\subsection{Rows of patches and repairs}\label{sec:p3-rows}
In this subsection lengths are in spacing units, in $\R^3$ or on the manifold $M$, where $H=1/h$ is the number of spacings per unit length; all sets of sites are $q$-separated and $Q$-covering with fixed $0<q\le1\le Q$, and constants $C$ depend on $q$, $Q$, $s$ and $M$. A ball of radius $R\ge1$ contains at most $CR^3$ sites. The Voronoi cell of a site $x$ lies in $B(x,Q)$, and it is determined by the sites within $2Q$ of $x$: a point of the cell has a site within $Q$, hence $x$ within $Q$; and a site $x'$ can cut the cell only if a point within $Q$ of $x$ is nearer to $x'$. We assume $s>6$.
\begin{lemma}[Rows \stR]\label{lem:p3-rows}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Locality.)} If two sets contain the site $x$ and coincide in $B(x,D)$, their rows at $x$ differ by at most $C(1+D)^{3-s}$.
\item \textup{(Joining.)} Let $X'$ be $q$-separated, and let $\mathsf F$ be a maximal set of points at distance at least $Q$ from one another and from $X'$. Then $X'\cup\mathsf F$ is $q$-separated and $Q$-covering, and every point of $\mathsf F$ has distance at least $Q$ from $X'$. In particular, if $X'$ consists of portions of sets that are $Q'$-covering for some $Q'<Q$, each restricted to a region, then every point of $\mathsf F$ lies within $Q'$ of a point of such a set that was removed or lies outside the region of the set.
\item \textup{(Rectangles.)} The set of the points within $R\ge1$ of a planar rectangle with sides $B\le L$, $B,L\ge1$, contains at most $C(LBR+LR^2+R^3)$ sites. Consequently $\sum_x(1+\dist(x,\mathsf P))^{3-s}\le C\,LB$ for every such rectangle $\mathsf P$, the sum being over all sites.
\item \textup{(Patch estimate.)} Let $x_i$ be a site, $D\ge1$, and let $u$ be Euclidean coordinates centred at $x_i$ in $\R^3$, respectively the normal coordinates at $x_i$ in spacing units on $M$, with $D\le r_MH$. Let $\mathsf G$ be a map of class $C^2$ from the ball $\{|u|<D\}$ into $\R^3$ with $\Lambda_0^{-1}|u-u'|\le|\mathsf G(u)-\mathsf G(u')|\le\Lambda_0|u-u'|$, such that the sites in this ball are exactly the points with $\mathsf G(u)\in L_3$. Let $\mathsf e$ be the distance of $D\mathsf G(0)$ from the orthogonal group and $\mathsf h=\sup|D^2\mathsf G|$. Then, with $C$ depending also on $\Lambda_0$,
\begin{equation}\label{eq:p3-newpatch}
 |w_i|\le C\big\{\mathsf e^2+\mathsf h+H^{-2}+(1+D)^{3-s}\big\},
\end{equation}
the term $H^{-2}$ being absent in $\R^3$.
\item \textup{(Displacements.)} If the sites of two sets correspond bijectively with displacements at most $\varsigma\le q/4$, in $\R^3$ or in normal coordinates at the root on $M$ within the radius $r_MH$, the rows at corresponding sites differ by at most $C(\varsigma+H^{-2})$, without the term $H^{-2}$ in $\R^3$.
\item \textup{(Copies.)} Let $X\subset M$, $x_i\in X$, $4\le D\le r_MH$, and let $u$ be normal coordinates at $x_i$ in spacing units. Let $X^\flat\subset\R^3$ be a set of sites which contains $0$, and suppose that the sites of $X$ in $B(x_i,D)$ correspond bijectively to the points of a set $X^\flat_1\subset X^\flat$ which contains $X^\flat\cap B(0,D-1)$, the site $x_i$ to $0$, with $|u(x_k)-x_k^\flat|\le\varsigma\le q/4$. Then $|w_i(X)-w_0(X^\flat)|\le C(\varsigma+H^{-2}+D^{3-s})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $D\ge2Q$ the Voronoi cells of $x$ coincide, and the rows differ by pair terms beyond the distance $D$; a shell $\{R\le|\cdot-x|<2R\}$ contains at most $CR^3$ sites, so these terms add up to at most $\sum_{R\ge D}CR^{3-s}\le CD^{3-s}$ over the dyadic $R$. If $D<2Q$, use that the rows are bounded.

(b) The points of $\mathsf F$ are at distance at least $Q\ge q$ from all other points. If a point of the space had distance larger than $Q$ from $X'\cup\mathsf F$, it could be added to $\mathsf F$. If a point $y$ has distance at least $Q$ from $X'$ and $X'$ is obtained from $Q'$-covering sets $X_k$, $Q'<Q$, restricted to regions, by removing points, then a site of $X_k$ within $Q'$ of $y$, for the region of $y$, does not belong to $X'$: it was removed, or it lies outside the region.

(c) The set has volume at most $C(LBR+LR^2+R^3)$, and its sites have disjoint balls of radius $q/2$ in the set of radius $R+1$. For the sum, the sites at a distance between $R$ and $2R$ contribute at most $C(LBR+LR^2+R^3)R^{3-s}$, and $\sum_R(LBR^{4-s}+LR^{5-s}+R^{6-s})\le C(LB+L+1)$ because $s>6$.

(d) \emph{The flat case.} Let $\mathsf B=D\mathsf G(0)$ and $X^\circ=\mathsf B^{-1}L_3$, a lattice through $0$; note $\mathsf G(0)\in L_3$. Its row at $0$ is
\[
 \mathsf f(\mathsf B^{-1})=\sum_{y\in L_3\setminus\{0\}}|\mathsf B^{-1}y|^{-s}-Z_{3,s}+p_{3,s}\big(|\det\mathsf B|^{-1}-1\big),
\]
the Voronoi cells of a lattice being fundamental domains. The function $\mathsf f$ is smooth on the invertible matrices, since $s>3$; it vanishes on the orthogonal group; and its derivative vanishes there: by \cref{lem:pressure}, and by the invariance under rotations, the derivative of the sum at an orthogonal $O$ in the direction $OB$ is $-p_{3,s}\tr B$, and that of $|\det|$ is $\tr B$. As $\mathsf B^{-1}$ ranges in a compact set, $|\mathsf f(\mathsf B^{-1})|\le C\mathsf e^2$. Next we compare $X$ with $X^\circ$. The map $\mathsf G$ is injective, its image is open by the invariance of domain, and the boundary points of the image are limits of values at points whose norms tend to $D$; so the image contains the ball of radius $D/\Lambda_0$ about $\mathsf G(0)$. Also $|\mathsf B|\le\Lambda_0$ and $|\mathsf B^{-1}|\le\Lambda_0$. For a site $x_j$ in the ball let $y_j=\mathsf G(x_j)-\mathsf G(0)\in L_3$ and $x_j^\circ=\mathsf B^{-1}y_j$. By Taylor's formula $|y_j-\mathsf Bx_j|\le\frac12\mathsf hR_j^2$ with $R_j=|x_j|$, so $|x_j^\circ-x_j|\le\Lambda_0\mathsf hR_j^2$; and $\Lambda_0^{-2}R_j\le|x_j^\circ|\le\Lambda_0^2R_j$. The points $x_j^\circ$ are distinct, and they include all points of $X^\circ$ within $D/\Lambda_0^2$ of $0$. We may assume $\mathsf h\le1$ and $D\ge D_0$ for a large constant $D_0$, since the rows are bounded. For the pairs with $R_j\le\Lambda_0^{-4}D$: if $\Lambda_0^3\mathsf hR_j\le\frac12$, then $\big||x_j|^{-s}-|x_j^\circ|^{-s}\big|\le C\mathsf hR_j^{1-s}$, and a dyadic shell contributes at most $C\mathsf hR^{4-s}$; otherwise both terms are at most $CR_j^{-s}$, and the shells with $R\ge c/\mathsf h$ contribute at most $C\mathsf h^{s-3}\le C\mathsf h$. The remaining terms of the two rows concern points at distance at least $cD$ and are at most $CD^{3-s}$. Finally, the cell of $0$ in each of the two sets is determined by the points within a fixed distance, which correspond with displacements at most $C\mathsf h$; moving one of boundedly many points by $\varsigma$ moves a bisecting plane by at most $C\varsigma$ in the relevant ball and changes the volume of the cell by at most $C\varsigma$. So the two cells differ in volume by at most $C\mathsf h$. Altogether $|w_i-\mathsf f(\mathsf B^{-1})|\le C(\mathsf h+D^{3-s})$.

\emph{The manifold.} In the normal coordinates at $x_i$ the geodesic distance from $x_i$ is the Euclidean norm, so the pair terms of the row within the radius $D$ are those of the Euclidean set of the points $u(x_j)$; for the chord distance they differ by relative errors $O(R^2/H^2)$ (\cref{lem:p3-normal}), which add up to at most $\sum_RCR^{3-s}R^2H^{-2}\le CH^{-2}$. The pairs beyond $D$ contribute at most $CD^{3-s}$. Within the distance $2Q$ of $x_i$ the metric coefficients in these coordinates differ from the Euclidean ones by $O(H^{-2})$; so the distances between points there differ from the Euclidean ones by relative errors $O(H^{-2})$, the bisecting surfaces lie within $CH^{-2}$ of the Euclidean bisecting planes, the volume element is $1+O(H^{-2})$, and the volume of the cell differs from that of the Euclidean cell by at most $CH^{-2}$. This reduces the statement to the flat case, applied to the points $u(x_j)$, $|u(x_j)|<D$, completed outside the ball to a separated and covering set, with an error $CD^{3-s}$ by (a).

(e) In $\R^3$: the pair terms change by at most $\sum_jCR_j^{-s-1}\varsigma\le C\varsigma$, and the cell by at most $C\varsigma$ as in (d). On $M$ the reduction to the Euclidean sets in normal coordinates costs $CH^{-2}$ for each of the two rows, as in (d); beyond the radius $r_MH$ the pair terms are at most $C(r_MH)^{3-s}\le CH^{-2}$.

(f) By the reduction in (d), $w_i(X)$ differs by at most $C(H^{-2}+D^{3-s})$ from the row at $0$ of every separated and covering set in $\R^3$ that coincides with $\{u(x_k)\}$ in the ball of radius $D-3$. Let $Y$ consist of the points $u(x_k)$ with $x^\flat_k\in B(0,D-2)$ and of the points of $X^\flat$ outside this ball. It coincides with $\{u(x_k)\}$ in $B(0,D-3)$, it is $\frac12q$-separated and $(Q+\varsigma)$-covering, and it corresponds to $X^\flat$ with displacements at most $\varsigma$; so $|w_0(Y)-w_0(X^\flat)|\le C\varsigma$ by (e).
\end{proof}
\checked{The lemma follows \cite[Sect.~5]{OKU}. The patch estimate is stated for a label map in the normal coordinates at the root; the cancellation of the linear term is \cref{lem:pressure}.}

\subsection{Properties of the tension}\label{sec:p3-tension}
For a set $X\subset\R^3$ and a bounded Borel set $\mathsf P$ let $w(X;\mathsf P)=\sum_{x_i\in X\cap\mathsf P}w_i(X)$. In the coordinates of the cell problem a \emph{column} is a set $\mathsf S\times[-W,W)$ with a square $\mathsf S$ of side $L$ in the plane $z=0$ whose sides are parallel to the tangential axes, and a \emph{competitor} for $(c^-,c^+,\nu;L,W)$ with the net bounds $(q,Q)$ is a set as in \eqref{eq:p3-plate-inf}; its \emph{cost} is $w(X;\mathsf S\times[-W,W))/L^2$. A tangential translate of a competitor is a competitor, so the position of the square is immaterial. Let $b=v^{-1/3}$ be the contact length in spacing units. A lattice $AL_3+\mathsf t$ is $b$-separated, every point of the space is within $b/\sqrt2$ of it, and its rows vanish. In contact units a set with the net bounds $(q,Q)$ is $(q/b)$-separated and $(Q/b)$-covering.
\begin{proposition}[Fixed net bounds, positivity and the angle law \stR; \textup{(b)} given \cref{thm:p3-W}]\label{prop:p3-tension}
Let $s\ge s_0$, let $\zeta$ be the pruning parameter fixed in the proof of \cref{thm:p3-W}, and
\[
 q_*=(1+\zeta)^{-1}b,\qquad Q_*=2b .
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\tau_{3,s}=\lim_{k\to\infty}S^k_{q,Q}$ for all $q\le q_*$ and all $Q\ge Q_*$.
\item $\tau_{3,s}\ge0$, and $\tau_{3,s}(c^-,c^+,\nu)\ge c\,\omega(\dG(c^-,c^+))$.
\item $\tau_{3,s}(c^-,c^+,\nu)\le C\,\omega(\dG(c^-,c^+))$.
\item $\tau_{3,s}$ does not depend on the choice of the tangential axes; $\tau_{3,s}(Oc^-,Oc^+,O\nu)=\tau_{3,s}(c^-,c^+,\nu)$ for every rotation $O$; $\tau_{3,s}(c^-,c^+,\nu)=\tau_{3,s}(c^+,c^-,-\nu)$; and for classes $\tilde c^\pm$ and a unit vector $\tilde\nu$ at the angle $\angle(\nu,\tilde\nu)\in[0,\pi]$ from $\nu$,
\[
 \big|\tau_{3,s}(\tilde c^-,\tilde c^+,\tilde\nu)-\tau_{3,s}(c^-,c^+,\nu)\big|\le C\sum_\pm\omega\big(\dG(c^\pm,\tilde c^\pm)\big)+C\,\omega\big(\angle(\nu,\tilde\nu)\big).
\]
\end{enumerate}
The constants $c,C>0$ depend only on $s$. In particular $\tau_{3,s}$ is a continuous tension in the sense of \cref{sec:particles}, and it satisfies \eqref{eq:RS}.
\end{proposition}
\begin{proof}
Constants $C$ depend on $s$; $C_{q,Q}$ depends also on the net bounds. The gauge $\omega$ is increasing and concave on $[0,\pi]$, with $\omega(t)\ge t$; hence $\omega(\min\{\pi,t+t'\})\le\omega(t)+\omega(t')$ for $t,t'\in[0,\pi]$.

\smallskip
\emph{\textup{(a)} Uniform competitors.} The class of the competitors grows if $q$ decreases and $Q$ increases, so $S^k_{q,Q}\le S^k_{q_*,Q_*}$ for $q\le q_*$, $Q\ge Q_*$, and for arbitrary net bounds $S^k_{q,Q}\ge S^k_{\min\{q,q_*\},\max\{Q,Q_*\}}$. It therefore suffices to show $\lim_kS^k_{q_*,Q_*}\le\lim_kS^k_{q,Q}$ for $q\le q_*$, $Q\ge Q_*$. Let $k\ge7$ and let $X$ be a competitor for $(L,W)$ with the bounds $(q,Q)$, $L,W\ge k$, $W/L\le1/k$; then $L\ge kW\ge k^2$. We apply \cref{lem:p3-reduction}, in which $c_0=q/b\le1$ and $R_0=Q/b\ge2$. The points of $X$ at the heights $|z|\ge W/2+b$ are lattice points, and all other points of $X$ are at distance at least $b$ from each of them, because the open ball of radius $b$ about such a point lies in $\{|z|>W/2\}$. Let $X'\subset X$ be a maximal subset with mutual distances at least $q_*$ which contains these points, $\mathsf F$ a maximal set of points at distance at least $Q_*$ from one another and from $X'$, and $Y=X'\cup\mathsf F$. A point at a height $|z|\ge W/2+2b$ has a lattice point of $X'$ within $b/\sqrt2<Q_*$; so it does not belong to $\mathsf F$. Hence all edits lie in the slab $|z|<W/2+2b$, $Y$ coincides with the two lattices on $\{\pm z\ge W/2+2b\}$, and $Y$ is a competitor for $(L,W')$, $W'=W+4b$, with the bounds $(q_*,Q_*)$. Let $f$ be the indicator of $\mathsf P'=[0,L)^2\times[-W',W')$ on the sites. Both brackets in \eqref{eq:p3-red-low} are positive for $s\ge s_0$ (\cref{sec:p3-conclusion}), and $w=2v^{s/3}r$; so
\[
 w(Y;\mathsf P')\le w(X;\mathsf P')+C_{q,Q}\,\flux_0(f),\qquad\flux_0(f)=\sum_{i\ \mathrm{edit}}\sum_DD^{4-s}\osc_{B(i,C_{q,Q}D)}f .
\]
The oscillation vanishes unless the ball meets the boundary of $\mathsf P'$. An edit whose ball of radius $C_{q,Q}D$ meets the lateral boundary lies in the slab and has tangential distance at most $C_{q,Q}D$ from the boundary of the square; the deletions being $q$-separated and the additions $Q_*$-separated, there are at most $C_{q,Q}(W+1)(LD+D^2)$ of them. If the ball of an edit meets the top or the bottom, then $C_{q,Q}D\ge W/2$, and there are at most $C_{q,Q}(W+1)(L+D)^2$ such edits. Summing over the dyadic $D$, with $s>6$ and $W\le L$, we get $\flux_0(f)\le C_{q,Q}\big((W+1)L+L^2W^{5-s}\big)$. The points of $X$ in $\mathsf P'\setminus P_{L,W}$ are lattice points, and $X$ coincides with their lattice within the distance $W/2$ of each of them; so their rows are at most $C_{q,Q}W^{3-s}$ by \cref{lem:p3-rows}(a), and there are at most $C_{q,Q}L^2$ of them. Therefore
\[
 \frac{w(Y;\mathsf P')}{L^2}\le\frac{w(X;P_{L,W})}{L^2}+C_{q,Q}\big(k^{-1}+k^{5-s}\big),\qquad\frac{W'}L\le\frac2k .
\]
This gives $S^{\lfloor k/2\rfloor}_{q_*,Q_*}\le S^k_{q,Q}+C_{q,Q}(k^{-1}+k^{5-s})$, and $k\to\infty$ proves the claim.

\smallskip
\emph{\textup{(b)} Lower bound.} Let $X$ be a competitor with the bounds $(q_*,Q_*)$ and the cost $u$, for $L,W\ge k$, $W/L\le1/k$. We apply \cref{thm:p3-W} to $X$ in $\R^3$, where $\cE=0$ and no site is marked.

\emph{Locality.} Let $i\in X\cup Y$ be such that $X$ coincides with one lattice $AL_3+\mathsf t$ in $B(x_i,4b)$. A lattice point $p$ within $3b$ of $x_i$ has all other points of $X$ at distance at least $b>q_*$, so $p\in X'$ for every choice of $X'$ in \cref{lem:p3-reduction}; and no point within $2b$ of $x_i$ is an addition, because it has such a lattice point within $b/\sqrt2$. So $i$ is no edit, and the sites of $Y$ within $2b$ of $x_i$ are the lattice points. By the definitions of \cref{sec:p3-marks}, which involve only the sites within $(1+\delta)/(1+\zeta)<\frac98$ contact lengths of $i$, the site $i$ is regular of cubic type and its contacts have the strain $d_e=0$. Hence $q_i=0$ by \eqref{eq:p3-charges}. Let $\mathsf r=12$ be the matching radius of \cref{sec:p3-measured} and $C_{\rm loc}=(\rho_{\mathsf r}+K+5)\,b$. If $X$ coincides with a lattice in $B(x_i,C_{\rm loc})$, then all charges vanish in the padded neighbourhood of $i$ and the contacts in it have no strain, so the site error is $t_i=0$ (\cref{sec:p3-recognition}). In particular
\[
 q_i=0\quad\text{unless }|z_i|<W/2+C_{\rm loc},\qquad t_i=0\quad\text{if }|z_i|\ge W/2+C_{\rm loc}.
\]

\emph{Positivity.} Let $f$ be the indicator of $P_{L,W}$ on the sites, and $W\ge4C_{\rm loc}$. As for $\flux_0$ in (a), with the weights $D^{14-s}$, with $\sqrt{q_i}\le2$ and $s>16$, $\flux(f)\le C\big((W+1)L+L^2W^{15-s}\big)$. The first inequality in \eqref{eq:p3-W} gives
\begin{equation}\label{eq:p3-platecharge}
 c\sum_{x_i\in P_{L,W}}q_i\le w(X;P_{L,W})+C\big((W+1)L+L^2W^{15-s}\big)\le L^2\big(u+Ck^{-1}\big).
\end{equation}
In particular $u\ge-C/k$; so $S^k_{q_*,Q_*}\ge-C/k$ and $\tau_{3,s}\ge0$ by (a).

\emph{The angle law.} Let $\theta=\dG(c^-,c^+)$, $r=L/26$, and consider the chart of \cref{sec:p3-measured} at the point $x_0=(L/2,L/2,0)$ and the radius $r$, in the flat space $\R^3$ with $h=1$ and with the coordinates of the cell problem. Its cube $Q_{12}$ has the side $24r<L$, so the sites in it with a positive charge lie in $P_{L,W}$; hence $\eps=1/r$ and, by \eqref{eq:p3-platecharge},
\[
 \mathsf m=\eps^2\sum_{y_k\in Q_{12}}q_k\le C(u+k^{-1}),\qquad\mathsf b=\mathsf m+\eps\le C_0\big(u+k^{-1}\big).
\]
For a site $i$ with $\pm z_i\ge W/2+C_{\rm loc}$ the site error vanishes, the window of the standard coordinates has no error, and by \cref{prop:p3-recognition}(b) the observed frame satisfies $bU_i\mathsf z(k)=x_k-x_i$ for the sites $k$ near $i$; so $U_iL=A^\pm L$, $U_i\in A^\pm\mathsf G$, and the observed orientation is $c^\pm$. Every point of $Q_1$ with $\pm z\ge W/2+C_{\rm loc}+Q_*$ has such a nearest site. Thus the observed orientation equals $c^+$ and $c^-$ on two subsets of the cube $Q_1$ of the chart, each of which has at least the fraction $\frac12-Ck^{-1}$ of its volume. Let $\mathsf b_1$ be so small that \cref{cor:p3-I3}(a) applies for $\mathsf b\le\mathsf b_1$ and $\eps\le\eps_1$. If $\mathsf b\le\mathsf b_1$, it gives a class whose mean distance from the observed orientation over $Q_1$ is at most $C[\psi(\mathsf b)+\sqrt{\eps\mathsf b}]$, $\psi(t)=t/\log(e/t)$; by the triangle inequality for $\dG$,
\begin{equation}\label{eq:p3-anglelaw}
 \big(\tfrac12-Ck^{-1}\big)\,\theta\le C_1\big[\psi(\mathsf b)+\sqrt{\eps\mathsf b}\,\big].
\end{equation}
Choose competitors $X_k$ with costs $u_k\to\tau_{3,s}$. If $C_0\tau_{3,s}\ge\mathsf b_1$, then $\tau_{3,s}\ge\mathsf b_1/C_0\ge\mathsf b_1\,\omega(\theta)/(\pi C_0)$, because $\omega\le\pi$. Otherwise \eqref{eq:p3-anglelaw} holds for large $k$; as $\eps\to0$ and $\psi$ is continuous and increasing on $[0,1]$, the limit is $\theta\le2C_1\psi(C_0\tau_{3,s})$, where we may assume $2C_1\ge\pi$. The function $\varphi(a)=a\log(e/a)$ increases on $[0,1]$, and $\varphi(\psi(t))\le2t$ for $0<t\le1$, because $\log(e/\psi(t))=\log(e/t)+\log\log(e/t)\le2\log(e/t)$. Applying $\varphi$ to $a=\theta/(2C_1)\le\psi(C_0\tau_{3,s})$,
\[
 2C_0\,\tau_{3,s}\ \ge\ \frac\theta{2C_1}\log\frac{2eC_1}\theta\ \ge\ \frac1{2C_1}\,\omega(\theta).
\]

\smallskip
\emph{\textup{(c)} Upper bound.} We construct competitors with the net bounds $(\frac12b,2b)$; this suffices by (a). Choose the representatives so that $A^+=A^-\exp\mathsf W$ with a skew matrix of norm $|\mathsf W|\le C\theta$, $\theta=\dG(c^-,c^+)$. Translations $\mathsf t^\pm$ of the two lattices are admitted in the following constructions; for brevity we write them for $\mathsf t^\pm=0$.

\emph{Large angles.} Let $X'$ consist of the points of $A^-L_3$ with $z\le-b$ and of $A^+L_3$ with $z\ge b$, let $\mathsf F$ be a maximal set of points at distance at least $2b$ from one another and from $X'$, and $X=X'\cup\mathsf F$. Then $X'$ is $b$-separated, and $\mathsf F$ has no point with $|z|\ge2b$, since such a point has a point of $X'$ within $b/\sqrt2$. So $X$ is a competitor for all $L$ and all $W\ge4b$ (\cref{lem:p3-rows}(b)); its rows are bounded, and the row of a site at the height $z$ is at most $C(1+|z|)^{3-s}$ by \cref{lem:p3-rows}(a). A column contains at most $CL^2$ sites in each layer of unit height, so $\sum_i|w_i|\le CL^2$ over the sites of every column, and $\tau_{3,s}\le C\le C\omega(\theta)/\omega(\theta_0)$ for $\theta\ge\theta_0$, for every fixed $\theta_0>0$.

\emph{Small angles: the label map.} Let $\theta\le\theta_0$, where $\theta_0$ is fixed below, and $\mathsf l=1/\theta$. Let $F^\pm(x)=(A^\pm)^{-1}x$ be the label maps of the two lattices and $\Delta=F^--F^+$, a linear map with $|D\Delta|\le C\theta$. Divide the plane $z=0$ into squares of side $\mathsf l$, the \emph{tiles}; the union of their boundaries is the \emph{grid}, a subset of the plane. Write $x=(x',z)$. Let $\mathsf p$ be the function of $x'$ which on each open tile is a point of $L_3$ nearest to the value of $\Delta$ at the centre of the tile; then $|\Delta(x',0)-\mathsf p(x')|\le C$, because $\mathsf l\theta=1$, and the values of $\mathsf p$ on adjacent tiles differ by at most $C$. For $z>0$ let $\mathsf p_z=\mathsf p*\varrho_z$, $\varrho_z=z^{-2}\varrho_0(\cdot/z)$, with a fixed smooth probability density $\varrho_0$ supported in the unit disc. Let $\xi$ be a smooth function with $\xi=1$ on $[0,\frac1{32}]$ and $\xi=0$ on $[\frac1{16},\infty)$, and
\[
 F=F^-\quad\text{for }z\le0,\qquad F=F^++\xi(z/\mathsf l)\,(\Delta-\mathsf p_z)\quad\text{for }z>0 .
\]
On $\{z>0\}$ this is a smooth map. Let $\mathsf d'(x)$ be the distance of $x'$ from the grid and $\mathsf D(x)=(\mathsf d'(x)^2+z^2)^{1/2}$ the distance of $x$ from the grid. The \emph{wedge} is the set $\{0<z,\ \mathsf d'\le z\}$; in it $z\le\mathsf D\le\sqrt2\,z$. Outside the wedge, for $z>0$, $\mathsf p_z=\mathsf p$ is locally constant; so $F=F^--\mathsf p$ there if $z\le\mathsf l/32$. In the wedge, for $z\le\mathsf l/16$, the disc of radius $z$ about $x'$ meets at most four tiles, and since the derivatives of $\varrho_z$ have mean zero, $|D\mathsf p_z|\le C/z$ and $|D^2\mathsf p_z|\le C/z^2$. Moreover $|\Delta-\mathsf p_z|\le C$ for $z\le\mathsf l/16$, and $F=F^+$ for $z\ge\mathsf l/16$. Consequently, for $z>0$,
\begin{equation}\label{eq:p3-RSmap}
 |DF-(A^+)^{-1}|\le\frac C{\mathsf D}+C\theta,\qquad|D^2F|\le\frac C{\min\{\mathsf D,\mathsf l\}^2},
\end{equation}
the terms with derivatives of $\xi(z/\mathsf l)$ being at most $C\theta$, respectively $C\theta^2$, and supported in $\{z\ge\mathsf l/32\}$. Let $\mathsf B$ be an open ball that does not meet the grid. If it meets the plane $z=0$, it does so in a disc inside one open tile; let $\mathsf p_0$ be the value of $\mathsf p$ there, and otherwise $\mathsf p_0=0$. The map
\[
 \mathsf G=F\ \text{ on }\mathsf B\cap\{z>0\},\qquad\mathsf G=F^--\mathsf p_0\ \text{ on }\mathsf B\cap\{z\le0\}
\]
is of class $C^2$: every point of the disc has a neighbourhood in which $F=F^--\mathsf p_0$ for $z>0$. It satisfies \eqref{eq:p3-RSmap}, and $\mathsf G(x)\in L_3$ exactly if $F(x)\in L_3$.

\emph{The competitor.} Fix $\mathsf D_0\ge2b$ and $\theta_0\le1/(64\mathsf D_0)$ so that the right-hand side of the first bound in \eqref{eq:p3-RSmap} is at most $\frac18$ where $\mathsf D\ge\mathsf D_0$. Let $x$ be a point with $\mathsf D(x)\ge2\mathsf D_0$ and $\mathsf B=B(x,\mathsf D(x)/2)$. On $\mathsf B$ we have $\mathsf D\ge\mathsf D_0$, so $\frac78|y-y'|\le|\mathsf G(y)-\mathsf G(y')|\le\frac98|y-y'|$ for $y,y'\in\mathsf B$, and the image of a concentric ball of radius $\varrho\le\mathsf D(x)/2$ contains the ball of radius $\frac78\varrho$ about $\mathsf G(x)$ (as in the proof of \cref{lem:p3-rows}(d)). Let
\[
 X'=\{x:\ \mathsf D(x)\ge2\mathsf D_0,\ F(x)\in L_3\}.
\]
Two points of $X'$ at a distance less than $\mathsf D_0$ lie in such a ball and have distinct images in $L_3$; so their distance is at least $\frac89b$, and $X'$ is $\frac12b$-separated. Every point $x$ with $\mathsf D(x)\ge4\mathsf D_0$ has a point of $X'$ within $b$: the image of $B(x,b)$ contains the ball of radius $\frac78b>b/\sqrt2$ about $\mathsf G(x)$, hence a point of $L_3$, and its preimage $x''$ has $\mathsf D(x'')\ge2\mathsf D_0$. Let $\mathsf F$ be a maximal set of points at distance at least $2b$ from one another and from $X'$, and $X=X'\cup\mathsf F$. Then $\mathsf F\subset\{\mathsf D<4\mathsf D_0\}$, and $X$ is $\frac12b$-separated and $2b$-covering. For $z\ge\mathsf l/16$ we have $\mathsf D\ge4\mathsf D_0$ and $F=F^+$; for $z\le-4\mathsf D_0$, $F=F^-$. So $X$ coincides with $A^+L_3$ on $\{z\ge\mathsf l/16\}$ and with $A^-L_3$ on $\{z\le-4\mathsf D_0\}$, and it is a competitor for all $L$ and all $W\ge\mathsf l/8$.

\emph{Its cost.} Let $x_i\in X$. If $\mathsf D_i=\mathsf D(x_i)<8\mathsf D_0$, we use that the rows are bounded. Let $\mathsf D_i\ge8\mathsf D_0$ and $|z_i|\le\mathsf l/8$; then $\mathsf D_i<\mathsf l$, because $\mathsf d'\le\mathsf l/2$. On the ball $B(x_i,\mathsf D_i/2)$ we have $\mathsf D\ge4\mathsf D_0$, so the sites in it are exactly the points with $\mathsf G\in L_3$, and \eqref{eq:p3-newpatch} with \eqref{eq:p3-RSmap} gives
\[
 |w_i|\le C\big\{(\mathsf D_i^{-1}+\theta)^2+\mathsf D_i^{-2}+\mathsf D_i^{3-s}\big\}\le C\,\mathsf D_i^{-2}.
\]
If $z_i\ge\mathsf l/8$ or $z_i\le-\mathsf l/8$, then $X$ is a lattice within the distance $|z_i|/2$ of $x_i$, and $|w_i|\le C|z_i|^{3-s}$ by \cref{lem:p3-rows}(a). Consider a column with a square of side $L\ge\mathsf l$. The grid has length at most $CL^2/\mathsf l$ within the distance $2\mathsf l$ of the square; so the column contains at most $CL^2R^2/\mathsf l$ sites with $\mathsf D<2R$, for $1\le R\le\mathsf l$. With dyadic $R$,
\begin{equation}\label{eq:p3-RScost}
 \frac1{L^2}\sum_i|w_i|\le C\Big[\frac{\mathsf D_0^2}{\mathsf l}+\sum_{8\mathsf D_0\le R\le\mathsf l}\frac{R^2}{\mathsf l}\cdot\frac1{R^2}+\sum_{R\ge\mathsf l/8}R\cdot R^{3-s}\Big]\le C\,\frac{\log(e\mathsf l)}{\mathsf l}\le C\,\omega(\theta),
\end{equation}
the sum on the left being over the sites of the column. By (a), $\tau_{3,s}\le C\omega(\theta)$.

\smallskip
\emph{\textup{(d)} Tiling.} Let $X$ be a competitor for $(c^-,c^+,\nu;L,W)$ with the bounds $(q_*,Q_*)$ and the cost $u$, in tangential axes $e_1,e_2$, with $L,W\ge k$ and $W/L\le1/k$. Let $T\ge T_0$ for a large constant $T_0$, let $\mathsf S$ be a square of side $\mathsf L$ in the plane $z=0$ with arbitrary axes, and $\mathcal T$ the set of the squares $\mathsf T_{\mathsf a}=[0,L)^2+\mathsf a$, $\mathsf a=L(a_1e_1+a_2e_2)$ with integers $a_1,a_2$, that are contained in $\mathsf S$. The exterior lattices of the new competitor may be slightly rotated: let $\tilde A^\pm$ be rotations with
\[
 |\tilde A^\pm-A^\pm|\le\vartheta,\qquad0\le\vartheta\le\vartheta_0,\qquad\vartheta\,(L+W+T)\le1,
\]
where $\vartheta_0>0$ is a small constant, and let $\tilde c^\pm$ be their classes; for the invariance properties only the case $\tilde A^\pm=A^\pm$, $\vartheta=0$, is needed. Fix translations $\hat{\mathsf t}^\pm$, and let $X_0$ consist of the points of $\tilde A^+L_3+\hat{\mathsf t}^+$ with $z\ge b$ and of $\tilde A^-L_3+\hat{\mathsf t}^-$ with $z\le-b$. Let $\chi$ be a smooth function with $\chi=0$ on $(-\infty,\frac14]$ and $\chi=1$ on $[\frac34,\infty)$. For each $\mathsf a$ let $x^\pm_{\mathsf a}$ be the point over the centre of $\mathsf T_{\mathsf a}$ at the height $\pm W$, and
\[
 \mathsf s^\pm_{\mathsf a}(x)=(\tilde A^\pm)^{-1}(x-\hat{\mathsf t}^\pm)-(A^\pm)^{-1}(x-\mathsf t^\pm-\mathsf a)+\mathsf p^\pm_{\mathsf a},
\]
an affine map, where $\mathsf p^\pm_{\mathsf a}\in L_3$ is chosen so that $|\mathsf s^\pm_{\mathsf a}(x^\pm_{\mathsf a})|\le b$. Then $|D\mathsf s^\pm_{\mathsf a}|\le\vartheta$, and $|\mathsf s^\pm_{\mathsf a}|\le b+2$ at the points over $\mathsf T_{\mathsf a}$ with $W\le\pm z\le W+T+b$. Define a set $X''$ as follows. Over a square $\mathsf T_{\mathsf a}\in\mathcal T$ it consists of the points of $X+\mathsf a$ with $|z|\le W$ and of the points $x$ with $\pm z>W$ and
\[
 G^\pm_{\mathsf a}(x):=(A^\pm)^{-1}(x-\mathsf t^\pm-\mathsf a)+\chi\Big(\frac{|z|-W}T\Big)\mathsf s^\pm_{\mathsf a}(x)\in L_3 ;
\]
outside the columns over the squares of $\mathcal T$ it consists of the points of $X_0$. Since $X+\mathsf a$ is the lattice $A^\pm L_3+\mathsf t^\pm+\mathsf a$ on $\{\pm z\ge W/2\}$, the description by $G^\pm_{\mathsf a}$ holds over $\mathsf T_{\mathsf a}$ for all $\pm z\ge W/2$, with $\chi=0$ up to the height $W+T/4$; and for $\pm z\ge W+3T/4$, where $G^\pm_{\mathsf a}=(\tilde A^\pm)^{-1}(\cdot-\hat{\mathsf t}^\pm)+\mathsf p^\pm_{\mathsf a}$, the set $X''$ is the lattice $\tilde A^\pm L_3+\hat{\mathsf t}^\pm$, over the whole plane, with $G^\pm_{\mathsf a}-G^\pm_{\mathsf a'}\in L_3$ there. The \emph{walls} are the parts at the heights $|z|\le W+T+b$ of the vertical planes over the sides of the squares of $\mathcal T$. Let $X'$ be the set of the points of $X''$ at distance at least $b$ from all walls, $\mathsf F$ a maximal set of points at distance at least $3b$ from one another and from $X'$, and
\[
 \hat X=X'\cup\mathsf F,\qquad\hat W=2(W+T+5b).
\]
Let $\mathsf N$ be the union of the set of the points within $3b$ of the walls and of the set of the points with $|z|<2b$ that lie outside the columns over the squares of $\mathcal T$.

\emph{$\hat X$ is a competitor.} Let $\mathsf C_{\mathsf a}$ be the convex set of the points at horizontal distance at most $L$ from $\mathsf T_{\mathsf a}$. On $\mathsf C_{\mathsf a}$ we have $|\mathsf s^\pm_{\mathsf a}|\le b+3$ at the heights $W\le\pm z\le W+T+b$, hence $|DG^\pm_{\mathsf a}-(A^\pm)^{-1}|\le\vartheta+C/T$ everywhere. So for $T\ge T_0$ and $\vartheta\le\vartheta_0$ the map $G^\pm_{\mathsf a}$ changes the distances on $\mathsf C_{\mathsf a}$ by factors between $\frac78$ and $1+\vartheta+C/T$; two points of $X''$ over one square, at the heights $\pm z\ge W/2$, are at distance at least $b(1+\vartheta+C/T)^{-1}\ge q_*$; and every ball $B(y,b)\subset\mathsf C_{\mathsf a}$ contains a point with $G^\pm_{\mathsf a}\in L_3$, because its image contains the ball of radius $\frac78b$ about $G^\pm_{\mathsf a}(y)$, as in the proof of \cref{lem:p3-rows}(d); $X+\mathsf a$ is $q_*$-separated and $2b$-covering; and $X_0$ is $b$-separated. Let $p,p'\in X'$ lie over different squares, or one of them over a square and the other outside the columns. If the segment between them crosses the vertical planes over the sides at heights $|z|\le W+T+b$ only, it meets a wall when it leaves the region of $p$ and when it enters that of $p'$, and $|p-p'|\ge2b$. Otherwise one of the points lies at a height $|z|>W+T+b$, and either both belong to the same lattice $\tilde A^\pm L_3+\hat{\mathsf t}^\pm$, or their heights differ by more than $T/4$. So $X'$ is $q_*$-separated, and $\hat X$ is $q_*$-separated and $3b$-covering by \cref{lem:p3-rows}(b). Next, $\mathsf F\subset\mathsf N$. Indeed, let $y\notin\mathsf N$. If $|z_y|\le W+T+b$, the point $y$ has horizontal distance larger than $3b$ from the sides of the squares, so the point of $X''$ within $2b$ of $y$ which the covering property of the set of its region provides, namely of $X+\mathsf a$ if $|z_y|\le W$, of $\{G^\pm_{\mathsf a}\in L_3\}$ if $|z_y|>W$, or of a lattice of $X_0$ if $|z_y|\ge2b$ outside the columns, lies in the same region and at distance larger than $b$ from the walls; it belongs to $X'$. If $|z_y|>W+T+b$, a point of the lattice $\tilde A^\pm L_3+\hat{\mathsf t}^\pm$ within $b/\sqrt2$ of $y$ has distance larger than $2b$ from the walls and belongs to $X'$. In both cases $y\notin\mathsf F$. Consequently $\hat X\setminus\mathsf N=X''\setminus\mathsf N$, the set $\hat X$ coincides with $\tilde A^\pm L_3+\hat{\mathsf t}^\pm$ on $\{\pm z>W+T+4b\}$, and it is a competitor for $(\tilde c^-,\tilde c^+,\nu;\mathsf L,\hat W)$ in the axes of $\mathsf S$, with the net bounds $(q_*,3b)$.

\emph{Its cost.} Let $\hat{\mathsf S}=\mathsf S\times[-\hat W,\hat W)$, and for a site $x_i\in\hat X$ let $\mathsf d_i$ be its distance from the walls. The rows are bounded. We divide the sites of $\hat X$ in $\hat{\mathsf S}$ into five groups.

\emph{1. Sites in $\mathsf N$.} The walls of one square have area at most $CL(W+T+1)$, and the part of $\mathsf S$ outside the squares of $\mathcal T$ lies within $2L$ of the boundary of $\mathsf S$ and has area at most $C\mathsf LL$. So there are at most $C|\mathcal T|L(W+T+1)+C\mathsf LL$ such sites.

\emph{2. Cores.} Let $x_i\in\hat X\setminus\mathsf N$ lie in $\mathsf T_{\mathsf a}\times[-W,W)$. In the ball of radius $\rho_i=\min\{\mathsf d_i-3b,\,W+T/4-|z_i|\}$ about $x_i$ the set $\hat X$ coincides with $X+\mathsf a$: the ball stays over the square, outside $\mathsf N$, and at heights at most $W+T/4$. By \cref{lem:p3-rows}(a),
\[
 w_i(\hat X)\le w_i(X+\mathsf a)+C(1+\mathsf d_i-3b)^{3-s}+C\big(1+W+T/4-|z_i|\big)^{3-s}.
\]
The sites of $X+\mathsf a$ in $\mathsf T_{\mathsf a}\times[-W,W)$ have the rows of $X$ in $P_{L,W}$, with the sum $uL^2$; those of them that lie in $\mathsf N$ number at most $CL(W+1)$. The sites over the square with $\mathsf d_i<3b+2R$ and $|z_i|\le W$ number at most $CL(W+1)R$, for $R\ge1$. Hence the rows of this group add up to at most
\begin{align*}
 uL^2+CL(W+1)&+CL(W+1)\sum_RR\cdot R^{3-s}+CL^2\sum_{j\ge0}\big(1+T/4+j\big)^{3-s}\\
 &\le uL^2+CL(W+1)+CL^2T^{4-s}.
\end{align*}

\emph{3. Strips.} Let $x_i\in\hat X\setminus\mathsf N$ lie over $\mathsf T_{\mathsf a}$ with $W\le\pm z_i<W+T$, and $D_i=\min\{\mathsf d_i-3b,W/2\}$. A ball about $x_i$ of radius $D_i$ does not meet $\mathsf N$ and lies in $\{\pm z\ge W/2\}$; it can leave the column over $\mathsf T_{\mathsf a}$ only at heights above $W+T+b$, where $\hat X$ is the lattice $\tilde A^\pm L_3+\hat{\mathsf t}^\pm=\{G^\pm_{\mathsf a}\in L_3\}$. So the sites in this ball are exactly the points with $G^\pm_{\mathsf a}\in L_3$. On this ball, which lies in $\mathsf C_{\mathsf a}$, the map $G^\pm_{\mathsf a}$ is smooth and bi-Lipschitz with the constant $2$, with $|DG^\pm_{\mathsf a}-(A^\pm)^{-1}|\le\vartheta+C/T$ and $|D^2G^\pm_{\mathsf a}|\le C/T^2+C\vartheta/T$. If $D_i\ge1$, \eqref{eq:p3-newpatch} gives
\[
 |w_i|\le C\big\{T^{-2}+\vartheta^2+\vartheta/T+(1+\mathsf d_i-3b)^{3-s}+W^{3-s}\big\}.
\]
There are at most $CL^2T$ such sites over one square, and at most $CLTR$ of them with $\mathsf d_i<3b+2R$. Since $T\vartheta\le1$, the rows of this group, for one square, add up to at most $CL^2/T+CL^2\vartheta+CLT+CL^2TW^{3-s}$.

\emph{4. Sites above the strips.} Let $x_i\in\hat X\setminus\mathsf N$ lie over $\mathsf T_{\mathsf a}$ with $W+T\le\pm z_i<\hat W$. Then $\hat X$ coincides with the lattice $\tilde A^\pm L_3+\hat{\mathsf t}^\pm$ in the ball of radius $\max\{\mathsf A_i,\min\{\mathsf d_i-3b,\mathsf C_i\}\}$ about $x_i$, where $\mathsf A_i=|z_i|-W-T-4b$ and $\mathsf C_i=|z_i|-W-3T/4\ge T/4$. Its row is at most $C(1+\mathsf C_i)^{3-s}$ if $\mathsf d_i-3b\ge\mathsf C_i$, and at most $C(1+\max\{\mathsf A_i,\mathsf d_i-3b\})^{3-s}$ otherwise. The first bounds add up to at most $CL^2T^{4-s}$ for one square. The second add up to at most $CL$: there are at most $CLR$ sites with $\mathsf A_i\le0$ and $\mathsf d_i<3b+2R$, and at most $CLR^2$ sites with $0<\mathsf A_i<2R$ and $\mathsf d_i<3b+2R$.

\emph{5. Sites outside the columns.} Let $x_i\in\hat X\setminus\mathsf N$ lie over $\mathsf S$ but over no square of $\mathcal T$; then $|z_i|\ge2b$, and $\hat X$ coincides with a lattice in the ball of radius $\min\{|z_i|-2b,\max\{\mathsf d_i-3b,\mathsf A_i\}\}$ about $x_i$. Its row is at most $C(1+|z_i|-2b)^{3-s}+C(1+\max\{\mathsf d_i-3b,\mathsf A_i\})^{3-s}$. The first terms add up to at most $C\mathsf LL$. The sides of the squares which bound this region have total length at most $C\mathsf L$; so the second terms add up to at most $C\mathsf L(W+T+1)$, as in the groups 2 and 4.

\emph{Conclusion.} We have $|\mathcal T|L^2\le\mathsf L^2$, $\mathsf L^2-|\mathcal T|L^2\le C\mathsf LL$, and $u\ge-C/k$ by (b); so $|\mathcal T|uL^2\le u\mathsf L^2+C\mathsf LL$. Adding the five groups and dividing by $\mathsf L^2$,
\begin{equation}\label{eq:p3-newtile}
 \frac{w(\hat X;\hat{\mathsf S})}{\mathsf L^2}\le u+C\Big(\frac{W+T+1}L+\frac1T+T^{4-s}+TW^{3-s}+\vartheta+\frac{L+W+T}{\mathsf L}\Big).
\end{equation}

\emph{Independence of the axes.} Write $\tau(e)$ for the tension defined with the tangential axes $e=(e_1,e_2)$, and let $e'$ be other axes. Given $k\ge T_0$, choose $X$ as above in the axes $e$ with $u\le S^k_{q_*,Q_*}(e)+1/k\le\tau(e)+1/k$, and apply the construction with $T=W$, $\tilde A^\pm=A^\pm$ and $\vartheta=0$ to squares $\mathsf S$ in the axes $e'$. The competitor $\hat X$ is admitted in the cell problem with the axes $e'$, the net bounds $(q_*,3b)$ and the index $k'=\lfloor\hat W\rfloor\ge k$ as soon as $\mathsf L\ge k'\hat W$. Letting $\mathsf L\to\infty$ in \eqref{eq:p3-newtile},
\[
 S^k_{q_*,3b}(e')\le S^{k'}_{q_*,3b}(e')\le u+C\Big(\frac{2W+1}L+\frac1W+2W^{4-s}\Big)\le\tau(e)+\frac Ck .
\]
By (a) the left-hand side tends to $\tau(e')$ as $k\to\infty$. So $\tau(e')\le\tau(e)$, and by symmetry the two are equal.

\emph{Rotations and exchange.} If $X$ is a competitor for $(c^-,c^+,\nu)$ in the axes $e_1,e_2$ and $O$ is a rotation, then $OX$ is a competitor for $(Oc^-,Oc^+,O\nu)$ in the axes $Oe_1,Oe_2$, with the same cost. The rotation $(x_1,x_2,z)\mapsto(x_2,x_1,-z)$ exchanges the two half-spaces; so a competitor $X$ for $(c^-,c^+,\nu;L,W)$ in the axes $e_1,e_2$ is one for $(c^+,c^-,-\nu;L,W)$ in the axes $e_2,e_1$. The two costs differ only by the rows of the sites at the heights $\pm W$, which lie on the boundary of the column; these are lattice sites with rows at most $CW^{3-s}$, at most $CL^2$ in number. With the independence of the axes this gives the two invariances.

\emph{Continuity in the traces.} Let $\theta^\pm=\dG(c^\pm,\tilde c^\pm)$ and $\mathsf l^\pm=1/\theta^\pm$, and let $X$ be a competitor for $(c^-,c^+,\nu;L,W)$ with the bounds $(q_*,Q_*)$ and the cost $u$, where $L,W\ge k$, $W/L\le1/k$, and $k$ is so large that $k\ge64\mathsf D_0$ and $k\ge\mathsf l^\pm$ whenever $0<\theta^\pm\le\theta_0$. If $\theta^+>0$, let $X^+$ be the configuration of (c), small or large angles, for the lower lattice $A^+L_3+\mathsf t^+$ of $X$ and an upper lattice of the class $\tilde c^+$, placed with its plane at the height $2W$; the construction of (c) applies with $\Delta$ affine. It coincides with $A^+L_3+\mathsf t^+$ on $\{z\le2W-4\mathsf D_0\}$ and with a lattice of the class $\tilde c^+$ on $\{z\ge2W+\mathsf l^+/16\}$, respectively on $\{z\ge2W+2b\}$. If $\theta^+=0$ let $X^+=A^+L_3+\mathsf t^+$. Define $X^-$ in the same way, with the upper lattice $A^-L_3+\mathsf t^-$ of the construction reached at the height $-2W$. Let $\tilde X$ consist of the points of $X$ with $|z|\le W$, of $X^+$ with $z>W$ and of $X^-$ with $z<-W$. On $\{W/2\le\pm z\le2W-4\mathsf D_0\}$ the three sets coincide with the lattices of $X$; so $\tilde X$ is $\frac12b$-separated and $2b$-covering, and it is a competitor for $(\tilde c^-,\tilde c^+,\nu;L,6W)$. By \cref{lem:p3-rows}(a) its rows at the sites with $|z|\le W$ differ from those of $X$ by at most $CW^{3-s}$, the rows of the sites with $W<|z|\le\frac32W$ are at most $CW^{3-s}$, and the rows of the sites with $\pm z>\frac32W$ differ from those of $X^\pm$ by at most $CW^{3-s}$. With \eqref{eq:p3-RScost} for $X^\pm$, respectively the bound for large angles,
\[
 \frac{w(\tilde X;[0,L)^2\times[-6W,6W))}{L^2}\le u+C\sum_\pm\omega(\theta^\pm)+CW^{4-s}.
\]
Hence $S^{\lfloor k/6\rfloor}_{b/2,2b}(\tilde c^-,\tilde c^+,\nu)\le S^k_{q_*,Q_*}(c^-,c^+,\nu)+C\sum_\pm\omega(\theta^\pm)+Ck^{4-s}$, and $k\to\infty$ gives, by (a), $\tau_{3,s}(\tilde c^-,\tilde c^+,\nu)\le\tau_{3,s}(c^-,c^+,\nu)+C\sum_\pm\omega(\theta^\pm)$. The roles can be exchanged.

\emph{Continuity in the normal.} Let $O$ be the rotation by the angle $\angle(\nu,\tilde\nu)$ with $O\nu=\tilde\nu$. Then $\tau_{3,s}(\tilde c^-,\tilde c^+,\tilde\nu)=\tau_{3,s}(O^{-1}\tilde c^-,O^{-1}\tilde c^+,\nu)$, and $\dG(c^\pm,O^{-1}\tilde c^\pm)\le\dG(c^\pm,\tilde c^\pm)+\angle(\nu,\tilde\nu)$, because $\dG(O^{-1}\tilde c,\tilde c)$ is at most the angle of $O$. The estimate follows from the continuity in the traces and the subadditivity of $\omega$.
\end{proof}
\checked{The statements are those of \cite[Sect.~5]{OKU}; the proofs are written out here in full. (a) is an application of \cref{lem:p3-reduction}; (b) uses \cref{thm:p3-W} and \cref{cor:p3-I3}(a); (c) is the construction of Read and Shockley \cite{RS}, in which the two label maps are matched on tiles of side $1/\theta$ and the mismatch is spread over a wedge above the grid, with the count $\sum_{R\le\mathsf l}R^2\mathsf l^{-1}R^{-2}\le C\log(e\mathsf l)/\mathsf l$; (d) is a tiling argument, written so that the exterior lattices may be rotated by a small angle $\vartheta$; this is used in \cref{lem:p3-templates}. The filler in (d) is taken at the distance $3b$, larger than the covering bound $2b$ of the pieces, so that no point is added away from the cuts. The source takes the height $T=\sqrt L$ for the transition strips; this does not make the term $TW^{3-s}$ small when $L$ is much larger than $W^{2(s-3)}$, and $T=W$ is used here.}
\begin{lemma}[Uniform templates \stR]\label{lem:p3-templates}
Let $s\ge s_0$. For every integer $k\ge1$ there are $L,W\ge k$ with $W/L\le1/k$ such that for every pair of classes $c^\pm$, every unit vector $\nu$ and every choice of the tangential axes there is a competitor for $(c^-,c^+,\nu;L,W)$ with the net bounds $(q_*,3b)$ and with cost at most $\tau_{3,s}(c^-,c^+,\nu)+C/k$. The constant $C$ depends only on $s$.
\end{lemma}
\begin{proof}
We may assume $k\ge T_0$ and $k\ge1/\vartheta_0$, in the notation of the tiling construction in the proof of \cref{prop:p3-tension}(d). A \emph{datum} is a triple $\mathsf d=(c^-,c^+,\nu)$; the data form a compact space $\mathcal D$, on which $\tau_{3,s}$ is continuous. For each datum $\mathsf d_0=(c_0^-,c_0^+,\nu_0)$ choose a competitor $X_0$ for $(\mathsf d_0;L_0,W_0)$ with the bounds $(q_*,Q_*)$, $L_0,W_0\ge k$, $W_0/L_0\le1/k$, and with cost $u_0\le\tau_{3,s}(\mathsf d_0)+1/k$ (\cref{prop:p3-tension}(a)). Let $\vartheta(\mathsf d_0)=1/(L_0+2W_0)\le\vartheta_0$, and let $\mathcal V(\mathsf d_0)$ be the open set of the data $\mathsf d=(c^-,c^+,\nu)$ with
\[
 \angle(\nu,\nu_0)<\tfrac14\vartheta(\mathsf d_0),\qquad\dG(c^\pm,c_0^\pm)<\tfrac14\vartheta(\mathsf d_0),\qquad\tau_{3,s}(\mathsf d_0)<\tau_{3,s}(\mathsf d)+\tfrac1k .
\]
Let $\mathsf d\in\mathcal V(\mathsf d_0)$, and let $O$ be the rotation by the angle $\angle(\nu_0,\nu)$ with $O\nu_0=\nu$. Then $OX_0$ is a competitor for $(Oc_0^-,Oc_0^+,\nu;L_0,W_0)$ with the cost $u_0$, and $\dG(Oc_0^\pm,c^\pm)<\frac12\vartheta(\mathsf d_0)$, because $\dG(Oc,c)$ is at most the angle of $O$; so the classes $c^\pm$ have representatives $\tilde A^\pm$ whose distance from the representatives $OA_0^\pm$ of the lattices of $OX_0$ is at most $\sqrt2$ times the angle between them, hence less than $\vartheta(\mathsf d_0)$. The tiling construction with $T=W_0$, for which $\vartheta\,(L_0+W_0+T)\le1$, gives for every large $\mathsf L$ and for arbitrary tangential axes of the large square a competitor for $(\mathsf d;\mathsf L,\hat W_0)$, $\hat W_0=2(2W_0+5b)$, with the bounds $(q_*,3b)$ and, by \eqref{eq:p3-newtile}, with cost at most
\[
 u_0+C\Big(\frac{2W_0+1}{L_0}+\frac1{W_0}+2W_0^{4-s}+\vartheta(\mathsf d_0)+\frac{L_0+2W_0}{\mathsf L}\Big)\le\tau_{3,s}(\mathsf d)+\frac Ck+C\,\frac{L_0+2W_0}{\mathsf L}.
\]
By compactness finitely many sets $\mathcal V(\mathsf d_1),\dots,\mathcal V(\mathsf d_n)$ cover $\mathcal D$. Let $W=\max_j\hat W_j$ and $L=k\max\{W,\max_j(L_j+2W_j)\}$. For $\mathsf d\in\mathcal V(\mathsf d_j)$ the competitor for $(\mathsf d;L,\hat W_j)$ just constructed is also a competitor for $(\mathsf d;L,W)$; its cost increases at most by the rows of the lattice sites at the heights $\hat W_j\le|z|<W$, divided by $L^2$, which is at most $Ck^{4-s}$ by \cref{lem:p3-rows}(a).
\end{proof}

\subsection{The upper bound}\label{sec:p3-upper}
Throughout this subsection and the next four (\cref{sec:p3-gridfield,sec:p3-leaves,sec:p3-gridrows,sec:p3-count}), $M$ is the manifold of \cref{thm:p3-plate} with one of its two distances, $A$ is its volume, $N$ the number of sites, $h=(A/N)^{1/3}$ and $H=1/h$. A length \emph{in spacings} is a length multiplied by $H$; rows are in spacing units, and they are defined by \eqref{eq:p3-row} with this $h$ for every finite set of sites, whatever the number of its points. Constants $C$ depend on $M$, on the embedding, on $s$ and on the atlas fixed below; they do not depend on $N$, and they do not depend on the further data unless this is indicated.
\begin{proposition}[Recovery \stR, given \cref{thm:p3-W}]\label{prop:p3-upper}
Let $s\ge s_0$. For every $U\in\cA_3(M)$ with $\int_{J_U}\omega(\theta_U)\,\dd\HH^2<\infty$ there are sets $X_N\subset M$ of exactly $N$ points, for all large $N$, which are $\frac12b$-separated and $4b$-covering in spacing units, such that
\[
 \limsup_{N\to\infty}h^2\sum_iw_i(X_N)\le\int_{J_U}\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2 ,
\]
and such that the observed orientation fields of the sets $X_N$ \textup{(\cref{sec:p3-measured})} converge to $U$ in $L^1(M)$, that is, $\int_M\dG(U(X_N),U)\,\dd\Vol\to0$. If $M$ is a flat torus, the sets can be chosen such that, in addition, the observed orientation fields of their periodic lifts, taken as flat configurations in $\R^3$ \textup{(\cref{sec:p3-flatlower})}, converge to the lift of $U$ in $L^1$ on bounded sets, whatever choices are made in the definition of the observed orientation of the lift.
\end{proposition}
The construction has three sizes: a coarse grid of side $r$, which is sent to zero last; \emph{leaves} of side $\ell\asymp H^{-3/10}$; and \emph{templates} of the cell problem, of side $L/H$. The proof is divided into two statements. \Cref{lem:p3-gridfield} replaces $U$ by a field that is given by finitely many samples and by the dyadic transport of \cref{lem:dyadic}, with almost the same energy on the coarse faces. \Cref{prop:p3-gridparticles} constructs the particles for such a field. For the energy the dependence on \cref{thm:p3-W} is only through the lower bound $S^k_{q_*,Q_*}\ge-C/k$ of \cref{prop:p3-tension}(b), which enters \cref{lem:p3-templates}; for the convergence of the observed fields the theorem enters also through the definition of the observed orientation (\cref{lem:p3-strained}).

\paragraph{Charts} Fix finitely many orientation preserving diffeomorphisms $y_\kappa$ of open sets $W_\kappa\subset M$ onto open subsets of $\R^3$, which extend smoothly with their inverses to the closures, and open cubes $Q_\kappa$ whose closures lie in $y_\kappa(W_\kappa)$, such that the sets $y_\kappa^{-1}(\frac12Q_\kappa)$ cover $M$, where $\lambda Q$ is the concentric cube of $\lambda$ times the side, and such that in the coordinates $y_\kappa$ the metric lies between $\frac9{10}$ and $\frac{10}9$ times the Euclidean one as a quadratic form. A \emph{chart} is a map $y=\mathsf A(y_\kappa-\mathsf a)$ on an open subset of some $W_\kappa$, with a vector $\mathsf a$ and a linear map $\mathsf A$ of positive determinant, in whose coordinates the metric lies between $\frac12$ and $2$ times the Euclidean one. Then lengths in the coordinates and in $M$ differ by factors at most $\sqrt2$, wherever the segments or the shortest paths in question lie in the chart. A chart carries the orthonormal frame obtained from the coordinate vector fields $b_j=\partial/\partial y_j$ by the Gram--Schmidt process, so that it is a frame chart in the sense of \cref{sec:fields}; the maps $\mathsf A$ range in a compact set of invertible matrices, so all charts have uniformly bounded derivatives, and the curvature matrices $F_{ij}$ of \cref{sec:local} are bounded by a constant $K$ in all of them. We write
\[
 J=\sqrt{\det g},\qquad b^j=\nabla y_j,\qquad n_j=b^j/|b^j|
\]
for the volume density, the gradients of the coordinates and the unit normals of the coordinate planes. A plane $\{y_j=\text{const}\}$ has the area element $J|b^j|$ in the remaining two coordinates, and a surface with unit normal $\nu$ is projected along the $j$-th axis with the Jacobian $|g(\nu,b_j)|/J$: indeed $\dd y_j\wedge\dd y'=J^{-1}\mathrm{vol}_g$ for the remaining coordinates $y'$, so that $|\dd y'(\tau_1,\tau_2)|=J^{-1}|\mathrm{vol}_g(b_j,\tau_1,\tau_2)|=J^{-1}|g(b_j,\nu)|$ for an orthonormal basis $\tau_1,\tau_2$ of the tangent plane. For a point $z$, a class or a frame $\mathsf c$ at $z$ and a point $x$ such that the coordinate segment from $z$ to $x$ lies in the chart, $P_{z\to x}\mathsf c$ is the parallel transport along this segment.

\paragraph{Tree frames} Let $r_0\in(0,1]$ be so small that $3Kr_0^2\le1$. Let $Z$ be a closed cube of side $r\le r_0$ in the coordinates of a chart, and $\mathsf b$ a frame at its centre. For $g\ge0$ the \emph{cubes of generation $g$} are the $8^g$ closed cubes of side $r2^{-g}$ obtained by repeated bisection of $Z$; $c_Q$ is the centre of a cube $Q$. As in the proof of \cref{lem:dyadic} let
\begin{gather*}
 \mathsf f_Z=\mathsf b,\qquad\mathsf f_{Q'}=P_{c_Q\to c_{Q'}}\mathsf f_Q\ \text{ for a child $Q'$ of $Q$},\\
 \mathsf f^g=P_{c_Q\to\,\cdot}\,\mathsf f_Q\ \text{ on a cube $Q$ of generation $g$}.
\end{gather*}
The estimate \eqref{eq:dy2} is proved there for the frames: for $g\le g'$ and $x$ in a cube of generation $g'$,
\begin{equation}\label{eq:p3-tree}
 |\mathsf f^{g'}(x)-\mathsf f^g(x)|\le C_0K\,(r2^{-g})^2,
\end{equation}
for the matrices of the frames in the frame of the chart, on the two cubes that contain $x$. A \emph{dyadic plane} of $Z$ is a coordinate plane that contains a face of a cube of some generation. At a point $x\in Z$ which lies on no dyadic plane, or on exactly one and then for each of the sides of this plane that belong to $Z$, the frames $\mathsf f^g(x)$ converge to a frame $\mathsf f^\infty(x)$ with $|\mathsf f^\infty-\mathsf f^g|\le C_0K(r2^{-g})^2$. If $\mathsf b$ is multiplied from the right by an element of $G_3$, so are all these frames; so the classes of $\mathsf f^g$ and $\mathsf f^\infty$ depend only on the class of $\mathsf b$.

\paragraph{Coarse structures} A \emph{coarse structure} consists of the following data.
\begin{enumerate}[label=\textup{(S\arabic*)},nosep]
\item \emph{Regions}: finitely many pairwise disjoint open sets $R_\iota\subset M$ whose closures cover $M$, each with a chart $y_\iota$ defined on a neighbourhood of $\overline R_\iota$. The \emph{seams} are the points of $\mathcal S_0=\bigcup_\iota\partial R_\iota$.
\item A grid size $r\in(0,r_0]$ and offsets $a_\iota\in\R^3$. The \emph{coarse cubes} of $R_\iota$ are the closed cubes $Z=y_\iota^{-1}\big(a_\iota+r(\mathsf m+[0,1]^3)\big)$, $\mathsf m\in\Z^3$, that meet $\overline R_\iota$; it is required that they lie in the domain of $y_\iota$. The \emph{cells} are the sets $Z\cap R_\iota$.
\item A class $\mathsf b_Z$ of frames at the centre of every coarse cube $Z$.
\end{enumerate}
The \emph{coarse faces} are the points of $\mathcal S=\mathcal S_0\cup\bigcup_\iota\big(\overline R_\iota\cap\bigcup_Z\partial Z\big)$, the inner union over the coarse cubes of $R_\iota$; the second set is the part in $\overline R_\iota$ of the planes of the grid of $R_\iota$. Every coarse cube carries the classes of the tree frames started with $\mathsf b_Z$; we write $\mathsf c^g_Z$ and $\mathsf c^\infty_Z$ for the classes of $\mathsf f^g$ and $\mathsf f^\infty$. For $m\ge0$ the \emph{leaves of level $m$} are the cubes of generation $m$ of the coarse cubes, their side is $\ell_m=r2^{-m}$, the \emph{fine faces of level $m$} are the faces of the leaves that lie in no face of their coarse cube, and $\mathcal P_m$ is the union of all fine faces of level $m$. The structure is \emph{regular} if:
\begin{enumerate}[label=\textup{(R\arabic*)},nosep]
\item $\mathcal S$ is the union of finitely many compact sets $S_\alpha$, each contained in an embedded surface $\tilde S_\alpha$ of class $C^2$, such that the relative boundary of $S_\alpha$ in $\tilde S_\alpha$ and the sets $S_\alpha\cap S_{\alpha'}$, $\alpha\ne\alpha'$, are $\HH^2$-null; and every dyadic plane of a coarse cube of $R_\iota$ meets $\partial R_\iota$ in an $\HH^2$-null set.
\item For every $\mathsf R>0$ the area of the set of the points of $\mathcal S$ within the distance $\mathsf R\,\ell_m^{10/3}+\ell_m^{4/3}$ of $\mathcal P_m$ tends to zero as $m\to\infty$.
\item The number of the coarse cubes is at most $4A/r^3$.
\end{enumerate}
Let $\mathcal S_{\rm reg}$ be the set of the points of $\mathcal S$ that lie in exactly one of the sets $S_\alpha$ and in its relative interior in $\tilde S_\alpha$. It is relatively open in $\mathcal S$, $\HH^2(\mathcal S\setminus\mathcal S_{\rm reg})=0$, and near a point $x\in\mathcal S_{\rm reg}$ the set $\mathcal S$ coincides with the surface $\tilde S_\alpha$, which has two sides. By \textup{(R1)}, at $\HH^2$-almost every such point each side belongs to one cell and carries a class $\mathsf c^\infty_Z(x)$; let $\mathsf c^1(x)$, $\mathsf c^2(x)$ be these two classes and $\nu(x)$ the unit normal that points from the first side to the second. The \emph{coarse energy} of the structure is
\[
 I_{\rm c}=\int_{\mathcal S}\tau_{3,s}(\mathsf c^1,\mathsf c^2,\nu)\,\dd\HH^2 ,
\]
which does not depend on the numbering of the sides, by \cref{prop:p3-tension}(d).
\begin{lemma}[Sampled fields \stR]\label{lem:p3-gridfield}
Let $U\in\cA_3(M)$ with $\int_{J_U}\omega(\theta_U)\,\dd\HH^2<\infty$, and $\epsilon>0$. There is a regular coarse structure with $r\le\epsilon$ and
\[
 I_{\rm c}\le\int_{J_U}\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2+\epsilon,\qquad\int_M\dG(U_{\mathfrak S},U)\,\dd\Vol\le\epsilon,
\]
where $U_{\mathfrak S}$ is the \emph{field of the structure}: the field of classes which is equal to $\mathsf c^\infty_Z$ on the cell of every coarse cube $Z$; it is defined almost everywhere.
\end{lemma}
\begin{proposition}[Particles for a coarse structure \stR, given \cref{thm:p3-W}]\label{prop:p3-gridparticles}
Let $s\ge s_0$. For every regular coarse structure there are sets $X_N\subset M$ of exactly $N$ points, for all large $N$, which are $\frac12b$-separated and $4b$-covering in spacing units, with
\[
 \limsup_{N\to\infty}h^2\sum_iw_i(X_N)\le I_{\rm c}+C\,r\log(e/r),\qquad\lim_{N\to\infty}\int_M\dG\big(U(X_N),U_{\mathfrak S}\big)\,\dd\Vol=0,
\]
where $C$ does not depend on the structure, and $U(X_N)$ is the observed orientation field of $X_N$. If $M$ is a flat torus, the second relation holds also for the observed orientation fields of the periodic lifts of the sets $X_N$, taken as flat configurations in $\R^3$, on every translate of a fundamental domain and uniformly in the choices made in their definition.
\end{proposition}
\begin{proof}[Proof of \cref{prop:p3-upper}]
For $j\ge1$ let $\mathfrak S_j$ be a coarse structure as in \cref{lem:p3-gridfield} for $\epsilon=1/j$, and $X^{(j)}_N$, $N\ge N_j$, the sets of \cref{prop:p3-gridparticles} for it. The function $t\mapsto t\log(e/t)$ increases on $(0,1]$; so we may assume that $N_j$ increases with $j$ and that $h^2\sum_iw_i(X^{(j)}_N)\le I_{\rm c}(\mathfrak S_j)+Cj^{-1}\log(ej)+j^{-1}$ and $\int_M\dG(U(X^{(j)}_N),U_{\mathfrak S_j})\le j^{-1}$ for $N\ge N_j$. Put $X_N=X^{(j)}_N$ for $N_j\le N<N_{j+1}$; then $\int_M\dG(U(X_N),U)\le2/j$ for these $N$. On a flat torus we require in addition that the fields of the lifts are within $j^{-1}$ of the lift of $U_{\mathfrak S_j}$ for $N\ge N_j$, in $L^1$ on every translate of a fundamental domain and for all choices made in their definition.
\end{proof}

\subsection{Sampled fields: proof of \texorpdfstring{\cref{lem:p3-gridfield}}{the lemma on sampled fields}}\label{sec:p3-gridfield}
Let $\bar\omega(t)=\omega(\min\{t,\pi\})$; it is nondecreasing, concave and subadditive on $[0,\infty)$, and $\bar\omega\le\pi$. By \cref{prop:p3-tension}(c),(d), with a constant $C_\tau$,
\begin{equation}\label{eq:p3-taumod}
\begin{gathered}
 \tau_{3,s}(\mathsf c^-,\mathsf c^+,\nu)\le C_\tau\,\omega(\dG(\mathsf c^-,\mathsf c^+)),\\
 \big|\tau_{3,s}(\tilde{\mathsf c}^-,\tilde{\mathsf c}^+,\tilde\nu)-\tau_{3,s}(\mathsf c^-,\mathsf c^+,\nu)\big|\le C_\tau\Big(\sum_\pm\omega(\dG(\mathsf c^\pm,\tilde{\mathsf c}^\pm))+\omega(\angle(\nu,\tilde\nu))\Big),
\end{gathered}
\end{equation}
and $\tau_{3,s}$ is invariant under isometries between oriented Euclidean spaces, in particular under parallel transport. Let $\mu=\omega(\theta_U)\,\HH^2\res J_U$, a finite measure, and for $\beta>0$ let $J_\beta=J_U\cap\{\theta_U\ge\beta\}$; then $\HH^2(J_\beta)\le\mu(M)/\omega(\beta)$. The traces $U^\pm$ are ordered so that $\nu_U$ points from the side of $U^-$ to the side of $U^+$.

\emph{Slicing.} Let $y$ be a chart and $j\in\{1,2,3\}$. As in the proof of \cref{thm:loop}(a), with a frame that is parallel along the lines parallel to the $j$-th axis, \ref{bv:slice} shows: on almost every such line the points of $J_U$ form a countable set, the traces of $U$ exist at these points, $\sum\theta_U$ over the points of $J_U$ in a compact segment is finite, and in a frame that is parallel along the line the field $U$ agrees almost everywhere with a class-valued pure jump function, whose atoms are the points of $J_U$ and whose one-sided limits there are the traces of $U$. For such a line, and for points $z<z'$ of it which are no atoms and at which $U$ is the value of this function, \cref{lem:path}(c) and the properties of $\bar\omega$ give
\begin{equation}\label{eq:p3-linejumps}
 \bar\omega\big(\dG(P_{z\to x}U(z),P_{z'\to x}U(z'))\big)\le\sum_{p\in J_U\cap(z,z')}\omega(\theta_U(p))\qquad\text{for every point $x$ of the line},
\end{equation}
and the same holds if $z$ or $z'$ is replaced by an atom and $U$ by its trace on the side of the interval.

\emph{Step 1: the parameters.} Let $\epsilon_1>0$. Choose $\beta\in(0,1)$ with $\mu(J_U\setminus J_\beta)\le\epsilon_1$, and then $\delta\in(0,\frac1{10})$ with $(\delta+\omega(C_*\delta))\,\HH^2(J_\beta)\le\epsilon_1$, where $C_*$ is the constant of Step~5.

\emph{Step 2: pieces of the atlas.} For $\lambda_\kappa\in(\frac12,1)$ let
\[
 P_\kappa=y_\kappa^{-1}(\lambda_\kappa Q_\kappa)\setminus\bigcup_{\kappa'<\kappa}y_{\kappa'}^{-1}\big(\overline{\lambda_{\kappa'}Q_{\kappa'}}\big).
\]
These sets are open and pairwise disjoint, their closures cover $M$, and their boundaries lie in the images $\Sigma_\kappa$ of the boundaries of the cubes $\lambda_\kappa Q_\kappa$. The set $J_U$ is $\sigma$-finite for $\HH^2$, and for fixed $\kappa$ the surfaces $\Sigma_\kappa$ are disjoint for different $\lambda_\kappa$; so the numbers $\lambda_\kappa$ can be chosen, one after the other, such that $\HH^2(J_U\cap\Sigma_\kappa)=0$ and $\HH^2(\Sigma_\kappa\cap\Sigma_{\kappa'})=0$ for $\kappa'<\kappa$.

\emph{Step 3: aligned balls.} The set $J_\beta$ is countably $\HH^2$-rectifiable and has finite measure, so $\mu_\beta=\HH^2\res J_\beta$ is a Radon measure, and $\mu_\beta(\bigcup_\kappa\Sigma_\kappa)=0$. In the coordinates $y_\kappa$ on $P_\kappa$ let $\mathsf P_\nu=\nu_U\otimes\nu_U$, a bounded Borel function on $J_\beta$ which does not depend on the sign of the normal. Almost every point $x$ of $P_\kappa$ with respect to $\mu_\beta$ is a Lebesgue point of $\mathsf P_\nu$ for this measure and the coordinate balls $B_\rho(x)=\{|y_\kappa-y_\kappa(x)|\le\rho\}$ \cite[Sect.~2.4]{AFP}. For such a point let $\mathsf A_x$ be a linear map of positive determinant with $\mathsf A_x^\top\mathsf A_x=g(x)$ and $\mathsf A_x\nu_U(x)=e_1$, in the coordinates $y_\kappa$, and $\tilde y=\mathsf A_x(y_\kappa-y_\kappa(x))$. In these coordinates the metric is the identity at $x$, the first coordinate vector at $x$ is $\nu_U(x)$, and $|g-I|\le C\rho$ on $B_\rho(x)$. Hence there is $\rho_x>0$ such that for $0<\rho<\rho_x$: $B_\rho(x)\subset P_\kappa$; $\tilde y$ is a chart on a neighbourhood of $B_\rho(x)$, with $|g-I|\le\delta$ there; and
\begin{equation}\label{eq:p3-aligned}
 \mu_\beta\big(\{y\in B_\rho(x):\ |\mathsf P_\nu(y)-e_1\otimes e_1|>\delta\}\big)\le\delta\,\mu_\beta(B_\rho(x)),
\end{equation}
with $\mathsf P_\nu$ in the coordinates $\tilde y$. For all but countably many $\rho$, moreover, $\HH^2(J_U\cap\partial B_\rho(x))=0$. The balls with these properties form a fine cover of $\mu_\beta$-almost all of $J_\beta$. By the Vitali--Besicovitch covering theorem \cite[Thm.~2.19]{AFP}, applied in each chart, there are finitely many pairwise disjoint ones, $B_1,\dots,B_{\mathsf n}$ with centres $x_a$, such that $\mu_\beta(J_\beta\setminus\bigcup_aB_a)\le\epsilon_1/\pi$. Let $K_a$ be the set of the points $y\in J_\beta\cap B_a$ with $|\mathsf P_\nu(y)-e_1\otimes e_1|\le\delta$ in the coordinates $\tilde y^a$ of $B_a$. Then, since $\omega\le\pi$,
\begin{equation}\label{eq:p3-Kmass}
 \mu\Big(J_U\setminus\bigcup_aK_a\Big)\le\mu(J_U\setminus J_\beta)+\pi\mu_\beta\Big(J_\beta\setminus\bigcup_aB_a\Big)+\pi\delta\,\HH^2(J_\beta)\le2\epsilon_1+\pi\delta\,\HH^2(J_\beta).
\end{equation}

\emph{Step 4: regions and grids.} The regions are the interiors of the balls $B_a$, with the charts $\tilde y^a$, and the sets $P_\kappa\setminus\bigcup_aB_a$, with the charts $y_\kappa$. A point of $\Sigma_\kappa$ that lies in no surface $\Sigma_{\kappa'}$, $\kappa'\ne\kappa$, and on no sphere $\partial B_a$ is a seam exactly if it lies in none of the open sets $y_{\kappa'}^{-1}(\lambda_{\kappa'}Q_{\kappa'})$, $\kappa'<\kappa$; and all points of the spheres $\partial B_a$ are seams. So $\mathcal S_0$ is the union of the spheres $\partial B_a$ and of compact subsets of the faces of the surfaces $\Sigma_\kappa$ whose relative boundaries lie in the edges of these faces and in the sets $\Sigma_\kappa\cap\Sigma_{\kappa'}$; these are finitely many compact subsets of coordinate spheres and coordinate planes of the charts $y_\kappa$, hence of compact surfaces of class $C^2$; their relative boundaries and mutual intersections are $\HH^2$-null, and $\HH^2(J_U\cap\mathcal S_0)=0$. Let $0<r\le r_1$, where $r_1\le\min\{r_0,\epsilon\}$ is so small that for all offsets the coarse cubes lie in the domains of the charts and \textup{(R3)} holds: the coarse cubes of a region $R$ lie in the coordinate neighbourhood of radius $\sqrt3\,r$ of $R$ and have disjoint interiors, the boundaries of the regions are Lebesgue null sets, and the coordinate volumes of the regions add up to at most $2^{3/2}A$. For a family $\mathsf a=(a_R)$ of offsets, one for each region $R$, let $\mathsf b_Z=U(c_Z)$ for every coarse cube $Z$ with centre $c_Z$; here a Borel representative of $U$ is fixed. For almost every family $\mathsf a$ of offsets in $[0,r)^3$ this coarse structure is regular. Indeed, a fixed compact surface meets the plane $\{y_j=t\}$ of a chart in a set of positive area for at most countably many $t$, and the dyadic planes of the grids are the planes $\{y_j=a_{R,j}+r2^{-g}k\}$ with integers $g\ge0$ and $k$; this gives \textup{(R1)}, with the sets $S_\alpha$ given by the seams and by the parts in $\overline R$ of the planes of the grid of $R$, whose relative boundaries lie in the intersections of these planes with $\partial R$. For \textup{(R2)} fix $\mathsf R$ and $m$, and let $\rho_m=\mathsf R\,\ell_m^{10/3}+\ell_m^{4/3}$. A point $x$ is within $\rho_m$ of the fine faces of level $m$ of the cubes of a region $R$ only if $y_j(x)-a_{R,j}$ is within $C\rho_m$ of $\ell_m\Z$ for some $j$, in the chart of $R$; for a fixed point this event has probability at most $C\rho_m/\ell_m$, because $a_{R,j}$ is uniformly distributed modulo $\ell_m$. This applies to the points of the seams and all regions, and to the points of the grid faces of one region and the fine faces of another, the offsets of different regions being independent. A point $x$ of a face of a coarse cube of $R$ that is orthogonal to the $j$-th axis lies on no fine face of the cubes of $R$ that is parallel to this face, and these parallel fine faces are at a distance of at least $\ell_m/2$ from it; so for small $\rho_m/\ell_m$ the point is within $\rho_m$ of these fine faces only if $y_{j'}(x)-a_{R,j'}$ is within $C\rho_m$ of $\ell_m\Z$ for some $j'\ne j$, and for fixed $a_{R,j}$ this has probability at most $C\rho_m/\ell_m$. By Fubini's theorem the expected area of the set in \textup{(R2)} is at most $C'\rho_m/\ell_m$, where $C'$ depends on the regions and on $r$. As $\sum_m(\rho_m/\ell_m)^{1/2}<\infty$, the areas tend to zero for almost every $\mathsf a$, by the Borel--Cantelli lemma applied to the events that the area exceeds $(\rho_m/\ell_m)^{1/2}$; and this holds for all integers $\mathsf R$ simultaneously.

\emph{Step 5: the grid faces.} We write $\mathbb E$ for the mean over the offsets. Let $R$ be a region with the chart $y$, $j\in\{1,2,3\}$, and let $F$ be a common face, orthogonal to the $j$-th axis, of two coarse cubes $Z$ and $Z'=Z+re_j$ of $R$ with the centres $c$ and $c'=c+re_j$. Let $\sigma$ be the coordinate segment from $c$ to $c'$ and $x_F$ its point on $F$. For $x\in F$ the coordinate triangles with the vertices $c,x_F,x$ and $c',x_F,x$ have holonomy within $CKr^2$ of the identity, by \cref{lem:hol}(a),(b). With \eqref{eq:p3-tree} for $g=0$ and \eqref{eq:p3-taumod}, for almost every $x\in F$,
\begin{equation}\label{eq:p3-facestep}
 \tau_{3,s}\big(\mathsf c^\infty_Z(x),\mathsf c^\infty_{Z'}(x),n_j(x)\big)\le\tau_{3,s}\big(P\mathsf c^-,P\mathsf c^+,n_j(x)\big)+C\omega(Cr^2),
\end{equation}
where $\mathsf c^-=P_{c\to x_F}U(c)$, $\mathsf c^+=P_{c'\to x_F}U(c')$ and $P=P_{x_F\to x}$. By the invariance under $P$, the first term on the right is $\tau_{3,s}(\mathsf c^-,\mathsf c^+,P^{-1}n_j(x))$, and the vector $P^{-1}n_j(x)$ makes an angle of at most $Cr$ with $n_j(x_F)$. For almost every $\mathsf a$ the line through $\sigma$ is one of the lines of the slicing, and $c$, $c'$ are admissible points of it. Call a point $p$ of $J_U$ \emph{large} if $\theta_U(p)\ge\beta$, and \emph{small} otherwise. We distinguish three cases.

If $\sigma$ contains no large point, then by \eqref{eq:p3-taumod} and \eqref{eq:p3-linejumps} the first term is at most $C_\tau\sum_{p\in J_U\cap\sigma}\omega(\theta_U(p))$.

If $\sigma$ contains exactly one large point $p$, let $U^{(c)}(p)$ and $U^{(c')}(p)$ be the traces of $U$ at $p$ on the sides of $c$ and of $c'$, and
\[
 \hat\tau_j(p)=\tau_{3,s}\big(U^{(c)}(p),U^{(c')}(p),n_j(p)\big)=\tau_{3,s}\big(U^-(p),U^+(p),\pm n_j(p)\big),
\]
with the sign of $g(\nu_U(p),b_j)$; the second equality holds by the exchange symmetry of \cref{prop:p3-tension}(d). By \eqref{eq:p3-linejumps} on the two parts of $\sigma$, by \eqref{eq:p3-taumod} and the invariance under the transport from $x_F$ to $p$ along $\sigma$, for which $\angle(P_{x_F\to p}n_j(x_F),n_j(p))\le Cr$, the first term is at most
\[
 \hat\tau_j(p)+C\omega(Cr)+2C_\tau\!\!\sum_{p'\in J_U\cap\sigma,\ p'\ne p}\!\!\omega(\theta_U(p')).
\]

If $\sigma$ contains at least two large points, the first term is at most $C_\tau\pi\le C_\beta\sum\omega(\theta_U(p))$, the sum over the large points of $\sigma$, with $C_\beta=C_\tau\pi/(2\omega(\beta))$.

The face has area at most $r^2(J|b^j|)(c)(1+Cr)$. The centres of the cubes of the grid are the points $a_R+r(\mathsf m+\frac12(1,1,1))$; so for a nonnegative Borel function $\Phi$ of the centre $c$, the mean over $a_R$ of the sum of $\Phi(c)$ over the cubes is $r^{-3}\int\Phi(c)\,\dd c$. For $\Phi(c)=\psi(c)\sum_{p\in J_U\cap\sigma_c}\varphi(p)$, with $\sigma_c$ the segment from $c$ to $c+re_j$ and Borel functions $\psi,\varphi\ge0$, the area formula for the projection of the rectifiable set $J_U$ along the $j$-th axis \cite[Thm.~2.91]{AFP}, with the Jacobian computed above, gives
\[
 \frac1r\int\psi(c)\sum_{p\in J_U\cap\sigma_c}\varphi(p)\,\dd c=\int_{J_U}\varphi(p)\,\psi_r(p)\,\frac{|g(\nu_U,b_j)|}{J}(p)\,\dd\HH^2(p),
\]
where $\psi_r(p)$ is the mean of $\psi$ over the segment from $p-re_j$ to $p$. Let $R_{(\rho)}$ be the set of the points within the coordinate distance $\rho$ of $R$. Summing \eqref{eq:p3-facestep} over the faces that meet $\overline R$, with $\psi=J|b^j|$ on $R_{(r)}$ and $\psi=0$ elsewhere, we obtain for the part $\mathcal G_{R,j}$ of the coarse faces in $\overline R$ that are orthogonal to the $j$-th axis
\begin{align*}
 \mathbb E\int_{\mathcal G_{R,j}}\!\!\tau_{3,s}(\mathsf c^1,\mathsf c^2,\nu)\,\dd\HH^2\ \le\ &(1+Cr)\int_{J_\beta\cap R_{(3r)}}|g(\nu_U,b_j)|\,|b^j|\,\big[\hat\tau_j+C\omega(Cr)+C_\beta\omega(\theta_U)\ind_{\mathsf E_r}\big]\,\dd\HH^2\\
 &+C\mu\big((J_U\setminus J_\beta)\cap R_{(3r)}\big)+C\,\frac{\omega(Cr^2)}r,
\end{align*}
where $\mathsf E_r$ is the set of the points $p\in J_\beta$ such that the line through $p$ parallel to the $j$-th axis contains another point of $J_\beta$ within the coordinate distance $r$ of $p$; here $\tau_{3,s}\ge0$ was used to drop the condition that $p$ is the only large point of its segment, and the last term bounds the term $C\omega(Cr^2)$ of \eqref{eq:p3-facestep}, the faces having total area at most $C/r$. On almost every line the large points are locally finite, so $\ind_{\mathsf E_r}\to0$ as $r\to0$ almost everywhere with respect to the measure $|g(\nu_U,b_j)|\,\HH^2\res J_\beta$; and $\mu(\partial R)=0$. By dominated convergence,
\begin{equation}\label{eq:p3-gridlimit}
 \limsup_{r\to0}\ \mathbb E\int_{\mathcal G_{R,j}}\!\!\tau_{3,s}(\mathsf c^1,\mathsf c^2,\nu)\,\dd\HH^2\le\int_{J_\beta\cap R}|g(\nu_U,b_j)|\,|b^j|\,\hat\tau_j\,\dd\HH^2+C\mu\big((J_U\setminus J_\beta)\cap R\big).
\end{equation}
In every chart $|g(\nu_U,b_j)||b^j|\le4$ and $\hat\tau_j\le C_\tau\omega(\theta_U)$; so the right-hand side is at most $C\mu(J_U\cap R)$. Let now $R$ be the interior of a ball $B_a$, with the chart $\tilde y^a$, in which $|g-I|\le\delta$, and let $p\in K_a$. Then the coordinate vector of $\nu_U(p)$ is within $C\delta$ of $e_1$ or of $-e_1$: the entries of $\mathsf P_\nu-e_1\otimes e_1$ give $|(\nu^1)^2-1|\le\delta$ and $|\nu^1\nu^i|\le\delta$ for $i=2,3$. Hence $|g(\nu_U,b_1)||b^1|\le1+C\delta$, $|g(\nu_U,b_j)|\le C\delta$ for $j=2,3$, and the normal $\pm n_1(p)$ in the definition of $\hat\tau_1(p)$ makes an angle of at most $C\delta$ with $\nu_U(p)$, so that $\hat\tau_1\le\tau_{3,s}(U^-,U^+,\nu_U)+C_\tau\omega(C\delta)$ at $p$. Summing \eqref{eq:p3-gridlimit} over $j$ and over the regions, with the constant $C_*$ that results,
\begin{equation}\label{eq:p3-gridtotal}
\begin{aligned}
 \limsup_{r\to0}\ \mathbb E\int_{\mathcal S\setminus\mathcal S_0}\!\!\tau_{3,s}(\mathsf c^1,\mathsf c^2,\nu)\,\dd\HH^2\le{}&\int_{\bigcup_aK_a}\!\!\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2\\
 &+C_*\big(\delta+\omega(C_*\delta)\big)\HH^2(J_\beta)+C_*\,\mu\Big(J_U\setminus\bigcup_aK_a\Big).
\end{aligned}
\end{equation}

\emph{Step 6: the seams.} The components of the tensor of $U$ in the frame of a chart are of bounded variation, so $\HH^2$-almost every point outside $J_U$ is a point of approximate continuity \cite[Thm.~3.78]{AFP}; as $\HH^2(J_U\cap\mathcal S_0)=0$, this holds for almost every point $x$ of $\mathcal S_0$, and we let $U(x)$ be the approximate limit. Let $R$ be a region adjacent to $x$ and $Z$ its coarse cube that contains $x$. By \eqref{eq:p3-tree}, $\dG(\mathsf c^\infty_Z(x),P_{c_Z\to x}U(c_Z))\le Cr^2$. As $\mathsf a$ varies, the centre $c_Z$ is uniformly distributed in the coordinate cube of side $r$ about $x$, and the transport $P_{c_Z\to x}$ changes the components of a tensor by at most $Cr$. Hence, by the approximate continuity, by \cref{lem:compare} and since $\bar\omega$ is bounded and continuous with $\bar\omega(0)=0$,
\[
 \mathbb E\,\bar\omega\big(\dG(\mathsf c^\infty_Z(x),U(x))\big)\longrightarrow0\qquad(r\to0).
\]
By \eqref{eq:p3-taumod} and the subadditivity of $\bar\omega$, $\tau_{3,s}(\mathsf c^1,\mathsf c^2,\nu)\le C_\tau\sum_{l=1,2}\bar\omega(\dG(\mathsf c^l,U(x)))$ at $x$. The area of $\mathcal S_0$ is finite and does not depend on $r$, so by dominated convergence
\[
 \mathbb E\int_{\mathcal S_0}\tau_{3,s}(\mathsf c^1,\mathsf c^2,\nu)\,\dd\HH^2\longrightarrow0\qquad(r\to0).
\]

\emph{Step 7: the field of the structure.} Let $e(\mathsf a)=\int_M\dG(U_{\mathfrak S},U)\,\dd\Vol$ for the structure with the offsets $\mathsf a$. Almost every point $x$ of a region $R$ is a Lebesgue point of the tensor of $U$ in the frame of the chart, and for almost every $\mathsf a$ it lies on no dyadic plane. If $Z$ is the coarse cube of $R$ that contains $x$, then $U_{\mathfrak S}(x)=\mathsf c^\infty_Z(x)$ is within $Cr^2$ of $P_{c_Z\to x}U(c_Z)$, by \eqref{eq:p3-tree}; as in Step~6, the centre $c_Z$ is uniformly distributed in the coordinate cube of side $r$ about $x$, so $\mathbb E\,\dG(U_{\mathfrak S}(x),U(x))\to0$ as $r\to0$. By dominated convergence $\mathsf e_r:=\mathbb E\,e(\mathsf a)\to0$.

\emph{Conclusion.} We may assume $\epsilon\le1$. By \eqref{eq:p3-gridtotal}, \eqref{eq:p3-Kmass}, Step~6 and the choice of $\delta$, the mean of $I_{\rm c}$ over the offsets is at most $\int_{J_U}\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2+C\epsilon_1$ for all small $r$; here $\tau_{3,s}\ge0$ was used. Choose $\epsilon_1$ with $C\epsilon_1\le\epsilon/2$, then $r\le r_1$ so small that this holds and that $\mathsf e_r^{1/2}\le\epsilon/2$ and $(\mathsf e_r+r)^{1/2}\big(\int_{J_U}\tau_{3,s}\,\dd\HH^2+1\big)\le\epsilon$; and then a family of offsets in the set of full measure of Step~4 for which the nonnegative quantity $I_{\rm c}+e(\mathsf a)(\mathsf e_r+r)^{-1/2}$ does not exceed its mean, which is at most $\int_{J_U}\tau_{3,s}\,\dd\HH^2+\epsilon/2+\mathsf e_r^{1/2}$. For this family both inequalities of the lemma hold. \qed

\subsection{Leaf maps and the description by one map}\label{sec:p3-leaves}
\begin{lemma}[Leaf maps \stR]\label{lem:p3-leafmap}
For a point $c\in M$ and an oriented orthonormal frame $\mathsf f$ at $c$ let $u$ be the normal coordinates at $c$ in this frame and
\[
 \Phi_{c,\mathsf f}=V\circ u,\qquad V(u)=\Big(u_1,\,u_2,\,\int_0^{u_3}\sqrt{\det g}\,(u_1,u_2,t)\,\dd t\Big),
\]
on the ball $B(c,r_M)$, where $\det g$ is the determinant of the metric in the coordinates $u$. If $r_M$ is small, the following holds for $0<\rho\le r_M$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\Phi_{c,\mathsf f}$ is a diffeomorphism of $B(c,r_M)$ onto its image, $\Phi_{c,\mathsf f}(c)=0$, it maps the Riemannian volume to the Lebesgue measure, and on $B(c,\rho)$ it changes the distances by factors in $[1-C\rho^2,1+C\rho^2]$.
\item Let $\rho\le r_M/2$, $x\in B(c,\rho)$, let $\mathsf e$ be an orthonormal frame at $x$, and $\mathsf f_x$ the parallel transport of $\mathsf f$ from $c$ to $x$, along the geodesic or along the coordinate segment of a chart whose domain contains the coordinate ball of radius $2\rho$ about $c$. Then the map $\mathsf G(v)=\Phi_{c,\mathsf f}(\exp_x(\mathsf ev))$ satisfies
\[
 \big|D\mathsf G(0)-\mathsf f_x^{-1}\mathsf e\big|\le C\rho^2,\qquad|D^2\mathsf G(v)|\le C\rho\quad\text{for }|v|\le\rho,
\]
where $\mathsf f_x^{-1}\mathsf e$ is the orthogonal matrix of the frame $\mathsf e$ in the frame $\mathsf f_x$.
\end{enumerate}
\end{lemma}
\begin{proof}
In normal coordinates the metric satisfies $|g(u)-I|\le C|u|^2$, with bounds for all derivatives that are uniform in $(c,\mathsf f)$ (proof of \cref{lem:p3-normal}). Hence $\sqrt{\det g}=1+O(|u|^2)$, its gradient is $O(|u|)$, and
\[
 DV(u)=I+O(|u|^2),\qquad D^2V(u)=O(|u|).
\]
(a) $\det DV=\partial_3V_3=\sqrt{\det g}$, which is the density of the volume in the coordinates $u$; for small $r_M$ the map $V$ is a diffeomorphism of the ball onto its image, and the statement on the distances follows from \cref{lem:p3-normal} and the bound for $DV$ on the convex ball. (b) The expression $\Phi_{c,\mathsf f}(\exp_x(\mathsf ev))$ is a smooth function of $(c,\mathsf f,x,\mathsf e,v)$ on a compact set. For $x=c$ it equals $V(\mathsf f^{-1}\mathsf ev)$, whose second derivative in $v$ is $O(|v|)$; so $|D^2\mathsf G(v)|\le C(d(x,c)+|v|)$ in general. For the first derivative, $D\mathsf G(0)=D\Phi_{c,\mathsf f}(x)\,\mathsf e$. In the coordinates $u$ the frame that is parallel along the rays from $c$ has the components $I+O(|u|^2)$, because the Christoffel symbols are $O(|u|)$; with the bound for $DV$ this gives $D\Phi_{c,\mathsf f}(x)\,\mathsf f_x=I+O(\rho^2)$ for the transport along the geodesic. The transport along the coordinate segment differs from it by the holonomy of a loop of length at most $C\rho$ in the coordinate ball, which is within $C\rho^2$ of the identity by \cref{lem:hol}(a),(b).
\end{proof}
\noindent\emph{Proof of \cref{prop:p3-gridparticles}: the setting.} A regular coarse structure is fixed, with the notation of \cref{sec:p3-upper}; constants $C_{\mathfrak S}$ depend on it, constants $C$ do not. For every coarse cube a representative of the class $\mathsf b_Z$ is fixed, so that the tree frames are defined. For large $N$ let $m=m(N)$ be the integer with
\[
 \ell=\ell_m=r2^{-m}\in\big[H^{-3/10},2H^{-3/10}\big),\qquad\text{so that}\quad h\le\ell^{10/3},\quad\ell^3H\ge H^{1/10}.
\]
The leaves are those of level $m$; they are taken half-open, as products of intervals closed below and open above in the coordinates, so that the leaves of a coarse cube are pairwise disjoint. By \textup{(R3)} there are at most $4A/\ell^3$ leaves, and for a dyadic number $\mathsf v\in[\ell,r]$ at most $4A/\mathsf v^3$ cubes of side $\mathsf v$ in the trees. For a leaf $\lambda$ with the centre $c_\lambda$ and the tree frame $\mathsf f_\lambda$ at $c_\lambda$, the \emph{leaf map} is
\[
 F_\lambda=H\,\Phi_{c_\lambda,\mathsf f_\lambda}\qquad\text{on }B(c_\lambda,8\ell).
\]
It maps $H^3$ times the Riemannian volume to the Lebesgue measure. We use normal coordinates in spacings: for a point $x$ and an orthonormal frame $\mathsf e$ at $x$, $v\mapsto\exp_x(\mathsf ev/H)$, and $D_v$ denotes derivatives in these coordinates. By \cref{lem:p3-leafmap} with $\rho=8\ell$, for $x\in B(c_\lambda,4\ell)$ and $|v|\le4\ell H$,
\begin{equation}\label{eq:p3-leafbounds}
 \big|D_vF_\lambda-(\mathsf f^m_\lambda(x))^{-1}\mathsf e\big|\le C\ell^2,\qquad|D_v^2F_\lambda|\le C\ell/H,
\end{equation}
where $\mathsf f^m_\lambda=P_{c_\lambda\to\,\cdot}\,\mathsf f_\lambda$ is the field of the tree on the leaf, extended to a neighbourhood; $N$ is so large that the coordinate neighbourhoods of radius $16\ell$ of the coarse cubes lie in the domains of the charts. The proof of \eqref{eq:p3-tree} applies to these extensions: if $\lambda,\lambda'$ are leaves of one coarse cube, $\mathsf v$ is the side of the smallest cube $Q$ of the tree that contains both, and $x$ is within $4\ell$ of both centres, then each of the triangles with the vertices $x$ and the centres of two consecutive cubes of the chain from $Q$ to $\lambda$ has sides at most $C$ times the side of the larger cube; so both frames are within $CK\mathsf v^2$ of $P_{c_Q\to x}\mathsf f_Q$, hence $|\mathsf f^m_\lambda(x)-\mathsf f^m_{\lambda'}(x)|\le CK\mathsf v^2$, and therefore
\begin{equation}\label{eq:p3-leafdiff}
 |D_v(F_\lambda-F_{\lambda'})|\le C\mathsf v^2,\qquad|D_v^2(F_\lambda-F_{\lambda'})|\le C\ell/H\qquad\text{for }|v|\le4\ell H .
\end{equation}

\emph{Fine faces and corrections.} Let $\Gamma$ be a fine face, orthogonal to the $j$-th axis of the chart of its region, between the leaves $\lambda^-$ and $\lambda^+$ of one coarse cube, $\lambda^+$ on the side of increasing $y_j$. Its \emph{scale} $\mathsf v=\mathsf v(\Gamma)\in\{2\ell,4\ell,\dots,r\}$ is the side of the smallest cube of the tree that contains both leaves. Let $\mathsf n=\lceil\ell H\mathsf v^2\rceil$; as $\ell H\mathsf v^2\ge1$, the number $\mathsf w=\ell/\mathsf n$ satisfies
\[
 \frac h{2\mathsf v^2}\le\mathsf w\le\frac h{\mathsf v^2}.
\]
The face is divided into $\mathsf n^2$ closed coordinate squares of side $\mathsf w$, its \emph{tiles}. The \emph{grid} $\mathfrak L_\iota$ of the region $R_\iota$ is the union of the boundaries of the tiles of all fine faces of the coarse cubes of $R_\iota$; it contains the edges of these faces, and $\mathfrak L_\iota\subset\mathcal P_m$. The coarse cubes of a region reach beyond it, and the grids of different regions are unrelated. On $\lambda^+$ we use the coordinates $(t,n)$, where $n\in[0,\ell)$ is the $j$-th coordinate measured from the face and $t=(t_1,t_2)\in[0,\ell)^2$ are the other two coordinates measured from a corner of the face. Let
\[
 \Delta_\Gamma=F_{\lambda^-}-F_{\lambda^+},
\]
and let $\mathsf p_\Gamma$ be the function on the face which on each open tile is a point of $L_3$ nearest to the value of $\Delta_\Gamma$ at the centre of the tile. For $n>0$ and a point $t$ at distance larger than $n$ from the boundary of the face let $\mathsf p_{\Gamma,n}(t)=\int\mathsf p_\Gamma(t-ns)\varrho_0(s)\,\dd s$, with a fixed smooth probability density $\varrho_0$ supported in the unit disc. Let $\xi$ be a smooth function on $[0,\infty)$ with values in $[0,1]$, $\xi=1$ on $[0,\frac1{32}]$ and $\xi=0$ on $[\frac1{16},\infty)$, and
\[
 \Xi_\Gamma(t,n)=\xi\Big(\frac n{\mathsf w}\Big)\prod_{i=1,2}\xi\Big(\frac n{t_i}\Big)\xi\Big(\frac n{\ell-t_i}\Big)\qquad(0<t_i<\ell,\ 0<n<\ell),
\]
and $\Xi_\Gamma=0$ elsewhere on $\lambda^+$. On the support of $\Xi_\Gamma$ we have $n\le\mathsf w/16$ and $n\le\frac1{16}\min\{t_i,\ell-t_i\}$, so that $\mathsf p_{\Gamma,n}(t)$ is defined. The \emph{corrected leaf map} is
\[
 \hat F_\lambda=F_\lambda+\sum_\Gamma\Xi_\Gamma\,\big(\Delta_\Gamma-\mathsf p_{\Gamma,n}\big),
\]
the sum over the at most three fine faces $\Gamma$ of $\lambda$ with $\lambda=\lambda^+$; it is smooth in the interior of the leaf, and on the open tiles of these faces it is defined by continuity, $\hat F_\lambda=F_{\lambda^-}-\mathsf p_\Gamma$. The three terms have disjoint supports: for two of the faces, orthogonal to different axes, the height over each is one of the tangential coordinates of the other, or its complement to $\ell$, and $n\le n'/16$ and $n'\le n/16$ cannot both hold with $n>0$. Let
\[
 X^{\rm pre}=\big\{x:\ x\text{ lies in a cell, in the leaf }\lambda\text{ of its coarse cube, and }\hat F_\lambda(x)\in L_3\big\},
\]
which is defined off $\mathcal S$ and off the grid of the region. Let
\[
 \mathsf D_{\rm f}(x)=\min\{H\dist(x,\mathfrak L_\iota),\,\ell H\}\quad(x\in R_\iota),\qquad\mathsf d_{\rm c}(x)=H\dist(x,\mathcal S).
\]
\begin{lemma}[One map \stR]\label{lem:p3-onemap}
There are constants $C$, $C_{\rm c}$ and $\mathsf D_0\ge1$ such that for large $N$ the following holds. The corrections satisfy $|\hat F_\lambda-F_\lambda|\le C_{\rm c}$. Let $x\in M\setminus\mathcal S$ and $0<\rho\le\frac1{16}\mathsf D_{\rm f}(x)$ with $\rho\le\frac1{16}\mathsf d_{\rm c}(x)$. Then there is a map $\mathsf G$ of class $C^2$ on $B(x,\rho h)$ with values in $\R^3$ such that:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the points of $X^{\rm pre}$ in $B(x,\rho h)$ are exactly the points $y$ of this ball with $\mathsf G(y)\in L_3$; more precisely, the ball lies in one cell, and for every leaf $\lambda$ there is $\mathsf p\in L_3$ with $\mathsf G=\hat F_\lambda-\mathsf p$ on the part of the ball in $\lambda$;
\item in normal coordinates $v$ in spacings at $x$, in an orthonormal frame $\mathsf e$, the orthogonal matrix $O=(\mathsf f^m_\lambda(x))^{-1}\mathsf e$ of the frame $\mathsf e$ in the tree frame of a leaf $\lambda$ that contains $x$ satisfies
\[
 |D_v\mathsf G-O|\le C\big(\ell^2+\mathsf D_{\rm f}(x)^{-1}\big),\qquad|D_v^2\mathsf G|\le C\big(\ell/H+\mathsf D_{\rm f}(x)^{-2}\big)\qquad\text{for }|v|<\rho ;
\]
\item if $\mathsf D_{\rm f}(x)\ge\mathsf D_0$, then $\mathsf G$ changes the distances on the ball by factors in $[\frac78,\frac98]$, and for $\varrho\le\rho$ the image of $B(x,\varrho h)$ contains the ball of radius $\frac78\varrho$ about $\mathsf G(x)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\mathsf D=\mathsf D_{\rm f}(x)$. The ball $B(x,16\rho h)$ does not meet $\mathcal S$, so it lies in one cell. In this proof $y$ is the chart of its region, all leaves and fine faces are those of this region, $\mathfrak L$ is its grid, and $\mathsf B$ is the ball $\{|y-y(x)|<2\rho h\}$ in the coordinates. It contains $B(x,\rho h)$ and lies in $B(x,3\rho h)$. So the points of $\mathsf B$ have distance at least $13\rho h$ from $\mathcal S$ and at least $(\mathsf D-3\rho)h\ge\frac{13}{16}\mathsf Dh$ from $\mathfrak L$. A \emph{leaf plane} is a coordinate plane that contains faces of leaves of the coarse cube of this cell.

\emph{$\mathsf B$ meets at most one leaf plane.} Two parallel leaf planes are at the coordinate distance at least $\ell>4\rho h$. Let $z$ be a point of the line of intersection of two orthogonal leaf planes, or a point of $\mathfrak L$, and suppose that its coordinate distance from $y(x)$ is at most $11\rho h$. Then $z$ is within $16\rho h$ of $x$, so it lies in the cell and not on $\mathcal S$; in the first case it lies in the interior of the coarse cube on two leaf planes, hence on an edge of a fine face, and $z\in\mathfrak L$. In both cases this contradicts $\dist(x,\mathfrak L)\ge\mathsf Dh\ge16\rho h$. So all such points have the coordinate distance larger than $11\rho h$ from $y(x)$. If $\mathsf B$ met two orthogonal leaf planes, their line of intersection would have a point within the coordinate distance $4\rho h$ of $y(x)$.

\emph{Only one correction is active.} Let $\Gamma'$ be a fine face with the leaf $\lambda'=\lambda'^+$, in a leaf plane $\Pi'$, and suppose that a point $y'\in\mathsf B$ lies in the support of $\Xi_{\Gamma'}$. Let $\Pi''$ be one of the four leaf planes orthogonal to $\Pi'$ that contain the edges of $\Gamma'$, and $a'$, $a''$ the coordinate distances from $\Pi'$ and $\Pi''$; then $a'(y')\le a''(y')/16$. If $\mathsf B$ meets $\Pi''$, then $a''(y')<4\rho h$ and $a'(y')<\rho h/4$, so $y'$ is within $4.1\rho h$ of the line $\Pi'\cap\Pi''$ and $y(x)$ within $6.1\rho h$, a contradiction. Hence: if $\mathsf B$ meets a leaf plane $\Pi$, the supports of the functions $\Xi_{\Gamma'}$ with $\Gamma'\not\subset\Pi$ do not meet $\mathsf B$. Indeed, if $\Gamma'$ lies in a plane orthogonal to $\Pi$, the leaf of $\Gamma'$ lies between two consecutive leaf planes parallel to $\Pi$, which contain two of the edges of $\Gamma'$; as $\mathsf B$ has diameter less than $\ell$ and meets $\Pi$ and this leaf, $\Pi$ is one of the two, and the preceding statement applies. If $\Gamma'$ lies in a plane parallel to $\Pi$ and different from it, the support has height at most $\ell/16$ over this plane, and the points of $\mathsf B$ are within $\ell/4$ of $\Pi$. Moreover the orthogonal projection of $\mathsf B$ to $\Pi$, a disc of radius $2\rho h$ whose points have coordinate distance less than $3\rho h$ from $y(x)$, does not meet $\mathfrak L$ and lies in the interior of the coarse cube; so it lies in one open tile $\mathsf z$ of one fine face $\Gamma$ in $\Pi$, between leaves $\lambda^\pm$. If $\mathsf B$ meets no leaf plane, it lies in the interior of one leaf; if it meets the supports of $\Xi_{\Gamma'}$ and $\Xi_{\Gamma''}$ for two faces of this leaf, in orthogonal planes, at points $y'$, $y''$, then $a'(y')\le a''(y')/16$ and $a''(y'')\le a'(y'')/16$ for the distances from the two planes; as $a'$ and $a''$ differ from their values at $y(x)$ by less than $2\rho h$ on $\mathsf B$, this gives $a'+a''\le5\rho h$ at $y(x)$, again a contradiction.

\emph{The map.} If $\mathsf B$ meets no leaf plane, it lies in the interior of one leaf $\lambda$, and we put $\mathsf G=\hat F_\lambda$; in this case we write $\lambda^+=\lambda$ below, and $\Gamma$ for the face of $\lambda$ whose correction is active on $\mathsf B$, if there is one. Otherwise let $\Pi$, $\Gamma$, $\mathsf z$ and $\lambda^\pm$ be as above, and
\[
 \mathsf G=\hat F_{\lambda^+}\ \text{ on }\mathsf B\cap\lambda^+,\qquad\mathsf G=F_{\lambda^-}-\mathsf p_\Gamma(\mathsf z)\ \text{ on }\mathsf B\cap\lambda^- .
\]
By the preceding step, $\hat F_{\lambda^-}=F_{\lambda^-}$ and $\hat F_{\lambda^+}=F_{\lambda^+}+\Xi_\Gamma(\Delta_\Gamma-\mathsf p_{\Gamma,n})$ on $\mathsf B$. Every point of the disc $\mathsf B\cap\Pi$ has a neighbourhood in which, for $n>0$, $\Xi_\Gamma=1$ and $\mathsf p_{\Gamma,n}=\mathsf p_\Gamma(\mathsf z)$, so that $\hat F_{\lambda^+}=F_{\lambda^-}-\mathsf p_\Gamma(\mathsf z)$ there. Hence $\mathsf G$ is of class $C^2$, and \textup{(i)} holds because $\mathsf p_\Gamma(\mathsf z)\in L_3$.

\emph{The bounds.} Consider a point $y$ of a leaf $\lambda^+$ in the support of $\Xi_\Gamma$, for a fine face $\Gamma$ of this leaf, with the coordinates $(t,n)$, and let $\hat n=nH$. (1) $|\Delta_\Gamma-\mathsf p_{\Gamma,n}|\le C$: by \eqref{eq:p3-leafdiff} the map $\Delta_\Gamma$ varies by at most $C\mathsf v^2\cdot\mathsf wH\le C$ over two adjacent tiles and the height $\mathsf w/16$, the values of $\mathsf p_\Gamma$ are within $b$ of the values of $\Delta_\Gamma$ at the centres, and the disc of radius $n$ about $t$ meets at most four tiles. This gives the bound $|\hat F_\lambda-F_\lambda|\le C_{\rm c}$. (2) If this disc lies in the interior of one tile, $\mathsf p_{\Gamma,n}$ is constant near $(t,n)$. Otherwise $t$ is within $n$ of the boundary of a tile, so $H\dist(y,\mathfrak L)\le2\hat n$; and, since $\mathsf p_{\Gamma,n}(t)=\int\mathsf p_\Gamma(t')\,n^{-2}\varrho_0((t-t')/n)\,\dd t'$, where the derivatives of the kernel in $t$ and in $n$ have mean zero, and $\mathsf p_\Gamma$ varies by at most $C$ on the disc, the first and second derivatives of $\mathsf p_{\Gamma,n}$ in $(t,n)$, in spacings, are at most $C/\hat n$ and $C/\hat n^2$. (3) The distance of $y$ from the boundary of its tile is at most $\mathsf w$ in the coordinates, so $H\dist(y,\mathfrak L)\le2\mathsf wH$; the derivatives of $\xi(n/\mathsf w)$ are at most $C/(\mathsf wH)$ and $C/(\mathsf wH)^2$ in spacings. (4) The derivatives of $\xi(n/t_i)$ are supported where $16n\le t_i\le32n$; there $y$ is within $2t_i$ of an edge of $\Gamma$, and the derivatives are at most $C/(t_iH)$ and $C/(t_iH)^2$; the same holds for $\xi(n/(\ell-t_i))$. (5) $|D\Delta_\Gamma|\le C\mathsf v^2\le C/(\mathsf wH)$ and $|D^2\Delta_\Gamma|\le C\ell/H$. Let now $y\in\mathsf B$. In the bounds (2)--(5) the quantities $\hat n$, $\mathsf wH$, $t_iH$ are at least $\frac12H\dist(y,\mathfrak L)\ge\frac13\mathsf D$. The change from the coordinates of the chart, in spacings, to the normal coordinates $v$ has bounded first derivatives and second derivatives $O(1/H)$. Hence the correction $\mathsf c=\Xi_\Gamma(\Delta_\Gamma-\mathsf p_{\Gamma,n})$ satisfies $|D_v\mathsf c|\le C/\mathsf D$ and $|D_v^2\mathsf c|\le C(\mathsf D^{-2}+\ell/H)$ on $\mathsf B$, where $\mathsf D\le\ell H\le H$ was used. By \eqref{eq:p3-leafbounds}, $|D_vF_{\lambda^+}-O^+|\le C\ell^2$ on $\mathsf B$ for the orthogonal matrix $O^+=(\mathsf f^m_{\lambda^+}(x))^{-1}\mathsf e$, the second derivative being at most $C\ell/H$ and $\rho\le\ell H$; if $x\in\lambda^-$, the matrix $O$ of the statement differs from $O^+$ by at most $C\mathsf v^2$, by the estimate that precedes \eqref{eq:p3-leafdiff}. On $\lambda^-$, if $\mathsf B$ meets $\Pi$, we have $D_v\mathsf G=D_vF_{\lambda^-}$, which differs from $D_vF_{\lambda^+}$ by at most $C\mathsf v^2$ by \eqref{eq:p3-leafdiff}; and $\mathsf v^2\le1/(\mathsf wH)\le3/\mathsf D$, because the points of $\mathsf B\cap\Pi$ lie in a tile of width $\mathsf w$ and have distance at least $\frac{13}{16}\mathsf Dh$ from its boundary. This proves \textup{(ii)}. For \textup{(iii)} let $\mathsf D_0$ be so large, and $N$ so large, that the right-hand side of the first bound in \textup{(ii)} is at most $\frac1{16}$ for $\mathsf D\ge\mathsf D_0$; in the normal coordinates the ball is convex and the distances are Euclidean up to factors $1+O(h^2\rho^2)$, and the statement on the image follows as in the proof of \cref{lem:p3-rows}(d).
\end{proof}

\subsection{The configuration and its rows}\label{sec:p3-gridrows}
We continue the proof of \cref{prop:p3-gridparticles}. Besides $N$ there are three parameters, which are fixed before $N\to\infty$: a number $\eta\in(0,\frac1{10})$, an integer $k$, and a radius $\mathsf R\ge1$. Let $L,W\ge k$ be the numbers of \cref{lem:p3-templates} for $k$. We take $k\ge k_0$, where the constant $k_0\ge160b$ is so large that the term $C/W$ in \eqref{eq:p3-boxG} below is at most $\frac12\min\{\zeta,\frac18\}$ for $W\ge k_0$. Let $C_k=4(L+W)$.

\emph{Patches.} We claim that there are $\varrho>0$ and finitely many maps $\psi_p\colon[-\varrho,\varrho]^2\to\mathcal S_{\rm reg}$, restrictions of $C^2$ embeddings of a neighbourhood of the square into the surfaces $\tilde S_\alpha$, with pairwise disjoint images $\Upsilon_p$, such that
\begin{equation}\label{eq:p3-patches}
 \big|g(\partial_i\psi_p,\partial_j\psi_p)-\delta_{ij}\big|\le\eta,\qquad\HH^2\Big(\mathcal S\setminus\bigcup_p\Upsilon_p\Big)\le\eta .
\end{equation}
Indeed, by the inner regularity of $\HH^2$ on $\mathcal S_{\rm reg}$ there are finitely many pairwise disjoint compact sets $E_l\subset\mathcal S_{\rm reg}$ with $\HH^2(\mathcal S\setminus\bigcup_lE_l)\le\eta/2$, each contained in the image of a $C^2$ parametrisation $\Psi_l\colon\Omega_l\to\tilde S_{\alpha(l)}$ of an open piece of one of the surfaces, and there are pairwise disjoint relatively open sets $O_l\subset\mathcal S_{\rm reg}\cap\Psi_l(\Omega_l)$ with $E_l\subset O_l$. Let $\mathsf I_l=(g(\partial_i\Psi_l,\partial_j\Psi_l))_{ij}$ be the first fundamental form, and $\mathsf j$ a large integer. For every closed square $\mathsf q$ of the grid $\mathsf j^{-1}\Z^2$ in $\Omega_l$ that meets $\Psi_l^{-1}(E_l)$, with centre $a_{\mathsf q}$, use the coordinates $\mathsf y=\mathsf I_l(a_{\mathsf q})^{1/2}(a-a_{\mathsf q})$, in which $\mathsf q$ is a parallelogram whose sides and heights are comparable to $1/\mathsf j$, and take the closed squares of the grid $\mathsf j^{-2}\Z^2$ in these coordinates that lie in it, each shrunk about its centre by the factor $1-1/\mathsf j$. They are pairwise disjoint and cover $\mathsf q$ up to a fraction $C/\mathsf j$ of its area, and on each of them the parametrisation $\mathsf y\mapsto\Psi_l(a_{\mathsf q}+\mathsf I_l(a_{\mathsf q})^{-1/2}\mathsf y)$ has the first fundamental form $\mathsf I_l(a_{\mathsf q})^{-1/2}\,\mathsf I_l\,\mathsf I_l(a_{\mathsf q})^{-1/2}$, which differs from the identity by at most $C_l$ times the oscillation of $\mathsf I_l$ over $\mathsf q$. For large $\mathsf j$ the squares $\mathsf q$ lie in $\Psi_l^{-1}(O_l)$, and the small squares, with $\varrho=\frac12(1-1/\mathsf j)\mathsf j^{-2}$, have the properties claimed.

\emph{Tubes.} For a closed set $\mathsf K\subset\mathcal S$ and $t>0$ the number of the sites of a $\frac12b$-separated set within the distance $t$ in spacings of $\mathsf K$ is at most $CH^3$ times the volume of the neighbourhood of radius $(t+b)h$ of $\mathsf K$. If $(t+b)h$ is small, a point $y$ of this neighbourhood, within $(t+b)h$ of a point of $\mathsf K\cap S_\alpha$, has a nearest point on $\tilde S_\alpha$, which is within $2(t+b)h$ of $\mathsf K\cap S_\alpha$; so the neighbourhood lies in the union of the normal tubes of radius $(t+b)h$ over the sets of the points of $\tilde S_\alpha$ within $2(t+b)h$ of $\mathsf K\cap S_\alpha$. Let $\mathsf K_\varsigma$ be the union of these sets for the radius $\varsigma$ instead of $2(t+b)h$. Then
\begin{equation}\label{eq:p3-tubecount}
 \#\{\text{sites within }t\text{ of }\mathsf K\}\le C(t+b)\,H^2\,\HH^2\big(\mathsf K_{2(t+b)h}\big)+C_{\mathfrak S}(t+b)^2H,\qquad\HH^2(\mathsf K_\varsigma)\downarrow\HH^2(\mathsf K)\ \ (\varsigma\downarrow0),
\end{equation}
the second term accounting for the curvature of the surfaces. For $\mathsf K=\mathcal S$ this gives at most $C_{\mathfrak S}tH^2$ sites within $t$ of $\mathcal S$, for $1\le t\le H$; for $t$ comparable to $H$ this is the trivial bound.

\emph{Boxes.} Let $\mathsf g=16b+4\eta L$. For each patch the \emph{box centres} are the points $x_{\mathsf t}=\psi_p(\mathsf y_{\mathsf t})$ with $\mathsf y_{\mathsf t}\in(L+\mathsf g)h\,\Z^2$ in the square $[-\varrho+8Lh,\varrho-8Lh]^2$. At $x_{\mathsf t}$ let $\mathsf e=(e_1,e_2,e_3)$ be the orthonormal frame obtained from $\partial_1\psi_p,\partial_2\psi_p$ and the unit normal $\nu$ of the surface, on a side that is fixed for the patch, by the Gram--Schmidt process; exchanging the two coordinates of the patch, if necessary, we may assume that it is positively oriented. Let $u$ be the normal coordinates at $x_{\mathsf t}$ in spacings in this frame. The \emph{column} and the \emph{enlarged box} are
\[
 \mathsf K_{\mathsf t}=\big\{u'\in[-\tfrac L2,\tfrac L2)^2,\ |u_3|\le2W+b\big\},\qquad\mathsf K^+_{\mathsf t}=\big\{|u'|_\infty\le2L,\ |u_3|\le4W\big\},\qquad u'=(u_1,u_2),
\]
the \emph{footprint} is the part of $\mathcal S$ in the column, and the \emph{walls} $\mathsf W_{\mathsf t}$ are the points with $u'$ on the boundary of the square and $|u_3|\le2W+b$. The diameter of $\mathsf K^+_{\mathsf t}$ is at most $2C_k$ in spacings, and on it the distances of $M$ and the Euclidean distances of the coordinates $u$ differ by factors $1+O(C_k^2/H^2)$; in particular lengths up to $2C_k$ differ by less than $1$ for large $N$. For large $N$ the following holds, with constants depending on the patches. The compact sets $\Upsilon_p$ have neighbourhoods in which $\mathcal S$ coincides with the surfaces $\tilde S_\alpha$; so the part of $\mathcal S$ in $\mathsf K^+_{\mathsf t}$ is the graph $\{u_3=\gamma(u')\}$ of a function with $|\gamma|\le C_{\mathfrak S}L^2/H$. The matrix of $\partial_1\psi_p,\partial_2\psi_p$ in the frame $(e_1,e_2)$ at $x_{\mathsf t}$ is triangular and within $2\eta$ of the identity in the operator norm, by \eqref{eq:p3-patches}. Hence the footprint is the image under $\psi_p$ of a set between the squares of sides $(1\mp4\eta)Lh$ about $\mathsf y_{\mathsf t}$; so its area is at least $(1-C\eta)(Lh)^2$, the part of the patch outside the footprints consists of strips of width at most $(\mathsf g+4\eta L)h$ between them and of a margin of width at most $10Lh$ at the boundary of the patch, and two columns have distance at least $12b$ in spacings. For the last assertion, the footprints of two boxes of one patch are the images under $\psi_p$ of sets at distance at least $(\mathsf g-4\eta L)h=16bh$, so they are at distance at least $15b$ in spacings. If their centres are within $4Lh$, the frames at the two centres differ by angles of at most $C_{\mathfrak S}Lh$; so in the coordinates of one of the two boxes the other column is, up to errors $O(C_k^2/H)$ in spacings, a prism tilted by at most this angle, and its points are displaced by at most $C_{\mathfrak S}(L+W)^2h$ spacings from the positions over its footprint. Columns of boxes of one patch that are farther apart, and columns of different patches, whose closures are disjoint compact sets, have a distance in $M$ that is bounded below, while the diameters of the columns are at most $2C_kh$.

A box is \emph{good} if the distance of $\mathsf K^+_{\mathsf t}$ from $\mathcal P_m$ is at least $h/\ell^2$. The footprint of a box that is not good lies within $2C_kh+h/\ell^2\le2C_k\ell^{10/3}+\ell^{4/3}$ of $\mathcal P_m$; by \textup{(R2)} the total area of these footprints tends to zero as $N\to\infty$. For a good box each of the two parts $\pm(u_3-\gamma)>0$ of $\mathsf K^+_{\mathsf t}$ lies in one cell and does not meet $\mathcal P_m$, so it lies in one leaf $\lambda^\pm$; and it does not meet the supports of the corrections, whose points are within $\sqrt2\,\mathsf w/16<h/\ell^2$ of the fine faces. So $\hat F_{\lambda^\pm}=F_{\lambda^\pm}$ there, and $H\dist(\mathsf K^+_{\mathsf t},\mathfrak L_\iota)\ge\ell^{-2}$ for every grid. In the coordinates $u$ let $F_\pm=F_{\lambda^\pm}$. By \eqref{eq:p3-leafbounds} at $x=x_{\mathsf t}$ there are rotations $A_\pm$, namely the matrices of the tree frames $\mathsf f^m_{\lambda^\pm}(x_{\mathsf t})$ in the frame $\mathsf e$, with
\begin{equation}\label{eq:p3-boxleaf}
 |DF_\pm-A_\pm^{-1}|\le\epsilon_N:=C\ell^2,\qquad|D^2F_\pm|\le C\ell/H\qquad\text{on }\mathsf K^+_{\mathsf t}.
\end{equation}
The \emph{datum} of the box is $\mathsf d_{\mathsf t}=(\mathsf c^-,\mathsf c^+,e_3)$ with the classes $\mathsf c^\pm$ of $A_\pm$, that is, in the frame $\mathsf e$, the classes $\mathsf c^m_Z(x_{\mathsf t})$ of the two adjacent cells and the normal.

\emph{Templates.} For a good box let $X_{\mathsf t}\subset\R^3$ be a competitor for $(\mathsf d_{\mathsf t};L,W)$, in the coordinates $u$ and for the square $[-\frac L2,\frac L2)^2$, with the net bounds $(q_*,3b)$ and with cost $u_{\mathsf t}\le\tau_{3,s}(\mathsf d_{\mathsf t})+C/k$ (\cref{lem:p3-templates}). As $G_3$ preserves $L_3$, it coincides with $A_\pm L_3+\mathsf t_\pm$ on $\{\pm u_3\ge W/2\}$, for some translations $\mathsf t_\pm$; let $F^{\rm tem}_\pm(u)=A_\pm^{-1}(u-\mathsf t_\pm)$. Choose $\mathsf p_\pm\in L_3$ such that $\mathsf s_\pm=F_\pm+\mathsf p_\pm-F^{\rm tem}_\pm$ has norm at most $b$ at the point $(0,0,\pm W)$; then $|D\mathsf s_\pm|\le\epsilon_N$, $|D^2\mathsf s_\pm|\le C\ell/H$, and $|\mathsf s_\pm|\le b+2C_k\epsilon_N\le2b$ on $\mathsf K^+_{\mathsf t}$ for large $N$. With the function $\chi$ of the tiling construction let
\[
 G_\pm=F^{\rm tem}_\pm+\chi\Big(\frac{|u_3|-W}W\Big)\,\mathsf s_\pm\qquad\text{on }\mathsf K^+_{\mathsf t}\cap\{\pm u_3\ge W/2\}.
\]
Thus $G_\pm=F^{\rm tem}_\pm$ for $|u_3|\le\frac54W$, $G_\pm=F_\pm+\mathsf p_\pm$ for $|u_3|\ge\frac74W$, and
\begin{equation}\label{eq:p3-boxG}
 |DG_\pm-A_\pm^{-1}|\le\epsilon_N+C/W,\qquad|D^2G_\pm|\le C\big(W^{-2}+\epsilon_N/W+\ell/H\big).
\end{equation}
For large $N$ the right-hand side of the first bound is at most $\min\{\zeta,\frac18\}$. So on the convex set $\mathsf K^+_{\mathsf t}\cap\{\pm u_3\ge W/2\}$ two points with distinct values of $G_\pm$ in $L_3$ are at distance at least $b(1+\zeta)^{-1}=q_*$, and every ball of radius $b$ in this set contains a point with $G_\pm\in L_3$, as in the proof of \cref{lem:p3-rows}(d); the same holds for $F_\pm$ on $\mathsf K^+_{\mathsf t}$. Let $\mathsf Y_{\mathsf t}$ be the set of the points of the column which belong to $X_{\mathsf t}$ and have $|u_3|\le W$, or have $W<\pm u_3\le2W+b$ and $G_\pm(u)\in L_3$. On $\{W/2\le\pm u_3\le\frac54W\}$ the set $X_{\mathsf t}$ is the set $\{G_\pm\in L_3\}$.

\emph{The configuration.} Let $X''$ consist of the points of $X^{\rm pre}$ outside the columns of the good boxes and of the sets $\mathsf Y_{\mathsf t}$ of the good boxes. Let $\mathcal S^{\rm unc}$ be the set of the points of $\mathcal S$ that do not lie in the relative interior of the footprint of a good box, and
\[
 \mathcal W=\mathcal S^{\rm unc}\cup\bigcup_{\mathsf t\ \rm good}\mathsf W_{\mathsf t},\qquad\mathcal W^+=\mathcal W\cup\bigcup_{\mathsf t\ \rm good}\big(\mathsf K_{\mathsf t}\cap\{|u_3|\le\tfrac74W\}\big).
\]
Then $\mathcal S\subset\mathcal W^+$. Let $\mathsf D_0$ be the constant of \cref{lem:p3-onemap}, increased so that $\mathsf D_0\ge16b$. From now on $\mathfrak L$ is the set of the points $z$ that belong to the grid $\mathfrak L_\iota$ of a region with $H\dist(z,R_\iota)\le8\mathsf D_0$. For $y\in R_\iota$
\begin{equation}\label{eq:p3-owngrid}
 H\dist(y,\mathfrak L_\iota)\ \ge\ \min\big\{H\dist(y,\mathfrak L),\ \max\{8\mathsf D_0,\mathsf d_{\rm c}(y)\}\big\},
\end{equation}
because a point of $\mathfrak L_\iota\setminus\mathfrak L$ has a distance larger than $8\mathsf D_0h$ from $R_\iota$; and a point of $\mathfrak L\cap R_\iota$ that belongs to the grid of another region is within $8\mathsf D_0h$ of $\mathcal S$. Let $X^\circ$ be the set of the points $y\in X''$ with $H\dist(y,\mathcal W)\ge8b$ and, if $y$ lies in no column, $H\dist(y,\mathfrak L)\ge2\mathsf D_0$. Let $\mathsf F$ be a maximal set of points with mutual distances and distances from $X^\circ$ at least $4b$ in spacings, and
\begin{gather*}
 \hat X=X^\circ\cup\mathsf F,\\
 \mathsf N_0=\{H\dist(\cdot,\mathcal W)<20b\}\cup\big(\{H\dist(\cdot,\mathfrak L)<3\mathsf D_0\}\setminus\textstyle\bigcup_{\mathsf t}\mathsf K_{\mathsf t}\big),\\
 \mathsf N=\{H\dist(\cdot,\mathcal W)<20b\}\cup\big(\{H\dist(\cdot,\mathfrak L)<4\mathsf D_0\}\setminus\textstyle\bigcup_{\mathsf t}\mathsf K_{\mathsf t}\big),
\end{gather*}
the unions over the good boxes; $\mathsf N_0\subset\mathsf N$.

\emph{Claim: for large $N$ the set $\hat X$ is $\frac12b$-separated and $4b$-covering in spacings, $\mathsf F\subset\mathsf N_0$, and $\hat X\setminus\mathsf N_0=X''\setminus\mathsf N_0$.} We use repeatedly that a path from a point $y$ outside the columns to a point of the relative interior of a footprint enters the column through a wall, or through its top or bottom, and in the second case its length is at least $W$ in spacings. Hence a point $y$ in no column with $H\dist(y,\mathcal W)\ge\mathsf a$, for some $\mathsf a\le W$, has $\mathsf d_{\rm c}(y)\ge\mathsf a$.

\emph{Separation.} Let $y\in X^\circ$ lie in no column. Then $\mathsf d_{\rm c}(y)\ge8b$, and $\mathsf D_{\rm f}(y)\ge2\mathsf D_0$ by \eqref{eq:p3-owngrid}, so \cref{lem:p3-onemap} applies at $y$ with $\rho=\frac12b$: the other points of $X^{\rm pre}$ in $B(y,\frac12bh)$ would have images in $L_3$ under a map which changes the distances by at most the factor $\frac98$, and would be at distance at least $\frac89b$. So two points of $X^\circ$ outside the columns are at distance at least $\frac12b$. In a column the points of $X_{\mathsf t}$ are $q_*$-separated, and so are the points with $G_\pm\in L_3$; two points of $\mathsf Y_{\mathsf t}$ are both points of $X_{\mathsf t}$, or both points of one of the sets $\{G_\pm\in L_3\}$, or their heights differ by more than $W/2$. A point of a column with $|u_3|\ge\frac74W$ and a point outside the columns within $b$ of it, above the top or below the bottom of the column, lie in $\mathsf K^+_{\mathsf t}$ and are points of the same set $\{F_\pm\in L_3\}$, by the definition of $G_\pm$ and because $\hat F_{\lambda^\pm}=F_\pm$ on $\mathsf K^+_{\mathsf t}$. Two points of $X^\circ$ for which a shortest path between them meets $\mathcal W$ are at distance at least $16b$; and if a shortest path between a point of a column and a point outside this column does not meet $\mathcal W$, it leaves the column through its top or bottom, and it has length at least $12b$ if the second point lies in another column. As $q_*>\frac12b$ and the distances of $M$ and of the coordinates $u$ differ by factors $1+o(1)$, the set $X^\circ$ is $\frac12b$-separated, and $\hat X$ is $\frac12b$-separated and $4b$-covering by \cref{lem:p3-rows}(b).

\emph{$\mathsf F\subset\mathsf N_0$.} Let $y\notin\mathsf N_0$; we show that $y$ has a point of $X^\circ$ within less than $4b$. If $y$ lies in a column and $|u_3(y)|\le W$, a point $p$ of $X_{\mathsf t}$ within $3b$ of $u(y)$ lies in the column, at distance more than $8b$ from the walls, and it has $|u_3|\le W$ or belongs to the lattice of the template at a height $|u_3|\le W+3b\le\frac54W$; so $p\in\mathsf Y_{\mathsf t}$; its distance from $\mathcal S^{\rm unc}$ is at least $8b$, because a path from $p$ to a point of $\mathcal S^{\rm unc}$, which lies outside the column, leaves the column through a wall or through its top or bottom; and $p\in X^\circ$. If $y$ lies in a column and $|u_3(y)|>W$, the ball of radius $b$ about $u(y)$ contains a point $p$ with $G_\pm\in L_3$. If $p$ lies in the column, it belongs to $\mathsf Y_{\mathsf t}$; if it lies above the top or below the bottom, then $G_\pm=F_\pm+\mathsf p_\pm$ there and $p\in X^{\rm pre}$, with $H\dist(p,\mathfrak L)\ge\ell^{-2}\ge2\mathsf D_0$. In both cases $p\in X^\circ$. If $y$ lies in no column, then $\mathsf d_{\rm c}(y)\ge20b$ and, by \eqref{eq:p3-owngrid}, $\mathsf D_{\rm f}(y)\ge3\mathsf D_0\ge48b$, so \cref{lem:p3-onemap}(iii) applies with $\rho=\frac54b$: the image of $B(y,\frac54bh)$ contains the ball of radius $\frac{35}{32}b>b/\sqrt2$ about $\mathsf G(y)$, hence a point of $L_3$ within $b/\sqrt2$ of $\mathsf G(y)$, and its preimage $p$ is a point of $X^{\rm pre}$ within $b$ of $y$. It has distance at least $19b$ from $\mathcal W$ and at least $3\mathsf D_0-b\ge2\mathsf D_0$ from $\mathfrak L$, in spacings. If $p$ lies in no column, it belongs to $X''$; if it lies in a column, then $|u_3(p)|\ge\frac74W$, and $p\in\mathsf Y_{\mathsf t}$ because $G_\pm=F_\pm+\mathsf p_\pm$ there. So $p\in X^\circ$.

\emph{The last assertion} holds because $\mathsf F\subset\mathsf N_0$ and the points of $X''\setminus X^\circ$ lie in $\mathsf N_0$.

\emph{Rows.} All sums are over sites of $\hat X$, and $N$ is large. The rows are bounded. For a site $x_i$ let $\mathsf D_i=\mathsf D_{\rm f}(x_i)$, and let $\mathsf d_i$ and $\mathsf d^+_i$ be its distances in spacings from $\mathcal W$ and from $\mathcal W^+$. We divide the sites into four groups.

\emph{1. Sites in $\mathsf N$.} They are counted below.

\emph{2. Cores.} Let $x_i\notin\mathsf N$ lie in the column of a good box with $|u_3|<W$, and $D=\min\{\mathsf d_i-20b,\,\frac54W-|u_3(x_i)|\}-1$. The ball of radius $D$ about $x_i$ stays in the column, since its radius is smaller than the distance from the walls of the column, at heights $|u_3|<\frac54W$ and outside $\mathsf N_0$; so in this ball $\hat X$ is the image of $X_{\mathsf t}$ under the inverse of the coordinates $u$. The normal coordinates $v$ at $x_i$ in spacings and the coordinates $u$ are related on $\mathsf K^+_{\mathsf t}$ by $v=\mathsf O(u-u(x_i))+O(\epsilon'_N)$ with a rotation $\mathsf O$ and $\epsilon'_N=C\,C_k^3/H^2$: in both coordinates the metric is $I+O(C_k^2/H^2)$ and the Christoffel symbols are $O(C_k/H^2)$, so the second derivatives of the transition map are $O(C_k/H^2)$ and its first derivative is within $O(C_k^2/H^2)$ of one rotation. By \cref{lem:p3-rows}(f), applied to the set $X^\flat=\mathsf O(X_{\mathsf t}-u(x_i))$ if $D\ge4$, and by the boundedness of the rows otherwise,
\[
 w_i(\hat X)\le w_i(X_{\mathsf t})+C\big(\epsilon'_N+H^{-2}+(1+\mathsf d_i-20b)^{3-s}+(1+\tfrac54W-|u_3(x_i)|)^{3-s}\big),
\]
where $w_i(X_{\mathsf t})$ is the row of the point $u(x_i)$ of the template in $\R^3$. The points of $X_{\mathsf t}$ in $[-\frac L2,\frac L2)^2\times[-W,W)$ have the rows with the sum $u_{\mathsf t}L^2$; all of them correspond to sites of this group, except at most $CL(W+1)$ points within $20b$ of the walls. There are at most $CL(W+1)R$ sites in the column with $\mathsf d_i<20b+2R$ and $|u_3|\le W$, for $R\ge1$, and at most $CL^2W$ sites in the group. As in the second group of the tiling construction of \cref{prop:p3-tension}(d), the rows of the cores of one box add up to at most
\begin{equation}\label{eq:p3-corerows}
 u_{\mathsf t}L^2+CL(W+1)+CL^2W^{4-s}+CL^2W\,(\epsilon'_N+H^{-2}).
\end{equation}

\emph{3. Strips.} Let $x_i\notin\mathsf N$ lie in the column of a good box, at a height $W\le|u_3|\le2W+b$, on the side $\pm u_3>0$, and $D_i=\min\{\mathsf d_i-20b,\frac12W\}-1$. The ball of radius $D_i$ about $x_i$ lies in $\mathsf K^+_{\mathsf t}\cap\{\pm u_3\ge W/2\}$ and outside $\mathsf N_0$, and it can leave the column only through its top or bottom. So the sites in this ball are exactly the points with $G_\pm\in L_3$: in the column by the definition of $\mathsf Y_{\mathsf t}$, and beyond its top or bottom because $G_\pm=F_\pm+\mathsf p_\pm$ there. By \eqref{eq:p3-newpatch} and \eqref{eq:p3-boxG}, with the transition to the normal coordinates at $x_i$ as for the cores, if $D_i\ge1$,
\[
 |w_i|\le C\big\{W^{-2}+\epsilon_N^2+\epsilon_N/W+\ell/H+C_kH^{-2}+(1+\mathsf d_i-20b)^{3-s}+W^{3-s}\big\},
\]
and this holds also if $D_i<1$. There are at most $CL^2W$ such sites in one box, and at most $CLWR$ of them with $\mathsf d_i<20b+2R$; so the rows of the strips of one box add up to at most
\begin{equation}\label{eq:p3-striprows}
 CL^2/W+CLW+CL^2W^{4-s}+CL^2W(\epsilon_N+\ell/H+C_kH^{-2}).
\end{equation}

\emph{4. Leaf sites.} Let $x_i\notin\mathsf N$ lie in no column, and $\rho_i=\frac1{16}\min\{\mathsf D_i,\,\mathsf d^+_i-20b\}$. Then $\rho_i\le\frac1{16}\mathsf d_{\rm c}(x_i)$, because $\mathcal S\subset\mathcal W^+$. The points of the ball of radius $\rho_i$ about $x_i$ have distance larger than $20b$ from $\mathcal W$, in spacings. They have distance at least $3\mathsf D_0$ from $\mathfrak L$: for the points of $\mathfrak L$ in the grid of the region of $x_i$ the distance is at least $\frac{15}{16}\cdot4\mathsf D_0$, because $\rho_i\le\frac1{16}\mathsf D_i$; and if a point $z$ of the ball were within $3\mathsf D_0$ of a point of $\mathfrak L$ in the grid of another region, then $\mathsf d_{\rm c}(z)\le11\mathsf D_0$, hence $\mathsf d_{\rm c}(x_i)\le\frac{16}{15}\cdot11\mathsf D_0$ and $\rho_i\le\frac{11}{15}\mathsf D_0$, and $x_i$ would be within $4\mathsf D_0$ of $\mathfrak L$, which is excluded because $x_i\notin\mathsf N$. So the ball does not meet $\mathsf N_0$. Where it meets a column, it does so in the part with $|u_3|>\frac74W$, in which $\mathsf Y_{\mathsf t}$ is the set $X^{\rm pre}$. So in this ball $\hat X=X^{\rm pre}$, and by \cref{lem:p3-onemap} and \eqref{eq:p3-newpatch}, if $\rho_i\ge1$,
\begin{equation}\label{eq:p3-leafrows}
 |w_i|\le C\big\{\ell^4+\ell/H+H^{-2}+\mathsf D_i^{-2}\big\}+C\big(1+\mathsf d^+_i-20b\big)^{3-s},
\end{equation}
and this holds also if $\rho_i<1$, the rows being bounded.

\emph{Counts.} (i) The fine faces of scale $\mathsf v$ lie in the middle planes of the cubes of side $\mathsf v$ of the trees, of which there are at most $4A/\mathsf v^3$; in spacings their total area is at most $CH^2/\mathsf v$, the boundaries of their tiles have total length at most $CH^2\mathsf v$, because $\mathsf wH\ge1/(2\mathsf v^2)$, and these boundaries consist of segments of length at least $1/(4\mathsf v^2)$. So the number of the sites within $t\ge1$ of the part of the grids on these faces is at most $CH^2\mathsf vt^2$ if $t\le\mathsf v^{-2}$, and at most $CH^2t/\mathsf v$ if $t\le\ell H$. With dyadic $t$ and $\mathsf v$, summing the first bound for $t\le\mathsf v^{-2}$ and the second for larger $t$,
\begin{equation}\label{eq:p3-finecount}
\begin{aligned}
 \sum_{i:\ \mathsf D_i\ge4\mathsf D_0}\mathsf D_i^{-2}+\#\{i:\ H\dist(x_i,\mathfrak L)<4\mathsf D_0\}&\le C\sum_{\mathsf v\le r}H^2\Big[\mathsf v\log\frac e{\mathsf v^2}+\mathsf v\Big]+\frac{CH^3}{(\ell H)^2}\\
 &\le CH^2\Big(r\log\frac er+\frac1{H\ell^2}\Big),
\end{aligned}
\end{equation}
where the term $CH^3(\ell H)^{-2}$ accounts for the sites with $\mathsf D_i=\ell H$. (ii) By \cref{lem:p3-rows}(c), for one good box the sum of $(1+H\dist(x_i,\mathsf W_{\mathsf t}))^{3-s}$ over all sites is at most $CLW$. The sites outside the columns whose nearest point of $\mathcal W^+$ lies on the top or the bottom of the set $\mathsf K_{\mathsf t}\cap\{|u_3|\le\frac74W\}$, and not on the walls, lie over this set at a height of at least $\frac14W$, so that $\mathsf d^+_i-20b\ge\frac18W$; the corresponding terms of \eqref{eq:p3-leafrows} add up to at most $CL^2W^{4-s}$ for one box. (iii) For the remaining sites outside $\mathsf N$ and outside the columns the nearest point of $\mathcal W^+$ lies in $\mathcal S^{\rm unc}$. By \eqref{eq:p3-tubecount} for $\mathcal S$, those of them at a distance larger than $\mathsf R+20b$ from $\mathcal S^{\rm unc}$ contribute at most $C_{\mathfrak S}H^2\mathsf R^{4-s}$ to the sum of the last term of \eqref{eq:p3-leafrows}. The set $\mathcal S^{\rm unc}$ is contained in the union of the closed set $\mathsf K_0=\mathcal S\setminus\bigcup_p\psi_p((-\varrho,\varrho)^2)$, of area at most $\eta$, and of the closure $\mathsf K_1$ of the part of the patches outside the footprints of the good boxes; the latter consists of the strips between the footprints, of the footprints of the boxes that are not good, and of the margins of the patches. For the fixed set $\mathsf K_0$ we use \eqref{eq:p3-tubecount} as it stands. The set $\mathsf K_1$ depends on $N$, so only the first inequality of \eqref{eq:p3-tubecount} is used for it, with $t=\mathsf R+20b$ and $\varsigma=2(t+b)h$: the set $(\mathsf K_1)_\varsigma$ is contained in the strips widened by $2\varsigma$ on each side, whose area is at most $C(\mathsf g+\eta L+\mathsf R)/L$ times $\HH^2(\mathcal S)$, in the margins widened by $\varsigma$, and in the neighbourhoods of radius $\varsigma$ of the footprints of the boxes that are not good; the areas of the last two sets tend to zero as $N\to\infty$, because the margins have width at most $10Lh$ and the area of the footprints of the boxes that are not good tends to zero. Hence
\begin{equation}\label{eq:p3-unccount}
 \limsup_{N\to\infty}H^{-2}\,\#\{i:\ H\dist(x_i,\mathcal S^{\rm unc})\le\mathsf R+20b\}\le C\mathsf R\Big[\eta+\HH^2(\mathcal S)\,\frac{\mathsf g+\eta L+\mathsf R}{L}\Big].
\end{equation}
(iv) The good boxes have disjoint footprints of area at least $(1-C\eta)(Lh)^2$; so their number is at most $(1+C\eta)\HH^2(\mathcal S)H^2/L^2$. The sites in $\mathsf N$ are within $20b$ of $\mathcal S^{\rm unc}$, or within $20b$ of the walls of a good box, of which there are at most $CL(W+1)$ for each box, or they are counted in \eqref{eq:p3-finecount}.

\emph{The coarse energy.} Let $x$ be a point of the footprint of a good box at which the classes $\mathsf c^1$, $\mathsf c^2$ are defined. The fields $\mathsf f^m_{\lambda^\pm}$ are parallel along the coordinate segments from the centres of the leaves, and their connection matrices are at most $C\ell$ near the box, by \cref{lem:hol}(b); the normal of the surface turns by at most $C_{\mathfrak S}Lh$ between $x_{\mathsf t}$ and $x$, which is within $2Lh$ of $x_{\mathsf t}$. So the transport of the datum $\mathsf d_{\mathsf t}$ from $x_{\mathsf t}$ to $x$ along the geodesic differs from $(\mathsf c^m_{Z^-}(x),\mathsf c^m_{Z^+}(x),\nu(x))$ by rotations with angles at most $C_{\mathfrak S}Lh$, and $\dG(\mathsf c^m_Z(x),\mathsf c^\infty_Z(x))\le C\ell^2$ by \eqref{eq:p3-tree}. By \eqref{eq:p3-taumod} and the invariance of $\tau_{3,s}$ under parallel transport, $\tau_{3,s}(\mathsf d_{\mathsf t})\le\tau_{3,s}(\mathsf c^1,\mathsf c^2,\nu)(x)+C\omega(C\ell^2+C_{\mathfrak S}Lh)$. As $\tau_{3,s}\ge0$ and the footprints are disjoint,
\begin{equation}\label{eq:p3-riemann}
 \sum_{\mathsf t\ \rm good}(Lh)^2\,\tau_{3,s}(\mathsf d_{\mathsf t})\le(1+C\eta)\,I_{\rm c}+o(1)\qquad(N\to\infty).
\end{equation}

\emph{Conclusion for $\hat X$.} We add \eqref{eq:p3-corerows} and \eqref{eq:p3-striprows} over the good boxes, \eqref{eq:p3-leafrows} over the leaf sites, with the counts (i)--(iii), and the bounded rows of the sites in $\mathsf N$, with the count (iv). With \eqref{eq:p3-riemann} and $u_{\mathsf t}\le\tau_{3,s}(\mathsf d_{\mathsf t})+C/k$, and since $H\ell^4+\ell+(H\ell^2)^{-1}+\epsilon_N+\epsilon'_N\to0$, we obtain
\begin{equation}\label{eq:p3-gridfinal}
\begin{aligned}
 \limsup_{N\to\infty}h^2\sum_iw_i(\hat X)\le{}&(1+C\eta)I_{\rm c}+C\HH^2(\mathcal S)\Big(\frac1k+\frac{W+1}L+\frac1W+W^{4-s}\Big)\\
 &+C\mathsf R\Big[\eta+\HH^2(\mathcal S)\,\frac{\mathsf g+\eta L+\mathsf R}{L}\Big]+C_{\mathfrak S}\mathsf R^{4-s}+C\,r\log\frac er .
\end{aligned}
\end{equation}

\subsection{Exactly \texorpdfstring{$N$}{N} points}\label{sec:p3-count}
The set $\hat X$ of \cref{sec:p3-gridrows} need not have $N$ points. We first count its points, and then change it in the interior of a few leaves. The leaf maps preserve the volume, and this is what makes the count possible.

\emph{The number of points of $\hat X$.} We claim that for large $N$
\begin{equation}\label{eq:p3-count}
 \big|\#\hat X-N\big|\le C_1H^2/\ell,
\end{equation}
with a constant $C_1$ that does not depend on the structure or on the parameters $\eta$, $k$, $\mathsf R$. Let $C_{\rm c}$ and $\mathsf D_0$ be the constants of \cref{lem:p3-onemap} and $\mathsf D_1=\max\{\mathsf D_0,16(3C_{\rm c}+1)\}$. For a leaf $\lambda$ let $E_\lambda$ be the set of the points $y\in\lambda$ which lie in a cell of the coarse cube of $\lambda$ and satisfy $H\dist(y,\mathfrak L\cup\mathcal S)\ge\mathsf D_1$.

\emph{(a) $\hat F_\lambda$ is injective on $E_\lambda$.} Let $y,y'\in E_\lambda$ with $\hat F_\lambda(y)=\hat F_\lambda(y')$. Then $|F_\lambda(y)-F_\lambda(y')|\le2C_{\rm c}$, hence $y'$ is within $3C_{\rm c}$ of $y$ in spacings, by \cref{lem:p3-leafmap}(a). \Cref{lem:p3-onemap} applies at $y$ with $\rho=3C_{\rm c}+1$, by \eqref{eq:p3-owngrid} and since $\mathsf d_{\rm c}(y)\ge\mathsf D_1$; its map $\mathsf G$ is injective, and $\mathsf G=\hat F_\lambda-\mathsf p$ on the part of the ball in $\lambda$. So $y=y'$. The same argument shows that the continuous extension of $\hat F_\lambda$ to the closure of $E_\lambda$ is injective, and that two points of $X^{\rm pre}\cap E_\lambda$ have distance at least $\frac89b$ in spacings.

\emph{(b) Volumes.} Let $\Omega=F_\lambda(\interior E_\lambda)$, a bounded open set of measure $H^3\vol(E_\lambda)$ (the boundary of $E_\lambda$ is a null set, because level sets of distance functions are null sets), and $\mathrm{id}+\psi=\hat F_\lambda\circ F_\lambda^{-1}$ on $\overline\Omega$, a continuous injective map with $|\psi|\le C_{\rm c}$. Its image of $\Omega$ lies in the neighbourhood of radius $C_{\rm c}$ of $\Omega$, and it contains every point $z\in\Omega$ with $\dist(z,\partial\Omega)>C_{\rm c}$: the maps $\mathrm{id}+t\psi$, $0\le t\le1$, do not take the value $z$ on $\partial\Omega$, so the degree of $\mathrm{id}+\psi$ at $z$ is that of the identity. Moreover the image of $\Omega$ is open, by the invariance of domain, and its boundary is the image of $\partial\Omega$. For a bounded open set $\Omega'\subset\R^3$ the number of the points of $L_3$ in $\Omega'$ differs from the measure of $\Omega'$ by at most the measure of the neighbourhood of radius $2$ of $\partial\Omega'$, the Voronoi cells of $L_3$ having unit volume and diameter less than $2$. We apply this to the image $\Omega'$ of $\Omega$, whose boundary lies within $C_{\rm c}$ of $\partial\Omega$; the points of $X^{\rm pre}$ in $\interior E_\lambda$ correspond to the points of $L_3$ in $\Omega'$. The other points of $X^{\rm pre}\cap E_\lambda$ lie on the boundary of $E_\lambda$; this set is separated, so their number is at most $C$ times the measure of the neighbourhood of radius $2$ of $\partial\Omega$. Altogether
\[
 \big|\#(X^{\rm pre}\cap E_\lambda)-H^3\vol(E_\lambda)\big|\le C\,H^3\vol\big(\{y:\ H\dist(y,\partial E_\lambda)\le2C_{\rm c}+4\}\big).
\]
The boundary of $E_\lambda$ lies in the union of the boundary of the leaf and of the set $\{H\dist(\cdot,\mathfrak L\cup\mathcal S)=\mathsf D_1\}$. There are at most $4A/\ell^3$ leaves, each with a boundary of area at most $C(\ell H)^2$ in spacings; the grid $\mathfrak L$ has total length at most $CH^2r$ in spacings, by the count (i) of \cref{sec:p3-gridrows}; and \eqref{eq:p3-tubecount} holds for the volumes of the neighbourhoods of $\mathcal S$. Hence
\begin{equation}\label{eq:p3-count1}
\begin{gathered}
 \sum_\lambda\big|\#(X^{\rm pre}\cap E_\lambda)-H^3\vol(E_\lambda)\big|\le CH^2/\ell+CH^2r+C_{\mathfrak S}H^2,\\
 0\le N-\sum_\lambda H^3\vol(E_\lambda)\le CH^2r+C_{\mathfrak S}H^2,
\end{gathered}
\end{equation}
the second because the sets $E_\lambda$ are disjoint and cover $M$ up to the neighbourhood of radius $\mathsf D_1h$ of $\mathfrak L\cup\mathcal S$, and $H^3A=N$.

\emph{(c) The collar.} Let $\mathcal Z$ be the set of the points within $4W+\mathsf D_1+20b$ of $\mathcal S$ or within $\mathsf D_1+3\mathsf D_0$ of $\mathfrak L$, in spacings. It contains the columns, the set $\mathsf N_0$ and the complement of the sets $E_\lambda$. Outside $\mathcal Z$ the set $\hat X$ is the set $X^{\rm pre}$, by the claim of \cref{sec:p3-gridrows}. Both $\hat X$ and the sets $X^{\rm pre}\cap E_\lambda$ are separated, and a ball of radius $b$ in spacings meets at most eight leaves; so together they have at most $C_{\mathfrak S}(W+1)H^2+CH^2r$ points in $\mathcal Z$. With \eqref{eq:p3-count1} this proves \eqref{eq:p3-count}, because $H^2/\ell\ge H^{2.3}/2$.

\emph{The modification.} Let $\mathsf m_N=N-\#\hat X$, so that $|\mathsf m_N|\le C_1H^2/\ell\le C_1H^{2.3}$. Choose $\mathsf n_{\rm c}=\lfloor H^{11/20}\rfloor$ leaves $\lambda$ whose distance from $\mathcal S$ is at least $\ell$; this is possible for large $N$, because the leaves that meet cells number at least $cA/\ell^3\ge cH^{9/10}$, and those within $\ell$ of $\mathcal S$ at most $C_{\mathfrak S}/\ell^2\le C_{\mathfrak S}H^{6/10}$. For each of them let $\mathsf Q_\lambda$ be the concentric coordinate cube of side $\ell/2$. In the neighbourhood of radius $\ell/12$ of $\mathsf Q_\lambda$ there are no corrections, no points of $\mathsf N_0$ and no points of columns, because it lies in the interior of the leaf, at a distance of at least $\frac1{12}\ell$ from the grid of its region and, like the leaf, far from $\mathcal S$; so $\hat X$ coincides there with the set $\{F_\lambda\in L_3\}$. Let
\[
 \mathsf V_\lambda=H^3\vol(\mathsf Q_\lambda),\qquad\mathsf V=\sum_\lambda\mathsf V_\lambda,\qquad\mathsf S=\mathsf n_{\rm c}(\ell H)^2;
\]
then $cH^{53/20}\le\mathsf V\le CH^{53/20}$ and $\mathsf S\le4H^{39/20}$.
For $\varsigma\in[\frac12,2]$ let $Y_\varsigma$ consist of the points of $\hat X$ outside the cubes $\mathsf Q_\lambda$ and of the points $y\in\mathsf Q_\lambda$ with $F_\lambda(y)\in\varsigma L_3$ and $H\dist(y,\partial\mathsf Q_\lambda)\ge b$. The numbers of the points of $L_3$ in $F_\lambda(\mathsf Q_\lambda)$, and of $\varsigma L_3$ in the image of the inset cube, differ from $\mathsf V_\lambda$ and from $\varsigma^{-3}\mathsf V_\lambda$ by at most $C(\ell H)^2$, because $F_\lambda$ maps $H^3$ times the volume to the Lebesgue measure. Hence, with a constant $C_2$,
\[
 \#Y_\varsigma=\#\hat X+(\varsigma^{-3}-1)\mathsf V+\mathsf e_\varsigma,\qquad|\mathsf e_\varsigma|\le C_2\mathsf S .
\]
Let
\[
 \varsigma=\Big(\frac{\mathsf V}{\mathsf V+\mathsf m_N+C_2\mathsf S}\Big)^{1/3},\qquad\text{so that}\quad|\varsigma-1|\le CH^{-7/20},\quad0\le\#Y_\varsigma-N\le2C_2\mathsf S .
\]
Finally let $X_N$ arise from $Y_\varsigma$ by removing $\#Y_\varsigma-N$ of the new points in the cubes, chosen with mutual distances at least $8b$ and at distance at least $8b$ from the boundaries of the cubes; this is possible because $\mathsf S/\mathsf V\to0$. Then $X_N$ has exactly $N$ points.

\emph{Separation and covering.} The new points of a cube are the points with $\varsigma^{-1}F_\lambda\in L_3$; by \eqref{eq:p3-leafbounds} their mutual distances are at least $\frac12b$ and every ball of radius $\frac34b$ in the cube contains a point with this property, for large $N$. The new points have distance at least $b$ from the other points of $Y_\varsigma$. So $X_N$ is $\frac12b$-separated. Let $z\in M$. If the distance of $z$ from the cubes is larger than $4b$, a point of $\hat X$ within $4b$ of $z$ lies outside the cubes and belongs to $X_N$. Otherwise $z$ lies in the neighbourhood of radius $\ell/12$ of one cube; let $\mathsf d$ be the distance of $z$ from the complement of this cube, so that $\mathsf d=0$ if $z$ lies outside. There is a point $z'$ outside the cube, at distance at least $\frac45b$ from it and within $\mathsf d+\frac45b$ of $z$, and a point of $\{F_\lambda\in L_3\}$ within $\frac34b$ of $z'$, which lies outside the cube and belongs to $X_N$; its distance from $z$ is at most $\mathsf d+\frac{31}{20}b$. If $\mathsf d\ge\frac32b$, there is a point $z''$ of the cube at distance at least $\frac74b$ from its boundary and within $2\sqrt3\,(\frac74b-\mathsf d)_+\le\frac9{10}b$ of $z$, a new point within $\frac34b$ of $z''$, and, if this one was removed, another new point within $\frac32b$ of it that was not removed. For the point $z''$ note that the cube is a coordinate cube of a chart in whose coordinates lengths differ from those of $M$ by factors at most $\sqrt2$: each of at most three coordinates has to be moved by at most $\sqrt2\,(\frac74b-\mathsf d)$, and the length of this displacement is at most $\sqrt2$ times its Euclidean length. In both cases $z$ has a point of $X_N$ within $4b$; here distances are measured in the coordinates of the leaf map, which differ from those of $M$ by factors $1+O(\ell^2)$, and the margins are larger than these errors.

\emph{Rows.} Let $\mathcal Q$ be the union of the cubes. A site of $\hat X$ outside $\mathcal Q$ is a site of $X_N$, and the two sets coincide within its distance from $\mathcal Q$; by \cref{lem:p3-rows}(a) and the count of the sites near a cube, the rows of these sites change by at most $C(\ell H)^2$ in sum for each cube, that is, by at most $C\mathsf S$ altogether. A new site $x_i$ which was not removed has a ball of radius $D_i$ in which the sites are the points with $\varsigma^{-1}F_\lambda\in L_3$, where $D_i+1$ is its distance from the boundary of the inset cube and from the removed points; by \eqref{eq:p3-newpatch} and \eqref{eq:p3-leafbounds},
\[
 |w_i(X_N)|\le C\big\{(\varsigma-1)^2+\ell^4+\ell/H+H^{-2}+(1+D_i)^{3-s}\big\}.
\]
There are at most $C\mathsf V$ new sites, the last terms add up to at most $C(\ell H)^2$ for each cube and to at most $C$ for each removed point. The sites of $\hat X$ in $\mathcal Q$, which were deleted, had rows at most $C\{\ell^4+\ell/H+H^{-2}+(\ell H)^{3-s}\}$ in absolute value, by the same estimate. Therefore
\[
 \sum_iw_i(X_N)\le\sum_iw_i(\hat X)+C\big\{\mathsf V\big[(\varsigma-1)^2+\ell^4+\ell/H+H^{-2}\big]+\mathsf S\big\}\le\sum_iw_i(\hat X)+CH^{39/20}.
\]

\emph{End of the proof of \cref{prop:p3-gridparticles}.} For every choice of the parameters $\eta$, $k$, $\mathsf R$ we have constructed sets $X_N$ of exactly $N$ points, for large $N$, which are $\frac12b$-separated and $4b$-covering, and whose scaled row sums $h^2\sum_iw_i(X_N)$ have an upper limit at most the right-hand side of \eqref{eq:p3-gridfinal}. Given $\epsilon'>0$, choose $\mathsf R$ with $C_{\mathfrak S}\mathsf R^{4-s}\le\epsilon'$, then $\eta$ with $C\eta I_{\rm c}+C\mathsf R\eta(1+\HH^2(\mathcal S))\le\epsilon'$, and then $k$ so large that the terms which contain $k$, $W$ or $1/L$ are at most $\epsilon'$ in sum; here $L\ge kW\ge k^2$ and $(\mathsf g+\eta L)/L=16b/L+5\eta$. So the upper limit is at most $I_{\rm c}+Cr\log(e/r)+9\epsilon'$. For every choice of the parameters the observed orientation fields of these sets converge to $U_{\mathfrak S}$ in $L^1(M)$, and on a flat torus so do the fields of their lifts (\cref{prop:p3-recfields} below). A diagonal sequence, with parameters that depend on $N$ and are chosen such that the scaled row sums converge and the $L^1$ distances of the fields from $U_{\mathfrak S}$ tend to zero (on a flat torus also those of the fields of the lifts from the lift of $U_{\mathfrak S}$), gives the sets of the proposition. \qed
\checked{The proof of \cref{prop:p3-upper} in \cref{sec:p3-upper,sec:p3-gridfield,sec:p3-leaves,sec:p3-gridrows,sec:p3-count} is written for this manuscript. It keeps the scheme of \cite[Sect.~5]{OKU}: sampling on random grids and dyadic transport; volume-preserving labels on leaves of side $H^{-3/10}$; the correction of Read and Shockley on the faces between leaves, on tiles of width $h/\mathsf v^2$; templates of the cell problem on the coarse faces; and a change of the lattice constant in $H^{11/20}$ cubes to reach the number $N$. The exponents: $H\ell^4\to0$, $H\ell^3\to\infty$, $(H\ell^2)^{-1}\to0$; $\mathsf V\asymp H^{53/20}$, $\mathsf S\asymp H^{39/20}$, $\mathsf V(\varsigma-1)^2\le CH^{39/20}$. Differences from the source: the samples are taken at the centres of the coarse cubes; the templates are uniform in the datum (\cref{lem:p3-templates}), so that each box receives a template for its own datum and no finite cover of the data with a tolerance is needed; the transition strips have the height $W$; and the count \eqref{eq:p3-count} is proved by the degree argument of step (b).}

\subsection{The observed orientation of the recovery sets}\label{sec:p3-recfields}
The observed orientation is defined in \cref{sec:p3-measured}, for the matching radius $\mathsf r=12$; as there, $\mathsf M$ is a compact Riemannian three-manifold with the geodesic distance or with chords, a flat torus, or $\R^3$. Let $C_{\rm loc}=(\rho_{\mathsf r}+K+5)\,b$, in spacing units, where $\rho_{\mathsf r}$ and $K$ are the constants of the proof of \cref{thm:p3-W}, which are the same for all spaces; this is the constant of the proof of \cref{prop:p3-tension}(b). The following lemma identifies the observed orientation on a patch that is described by a label map.
\begin{lemma}[Patches with a label map \stR, given \cref{thm:p3-W}]\label{lem:p3-strained}
Let $s\ge s_0$ and let $X\subset\mathsf M$ be a set of sites with spacing $h$ which is $c_0$-separated and $R_0$-covering in contact units. There are constants $\sigma_0>0$, $h_1>0$ and $C$, depending on $\mathsf M$ and on the constants fixed in the proof of \cref{thm:p3-W}, with the following property for $h\le h_1$. Let $i\in X$, let $v$ be the normal coordinates at $x_i$ in spacing units in an orthonormal frame $\mathsf f_i$, and suppose that the sites of $X$ in $B(x_i,C_{\rm loc}h)$ are exactly the points of this ball with $\mathsf G(v)\in L_3$, for a map $\mathsf G$ of class $C^1$ on $\{|v|<C_{\rm loc}\}$ with $|D\mathsf G-O|\le\sigma\le\sigma_0$ for an orthogonal matrix $O$. Then the site error satisfies $t_i\le C(\sigma+h^2)$, and every observed frame at $i$ is within $C(\sigma+h^2)$ of a frame $\mathsf f_iO^{-1}A$ with a signed permutation matrix $A$. In particular, if $C(\sigma_0+h_1^2)\le\eps_{\rm g}$, the site is good and its observed orientation is within $C(\sigma+h^2)$ of the class of the frame $\mathsf f_iO^{-1}$.
\end{lemma}
\begin{proof}
Lengths are in contact units, and $\varsigma=\sigma+h^2$. In the normal coordinates the distances of $\mathsf M$ between points of the ball are the Euclidean ones up to relative errors $O(h^2)$ (\cref{lem:p3-normal}), and $\mathsf G$ changes the Euclidean distances on the convex ball by factors in $[1-\sigma,1+\sigma]$. As $x_i$ is a site, $\mathsf G(0)\in L_3$; for a site $k$ of the ball let
\[
 \mathsf z'(k)=v^{1/3}\big(\mathsf G(v_k)-\mathsf G(0)\big)\in v^{1/3}L_3=L .
\]
Then $\mathsf z'$ is injective, its image contains $L\cap B(0,\rho_{\mathsf r}+K+4)$, as in the proof of \cref{lem:p3-rows}(d), and
\begin{equation}\label{eq:p3-strainedlabels}
 \big|\ell_{kl}-|\mathsf z'(k)-\mathsf z'(l)|\big|\le C\varsigma\,\ell_{kl}\qquad\text{for the sites $k,l$ of the ball.}
\end{equation}

\emph{No edits.} Two sites of the ball are at distance at least $1-C\varsigma\ge(1+\zeta)^{-1}$, if $\sigma_0$ and $h_1$ are small. So a site in $B(i,\rho_{\mathsf r}+K+4)$ has distance at least $(1+\zeta)^{-1}$ from all other sites of $X$ and belongs to the set $X'$ of \cref{lem:p3-reduction}. Every point of $B(i,\rho_{\mathsf r}+K+3)$ has a point of $L$ within $1/\sqrt2$ of its label, hence a site of $X'$ within $1$; so no point of this ball is an addition. Thus $X$ and $Y$ have the same sites in $B(i,\rho_{\mathsf r}+K+3)$.

\emph{Regular sites.} Let $k$ be a site in $B(i,\rho_{\mathsf r}+K+1)$. The twelve sites $j_a$ with $|\mathsf z'(j_a)-\mathsf z'(k)|=1$ exist and have $\hat\ell_{kj_a}\le(1+\zeta)(1+C\varsigma)\le1+\delta$, because $\zeta\le\delta/4$; all other sites have labels at distance at least $\sqrt2$ from $\mathsf z'(k)$ and $\hat\ell\ge\sqrt2-C\varsigma>1+\delta$. So $k$ has exactly these twelve contacts. With the star $u_a=\mathsf z'(j_a)-\mathsf z'(k)$ of cubic type, \eqref{eq:p3-strainedlabels} gives $|\hat\ell_{j_aj_b}-|u_a-u_b||\le2\zeta+C\varsigma\le\delta$, which is \eqref{eq:p3-regular}. Hence $k$ is regular of cubic type, and its contacts have the strains $|d_e|\le C\varsigma$. By \cref{prop:p3-recognition}(c) no site is marked. So the ball $B(i,\rho_{\mathsf r}+K+1)$ contains no edit, no deficient site and no marked site; its sites that belong to $Y_*$ have the charges $\sum_ed_e^2\le C\varsigma^2<1$, and the others have the charge zero. By the definition of the site error in \cref{sec:p3-recognition}, $t_i$ is the largest strain of a contact in $B(i,\rho_{\mathsf r})$, so $t_i\le C\varsigma$.

\emph{The frame.} Let $\omega^{\rm nc}_i=b^{-1}\exp_{x_i}^{-1}$ be the window of the normal coordinates, so that $\omega^{\rm nc}_i(k)=v^{1/3}v_k$, and let $\mathsf z$, $U^{\rm nc}$ be labels and a frame provided by \cref{lem:p3-patch} for this window, as in the proof of \cref{lem:p3-mesh}(a); the error of the window is $O(h^2)$, and $|\omega^{\rm nc}_i(k)-U^{\rm nc}\mathsf z(k)|\le C\varsigma$ for the sites $k$ with $|\mathsf z(k)|\le3$. On the other hand $|\mathsf z'(k)-O\,\omega^{\rm nc}_i(k)|\le\sigma|\omega^{\rm nc}_i(k)|$. Let $\mathcal T$ be the set of the sites with $|\mathsf z(k)|\le3$. Both $\mathsf z$ and $\mathsf z'$ are injective on $\mathcal T$, and two sites of $\mathcal T$ are in contact exactly if their labels are at distance one, for $\mathsf z$ by \cref{lem:p3-patch}(b) and for $\mathsf z'$ by the preceding step. By \cref{lem:p3-relabel} with $R=2$ there is $A\in\mathsf G$ with $\mathsf z'(k)=A\,\mathsf z(k)$ for $|\mathsf z(k)|\le2$. For the twelve sites with $\mathsf z(k)=u\in\mathsf S_{\rm c}$ this gives $|U^{\rm nc}u-O^{-1}Au|\le C\varsigma$, and as $\sum_uu\otimes u=4I$, $|U^{\rm nc}-O^{-1}A|\le C\varsigma$. The observed frame is $\mathsf f_iU^{\rm nc}$.
\end{proof}
\begin{proposition}[The fields of the recovery sets \stR, given \cref{thm:p3-W}]\label{prop:p3-recfields}
Let $X_N$ be the sets constructed in \cref{sec:p3-gridrows,sec:p3-count} for a regular coarse structure $\mathfrak S$ and for fixed parameters $\eta$, $k$, $\mathsf R$. Then
\[
 \int_M\dG\big(U(X_N),U_{\mathfrak S}\big)\,\dd\Vol\longrightarrow0\qquad(N\to\infty).
\]
If $M$ is a flat torus, the same holds for the observed orientation fields of the periodic lifts of the sets $X_N$, taken as flat configurations in $\R^3$ \textup{(\cref{sec:p3-flatlower})}: their $L^1$ distance from the lift of $U_{\mathfrak S}$ on a translate of a fundamental domain tends to zero, uniformly in the translate, in the modification of the lift \textup{(\cref{lem:p3-reduction})} and in the choice of the frames.
\end{proposition}
\begin{proof}
Let $\mathsf D_2\ge\max\{16\,C_{\rm loc},\ C_{\rm loc}+3\mathsf D_0,\ 4\mathsf D_0\}$ be a constant so large, and $N$ so large, that the bound $C(\ell^2+\mathsf D_2^{-1})$ of \cref{lem:p3-onemap}(ii) is at most the constant $\sigma_0$ of \cref{lem:p3-strained} and that the conclusion of that lemma gives good sites. Let $\mathcal G$ be the set of the sites $x_i$ of $\hat X$ with
\[
 H\dist(x_i,\mathfrak L)\ge\mathsf D_2,\qquad H\dist(x_i,\mathcal S)\ge4W+16\,C_{\rm loc}+20b+\mathsf D_2,\qquad H\dist(x_i,\mathcal Q)\ge C_{\rm loc},
\]
where $\mathcal Q$ is the union of the cubes of \cref{sec:p3-count}. By \eqref{eq:p3-owngrid} $\mathsf D_i\ge\mathsf D_2$ for these sites. For such a site the ball of radius $C_{\rm loc}$ in spacings does not meet the columns, the set $\mathsf N_0$ or the cubes; so in this ball $X_N=\hat X=X^{\rm pre}$, and \cref{lem:p3-onemap} applies with $\rho=C_{\rm loc}$. By its part (ii) and by \cref{lem:p3-strained}, applied with the frame $\mathsf e$ of the normal coordinates and with $O=(\mathsf f^m_\lambda(x_i))^{-1}\mathsf e$, the site is good, and its observed orientation is within $C(\ell^2+\mathsf D_i^{-1}+h^2)$ of the class of the frame $\mathsf eO^{-1}=\mathsf f^m_\lambda(x_i)$, that is, of $\mathsf c^m_Z(x_i)$. Let $p$ be a point whose nearest site is $x_i\in\mathcal G$; it is within $4bh$ of $x_i$. The observed orientation at $p$ is the parallel transport of that at $x_i$. The field $\mathsf f^m_\lambda$ is parallel along the coordinate segments from the centre of the leaf, so its transport from $x_i$ to $p$ differs from its value at $p$ by at most $C\ell h$; if $p$ lies in another leaf, the two tree frames at $p$ differ by at most $C\mathsf v^2\le C/\mathsf D_i$, as in the proof of \cref{lem:p3-onemap}; and $\dG(\mathsf c^m_Z,\mathsf c^\infty_Z)\le C\ell^2$ by \eqref{eq:p3-tree}. Hence
\[
 \dG\big(U(X_N)(p),U_{\mathfrak S}(p)\big)\le C\big(\ell^2+\mathsf D_i^{-1}+h\big).
\]
The Voronoi cells have volume at most $Ch^3$. By the Cauchy--Schwarz inequality and \eqref{eq:p3-finecount},
\[
 h^3\sum_{i\in\mathcal G}\mathsf D_i^{-1}\le h^3\,\big(CH^3\big)^{1/2}\Big(\sum_{i\in\mathcal G}\mathsf D_i^{-2}\Big)^{1/2}\le C\,h^{1/2}.
\]
The points whose nearest site does not belong to $\mathcal G$ lie within $4bh$ of the set of the points within $\mathsf D_2h$ of $\mathfrak L$, within $(4W+16C_{\rm loc}+20b+\mathsf D_2)h$ of $\mathcal S$, or within $C_{\rm loc}h$ of $\mathcal Q$. The volume of this set is at most $C\mathsf D_2^2\,rh+C_{\mathfrak S}(W+1)h+CH^{-7/20}$, by the bounds for the length of $\mathfrak L$ and for $\mathsf V$ in \cref{sec:p3-gridrows,sec:p3-count}. As $\dG\le\pi$, the integral tends to zero.

\emph{Lifts.} Let $M$ be a flat torus and $N$ so large that the balls of radius $C_{\rm loc}h$ are embedded. The normal coordinates at a site are Euclidean coordinates of the lift, and the lift has in the ball of radius $C_{\rm loc}h$ about a lifted site the same points as $X_N$ has about the site. So \cref{lem:p3-strained} for $\mathsf M=\R^3$ applies to the lift at the sites of $\mathcal G$, with the same map $\mathsf G$; the constant $C_{\rm loc}$ is the same for all spaces, and $\mathsf D_2$ is chosen so large that it serves for $M$ and for $\R^3$ alike; the parallel transport is trivial, and the estimate above holds for the field of the lift, with the same exceptional set, on every translate of a fundamental domain. The lemma holds for every modification of the lift and for every choice of the frames, so the bound is uniform in these choices.
\end{proof}

\subsection{The flat lower bound}\label{sec:p3-flatlower}
In this subsection and the next the space is $\R^3$. A \emph{flat configuration} with spacing $\eps$ is a set $X\subset\R^3$ of sites which is $c_0$-separated and $R_0$-covering in contact units, that is, with the distances $c_0b\eps$ and $R_0b\eps$, where $b=v^{-1/3}$ and $c_0\le1\le R_0$ are fixed. Throughout, $s\ge s_0$, the threshold of \cref{thm:p3-W}. The set $Y$, the charges $q_i$, the site errors $t_i$ for the matching radius $\mathsf r=12$, the good sites and the observed orientation are those of \cref{sec:p3-W,sec:p3-recognition,sec:p3-measured}. In flat space no site is marked, $\cE=0$, and the window at a site $i$ is $p\mapsto(p-x_i)/(b\eps)$ at every scale, without error. So the observed frame at a good site $i$ is the frame $U_i\in\SO(3)$ of \cref{lem:p3-mesh}(a), with the labels $\mathsf z_i$, for which
\begin{equation}\label{eq:p3-flatframe}
 \big|(b\eps)^{-1}(x_k-x_i)-U_i\mathsf z_i(k)\big|\le C\,t_i\qquad(k\in\mathcal S^i),
\end{equation}
and the observed orientation at a point is the class of $U_i$ for the nearest site $i$ of $X$, if this site is good, and a fixed class otherwise; it is constant on the Voronoi cell of every good site, and this cell contains the ball of radius $\frac12c_0b\eps$ about the site. The class of $U_i$ is the class of the lattice $x_i+\eps U_iL_3$ which the configuration resembles near $x_i$. The rows $w_i(X)$ are in the spacing units of the configuration. All these notions are invariant under dilations and rigid motions of the configuration; in particular $w_i(X)=w_i(\eps^{-1}X)$, the right-hand side for the spacing $1$. Constants $C$ depend on $c_0$, $R_0$, $s$ and on the constants fixed in the proof of \cref{thm:p3-W}. Two classes $c^\pm$ with representatives $A^\pm\in\SO(3)$ are fixed, points are written $x=(x',z)$, the cell problem is that of the normal $e_3$ with the tangential axes $e_1,e_2$, and $\Lambda^\pm=A^\pm L_3$.
\begin{lemma}[Matching a lattice \stR]\label{lem:p3-match}
Let $X$ be a flat configuration with spacing $1$. There are constants $C_{\rm m}$ and $c_{\rm m}>0$ such that the following holds for $\mathsf R\ge1$, $0<\varsigma\le1$ and $\delta=c_{\rm m}\varsigma\,\mathsf R^{-3}$. Let $y\in\R^3$, let $c$ be a class, and suppose that every site $i$ of $X$ in $B(y,8\mathsf R+C_{\rm m})$ has $t_i\le\delta$ and an observed orientation at distance at most $\delta$ from $c$. Then for every representative $A$ of $c$ there are $\mathsf t\in\R^3$ and an injective map $p\mapsto x(p)$ from $(AL_3+\mathsf t)\cap B(y,\mathsf R)$ into $X$, whose image contains $X\cap B(y,\mathsf R-1)$, with $|x(p)-p|\le\varsigma$ for all $p$.
\end{lemma}
\begin{proof}
In this proof $d=|\cdot|/b$ is the distance in contact units, $B_{\rm c}(p,\rho)$ is the ball of radius $\rho$ for $d$, and $\mathsf R'=\mathsf R/b$. We take $c_{\rm m}\le\eps_{\rm g}$, so that $\delta\le\eps_{\rm g}<1$ and all sites in question are good. Recall from the proof of \cref{prop:p3-recognition}(b): if $t_i<1$, the sets $X$ and $Y$ have the same sites in $B_{\rm c}(i,\rho_{\mathsf r})$, these sites are regular and of cubic type, and the contacts in this ball have strains at most $t_i$. In particular every point of $B_{\rm c}(i,\rho_{\mathsf r}-2)$ has a site of $X$ within $2$, because $Y$ is $2$-covering.

\emph{The sites near $y$.} Let $\mathsf R''=6\mathsf R'+7R_0+R_*+44$, and let $C_{\rm m}$ be so large that $B_{\rm c}(y,\mathsf R''+R_0+2)$ is contained in the ball of the statement; so all sites of $X$ in it have $t_i\le\delta$. Then every point $p\in B_{\rm c}(y,\mathsf R''+2)$ has a site of $X$ within $2$. Indeed, let $i\in X$ with $d(i,p)\le R_0$. If $d(i,p)>\rho_{\mathsf r}-2$, the point of the segment from $x_i$ to $p$ at the distance $\rho_{\mathsf r}-3$ from $i$ has a site $i_1\in X$ within $2$, and $d(i_1,p)\le d(i,p)-(\rho_{\mathsf r}-5)$; after finitely many such steps we arrive at a site $i'\in X$ with $d(i',p)\le\rho_{\mathsf r}-2$, and all these sites lie within $R_0$ of $p$. Consequently every site $j$ of $Y$ in $B_{\rm c}(y,\mathsf R'')$ lies within $2$ of a site $i\in X$ with $t_i\le\delta$; so it belongs to $X$, it is regular and of cubic type, and all contacts with an endpoint in $B_{\rm c}(y,\mathsf R'')$ have strains at most $\delta$.

\emph{The patch.} Let $i_0\in X$ with $d(i_0,y)\le R_0$, and $n=\lceil3(\mathsf R'+R_0+2)\rceil+9$; then $2n+R_*+11+R_0\le\mathsf R''$. \Cref{lem:p3-patch} applies at $i_0$ with the window $p\mapsto(p-x_{i_0})/b$, at a dyadic scale $D$ with $\varkappa_0D\ge2n+R_*+4$, and with this $n$, provided that $10C_{\mathsf c}n^2\delta\le\frac1{100}$: every site in $B_{\rm c}(i_0,2n+R_*)$ is regular and of cubic type, and $E\le\delta$ in \eqref{eq:p3-patchsmall}. It gives $U\in\mathrm O(3)$ and an injective map $\mathsf z\colon\mathcal S_n\to L$ with $\mathsf z(i_0)=0$,
\[
 \big|b^{-1}(x_k-x_{i_0})-U\mathsf z(k)\big|\le10\,C_{\mathsf c}n^2\delta\quad(k\in\mathcal S_n),\qquad\mathsf z(\mathcal S_n)\supset L\cap B(0,n/3),
\]
and $\mathcal S_n$ contains every site $k$ with $d(i_0,k)\le\frac{n-6}3-1$, in particular every site with $d(i_0,k)\le\mathsf R'+R_0+2$. The sites of $\mathcal S_n$ lie in $B_{\rm c}(i_0,2n)$ and belong to $X$. Replacing $(\mathsf z,U)$ by $(-\mathsf z,-U)$ we may assume $\det U=1$.

\emph{The class.} Let $U_{i_0}$ and $\mathsf z_{i_0}$ be the observed frame at $i_0$ and its labels, as in \eqref{eq:p3-flatframe}; they are provided by the same lemma with $n=45$. Let $\mathcal T$ be the set of the sites with $|\mathsf z_{i_0}(k)|\le3$. These sites are joined to $i_0$ by at most nine contacts (\cref{lem:p3-patch}(c)), so they belong to $\mathcal S_9\subset\mathcal S_{n-1}$, and by \cref{lem:p3-patch}(b) for the two labellings the contacts in $\mathcal T$ correspond to the pairs of labels at distance one, for $\mathsf z_{i_0}$ and for $\mathsf z$. By \cref{lem:p3-relabel} with $R=2$ there is $A'\in\mathsf G$ with $\mathsf z(k)=A'\mathsf z_{i_0}(k)$ for $|\mathsf z_{i_0}(k)|\le2$. For the twelve sites in contact with $i_0$, whose labels $\mathsf z_{i_0}(k)$ are the twelve spokes $u$, the two estimates give $|(U_{i_0}-UA')u|\le Cn^2\delta$; as $\sum_uu\otimes u=4I$, this gives $|U_{i_0}-UA'|\le Cn^2\delta$, and $\det A'=1$, both frames being proper and the error small. So the class of $U$ is within $Cn^2\delta$ of the class of $U_{i_0}$, which is within $\delta$ of $c$; by the definition of $\dG$ there is $g\in G_3$ with $|U-Ag|\le Cn^2\delta$.

\emph{The map.} Let $\mathsf t=x_{i_0}$. As $G_3$ preserves $L$ and $bL=L_3$, the points of $AL_3+\mathsf t$ are the points $p=x_{i_0}+bAgz$, $z\in L$. For such a point in $B(y,\mathsf R)$ we have $|z|\le\mathsf R'+R_0\le n/3$, so $z=\mathsf z(k)$ for a unique site $k\in\mathcal S_n$; let $x(p)=x_k$. This map is injective, and
\[
 |x(p)-p|\le b\,\big|b^{-1}(x_k-x_{i_0})-Uz\big|+b\,|U-Ag|\,|z|\le Cn^3\delta .
\]
A site $k\in X$ with $x_k\in B(y,\mathsf R-1)$ has $d(i_0,k)\le\mathsf R'+R_0$ and belongs to $\mathcal S_n$; the point $p=x_{i_0}+bAg\,\mathsf z(k)$ is within $Cn^3\delta$ of $x_k$. As $n\le C\mathsf R$, we can choose $c_{\rm m}$ so small that $Cn^3\delta\le\varsigma$ and $10C_{\mathsf c}n^2\delta\le\frac1{100}$ for $\delta=c_{\rm m}\varsigma\mathsf R^{-3}$; then $p\in B(y,\mathsf R)$ and $x(p)=x_k$.
\end{proof}
For $L>0$ and $0<\mathsf h\le\frac18$ let
\[
 \mathsf s=[-\tfrac L2,\tfrac L2)^2,\qquad\psi(z)=\min\Big\{1,\frac{(2\mathsf hL-|z|)_+}{\mathsf hL}\Big\},\qquad\bar f(x)=\ind_{\mathsf s}(x')\,\psi(z).
\]
\begin{lemma}[Surgery \stR]\label{lem:p3-surgery}
There are constants $T_0$, $\varsigma_0>0$, $C$ and net bounds $(q^\sharp,Q^\sharp)$ with $q^\sharp\le q_*$ and $Q^\sharp\ge Q_*$, which depend only on $c_0$, $R_0$, $s$ and on the constants fixed in the proof of \cref{thm:p3-W}, and for every integer $T\ge T_0$ and every $\varsigma\in(0,\varsigma_0]$ constants $\delta_T>0$ and $C_T$, which depend also on $T$ and $\varsigma$, with the following property. Let $X$ be a flat configuration with spacing $1$, $0<\mathsf h\le\frac18$, $L\ge C_T\mathsf h^{-2}$, and $k$ an integer with $1\le k\le1/(5\mathsf h)$. Let $\mathsf J$ be the number of the sites $i$ of $X$ with $|x_i'|_\infty\le\frac L2+C_T$ and $\mathsf hL-C_T\le\pm z_i\le2\mathsf hL+C_T$, for one of the two signs, for which $t_i>\delta_T$ or the observed orientation has distance larger than $\delta_T$ from $c^\pm$. Then
\begin{equation}\label{eq:p3-surgery}
 \sum_{i}\bar f(x_i)\,w_i(X)\ \ge\ L^2\,S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)-CL^2\Big(T\varsigma+\frac1T+T^{4-s}+\mathsf h\Big)-C_T\,\frac{\mathsf J}{\mathsf hL}-C_TL .
\end{equation}
\end{lemma}
\begin{proof}
Let $z_+\in[\mathsf hL,2\mathsf hL]$ and $z_-\in[-2\mathsf hL,-\mathsf hL]$; they are chosen at the end. Let $\mathsf P=\mathsf s\times(z_-,z_+)$. We describe the construction at the \emph{upper cut} $\{z=z_+\}$. At the lower cut it is the mirror image under $z\mapsto-z$, with $c^-$, $\Lambda^-$ and $z_-$ in the place of $c^+$, $\Lambda^+$ and $z_+$. We write $|x|_\infty$ for the largest of the absolute values of the three coordinates, and a \emph{cube} is an open cube $\{x:|x-u|_\infty<\rho\}$.

\emph{Tiles.} The \emph{tiles} are the squares $\tau=T^2(m+[0,1)^2)$, $m\in\Z^2$, that are contained in $\mathsf s$; the rest of $\mathsf s$ is the \emph{margin}, of area at most $4LT^2$. Let $\mathsf R_T=3T^2$ and $\delta_T=c_{\rm m}\varsigma\mathsf R_T^{-3}$, and for a tile let $y_\tau$ be the point over its centre at the height $z_+$. The tile is \emph{good} if every site $i$ of $X$ in $B(y_\tau,8\mathsf R_T+C_{\rm m})$ has $t_i\le\delta_T$ and an observed orientation within $\delta_T$ of $c^+$, and \emph{bad} otherwise; $\beta_+$ denotes the union of the bad tiles and of the margin. For a good tile \cref{lem:p3-match} gives a translation $\mathsf t_\tau$ and a map $x_\tau$ on the points of $\Lambda_\tau=\Lambda^++\mathsf t_\tau$ in $B(y_\tau,\mathsf R_T)$; for $T\ge T_0$ the ball $B(y_\tau,\mathsf R_T-2)$ contains the ball of radius $T$ about every point of
\[
 \mathsf C_\tau=\tau\times[z_+-2T,\,z_++T].
\]
Choose $\mathsf p_\tau\in L_3$ such that $\mathsf d_\tau=(A^+)^{-1}\mathsf t_\tau-\mathsf p_\tau$ has norm at most $b$, and let, with the function $\chi$ of the tiling construction in the proof of \cref{prop:p3-tension}(d),
\[
 G_\tau(x)=(A^+)^{-1}(x-\mathsf t_\tau)+\chi\Big(\frac{z-z_+}T\Big)\mathsf d_\tau,\qquad\mathcal G_\tau=\{p:\ G_\tau(p)\in L_3\}.
\]
Then $\mathcal G_\tau$ coincides with $\Lambda_\tau$ on $\{z\le z_++\frac14T\}$ and with $\Lambda^+$ on $\{z\ge z_++\frac34T\}$, and $|DG_\tau-(A^+)^{-1}|\le C/T$, $|D^2G_\tau|\le C/T^2$. For $T\ge T_0$, with $T_0$ so large that $C/T_0\le\zeta$, the map $G_\tau$ changes distances by factors between $\frac78$ and $1+\zeta$, the set $\mathcal G_\tau$ is $q_*$-separated, every ball of radius $b$ contains a point of it, as in the proof of \cref{prop:p3-tension}(d), and by \eqref{eq:p3-newpatch} with $D=T$ its rows are at most $C(T^{-2}+T^{3-s})\le CT^{-2}$ in absolute value. For $p\in\mathcal G_\tau$ let
\[
 \mathsf{dis}_\tau(p)=x_\tau(p)\ \text{ if }z(p)<z_+\text{ and }p\in B(y_\tau,\mathsf R_T),\qquad\mathsf{dis}_\tau(p)=p\ \text{ otherwise},
\]
and $\mathcal D_\tau=\mathsf{dis}_\tau(\mathcal G_\tau)$. The map $\mathsf{dis}_\tau$ moves the points by at most $\varsigma$; so it is injective, $\mathcal D_\tau$ is $(q_*-2\varsigma)$-separated, and every ball of radius $b+\varsigma$ contains a point of it. Moreover
\begin{equation}\label{eq:p3-cutlabels}
 \mathcal D_\tau\cap\{z<z_+-\varsigma\}\cap B(y_\tau,\mathsf R_T-2)=X\cap\{z<z_+-\varsigma\}\cap B(y_\tau,\mathsf R_T-2):
\end{equation}
a site of $X$ in this set is $x_\tau(p)$ for a point $p\in\Lambda_\tau$ with $z(p)<z_+$, hence equal to $\mathsf{dis}_\tau(p)$; and a point $\mathsf{dis}_\tau(p)$ in this set is not $p$ with $z(p)\ge z_+$, so it is the site $x_\tau(p)$.

\emph{The new set.} Let $X''$ be the union of the following sets and of their mirror images at the lower cut:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item the sites $x$ of $X$ with $x'\in\mathsf s$ and $z_-+2<z<z_+-2$;
\item for every good tile $\tau$, the points of $\mathcal D_\tau$ which lie over $\tau$ at heights $z\ge z_+-2$;
\item the sites of $X$ over $\beta_+$ at the heights $z_+-2\le z<z_+$, and the points of $\Lambda^+$ over $\beta_+$ at the heights $z\ge z_+$;
\item outside the column over $\mathsf s$, the points of $\Lambda^+$ with $z\ge0$ and of $\Lambda^-$ with $z<0$.
\end{enumerate}
We assume $\mathsf hL\ge4T$; then the sets $\mathsf C_\tau$ lie above the height $2T$, and the sets of the two cuts are far apart. By \eqref{eq:p3-cutlabels} and its mirror image,
\begin{equation}\label{eq:p3-surg-regions}
\begin{gathered}
 X''=X\ \text{ on }\ \mathsf s\times(z_-+\varsigma,\,z_+-\varsigma)\ \cup\ \beta_+\times[0,z_+),\qquad X''=\mathcal D_\tau\ \text{ on }\ \mathsf C_\tau\ \text{ for a good tile }\tau,\\
 X''=\Lambda^+\ \text{ on }\ \{z\ge z_++\tfrac34T\}\ \cup\ \beta_+\times[z_+,\infty)\ \cup\ (\R^2\setminus\mathsf s)\times[0,\infty),
\end{gathered}
\end{equation}
in the sense that the two sets have the same points in the region named; and correspondingly at the lower cut, with $\Lambda^-$ on $(\R^2\setminus\mathsf s)\times(-\infty,0)$. The sets $X$, $\Lambda^\pm$ and $\mathcal D_\tau$ are the \emph{models}. The \emph{walls} are the following sets and their mirror images:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the parts at the heights $z_--T\le z\le z_++T$ of the vertical planes over the four sides of $\mathsf s$;
\item the parts at the heights $z_+-2\le z\le z_++T$ of the vertical planes over the sides of the tiles;
\item the part of the plane $\{z=z_+\}$ over $\beta_+$;
\item the part of the plane $\{z=0\}$ outside the column over $\mathsf s$.
\end{enumerate}
Let $\mathfrak d(x)$ be the distance of $x$ from the walls in the norm $|\cdot|_\infty$, $Q_1=(R_0+2)b$ and $Q^\sharp=2Q_1$. Let $X'$ be the set of the points of $X''$ with $\mathfrak d\ge Q_1$, let $\mathsf F$ be a maximal set of points at distance at least $Q^\sharp$ from one another and from $X'$, and
\[
 X^\sharp=X'\cup\mathsf F,\qquad\mathsf N^\sharp=\{x:\ \mathfrak d(x)<Q^\sharp\},\qquad W=4\mathsf hL+2T+2Q^\sharp .
\]

\emph{Cubes that meet no wall.} We assume $T_0\ge8Q^\sharp+16$ and $\varsigma_0\le1$. \emph{Claim: on every cube of side at most $2Q^\sharp$ which meets no wall, $X''$ coincides with one of the models.} Let $D\times I$ be such a cube, with a square $D$ and an interval $I$. If $I$ does not meet $[z_--T,z_++T]$, the cube lies in $\{z>z_++T\}$ or in $\{z<z_--T\}$, and $X''=\Lambda^\pm$ on it. Otherwise $D$ does not meet the boundary of $\mathsf s$, by \textup{(i)}. If $D$ lies outside $\mathsf s$, then $0\notin I$ by \textup{(iv)}, and $X''=\Lambda^\pm$ on the cube. Let $D\subset\mathsf s$; by the symmetry we may assume that $I\subset(z_-+2,\infty)$. If $I\subset(-\infty,z_+-\varsigma)$, then $X''=X$ on the cube, and if $I\subset(z_++\frac34T,\infty)$, then $X''=\Lambda^+$. In the remaining case $I\subset(z_+-\varsigma-2Q^\sharp,z_++T)$ and $I$ meets $[z_+-2,z_++T]$, so $D$ meets no side of a tile, by \textup{(ii)}: either $D$ lies in a good tile $\tau$, the cube lies in $\mathsf C_\tau$ and $X''=\mathcal D_\tau$ on it; or $D\subset\beta_+$, then $z_+\notin I$ by \textup{(iii)}, and $X''=\Lambda^+$ on the cube if $I$ lies above $z_+$, and $X''=X$ if it lies below. This proves the claim.

\emph{$X^\sharp$ is a competitor.} Let $\varsigma_0=\frac1{16}\min\{c_0b,q_*\}$ and $q^\sharp=\min\{c_0b,\,q_*-2\varsigma_0\}$; then $\varsigma_0\le q^\sharp/8$. All models are $q^\sharp$-separated, and every point of the space has a point of each of the models $X$ and $\Lambda^\pm$ within $R_0b$, and a point of $\mathcal D_\tau$ within $2b$. Two points $u,u'\in X'$ with $|u-u'|<q^\sharp$ would lie in the cube of side $2Q_1$ about $u$, which meets no wall; this contradicts the claim. So $X'$ is $q^\sharp$-separated, and $X^\sharp$ is $q^\sharp$-separated and $Q^\sharp$-covering by \cref{lem:p3-rows}(b). Next, $\mathsf F\subset\mathsf N^\sharp$: let $\mathfrak d(y)\ge Q^\sharp$. The cube of side $2Q^\sharp$ about $y$ meets no wall, so $X''$ coincides on it with a model, which has a point $u$ within $(R_0+1)b$ of $y$. Then $u\in X''$ and $\mathfrak d(u)\ge Q^\sharp-(R_0+1)b\ge Q_1$, so $u\in X'$ and $|u-y|<Q^\sharp$; hence $y\notin\mathsf F$. Consequently
\begin{equation}\label{eq:p3-surg-out}
 X^\sharp\setminus\mathsf N^\sharp=X''\setminus\mathsf N^\sharp ,
\end{equation}
and $X^\sharp$ coincides with $\Lambda^\pm$ on $\{\pm z\ge2\mathsf hL+T+Q^\sharp\}=\{\pm z\ge W/2\}$, since the walls lie at the heights $|z|\le2\mathsf hL+T$. Let $C_T\ge8T+8Q^\sharp$. Then $W\le5\mathsf hL\le L/k$, and $W\ge4\mathsf hL\ge4C_T/\mathsf h\ge k$, $L\ge k$. So $X^\sharp$ is a competitor for $(c^-,c^+,e_3;L,W)$ with the net bounds $(q^\sharp,Q^\sharp)$, for the column $\mathsf s\times[-W,W)$, and
\begin{equation}\label{eq:p3-surgery1}
 w\big(X^\sharp;\mathsf s\times[-W,W)\big)\ge L^2\,S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3).
\end{equation}

\emph{Rows.} The rows are bounded, and \cref{lem:p3-rows} applies to all the sets that occur, with the net bounds $(\frac12q^\sharp,Q^\sharp)$. Let $\mathsf a$ be the total area of the bad tiles of the two cuts and of the margin. The walls consist of four rectangles with the sides $L$ and at most $4\mathsf hL+2T$; of at most $8L^2T^{-4}$ rectangles with the sides $T^2$ and $T+2$; of the bad tiles, squares of side $T^2$ of total area at most $\mathsf a$; of parts of eight rectangles with the sides $L$ and $T^2$, which contain the margins; and of the wall \textup{(iv)}. For a site $x_i\in X^\sharp\setminus\mathsf N^\sharp$ let $\mathsf d_i=\mathfrak d(x_i)-Q^\sharp\ge0$. In the open ball of radius $\mathsf d_i$ about $x_i$ the sets $X^\sharp$ and $X''$ coincide, by \eqref{eq:p3-surg-out}. By \cref{lem:p3-rows}(c), applied to these rectangles, and because a site of the column at a height $z_--T\le z\le z_++T$ is not farther from the walls \textup{(i)} than from the wall \textup{(iv)}, while the other sites of the column have distance at least $\mathsf hL$ from the wall \textup{(iv)},
\begin{equation}\label{eq:p3-surg-tails}
 \#\big(X^\sharp\cap\mathsf N^\sharp\cap\mathsf K\big)+\!\!\sum_{x_i\in X^\sharp\cap\mathsf K\setminus\mathsf N^\sharp}\!\!(1+\mathsf d_i)^{3-s}\ \le\ C\Big(\mathsf hL^2+\frac{L^2}T+\mathsf a+LT^2+L^2T^{4-s}\Big),\qquad\mathsf K=\mathsf s\times[-W,W),
\end{equation}
and the same bound holds for the sites of $X$ in $\mathsf K$ in the place of those of $X^\sharp$. We divide the sites of $X^\sharp$ in $\mathsf K\setminus\mathsf N^\sharp$ into four groups; the sites below the height $0$ are treated in the same way.

\emph{1. Inner sites:} $0\le z_i<z_+-2T$. These are sites of $X$, by \eqref{eq:p3-surg-regions}. Let $D_i=\min\{\mathsf d_i,\,z_+-\varsigma-z_i,\,z_i-z_--\varsigma\}$. The open ball of radius $D_i$ about $x_i$ lies over $\mathsf s$: its centre does, at a height at which the walls \textup{(i)} are present, and if the ball contained a point over the complement of $\mathsf s$, the point of the boundary of $\mathsf s$ on the horizontal segment between the two, taken at the height of the centre, would be a point of a wall at a distance less than $\mathsf d_i$. So $X^\sharp=X''=X$ on this ball by \eqref{eq:p3-surg-regions}, and by \cref{lem:p3-rows}(a)
\[
 w_i(X^\sharp)\le w_i(X)+C(1+\mathsf d_i)^{3-s}+C(z_+-z_i)^{3-s}+C(z_i-z_-)^{3-s}.
\]
A layer of height one of the column contains at most $CL^2$ sites; so the last two terms add up to at most $CL^2\sum_{j\ge0}(2T+j)^{3-s}+CL^2\,\mathsf hL\,(\mathsf hL)^{3-s}\le CL^2T^{4-s}$.

\emph{2. Collars of good tiles:} $x_i\in\mathsf C_\tau$ for a good tile $\tau$. Let $D_i=\min\{\mathsf d_i,T\}$ and $\mathsf B_i=B(x_i,D_i)$. This ball lies in $B(y_\tau,\mathsf R_T-2)$, and it lies over $\mathsf s$ by the argument of the first group for the walls \textup{(i)}. Its points at the heights between $z_+-2$ and $z_++T$ lie over $\tau$: if $y$ is such a point of the ball with $y'\notin\tau$, let $p'$ be the point at which the segment from $x_i'$ to $y'$ leaves $\tau$; then $p=(p',z(y))$ is a point of a wall \textup{(ii)}, and $|p-x_i|\le|y-x_i|<D_i\le\mathsf d_i<\mathfrak d(x_i)$, which is impossible. So $X''=\mathcal D_\tau$ on $\mathsf B_i$: at the heights between $z_+-2$ and $z_++T$ by \eqref{eq:p3-surg-regions}, above them because both sets are $\Lambda^+$ there, and below them by \eqref{eq:p3-surg-regions} and \eqref{eq:p3-cutlabels}. Let $x_i=\mathsf{dis}_\tau(p)$. By \cref{lem:p3-rows}(a) for $X^\sharp$ and $\mathcal D_\tau$, by \cref{lem:p3-rows}(e) for $\mathcal D_\tau$ and $\mathcal G_\tau$, and by the bound for the rows of $\mathcal G_\tau$,
\[
 |w_i(X^\sharp)|\le C(1+D_i)^{3-s}+C\varsigma+|w_p(\mathcal G_\tau)|\le C\big((1+\mathsf d_i)^{3-s}+\varsigma+T^{-2}\big).
\]
There are at most $CL^2T$ such sites.

\emph{3. Collars of $\beta_+$:} the sites over $\beta_+$ at the heights between $z_+-2T$ and $z_++T$. There are at most $CT\mathsf a+CLT$ of them, the margin being contained in four strips of length $L$.

\emph{4. Lattice sites:} $z_i>z_++T$. Let $D_i=\min\{\mathsf d_i,\,z_i-z_+-\frac34T\}$. On the ball of radius $D_i$ about $x_i$ we have $X^\sharp=X''=\Lambda^+$, so $|w_i(X^\sharp)|\le C(1+\mathsf d_i)^{3-s}+C(z_i-z_+-\frac34T)^{3-s}$, and the last terms add up to at most $CL^2T^{4-s}$.

\emph{The original rows.} A site of $X$ in $\mathsf P$ at a height $z_i\ge0$ which is not one of the inner sites lies in $\mathsf N^\sharp$, or over $\beta_+$ at a height of at least $z_+-2T$, or in $\mathsf C_\tau$ for a good tile $\tau$. In the last case the set which consists of the points $x_\tau(p)$, $p\in\Lambda_\tau\cap B(y_\tau,\mathsf R_T)$, and of the points of $\Lambda_\tau$ outside this ball coincides with $X$ on $B(x_i,T)$, and it corresponds to the lattice $\Lambda_\tau$ with displacements at most $\varsigma$; so $|w_i(X)|\le C(\varsigma+T^{3-s})$ by \cref{lem:p3-rows}(a),(e), the rows of a lattice being zero. Adding the four groups, the sites in $\mathsf N^\sharp$ and the sites below the height $0$, we obtain from \eqref{eq:p3-surg-tails}
\begin{equation}\label{eq:p3-surgery2}
 w\big(X^\sharp;\mathsf s\times[-W,W)\big)\le\sum_{x_i\in X\cap\mathsf P}w_i(X)+CL^2\Big(T\varsigma+\frac1T+T^{4-s}+\mathsf h\Big)+CT\,\mathsf a+CLT^2 .
\end{equation}

\emph{The choice of the cuts.} Let $z_+$ and $z_-$ be independent and uniformly distributed in their intervals. For every $z$ the probability of $z_-<z<z_+$ is $\psi(z)$, so the mean of $\sum_{X\cap\mathsf P}w_i(X)$ is $\sum_i\bar f(x_i)w_i(X)$. A tile is bad at the upper cut only if a site $i$ of $X$ with $t_i>\delta_T$, or with an observed orientation farther than $\delta_T$ from $c^+$, lies in $B(y_\tau,8\mathsf R_T+C_{\rm m})$. Such a site is one of the $\mathsf J$ sites of the statement, if $C_T\ge8\mathsf R_T+C_{\rm m}$; for a given site this happens for at most $C$ tiles, and only if $|z_i-z_+|\le8\mathsf R_T+C_{\rm m}$, an event of probability at most $CT^2/(\mathsf hL)$. So the mean of $\mathsf a$ is at most $CT^6\mathsf J/(\mathsf hL)+4LT^2$. Choosing $z_\pm$ such that the right-hand side of \eqref{eq:p3-surgery2}, a function of $(z_+,z_-)$ with finitely many values, does not exceed its mean, we obtain \eqref{eq:p3-surgery} from \eqref{eq:p3-surgery1}.
\end{proof}
Let $X_n$ be flat configurations with spacings $\eps_n\to0$. In flat space \cref{thm:p3-W} says: for every finitely supported weight $0\le g\le1$ on $X_n\cup Y_n$
\begin{equation}\label{eq:p3-flatW}
\begin{gathered}
 c\sum_ig_iq_i-C\,\flux(g)\ \le\ \sum_{i\in X_n}g_iw_i(X_n)\ \le\ C\Big(\sum_ig_iq_i+\flux(g)\Big),\\
 \flux(g)=\sum_i\sqrt{q_i}\sum_DD^{14-s}\osc_{B_{\rm c}(i,CD)}g,
\end{gathered}
\end{equation}
where $c>0$, $B_{\rm c}(i,\rho)$ is the ball of radius $\rho b\eps_n$ about $x_i$, the sums over $i$ are over the sites of $X_n\cup Y_n$, and the charges are bounded. A function on $\R^3$ is used as a weight through its values at the sites.
\begin{lemma}[Two estimates of the flux \stR]\label{lem:p3-fluxes}
Let $O\subset\R^3$ be bounded and open, and suppose that $\mathsf M=\sup_n\eps_n^2\sum_{x_i\in O}q_i<\infty$, the sum being over the sites of $X_n\cup Y_n$ in $O$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every Lipschitz function $g$ on $\R^3$ and every compact set $E\subset O$,
\[
 \eps_n^2\sum_i\sqrt{q_i}\sum_DD^{14-s}\,\ind_{\{B_{\rm c}(i,CD)\cap E\ne\emptyset\}}\,\osc_{B_{\rm c}(i,CD)}g\ \longrightarrow\ 0 .
\]
In particular $\eps_n^2\flux(g)\to0$ if $g$ has compact support in $O$.
\item Let $(y',z)$ be orthonormal coordinates centred at a point of $O$, $\ell>0$, $0<\mathsf h\le\frac18$, $\mathcal J\subset\Z^2$ finite, $\mathsf s_j=\ell(j+[-\frac12,\frac12)^2)$, $\psi_\ell(z)=\min\{1,(2\mathsf h\ell-|z|)_+/(\mathsf h\ell)\}$ and
\[
 g=\sum_{j\in\mathcal J}\ind_{\mathsf s_j}(y')\,\psi_\ell(z).
\]
Suppose that all points within $\mathsf h\ell$ of the cylinders $\mathsf s_j\times[-2\mathsf h\ell,2\mathsf h\ell]$, $j\in\mathcal J$, lie in a closed ball $\bar B\subset O$ of radius $\rho$. Then
\begin{equation}\label{eq:p3-cylflux}
 \limsup_{n\to\infty}\eps_n^2\flux(g)\le C\,\mathsf h\,\ell^2\,\#\mathcal J ,
\end{equation}
with a constant $C$ which depends only on $c_0$, $R_0$, $s$ and on the constants fixed in the proof of \cref{thm:p3-W}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $d_0$ be the distance of $E$ from the complement of $O$. The oscillation of $g$ over $B_{\rm c}(i,CD)$ is at most $2CDb\eps_n\Lip(g)$. For $CDb\eps_n<d_0$ the sites whose ball meets $E$ lie in $O$; their number is at most $C_O\eps_n^{-3}$, and by the Cauchy--Schwarz inequality the sum of $\sqrt{q_i}$ over them is at most $(C_O\eps_n^{-3}\cdot\eps_n^{-2}\mathsf M)^{1/2}$. For the larger $D$ there are at most $C_{O,d_0}D^3$ such sites, with bounded charges. As $s>18$, the expression is at most
\[
 C\Lip(g)\,(C_O\mathsf M)^{1/2}\,\eps_n^{1/2}\sum_DD^{15-s}+C_{O,d_0}\Lip(g)\,\eps_n^3\!\!\sum_{D\ge d_0/(Cb\eps_n)}\!\!D^{18-s}\ \longrightarrow\ 0 .
\]
If $g$ has compact support $E\subset O$, its oscillation over a ball that does not meet $E$ vanishes.

(b) Let $\mathcal V$ be the union of the rectangles $\partial\mathsf s_j\times[-2\mathsf h\ell,2\mathsf h\ell]$, $j\in\mathcal J$; there are $4\#\mathcal J$ of them, with the sides $\ell$ and $4\mathsf h\ell$. By \cref{lem:p3-rows}(c) in spacing units at most $C\#\mathcal J\,(\mathsf h\ell^2\eps_n^{-2}D+\ell\eps_n^{-1}D^2+D^3)$ sites lie within $CDb\eps_n$ of $\mathcal V$; for these we use that the oscillation is at most one and that the charges are bounded. Their contribution to $\eps_n^2\flux(g)$ is at most $C\#\mathcal J\,(\mathsf h\ell^2+\ell\eps_n+\eps_n^2)$. Let $x_i$ be a site whose ball $\mathsf B=B_{\rm c}(i,CD)$ does not meet $\mathcal V$. The part of $\mathsf B$ in the slab $|z|\le2\mathsf h\ell$ is convex, and no point of it lies over the boundary of a square $\mathsf s_j$, $j\in\mathcal J$; so it lies over one of these squares or over the complement of their union, and on $\mathsf B$ the function $g$ is equal to $\psi_\ell(z)$ or to zero. Hence $\osc_{\mathsf B}g\le\min\{1,2CDb\eps_n/(\mathsf h\ell)\}$, and the oscillation vanishes unless $\mathsf B$ meets one of the cylinders $\mathsf s_j\times[-2\mathsf h\ell,2\mathsf h\ell]$. For $CDb\eps_n\le\mathsf h\ell$ such sites lie in $\bar B$ and within $3\mathsf h\ell$ of the plane $z=0$; there are at most $C\rho^2\mathsf h\ell\eps_n^{-3}$ of them, and the sum of $\sqrt{q_i}$ over them is at most $(C\rho^2\mathsf h\ell\eps_n^{-3}\cdot\eps_n^{-2}\mathsf M)^{1/2}$. For the larger $D$ there are at most $C_{\rho,\mathsf h\ell}D^3$ such sites. So the contribution of these sites to $\eps_n^2\flux(g)$ is at most
\[
 C\,\frac{\eps_n}{\mathsf h\ell}\,\big(\rho^2\mathsf h\ell\,\mathsf M\big)^{1/2}\eps_n^{-1/2}\sum_DD^{15-s}+C_{\rho,\mathsf h\ell}\,\eps_n^2\!\!\sum_{D\ge\mathsf h\ell/(Cb\eps_n)}\!\!D^{17-s}\ \longrightarrow\ 0 .
\]
\end{proof}
\begin{proposition}[Flat lower bound \stR, given \cref{thm:p3-W}]\label{prop:p3-flat-lower}
Let $O\subset\R^3$ be bounded and open. Let $X_n$ be flat configurations with spacings $\eps_n\to0$ whose scaled charges in $O$ are bounded,
\[
 \sup_n\ \eps_n^2\!\!\sum_{i\in X_n\cup Y_n,\ x_i\in O}\!\!q_i<\infty ,
\]
and whose observed orientation fields $V_n$ converge in $L^1(O)$ to a field $V\in\cA_3(O)$, that is, $\int_O\dG(V_n,V)\,\dd x\to0$. Then for every Lipschitz function $f\colon\R^3\to[0,1]$ with compact support in $O$
\begin{equation}\label{eq:p3-flat-lower}
 \liminf_{n\to\infty}\ \eps_n^2\sum_{i}f(x_i)\,w_i(X_n)\ \ge\ \int_{J_V}f\,\tau_{3,s}(V^-,V^+,\nu_V)\,\dd\HH^2 .
\end{equation}
\end{proposition}
The integrand is a Borel function on $J_V$, by the continuity of $\tau_{3,s}$, and it does not depend on the orientation of the normal (\cref{prop:p3-tension}(d)). No bound for the area of $J_V$ is assumed, and none follows; that the right-hand side is finite is part of the statement, the left-hand side being bounded by \eqref{eq:p3-flatW} and \cref{lem:p3-fluxes}(a).
\begin{proof}
Constants $C$ do not depend on $n$ and on the parameters introduced below, unless indicated. We pass to a subsequence along which the left-hand side of \eqref{eq:p3-flat-lower} converges and the measures $\theta_n=\eps_n^2\sum_{x_i\in O}q_i\delta_{x_i}$ converge weakly$^*$ on the closure of $O$ to a finite measure $\theta$; let $\mathsf M=\sup_n\theta_n(O)$.

\emph{Step 1: good points and the covering.} Let $\mathsf T=T_3(V)$, a function of bounded variation on $O$ whose derivative is the jump measure $(\mathsf T^+-\mathsf T^-)\otimes\nu_V\,\HH^2\llcorner J_V$. For $x\in J_V$ let $\tau(x)=\tau_{3,s}(V^-(x),V^+(x),\nu_V(x))$; it is positive, by \cref{prop:p3-tension}(b), and bounded. Fix an integer $j\ge1$ and let
\[
 K=\{x\in J_V:\ f(x)>0,\ |\mathsf T^+(x)-\mathsf T^-(x)|\ge1/j\},\qquad\lambda_K=f\,\tau\,\HH^2\llcorner K .
\]
Then $\HH^2(K)\le j\,|D\mathsf T|(O)<\infty$, $K$ is countably $\HH^2$-rectifiable, and $\lambda_K$ is a finite measure. As these sets increase to $J_V\cap\{f>0\}$, it suffices to show that the limit of the left-hand side of \eqref{eq:p3-flat-lower} is at least $(1-C\gamma)(\lambda_K(\R^3)-\gamma)$ for every $j$ and every $\gamma\in(0,\frac1{40})$. Consider the following three properties of a point $x\in K$:
\begin{enumerate}[label=\textup{(g\arabic*)},nosep]
\item $\lambda_K(\bar B(x,\rho))/(\pi\rho^2)\to f(x)\tau(x)$ as $\rho\to0$;
\item $\Theta_x:=\limsup_{\rho\to0}\theta(\bar B(x,\rho))/(\pi\rho^2)<\infty$;
\item $\rho^{-3}\int_{B^\pm(x,\rho)}\dG(V,V^\pm(x))\,\dd y\to0$ as $\rho\to0$, where $B^\pm(x,\rho)$ is the set of the $y\in B(x,\rho)$ with $\pm(y-x)\cdot\nu_V(x)>0$.
\end{enumerate}
\textup{(g1)} holds $\HH^2$-almost everywhere on $K$ by \cite[Thm.~2.83]{AFP}, \textup{(g2)} by \cite[Thm.~2.56]{AFP}, and \textup{(g3)} at every point of $J_V$, by the definition of the approximate jump points \cite[Def.~3.67]{AFP} and by \cref{lem:compare}. So there is a Borel set $K_0\subset K$ with $\lambda_K(K\setminus K_0)=0$ all of whose points have the three properties.

Let $x\in K_0$, $c^\pm=V^\pm(x)$, $\nu=\nu_V(x)$ and $a=f(x)\tau(x)>0$. Fix orthonormal coordinates $(y',z)$ centred at $x$ with the last axis $\nu$; the cell problem is taken in these axes. We choose, in this order and depending on $x$ and $\gamma$: an integer $T\ge T_0$ and then $\varsigma\in(0,\varsigma_0]$ such that the constant $C$ of \eqref{eq:p3-surgery} satisfies $C(T\varsigma+T^{-1}+T^{4-s})\le\gamma\tau(x)$, with the constants $\delta_T$, $C_T$ of \cref{lem:p3-surgery}; a number $\mathsf h\in(0,\frac18]$ such that $C\mathsf h\le\gamma a$ for the constants of \eqref{eq:p3-surgery} and \eqref{eq:p3-cylflux}, and such that
\[
 S^k_{q^\sharp,Q^\sharp}(c^-,c^+,\nu)\ge(1-\gamma)\,\tau(x)\qquad\text{for }k=\lfloor1/(5\mathsf h)\rfloor ,
\]
which is possible because $S^k_{q^\sharp,Q^\sharp}$ increases to $\tau_{3,s}$ as $k\to\infty$ (\cref{prop:p3-tension}(a)); the number $\kappa=\gamma^2a\,\mathsf h\,\delta_T/C_T$; and finally $\rho_x>0$ such that for all $0<\rho\le\rho_x$
\begin{gather*}
 \bar B(x,\rho)\subset O,\qquad\lambda_K(\bar B(x,\rho))\le(1+\gamma)\,a\,\pi\rho^2,\qquad\theta(\bar B(x,\rho))\le(\Theta_x+1)\pi\rho^2,\\
 \Lip(f)\,\rho\,(\Theta_x+2)\le\gamma a,\qquad\int_{B^\pm(x,\rho)}\dG(V,c^\pm)\,\dd y\le\kappa\rho^3 .
\end{gather*}
The closed balls $\bar B(x,\rho)$, $x\in K_0$, $0<\rho\le\rho_x$, form a fine cover of $K_0$. By the Vitali--Besicovitch covering theorem \cite[Thm.~2.19]{AFP} countably many disjoint ones cover $\lambda_K$-almost all of $K_0$; so there are finitely many disjoint balls $\bar B_m=\bar B(x_m,\rho_m)$, $1\le m\le\mathsf m$, of this family with
\begin{equation}\label{eq:p3-fl-cover}
 \sum_m\lambda_K(\bar B_m)\ge\lambda_K(\R^3)-\gamma .
\end{equation}
We write $a_m$, $T_m$, $\mathsf h_m$, and so on, for the data of $x_m$.

\emph{Step 2: one ball.} Fix $m$ and drop the index. In the coordinates of $x$ let $\ell=\gamma\rho$, let $\mathcal J$ be the set of the $j\in\Z^2$ for which the square $\mathsf s_j=\ell(j+[-\frac12,\frac12)^2)$ lies in the disc $|y'|\le(1-2\gamma)\rho$, and let $g$ be the function of \cref{lem:p3-fluxes}(b). The squares cover the disc of radius $(1-4\gamma)\rho$, so
\[
 (1-8\gamma)\pi\rho^2\le\ell^2\,\#\mathcal J\le\pi\rho^2 ,
\]
and the cylinders $\mathsf s_j\times[-3\mathsf h\ell,3\mathsf h\ell]$ lie in $\bar B(x,(1-\gamma)\rho)$, so that \cref{lem:p3-fluxes}(b) applies with the ball $\bar B(x,\rho)$. Let $L_n=\ell/\eps_n$, and let $n$ be so large that $L_n\ge C_T\mathsf h^{-2}$. We apply \cref{lem:p3-surgery} to the configuration $\eps_n^{-1}(X_n-\mathsf a_j)$ in the coordinates $(y',z)$, where $\mathsf a_j$ is the centre of $\mathsf s_j$, with $L=L_n$; its weight is $\bar f_j=\ind_{\mathsf s_j}(y')\psi_\ell(z)$ at the original sites. With the choice of the parameters,
\[
 \sum_i\bar f_j(x_i)\,w_i(X_n)\ge L_n^2\,(1-3\gamma)\,\tau(x)-C_T\,\frac{\mathsf J_j}{\mathsf hL_n}-C_TL_n .
\]
We multiply by $\eps_n^2$ and add over $j\in\mathcal J$:
\begin{equation}\label{eq:p3-fl-ball}
 \eps_n^2\sum_ig(x_i)\,w_i(X_n)\ \ge\ (1-3\gamma)(1-8\gamma)\,\tau(x)\,\pi\rho^2-\frac{C_T}{\mathsf h\ell}\,\eps_n^3\sum_{j\in\mathcal J}\mathsf J_j-C_T\,\eps_n\ell\,\#\mathcal J .
\end{equation}
If $n$ is large, a site is counted in $\mathsf J_j$ for at most four $j$, and then it lies, together with the ball of radius $\frac12c_0b\eps_n$ about it, in one of the two layers
\[
 \mathsf L^\pm=\big\{|y'|\le(1-\gamma)\rho,\ \tfrac12\mathsf h\ell\le\pm z\le3\mathsf h\ell\big\}\subset B^\pm(x,\rho).
\] The sites of $\mathsf L^\pm$ with $t_i>\delta_T$ number at most $\delta_T^{-2}\sum t_i^2\le C\delta_T^{-2}\eps_n^{-2}\mathsf M$, by \cref{prop:p3-recognition}(a), in which no site is marked. The other sites counted are good, because $\delta_T\le\eps_{\rm g}$; the field $V_n$ is constant on the ball of radius $\frac12c_0b\eps_n$ about each of them, at a distance larger than $\delta_T$ from $c^\pm$, and these balls are disjoint. So there are at most
\[
 C\delta_T^{-1}\eps_n^{-3}\int_{B^\pm(x,\rho)}\dG(V_n,c^\pm)\,\dd y\le C\delta_T^{-1}\eps_n^{-3}\Big(\int_O\dG(V_n,V)\,\dd y+\kappa\rho^3\Big)
\]
of them. Hence $\limsup_n\eps_n^3\sum_j\mathsf J_j\le C\delta_T^{-1}\kappa\rho^3$, and by \eqref{eq:p3-fl-ball} and the choice of $\kappa$
\begin{equation}\label{eq:p3-fl-ball2}
 \liminf_{n\to\infty}\ \eps_n^2\sum_ig(x_i)\,w_i(X_n)\ \ge\ (1-11\gamma)\,\tau(x)\,\pi\rho^2-C\gamma\,a\,\rho^2 .
\end{equation}

\emph{Step 3: conclusion.} Let $g_m$ be the function $g$ of the $m$-th ball and $G=\sum_mg_m$; these functions have disjoint supports in the balls $\bar B_m$, and $0\le G\le1$. Let $\Lambda=\Lip(f)$; we may assume $\Lambda>0$. Let $\varphi_m$ be the function $\frac12+(f-f(x_m))/(2\Lambda\rho_m)$, cut off at the values $0$ and $1$; on $\bar B_m$ no cut-off occurs. Then
\[
 f=\sum_mf(x_m)\,g_m+\sum_m2\Lambda\rho_m\big(g_m\varphi_m-\tfrac12g_m\big)+f\,(1-G).
\]
For the first sum we have \eqref{eq:p3-fl-ball2}, multiplied by $f(x_m)\le1$. For the weights $g_m\varphi_m$ and $\frac12g_m$, with values in $[0,1]$, the two inequalities of \eqref{eq:p3-flatW}, the first with its nonnegative charge term dropped, give
\[
 \eps_n^2\Big|\sum_i\big(g_m\varphi_m-\tfrac12g_m\big)(x_i)\,w_i\Big|\le C\,\theta_n(\bar B_m)+C\eps_n^2\big(\flux(g_m\varphi_m)+\flux(g_m)\big).
\]
The oscillation of $g_m\varphi_m$ over a ball is at most the sum of the oscillations of $g_m$ and of $\varphi_m$, and it vanishes if the ball does not meet $\bar B_m$; so $\eps_n^2\flux(g_m\varphi_m)\le\eps_n^2\flux(g_m)+o(1)$ by \cref{lem:p3-fluxes}(a) for the Lipschitz function $\varphi_m$ and the set $E=\bar B_m$. By \eqref{eq:p3-cylflux}, and because $\limsup_n\theta_n(\bar B_m)\le\theta(\bar B_m)$, the upper limit of the left-hand side is at most $C(\Theta_{x_m}+1+\mathsf h_m)\rho_m^2$; multiplied by $2\Lambda\rho_m$ this is at most $C\gamma a_m\rho_m^2$, by the choice of $\rho_{x_m}$. For the last weight, $0\le f(1-G)\le1$, the first inequality of \eqref{eq:p3-flatW} gives
\[
 \eps_n^2\sum_i\big(f(1-G)\big)(x_i)\,w_i\ \ge\ -C\eps_n^2\Big(\flux(f)+\sum_m\flux(g_m)\Big),
\]
whose lower limit is at least $-C\sum_m\mathsf h_m\rho_m^2\ge-C\gamma\sum_ma_m\rho_m^2$ by \cref{lem:p3-fluxes} and the choice of $\mathsf h_m$. Adding the three parts,
\begin{align*}
 \lim_{n\to\infty}\eps_n^2\sum_if(x_i)\,w_i(X_n)\ &\ge\ (1-C\gamma)\sum_ma_m\pi\rho_m^2\\
 &\ge\ \frac{1-C\gamma}{1+\gamma}\sum_m\lambda_K(\bar B_m)\ \ge\ (1-C\gamma)\big(\lambda_K(\R^3)-\gamma\big),
\end{align*}
by the choice of $\rho_{x_m}$ and by \eqref{eq:p3-fl-cover}. This is what had to be shown.
\end{proof}
\checked{\Cref{prop:p3-flat-lower} replaces the flat lower bound of \cite[Sect.~5]{OKU}, which is stated there for limits with finitely many flat interfaces and two particle cuts. The form given here is local and weighted, it needs no assumption on the area of the jump set, and all parameters are chosen pointwise, so that no uniformity of the convergence $S^k\to\tau_{3,s}$ in the datum is used. The surgery of \cref{lem:p3-surgery} cuts by labels: on a good tile the configuration is a small displacement of one lattice, and the lattice points above the cut are moved to the points of the exterior lattice by the transition of \cref{prop:p3-tension}(d).}
\subsection{Flat tori, the strip estimate and steps}\label{sec:p3-complements}
For an open subset $O$ of $\R^3$ or of a flat torus, a field $V\in\cA_3(O)$ and a Borel set $B\subset O$ let
\[
 I(V;B)=\int_{J_V\cap B}\tau_{3,s}(V^-,V^+,\nu_V)\,\dd\HH^2\ \in[0,\infty].
\]
By \cref{prop:p3-tension}(b),(c), $c\,J_\omega(V;B)\le I(V;B)\le C\,J_\omega(V;B)$, and $\tau_{3,s}\le C$. If two admissible fields coincide almost everywhere on an open set, they have the same jump points, traces and normals there. Hence, in the situation of \cref{lem:glue}, with the interiors $E_i^\circ$ of the sets $E_i$,
\begin{equation}\label{eq:p3-glueI}
 I(U;O)\le\sum_iI(U_i;E_i^\circ)+C\,\HH^2\Big(O\cap\bigcup_i\partial E_i\Big),
\end{equation}
because every point of $O$ lies in one of the interiors or in one of the boundaries.

\paragraph{Periodic lifts} Let $\mathbb T=\R^3/\mathsf B\Z^3$ be a flat torus of volume $A$ with its intrinsic distance, and $X\subset\mathbb T$ a set of $N$ sites, $h=(A/N)^{1/3}$, which is $c_0$-separated and $R_0$-covering in contact units. Its preimage $\tilde X\subset\R^3$, the \emph{lift}, is a flat configuration with spacing $h$. Let $\iota$ be half the length of the shortest nonzero period, and $2R_0bh<\iota$. Then the Voronoi cells of the lift are the preimages of the Voronoi cells of $X$; the pair terms of the row of a site in $\mathbb T$ are those of the nearest lifts of the other sites, and all other points of the lift have distance at least $\iota$ from the lifted site. Counting the points of the lift in dyadic shells we get
\begin{equation}\label{eq:p3-liftrows}
 0\le w_i(\tilde X)-w_i(X)\le C_{\mathbb T}\,h^{s-3}
\end{equation}
for corresponding sites. The charges, the site errors and the observed orientation of the lift are those of a flat configuration in $\R^3$ (\cref{sec:p3-flatlower}), for an arbitrary modification $\tilde Y$ of the lift as in \cref{lem:p3-reduction}; the rows of the lift are periodic.
\begin{lemma}[The recovery sets on a flat torus \stR, given \cref{thm:p3-W}]\label{lem:p3-toruslocal}
Let $\mathbb T$ be a flat torus, $U\in\cA_3(\mathbb T)$ with $J_\omega(U;\mathbb T)<\infty$, and let $X_N$ be sets as in \cref{prop:p3-upper} for $M=\mathbb T$ and $U$, with the property of the lifts stated there. Let $\tilde U$ be the lift of $U$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The observed orientation fields of the lifts $\tilde X_N$ converge to $\tilde U$ in $L^1$ on bounded sets, and the scaled charges $h^2\sum_{x_i\in O}q_i$ of the lifts are bounded for every bounded set $O$.
\item For every Lipschitz function $f\colon\mathbb T\to[0,1]$,
\[
 \lim_{N\to\infty}h^2\sum_if(x_i)\,w_i(X_N)=\int_{J_U}f\,\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The convergence is part of \cref{prop:p3-upper}; it holds on every translate of a fundamental domain and for every choice of the modification $\tilde Y$ and of the frames. Let $\mathsf F$ be a half-open fundamental parallelepiped, or a translate of it, and $g$ its indicator. By \eqref{eq:p3-flatW}, by the periodicity of the rows and by \eqref{eq:p3-liftrows},
\[
 c\sum_{x_i\in\mathsf F}q_i\le\sum_{x_i\in\tilde X_N\cap\mathsf F}w_i(\tilde X_N)+C\flux(g)\le\sum_{i}w_i(X_N)+C_{\mathbb T}Nh^{s-3}+C\flux(g).
\]
The charges are bounded, and at most $C_{\mathbb T}(h^{-2}D+D^3)$ sites lie within $CDbh$ of the boundary of $\mathsf F$ (\cref{lem:p3-rows}(c), applied to rectangles which contain the faces); so $\flux(g)\le C_{\mathbb T}h^{-2}$. As $h^2\sum_iw_i(X_N)$ is bounded above, by \cref{prop:p3-upper}, the scaled charges in $\mathsf F$ are bounded, uniformly in the translate.

(b) Let $(\varphi_l)$ be a finite partition of unity on $\mathbb T$ by Lipschitz functions with values in $[0,1]$, each supported in a ball of radius less than $\iota/2$, and for each $l$ let $O_l\subset\R^3$ be an open ball which the projection maps isometrically onto a neighbourhood of the support of $\varphi_l$. Let $f_l$ be the function on $\R^3$ which is the lift of $f\varphi_l$ on $O_l$ and vanishes elsewhere; it is Lipschitz with compact support in $O_l$. Every site in the support of $\varphi_l$ has exactly one lift in $O_l$, so by \eqref{eq:p3-liftrows}
\[
 h^2\sum_if(x_i)\,w_i(X_N)=\sum_lh^2\sum_{x_i\in\tilde X_N}f_l(x_i)\,w_i(\tilde X_N)+O\big(h^2\,N\,h^{s-3}\big),
\]
and the error tends to zero. By (a), \cref{prop:p3-flat-lower} applies to the lifts on $O_l$, with the field $\tilde U\in\cA_3(O_l)$ and the function $f_l$; adding over $l$,
\[
 \liminf_{N\to\infty}h^2\sum_if(x_i)\,w_i(X_N)\ge\sum_l\int_{J_{\tilde U}\cap O_l}f_l\,\tau_{3,s}\,\dd\HH^2=\int_{J_U}f\,\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2 .
\]
The same holds for $1-f$. As $\limsup_Nh^2\sum_iw_i(X_N)\le I(U;\mathbb T)<\infty$ by \cref{prop:p3-upper}, we get $\limsup_Nh^2\sum_if(x_i)w_i(X_N)\le I(U;\mathbb T)-\int_{J_U}(1-f)\tau_{3,s}\,\dd\HH^2$, which is the integral of $f\tau_{3,s}$.
\end{proof}
In the next two statements $Q=(-\frac12,\frac12)^3$, the classes $c^\pm$ are arbitrary, and $(q^\sharp,Q^\sharp)$ are the net bounds of \cref{lem:p3-surgery} for $c_0=\frac12$ and $R_0=4$, the bounds of the sets of \cref{prop:p3-upper}; they are absolute constants, apart from their dependence on the constants of the proof of \cref{thm:p3-W}.
\begin{lemma}[Strip estimate \stR, given \cref{thm:p3-W}]\label{lem:p3-strip}
There is a constant $C$ such that for $0<\mathsf h\le\frac1{10}$, for every $V\in\cA_3(Q)$ which is equal to $c^\pm$ almost everywhere on $Q\cap\{\pm z>\mathsf h\}$, and for every integer $k\ge1$ with $6\mathsf hk\le1$,
\begin{equation}\label{eq:p3-newstrip}
 S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)\ \le\ I(V;Q)+C\,\mathsf h .
\end{equation}
\end{lemma}
\begin{proof}
We may assume $I(V;Q)<\infty$; then $J_\omega(V;Q)<\infty$. Let $\frac56\le\lambda<1$, $\mathsf h'=\mathsf h/\lambda\le\frac18$ and $V_\lambda(x)=V(\lambda x)$, a field in $\cA_3(\lambda^{-1}Q)$ which is equal to $c^\pm$ for $\pm z>\mathsf h'$, with $I(V_\lambda;Q)=\lambda^{-2}I(V;\lambda Q)\le\lambda^{-2}I(V;Q)$. Note that $k\le1/(5\mathsf h')$.

\emph{A field on a torus.} Let $\mathbb T=\R^3/(4\Z)^3$, with the fundamental domain $[-2,2)^3$, and let $U$ be the field on $\mathbb T$ which is equal to $V_\lambda$ on $Q$, to $c^+$ on the rest of $\{0<z<2\}$, and to $c^-$ on the rest of $\{-2\le z\le0\}$. By \cref{lem:glue}, in which the closure of $Q$ lies in the domain $\lambda^{-1}Q$ of $V_\lambda$, we have $U\in\cA_3(\mathbb T)$ and $J_\omega(U;\mathbb T)<\infty$. On the faces $z=\pm\frac12$ of $Q$, and on its lateral faces at the heights $|z|>\mathsf h'$, the field $U$ has no jump. So outside $Q$ the jump set of $U$ consists, up to null sets, of a subset of the strips $|z|\le\mathsf h'$ of the four lateral faces, of total area at most $8\mathsf h'$, and of subsets of the planes $z=0$ and $z=2$. Let $\psi_1(z)=\min\{1,(2\mathsf h'-|z|)_+/\mathsf h'\}$, let $\phi\colon\R^2\to[0,1]$ be a Lipschitz function which is equal to one on $\mathsf s_1=[-\frac12,\frac12)^2$ and vanishes at the points farther than $\mathsf h$ from this square, and $\hat f(x)=\phi(x')\psi_1(z)$; this is a Lipschitz function on $\mathbb T$ with support in $(-1,1)^3$, on which $U$ jumps outside the closure of $Q$ only on the plane $z=0$. As $U=V_\lambda$ on $Q$ and $\tau_{3,s}\le C$,
\begin{equation}\label{eq:p3-strip1}
 \int_{J_U}\hat f\,\tau_{3,s}\,\dd\HH^2\le I(V_\lambda;Q)+C\cdot8\mathsf h'+C\big((1+2\mathsf h)^2-1\big)\le\lambda^{-2}I(V;Q)+C\mathsf h .
\end{equation}

\emph{Particles.} Let $X_N$ be the sets of \cref{prop:p3-upper} for $\mathbb T$ and $U$; they are $\frac12b$-separated and $4b$-covering in spacing units, and $h=(64/N)^{1/3}$. By \cref{lem:p3-toruslocal} and \eqref{eq:p3-liftrows},
\begin{equation}\label{eq:p3-strip2}
 \lim_{N\to\infty}h^2\sum_{x_i\in\tilde X_N}\hat f(x_i)\,w_i(\tilde X_N)=\int_{J_U}\hat f\,\tau_{3,s}\,\dd\HH^2 ,
\end{equation}
where $\hat f$ is taken with its support in $(-1,1)^3$; the scaled charges of the lifts are bounded on bounded sets, and their observed orientation fields $V_N$ converge to the lift of $U$ in $L^1$ on bounded sets.

\emph{Surgery.} Fix an integer $T\ge T_0$ and $\varsigma\in(0,\varsigma_0]$. We apply \cref{lem:p3-surgery} to the flat configuration $h^{-1}\tilde X_N$ with spacing $1$, with $L=1/h$, with $\mathsf h'$ in the place of $\mathsf h$, and with $k$; this is possible for large $N$. In the coordinates of the torus the weight of that lemma is $\bar f(x)=\ind_{\mathsf s_1}(x')\psi_1(z)\le\hat f(x)$, and
\[
 h^2\sum_i\bar f(x_i)\,w_i(\tilde X_N)\ \ge\ S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)-C\Big(T\varsigma+\frac1T+T^{4-s}+\mathsf h'\Big)-C_T\,\frac{h^3\,\mathsf J}{\mathsf h'}-C_Th .
\]
The sites counted in $\mathsf J$ lie in the two layers $\{|x'|_\infty\le\frac12+C_Th,\ \mathsf h'-C_Th\le\pm z\le2\mathsf h'+C_Th\}$. Those with $t_i>\delta_T$ number at most $C\delta_T^{-2}h^{-2}$, by \cref{prop:p3-recognition}(a) and the bound for the charges. For the others the field $V_N$ is constant on the ball of radius $\frac14bh$ about the site, at a distance larger than $\delta_T$ from $c^\pm$; these balls are disjoint, and the lift of $U$ is equal to $c^\pm$ on the layers enlarged by $bh$, except on a set of volume at most $C_Th$. So $h^3\mathsf J\le C\delta_T^{-2}h+C\delta_T^{-1}\big(\int\dG(V_N,U)+C_Th\big)\to0$, the integral being over a bounded set. Finally $0\le\hat f-\bar f\le1$, so by \eqref{eq:p3-flatW} and \cref{lem:p3-fluxes}
\[
 h^2\sum_i\bar f(x_i)\,w_i(\tilde X_N)\le h^2\sum_i\hat f(x_i)\,w_i(\tilde X_N)+Ch^2\big(\flux(\hat f)+\flux(\bar f)\big)\le h^2\sum_i\hat f(x_i)\,w_i(\tilde X_N)+C\mathsf h'+o(1).
\]
With \eqref{eq:p3-strip1} and \eqref{eq:p3-strip2} we obtain, as $N\to\infty$,
\[
 S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)\le\lambda^{-2}I(V;Q)+C\mathsf h+C\big(T\varsigma+T^{-1}+T^{4-s}\big).
\]
Let $\varsigma\to0$, then $T\to\infty$ and $\lambda\to1$.
\end{proof}
\begin{proposition}[Lower semicontinuity at a step \stR, given \cref{thm:p3-W}]\label{prop:p3-steps}
Let $V_0$ be the field on $Q$ which is equal to $c^\pm$ for $\pm z>0$. There is a constant $C$ such that for every $V\in\cA_3(Q)$, every $\mathsf h\in(0,\frac1{10}]$ and every integer $k\ge1$ with $6\mathsf hk\le1$
\begin{equation}\label{eq:p3-steps}
 I(V;Q)\ \ge\ S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)-C\,\mathsf h-C\,\bar\omega\Big(\frac{2\mathsf e}{\mathsf h}\Big),\qquad\mathsf e=\int_Q\dG(V,V_0)\,\dd x .
\end{equation}
Consequently, if $V_n\in\cA_3(Q)$ and $V_n\to V_0$ in $L^1(Q)$, then $\liminf_nI(V_n;Q)\ge\tau_{3,s}(c^-,c^+,e_3)$.
\end{proposition}
\begin{proof}
We may assume $I(V;Q)<\infty$. Let $\mathsf T=T_3(V)\in BV(Q)$, with the precise representative $\tilde{\mathsf T}$. For all but countably many $z_0$ the plane $\{z=z_0\}$ meets $J_V$ in an $\HH^2$-null set, because $J_V$ is $\sigma$-finite for $\HH^2$; then $\HH^2$-almost every point of $Q\cap\{z=z_0\}$ is a point of approximate continuity of $\mathsf T$, because the approximate discontinuity set differs from the jump set by an $\HH^2$-null set \cite[Thm.~3.78]{AFP}, and the traces of $\mathsf T$ on this plane from both sides are equal to $\tilde{\mathsf T}$ there. For almost every $z_0$, moreover, $\tilde{\mathsf T}(\cdot,z_0)=\mathsf T(\cdot,z_0)$ almost everywhere on the plane, by Fubini's theorem. By Fubini's theorem again there are such numbers $z_+\in(\frac12\mathsf h,\mathsf h)$ and $z_-\in(-\mathsf h,-\frac12\mathsf h)$ with
\[
 \int_{Q\cap\{z=z_\pm\}}\dG(V,c^\pm)\,\dd x'\le\frac{2\mathsf e}{\mathsf h}.
\]
Let $V'$ be equal to $V$ on $\{z_-<z<z_+\}$, to $c^+$ on $\{z\ge z_+\}$ and to $c^-$ on $\{z\le z_-\}$. By \ref{bv:glue}, as in the proof of \cref{lem:glue}, $V'\in\cA_3(Q)$; its jump set consists of the part of $J_V$ between the two planes and of subsets of the two planes, on which the traces are $V(\cdot,z_\pm)$ and $c^\pm$ and the normal is $e_3$. By \cref{prop:p3-tension}(c) and by Jensen's inequality for the concave function $\omega$ on $[0,\pi]$,
\[
 I(V';Q)\le I(V;Q)+C\sum_\pm\int_{Q\cap\{z=z_\pm\}}\omega\big(\dG(V,c^\pm)\big)\,\dd x'\le I(V;Q)+2C\,\bar\omega\Big(\frac{2\mathsf e}{\mathsf h}\Big).
\]
As $V'=c^\pm$ for $\pm z>\mathsf h$, \eqref{eq:p3-steps} follows from \eqref{eq:p3-newstrip}. For the last assertion let $\gamma>0$; choose $\mathsf h$ with $C\mathsf h\le\gamma$ so small that $S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)\ge\tau_{3,s}(c^-,c^+,e_3)-\gamma$ for $k=\lfloor1/(6\mathsf h)\rfloor$ (\cref{prop:p3-tension}(a)); then $C\bar\omega(2\mathsf e_n/\mathsf h)\le\gamma$ for large $n$.
\end{proof}
\begin{remark}[Other cubes]\label{rem:p3-steps}
Let $R$ be a rotation, $\nu=Re_3$, $x_0\in\R^3$ and $\ell>0$, and let $V$ be an admissible field on the cube $Q'=x_0+\ell RQ$. The field $V^\flat(y)=R^{-1}V(x_0+\ell Ry)$ belongs to $\cA_3(Q)$, and $I(V;Q')=\ell^2I(V^\flat;Q)$ by the invariance of $\tau_{3,s}$ under rotations (\cref{prop:p3-tension}(d)). So \eqref{eq:p3-steps} gives
\[
 I(V;Q')\ \ge\ \ell^2\Big[S^k_{q^\sharp,Q^\sharp}(R^{-1}c^-,R^{-1}c^+,e_3)-C\,\mathsf h-C\,\bar\omega\Big(\frac{2\mathsf e}{\mathsf h\,\ell^3}\Big)\Big],\qquad\mathsf e=\int_{Q'}\dG(V,V_0')\,\dd x ,
\]
where $V_0'$ is equal to $c^\pm$ for $\pm(x-x_0)\cdot\nu>0$; and the cell problems for $(R^{-1}c^-,R^{-1}c^+,e_3)$ in the axes $e_1,e_2$ and for $(c^-,c^+,\nu)$ in the axes $Re_1,Re_2$ coincide, so that the first term in the bracket increases to $\tau_{3,s}(c^-,c^+,\nu)$ as $k\to\infty$.
\end{remark}
\checked{The strip estimate is stated in \cite[Sect.~5]{OKU} with a sketch that modifies the recovery construction (reflection across the lateral sides, a common lattice phase, a direct switch outside the square). Here it is derived from statements that are already proved: the recovery on a flat torus (\cref{prop:p3-upper}), the flat lower bound for the complementary weight (\cref{prop:p3-flat-lower}), which localises the energy of the recovery sets, and the surgery of \cref{lem:p3-surgery}. The condition $6\mathsf hk\le1$ is that of the source. The source notes also that on a flat torus the recovery needs no commensurability of the periods with the lattice; this is contained in \cref{prop:p3-upper}, which holds for every compact manifold, and in \cref{prop:p3-torus}. \Cref{prop:p3-steps} is the lower semicontinuity of the interface energy at a single flat interface; no lower semicontinuity at other fields is known or used.}

\section{Fixed geometry III: the lower bound on a curved manifold}\label{sec:p3-lower}
The flat lower bound (\cref{prop:p3-flat-lower}) and the lower semicontinuity at a step (\cref{prop:p3-steps}) are statements about $\R^3$. On a manifold the configuration is flattened in boxes of side $r=h^{2/5}$. In each box the flat lower bound provides a Euclidean field which is close to the observed orientation and whose energy is bounded by the positive rows of the box; these local fields are joined along the faces of a grid, rounded, and compared with the step at a jump point of the limit. This is the architecture of \cite[Sect.~5.4, 5.5]{OKU}; the proofs are written out here, with the changes that are listed in the note at the end of \cref{sec:p3-reassembly}.

\paragraph{Setting} Throughout this section $M$ is the manifold of \cref{thm:p3-plate} with one of its two distances, and $s\ge s_0$, the threshold of \cref{thm:p3-W}; the spacing is at most the number $h_M$ of \cref{sec:p3-W}, so that $M$ is a comparison space in contact units. A \emph{configuration} is a set $X\subset M$ of $N$ sites which is $c_0$-separated and $R_0$-covering in contact units, with $h=(A/N)^{1/3}$; $Y$ and the charges $q_k$ are those of \cref{thm:p3-W}, $\widetilde w_k$ are positive representatives of the rows as in \cref{prop:p3-positive}, fixed for each configuration, $U_h$ is the observed orientation field (\cref{sec:p3-measured}), and
\[
 \lambda_h=h^2\sum_k\widetilde w_k\,\delta_{x_k},\qquad\vartheta_h=h^2\sum_kq_k\,\delta_{x_k},\qquad c\,\vartheta_h\le\lambda_h\le C\,\vartheta_h .
\]
Further
\[
 r=h^{2/5},\qquad\eps=\frac hr=h^{3/5},\qquad\varrho=r^2,\qquad\text{so that}\qquad\frac{r^3}h=\frac h{r^2}=h^{1/5}.
\]
Constants $C$ depend on $M$, on the embedding, on $c_0$, $R_0$, $s$ and on the constants fixed in the proof of \cref{thm:p3-W}; ``for small $h$'' means for $h\le h_1$ with a constant $h_1$ of this kind.

\subsection{Flattening a box}\label{sec:p3-flatten}
Let $c\in M$. We use the chart of $c$ at the radius $r$ of \cref{sec:p3-measured}: the rescaled normal coordinates $y=v/r$ on the cube $Q_{12}$, in an orthonormal frame at $c$, in which the metric satisfies \eqref{eq:p3-chartmetric} with $\varrho=r^2$. As there, $y_k$ is the position of a site and $\mathsf m=\eps^2\sum_{y_k\in Q_{12}}q_k$. By \cref{lem:p3-normal}, for the geodesic distance and for chords,
\begin{equation}\label{eq:p3-chartdist}
 \big|d(p,p')-r\,|y(p)-y(p')|\big|\le C\varrho\,r\,|y(p)-y(p')|\qquad\text{for the points $p,p'$ of the chart.}
\end{equation}
The \emph{flattening} of $X$ at $c$ is the set $X^\flat\subset\R^3$ which consists of the points $y_k\in Q_{11}$ and of a maximal set of points of $\R^3\setminus Q_{11}$ at distance at least $\frac12c_0b\eps$ from one another and from the points $y_k\in Q_{11}$. For small $h$ it is a flat configuration with spacing $\eps$ in the sense of \cref{sec:p3-flatlower}, with the constants $\frac12c_0$ and $2R_0+1$ in the place of $c_0$ and $R_0$: the points $y_k$ have mutual distances at least $(1-C\varrho)c_0b\eps$ by \eqref{eq:p3-chartdist}; a point of $Q_{11}$ has a site of $X$ within $(1+C\varrho)R_0b\eps$ in the chart, which belongs to $X^\flat$ or, by the maximality, has a point of $X^\flat$ within $\frac12c_0b\eps$; and a point outside $Q_{11}$ has a point of $X^\flat$ within $\frac12c_0b\eps$. The rows, the charges, the site errors and the observed orientation of $X^\flat$ as a flat configuration are denoted by $w_k(X^\flat)$, $q^\flat_k$, $t^\flat_k$ and $V^\flat$; the sites of $X^\flat$ in $Q_{11}$ are indexed by the sites of $X$.
\begin{lemma}[Flattening \stR, given \cref{thm:p3-W}]\label{lem:p3-flatten}
For small $h$ the following holds, uniformly in $c$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|w_k(X)-w_k(X^\flat)|\le C(\varrho+\eps^{s-3})$ for every site with $y_k\in Q_{10}$.
\item $\eps^2\sum_{y_k\in Q_8}q^\flat_k\le C(\mathsf m+1)$, the sum being over the sites of $X^\flat$ and of its modification in $Q_8$.
\item For every Lipschitz function $f$ on $\R^3$ with support in $Q_5$,
\[
 \Big|\eps^2\sum_kf(y_k)\,w_k(X^\flat)-r^{-2}\!\int f\circ y\,\dd\lambda_h\Big|\le C\big(\sup|f|+\Lip(f)\big)\Big(h^{1/5}+\sqrt{\eps\,\mathsf m}\Big).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $y_k\in Q_{10}$. For a site $l$ with $y_l\in Q_{11}$ the numbers $d(x_k,x_l)/h$ and $|y_k-y_l|/\eps$ differ by a relative error of at most $C\varrho$, by \eqref{eq:p3-chartdist}; so the corresponding pair terms of the two rows differ by at most $C\varrho\,(|y_k-y_l|/\eps)^{-s}$, and the sum of these differences is at most $C\varrho$, the sites being separated. All other sites of $X$, and all other points of $X^\flat$, are at distance at least $c/\eps$ spacings from the site, and their pair terms add up to at most $C\eps^{s-3}$ in each of the two rows, by the count in dyadic shells. The Voronoi cells of the site in $M$ and in $X^\flat$ are determined by the sites within $C\eps$ in the chart, which lie in $Q_{11}$. A point $y$ which belongs to one of the two cells and not to the other satisfies $\big||y-y_k|-|y-y_l|\big|\le C\varrho\eps$ for one of these sites $l$, by \eqref{eq:p3-chartdist}. On the set of these points, within $C\eps$ of $y_k$, the gradient of the function $\mathsf g(y)=|y-y_k|-|y-y_l|$ has a norm of at least a constant $c>0$: if $\rho_k,\rho_l\le C\eps$ are the two distances and $e_k,e_l$ the unit vectors from the two sites to $y$, then $2\rho_k\rho_l(1-e_k\cdot e_l)=|y_k-y_l|^2-(\rho_k-\rho_l)^2\ge c\,\eps^2$, and $|\nabla\mathsf g|^2=2(1-e_k\cdot e_l)$. The level sets of $\mathsf g$ are sheets of hyperboloids of revolution, or a plane, and bound convex sets; so their parts in a ball of radius $C\eps$ have area at most $C\eps^2$, and by the coarea formula the set in question has volume at most $C\varrho\eps^3$. There are boundedly many sites $l$, and the volume element of the metric in the chart is $1+O(\varrho)$. Hence the volumes of the two cells, in spacing units, differ by at most $C\varrho$.

(c) By (a), $\eps^2\sum_k|f(y_k)|\,|w_k(X^\flat)-w_k(X)|\le C\sup|f|\,\eps^{-1}(\varrho+\eps^{s-3})\le C\sup|f|\,h^{1/5}$, because $\varrho/\eps=r^3/h$. By \cref{prop:p3-positive}, applied to the function $f\circ y$ on the sites of $M$, extended by zero,
\[
 \Big|\sum_kf(y_k)\big(w_k(X)-\widetilde w_k\big)\Big|\le C\big(\flux(f\circ y)+\cE\,\sup|f|\big),
\]
and $\eps^2\cE\le Ch/r^2=Ch^{1/5}$ by \eqref{eq:p3-E-smooth}. In the flux, the oscillation of $f\circ y$ over a ball of radius $CD$ contact lengths is at most $CD\eps\Lip(f)$, and it vanishes unless the ball meets the set $\{y\in Q_5\}$. For $CDb\eps\le1$ such balls belong to sites with $y_i\in Q_7$; there are at most $C\eps^{-3}$ of them, and the sum of $\sqrt{q_i}$ over them is at most $(C\eps^{-3}\cdot\eps^{-2}\mathsf m)^{1/2}$. For the larger $D$ there are at most $CD^3$ such sites, and the oscillation is at most $2\sup|f|$. So
\[
 \eps^2\flux(f\circ y)\le C\Lip(f)\sqrt{\eps\,\mathsf m}+C\sup|f|\,\eps^{s-15}.
\]
Finally $\eps^2\sum_kf(y_k)\widetilde w_k=r^{-2}\int f\circ y\,\dd\lambda_h$.

(b) Let $g$ be a Lipschitz function with values in $[0,1]$ which is equal to one on $Q_8$ and vanishes outside $Q_9$, with $\Lip(g)\le1$. By the first inequality of \eqref{eq:p3-flatW} for the flat configuration $X^\flat$,
\[
 c\sum_ig(y_i)\,q^\flat_i\le\sum_kg(y_k)\,w_k(X^\flat)+C\flux^\flat(g).
\]
By the proof of (c), which applies to functions with support in $Q_9$ as well, and by $\widetilde w_k\le Cq_k$, the first term on the right is at most $C\eps^{-2}(\mathsf m+1)$. In the flux of the flat configuration the oscillation of $g$ over a ball of radius $CD$ contact lengths is at most $\min\{1,CD\eps\}$, the charges are bounded, and the balls with $CDb\eps\le1$ which meet $Q_9$ belong to at most $C\eps^{-3}$ sites; so $\flux^\flat(g)\le C\eps^{-2}$.
\end{proof}
\begin{lemma}[The observed orientation of a flattening \stR, given \cref{thm:p3-W}]\label{lem:p3-flatobs}
Let $\mathsf T_h(y)$ be the tensor of the observed orientation $U_h$ in the chart, in the frame $E$; it is the tensor $\mathsf T_{\rm obs}$ of \cref{sec:p3-measured}. For small $h$
\[
 \int_{Q_4}\big|\mathsf T_h-T_3(V^\flat)\big|\,\dd y\le C\big(\sqrt{\eps(\mathsf m+1)}+\varrho\big).
\]
\end{lemma}
\begin{proof}
We may assume $\eps(\mathsf m+1)\le1$. For $y\in Q_4$ let $k(y)$ be the site of $X$ nearest to the point with the coordinate $y$, for the distance of $M$, and $k^\flat(y)$ the point of $X^\flat$ nearest to $y$; both lie within $C\eps$ of $y$, in $Q_5$.

\emph{Exceptional sets.} If $k(y)\ne k^\flat(y)$, then $y$ lies in one of the sets of volume at most $C\varrho\eps^3$ of the proof of \cref{lem:p3-flatten}(a), for the two sites; so the set of these $y$ has volume at most $C\varrho$. By \cref{prop:p3-recognition}(a) for $X$ and for $X^\flat$, and by \cref{lem:p3-flatten}(b),
\[
 \sum_{y_k\in Q_5}\big(t_k^2+(t^\flat_k)^2\big)\le C\eps^{-2}(\mathsf m+1),
\]
so at most $C\eps^{-2}(\mathsf m+1)$ sites in $Q_5$ are bad for $X$ or for $X^\flat$, and the set of the $y$ whose nearest site, in one of the two senses, is one of them has volume at most $C\eps(\mathsf m+1)$.

\emph{Sites that are good for both.} Let $y_k\in Q_5$, $t_k\le\eps_{\rm g}$ and $t^\flat_k\le\eps_{\rm g}$. Let $U_k$, $\mathsf z_k$ be the frame and the labels of \cref{lem:p3-mesh}(a) for $X$ in the chart, with the estimate \eqref{eq:p3-meshfit}, and $U^\flat_k$, $\mathsf z^\flat_k$ those of the flat configuration, with \eqref{eq:p3-flatframe}. Near $k$ the sets $X$, $Y$, $X^\flat$ and the modification of $X^\flat$ have the same sites. Consider the sites with labels $\mathsf z_k$ of norm at most $9$. Two of them whose labels are at distance one are in contact in $M$, with a strain of absolute value at most $t_k$; by \eqref{eq:p3-chartdist} their distance in the chart is within $C(\eps_{\rm g}+\varrho)$ contact lengths of one, so they are in contact in $X^\flat$, because $(1+\zeta)(1+\eps_{\rm g}+C\varrho)\le1+\delta$. Two of them whose labels are not at distance one have a distance of at least $1.3$ contact lengths in $M$, by \eqref{eq:p3-meshfit}, hence at least $1.29$ in the chart, and are not in contact in $X^\flat$. So among these sites the contacts of $M$ and of $X^\flat$ coincide, and they are the pairs with labels $\mathsf z_k$ at distance one. Let $\mathcal T$ be the set of the sites with $|\mathsf z_k(l)|\le3$. They are joined to $k$ by chains of at most nine such contacts (\cref{lem:p3-patch}(c)); so they have labels $\mathsf z^\flat_k$, of norm at most $9$, and the contacts among them are the pairs with labels $\mathsf z^\flat_k$ at distance one (\cref{lem:p3-mesh}(a) for $X^\flat$). By \cref{lem:p3-relabel} with $R=2$ there is $A\in\mathsf G$ with $\mathsf z^\flat_k=A\mathsf z_k$ on the sites with $|\mathsf z_k|\le2$. For the twelve sites in contact with $k$, \eqref{eq:p3-meshfit} and \eqref{eq:p3-flatframe} give $|E(y_k)^{-1}U_ku-U^\flat_kAu|\le C(t_k+t^\flat_k+\eps\varrho)$ for the twelve spokes $u$, hence $|U_k-U^\flat_kA|\le C(t_k+t^\flat_k+\varrho)$. The class of $U^\flat_k$ has the tensor $P((U^\flat_k)^\top)=P((U^\flat_kA)^\top)$. By \cref{lem:p3-obs}, for the points $y$ with $k(y)=k^\flat(y)=k$,
\[
 \big|\mathsf T_h(y)-T_3(V^\flat)(y)\big|\le C\big(t_k+t^\flat_k+\varrho\big).
\]

\emph{Conclusion.} The set of the points with a given nearest site has volume at most $C\eps^3$. The tensors are bounded, so the integral of the statement is at most
\[
 C\varrho+C\eps(\mathsf m+1)+C\eps^3\!\!\sum_{y_k\in Q_5}\!\!\big(t_k+t^\flat_k+\varrho\big)\le C\varrho+C\eps(\mathsf m+1)+C\eps^{3/2}\Big(\sum_{y_k\in Q_5}\big(t_k^2+(t^\flat_k)^2\big)\Big)^{1/2},
\]
by the Cauchy--Schwarz inequality, and the last term is at most $C\sqrt{\eps(\mathsf m+1)}$.
\end{proof}

\subsection{Local fields}\label{sec:p3-localfields}
\paragraph{The macroscopic chart} Let $x_0\in M$, and let $u$ be the normal coordinates at $x_0$ in an orthonormal frame, on the ball $\{|u|<3d_1\}$, where $d_1>0$ is a small constant depending on $M$. Let $g$ be the metric in these coordinates and $E=g^{1/2}$; then $|E(u)-I|\le C|u|^2$. A \emph{Euclidean field} on an open set $G$ of the chart is an element of $\cA_3(G)$ for the Euclidean structure of the coordinates $u$: a field of classes whose tensor is of bounded variation with a pure jump derivative. For an orientation field $U$ on $M$, a field of classes of frames that are orthonormal for $g$, let $U^u$ be the field of the classes of the frames $E\mathsf f$, where $\mathsf f$ is the matrix of the frame in the coordinates $u$; its tensor $\mathsf T^u$ is the tensor of $U$ in the frame $E$, with values in the orbit $\cO_3$, and $\dG(U^u,V^u)=\dG(U,V)$ pointwise. The energy $I(W;B)$ of a Euclidean field is that of \cref{sec:p3-complements}.

\paragraph{Changes of variables} Let $V$ be a Euclidean field on an open set $G'\subset\R^3$ and $\Theta$ a diffeomorphism of class $C^1$ of an open set $G$ onto $G'$ with $|D\Theta-I|\le a\le\frac12$. Then $V\circ\Theta$ is a Euclidean field on $G$, and for every Borel set $B\subset G'$
\begin{equation}\label{eq:p3-diffeoI}
 \big|I\big(V\circ\Theta;\Theta^{-1}(B)\big)-I(V;B)\big|\le C\int_{J_V\cap B}\min\big\{\omega(\theta_V),\,\bar\omega(Ca)\big\}\,\dd\HH^2 .
\end{equation}
Here the two energies are finite or infinite together, and the left-hand side is read as zero if they are infinite. Indeed, the composition with a diffeomorphism preserves the decomposition \ref{bv:structure} (\ref{bv:leibniz}); the jump set of $V\circ\Theta$ is $\Theta^{-1}(J_V)$, with the same traces, with the normal $D\Theta^\top\nu/|D\Theta^\top\nu|$ at the angle at most $Ca$ from $\nu=\nu_V$, and with the area element $|\det D\Theta|^{-1}|D\Theta^\top\nu|=1+O(a)$ relative to that of $J_V$. By \cref{prop:p3-tension}(c),(d) the integrand changes by at most $C\min\{\omega(\theta_V),\omega(Ca)\}+Ca\,\omega(\theta_V)$. For an invertible matrix $A$, a Euclidean field $W$ on $G$ and a Borel set $B\subset G$ let
\[
 I^A(W;B)=I\big(W\circ A^{-1};AB\big).
\]
This is the energy of $W$ for the constant metric $A^\top A$, in which the frames $A^{-1}W$ are orthonormal. If $|A-I|\le a\le\frac14$, then by \eqref{eq:p3-diffeoI}, with the same convention for infinite energies,
\begin{equation}\label{eq:p3-IA}
 \big|I^A(W;B)-I(W;B)\big|\le C\int_{J_W\cap B}\min\big\{\omega(\theta_W),\,\bar\omega(Ca)\big\}\,\dd\HH^2,\qquad J_\omega(W;B)\le C\,I^A(W;B).
\end{equation}

\paragraph{Boxes} Let $\chi_0$ be a Lipschitz function on $\R^3$ with values in $[0,1]$ which is equal to one on the cube $[-\frac12-3\eta,\frac12+3\eta]^3$ and vanishes outside $[-\frac12-4\eta,\frac12+4\eta]^3$, where $0<\eta\le\frac1{40}$. For a point $\mathsf c$ of the chart with $|\mathsf c|\le2d_1$ let
\[
 B(\mathsf c)=\mathsf c+r[-\tfrac12,\tfrac12)^3,\qquad B^t(\mathsf c)=\mathsf c+r\big(-\tfrac12-t,\tfrac12+t\big)^3,\qquad\chi_{\mathsf c}(u)=\chi_0\Big(\frac{u-\mathsf c}r\Big),\qquad A_{\mathsf c}=E(\mathsf c).
\]
The chart of the point $c\in M$ with the coordinate $\mathsf c$ at the radius $r$ is taken in the orthonormal frame whose vectors have the components $A_{\mathsf c}^{-1}e_j$ in the coordinates $u$; $v_{\mathsf c}$ are its normal coordinates, $\Psi_{\mathsf c}=v_{\mathsf c}\circ u^{-1}$ is the transition map, $\mathsf m(\mathsf c)$ is the number $\mathsf m$ of this chart, and $\mathsf T^{(\mathsf c)}_h(y)$ is the tensor of $U_h$ in this chart, in its frame, as in \cref{lem:p3-flatobs}.
\begin{lemma}[Transition \stR]\label{lem:p3-transition}
For small $h$, for $|\mathsf c|\le2d_1$ and $|u-\mathsf c|\le30r$,
\[
 \Psi_{\mathsf c}(\mathsf c)=0,\qquad|D\Psi_{\mathsf c}(u)-A_{\mathsf c}|\le Cr,\qquad\Big|\mathsf T^{(\mathsf c)}_h\Big(\frac{\Psi_{\mathsf c}(u)}r\Big)-\mathsf T^u_h(u)\Big|\le Cr .
\]
In particular $\Psi_{\mathsf c}/r$ maps $B^{4\eta}(\mathsf c)$ into $Q_1$, and $\vartheta_h(\{\chi_{\mathsf c}>0\})\le r^2\,\mathsf m(\mathsf c)$.
\end{lemma}
\begin{proof}
The inverse of $\Psi_{\mathsf c}$ is $v\mapsto u(\exp_c(\mathsf f_{\mathsf c}v))$, where $\mathsf f_{\mathsf c}$ is the frame; it depends smoothly on $\mathsf c$ and $v$, its value at $v=0$ is $\mathsf c$ and its differential there is $A_{\mathsf c}^{-1}$. Its second derivatives are bounded uniformly in $\mathsf c$ and $x_0$, by compactness. This gives the first two assertions. Let $E_{\mathsf c}$ be the square root of the metric in the coordinates $v_{\mathsf c}$; $|E_{\mathsf c}-I|\le Cr^2$ on the set in question. A frame with the matrix $\mathsf f$ in the coordinates $u$ has the matrix $D\Psi_{\mathsf c}\mathsf f$ in the coordinates $v_{\mathsf c}$, so the tensors in the two frames are those of the Euclidean frames $E\mathsf f$ and $E_{\mathsf c}D\Psi_{\mathsf c}\mathsf f=O\,E\mathsf f$ with $O=E_{\mathsf c}D\Psi_{\mathsf c}E^{-1}$. This matrix is orthogonal, and
\[
 |O-I|\le C|E_{\mathsf c}-I|+C|D\Psi_{\mathsf c}-A_{\mathsf c}|+C|E(u)-E(\mathsf c)|\le Cr .
\]
The tensor is a smooth function of the frame; this gives the third assertion. For $u\in B^{4\eta}(\mathsf c)$ we get $|\Psi_{\mathsf c}(u)-(u-\mathsf c)|\le C(d_1^2+r)r$, so the largest coordinate of $\Psi_{\mathsf c}(u)$ is at most $(\frac12+4\eta+Cd_1^2+Cr)r<r$ in absolute value, if $d_1$ is small; and the sites in $\{\chi_{\mathsf c}>0\}$ are among those with $y_k\in Q_{12}$.
\end{proof}
\begin{lemma}[Local fields \stR, given \cref{thm:p3-W}]\label{lem:p3-newinter}
Let $0<\eta\le\frac1{40}$ and $0<\xi\le\delta\le\mathsf M$. There is $h_2>0$, which depends on these numbers and on the constants of the setting, such that for every configuration with $h\le h_2$, every $x_0\in M$ and every $\mathsf c$ with $|\mathsf c|\le2d_1$ and $\delta\le\mathsf m(\mathsf c)\le\mathsf M$ there is a Euclidean field $W$ on $B^{2\eta}(\mathsf c)$ with
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\int_{B^{2\eta}(\mathsf c)}\dG(W,U^u_h)\,\dd u\le\xi\,r^3$;
\item $I^{A_{\mathsf c}}\big(W;B^{2\eta}(\mathsf c)\big)\le\int\chi_{\mathsf c}\,\dd\lambda_h+\xi\,r^2$;
\item $J_\omega\big(W;B^{2\eta}(\mathsf c)\big)\le C\,\mathsf m(\mathsf c)\,r^2$, with a constant $C$ which does not depend on $\eta$, $\xi$, $\delta$, $\mathsf M$.
\end{enumerate}
Here $\chi_{\mathsf c}$ is regarded as a function on $M$, through the chart $u$.
\end{lemma}
\begin{proof}
\textup{(iii)} follows from \textup{(ii)}: by \eqref{eq:p3-IA}, by $\lambda_h\le C\vartheta_h$ and by \cref{lem:p3-transition}, $J_\omega(W;B^{2\eta}(\mathsf c))\le C(\vartheta_h(\{\chi_{\mathsf c}>0\})+\xi r^2)\le C(\mathsf m(\mathsf c)+\xi)r^2$, and $\xi\le\delta\le\mathsf m(\mathsf c)$. Suppose that the lemma fails. Then there are configurations $X_n$ with spacings $h_n\to0$, points $x_{0,n}$ and $\mathsf c_n$ with $\delta\le\mathsf m(\mathsf c_n)\le\mathsf M$ such that no Euclidean field on $B^{2\eta}(\mathsf c_n)$ satisfies \textup{(i)} and \textup{(ii)}. We write $r_n$, $\eps_n$, $\Psi_n$, $A_n$, $\chi_n$ for the quantities of the $n$-th configuration and of $\mathsf c_n$, $y_n=\Psi_n\circ u/r_n$ for the rescaled chart of the point with the coordinate $\mathsf c_n$, and pass to a subsequence along which $A_n\to A$; $|A-I|\le Cd_1^2$.

\emph{The limit field.} Let $X^\flat_n$ be the flattening of $X_n$ in this chart. By \cref{lem:p3-flatten}(b) these are flat configurations with spacings $\eps_n\to0$ and with bounded scaled charges on $Q_8$. By \cref{cor:p3-I3}(c) a subsequence of their observed orientation fields $V^\flat_n$ converges in $L^1(Q_5)$ to a field $V\in\cA_3(Q_5)$. By \cref{prop:p3-flat-lower} on $O=Q_5$ and by \cref{lem:p3-flatten}(c), for every Lipschitz function $f\colon\R^3\to[0,1]$ with compact support in $Q_5$
\begin{equation}\label{eq:p3-ni1}
 \int_{J_V}f\,\tau_{3,s}(V^-,V^+,\nu_V)\,\dd\HH^2\le\liminf_{n\to\infty}\eps_n^2\sum_kf(y_k)\,w_k(X^\flat_n)=\liminf_{n\to\infty}r_n^{-2}\int f\circ y_n\,\dd\lambda_{h_n};
\end{equation}
in particular $J_\omega(V;Q_4)<\infty$, by \cref{prop:p3-tension}(b). By \cref{lem:p3-flatobs},
\begin{equation}\label{eq:p3-ni2}
 \int_{Q_4}\big|\mathsf T^{(\mathsf c_n)}_{h_n}-T_3(V)\big|\,\dd y\longrightarrow0 .
\end{equation}

\emph{The fields $W_n$.} Let $W_n=V\circ(\Psi_n/r_n)$ on $B^{2\eta}(\mathsf c_n)$. By \cref{lem:p3-transition} this is the composition of a Euclidean field on $Q_1$ with a diffeomorphism, hence a Euclidean field. By the same lemma and \eqref{eq:p3-ni2}, by \cref{lem:compare} and by the change of variables $y=\Psi_n(u)/r_n$, whose Jacobian is bounded,
\[
 \int_{B^{2\eta}(\mathsf c_n)}\dG(W_n,U^u_{h_n})\,\dd u\le C\int_{B^{2\eta}(\mathsf c_n)}\Big|T_3(V)\Big(\frac{\Psi_n(u)}{r_n}\Big)-\mathsf T^{(\mathsf c_n)}_{h_n}\Big(\frac{\Psi_n(u)}{r_n}\Big)\Big|\,\dd u+Cr_n^4=o(r_n^3).
\]
So \textup{(i)} holds for large $n$.

\emph{The energy.} Let $\mathsf P_n=A_n(-\frac12-2\eta,\frac12+2\eta)^3$ and $\Theta_n(\zeta)=\Psi_n(\mathsf c_n+r_nA_n^{-1}\zeta)/r_n$ for $\zeta\in\mathsf P_n$. Then $W_n\circ A_n^{-1}$, at the point $A_n\mathsf c_n+r_n\zeta$, is $V\circ\Theta_n(\zeta)$, so
\[
 I^{A_n}\big(W_n;B^{2\eta}(\mathsf c_n)\big)=r_n^2\,I\big(V\circ\Theta_n;\mathsf P_n\big),
\]
and $\Theta_n(0)=0$, $|D\Theta_n-I|\le Cr_n$ by \cref{lem:p3-transition}. Let $\kappa=\eta/4$ and $\mathsf P^+=A[-\frac12-2\eta-\kappa,\frac12+2\eta+\kappa]^3$, a compact subset of $Q_1$; for large $n$ it contains $\Theta_n(\mathsf P_n)$. By \eqref{eq:p3-diffeoI},
\[
 I\big(V\circ\Theta_n;\mathsf P_n\big)\le I(V;\mathsf P^+)+C\int_{J_V\cap\mathsf P^+}\min\big\{\omega(\theta_V),\bar\omega(Cr_n)\big\}\,\dd\HH^2 ,
\]
and the last integral tends to zero by dominated convergence, because $J_\omega(V;Q_4)<\infty$. Let $f$ be a Lipschitz function with values in $[0,1]$ which is equal to one on $\mathsf P^+$ and has its support in $A[-\frac12-3\eta+\kappa,\frac12+3\eta-\kappa]^3$. If $f(y_n(p))>0$ at a point $p$, then by \cref{lem:p3-transition} the point $(u(p)-\mathsf c_n)/r_n$ lies within $Cr_n$ of $A_n^{-1}y_n(p)\in A_n^{-1}A[-\frac12-3\eta+\kappa,\frac12+3\eta-\kappa]^3$, hence in the cube on which $\chi_0=1$, if $n$ is large. So $f\circ y_n\le\chi_n$ for large $n$, and by \eqref{eq:p3-ni1} and the positivity of the measures $\lambda_{h_n}$
\[
 I(V;\mathsf P^+)\le\int_{J_V}f\,\tau_{3,s}\,\dd\HH^2\le\liminf_{n\to\infty}r_n^{-2}\int\chi_n\,\dd\lambda_{h_n}.
\]
Altogether $I^{A_n}(W_n;B^{2\eta}(\mathsf c_n))\le\int\chi_n\,\dd\lambda_{h_n}+o(r_n^2)$ along a subsequence, so \textup{(ii)} holds for infinitely many $n$, together with \textup{(i)}. This contradicts the choice of the sequence.
\end{proof}

\subsection{Rounding}\label{sec:p3-rounding}
Jumps of a size far below a threshold $\mathsf l$ are removed, at a controlled price, by rounding the values of a field to a grid. Let $\mathsf V\cong\R^{\mathsf D}$ be the space of the tensors, with an orthonormal basis, in which $T_3$ takes its values in the compact orbit $\cO_3$. For $0<\mathsf l\le1$ and $\mathsf a\in[0,\mathsf l)^{\mathsf D}$ the \emph{bins} are the cubes $\mathsf a+\mathsf l(\mathsf k+[0,1)^{\mathsf D})$, $\mathsf k\in\Z^{\mathsf D}$. For every bin that meets $\cO_3$ a point of the orbit in the bin is chosen, and $\mathsf R=\mathsf R_{\mathsf l,\mathsf a}$ maps a class $c$ to the class whose tensor is the chosen point of the bin of $T_3(c)$. By \cref{lem:compare}
\begin{equation}\label{eq:p3-round1}
 \dG(\mathsf Rc,c)\le C\,\mathsf l,\qquad\operatorname{Prob}_{\mathsf a}\big\{\mathsf Rc\ne\mathsf Rc'\big\}\le\min\Big\{1,\frac{C\,\dG(c,c')}{\mathsf l}\Big\}
\end{equation}
for all classes $c,c'$, where $\mathsf a$ is uniformly distributed: two tensors lie in different bins only if a hyperplane of the grid separates them in one of the $\mathsf D$ coordinates, which has the probability $|T_3(c)_\alpha-T_3(c')_\alpha|/\mathsf l$ for the coordinate $\alpha$, if this is less than one.
\begin{lemma}[Rounding \stR]\label{lem:p3-rounding}
Let $G\subset\R^3$ be a bounded open set and $W\in\cA_3(G)$ a Euclidean field. For every $\mathsf l\in(0,1]$ and almost every $\mathsf a$ the field $\mathsf RW$ belongs to $\cA_3(G)$; its jump set is, up to an $\HH^2$-null set, the set of the points of $J_W$ with $\mathsf RW^+\ne\mathsf RW^-$, and there its traces are $\mathsf RW^\pm$ and its normal is $\nu_W$.
\end{lemma}
\begin{proof}
Let $\mathsf T=T_3(W)\in BV(G;\mathsf V)$, with the components $\mathsf T_\alpha$; its derivative is concentrated on $J_W$. By the coarea formula \cite[Thm.~3.40]{AFP}, $\int_\R P(\{\mathsf T_\alpha>t\};B)\,\dd t=|D\mathsf T_\alpha|(B)$ for every Borel set $B\subset G$, where $P(\cdot\,;B)$ is the perimeter in $B$. With $B=G$ and with $B=G\setminus J_W$ this shows: for almost every $t$ the set $\{\mathsf T_\alpha>t\}$ has finite perimeter in $G$, and its reduced boundary lies in $J_W$ up to an $\HH^2$-null set; and for all but countably many $t$ the set $\{\mathsf T_\alpha=t\}$ is a null set. For almost every $\mathsf a$ this holds for all $\alpha$ and all $t\in\mathsf a_\alpha+\mathsf l\Z$. Moreover, by Fubini's theorem on $J_W\times[0,\mathsf l)^{\mathsf D}$, for almost every $\mathsf a$ the traces $\mathsf T^\pm(x)$ lie on no hyperplane of the grid for $\HH^2$-almost every $x\in J_W$. Fix such an $\mathsf a$. The orbit meets finitely many bins. For each of them the set $E_\beta$ of the points of $G$ at which $\mathsf T$ lies in the bin is, up to a null set, a finite intersection of sets $\{\mathsf T_\alpha>t\}$ and of complements of such sets; so it has finite perimeter, and its reduced boundary lies in $J_W$ up to a null set. Hence the tensor $\mathsf T'=\sum_\beta\mathsf v_\beta\ind_{E_\beta}$ of $\mathsf RW$, where $\mathsf v_\beta$ is the chosen point, is of bounded variation, and its derivative is concentrated on $J_W$; by \ref{bv:structure} it has no absolutely continuous part and no Cantor part. Let $x\in J_W$ be a point at which $\mathsf T^\pm(x)$ lie in the interiors of their bins. On the two half balls at $x$ the function $\mathsf T$ converges in the mean to $\mathsf T^\pm(x)$, so the part of each half ball on which $\mathsf T$ lies outside the bin of its trace has a vanishing fraction of the volume; so $\mathsf T'$ has the one-sided approximate limits $\mathsf v_\beta$ of these two bins. This gives the description of the jump set and of the traces.
\end{proof}
The rounding is applied with the thresholds $\mathsf l_n=\exp(-2^n)$. The following inequality is the reason for this choice: for $0<j\le\pi$,
\begin{equation}\label{eq:p3-log-sum}
 \sum_{n\ge1}\min\{j,\mathsf l_n\}\,(1+2^n)\le C\,\omega(j).
\end{equation}
\begin{proof}[Proof of \eqref{eq:p3-log-sum}]
Let $n_0$ be the last index with $\mathsf l_{n_0}\ge j$ ($n_0=0$ if there is none). For $n\le n_0$ the terms are $j(1+2^n)$, with sum at most $j(n_0+2^{n_0+1})\le3j\,2^{n_0}\le3j\log(1/j)$, since $2^{n_0}\le\log(1/j)$. For $n>n_0$ the terms $\mathsf l_n(1+2^n)=\mathsf l_n(1+\log(1/\mathsf l_n))$ decrease at least geometrically, because $\mathsf l_{n+1}=\mathsf l_n^2$; their sum is at most twice the first one, and $t\mapsto t(1+\log(1/t))$ is increasing on $(0,1)$, so for $j<1$ the first one is at most $j(1+\log(1/j))$; for $j\ge1$ the whole sum is bounded by a constant. Both parts are at most $C\omega(j)$.
\end{proof}

\subsection{Reassembly}\label{sec:p3-reassembly}
\begin{proposition}[Lower bound \stR, given \cref{thm:p3-W}]\label{prop:p3-lower}
Let $X_n$ be configurations with spacings $h_n\to0$ such that $\vartheta_{h_n}(M)$ is bounded, the measures $\lambda_{h_n}$ converge weakly to a measure $\lambda$, and the observed orientation fields $U_{h_n}$ converge in $L^1(M)$ to a field $U\in\cA_3(M)$. Then
\[
 \lambda\ \ge\ \tau_{3,s}(U^-,U^+,\nu_U)\,\HH^2\res J_U .
\]
\end{proposition}
\begin{proof}
We write $h$ for $h_n$ and pass to a subsequence along which $\vartheta_h$ converges weakly to a measure $\vartheta$.

\emph{Step 1: reduction to a density.} Let $x_0\in J_U$, and let $u$ be the normal coordinates at $x_0$ in an orthonormal frame whose third vector is $\nu_U(x_0)$; let $c^\pm$ be the classes $U^\pm(x_0)$ in this frame, $V_0$ the Euclidean field which is equal to $c^\pm$ for $\pm u_3>0$, and $\tau(x_0)=\tau_{3,s}(c^-,c^+,e_3)$. The tensor $\mathsf T^u$ of $U^u$ consists of the components of the tensor of $U$ in the orthonormal frame with the matrix $E^{-1}$, and $E(0)=I$; so by the definition of the jump set
\begin{equation}\label{eq:p3-lb-kappa}
 \kappa(d):=d^{-3}\int_{\{|u|<d\}}\dG(U^u,V_0)\,\dd u\longrightarrow0\qquad(d\to0).
\end{equation}
We call $x_0$ \emph{good} if moreover $\Theta_0:=\limsup_{\rho\to0}\vartheta(\bar B(x_0,\rho))/(\pi\rho^2)<\infty$; $\HH^2$-almost every point of $J_U$ is good \cite[Thm.~2.56]{AFP}. We shall prove that at every good point
\begin{equation}\label{eq:p3-density}
 \liminf_{d\to0}\frac{\lambda(\bar B(x_0,d))}{\pi d^2}\ \ge\ \tau(x_0).
\end{equation}
This implies the proposition. Indeed, let $\gamma>0$, and consider a coordinate chart of $M$ in which the metric lies between $(1+\gamma)^{-2}$ and $(1+\gamma)^2$ times the Euclidean one. A small Euclidean ball of radius $\rho$ in the chart contains the geodesic ball of radius $\rho/(1+\gamma)$ with the same centre; so by \eqref{eq:p3-density} the upper density of $\lambda$ with respect to the Euclidean balls is at least $(1+\gamma)^{-2}\tau$ at the good points. By \cite[Thm.~2.56]{AFP}, for every Borel set $B'$ of good points in the chart on which $t\le\tau<(1+\gamma)t$, we get $\lambda(B')\ge(1+\gamma)^{-2}t$ times the Euclidean measure $\HH^2(B')$, hence $\lambda(B')\ge(1+\gamma)^{-5}\int_{B'}\tau\,\dd\HH^2$ for the measure $\HH^2$ of $M$. Adding over $t=(1+\gamma)^m$, $m\in\Z$, and over finitely many charts which cover $M$, and letting $\gamma\to0$, we obtain the assertion.

\emph{Step 2: parameters.} Fix a good point $x_0$ and the chart $u$ of Step~1; it is the macroscopic chart of \cref{sec:p3-localfields}. Let $C_0=4\pi(\Theta_0+1)$ and let $d_2\le\frac12d_1$ be so small that $\vartheta(\bar B(x_0,2d))\le C_0d^2$ for $d\le d_2$. The following numbers are fixed while $h\to0$: $d\in(0,d_2]$; $\eta\in(0,\frac1{40}]$; $\sigma\in(0,\frac1{16}]$; numbers $0<\xi\le\delta\le\mathsf M$ with $\delta\le\delta_0$, where $2\delta_0$ is a bound for the number $\mathsf b$ below which \cref{cor:p3-I3}(a) applies; an integer $p\ge1$; and $\mathsf h\in(0,\frac1{10}]$ with $k=\lfloor1/(6\mathsf h)\rfloor$. Let
\[
 \Gamma_h=\vartheta_h\big(\{|u|<d+30r\}\big),\qquad\limsup_{h\to0}\Gamma_h\le\vartheta(\bar B(x_0,2d))\le C_0d^2 .
\]

\emph{Step 3: boxes and local fields.} For $o\in[0,r)^3$ let $\mathsf c_i=o+r(i+(\frac12,\frac12,\frac12))$, $i\in\Z^3$, and let $\mathcal I$ be the set of the $i$ with $B^{4\eta}(\mathsf c_i)\subset\{|u|<d\}$. We write $\chi_i$, $A_i$, $\mathsf m_i$ for $\chi_{\mathsf c_i}$, $A_{\mathsf c_i}$, $\mathsf m(\mathsf c_i)$. The mean over $o$ of $\sum_{i\in\Z^3}\chi_i(u)$ is $\int\chi_0\le(1+8\eta)^3$ at every point $u$; so we can fix $o$ such that
\begin{equation}\label{eq:p3-origin}
 \sum_{i\in\mathcal I}\int\chi_i\,\dd\lambda_h\le(1+8\eta)^3\,\lambda_h\big(\{|u|<d\}\big).
\end{equation}
The set $\mathcal I$ has at most $Cd^3r^{-3}$ elements, and a site lies in the cube $Q_{12}$ of the chart of $\mathsf c_i$ for at most $C$ indices $i$; so
\[
 \sum_{i\in\mathcal I}r^2\,\mathsf m_i\le C\,\Gamma_h .
\]
Let $\mathcal I_1$, $\mathcal I_2$, $\mathcal I_3$ be the sets of the $i\in\mathcal I$ with $\mathsf m_i<\delta$, with $\delta\le\mathsf m_i\le\mathsf M$ and with $\mathsf m_i>\mathsf M$; then $\#\mathcal I_2\le C\Gamma_h/(\delta r^2)$ and $\#\mathcal I_3\le C\Gamma_h/(\mathsf Mr^2)$. For every $i\in\mathcal I$ we choose a Euclidean field $W_i$ on $B^{2\eta}(\mathsf c_i)$ and put
\[
 \mathsf e_i=r^{-3}\int_{B^{2\eta}(\mathsf c_i)}\dG(W_i,U^u_h)\,\dd u .
\]
For $i\in\mathcal I_2$ let $W_i$ be a field as in \cref{lem:p3-newinter}; then $\mathsf e_i\le\xi$. For $i\in\mathcal I_3$ let $W_i$ be an arbitrary constant; $\mathsf e_i\le C$. For $i\in\mathcal I_1$ and small $h$ the number $\mathsf b_i=\mathsf m_i+r+\eps$ is at most $2\delta$, and \cref{cor:p3-I3}(a) gives a constant class in the chart of $\mathsf c_i$; let $W_i$ be the constant Euclidean field with the same tensor. By \cref{lem:p3-transition} and \cref{lem:compare},
\[
 \mathsf e_i\le C\Big[\frac{\mathsf b_i}{\log(e/\mathsf b_i)}+\sqrt{\eps\,\mathsf b_i}+r\Big]\qquad(i\in\mathcal I_1).
\]
The function $t/\log(e/t)$ increases, $\sum_{\mathcal I_1}\mathsf b_i\le Cr^{-2}(\Gamma_h+d^3(1+\eps/r))$, and $\sum_{\mathcal I_1}\sqrt{\eps\mathsf b_i}\le(\#\mathcal I\cdot\eps\sum\mathsf b_i)^{1/2}$. Adding the three classes we obtain
\begin{equation}\label{eq:p3-esum}
 r^2\sum_{i\in\mathcal I}\mathsf e_i\le C\,\mathsf E_h,\qquad\mathsf E_h=\Gamma_h\Big(\frac\xi\delta+\frac1{\mathsf M}\Big)+\frac{\Gamma_h+d^3(1+\eps/r)}{\log(e/(2\delta))}+\sqrt{\frac{\eps\,d^3(\Gamma_h+d^3)}r}+d^3 .
\end{equation}
As $h\to0$ we have $\eps/r=h^{1/5}\to0$, so
\begin{equation}\label{eq:p3-Elim}
 \limsup_{h\to0}\mathsf E_h\le\mathsf E:=C_0d^2\Big(\frac\xi\delta+\frac1{\mathsf M}\Big)+\frac{C_0d^2+d^3}{\log(e/(2\delta))}+d^3 .
\end{equation}

\emph{Step 4: cuts.} For $\mathsf s\in[-\eta r,\eta r]^3$ let $E_i=B(\mathsf c_i)+\mathsf s$, $i\in\mathcal I$; these cubes are disjoint, the closure of $E_i$ lies in $B^{2\eta}(\mathsf c_i)$, and the interior $\mathsf D'$ of the union of their closures contains $\{|u|<d-3r\}$. Every point of $\mathsf D'$ lies in one of the cubes $E_i$, $i\in\mathcal I$: if $p\in\mathsf D'$ lies in the half-open cube $E_j$ of the translated grid, $j\in\Z^3$, then points of the interior of $E_j$ arbitrarily near $p$ lie in the union of the closures of the cubes $E_i$, $i\in\mathcal I$, and the interior of $E_j$ does not meet the closure of $E_i$ for $i\ne j$; so $j\in\mathcal I$. Let $\tilde U$ be the field on $\mathsf D'$ which is equal to $W_i$ on $E_i\cap\mathsf D'$. By \cref{lem:glue}, applied to these disjoint Borel sets, it is a Euclidean field. As in the proof of \cref{prop:p3-steps}, for almost every $\mathsf s$ its jump set consists, up to null sets, of the jump sets of the fields $W_i$ in the interiors $E_i^\circ$, with their traces, and of subsets of the common faces of the cubes $E_i$, $E_j$ of neighbouring indices of $\mathcal I$, on which the two traces are the values of $W_i$ and of $W_j$ almost everywhere. Let $\mathsf J(\mathsf s)$ be the sum over these faces of the integrals of $\dG(W_i,W_j)$. For a face orthogonal to the $a$-th axis and for fixed other components of $\mathsf s$, the integral of its term over $\mathsf s_a\in[-\eta r,\eta r]$ is the integral of $\dG(W_i,W_j)\le\dG(W_i,U^u_h)+\dG(U^u_h,W_j)$ over a slab which lies in $B^{2\eta}(\mathsf c_i)\cap B^{2\eta}(\mathsf c_j)$. A cube has six faces; so the mean of $\mathsf J$ over $\mathsf s$ is at most $\frac{C}{\eta r}\sum_ir^3\mathsf e_i$, and by \eqref{eq:p3-esum} we can fix $\mathsf s$ such that the description of the jump set holds and
\begin{equation}\label{eq:p3-J}
 \mathsf J\le\frac C\eta\,\mathsf E_h .
\end{equation}
The field $\tilde U$ has the following properties, by \cref{lem:p3-newinter}, \eqref{eq:p3-origin} and the bounds for the numbers of the boxes:
\begin{gather}
 \int_{\mathsf D'}\dG(\tilde U,U^u_h)\,\dd u\le\sum_{i\in\mathcal I}r^3\mathsf e_i\le Cr\,\mathsf E_h,\label{eq:p3-u1}\\
 \sum_{i\in\mathcal I}I^{A_i}(\tilde U;E_i^\circ)\le\sum_{i\in\mathcal I_2}\Big(\int\chi_i\,\dd\lambda_h+\xi r^2\Big)\le(1+8\eta)^3\lambda_h\big(\{|u|<d\}\big)+\frac{C\xi\,\Gamma_h}\delta,\label{eq:p3-u2}\\
 \sum_{i\in\mathcal I}J_\omega(\tilde U;E_i^\circ)\le C\sum_{i\in\mathcal I_2}\mathsf m_ir^2\le C\,\Gamma_h ;\label{eq:p3-u3}
\end{gather}
the constant fields have no energy, and the measures $\lambda_h$ are positive.

\emph{Step 5: rounding.} Let $n$ be uniformly distributed in $\{p,\dots,2p-1\}$ and, given $n$, let $\mathsf a$ be uniformly distributed in $[0,\mathsf l_n)^{\mathsf D}$, $\mathsf l_n=\exp(-2^n)$; let $\mathsf R=\mathsf R_{\mathsf l_n,\mathsf a}$ and $\bar U=\mathsf R\tilde U$. By \cref{lem:p3-rounding}, almost surely $\bar U$ is a Euclidean field on $\mathsf D'$ whose jump set is the set of the points $x\in J_{\tilde U}$ with $\mathsf R\tilde U^+\ne\mathsf R\tilde U^-$, with the traces $\mathsf R\tilde U^\pm$ and the same normal. Let $\ind_{\rm s}(x)$ be the indicator of this event and $\theta(x)=\theta_{\tilde U}(x)$. The event occurs exactly if the tensors of the two traces lie in different bins; so $\ind_{\rm s}$ does not depend on the points chosen in the bins, and it is a Borel function of $x$, $n$ and $\mathsf a$ jointly. The measure $\HH^2\res J_{\tilde U}$ is $\sigma$-finite. Hence the three quantities $\mathsf X_1$, $\mathsf X_2$, $\mathsf X_3$ defined below, which are integrals of nonnegative Borel functions of $\ind_{\rm s}$, $\theta$ and $n$ over parts of $J_{\tilde U}$, are measurable in $(n,\mathsf a)$, and their means are computed by Tonelli's theorem. By \eqref{eq:p3-round1}, $\dG(\mathsf R\tilde U^\pm,\tilde U^\pm)\le C\mathsf l_n$ and the conditional mean of $\ind_{\rm s}(x)$, given $n$, is at most $\min\{1,C\theta(x)/\mathsf l_n\}$. Note that $\bar\omega(C\mathsf l_n)\le C\mathsf l_n(1+2^n)$.

\emph{Interior jumps.} At a point of $J_{\tilde U}\cap E_i^\circ$ the density of $I^{A_i}$ increases by at most $C\ind_{\rm s}\bar\omega(C\mathsf l_n)$, by the continuity of the tension in the traces (\cref{prop:p3-tension}(d)). So $\sum_iI^{A_i}(\bar U;E_i^\circ)\le\sum_iI^{A_i}(\tilde U;E_i^\circ)+\mathsf X_1$, where $\mathsf X_1$ is the integral of $C\ind_{\rm s}\,\bar\omega(C\mathsf l_n)$ over the interior jumps, and by \eqref{eq:p3-log-sum} and \eqref{eq:p3-u3}
\[
 \mathbb E\,\mathsf X_1\le\frac Cp\int\sum_{n\ge1}\min\{\mathsf l_n,C\theta\}(1+2^n)\,\dd\HH^2\le\frac Cp\sum_iJ_\omega(\tilde U;E_i^\circ)\le\frac{C\,\Gamma_h}p ,
\]
the integral being over the interior jumps.

\emph{Cuts.} At a point of a cut the density of the Euclidean energy of $\bar U$ is at most $C\ind_{\rm s}\,\bar\omega(\theta+C\mathsf l_n)$, by \cref{prop:p3-tension}(c). Its conditional mean is at most $C\theta(1+2^n)$: if $\theta\le\mathsf l_n$ by the bound for the mean of $\ind_{\rm s}$, and if $\theta>\mathsf l_n$ because $\bar\omega(C\theta)\le C\theta\log(e\pi/\theta)$. So the energy of $\bar U$ on the cuts is at most the integral $\mathsf X_2$ of $C\ind_{\rm s}\,\bar\omega(\theta+C\mathsf l_n)$ over the cuts, and $\mathbb E\,\mathsf X_2\le C4^p\,\mathsf J$.

\emph{Area.} The area $\HH^2(J_{\bar U})$ is at most the integral $\mathsf X_3$ of $\ind_{\rm s}$ over $J_{\tilde U}$, and $\min\{1,C\theta/\mathsf l_n\}\le C\exp(4^p)\,\theta$; the integral of $\theta$ over the cuts is $\mathsf J$, and $\theta\le\omega(\theta)$ on the interior jumps. So $\mathbb E\,\mathsf X_3\le C\exp(4^p)(\Gamma_h+\mathsf J)$ by \eqref{eq:p3-u3}.

We fix $n$ and $\mathsf a$ such that $\bar U$ is a Euclidean field with the jump set described and such that each of $\mathsf X_1$, $\mathsf X_2$, $\mathsf X_3$ is at most four times the bound for its mean. By \eqref{eq:p3-IA} with $|A_i-I|\le Cd^2$, in which the integrand is at most $\bar\omega(Cd^2)$, and by \eqref{eq:p3-u2}, \eqref{eq:p3-J},
\begin{equation}\label{eq:p3-r2}
\begin{aligned}
 I(\bar U;\mathsf D')&\le\sum_iI^{A_i}(\bar U;E_i^\circ)+C\bar\omega(Cd^2)\,\mathsf X_3+\mathsf X_2\\
 &\le(1+8\eta)^3\lambda_h\big(\{|u|<d\}\big)+C\Gamma_h\Big(\frac\xi\delta+\frac1p\Big)+\frac{C4^p}\eta\mathsf E_h+C\bar\omega(Cd^2)\,e^{4^p}\Big(\Gamma_h+\frac{\mathsf E_h}\eta\Big),
\end{aligned}
\end{equation}
and by \eqref{eq:p3-u1}
\begin{equation}\label{eq:p3-r1}
 \int_{\mathsf D'}\dG(\bar U,U^u_h)\,\dd u\le C\,\mathsf l_p\,d^3+Cr\,\mathsf E_h .
\end{equation}

\emph{Step 6: comparison with the step.} Let $\ell=\sigma d$, let $\mathcal J$ be the set of the $j\in\Z^2$ for which the square $\ell(j+[-\frac12,\frac12)^2)$ lies in the disc $|u'|\le(1-2\sigma)d$, and $Q'_j=(\ell j,0)+\ell Q$. These open cubes are disjoint, they lie in $\{|u|<(1-\sigma)d\}\subset\mathsf D'$ for small $h$, and their number $\mathsf n$ satisfies $(1-8\sigma)\pi d^2\le\mathsf n\ell^2\le\pi d^2$, so that $\mathsf n\ell^3\ge\sigma d^3$. By \cref{rem:p3-steps} on each of them, with the step $V_0$, and by the concavity of $\bar\omega$,
\begin{equation}\label{eq:p3-stepsum}
\begin{gathered}
 I(\bar U;\mathsf D')\ge\sum_{j\in\mathcal J}I(\bar U;Q'_j)\ge\mathsf n\ell^2\Big[S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)-C\mathsf h-C\bar\omega\Big(\frac{2\,\mathsf e}{\sigma\mathsf h\,d^3}\Big)\Big],\\
 \mathsf e=\int_{\{|u|<d\}\cap\mathsf D'}\dG(\bar U,V_0)\,\dd u .
\end{gathered}
\end{equation}
By \eqref{eq:p3-r1}, by $\dG(U^u_h,U^u)=\dG(U_h,U)$ and by \eqref{eq:p3-lb-kappa},
\[
 \mathsf e\le C\,\mathsf l_p\,d^3+Cr\,\mathsf E_h+C\int_M\dG(U_h,U)\,\dd\Vol+\kappa(d)\,d^3 .
\]

\emph{Step 7: limits.} Let $h\to0$ in \eqref{eq:p3-r2} and \eqref{eq:p3-stepsum}. The upper limit of $\lambda_h(\{|u|<d\})$ is at most $\lambda(\bar B(x_0,d))$, and those of $\Gamma_h$, $\mathsf E_h$ and $\mathsf e$ are at most $C_0d^2$, $\mathsf E$ and $(C\mathsf l_p+\kappa(d))d^3$. Hence, whenever the bracket below is nonnegative,
\begin{multline*}
 (1-8\sigma)\,\pi d^2\Big[S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)-C\mathsf h-C\bar\omega\Big(\frac{C\,\mathsf l_p+2\kappa(d)}{\sigma\mathsf h}\Big)\Big]\\
 \le(1+8\eta)^3\lambda(\bar B(x_0,d))+CC_0d^2\Big(\frac\xi\delta+\frac1p\Big)+\frac{C4^p}\eta\mathsf E+C\bar\omega(Cd^2)\,e^{4^p}\Big(C_0d^2+\frac{\mathsf E}\eta\Big).
\end{multline*}
Let $0<\gamma\le\frac1{40}$ with $10\gamma<\tau(x_0)$, and choose the parameters in the following order: $\sigma=\eta=\gamma$; then $\mathsf h$ with $C\mathsf h\le\gamma$ so small that $S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)\ge\tau(x_0)-\gamma$ for $k=\lfloor1/(6\mathsf h)\rfloor$ (\cref{prop:p3-tension}(a)); then $p$ with $CC_0/p\le\gamma$ and $C\bar\omega(C\mathsf l_p/(\sigma\mathsf h))\le\frac12\gamma$; then $\mathsf M$ and $\delta\le\delta_0$ with $C4^p\eta^{-1}\big(C_0/\mathsf M+(C_0+1)/\log(e/(2\delta))\big)\le\gamma$; and then $\xi\le\delta$ with $(CC_0+C4^p\eta^{-1}C_0)\,\xi/\delta\le\gamma$. By \eqref{eq:p3-Elim} and \eqref{eq:p3-lb-kappa}, for all sufficiently small $d$ the remaining terms are small as well: $C4^p\eta^{-1}d\le\gamma$, $C\bar\omega(Cd^2)e^{4^p}(C_0+\mathsf E/(\eta d^2))\le\gamma$ and $C\bar\omega(2\kappa(d)/(\sigma\mathsf h))\le\frac12\gamma$; recall that $\bar\omega$ is subadditive. For these $d$ the inequality reads
\[
 (1-8\gamma)\big(\tau(x_0)-3\gamma\big)\le(1+8\gamma)^3\,\frac{\lambda(\bar B(x_0,d))}{\pi d^2}+5\gamma .
\]
As $\gamma$ is arbitrary, this proves \eqref{eq:p3-density}.
\end{proof}
\checked{The architecture of this section is that of \cite[Sect.~5.4, 5.5]{OKU}: local fields in boxes with positive budgets, cuts with random offsets, rounding at the thresholds $\exp(-2^n)$, and the comparison with a step. The proofs given here differ from the source in the following points. The boxes have the side $h^{2/5}$ instead of $h^{3/10}$; then the crude comparison of the rows of a box and of its flattening, \cref{lem:p3-flatten}(a), with an error of order $r^2$ for every site, is sufficient, because $r^3/h\to0$, and the refined comparison of the source, with its formula for the volume of a cell under a constant deformation, is not needed. The local fields are obtained from the weighted flat lower bound (\cref{prop:p3-flat-lower}) and from the compactness of the observed orientation of the flattened configurations (\cref{cor:p3-I3}(c), \cref{lem:p3-flatobs}); the frames of the box charts are chosen such that the local fields need not be rotated. The cutting cost is estimated with the term $d^3$ in the place of $d^4$, which suffices. The comparison with the step uses \cref{prop:p3-steps} on a family of small cubes, so that the density is obtained for balls.}

\subsection{Conclusion of the plate identification}\label{sec:p3-plateproof}
\begin{proof}[Proof of \cref{thm:p3-plate}]
Let $s\ge s_0$, the threshold of \cref{thm:p3-W}, as in the setting of this section; only spacings $h\le h_M$ matter for the limit. All statements used below hold for the geodesic distance and for the chords of a fixed smooth isometric embedding, with the same limit functional.

\emph{Existence and net bounds.} The energy is lower semicontinuous on the compact space of the $N$-point subsets, so minimisers $X_N$ exist. By \cref{lem:p3-net}, applied with the volume of $M$ and with either distance (\cref{lem:p3-geometry}(a)), they are separated and covering in contact units, with constants that do not depend on $N$. So they are configurations in the sense of this section, and $D_{3,s,N}(M)=h^2\sum_iw_i(X_N)$ by \eqref{eq:p3-sumrows}.

\emph{Upper bound.} By \cref{prop:p3-upper}, for every $V\in\cA_3(M)$ with $J_\omega(V;M)<\infty$,
\[
 \limsup_{N\to\infty}D_{3,s,N}(M)\le\int_{J_V}\tau_{3,s}(V^-,V^+,\nu_V)\,\dd\HH^2 ,
\]
the sets of that proposition having exactly $N$ points. For the other fields of $\cA_3(M)$ the right-hand side is infinite, by \cref{prop:p3-tension}(b). Fields of finite energy exist (\cref{sec:local}), so the upper limit is finite.

\emph{Compactness.} By \cref{prop:p3-positive} with $f\equiv1$, whose flux vanishes, and by \eqref{eq:p3-E-smooth},
\[
 \lambda_h(M)=h^2\sum_i\widetilde w_i\le D_{3,s,N}(M)+Ch^2\cE\le D_{3,s,N}(M)+Ch
\]
for the minimisers, and $\vartheta_h\le C\lambda_h$. Choose a sequence of $N$ along which $D_{3,s,N}(M)$ converges to its lower limit. By \cref{cor:p3-I3}(b) a subsequence of the observed orientation fields converges in $L^1(M)$ to a field $U\in\cA_3(M)$, and along a further subsequence the measures $\lambda_h$ converge weakly to a measure $\lambda$.

\emph{Lower bound.} By \cref{prop:p3-lower}, and again by \cref{prop:p3-positive} with $f\equiv1$,
\[
 \liminf_{N\to\infty}D_{3,s,N}(M)=\lim\big(\lambda_h(M)+O(h)\big)=\lambda(M)\ \ge\ \int_{J_U}\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2 .
\]

\emph{Conclusion.} The lower limit of $D_{3,s,N}(M)$ is at least the energy of $U$, and its upper limit is at most the energy of every admissible field. Hence the limit exists, it is the infimum of the energy over $\cA_3(M)$, and the infimum is attained at $U$. The two-sided bound for $\tau_{3,s}$ is \cref{prop:p3-tension}(b),(c).
\end{proof}
The proof uses no lower semicontinuity of the energy on $\cA_3(M)$ and no bound for the area of the jump sets; the existence of a minimiser of the limit functional is a consequence of the particle argument. With this, \cref{thm:p3-plate} is proved from the statements \textup{(K1)--(K6)}, for the exponents $s\ge s_0$. The threshold $s_0$ is that of \cref{thm:p3-W}, an absolute constant: the hypotheses of that theorem on the space involve constants only through the conditions \textup{(G1)} and \textup{(G2)}, which hold in contact units with the constants \eqref{eq:p3-UK} as soon as $h\le h_M$ (\cref{lem:p3-counting}(c)). So one threshold serves all manifolds, as the input \textup{(P3)} asserts.

\section{Fixed geometry IV: convergence of the fields, arbitrary configurations}\label{sec:p3-fields}
This section contains the complements of \cite[Sect.~5.6, 5.7]{OKU}: the lower bound for flat interfaces with a prescribed boundary, the convergence of the energies together with the observed orientation fields, and its extension to configurations without net bounds. They are not needed for Theorem~B.

\subsection{Flat interfaces with prescribed boundary}
\begin{corollary}[Flat interfaces with prescribed boundary \stR, given \cref{thm:p3-W}]\label{cor:p3-flat-boundary}
Let $Q'$ be an open cube in $\R^3$ with a pair of faces orthogonal to the unit vector $\nu$, and let $V\in\cA_3(Q')$ be a Euclidean field which agrees near the whole boundary of $Q'$ with the step that is equal to $c^\pm$ on the two sides of the plane through the centre orthogonal to $\nu$. Then
\[
 \int_{J_V}\tau_{3,s}(V^-,V^+,\nu_V)\,\dd\HH^2\ \ge\ \tau_{3,s}(c^-,c^+,\nu)\,\ell^2 ,
\]
where $\ell$ is the side of the cube; no bound for the area of the jump set is assumed.
\end{corollary}
\begin{proof}
By \cref{rem:p3-steps} we may assume that $Q'=Q=(-\frac12,\frac12)^3$ and $\nu=e_3$. For an integer $j\ge5$ let $V_j$ be the field on $Q$ which is equal to $V(j(x-\mathsf a))$ on the cube $\mathsf a+j^{-1}Q$ for every $\mathsf a\in j^{-1}\Z^2\times\{0\}$ such that this cube lies in $Q$, and to the step elsewhere; if $j$ is odd, these $j^2$ cubes tile the layer $|z|<1/(2j)$ of $Q$ up to a null set. Near the boundary of each of these cubes $V_j$ is the step, so every point of $Q$ has a neighbourhood on which $V_j$ is a scaled copy of $V$ or the step. Hence $V_j\in\cA_3(Q)$, its jump set is the union of the scaled copies of $J_V$, and $I(V_j;Q)=j^2\cdot j^{-2}I(V;Q)$. As $V_j=c^\pm$ for $\pm z>1/(2j)$, \cref{lem:p3-strip} with $\mathsf h=1/(2j)$ gives
\[
 S^k_{q^\sharp,Q^\sharp}(c^-,c^+,e_3)\le I(V;Q)+\frac C{2j}\qquad\text{for }k=\lfloor j/3\rfloor .
\]
Let $j\to\infty$ through the odd integers; the left-hand side tends to $\tau_{3,s}(c^-,c^+,e_3)$ by \cref{prop:p3-tension}(a).
\end{proof}

\subsection{Convergence with the observed fields}
Let $U(X)$ be the observed orientation field of a configuration $X$ (\cref{sec:p3-measured}). It depends on choices: the modification $Y$ of \cref{lem:p3-reduction}, the frames of the patches within their tolerances, and the value where the nearest site is not good. We fix one selection $X\mapsto U(X)$, with measurable values; the statements of this subsection hold for every such selection, because the results on which they rest hold for every choice. Measurable fields of classes are considered modulo equality almost everywhere, with the distance $\int_M\dG(U,V)\,\dd\Vol$. Let $I(U)=\int_{J_U}\tau_{3,s}(U^-,U^+,\nu_U)\,\dd\HH^2$ for $U\in\cA_3(M)$ and $I=+\infty$ otherwise. In this subsection $M$ and $s\ge s_0$ are as in \cref{sec:p3-lower}.
\begin{proposition}[Convergence with the observed fields \stR, given \cref{thm:p3-W}]\label{prop:p3-gamma}
Let $0<q\le\frac12b$ and $Q\ge4b$. The functionals
\[
 \mathcal P_N(V)=\inf\big\{h^2\big(h^sE_s(X)-NZ_{3,s}\big):\ \#X=N,\ U(X)=V\big\},
\]
the infimum being over the sets $X\subset M$ that are $q$-separated and $Q$-covering in spacing units, $\Gamma$-converge to $I$ as $N\to\infty$, and every sequence $V_N$ with bounded values $\mathcal P_N(V_N)$ has a convergent subsequence.
\end{proposition}
\begin{proof}
The sets $X$ in question are configurations in the sense of \cref{sec:p3-lower}, with $c_0=q/b$ and $R_0=Q/b$, and $h^sE_s(X)-NZ_{3,s}=\sum_iw_i(X)$ by \eqref{eq:p3-sumrows}.

\emph{Compactness and lower inequality.} Let $\mathcal P_N(V_N)\le C$ along a sequence of $N$, and choose configurations $X_N$ with $U(X_N)=V_N$ and $h^2\sum_iw_i(X_N)\le\mathcal P_N(V_N)+1/N$. By \cref{prop:p3-positive} with $f\equiv1$ and by \eqref{eq:p3-E-smooth}, $\lambda_h(M)\le h^2\sum_iw_i(X_N)+Ch$, so the scaled charges are bounded. By \cref{cor:p3-I3}(b) a subsequence of the fields $V_N$ converges to a field $U\in\cA_3(M)$; along a further subsequence $\lambda_h$ converges weakly to a measure $\lambda$, and by \cref{prop:p3-lower}
\[
 \liminf\mathcal P_N(V_N)\ge\lim\big(\lambda_h(M)-Ch\big)=\lambda(M)\ge I(U).
\]
Applied to subsequences, this shows: if $V_N\to V$, then $\liminf_N\mathcal P_N(V_N)\ge I(V)$, the left-hand side being infinite if $V\notin\cA_3(M)$.

\emph{Upper inequality.} Let $I(U)<\infty$; then $J_\omega(U;M)<\infty$ by \cref{prop:p3-tension}(b). The sets $X_N$ of \cref{prop:p3-upper} are $\frac12b$-separated and $4b$-covering, hence configurations of the class. Their fields $V_N=U(X_N)$ converge to $U$, for the observed orientation defined with the net constants $c_0=q/b$ and $R_0=Q/b$: the convergence rests on \cref{lem:p3-strained}, which holds for all net constants for which the sets are separated and covering. So $\limsup_N\mathcal P_N(V_N)\le\limsup_Nh^2\sum_iw_i(X_N)\le I(U)$.
\end{proof}
\begin{corollary}[Lower semicontinuity and the zero set \stR, given \cref{thm:p3-W}]\label{cor:p3-lsc}
$I$ is lower semicontinuous with respect to the distance above and has compact sublevel sets. Its minimum is zero exactly if the Levi-Civita holonomy at a base point preserves a class of cubic frames.
\end{corollary}
\begin{proof}
\emph{Lower semicontinuity and compactness.} Let $U_j$ be fields with $I(U_j)\le C$. By \cref{prop:p3-upper} there are increasing numbers $N_j$ and configurations $X_j$ of $N_j$ sites, $\frac12b$-separated and $4b$-covering, with $\int_M\dG(U(X_j),U_j)\,\dd\Vol\le1/j$ and with scaled excess at most $I(U_j)+1/j$. By the first part of the proof of \cref{prop:p3-gamma} a subsequence of the fields $U(X_j)$, hence of the fields $U_j$, converges to a field $U\in\cA_3(M)$ with $I(U)\le\liminf_jI(U_j)$. This gives both claims.

\emph{The zero set.} By the two-sided bound of \cref{prop:p3-tension}, $I(U)=0$ if and only if $J_\omega(U;M)=0$, and by \cref{thm:criterion} the infimum of $J_\omega$ vanishes if and only if $M$ has the common frame property $\PG_{G_3}(M)$, in which case it is attained by a smooth parallel field.
\end{proof}
The second assertion is Theorem~A(i); the proof in Part~I does not use particles. The lower semicontinuity of the interface energy is obtained here from the particle systems; no direct proof on the level of the fields is given, and none is used.
\checked{The statements of this subsection are those of \cite[Sect.~5.6]{OKU}. In the source the upper inequality of \cref{prop:p3-gamma} requires a separate discussion of the observed fields of the recovery sets; here this is part of \cref{prop:p3-upper} (\cref{prop:p3-recfields}), and the net bounds are those of the recovery sets. The remarks of the source on the uniformity of its estimates refer to its own form of the lower bound and are not needed for the proofs given in \cref{sec:p3-flatlower,sec:p3-lower}.}

\subsection{Configurations without net bounds}
The observation of \cref{sec:p3-recognition} presupposes recognised patches. The source defines a rule that applies to every configuration. Let $\rho_1<\rho_2$ be the first two lengths of nonzero vectors of $L_3$, $\rho=\frac12(\rho_1+\rho_2)$, and $v_1,\dots,v_{12}$ the vectors of length $\rho_1$. Fix measurable orthonormal axes on $M$. For a set $X$ of $N$ points and a site $x$, consider the other sites within intrinsic distance $\rho h$. If there are exactly twelve, let $z_j$ be their images under the inverse exponential map at $x$ and choose an oriented isometry $R\colon\R^3\to T_xM$ minimising
\[
 \min_\pi\sum_{j=1}^{12}|z_{\pi(j)}-hRv_j|^2
\]
over the permutations $\pi$, ties being broken by a fixed rule that depends only on the point $x$ and on the set of the minimising isometries; otherwise use the fixed axes. At a query point, transport the class of the intrinsically nearest site along the minimising geodesic. This is meant for the numbers $N$ for which $\rho h$ is below the injectivity radius of $M$, so that the inverse exponential map is defined on the sites in question; for the finitely many other $N$ use the fixed axes everywhere. This defines a measurable field $\widehat U_h(X)$. The set of the minimising isometries does not depend on the scale: the only term that varies with $R$ and $\pi$ is $-2h\sum_j\langle z_{\pi(j)},Rv_j\rangle$. So the isometry selected at $x$ depends only on $x$ and on the twelve vectors $z_j$. Ties always occur, because with $R$ every $RA$, $A\in G_3$, is minimising; only the class of $R$ is used.
\begin{corollary}[Field limit without net bounds \stR, given \cref{thm:p3-W}]\label{cor:p3-allarrays}
Let $M$ and $s\ge s_0$ be as in \cref{sec:p3-lower}, and let $E_s$ be formed with the geodesic distance or with chords. The functionals
\[
 \widehat{\mathcal P}_N(V)=\inf\big\{h^2\big(h^sE_s(X)-NZ_{3,s}\big):\ \#X=N,\ \widehat U_h(X)=V\big\},
\]
the infimum being over all sets $X\subset M$ of $N$ points, $\Gamma$-converge to $I$ in both cases, and sequences with bounded values are relatively compact. The rule $\widehat U_h$ uses the intrinsic distance in both cases.
\end{corollary}
\begin{proof}
We write $Z=Z_{3,s}$ and $p=p_{3,s}$; the set of the marked sites of \cref{sec:p3-recognition} is called $Z_{\rm m}$ in this proof, and $b=h\,v^{-1/3}$ is the contact length. In Step~1 the notions of \cref{sec:p3-measured}, namely the sites of a ball, separation, covering, the site errors and the charges, refer to the distance of $M$ in question, geodesic or chord; elsewhere distances and balls without further indication are intrinsic. Constants $C$ depend on $M$, on the embedding in the case of chords, on $s$, on the net constants that occur, and on the bounds $C_1$ and $C_2$ that are assumed for the scaled charges in Step~1 and for the scaled excess in Steps~3 to~5. The numbers $q_{\mathsf c}$, $Q_{\mathsf c}$, $c_{\mathsf e}$, $c_{\mathsf u}$, $C_{\mathsf u}$ of Steps~2 and~3 depend on $M$ and $s$ only.

\emph{Step 1: nets.} Let $X$ be a set of $N$ points which is $q$-separated and $Q$-covering in spacing units, with charges satisfying $h^2\sum_iq_i\le C_1$. We claim that for small $h$
\begin{equation}\label{eq:p3-rulefield}
 \int_M\dG\big(\widehat U_h(X),U(X)\big)\,\dd\Vol\le C\sqrt h .
\end{equation}
We use the notation of \cref{sec:p3-measured}, with the matching radius $\mathsf r=12$. By \cref{prop:p3-recognition}(c), $Z_{\rm m}=\emptyset$ and $\eta_i(D_{\mathsf r})\le Ch^2$. Let $\mathsf S_{\rm c}$ be the cubic star, the set of the twelve vectors of length one of $L$ (\cref{sec:p3-stars}). Let $i$ be a site with $t_i\le\eps_\flat$, where $\eps_\flat\in(0,\min\{\eps_{\rm g},\frac12\eps_{\mathsf r}\}]$ is a constant fixed below; the site is good, and $t_i+\eta_i(D_{\mathsf r})\le\eps_{\mathsf r}$ for small $h$. Let $\mathsf f_i$, $\omega=\omega^{\rm nc}_i$, $U=U^{\rm nc}_i$, $\mathcal S$ and $\mathsf z$ be as in the definition of the observed orientation. We may take $\mathsf f_i$ oriented and $\det U=1$, replacing $(\mathsf z,U)$ by $(-\mathsf z,-U)$ if necessary: this changes neither the points $U\mathsf z(k)$ nor the class of the frame, because $-I\in\mathsf G$. These are the data of \cref{lem:p3-patch} for the window $\omega$, with $i_0=i$ and $n=n_{\mathsf r}=45$, and the lemma applies as in the proof of \cref{prop:p3-recognition}(b): the error $\eta$ of the window $\omega$ is at most $Ch^2$ by \cref{lem:p3-normal}; the sites of $B(i,\rho_{\mathsf r})$ are regular and of cubic type, and the contacts in this ball have strain at most $t_i$, because $t_i<1$; so $E\le t_i+6\eta$, and \eqref{eq:p3-patchsmall} holds for small $h$, since $60\,C_{\mathsf c}n_{\mathsf r}^2(t_i+\eta)\le60\,C_{\mathsf c}n_{\mathsf r}^2\,\eps_{\mathsf r}\le\frac1{100}$. By parts (a) and (c) of the lemma the set $\mathcal S$ contains all sites of $B(i,12)$, $\mathsf z(\mathcal S)\supset L\cap B(0,13)$, and
\[
 \big|\omega(k)/(1-\eta)-U\mathsf z(k)\big|\le10\,C_{\mathsf c}n_{\mathsf r}^2\,(t_i+6\eta)\le\min\big\{\tfrac1{100},\,C(t_i+h^2)\big\}\qquad\text{for all }k\in\mathcal S .
\]
Hence there is a constant $C_\flat$ with
\[
 |\omega(k)-U\mathsf z(k)|\le\tau_i:=C_\flat(t_i+h^2)\qquad\text{for the sites }k\in\mathcal S\text{ with }|\omega(k)|\le3\text{ or }|\mathsf z(k)|\le2 ;
\]
in the second case $|\omega(k)|\le2+\frac1{100}\le3$ by the bound before. We fix $\eps_\flat$ so small that $\tau_i\le\frac1{40}$ whenever $t_i\le\eps_\flat$ and $h$ is small.

The norm of $\omega(k)$ is the intrinsic distance of $x_k$ from $x_i$ in contact units, and $\rho h=\frac12(1+\sqrt2)\,b$. A site $k\ne i$ within the distance $\rho h$ of $x_i$ belongs to $\mathcal S$, and $|\mathsf z(k)|\le\frac12(1+\sqrt2)+\frac1{40}<\sqrt2$; so $|\mathsf z(k)|=1$, because $\mathsf z(k)\ne0$ and the nonzero vectors of $L$ other than the spokes have length at least $\sqrt2$. Conversely the twelve sites with $\mathsf z(k)\in\mathsf S_{\rm c}$ have $|\omega(k)|\le1+\frac1{40}$. So exactly twelve sites lie within $\rho h$ of $x_i$, and the rule applies to them. Their images under the inverse exponential map are $z_k=b\,\mathsf f_i\omega(k)$, and $hv_j=b\hat v_j$ with $\hat v_j\in\mathsf S_{\rm c}$. For an oriented isometry $R=\mathsf f_iR'$, $R'\in\SO(3)$, and a permutation $\pi$ the sum of the rule is $b^2\sum_j|\omega(k_{\pi(j)})-R'\hat v_j|^2$. For $R'=U$ and the permutation that assigns to the spoke $\hat v_j$ the site with the label $\hat v_j$ it is at most $12\,b^2\tau_i^2$. So every minimising pair $(R',\pi)$, in particular the one chosen by the rule, satisfies $|\omega(k_{\pi(j)})-R'\hat v_j|\le\sqrt{12}\,\tau_i\le4\tau_i$ for all $j$, and hence
\[
 |O\mathsf z-\varsigma(\mathsf z)|\le5\tau_i\le\tfrac18\qquad(\mathsf z\in\mathsf S_{\rm c}),\qquad\text{where }O=R'^{-1}U\in\SO(3)
\]
and $\varsigma$ is the bijection of $\mathsf S_{\rm c}$ with $\varsigma(\mathsf z(k_{\pi(j)}))=\hat v_j$. The scalar products of two spokes are multiples of $\frac12$, and $|\varsigma(\mathsf z)\cdot\varsigma(\mathsf z')-\mathsf z\cdot\mathsf z'|=|\varsigma(\mathsf z)\cdot\varsigma(\mathsf z')-O\mathsf z\cdot O\mathsf z'|\le\frac14$. So $\varsigma$ preserves the scalar products; in particular it maps adjacent spokes to adjacent spokes, and by \cref{lem:p3-stargraph} it is the restriction of a matrix $A\in\mathsf G$. From $|(O-A)\mathsf z|\le5\tau_i$ for the twelve spokes and $\sum\mathsf z\otimes\mathsf z=4I$ we get $4|O-A|^2\le12\,(5\tau_i)^2$ for the Frobenius norm, so $|O-A|\le9\tau_i<1$. An orthogonal matrix of determinant $-1$ has the eigenvalue $-1$ and is therefore at distance at least $2$ from the identity; applied to $O^{-1}A$ this gives $\det A=1$, so $A\in G_3$. Now $|R'A-U|=|A-O|\le9\tau_i$. The class chosen by the rule at $x_i$ is the class of $\mathsf f_iR'$, which contains $\mathsf f_iR'A$; the observed orientation at $x_i$ is the class of $\mathsf f_iU$. So their distance $\dG$ is at most $C\tau_i$.

For almost every $\mathsf p\in M$ the site $i$ nearest to $\mathsf p$ for the distance of $M$ and the intrinsically nearest site $i'$ are unique, and so is the shortest geodesic from $x_{i'}$ to $\mathsf p$, as $h$ is small. If $i=i'$ and $t_i\le\eps_\flat$, both fields at $\mathsf p$ are the parallel transports of their values at $x_i$ along the same geodesic, and $\dG(\widehat U_h(X),U(X))\le C\tau_i$ at $\mathsf p$. The points $\mathsf p$ for which $t_i>\eps_\flat$ or $t_{i'}>\eps_\flat$ lie within $2Qh$ of such a site; by \cref{prop:p3-recognition}(a) there are at most $\eps_\flat^{-2}\sum_kt_k^2\le C\sum_kq_k\le Ch^{-2}$ of these sites, so these points form a set of volume at most $Ch$. For the geodesic distance $i=i'$. For chords, if $i\ne i'$, then $|d(\mathsf p,x_i)-d(\mathsf p,x_{i'})|\le Ch^3$ for the intrinsic distance $d$, because chords and intrinsic distances of points at distance at most $Ch$ differ by at most $Ch^3$ (\cref{lem:p3-normal}). More precisely $0\le f(\mathsf p)\le Ch^3$ for $f=d(\cdot,x_i)-d(\cdot,x_{i'})$. The two sites are at distance at least $qh$ from each other and at most $2Qh$ from $\mathsf p$; so both are at distance at least $\frac13qh$ from $\mathsf p$, and the two shortest geodesics from $\mathsf p$ to them, whose lengths differ by at most $Ch^3$, enclose an angle of at least $c>0$ at $\mathsf p$, as one sees in normal coordinates at $\mathsf p$. The gradient of $f$ at $\mathsf p$ is the difference of the unit tangent vectors of these geodesics, of norm at least $c$, and the second derivatives of $f$ near $\mathsf p$ are at most $C/h$, the Hessian of the distance from a point being bounded by a constant divided by the distance. Hence the set of the points $\mathsf p$ in question, for a given pair of sites, is covered by a bounded number of balls of radius $c'h$ in each of which, in normal coordinates at its centre, $f$ increases along a fixed direction at a rate of at least $c/2$. A line in this direction meets the set $\{0\le f\le Ch^3\}$ in the ball in a segment of length at most $Ch^3$. By Fubini's theorem the set has volume at most $Ch^5$ for each of the at most $CN$ pairs of sites that occur, in total at most $Ch^2$. Therefore
\[
 \int_M\dG\big(\widehat U_h(X),U(X)\big)\,\dd\Vol\le Ch^3\sum_i\tau_i+Ch\le Ch^3\Big(N\sum_it_i^2\Big)^{1/2}+Ch^3\,Nh^2+Ch\le C\sqrt h ,
\]
which is \eqref{eq:p3-rulefield}.

\emph{Step 2: reduction of an arbitrary configuration.} Let $X$ be a set of $N$ points. Let $E_h(\,\cdot\,)$ denote the intrinsic energy in units of $h$, the sum of $(d(x,x')/h)^{-s}$ over the ordered pairs of distinct points; since chords are not longer than intrinsic distances, $h^sE_s(X)\ge E_h(X)$ for either distance. Choose $q_{\mathsf c}>0$ with $q_{\mathsf c}^{-s}>Z+p+1$. All distances in this step are intrinsic. Let $X_0\subset X$ be a maximal subset that is $q_{\mathsf c}h$-separated. Every deleted point $x\in X\setminus X_0$ has a kept point $\kappa(x)\in X_0$ at distance less than $q_{\mathsf c}h$; the ordered pairs $(x,\kappa(x))$ are distinct for distinct deleted points, they do not occur in $E_h(X_0)$, and each of them contributes more than $Z+p+1$. Next let $Y\supset X_0$ be obtained by adding a maximal set of points at distance at least $Q_{\mathsf c}h$ from each other and from $X_0$; then $Y$ is $q_{\mathsf c}h$-separated and $Q_{\mathsf c}h$-covering. An added point interacts with the other points of $Y$, which are at distance at least $Q_{\mathsf c}h$ from it; counting both directions and the points of $Y$ in dyadic shells, these interactions amount to at most $C_s(q_{\mathsf c})\,Q_{\mathsf c}^{3-s}$, and we fix $Q_{\mathsf c}\ge q_{\mathsf c}$ so large that this is less than $\frac12(Z+p)$. Let $\mathsf J_-$ and $\mathsf J_+$ be the numbers of the deleted and of the added points, $\mathsf J=\mathsf J_-+\mathsf J_+$ and $N'=\#Y=N-\mathsf J_-+\mathsf J_+$. Then $E_h(X)\ge E_h(X_0)+(Z+p+1)\mathsf J_-$ and $E_h(Y)\le E_h(X_0)+\frac12(Z+p)\mathsf J_+$, and therefore
\begin{equation}\label{eq:p3-edit}
 h^sE_s(X)-NZ\ \ge\ E_h(Y)-N'Z+p\,(N-N')+\mathsf J_-+\tfrac12(Z+p)\,\mathsf J_+\ \ge\ E_h(Y)-N'Z+p\,(N-N')+c_{\mathsf e}\,\mathsf J ,
\end{equation}
with $c_{\mathsf e}=\min\{1,\frac12(Z+p)\}>0$; indeed $Z(N'-N)+p(N'-N)=(Z+p)(\mathsf J_+-\mathsf J_-)$.

\emph{Step 3: rescaling.} Let $u=N'/N$ and $h'=(\Vol(M)/N')^{1/3}=hu^{-1/3}$; by packing and covering, $c_{\mathsf u}\le u\le C_{\mathsf u}$. Since $E_h=u^{s/3}E_{h'}$ and $p=sZ/3$,
\begin{equation}\label{eq:p3-rescale}
\begin{aligned}
 E_h(Y)-N'Z+p\,(N-N')&=u^{s/3}\big(E_{h'}(Y)-N'Z\big)\\
 &\quad+NZ\Big[u^{1+s/3}-1-\Big(1+\frac s3\Big)(u-1)\Big],
\end{aligned}
\end{equation}
and the bracket is nonnegative by convexity. Let $D'(Y)=h'^2(E_{h'}(Y)-N'Z)$, the scaled excess of $Y$ at its own count for the geodesic distance. As $h^2=u^{2/3}h'^2$, \eqref{eq:p3-edit} and \eqref{eq:p3-rescale} give
\begin{equation}\label{eq:p3-editexcess}
 h^2\big(h^sE_s(X)-NZ\big)\ \ge\ u^{(s+2)/3}D'(Y)+c_{\mathsf e}\,h^2\mathsf J .
\end{equation}
In units of $h'$ the set $Y$ is separated and covering with constants depending only on $q_{\mathsf c}$, $Q_{\mathsf c}$, $c_{\mathsf u}$ and $C_{\mathsf u}$. By \cref{prop:p3-positive} with $f\equiv1$ and \eqref{eq:p3-E-smooth}, as in the proof of \cref{prop:p3-gamma}, $D'(Y)\ge c_sh'^2\sum_iq_i(Y)-Ch'\ge-Ch'$, where $q_i(Y)$ are the charges of $Y$ for the geodesic distance. Hence, if the scaled excess of $X$ is at most $C_2$, then
\[
 h^2\mathsf J\le C,\qquad|u-1|\le\frac{\mathsf J}N\le Ch,\qquad D'(Y)\le C,\qquad h'^2\sum_iq_i(Y)\le C .
\]

\emph{Step 4: the fields.} Let $X$ be as at the end of Step~3, with $h$ small. We compare $\widehat U_h(X)$ with $\widehat U_{h'}(Y)$. Distances are intrinsic. Let $\mathsf p\in M$ be at distance more than $(Q_{\mathsf c}+3)h$ from all deleted and all added points, and such that its nearest points in $X$ and in $Y$ are unique. This holds for almost every such $\mathsf p$: the nearest points lie within $Q_{\mathsf c}h$ of $\mathsf p$, below the injectivity radius, and for two points $x\ne x'$ at such distances from $\mathsf p$ the function $d(\cdot,x)-d(\cdot,x')$ is smooth near $\mathsf p$ and has a nonvanishing gradient where it vanishes, being there the difference of two different unit vectors; so the points with two nearest points among finitely many form a null set. The nearest point of $Y$ is within $Q_{\mathsf c}h$ of $\mathsf p$; it is not an added point, so it belongs to $X_0\subset X$; and the nearest point of $X$ is at most as far, is not a deleted point, and so belongs to $Y$. So $\mathsf p$ has the same nearest site $x$ in $X$ and in $Y$, and $X$ and $Y$ have the same points in $B(x,3h)$, these being within $(Q_{\mathsf c}+3)h$ of $\mathsf p$. Suppose in addition that $x$, as a site of $Y$ at the spacing $h'$, has an error $t_x\le\eps_\flat$. By Step~1 for the configuration $Y$, in contact units of $h'$ the other sites of $Y$ in $B(x,3h)$ are twelve sites at distances between $1-\frac1{40}$ and $1+\frac1{40}$ and sites at distances at least $\sqrt2-\frac1{40}$, while $\rho h'$ and $\rho h$ are $\frac12(1+\sqrt2)$ and $\frac12(1+\sqrt2)u^{1/3}$ in these units, and $u\to1$. So the rules for $(X,h)$ and for $(Y,h')$ use the same twelve points $z_j$ at $x$. The set of the minimising isometries does not depend on the scale, and the rule selects among them in a way that depends only on $x$ and on this set, as remarked before the corollary. Hence $\widehat U_h(X)=\widehat U_{h'}(Y)$ at $x$, and at $\mathsf p$ by the same transport. The points $\mathsf p$ that are excluded lie within $(Q_{\mathsf c}+3)h$ of one of the $\mathsf J$ edited points or within $Q_{\mathsf c}h$ of a site of $Y$ with error above $\eps_\flat$; as in Step~1 they form a set of volume at most $C\mathsf Jh^3+Ch\le Ch$. With Step~1 for $Y$, for the geodesic distance,
\begin{equation}\label{eq:p3-fieldsXY}
 \int_M\dG\big(\widehat U_h(X),U(Y)\big)\,\dd\Vol\le C\sqrt h ,
\end{equation}
where $U(Y)$ is the observed orientation field of $Y$ for the geodesic distance, at the spacing $h'$.

\emph{Step 5: conclusion.} \emph{Compactness and lower inequality.} Let $X_N$ be sets of $N$ points, for a sequence of $N$, with scaled excess at most $C_2$, and $Y_N$ the sets of Step~2. They are configurations for the geodesic distance with uniform net constants, at the counts $N'\ge c_{\mathsf u}N$, with bounded scaled excess $D'(Y_N)$. The first part of the proof of \cref{prop:p3-gamma} applies to such sequences; it uses only that the spacings tend to zero and that the net constants are uniform. So there are a subsequence and a field $U\in\cA_3(M)$ such that, along this subsequence, $U(Y_N)\to U$ and $\liminf D'(Y_N)\ge I(U)$. By \eqref{eq:p3-fieldsXY} the fields $\widehat U_h(X_N)$ converge to $U$ along the subsequence, and by \eqref{eq:p3-editexcess} and $u\to1$, along the subsequence,
\[
 \liminf\,h^2\big(h^sE_s(X_N)-NZ\big)\ \ge\ I(U).
\]
This gives the compactness. Applied to subsequences, it shows: if the fields $\widehat U_h(X_N)$ of a sequence with bounded scaled excess converge to a field $V$, then $V\in\cA_3(M)$, and the lower limit of the scaled excess of the whole sequence is at least $I(V)$; indeed a subsequence that realises this lower limit has a further subsequence to which the statement applies, and its field $U$ is $V$. Applied to configurations $X_N$ with $\widehat U_h(X_N)=V_N$ and scaled excess at most $\widehat{\mathcal P}_N(V_N)+1/N$, along a subsequence on which $\widehat{\mathcal P}_N(V_N)$ converges to a finite lower limit, this is the lower inequality: if $V_N\to V$, then $\liminf\widehat{\mathcal P}_N(V_N)\ge I(V)$. If moreover the scaled excess of $X_N$ converges to $I(U)<\infty$, then \eqref{eq:p3-editexcess} shows $h^2\mathsf J\to0$.

\emph{Upper inequality.} Let $I(U)<\infty$; then $J_\omega(U;M)<\infty$ by \cref{prop:p3-tension}(b). Let $X_N$ be the sets of \cref{prop:p3-upper}, for the distance in question. They are separated and covering, their scaled excess is bounded, and so are their scaled charges, by \cref{prop:p3-positive} and \eqref{eq:p3-E-smooth}. Their observed fields converge to $U$; by \eqref{eq:p3-rulefield} so do the fields $V_N=\widehat U_h(X_N)$, and $\limsup\widehat{\mathcal P}_N(V_N)\le\limsup h^2(h^sE_s(X_N)-NZ)\le I(U)$.
\end{proof}
\checked{The proof follows \cite[Cor.~5.4]{OKU} in the four steps that precede the conclusion: comparison of the rule with the observed orientation on nets, deletion and insertion, rescaling, comparison of the fields. The comparison of the rule with the observed orientation, which the source states without proof, is carried out in Step~1; the edit inequality \eqref{eq:p3-edit} and the identity \eqref{eq:p3-rescale} were recomputed. The corollary is a complement and is not used elsewhere; Steps~2 and~3 of its proof are used again in the proof of \cref{cor:p3-unconstrained}.}

\section{Moving shells I: from local fits to an intrinsic cubic atlas}\label{sec:p3-moving}
This section contains the necessity part of \textup{(P3$'$)}: if the scaled excess of separated and covering configurations on converging convex shells tends to zero, the limit body is a compatible polytope. It is the particle counterpart of \cref{thm:closure}, and its proof has the same last part: the lattice orientations of the configurations converge to a parallel cubic tensor field on the limit body, and \cref{sec:p3-flatchart,sec:atlas,sec:p3-singular,sec:p3-straight} apply to such a field. What has to be proved here is the convergence. The argument follows the plan of \cite[Sect.~6]{OKU}.

\subsection{Statement}
Let $K_n\to K$ be convex bodies in $\R^4$ with nonempty interior, and $X_n\subset\partial K_n$ sets of sites that are $c_{\mathsf X}h_n$-separated and $C_{\mathsf X}h_n$-covering for the chord distance, $h_n\to0$; write $h=h_n$.

\paragraph{Graph charts} A \emph{graph chart} consists of a rotation of $\R^4$, an open ball $\mathsf B\subset\R^3$, a compact interval $\mathsf I$ and convex functions $f_n$, $f$ on a neighbourhood of $\overline{\mathsf B}$ with values in the interior of $\mathsf I$ and Lipschitz constant at most $M$, such that after the rotation, for large $n$, the part of $\partial K_n$ in $\mathsf B\times\mathsf I$ is the graph of $f_n$, the part of $\partial K$ is the graph of $f$, the bodies lie above the graphs, and $f_n\to f$ uniformly. Every boundary point of $K$ lies in the graph of such a chart; these are the charts of \cref{sec:closure} with the axis reversed. A \emph{patch} is a compact subset $\mathsf P$ of $\mathsf B$. The \emph{sites of the chart} are the sites $x_i=(y_i,f_n(y_i))$ with $y_i\in\mathsf B$, and $y_i$ is the \emph{projection} of the site. For $\mathsf L\ge1$ the \emph{slope oscillation} is
\[
 \alpha_i(\mathsf L)=\diam\bigcup_{|y-y_i|\le\mathsf Lh}\partial f_n(y) .
\]
\paragraph{Fits} A \emph{fit} at the site $i$, the \emph{anchor}, with the padding $\mathsf L$ consists of a slope $p_i\in\partial f_n(y_i)$, a matrix $L_i$ with $L_i^\top L_i=I+p_ip_i^\top$ and $\det L_i>0$, and an injective map $\phi$ from a set $\mathcal S_i$ of sites of the chart into $L_3$, such that $i\in\mathcal S_i$, $\phi(i)=0$, $\mathcal S_i$ contains every site $j$ with $|L_i(y_j-y_i)|\le\mathsf Lh$, and $\phi(\mathcal S_i)$ contains every point of $L_3$ of norm at most $\mathsf L$. Its \emph{error} is the largest of the numbers $|L_i(y_j-y_i)/h-\phi(j)|$, $j\in\mathcal S_i$. Let $e_i(\mathsf L)\in[0,1]$ be the smaller of $1$ and the least error of a fit at $i$ with the padding $\mathsf L$; the least error is attained, because $\partial f_n(y_i)$ and the set of the matrices $L_i$ are compact and only finitely many maps $\phi$ have error at most one. Thus a fit matches the sites near the anchor, in the metric of a supporting hyperplane, with the lattice $L_3$ in both directions, partners being allowed outside the ball of radius $\mathsf L$.
\begin{theorem}[Closure from local fits \stR]\label{thm:p3-closure}
Suppose that on every compact inner patch of one covering family of graph charts, for every fixed $\mathsf L$,
\begin{equation}\label{eq:p3-geofit}
 h^2\sum_i\big(e_i(\mathsf L)^2+\alpha_i(\mathsf L)^2\big)\longrightarrow0 .
\end{equation}
Then $K$ is a polytope, and the regular part of its boundary has the common frame property $\PG_{G_3}$: $K$ is compatible.
\end{theorem}
The proof has two parts. The first, in this section, shows that the lattice orientations of the configurations have a limit on the graph of $f$, for a subsequence, and that this limit is a parallel cubic tensor field in the sense of \cref{def:p3-parallel} (\cref{prop:p3-shelltensor}); the same holds for the tangent cones, by dilation. With \cref{lem:p3-tensoratlas} this gives flat charts with transitions in $G_3$ on the limit body and on its tangent cones (\cref{prop:p3-atlas}). The second part is \cref{thm:p3-polytope}: a convex body with such charts is a compatible polytope. The notation is that of \cref{sec:p3-gauges,sec:p3-flatchart,sec:atlas}.

\subsection{The hypotheses hold along null sequences}
\begin{proposition}[From the energy to the fit \stR, given \cref{thm:p3-W}]\label{prop:p3-fit-from-energy}
Let $s\ge s_0$, let $X_n$ be as above, and let $q_i$ be the charges of \cref{thm:p3-W} for the sets $X_n$ in the spaces $\partial K_n$ with the intrinsic distance. Suppose that
\begin{equation}\label{eq:p3-zero}
 h^2\sum_iq_i\longrightarrow0,\qquad\mathsf D_h=h^{2+s}\big(E^{\rm ch}_s-E^{\rm int}_s\big)(X_n)\longrightarrow0 .
\end{equation}
Then \eqref{eq:p3-geofit} holds for every graph chart, every patch and every $\mathsf L$. If the bodies $K_n$ belong to $\cK_{A,v_0}$ and $X_n$ has $N_n$ points, $h^3=A/N_n$, then by \cref{cor:p3-null} the hypothesis holds whenever $h^2(h^sE^{\rm ch}_s(X_n)-N_nZ_{3,s})\to0$, in particular for minimisers with $D_N(K_N)\to0$.
\end{proposition}
\begin{proof}
For large $n$ the bodies contain a fixed ball and lie in a fixed ball, so \cref{lem:p3-geometry}(b) applies uniformly: chords and intrinsic distances are comparable, the sets $X_n$ are separated and covering for the intrinsic distance, and \eqref{eq:p3-ahlfors} holds with uniform constants; the boundaries are comparison spaces by \cref{lem:p3-counting}(b). So \cref{thm:p3-W,prop:p3-recognition,prop:p3-window} apply with constants independent of $n$; the contact length is $b=hv^{-1/3}$. Fix a graph chart, a patch $\mathsf P$ and $\mathsf L\ge1$. Constants $C$ depend on these, on $s$ and on the sequence, not on $n$; all statements are for large $n$. The sites $i$ considered are the sites of the chart with $y_i\in\mathsf P$; all other sites that occur lie within $Ch$ of one of them, hence are sites of the chart, and their projections lie in a fixed patch.

\emph{Step 1: intrinsic distances.} Let $\mathsf r=2\mathsf L+4$, and use the notation of \cref{prop:p3-recognition} with this matching radius. For a site $i$ let $\varsigma_i=t_i+\eta_i(D_{\mathsf r})$ if this number is at most $\eps_{\mathsf r}$, and $\varsigma_i=1$ otherwise, where $\eta_i=0$ if $i\notin Y$. Then $\varsigma_i^2\le2\eps_{\mathsf r}^{-2}(t_i^2+\eta_i(D_{\mathsf r})^2)$ in both cases, and by \cref{prop:p3-recognition}(a) and \eqref{eq:p3-marks}
\[
 h^2\sum_i\varsigma_i^2\le C\,h^2\Big(\sum_kq_k+\cE+\sum_{k\in Y}\eta_k(D_{\mathsf r})\Big)\longrightarrow0 ,
\]
because $h^2\cE\to0$, as in the proof of \cref{cor:p3-null}, and $h^2\sum_{k\in Y}\eta_k(D_{\mathsf r})\to0$ by \cref{prop:p3-window}. Let $\varsigma_i<1$, and let $\omega$, $\Psi^0$, $U$, $\mathcal S$, $\mathsf z$ be as in \cref{prop:p3-recognition}(b); the sites of $\mathcal S$ that occur below are original sites. Let $\mathcal T$ be the set of the sites $k\in\mathcal S$ with $|\mathsf z(k)|\le\mathsf r+1$. For $k,k'\in\mathcal T$ the developed distance $|\Psi^0(k)-\Psi^0(k')|$ differs from $|\mathsf z(k)-\mathsf z(k')|$ by at most $2C_{\mathsf r}\varsigma_i$, and from the intrinsic distance $\ell_{kk'}$ in contact units by at most $\eta'\ell_{kk'}\le C\varsigma_i$, by \eqref{eq:p3-dev0}. Hence
\begin{equation}\label{eq:p3-fit1}
 \big|\ell_{kk'}-|\mathsf z(k)-\mathsf z(k')|\big|\le C\varsigma_i\qquad(k,k'\in\mathcal T).
\end{equation}

\emph{Step 2: the slope oscillation is paid by the chords.} Let $Q=C_{\mathsf X}$; every point of $\mathsf B$ near $\mathsf P$ is within $Qh$ of the projection of a site, because the point of the graph over it has a site within the chord distance $Qh$. Let $\mathsf H\ge Q$ and $\mathsf R=16(\mathsf H+Q)$. We claim
\begin{equation}\label{eq:p3-fit2}
 h^2\sum_{i:\,y_i\in\mathsf P}\alpha_i(\mathsf H)^2\le C_{\mathsf H}\,\mathsf D_h .
\end{equation}
Let $\alpha=\alpha_i(\mathsf H)>0$. Choose points $x_\pm\in\overline B(y_i,\mathsf Hh)$ and slopes $p_\pm\in\partial f_n(x_\pm)$ with $|p_+-p_-|\ge\alpha/2$, let $\nu=(p_+-p_-)/|p_+-p_-|$, and choose sites $j_\pm$ whose projections $v_\pm$ are within $Qh$ of $y_i\pm\mathsf Rh\nu$. Let $\mathsf m=\frac12(v_++v_-)$ and $q\in\partial f_n(\mathsf m)$. Then $|\mathsf m-y_i|\le Qh\le\mathsf Hh$, so $|p_\pm-q|\le\alpha$. By the inequalities $f_n(v_\pm)\ge f_n(x_\pm)+p_\pm\cdot(v_\pm-x_\pm)$ and $f_n(x_\pm)\ge f_n(\mathsf m)+q\cdot(x_\pm-\mathsf m)$,
\begin{align*}
 \Delta&:=\tfrac12\big(f_n(v_+)+f_n(v_-)\big)-f_n(\mathsf m)\ \ge\ \tfrac12(p_+-q)\cdot(v_+-x_+)+\tfrac12(p_--q)\cdot(v_--x_-)\\
 &\ =\ \tfrac14(p_+-p_-)\cdot(v_+-v_-)+\tfrac12(p_+-q)\cdot(\mathsf m-x_+)+\tfrac12(p_--q)\cdot(\mathsf m-x_-)\\
 &\ \ge\ \tfrac\alpha4(\mathsf R-Q)h-\alpha(\mathsf H+Q)h\ \ge\ \tfrac18\,\mathsf R\,\alpha\,h ;
\end{align*}
in the first step the terms with $q$ cancel because $v_++v_-=2\mathsf m$, and in the second $v_\pm-\mathsf m=\pm\frac12(v_+-v_-)$.
The midpoint $\mathsf c=(\mathsf m,f_n(\mathsf m)+\Delta)$ of the chord between the two sites $x_{j_\pm}$ lies in $K_n$. A point $(y,f_n(y))$ of the graph is at distance at least $\Delta/\sqrt{1+M^2}=:r$ from $\mathsf c$, because $f_n(y)\le f_n(\mathsf m)+M|y-\mathsf m|$ and $\min_{t\ge0}\big(t^2+(\Delta-Mt)_+^2\big)=\Delta^2/(1+M^2)$; the points of $\partial K_n$ outside $\mathsf B\times\mathsf I$ are farther, since $r\le Ch$. So the open ball $B(\mathsf c,r)$ does not meet $\partial K_n$. A curve in $\partial K_n$ between the two sites meets the hyperplane through $\mathsf c$ orthogonal to the chord, at a point $\mathsf w$ with $|\mathsf w-\mathsf c|\ge r$; if $d$ is the length of the chord, the curve has length at least $2(\frac14d^2+|\mathsf w-\mathsf c|^2)^{1/2}$. Hence the intrinsic distance of the two sites is at least $(d^2+4r^2)^{1/2}$. Here $d\le\sqrt{1+M^2}\,|v_+-v_-|\le3\sqrt{1+M^2}\,\mathsf Rh$, so $4r^2/d^2\ge x_0:=\alpha^2/(144(1+M^2)^2)$, and $x_0\le1$ because $\alpha\le2M$. As $1-(1+x_0)^{-s/2}\ge1-(1+x_0)^{-1}\ge x_0/2$, the pair contributes at least
\[
 d^{-s}\Big(1-\big(1+x_0\big)^{-s/2}\Big)\ \ge\ c_{\mathsf H}\,h^{-s}\alpha^2
\]
to $E^{\rm ch}_s-E^{\rm int}_s$, all of whose terms are nonnegative. The pair $\{j_+,j_-\}$ is obtained from at most $C$ anchors, namely from sites whose projections are within $Qh$ of $\mathsf m$. Summation over the anchors gives \eqref{eq:p3-fit2}.

\emph{Step 3: the frozen metric.} Let $i$ be a site with $y_i\in\mathsf P$, $p\in\partial f_n(y_i)$, and $E$ the symmetric positive square root of $I+pp^\top$, so that $|Ew|^2=|w|^2+(p\cdot w)^2$. Let $\mathsf H=4\mathsf r$ and $\alpha=\alpha_i(\mathsf H)$. For two sites $k,k'$ with projections in $B(y_i,2\mathsf rh)$ and $w=y_k-y_{k'}$,
\begin{equation}\label{eq:p3-fit3}
 \big|d_{\partial K_n}(x_k,x_{k'})-|Ew|\big|\le\alpha|w| .
\end{equation}
Indeed, the convex function $\varphi(t)=f_n(y_{k'}+tw)$ on $[0,1]$ has at almost every $t$ the derivative $q\cdot w$ for every $q\in\partial f_n(y_{k'}+tw)$, and $|q-p|\le\alpha$. So $|\varphi'-p\cdot w|\le\alpha|w|$ almost everywhere. The intrinsic distance is at most the length $\int_0^1(|w|^2+\varphi'^2)^{1/2}\dd t\le|Ew|+\alpha|w|$ of the lift of the segment, and at least the chord $(|w|^2+(\varphi(1)-\varphi(0))^2)^{1/2}\ge|Ew|-\alpha|w|$.

\emph{Step 4: the fit.} Let $\varsigma_i<1$ and $\alpha=\alpha_i(4\mathsf r)\le1$. By \eqref{eq:p3-fit1} the sites $k\in\mathcal T$ have intrinsic distance at most $(\mathsf r+2)b$ from $x_i$, so their projections lie in $B(y_i,2\mathsf rh)$. Put $a_k=E(y_k-y_i)/h$ and $z_k=v^{-1/3}\mathsf z(k)\in L_3$. By \eqref{eq:p3-fit1} and \eqref{eq:p3-fit3}, with $b=hv^{-1/3}$,
\[
 \big||a_k-a_{k'}|-|z_k-z_{k'}|\big|\le C(\varsigma_i+\alpha)=:\mathsf b\qquad(k,k'\in\mathcal T),
\]
and $a_i=z_i=0$. All these vectors have norm at most $C$, so $|a_k\cdot a_{k'}-z_k\cdot z_{k'}|\le C\mathsf b$ by polarisation. Let $k_1,k_2,k_3\in\mathcal T$ be the sites whose labels are $v^{-1/3}$ times the three spokes $(1,1,0)/\sqrt2$, $(1,0,1)/\sqrt2$, $(0,1,1)/\sqrt2$, and let $\mathsf Z$, $\mathsf D$ be the matrices with the columns $z_{k_m}$ and $a_{k_m}$. As in the proof of \cref{lem:p3-table}, $\mathsf D^\top\mathsf D=\mathsf Z^\top\mathsf Z+O(\mathsf b)$; if $\mathsf b$ is at most a constant $\mathsf b_0>0$, the matrix $\mathsf D\mathsf Z^{-1}$ is within $C\mathsf b$ of an orthogonal matrix $U'$, and $\mathsf D^\top a_k=\mathsf Z^\top z_k+O(\mathsf b)$ gives $|a_k-U'z_k|\le C\mathsf b$ for all $k\in\mathcal T$. If $\det U'<0$, replace $U'$ by $-U'$ and the labels $z_k$ by $-z_k$; the lattice $L_3$ is symmetric. Then $L_i=U'^\top E$ satisfies $L_i^\top L_i=I+pp^\top$ and $\det L_i>0$, and
\[
 \big|L_i(y_k-y_i)/h-z_k\big|\le C\mathsf b\qquad(k\in\mathcal T).
\]
The map $\phi(k)=z_k$ on $\mathcal T$ is injective. If $j$ is a site with $|L_i(y_j-y_i)|\le\mathsf Lh$, then $|y_j-y_i|\le\mathsf Lh$, the intrinsic distance of $x_j$ from $x_i$ is at most $2\mathsf Lh\le\mathsf rb$ by \eqref{eq:p3-fit3}, so $j\in\mathcal S$; its label has norm at most $\mathsf r+1$ by the estimate of \cref{prop:p3-recognition}(b), so $j\in\mathcal T$. If $z\in L_3$ has norm at most $\mathsf L$, then $v^{1/3}z\in L$ has norm at most $\mathsf r+1$ and is the label $\mathsf z(k)$ of a site $k\in\mathcal T$. So this is a fit with the padding $\mathsf L$, and $e_i(\mathsf L)\le C\mathsf b$. If $\varsigma_i=1$, or $\alpha>1$, or $\mathsf b>\mathsf b_0$, we use $e_i(\mathsf L)\le1$. In all cases $e_i(\mathsf L)^2\le C(\varsigma_i^2+\alpha_i(4\mathsf r)^2)$, and with $\alpha_i(\mathsf L)\le\alpha_i(4\mathsf r)$, Step~1 and \eqref{eq:p3-fit2} we obtain \eqref{eq:p3-geofit}.
\end{proof}
The source obtains the fits in one family of charts and transfers them to all others by a change of projection \cite[Sect.~6]{OKU}. This step is not needed here, because Steps~1 to~4 apply to every chart.

\subsection{The mesh of a fitted chart}\label{sec:p3-shellmesh}
The proof uses a sequence of configurations only through its fits in one chart. We isolate this situation, because it occurs three times: for the body $K$, for its tangent cones and for their tangent cones.
\begin{definition}[Fitted chart sequences]\label{def:p3-fitted}
A \emph{fitted chart sequence} on an open ball $\mathsf B\subset\R^3$, with the constants $M$, $c_{\mathsf X}$, $C_{\mathsf X}$, consists of convex functions $f_n$, $f$ on a convex neighbourhood of $\overline{\mathsf B}$ with Lipschitz constants at most $M$, of numbers $h=h_n\to0$, and of finite sets of points $y_i\in\mathsf B$, the \emph{projections} of the \emph{sites} $x_i=\Phi_n(y_i)$, $\Phi_n(y)=(y,f_n(y))$, such that $f_n\to f$ uniformly and
\begin{enumerate}[label=\textup{(S\arabic*)},nosep]
\item $|x_i-x_j|\ge c_{\mathsf X}h$ for any two distinct sites;
\item for every compact set $\mathsf P\subset\mathsf B$ and all large $n$, every point of $\Phi_n(\mathsf P)$ has a site at distance at most $C_{\mathsf X}h$;
\item for every compact set $\mathsf P\subset\mathsf B$ and every $\mathsf L\ge1$ the sums \eqref{eq:p3-geofit}, extended over the sites with $y_i\in\mathsf P$, tend to zero.
\end{enumerate}
Here the fits, their errors $e_i(\mathsf L)$ and the slope oscillations $\alpha_i(\mathsf L)$ are those defined at the beginning of this section, the sites of the chart being the sites $x_i$.
\end{definition}
Both $e_i(\mathsf L)$ and $\alpha_i(\mathsf L)$ are nondecreasing in $\mathsf L$: a fit with the padding $\mathsf L'\ge\mathsf L$ is a fit with the padding $\mathsf L$. Under the hypotheses of \cref{thm:p3-closure} every graph chart of the covering family, with the sites of the chart, is a fitted chart sequence on its ball: \textup{(S1)} and \textup{(S3)} are assumed, and \textup{(S2)} holds because the points of $\partial K_n$ outside $\mathsf B\times\mathsf I$ have a distance from $\Phi_n(\mathsf P)$ which is bounded below, so that for large $n$ the site of $X_n$ nearest to a point of $\Phi_n(\mathsf P)$ is a site of the chart. For the same reason the sites of $X_n$ within a distance $Ch$ of a site of the chart with projection in $\mathsf P$ are sites of the chart.

Throughout this and the next subsection a fitted chart sequence on $\mathsf B$ is fixed, $\lambda_n=\Delta f_n$, $\lambda=\Delta f$, and all statements are for large $n$. Constants $C$ depend only on $M$, $c_{\mathsf X}$ and $C_{\mathsf X}$. We use the lattice $L_3$ with its least distance $b_3=2^{1/6}$; recall that $L_3=b_3L$ for the lattice $L$ of \cref{sec:p3-measured}, whose least distance is one, and that the squared distances in $L_3$ lie in $2^{1/3}\Z$. Let $\mathcal K_3=b_3\mathcal K_L$ be the complex of the Delaunay cells of $L_3$, regular tetrahedra and octahedra of edge $b_3$ and diameter at most $\sqrt2\,b_3<1.6$, and $\mathcal K_3'=b_3\mathcal K_L'$ its subdivision, in which every octahedron is divided into eight simplices from its centre. A piecewise affine map on $\mathcal K_3'$ that moves the vertices and the centres by at most $\varsigma$ changes the gradient on every simplex by at most $C_\triangle\varsigma$; in this section $C_\triangle$ denotes this absolute constant, which differs from the constant of \cref{sec:p3-measured} by the scaling and by the inclusion of the centres.

\paragraph{Contacts, cells and good sites} Let
\[
 \Lambda_M=\sqrt{1+M^2},\qquad\varrho_{\rm d}=2\Lambda_M^2+4\Lambda_M+2,\qquad\mathsf L_0=2\Lambda_M^2+9\Lambda_M+6,\qquad\vartheta_{\rm c}=\tfrac12(1+\sqrt2)\,b_3 ,
\]
and let $\eps_{\rm g}\in(0,1)$ be a small number depending only on $M$; it is subject to the conditions $(2+2\mathsf L_0)\eps_{\rm g}\le\frac15$ and $C_\triangle\eps_{\rm g}\le\frac14$, and to two further conditions of this kind, which are stated after \cref{lem:p3-shellframe}: $C_{\rm p}\eps_{\rm g}\le\frac14$, and a bound which keeps the strains of the simplices below the threshold of the expansions in the proof of \cref{lem:p3-shellflux}. All these conditions involve only constants depending on $M$, and none is used before it is imposed. Two distinct sites $i,j$ are \emph{in contact} if $|x_i-x_j|<\vartheta_{\rm c}h$. Since $1.2<\vartheta_{\rm c}<1.4$, the projections of two sites in contact are at distance less than $1.4\,h$. A \emph{tetrahedral cell} is a set of four sites that are mutually in contact. An \emph{octahedral cell} is a set of six sites that can be divided into three pairs such that two sites of the set are in contact exactly if they do not form one of the pairs. The \emph{simplices} of a tetrahedral cell consist of the one simplex with the vertices $y_k$, $k$ in the cell; those of an octahedral cell $\sigma$ are the eight simplices spanned by the point $\mathsf c_\sigma=\frac16\sum_{k\in\sigma}y_k$ and the projections of three sites of $\sigma$ that are mutually in contact.

Write $e_i=e_i(\mathsf L_0)$ and $\alpha_i=\alpha_i(\mathsf L_0)$. A site $i$ is \emph{good} if $e_i\le\eps_{\rm g}$ and $\alpha_i\le\eps_{\rm g}$, and \emph{bad} otherwise. For every good site we fix a fit $(p_i,L_i,\mathcal S_i,\phi_i)$ with the padding $\mathsf L_0$ and the error $e_i$. As $L_i^\top L_i=I+p_ip_i^\top$,
\begin{equation}\label{eq:p3-Lnorm}
 |a|\le|L_ia|=|X(p_i)a|\le\Lambda_M|a|\qquad(a\in\R^3).
\end{equation}
Finally we fix a compact set $\mathsf P\subset\mathsf B$, a number $\varrho_+>0$ such that $\mathsf P'=\{y:\dist(y,\mathsf P)\le\varrho_+\}$ lies in $\mathsf B$, and call a cell \emph{admitted} if all its sites are good and have their projections in $\mathsf P'$. Let $\mathfrak M=\mathfrak M_n$ be the set of the simplices of the admitted cells and $\mathsf G_{\mathfrak M}$ their union. A triangular face of a simplex of $\mathfrak M$ is \emph{interior} if it is a face of two simplices of $\mathfrak M$, and \emph{exposed} otherwise. By \textup{(S3)} for $\mathsf P'$ and $\mathsf L_0$, the number $\mathsf b_n$ of the bad sites with projections in $\mathsf P'$ satisfies
\begin{equation}\label{eq:p3-shellbad}
 h^2\,\mathsf b_n\le\eps_{\rm g}^{-2}\,h^2\!\!\sum_{y_i\in\mathsf P'}\!\big(e_i^2+\alpha_i^2\big)\longrightarrow0 .
\end{equation}
By \textup{(S1)} the projections of two sites are at distance at least $c_{\mathsf X}h/\Lambda_M$; so a ball of radius $\mathsf rh$ in $\mathsf B$ contains the projections of at most $(1+2\mathsf r\Lambda_M/c_{\mathsf X})^3$ sites.
\begin{lemma}[The mesh of a fitted chart \stR]\label{lem:p3-shellmesh}
For large $n$ the following holds; in \textup{(a)--(d)} the sites $i$, $i'$ are good with projections in $\mathsf P'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Patches.)} Every site $k$ with $|y_k-y_i|\le\mathsf L_0h/\Lambda_M$ belongs to $\mathcal S_i$, and $|y_k-y_i|\le(|\phi_i(k)|+e_i)h$ for $k\in\mathcal S_i$. For $k,k'\in\mathcal S_i$ with $|\phi_i(k)|,|\phi_i(k')|\le\mathsf L_0-1$,
\begin{equation}\label{eq:p3-chordfit}
 \Big|\frac{|x_k-x_{k'}|}h-|\phi_i(k)-\phi_i(k')|\Big|\le2e_i+2\mathsf L_0\alpha_i\le\frac15 ,
\end{equation}
and $\{k,k'\}$ is a contact exactly if $|\phi_i(k)-\phi_i(k')|=b_3$.
\item \textup{(Cells.)} A set $\sigma$ of sites of $\mathcal S_i$ with labels $\phi_i$ of norm at most $\mathsf L_0-1$ is a tetrahedral, respectively octahedral, cell exactly if $\phi_i(\sigma)$ is the vertex set of a tetrahedron, respectively of an octahedron, of $\mathcal K_3$.
\item \textup{(The patch map.)} Let $\mathcal K^i$ be the set of the simplices of $\mathcal K_3'$ whose cells have all vertices of norm at most $\mathsf L_0-1$; their union contains $B(0,\mathsf L_0-3)$. Let $\Phi_i$ be the map on this union which is affine on each simplex of $\mathcal K^i$, maps a vertex $\phi_i(k)$ to $y_k$ and the centre of an octahedron to the mean of the images of its six vertices. With $\mathbb A_i(a)=y_i+hL_i^{-1}a$,
\[
 \Phi_i=\mathbb A_i\circ(\mathrm{id}+\psi_i),\qquad\psi_i(0)=0,\qquad|D\psi_i|\le C_\triangle e_i\le\tfrac14\quad\text{on every simplex},
\]
and $\det D\Phi_i>0$.
On $B(0,\mathsf L_0-3)$ the map $\Phi_i$ is injective,
\begin{equation}\label{eq:p3-patchlip}
 \frac{3h}{4\Lambda_M}\,|a-a'|\le|\Phi_i(a)-\Phi_i(a')|\le\frac{5h}4\,|a-a'| ,
\end{equation}
and $\Phi_i(B(0,\mathsf L_0-3))\supset\overline B(y_i,4h)$.
\item \textup{(Transitions.)} If $i'\in\mathcal S_i$ and $|\phi_i(i')|\le\varrho_{\rm d}$, there is $A\in G_3$ such that $\phi_i(k)=\phi_i(i')+A\,\phi_{i'}(k)$ for all $k\in\mathcal S_{i'}$ with $|\phi_{i'}(k)|\le2b_3$; these sites belong to $\mathcal S_i$; and $|L_i-AL_{i'}|\le C(e_i+e_{i'})$. Consequently $\Phi_i(a)=\Phi_{i'}\big(A^{-1}(a-\phi_i(i'))\big)$ for $a$ in the cells of $\mathcal K_3$ with the vertex $\phi_i(i')$.
\item \textup{(The mesh.)} If $j$ is a site of an admitted cell $\sigma$, then $\phi_j(\sigma)$ is the vertex set of a cell of $\mathcal K_3$ with the vertex $0$, and the simplices of $\sigma$ are the images under $\Phi_j$ of the simplices of this cell. Every simplex of $\mathfrak M$ has diameter less than $2h$, and every site of its cell is within $4h$ of each of its points. If $i$ is a good site with $y_i\in\mathsf P'$, every simplex of $\mathfrak M$ that meets $\overline B(y_i,4h)$ is the image under $\Phi_i$ of a simplex of $\mathcal K^i$ contained in $B(0,\mathsf L_0-3)$. Two distinct simplices of $\mathfrak M$ have disjoint interiors, and if they meet, their intersection is a common face.
\item \textup{(Holes.)} Let $C_{\rm h}=4\Lambda_M+C_{\mathsf X}+12$. Every point of $\mathsf P\setminus\mathsf G_{\mathfrak M}$ and every exposed face that meets $\mathsf P$ lies in the ball $B(y_k,C_{\rm h}h)$ of a bad site $k$ with $y_k\in\mathsf P'$. Consequently $|\mathsf P\setminus\mathsf G_{\mathfrak M}|\le Ch^3\,\mathsf b_n=o(h)$, and the exposed faces that meet $\mathsf P$ have total area at most $Ch^2\,\mathsf b_n=o(1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{\textup{(a)}} The first assertion is part of the definition of a fit, by \eqref{eq:p3-Lnorm}; the second follows from $|L_i(y_k-y_i)/h-\phi_i(k)|\le e_i$ and \eqref{eq:p3-Lnorm}. Let $k,k'$ be as in the third. Then $y_k,y_{k'}\in\overline B(y_i,\mathsf L_0h)$. Let $w=y_k-y_{k'}$ and $\gamma(t)=y_{k'}+tw$. By \cref{lem:p3-convexbv}(d), for almost every $t$ the derivative of $f_n\circ\gamma$ is $q\cdot w$ for every $q\in\partial f_n(\gamma(t))$, and $|q-p_i|\le\alpha_i$ by the definition of the slope oscillation. Hence $|f_n(y_k)-f_n(y_{k'})-p_i\cdot w|\le\alpha_i|w|$, and
\begin{equation}\label{eq:p3-chordL}
 \big||x_k-x_{k'}|-|L_iw|\big|\le\alpha_i|w|\le2\mathsf L_0\alpha_i\,h ,
\end{equation}
because $|x_k-x_{k'}|$ and $|L_iw|=|X(p_i)w|$ are the norms of the vectors $(w,f_n(y_k)-f_n(y_{k'}))$ and $(w,p_i\cdot w)$. With $|L_iw/h-(\phi_i(k)-\phi_i(k'))|\le2e_i$ this gives \eqref{eq:p3-chordfit}. The distances of distinct points of $L_3$ are $b_3$ or at least $\sqrt2\,b_3$, the number $\vartheta_{\rm c}$ is the mean of these two numbers, and $\frac12(\sqrt2-1)b_3>\frac15$. So $|x_k-x_{k'}|<\vartheta_{\rm c}h$ exactly if the labels are at distance $b_3$.

\emph{\textup{(b)}} By (a) the contacts in $\sigma$ correspond to the pairs of labels at distance $b_3$. Four points of $L_3$ at mutual distance $b_3$ are the vertices of a tetrahedron of $\mathcal K_3$ (\cref{lem:p3-barlow-cells}). In an octahedral cell let $k,k'$ be one of the three pairs; their labels are not at distance $b_3$ and have four common neighbours at distance $b_3$. Two points of $L_3$ at distance $\sqrt3\,b_3$ have two common neighbours and two points at distance $2b_3$ have one, as in the proof of \cref{lem:p3-mesh}(b); so the distance is $\sqrt2\,b_3$, and the four common neighbours are the other vertices of the octahedron with this diagonal. The converse is clear.

\emph{\textup{(c)}} A point of $B(0,\mathsf L_0-3)$ lies in a cell of $\mathcal K_3$, whose vertices have norm less than $\mathsf L_0-3+1.6$; so the union contains this ball. The vertices of the cells of $\mathcal K^i$ are labels of sites of $\mathcal S_i$, by the definition of a fit; so $\Phi_i$ is defined. The map $\psi_i=\mathbb A_i^{-1}\circ\Phi_i-\mathrm{id}$ is affine on the simplices of $\mathcal K^i$; at a vertex $\phi_i(k)$ its value is $L_i(y_k-y_i)/h-\phi_i(k)$, of norm at most $e_i$, and its value at the centre of an octahedron is the mean of its values at the six vertices. Hence $|D\psi_i|\le C_\triangle e_i\le\frac14$, and $\psi_i(0)=0$ because $\phi_i(i)=0$. The differential $D\Phi_i=hL_i^{-1}(I+D\psi_i)$ has a positive determinant. On the convex set $B(0,\mathsf L_0-3)$ the continuous map $\psi_i$ has the Lipschitz constant $\frac14$; with \eqref{eq:p3-Lnorm} this gives \eqref{eq:p3-patchlip} and the injectivity. If $|\mathsf p|<\frac34(\mathsf L_0-3)$, the map $a\mapsto\mathsf p-\psi_i(a)$ is a contraction of a closed ball $\overline B(0,\varrho)$, $\varrho<\mathsf L_0-3$, into itself, and its fixed point is a preimage of $\mathsf p$ under $\mathrm{id}+\psi_i$. So $\Phi_i(B(0,\mathsf L_0-3))$ contains $\mathbb A_i(B(0,\frac34(\mathsf L_0-3)))$, which contains the ball of radius $\frac34(\mathsf L_0-3)h/\Lambda_M>4h$ about $y_i$.

\emph{\textup{(d)}} Let $\mathcal T$ be the set of the $k\in\mathcal S_{i'}$ with $\phi_{i'}(k)/b_3\in L\cap\overline B(0,3)$; the map $\phi_{i'}/b_3$ is a bijection of $\mathcal T$ onto $L\cap\overline B(0,3)$, by the definition of a fit, as $3b_3\le\mathsf L_0$. For $k\in\mathcal T$, by (a) for $i'$ and \eqref{eq:p3-Lnorm},
\[
 |L_i(y_k-y_i)|\le\Lambda_M|y_k-y_{i'}|+|L_i(y_{i'}-y_i)|\le\big(\Lambda_M(3b_3+1)+\varrho_{\rm d}+1\big)h\le(\mathsf L_0-2)h .
\]
So $k\in\mathcal S_i$ and $|\phi_i(k)|\le\mathsf L_0-1$. By (a) for both sites, two sites $k,k'\in\mathcal T$ are in contact exactly if $|\phi_{i'}(k)-\phi_{i'}(k')|=b_3$, and exactly if $|\phi_i(k)-\phi_i(k')|=b_3$. \Cref{lem:p3-relabel} with $R=2$, applied to the labels $\phi_{i'}/b_3$ and $\phi_i/b_3$ on $\mathcal T$, gives $A\in\mathsf G$ with $\phi_i(k)=\phi_i(i')+A\phi_{i'}(k)$ for $|\phi_{i'}(k)|\le2b_3$. For the twelve sites $k$ with $\phi_{i'}(k)=z$, $|z|=b_3$, let $w=(y_k-y_{i'})/h$. Then $|L_{i'}w-z|\le e_{i'}$ and $|L_iw-Az|\le2e_i$, hence $|(L_iL_{i'}^{-1}-A)z|\le\Lambda_Me_{i'}+2e_i$. As $\sum z\otimes z=4b_3^2I$ over these twelve vectors,
\[
 |L_iL_{i'}^{-1}-A|\le\frac{12\,b_3}{4b_3^2}\big(\Lambda_Me_{i'}+2e_i\big)\le3\big(\Lambda_Me_{i'}+2e_i\big)<1 ,
\]
the last by the first condition on $\eps_{\rm g}$. So $A^{-1}L_iL_{i'}^{-1}=I+N$ with a matrix $N$ of norm less than one; its determinant is positive, and so is that of $L_iL_{i'}^{-1}$; hence $\det A=1$ and $A\in G_3$. The bound for $L_i-AL_{i'}$ follows with \eqref{eq:p3-Lnorm}. A cell of $\mathcal K_3$ with the vertex $\phi_i(i')$ is the image under $a\mapsto\phi_i(i')+Aa$ of a cell with the vertex $0$, whose vertices have norm at most $\sqrt2\,b_3\le2b_3$; its vertices have norm at most $\varrho_{\rm d}+2\le\mathsf L_0-1$. On it the two maps of the last assertion are affine on the simplices of $\mathcal K_3'$, and they agree at the vertices and at the centre.

\emph{\textup{(e)}} Let $\sigma$ be an admitted cell and $j\in\sigma$. Every site of $\sigma$ is joined to $j$ by at most two contacts, so its projection is within $2.8\,h$ of $y_j$; by (a) it belongs to $\mathcal S_j$, and its label has norm at most $2.8\Lambda_M+1\le\mathsf L_0-1$. By (b), $\phi_j(\sigma)$ is the vertex set of a cell of $\mathcal K_3$, and it contains $\phi_j(j)=0$. The map $\Phi_j$ takes the vertices of this cell to the projections of the sites of $\sigma$, the centre of an octahedron to $\mathsf c_\sigma$, and the triples of vertices at mutual distance $b_3$ to the triples of sites mutually in contact, by (a). So it maps the simplices of the cell onto the simplices of $\sigma$. By \eqref{eq:p3-patchlip} their diameters are at most $\frac54\sqrt2\,b_3h<2h$. A site of $\sigma$ is a vertex of a simplex of $\sigma$ which has a point in common with any given simplex of $\sigma$; so it is within $4h$ of each point of the latter.

Let $i$ be a good site with $y_i\in\mathsf P'$, and let $\tau\in\mathfrak M$, with the cell $\sigma$, meet $\overline B(y_i,4h)$. The sites of $\sigma$ have projections within $8h$ of $y_i$. As $8\le\mathsf L_0/\Lambda_M$, they belong to $\mathcal S_i$ by (a), with labels of norm at most $8\Lambda_M+1\le\mathsf L_0-1$. By (b), $\phi_i(\sigma)$ is the vertex set of a cell of $\mathcal K_3$, and as before $\tau$ is the image under $\Phi_i$ of a simplex of this cell; it belongs to $\mathcal K^i$ and lies in $\overline B(0,8\Lambda_M+1)\subset B(0,\mathsf L_0-3)$.

If two simplices of $\mathfrak M$ meet, let $i$ be a site of the cell of the first. Both simplices meet $\overline B(y_i,4h)$, so they are the images under $\Phi_i$ of two simplices of the complex $\mathcal K_3'$ in $B(0,\mathsf L_0-3)$, where $\Phi_i$ is injective. Their intersection is the image of the intersection of these two simplices, which is a common face.

\emph{\textup{(f)}} Let $y\in\mathsf B$ with $\dist(y,\mathsf P)\le\varrho_+/2$, and suppose that all sites $k$ with $|y_k-y|\le(C_{\rm h}-3)h$ are good; their projections lie in $\mathsf P'$. We show $y\in\mathsf G_{\mathfrak M}$. By \textup{(S2)} there is a site $k_1$ with $|x_{k_1}-\Phi_n(y)|\le C_{\mathsf X}h$, so $|y_{k_1}-y|\le C_{\mathsf X}h$. Let $y(t)=y_{k_1}+t(y-y_{k_1})$, and let $\mathsf T$ be the set of the $t\in[0,1]$ such that $y(t)\in\Phi_k(\overline B(0,2))$ for a site $k$ with $|y_k-y(t)|\le3h$. All such $k$ are good. The set $\mathsf T$ contains $0$ and is closed. Let $t\in\mathsf T$, with the site $k$, and let $y'$ be a point of the segment with $|y'-y(t)|\le h/2$. By \eqref{eq:p3-patchlip}, $|y(t)-y_k|\le2.5\,h$, so $|y'-y_k|\le3h$. By (c), $y'=\Phi_k(a)$ with $a\in B(0,\mathsf L_0-3)$, and $|a|\le4\Lambda_M$ by \eqref{eq:p3-patchlip}. The point $a$ lies in a cell of $\mathcal K_3$; let $z$ be one of its vertices. The vertices of this cell have norm less than $4\Lambda_M+1.6\le\mathsf L_0-1$, so they are the labels $\phi_k$ of a set $\sigma$ of sites of $\mathcal S_k$, and $z=\phi_k(k')$ with $k'\in\sigma$. The projections of these sites are within $(4\Lambda_M+2.6)h$ of $y_k$ by (a), hence within $(C_{\rm h}-3)h$ of $y$; so they are good. By (b) the set $\sigma$ is a cell; it is admitted; and as in (e) its simplices are the images under $\Phi_k$ of the simplices of the cell of $a$. Hence $y'\in\mathsf G_{\mathfrak M}$. Moreover $|\phi_k(k')|\le4\Lambda_M+1.6\le\varrho_{\rm d}$, so by (d), $y'=\Phi_{k'}\big(A^{-1}(a-z)\big)\in\Phi_{k'}(\overline B(0,2))$, and $|y_{k'}-y'|\le2.5\,h$. So $\mathsf T$ is open in $[0,1]$, hence $\mathsf T=[0,1]$, and the argument with $t=1$ and $y'=y$ shows $y\in\mathsf G_{\mathfrak M}$.

Thus every point of $\{\dist(\cdot,\mathsf P)\le\varrho_+/2\}\setminus\mathsf G_{\mathfrak M}$ is within $(C_{\rm h}-3)h$ of the projection of a bad site, which lies in $\mathsf P'$. Let $\Sigma$ be an exposed face of $\tau\in\mathfrak M$ that meets $\mathsf P$, and $y$ a point of its relative interior. If a neighbourhood of $y$ were contained in $\mathsf G_{\mathfrak M}$, the points of this neighbourhood on the side of $\Sigma$ opposite to $\tau$ would lie in finitely many simplices of $\mathfrak M$ different from $\tau$; one of them, $\tau'$, would contain $y$, and by (e) the set $\tau\cap\tau'$ would be a common face which contains the relatively interior point $y$ of $\Sigma$, hence $\Sigma$ itself. Then $\Sigma$ would not be exposed. So there are points outside $\mathsf G_{\mathfrak M}$ arbitrarily near $y$; they are within $2h$ of $\mathsf P$, and the first assertion follows because $\Sigma$ has diameter less than $2h$. The balls $B(y_k,C_{\rm h}h)$ of the bad sites have volume at most $Ch^3$ each, and each of them meets a bounded number of simplices of $\mathfrak M$, by \textup{(S1)}: a simplex is determined by its cell and a bounded choice, a cell consists of sites whose projections are within $2.8\,h$ of each other, and every simplex is within $4h$ of the sites of its cell. The faces have area at most $2h^2$. With \eqref{eq:p3-shellbad} this gives the two bounds.
\end{proof}

\subsection{The tensor of a configuration}\label{sec:p3-shelltensor}
We keep the fitted chart sequence, the sets $\mathsf P\subset\mathsf P'$ and the mesh $\mathfrak M$ of the last subsection.

\paragraph{Slopes and frames of the simplices} Let $\hat f_n$ be the function on $\mathsf G_{\mathfrak M}$ which is affine on every simplex of $\mathfrak M$, equal to $f_n(y_k)$ at the projection of a site $k$, and equal to the mean of the six values $f_n(y_k)$, $k\in\sigma$, at the point $\mathsf c_\sigma$ of an octahedral cell. It is continuous by \cref{lem:p3-shellmesh}(e). For a simplex $\mathsf C\in\mathfrak M$ let $p_{\mathsf C}=\nabla\hat f_n$ on $\mathsf C$. Let $i$ be a site of the cell $\sigma$ of $\mathsf C$. By \cref{lem:p3-shellmesh}(e), $\mathsf C$ is the image under $\Phi_i$ of a simplex of the cell $\phi_i(\sigma)$; let
\[
 F_{\mathsf C}=F^i_{\mathsf C}=h\,(D\Phi_i)^{-1}\quad\text{on }\mathsf C ,
\]
the differential of the affine map $h\Phi_i^{-1}$, which takes the vertices of $\mathsf C$ to the scaled labels. By \cref{lem:p3-shellmesh}(c), $F^i_{\mathsf C}=(I+D\psi_i)^{-1}L_i$, so $\det F^i_{\mathsf C}>0$ and $|F^i_{\mathsf C}-L_i|\le Ce_i$. For another site $i'$ of $\sigma$, $F^i_{\mathsf C}=AF^{i'}_{\mathsf C}$ with $A\in G_3$, by \cref{lem:p3-shellmesh}(d).

Let $J$ be a gauge on a convex open set $\mathcal U$ which contains $p_{\mathsf C}$, and $E_{\mathsf C}=E(p_{\mathsf C})$. The matrix $F_{\mathsf C}E_{\mathsf C}^{-1}$ has a positive determinant; let
\begin{equation}\label{eq:p3-shellpolar}
 F_{\mathsf C}E_{\mathsf C}^{-1}=R_{\mathsf C}\big(I+S_{\mathsf C}\big),\qquad R_{\mathsf C}\in\SO(3),\quad S_{\mathsf C}\ \text{symmetric},\quad I+S_{\mathsf C}\ \text{positive definite},
\end{equation}
be its polar decomposition, and
\[
 \mathsf W_{\mathsf C}=J(p_{\mathsf C})R_{\mathsf C}^\top,\qquad\widehat{\mathcal P}_{\mathsf C}(z)=\mathsf Q_0\big(\mathsf W_{\mathsf C}^\top z\big)\quad(z\in\R^4).
\]
$\mathsf W_{\mathsf C}$ is a frame of $\nu(p_{\mathsf C})^\perp$, the \emph{frame of the simplex}, and $\widehat{\mathcal P}_{\mathsf C}$ is its quartic. The frame does not depend on the gauge: for $J'=JO$ we have $E'=O^\top E$ by \cref{lem:p3-gauge}(c), so $F_{\mathsf C}E_{\mathsf C}'^{-1}=R_{\mathsf C}O\,(I+O^\top S_{\mathsf C}O)$ with $O=O(p_{\mathsf C})$; thus $R'_{\mathsf C}=R_{\mathsf C}O$, $S'_{\mathsf C}=O^\top S_{\mathsf C}O$ and $J'R_{\mathsf C}'^\top=JR_{\mathsf C}^\top$. If the site $i$ is replaced by $i'$, then $R_{\mathsf C}$ is replaced by $A^{-1}R_{\mathsf C}$ and the frame by $\mathsf W_{\mathsf C}A$, and $S_{\mathsf C}$ is unchanged. So the quartic $\widehat{\mathcal P}_{\mathsf C}$ and the norm $|S_{\mathsf C}|$ depend neither on the gauge nor on the site, and by \eqref{eq:p3-pullback}
\begin{equation}\label{eq:p3-shellT}
 J(p_{\mathsf C})^*\widehat{\mathcal P}_{\mathsf C}=P(R_{\mathsf C}) .
\end{equation}
\begin{lemma}[Slopes and frames \stR]\label{lem:p3-shellframe}
Let $\mathsf C\in\mathfrak M$, and let $i$ be a site of its cell. Then, with $C_{\rm p}=4\Lambda_MC_\triangle$,
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|p_{\mathsf C}-p_i|\le C_{\rm p}\alpha_i$, and $|\nabla f_n(y)-p_i|\le\alpha_i$ for almost every $y\in\mathsf C$;
\item $|S_{\mathsf C}|\le C(e_i+\alpha_i)$;
\item $|\mathsf W_{\mathsf C}-\mathsf W^0_i|\le C(e_i+\alpha_i)$ for the frame $\mathsf W_{\mathsf C}$ defined with the site $i$, where $\mathsf W^0_i=X(p_i)L_i^{-1}$ is a frame of $\nu(p_i)^\perp$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\ell(y)=f_n(y_i)+p_i\cdot(y-y_i)$. A site $k$ of the cell has $|y_k-y_i|\le2.8\,h$, and as in the proof of \cref{lem:p3-shellmesh}(a), $|f_n(y_k)-\ell(y_k)|\le\alpha_i|y_k-y_i|\le2.8\,\alpha_ih$; the same bound holds for the means at $\mathsf c_\sigma$. So $(\hat f_n-\ell)\circ\Phi_i$ is an affine function on a simplex of $\mathcal K_3'$ with values of modulus at most $2.8\,\alpha_ih$ at the vertices, and its gradient is at most $2.8\,C_\triangle\alpha_ih$. By \eqref{eq:p3-patchlip} the inverse of $D\Phi_i$ has norm at most $4\Lambda_M/(3h)$; hence $|p_{\mathsf C}-p_i|\le C_{\rm p}\alpha_i$. The points of $\mathsf C$ are within $4h$ of $y_i$, and $\nabla f_n(y)\in\partial f_n(y)$; this gives the second assertion.

(b) Write $F=F_{\mathsf C}$, $E=E_{\mathsf C}$, $S=S_{\mathsf C}$. By \cref{lem:p3-gauge}(a) and (a), $E^\top E=I+p_{\mathsf C}p_{\mathsf C}^\top$ differs from $I+p_ip_i^\top=L_i^\top L_i$ by at most $C\alpha_i$, and $F^\top F$ differs from $L_i^\top L_i$ by at most $Ce_i$. As $|E^{-1}a|\le|a|$,
\[
 \big|(I+S)^2-I\big|=\big|E^{-\top}\big(F^\top F-E^\top E\big)E^{-1}\big|\le C(e_i+\alpha_i),
\]
and $|S|\le|(I+S)^2-I|$ for a symmetric matrix $S$ with $I+S$ positive definite.

(c) The columns of $\mathsf W^0_i$ lie in the range of $X(p_i)$, they are orthonormal because $L_i^{-\top}X(p_i)^\top X(p_i)L_i^{-1}=I$, and $\det(\mathsf W^0_i,\nu(p_i))=\det(X(p_i),\nu(p_i))/\det L_i>0$. By \eqref{eq:p3-shellpolar}, with $R=R_{\mathsf C}$ and $J=J(p_{\mathsf C})$,
\[
 F=R(I+S)J^\top X(p_{\mathsf C})=\big(I+RSR^\top\big)\,\mathsf W_{\mathsf C}^\top X(p_{\mathsf C}),\qquad\text{so}\qquad\mathsf W_{\mathsf C}^\top X(p_{\mathsf C})=L_i+O(e_i+\alpha_i)
\]
by (b); and $(\mathsf W^0_i)^\top X(p_i)=L_i^{-\top}L_i^\top L_i=L_i$. With $|X(p_{\mathsf C})-X(p_i)|\le C_{\rm p}\alpha_i$ we get $|(\mathsf W_{\mathsf C}-\mathsf W^0_i)^\top X(p_i)a|\le C(e_i+\alpha_i)|a|\le C(e_i+\alpha_i)|X(p_i)a|$. On the normal, $(\mathsf W^0_i)^\top\nu(p_i)=0$ and $|\mathsf W_{\mathsf C}^\top\nu(p_i)|=|\mathsf W_{\mathsf C}^\top(\nu(p_i)-\nu(p_{\mathsf C}))|\le C_{\rm p}\alpha_i$.
\end{proof}
We require $C_{\rm p}\eps_{\rm g}\le\frac14$, and that $\eps_{\rm g}$ is so small that the bound $C(e_i+\alpha_i)\le2C\eps_{\rm g}$ of (b) is below the threshold of the expansions used in the proof of \cref{lem:p3-shellflux}.

\paragraph{The first moment} Let $\mathsf P_0\subset\mathsf B$ be compact and $\mathsf L\ge1$; let $n$ be so large that the balls of radius $6\mathsf Lh$ about the points of $\mathsf P_0$ lie in $\mathsf B$. Let $i$ be a site with $y_i\in\mathsf P_0$, good or not, and $p_i$ any element of $\partial f_n(y_i)$. By \cref{lem:p3-tilt}, applied to the function $y\mapsto f_n(y_i+y)-f_n(y_i)-p_i\cdot y$ on the ball of radius $5\mathsf Lh$, every subgradient $q$ of $f_n$ at a point of $\overline B(y_i,\mathsf Lh)$ satisfies $|q-p_i|\le C(\mathsf Lh)^{-2}\lambda_n(\overline B(y_i,5\mathsf Lh))$. So $\alpha_i(\mathsf L)$, which is at most twice the largest of these numbers, is at most $C(\mathsf Lh)^{-2}\lambda_n(\overline B(y_i,5\mathsf Lh))$, and since a ball of radius $5\mathsf Lh$ contains the projections of at most $C_{\mathsf L}$ sites, for every continuous function $\varphi\ge0$ with support in $\mathsf P_0$
\begin{equation}\label{eq:p3-first-moment}
 h^2\sum_i\alpha_i(\mathsf L)\,\varphi(y_i)\le C_{\mathsf L}\int\sup_{|z-y|\le5\mathsf Lh}\varphi(z)\,\dd\lambda_n(y),
\end{equation}
with a constant $C_{\mathsf L}$ depending only on $\mathsf L$, $M$ and $c_{\mathsf X}$. The measures $\lambda_n$ converge weakly to $\lambda$ on $\mathsf B$, because $f_n\to f$ uniformly and $\lambda_n(B(y,r))\le4\pi Mr^2$ (\cref{lem:p3-convexbv}(a)). Hence the right-hand side of \eqref{eq:p3-first-moment} converges to $C_{\mathsf L}\int\varphi\,\dd\lambda$. This is the only place where the measure $\lambda$ enters: the total oscillation of the slopes at the scale of the spacing is controlled by the Laplacian.

\paragraph{The flux identity} Let $L_R(W)=\frac{\dd}{\dd\varsigma}P(R\exp(\varsigma W))|_{\varsigma=0}$ for skew $W$, and $x\wedge x'=x\otimes x'-x'\otimes x$, as in the proof of \cref{prop:p3-measured}. The norm $|\Omega(q)|$ of a connection is the norm of the linear map $\dot q\mapsto\Omega(q)[\dot q]$.
\begin{lemma}[Flux identity for a fitted chart \stR]\label{lem:p3-shellflux}
Let $\mathcal W\subset\mathsf P$ be open, $\mathcal N=\partial f(\overline{\mathcal W})$, and let $J$ be a gauge on a convex open set $\mathcal U$ which contains the closed $\frac12$-neighbourhood $\mathcal N_{1/2}$ of $\mathcal N$. Let $\omega=\max_{q\in\mathcal N}|\Omega(q)|$. For large $n$ every simplex $\mathsf C\in\mathfrak M$ that meets $\mathcal W$ has $p_{\mathsf C}\in\mathcal N_{1/2}$. With $R_{\mathsf C}$, $S_{\mathsf C}$, $E_{\mathsf C}$ taken in the gauge $J$ let
\[
 T_n=P(R_{\mathsf C}),\qquad V_{n,ab}=L_{R_{\mathsf C}}\big((S_{\mathsf C}E_{\mathsf C}e_a)\wedge E_{\mathsf C}^{-\top}e_b\big)\quad(a,b=1,2,3)\qquad\text{on }\mathsf C\cap\mathcal W ,
\]
and $T_n=0$, $V_n=0$ on $\mathcal W\setminus\mathsf G_{\mathfrak M}$; these fields do not depend on the site used for $R_{\mathsf C}$, because $P(AR)=P(R)$ for $A\in G_3$. Then, in $\mathcal W$ and for every component of the tensor,
\begin{equation}\label{eq:p3-geoflux}
 \partial_aT_n=\sum_b\partial_bV_{n,ab}+\mu_{n,a},\qquad\int_{\mathcal W}|V_n|^2=o(h),\qquad\limsup_{n\to\infty}\int\varphi\,\dd|\mu_n|\le C_{\mathsf F}\,\omega\int\varphi\,\dd\lambda
\end{equation}
for every continuous function $\varphi\ge0$ with compact support in $\mathcal W$, where $\mu_n$ is a measure and the constant $C_{\mathsf F}$ depends only on $M$ and $c_{\mathsf X}$.
\end{lemma}
\noindent The constant $C_{\mathsf F}$ does not depend on the gauge; this is essential, because the lemma will be applied to gauges whose connection is small on $\mathcal N$.
\begin{proof}
In this proof $C_J$ denotes constants which depend on $M$, $c_{\mathsf X}$ and on the number $\mathsf c_J=\sup_{\mathcal N_{1/2}}(|\Omega|+|D\Omega|)$, which is finite because $\mathcal N_{1/2}$ is compact; $C$ denotes constants depending only on $M$ and $c_{\mathsf X}$.

\emph{Step 1: slopes.} By \cref{lem:p3-convexbv}(b) for the compact set $\overline{\mathcal W}$, the number
\[
 \eta_n=\sup\big\{\dist(q,\mathcal N):\ q\in\partial f_n(z),\ \dist(z,\overline{\mathcal W})\le4h\big\}
\]
tends to zero. Let $\mathsf C\in\mathfrak M$ meet $\mathcal W$, and let $i$ be a site of its cell. Then $y_i$ is within $4h$ of $\mathcal W$, so $\dist(p_i,\mathcal N)\le\eta_n$, and $|p_{\mathsf C}-p_i|\le C_{\rm p}\alpha_i\le\frac14$. If $\eta_n\le\frac14$, the ball $\overline B(p_i,C_{\rm p}\alpha_i)$ lies in $\mathcal N_{1/2}$, and for $q$ in this ball the segment from $q$ to the nearest point of $\mathcal N$ lies in $\mathcal N_{1/2}$; hence
\begin{equation}\label{eq:p3-Omegaball}
 |\Omega(q)|\le\omega+\mathsf c_J\big(\eta_n+C_{\rm p}\alpha_i\big)\qquad\text{for }|q-p_i|\le C_{\rm p}\alpha_i .
\end{equation}
By \eqref{eq:p3-gaugeid}, $|D_{\dot q}E|\le C_J|\dot q|$ on $\mathcal N_{1/2}$, whose points have norm at most $M+\frac12$.

\emph{Step 2: the flux is small.} The map $W\mapsto L_R(W)$ is linear with a norm bounded by an absolute constant, and $|E_{\mathsf C}|\le C$, $|E_{\mathsf C}^{-1}|\le\sqrt3$. So $|V_n|\le C|S_{\mathsf C}|\le C(e_i+\alpha_i)$ on $\mathsf C$, by \cref{lem:p3-shellframe}(b), for a site $i$ of the cell. A simplex of $\mathfrak M$ has volume at most $Ch^3$, and a site belongs to at most fourteen admitted cells, the admitted cells of a good site corresponding to the cells of $\mathcal K_3$ with the vertex $0$ (\cref{lem:p3-shellmesh}(e)), hence to the cells of at most $56$ simplices. Therefore
\[
 \int_{\mathcal W}|V_n|^2\le Ch^3\!\!\sum_{y_i\in\mathsf P'}\!(e_i+\alpha_i)^2=o(h)
\]
by \textup{(S3)}, the sum being over the good sites.

\emph{Step 3: the measure.} The fields $T_n$ and $V_n$ are constant on every simplex and vanish outside $\mathsf G_{\mathfrak M}$. By the divergence theorem on the simplices, the distribution $\mu_{n,a}=\partial_aT_n-\sum_b\partial_bV_{n,ab}$ in $\mathcal W$ is the measure
\[
 \mu_{n,a}=\sum_\Sigma\Big(\xi_a[T_n]-\sum_b\xi_b[V_{n,ab}]\Big)\HH^2\res(\Sigma\cap\mathcal W),
\]
the sum being over the faces $\Sigma$ of the simplices of $\mathfrak M$, where $\xi$ is a unit normal of $\Sigma$ and $[\,\cdot\,]$ is the value on the side to which $\xi$ points minus the value on the other side. On an exposed face the density is bounded by a constant $C$.

\emph{Step 4: interior faces.} Let $\Sigma$ be an interior face of $\mathsf C^-$ and $\mathsf C^+$ which meets $\mathcal W$, with $\xi$ pointing to $\mathsf C^+$. At least two of its vertices are projections of sites; let $i$ be one of these sites, a site of the cell of $\mathsf C^-$. By \cref{lem:p3-shellmesh}(e) both simplices are images under $\Phi_i$ of simplices of $\mathcal K^i$ with a common face, of which the label $0$ of $i$ is a vertex; so $i$ belongs to the cells of both simplices. We use the site $i$ for both; write $F^\pm$, $p^\pm$, $E^\pm$, $R^\pm$, $S^\pm$ for the quantities of $\mathsf C^\pm$. The map $h\Phi_i^{-1}$ and the function $\hat f_n$ are continuous across $\Sigma$ and affine on both sides. So
\[
 F^+-F^-=\mathsf a\otimes\xi,\qquad p^+-p^-=\kappa\,\xi
\]
for a vector $\mathsf a$ and a number $\kappa$, and $|p^+-p^-|\le2C_{\rm p}\alpha_i$ by \cref{lem:p3-shellframe}(a). The segment from $p^-$ to $p^+$ lies in the ball of \eqref{eq:p3-Omegaball}. Let $Q=Q(p^-,p^+)$ be the unfolding of \cref{lem:p3-gauge}(b), and
\[
 \mathsf n=(E^-)^{-\top}\xi,\qquad\widehat R=R^+Q,\qquad\widehat S=Q^\top S^+Q ;
\]
then $(2\Lambda_M)^{-1}\le|\mathsf n|\le1$, because $|p^-|\le M+\frac14$. Let $v\perp\mathsf n$. The vector $a=(E^-)^{-1}v$ is orthogonal to $\xi$, hence to $p^+-p^-$; so $Qv=QE^-a=E^+a$ by \eqref{eq:p3-unfold}, and $F^+a=F^-a$. Hence $F^+(E^+)^{-1}Qv=F^-(E^-)^{-1}v$ for all $v\perp\mathsf n$, that is, by \eqref{eq:p3-shellpolar},
\begin{equation}\label{eq:p3-faceid}
 \widehat R\big(I+\widehat S\big)-R^-\big(I+S^-\big)=\mathsf a'\otimes\mathsf n
\end{equation}
for a vector $\mathsf a'$. This is the relation of Step~2 of the proof of \cref{prop:p3-measured}, with $\widehat R$, $\widehat S$ in place of the quantities of the plus side. Let $\mathsf t=|S^+|+|S^-|=|\widehat S|+|S^-|$; by \cref{lem:p3-shellframe}(b), $\mathsf t\le C(e_i+\alpha_i)$. As there, the proper rotations $\widehat R$ and $R^-$ differ by at most $\mathsf t$ on the plane $\mathsf n^\perp$, so $|\widehat R-R^-|\le C\mathsf t$ and $|\mathsf a'|\le C\mathsf t$; and with $\widehat R=R^-\exp W$, $W$ skew, $|W|\le C\mathsf t$, and $\mathsf v=(R^-)^\top\mathsf a'$, the expansion of \eqref{eq:p3-faceid} gives
\[
 \widehat S-S^-=\operatorname{sym}(\mathsf v\otimes\mathsf n)+O(\mathsf t^2),\qquad W=\operatorname{skew}(\mathsf v\otimes\mathsf n)+O(\mathsf t^2),\qquad P(\widehat R)-P(R^-)=L_{R^-}(W)+O(\mathsf t^2),
\]
with absolute constants in the remainders, if $\mathsf t$ is below an absolute threshold; this is the last condition on $\eps_{\rm g}$.

We compare with the fields. By \cref{lem:p3-gauge}(b), \eqref{eq:p3-Omegaball} and Step~1,
\[
 |Q-I|\le\big(\omega+\mathsf c_J(\eta_n+C_{\rm p}\alpha_i)\big)\,|p^+-p^-|,\qquad|E^+-E^-|+\big|(E^+)^{-\top}-(E^-)^{-\top}\big|\le C_J|p^+-p^-| .
\]
On the minus side $\sum_b\xi_bV^-_{ab}=L_{R^-}\big((S^-E^-e_a)\wedge\mathsf n\big)$. On the plus side $\sum_b\xi_bV^+_{ab}=L_{R^+}\big((S^+E^+e_a)\wedge(E^+)^{-\top}\xi\big)$. Here we replace $R^+$ by $R^-$, $S^+$ by $\widehat S$, $E^+$ by $E^-$ and $(E^+)^{-\top}\xi$ by $\mathsf n$. Since $|R^+-R^-|\le|Q-I|+C\mathsf t$, $|S^+-\widehat S|\le2|Q-I|\,\mathsf t$ and the expression contains the factor $S^+$, the error is at most $C_J(\mathsf t^2+\mathsf t\,|p^+-p^-|)$. Hence
\begin{align*}
 \sum_b\xi_b\big[V_{ab}\big]&=L_{R^-}\Big(\big((\widehat S-S^-)E^-e_a\big)\wedge\mathsf n\Big)+O_J\big(\mathsf t^2+\mathsf t\,|p^+-p^-|\big)\\
 &=L_{R^-}\big(\tfrac12(\mathsf n\cdot E^-e_a)\,\mathsf v\wedge\mathsf n\big)+O_J\big(\mathsf t^2+\mathsf t\,|p^+-p^-|\big)\\
 &=\xi_a\,L_{R^-}\big(\operatorname{skew}(\mathsf v\otimes\mathsf n)\big)+O_J\big(\mathsf t^2+\mathsf t\,|p^+-p^-|\big),
\end{align*}
because $(\operatorname{sym}(\mathsf v\otimes\mathsf n)x)\wedge\mathsf n=\frac12(\mathsf n\cdot x)\,\mathsf v\wedge\mathsf n$, $\mathsf n\cdot E^-e_a=\xi_a$ and $\mathsf v\wedge\mathsf n=2\operatorname{skew}(\mathsf v\otimes\mathsf n)$; the symbol $O_J$ stands for a quantity bounded by $C_J$ times its argument. On the other hand
\[
 [T]=P(R^+)-P(R^-)=\big(P(\widehat R)-P(R^-)\big)+\big(P(R^+)-P(R^+Q)\big)=L_{R^-}\big(\operatorname{skew}(\mathsf v\otimes\mathsf n)\big)+O(\mathsf t^2)+\mathsf e_Q ,
\]
with $|\mathsf e_Q|\le C_P|Q-I|$, where $C_P$ is the Lipschitz constant of $P$, an absolute constant. Together, with $\mathsf t\le C(e_i+\alpha_i)$ and $|p^+-p^-|\le2C_{\rm p}\alpha_i$,
\begin{equation}\label{eq:p3-facedensity}
 \Big|\xi_a[T]-\sum_b\xi_b\big[V_{ab}\big]\Big|\le C_J(e_i+\alpha_i)^2+C_P\big(\omega+\mathsf c_J\eta_n\big)\,|p^+-p^-| .
\end{equation}

\emph{Step 5: summation.} Let $\varphi\ge0$ be continuous with compact support in $\mathcal W$, and $\bar\varphi_h(y)=\sup_{|z-y|\le2h}\varphi(z)$. A face has area at most $2h^2$ and diameter less than $2h$, and a site is a vertex of at most $224$ faces. By Step~3, \eqref{eq:p3-facedensity} and \cref{lem:p3-shellmesh}(f),
\[
 \int\varphi\,\dd|\mu_n|\le C_J\|\varphi\|_\infty\,h^2\!\!\sum_{y_i\in\mathsf P'}\!(e_i+\alpha_i)^2+C\big(\omega+\mathsf c_J\eta_n\big)\,h^2\sum_i\alpha_i\,\bar\varphi_h(y_i)+C\|\varphi\|_\infty\,h^2\,\mathsf b_n .
\]
The first and the last term tend to zero by \textup{(S3)} and \eqref{eq:p3-shellbad}. The functions $\bar\varphi_h$ are continuous, their supports lie in one compact subset of $\mathsf B$, and they converge to $\varphi$ uniformly. By \eqref{eq:p3-first-moment} for $\mathsf L_0$ and the function $\bar\varphi_h$, and by the weak convergence of $\lambda_n$,
\[
 \limsup_{n\to\infty}h^2\sum_i\alpha_i\,\bar\varphi_h(y_i)\le C_{\mathsf L_0}\limsup_{n\to\infty}\int\sup_{|z-y|\le(5\mathsf L_0+2)h}\varphi(z)\,\dd\lambda_n(y)=C_{\mathsf L_0}\int\varphi\,\dd\lambda .
\]
As $\eta_n\to0$, this proves \eqref{eq:p3-geoflux}.
\end{proof}
\paragraph{The site tensor} Let $\cV_{12}$ be the set of the twelve vectors $(\pm e_j\pm e_k)/\sqrt2$, $j<k$, in $\R^3$. For $z\in\R^3$,
\begin{equation}\label{eq:p3-V-identities}
 \sum_{v\in\cV_{12}}(v\cdot z)^2=4|z|^2,\qquad\sum_{v\in\cV_{12}}(v\cdot z)^4=3|z|^4-\sum_{j=1}^3z_j^4 ,
\end{equation}
because the four vectors with the indices $j<k$ contribute $2(z_j^2+z_k^2)$ to the first sum and $z_j^4+6z_j^2z_k^2+z_k^4$ to the second. For a site $i$ let $\mathsf w_{ik}=(x_k-x_i)/(b_3h)\in\R^4$ for the sites $k$ in contact with $i$, and let $\mathcal P_i$ be the quartic form on $\R^4$
\[
 \mathcal P_i(z)=\frac3{16}\Big(\sum_k(\mathsf w_{ik}\cdot z)^2\Big)^2-\sum_k(\mathsf w_{ik}\cdot z)^4 .
\]
For a point $y\in\mathsf B$ let $\mathcal P_n(y)=\mathcal P_i$ for a site $i$ nearest to $\Phi_n(y)$, the first such site in a fixed enumeration. This is the \emph{site tensor}. No basis of the lattice, no chart and no gauge enters its definition: under a rotation $\rho$ of $\R^4$ it is transformed into $\mathcal P_i\circ\rho^{-1}$. By \eqref{eq:p3-V-identities}, if the vectors $\mathsf w_{ik}$ are the twelve vectors $\mathsf Wv$, $v\in\cV_{12}$, for a frame $\mathsf W$ of a hyperplane, then $\mathcal P_i(z)=\mathsf Q_0(\mathsf W^\top z)$ is the quartic of this frame. The norm of a quartic form on $\R^4$ is the largest of its values on the unit sphere. By \textup{(S1)} the number of the sites in contact with a site is bounded, so $|\mathcal P_i|\le C$ for all sites.
\begin{lemma}[The site tensor on the mesh \stR]\label{lem:p3-sitetensor}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a good site $i$ with $y_i\in\mathsf P'$, $|\mathcal P_i-\mathsf Q_0((\mathsf W^0_i)^\top\,\cdot\,)|\le C(e_i+\alpha_i)$.
\item If $i,j$ are good sites with projections in $\mathsf P'$ and $|y_i-y_j|\le(2\Lambda_M+4)h$, then $|\mathcal P_i-\mathcal P_j|\le C(e_i+e_j+\alpha_i+\alpha_j)$.
\item If $\mathcal W\subset\mathsf P$ is open and $\widehat{\mathcal P}_n$ denotes the field which equals $\widehat{\mathcal P}_{\mathsf C}$ on the simplices $\mathsf C\in\mathfrak M$ and zero outside $\mathsf G_{\mathfrak M}$, then $\int_{\mathcal W}|\mathcal P_n-\widehat{\mathcal P}_n|^2\,\dd y=o(h)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A site $k$ in contact with $i$ has $|y_k-y_i|<1.4\,h$, so it belongs to $\mathcal S_i$ with a label of norm at most $1.4\Lambda_M+1$, and by \cref{lem:p3-shellmesh}(a) the sites in contact with $i$ are the twelve sites with the labels $b_3v$, $v\in\cV_{12}$. For such a site, $y_k-y_i=hL_i^{-1}(b_3v+\mathsf r)$ with $|\mathsf r|\le e_i$, and $|f_n(y_k)-f_n(y_i)-p_i\cdot(y_k-y_i)|\le1.4\,\alpha_ih$ as in the proof of \cref{lem:p3-shellmesh}(a). Hence $x_k-x_i=X(p_i)(y_k-y_i)+O(\alpha_ih)$ and $\mathsf w_{ik}=\mathsf W^0_iv+O(e_i+\alpha_i)$, because $|\mathsf W^0_i\mathsf r|=|\mathsf r|$. The claim follows from \eqref{eq:p3-V-identities}.

(b) By \cref{lem:p3-shellmesh}(a), $j\in\mathcal S_i$ and $|\phi_i(j)|\le\Lambda_M(2\Lambda_M+4)+1\le\varrho_{\rm d}$. Let $A\in G_3$ be as in \cref{lem:p3-shellmesh}(d). Then $|L_i^{-1}-(AL_j)^{-1}|\le C(e_i+e_j)$ and $|p_i-p_j|\le\alpha_i$, so $|\mathsf W^0_i-\mathsf W^0_jA^\top|\le C(e_i+e_j+\alpha_i)$. The frames $\mathsf W^0_jA^\top$ and $\mathsf W^0_j$ have the same quartic, and the claim follows from (a).

(c) Let $y\in\mathcal W\cap\mathsf C$, $\mathsf C\in\mathfrak M$, let $i$ be a site whose projection is a vertex of $\mathsf C$, and $j$ the site with $\mathcal P_n(y)=\mathcal P_j$. Then $|x_j-\Phi_n(y)|\le|x_i-\Phi_n(y)|\le2\Lambda_Mh$, so $|y_j-y_i|\le(2\Lambda_M+2)h$. If $j$ is good, $|\mathcal P_j-\widehat{\mathcal P}_{\mathsf C}|\le C(e_i+e_j+\alpha_i+\alpha_j)$ by (a), (b) and \cref{lem:p3-shellframe}(c). The points $y\in\mathcal W\cap\mathsf G_{\mathfrak M}$ for which $j$ is bad lie within $2\Lambda_Mh$ of the projection of a bad site; together with $\mathcal W\setminus\mathsf G_{\mathfrak M}$ they form a set of volume at most $Ch^3\mathsf b_n$ (\cref{lem:p3-shellmesh}(f)), on which the integrand is bounded. As every site occurs for a bounded number of simplices and of pairs,
\[
 \int_{\mathcal W}|\mathcal P_n-\widehat{\mathcal P}_n|^2\le Ch^3\!\!\sum_{y_i\in\mathsf P'}\!(e_i+\alpha_i)^2+Ch^3\,\mathsf b_n=o(h).\qedhere
\]
\end{proof}
\begin{proposition}[The limit tensor of a fitted chart sequence \stR]\label{prop:p3-shelltensor}
For every fitted chart sequence on $\mathsf B$, with the constants $M$, $c_{\mathsf X}$, $C_{\mathsf X}$, there are a subsequence and a cubic tensor field $\mathcal P$ on the graph of $f$ over $\mathsf B$ such that, along the subsequence,
\[
 \mathcal P_n\longrightarrow\mathcal P\qquad\text{in }L^1_{\rm loc}(\mathsf B),
\]
and $\mathcal P$ is parallel in the sense of \cref{def:p3-parallel}, with the constants $\delta_0=\frac14$ and $C_{\mathsf H}$ depending only on $M$ and $c_{\mathsf X}$.
\end{proposition}
\begin{proof}
\emph{Step 1: the slopes converge.} Let $\mathcal W$ be an open set with compact closure in $\mathsf B$; we use the mesh for $\mathsf P=\overline{\mathcal W}$. Let $\hat p_n=p_{\mathsf C}$ on the simplices $\mathsf C\in\mathfrak M$ and $\hat p_n=0$ elsewhere. By \cref{lem:p3-shellframe}(a), $|\hat p_n-\nabla f_n|\le(C_{\rm p}+1)\alpha_i$ almost everywhere on a simplex with the site $i$, so
\[
 \int_{\mathcal W\cap\mathsf G_{\mathfrak M}}|\hat p_n-\nabla f_n|^2\le Ch^3\!\!\sum_{y_i\in\mathsf P'}\!\alpha_i^2\longrightarrow0 ,
\]
and $|\mathcal W\setminus\mathsf G_{\mathfrak M}|\to0$. As $\nabla f_n\to\nabla f=p$ almost everywhere and boundedly (\cref{lem:p3-convexbv}(b)), $\hat p_n\to p$ in $L^1(\mathcal W)$.

\emph{Step 2: compactness in one gauge.} Let $J_\circ$ be the gauge of \cref{lem:p3-gauge}(e); it is defined on $\R^3$. Let $T^\circ_n$, $V^\circ_n$ be the fields of \cref{lem:p3-shellflux} for $\mathcal W$ and this gauge, and $\omega_\circ=\max_{|q|\le M}|\Omega_\circ(q)|$. Let $Q_{2\mathsf s}(x)$ be a cube whose closure lies in $\mathcal W$. By \cref{lem:p3-splitting}(b), applied to the components of $T^\circ_n$ with \eqref{eq:p3-geoflux},
\begin{gather*}
 T^\circ_n=\bar T_n+\mathsf q_n+\mathsf e_n\quad\text{on }Q_{\mathsf s}(x),\\
 |D\mathsf q_n|(Q_{\mathsf s}(x))\le C\,|\mu_n|(Q_{2\mathsf s}(x)),\qquad\|\mathsf e_n\|_{L^2(Q_{\mathsf s}(x))}^2\le C\!\int_{\mathcal W}\!|V^\circ_n|^2\longrightarrow0 ,
\end{gather*}
where $\bar T_n$ is a mean of $T^\circ_n$. Testing \eqref{eq:p3-geoflux} with functions $\varphi\ge\ind_{\overline{Q_{2\mathsf s}(x)}}$ shows that
\begin{equation}\label{eq:p3-cubebound}
 \limsup_{n\to\infty}|\mu_n|(Q_{2\mathsf s}(x))\le C_{\mathsf F}\,\omega\,\lambda\big(\overline{Q_{2\mathsf s}(x)}\big),
\end{equation}
here with $\omega=\omega_\circ$. The functions $\mathsf q_n$ are bounded in $BV(Q_{\mathsf s}(x))$, the means $\bar T_n$ are bounded and $\mathsf e_n\to0$; by \ref{bv:compact}, the cube being an extension domain, a subsequence of $T^\circ_n$ converges in $L^1(Q_{\mathsf s}(x))$. Countably many such cubes $Q_{\mathsf s}(x)$, for the sets $\mathcal W$ of an exhaustion of $\mathsf B$, cover $\mathsf B$. Passing to a diagonal subsequence, we may assume that for each of these cubes the fields $T^\circ_n$, defined with the mesh of the corresponding set $\mathcal W$, converge in $L^1(Q_{\mathsf s}(x))$ to a limit $T^\circ$. The values of $T^\circ_n$ lie in the compact set $\cO_3$, except on $\mathcal W\setminus\mathsf G_{\mathfrak M}$, whose volume tends to zero; so $T^\circ$ has values in $\cO_3$ almost everywhere.

\emph{Step 3: the ambient limit.} By the definition of the frame of a simplex, $\widehat{\mathcal P}_n(y)(z)=T^\circ_n(y)\big(J_\circ(\hat p_n(y))^\top z\big)$ on $\mathsf G_{\mathfrak M}\cap\mathcal W$. By Steps~1 and~2, on each of the cubes $\widehat{\mathcal P}_n$ converges in $L^1$ to the field $y\mapsto T^\circ(y)\big(J_\circ(p(y))^\top\,\cdot\,\big)$, whose value is the quartic of the frame $J_\circ(p)R^\top$ of $\nu(p)^\perp$ if $T^\circ=P(R)$. By \cref{lem:p3-sitetensor}(c) the site tensors $\mathcal P_n$ converge in $L^1$ on each cube to the same limit. The site tensors do not depend on the sets $\mathcal W$ and on the cubes; so the limits agree on the overlaps of the cubes, and they define a cubic tensor field $\mathcal P$ on the graph of $f$ over $\mathsf B$ with $\mathcal P_n\to\mathcal P$ in $L^1_{\rm loc}(\mathsf B)$. By \cref{lem:p3-sitetensor}(c) again, $\widehat{\mathcal P}_n\to\mathcal P$ in $L^1(\mathcal W)$ for every open set $\mathcal W$ with compact closure in $\mathsf B$ and its mesh, along the same subsequence.

\emph{Step 4: the field is parallel.} Let $l$ be an affine line, $0<\delta\le\frac14$, and $\mathcal W_0\subset\mathsf B$ an open set with $\partial f(\mathcal W_0)\subset\{\dist(\cdot,l)<\delta\}$. Let $Q_{2\mathsf s}(x)$ be a cube whose closure lies in $\mathcal W_0$, and apply the above to an open set $\mathcal W\supset\overline{Q_{2\mathsf s}(x)}$ with compact closure in $\mathcal W_0$. Then $\mathcal N=\partial f(\overline{\mathcal W})$ is a compact subset of $\{\dist(\cdot,l)<\delta\}$, its closed $\frac12$-neighbourhood lies in the domain $\{\dist(\cdot,l)<1\}$ of the line gauge $J_l$, and $\omega=\max_{\mathcal N}|\Omega_l|\le C_0\delta$ by \cref{lem:p3-gauge}(d). Let $T_n$, $V_n$ be the fields of \cref{lem:p3-shellflux} for $\mathcal W$ and $J_l$. By \eqref{eq:p3-shellT}, $T_n=J_l(\hat p_n)^*\widehat{\mathcal P}_n$ on $\mathsf G_{\mathfrak M}\cap\mathcal W$. The slopes $\hat p_n$ lie in $\mathcal N_{1/2}$ there, the gauge is smooth on a neighbourhood of this compact set, and $\hat p_n\to p$, $\widehat{\mathcal P}_n\to\mathcal P$ in $L^1(\mathcal W)$ by Steps~1 and~3; hence
\[
 T_n\longrightarrow J_l(p)^*\mathcal P=T_{J_l}\qquad\text{in }L^1(\mathcal W).
\]
As in Step~2, $T_n=\bar T_n+\mathsf q_n+\mathsf e_n$ on $Q_{\mathsf s}(x)$ with $\mathsf e_n\to0$ in $L^2$ and $|D\mathsf q_n|(Q_{\mathsf s}(x))\le C|\mu_n|(Q_{2\mathsf s}(x))$. Along a subsequence $\bar T_n$ converges and $\mathsf q_n$ converges in $L^1(Q_{\mathsf s}(x))$ to a function $\mathsf q$, so $T_{J_l}=\lim\bar T_n+\mathsf q$ on $Q_{\mathsf s}(x)$, and by the lower semicontinuity of the variation and \eqref{eq:p3-cubebound}
\[
 |DT_{J_l}|(Q_{\mathsf s}(x))\le\liminf_{n\to\infty}|D\mathsf q_n|(Q_{\mathsf s}(x))\le C\,C_{\mathsf F}C_0\,\delta\,\lambda\big(\overline{Q_{2\mathsf s}(x)}\big).
\]
This holds for every cube $Q_{2\mathsf s}(x)$ with closure in $\mathcal W_0$. Let $\mathcal V\subset\mathcal W_0$ be open, $\mathsf s>0$, and consider the cubes $Q_{\mathsf s}(x)$, $x\in\mathsf s\Z^3$, with $\overline{Q_{2\mathsf s}(x)}\subset\mathcal V$. Every point lies in at most $125$ of the cubes $\overline{Q_{2\mathsf s}(x)}$, $x\in\mathsf s\Z^3$, and the union $\mathcal V_{\mathsf s}$ of the cubes $Q_{\mathsf s}(x)$ considered increases to $\mathcal V$ as $\mathsf s\downarrow0$ through the numbers $2^{-m}$. Hence $T_{J_l}\in BV_{\rm loc}(\mathcal W_0)$ and
\[
 |DT_{J_l}|(\mathcal V)=\lim_{\mathsf s\downarrow0}|DT_{J_l}|(\mathcal V_{\mathsf s})\le125\,C\,C_{\mathsf F}C_0\,\delta\,\lambda(\mathcal V).
\]
Both sides are Radon measures on $\mathcal W_0$, so the inequality holds for all Borel sets. This is \eqref{eq:p3-gaugebv} with $C_{\mathsf H}=125\,C\,C_{\mathsf F}C_0$.
\end{proof}

\subsection{The atlas of the limit body and the conclusion}
The tangent cones of the limit body are reached by dilation of the configurations.
\begin{lemma}[Dilation of a fitted chart sequence \stR]\label{lem:p3-dilation}
Let a fitted chart sequence on $\mathsf B$ be given, with the constants $M$, $c_{\mathsf X}$, $C_{\mathsf X}$, in the notation of \cref{def:p3-fitted}, and let $y_*\in\mathsf B$. Let $f_0$ be the limit of the functions $v\mapsto(f(y_*+rv)-f(y_*))/r$ as $r\downarrow0$, a convex and positively homogeneous function on $\R^3$ with Lipschitz constant at most $M$ (\cref{lem:p3-tangent}). There are numbers $r_j\downarrow0$ and indices $n(j)\uparrow\infty$ such that for every $R>0$ the following data, for $j\ge j_R$, form a fitted chart sequence on $B(0,R)$ with the same constants: the functions
\[
 f^j(v)=\frac{f_{n(j)}(y_*+r_jv)-f(y_*)}{r_j}
\]
with the limit $f_0$, the numbers $h^j=h_{n(j)}/r_j$, and the points $v_i=(y_i-y_*)/r_j$ in $B(0,R)$, where $y_i$ are the projections of the sites for the index $n(j)$.
\end{lemma}
\noindent The sites of the new sequence are the points $(x_i-x_*)/r_j$, where $x_*=(y_*,f(y_*))$: the configuration is dilated about the point $x_*$ of the limit graph.
\begin{proof}
Let $\varrho_*>0$ be such that $\overline B(y_*,2\varrho_*)\subset\mathsf B$, and $\mathsf P_*=\overline B(y_*,\varrho_*)$. Let $r_j=\varrho_*/j$, and choose $n(j)>n(j-1)$ so large that for $n=n(j)$: \textup{(S2)} holds for $\mathsf P_*$;
\[
 \sup_{\mathsf P_*}|f_n-f|\le\frac{r_j}j,\qquad h_n\le\frac{r_j}j,\qquad h_n^2\sum_{y_i\in\mathsf P_*}\big(e_i(j)^2+\alpha_i(j)^2\big)\le\frac{r_j^2}j .
\]
This is possible by the definition of a fitted chart sequence. Let $R>0$, and let $j\ge R+1$; then $y_*+r_jv\in\mathsf P_*$ for $|v|\le R+1$. The functions $f^j$ are convex with Lipschitz constants at most $M$ on $B(0,R+1)$, and
\[
 \Big|f^j(v)-\frac{f(y_*+r_jv)-f(y_*)}{r_j}\Big|\le\frac1j ,
\]
so $f^j\to f_0$ uniformly on $B(0,R+1)$, by \cref{lem:p3-tangent}; and $h^j\le1/j$. The distances of the sites are divided by $r_j$, which gives \textup{(S1)}. Let $\mathsf P\subset B(0,R)$ be compact and $v\in\mathsf P$. The point $\Phi_{n(j)}(y_*+r_jv)$ has a site $x_k$ at distance at most $C_{\mathsf X}h_{n(j)}$; then $|v_k-v|\le C_{\mathsf X}h^j\le C_{\mathsf X}/j$, so $v_k\in B(0,R)$ for large $j$. This is \textup{(S2)}.

For \textup{(S3)} let $\mathsf L\ge1$, and let $i$ be a site with $v_i\in\mathsf P$. The subdifferential of $f^j$ at $v$ is that of $f_{n(j)}$ at $y_*+r_jv$, so the slope oscillation $\alpha_i(\mathsf L)$ is the same for the two sequences. Let $(p_i,L_i,\mathcal S_i,\phi)$ be a fit at $i$ with the padding $\mathsf L$ and an error at most one for the given sequence, and let $\mathcal S'$ be the set of the $k\in\mathcal S_i$ with $|\phi(k)|\le\mathsf L+1$. For $k\in\mathcal S'$, $|y_k-y_i|\le(\mathsf L+2)h_{n(j)}$, so $|v_k-v_i|\le(\mathsf L+2)/j$ and $v_k\in B(0,R)$ for large $j$. A site $k$ with $|L_i(v_k-v_i)|\le\mathsf Lh^j$ belongs to $\mathcal S_i$, and its label has norm at most $\mathsf L+1$; and every point of $L_3$ of norm at most $\mathsf L$ is the label of a site of $\mathcal S'$. Since $L_i(v_k-v_i)/h^j=L_i(y_k-y_i)/h_{n(j)}$, the restriction of $\phi$ to $\mathcal S'$ is a fit for the new sequence, with the same padding and at most the same error. So $e_i(\mathsf L)$ for the new sequence is at most $e_i(\mathsf L)$ for the given one. As $e_i$ and $\alpha_i$ are nondecreasing in the padding, for $j\ge\mathsf L$ large
\[
 (h^j)^2\sum_{v_i\in\mathsf P}\big(e_i(\mathsf L)^2+\alpha_i(\mathsf L)^2\big)\le\frac{h_{n(j)}^2}{r_j^2}\sum_{y_i\in\mathsf P_*}\big(e_i(j)^2+\alpha_i(j)^2\big)\le\frac1j ,
\]
with the quantities of the new sequence on the left and those of the given sequence in the middle.
\end{proof}
\begin{proposition}[Atlases on the limit and on its tangent cones \stR]\label{prop:p3-atlas}
Under the hypotheses of \cref{thm:p3-closure} the body $K$ has the atlas property, and so have the tangent cones $\mathsf T_xK$, $x\in\partial K$, and the second tangent cones $\mathsf T_v(\mathsf T_xK)$, $x\in\partial K$, $v\in\partial\mathsf T_xK$.
\end{proposition}
\begin{proof}
\emph{Step 1: the body.} The domains of the graph charts of the covering family are relatively open and cover the compact set $\partial K$; so finitely many of these charts suffice. We consider these charts $\mathfrak c=(\rho_{\mathfrak c},\mathsf B_{\mathfrak c},f_{\mathfrak c})$ only, with the functions $f_{\mathfrak c,n}$ of the bodies $K_n$, and let $M$ be the largest of their constants. Fix an enumeration of each set $X_n$; the sites of a chart are enumerated in the induced order. Each of the charts, with its sites, is a fitted chart sequence (\cref{sec:p3-shellmesh}). By \cref{prop:p3-shelltensor}, applied to the charts in turn, there are a subsequence of the bodies and parallel cubic tensor fields $\mathcal P^{\mathfrak c}$ on the graphs of the functions $f_{\mathfrak c}$ such that the site tensors $\mathcal P^{\mathfrak c}_n$ of the charts converge to $\mathcal P^{\mathfrak c}$ in $L^1_{\rm loc}(\mathsf B_{\mathfrak c})$.

The site tensors of the charts are the expressions of one field. For $x\in\partial K_n$ let $\mathcal P_n(x)$ be the site tensor of the configuration $X_n$ in $\R^4$: the quartic form $\mathcal P_i$ of \cref{sec:p3-shelltensor}, formed with the sites of $X_n$ at distance less than $\vartheta_{\rm c}h$ from $x_i$, for the first site $x_i$ of $X_n$ nearest to $x$. Let $\mathsf P\subset\mathsf B_{\mathfrak c}$ be compact. As remarked after \cref{def:p3-fitted}, for large $n$ and $y\in\mathsf P$ the sites of $X_n$ that enter $\mathcal P_n$ at the point $x=\rho_{\mathfrak c}^{-1}\Phi_{\mathfrak c,n}(y)$ are sites of the chart $\mathfrak c$. The site tensor is transformed by a rotation as stated in \cref{sec:p3-shelltensor}; hence $\mathcal P^{\mathfrak c}_n(y)=\mathcal P_n(x)\circ\rho_{\mathfrak c}^{-1}$, which is \eqref{eq:onefield}. The site tensors are bounded. By \cref{lem:overlap} the limits satisfy \eqref{eq:p3-compat}, and \cref{lem:p3-tensoratlas} shows that $K$ has the atlas property.

\emph{Step 2: tangent cones.} Let $x\in\partial K$, let $\mathfrak c=(\rho,\mathsf B,f)$ be one of the charts with $x\in\mathsf G_{\mathfrak c}$, and $\rho x=x_*=(y_*,f(y_*))$. By \cref{lem:p3-tangent}, applied in the coordinates $\rho(\,\cdot\,)-x_*$, the cone $\mathsf T=\rho(\mathsf T_xK)$ is the set above the graph of the function $f_0$ of \cref{lem:p3-dilation}. Let $r_j$ and $n(j)$ be as in that lemma, for the fitted chart sequence of the chart $\mathfrak c$ and the point $y_*$. For every $R\in\N$ the dilated configurations form a fitted chart sequence on $B(0,R)$ with the limit function $f_0$. By \cref{prop:p3-shelltensor}, applied for $R=1,2,\dots$ in turn, and a diagonal sequence, there are a subsequence of the indices $j$ and parallel cubic tensor fields $\mathcal P^{(R)}$ on the graph of $f_0$ over $B(0,R)$, with constants independent of $R$, such that the site tensors $\mathcal P^{(R)}_j$ of these sequences converge to $\mathcal P^{(R)}$ in $L^1_{\rm loc}(B(0,R))$. Let $R<R'$ and let $\mathsf P\subset B(0,R)$ be compact. For large $j$ the sites of the sequence on $B(0,R')$ which are nearest to a point of the graph over $\mathsf P$, and the sites in contact with them, have their projections in $B(0,R)$, by \textup{(S2)}; so $\mathcal P^{(R)}_j=\mathcal P^{(R')}_j$ on $\mathsf P$, the sites being enumerated in the same order. Hence $\mathcal P^{(R)}=\mathcal P^{(R')}$ almost everywhere on $B(0,R)$. The triples $(\mathrm{id},B(0,R),f_0)$, $R\in\N$, are graph charts of $\mathsf T$ whose domains cover $\partial\mathsf T$, and \eqref{eq:p3-compat} holds for them with $y'=y$. By \cref{lem:p3-tensoratlas}, $\mathsf T$ has the atlas property, and so has $\mathsf T_xK$, the property being invariant under rotations.

\emph{Step 3: second tangent cones.} Let $v\in\partial\mathsf T_xK$, $\rho v=(v_*,f_0(v_*))$, and $R>|v_*|$. Along the subsequence of Step~2 the dilated configurations form a fitted chart sequence on $B(0,R)$ with the limit function $f_0$. By \cref{lem:p3-tangent} the cone $\rho(\mathsf T_v(\mathsf T_xK))$ is the set above the graph of the function $f_{00}=\lim_{r\downarrow0}(f_0(v_*+r\,\cdot\,)-f_0(v_*))/r$. Now Step~2 applies word for word, with this fitted chart sequence, the point $v_*$ and the function $f_{00}$ in place of the sequence of the chart $\mathfrak c$, the point $y_*$ and the function $f_0$.
\end{proof}
\begin{proof}[Proof of \cref{thm:p3-closure}]
By \cref{prop:p3-atlas} the limit body $K$, its tangent cones and its second tangent cones have the atlas property. By \cref{thm:p3-polytope}, $K$ is a compatible polytope.
\end{proof}
\checked{Relation to the source. The argument of \cite[Sect.~6]{OKU} for the first part has the same plan: one mesh in a chart, the tensor of the lattice orientations with a signed identity at the faces, compactness, a lift to rotations, exact transport, a closed coframe and a local isometry. From it this section, \cref{sec:p3-gauges} and \cref{sec:p3-flatchart} keep the gauge calculus (\cref{lem:p3-gauge}), the identity at the faces (\eqref{eq:p3-faceid}, with the unfolding), the first moment \eqref{eq:p3-first-moment}, the identities \eqref{eq:p3-V-identities} for the site tensor, and the cancellation which makes the coframe $R\,E(p)$ closed. Four steps are carried out differently, because the corresponding steps of the source could not be verified as they stand. The common mesh is defined through contacts and cells, as in \cref{lem:p3-mesh}, and not through cores of the fits (\cref{lem:p3-shellmesh}). The compactness uses the splitting lemma (\cref{lem:p3-splitting}) in place of a Bessel potential, which gives the bound \eqref{eq:p3-gaugebv} as an inequality of measures. The exact transport \eqref{eq:p3-transport} is obtained by differentiation of measures, the comparison of two gauges being made rigorous by the uniqueness of lifts with small jumps (\cref{lem:p3-lift,lem:p3-transport}). The lower Lipschitz bound for the developing map is proved by comparison with the development of a cylinder (\cref{lem:p3-lowerlip}) in place of the straightening map. In the second part the source quotes a statement of Lebedeva and Petrunin \cite[Claim~4.9]{LP} on limits of nonnegatively curved manifolds; it is replaced by \cref{prop:flatsigma}. The only input from outside is \cref{thm:p3-W}, through \cref{prop:p3-fit-from-energy}; \cref{thm:p3-closure} itself, which starts from the fits, uses no quoted hypothesis.}

\section{Moving shells II: recovery on rounded polytopes}\label{sec:p3-recovery}
The converse of \cref{thm:p3-closure} is a construction \cite[Prop.~6.2]{OKU}: on suitably rounded copies of a compatible polytope there are configurations with exactly $N$ sites whose scaled excess tends to zero. It needs only $s>4$, and it uses neither the comparison theorem nor the plate problem. In the proof of Theorem~B the same conclusion was reached through \textup{(P3)} and \cref{thm:facet3}; the present construction is independent of both. The source rounds the polytope by the parallel bodies $P+\rho B^4$. We use the mollified polytopes $P_\rho$ of \cref{sec:smoothing} instead: their properties are available from Part~III, and their boundaries are smooth. The construction of the sites and the estimates follow the source.

\subsection{The rounded polytope away from its edges}
Throughout this section $P\in\cK_{A,v_0}$ is a compatible polytope in $\R^4$, and we use the notation and the results of \cref{sec:smoothing} with $n=4$ and $d=3$: the facets $F_k$, $1\le k\le m$, with their outer unit normals $n_k$; the functions $\ell_k$, $f=\max_k\ell_k$ and $f_\rho=f*\chi_\rho$; the body $P_\rho$ with its smooth boundary $M_\rho=\{f_\rho=0\}$; the point $x_{\rm in}$ and the numbers $r_{\rm in}$, $D_P$; the unions $\Sigma_1$ and $\Sigma_2$ of the faces of dimension at most one and at most two; the function $\Psi$; and the constants $C_0$, $\rho_0$ of \cref{lem:locality}. For $r>0$ let $I_r(x)$ be the set of the indices $k$ such that $\ell_k(y)=f(y)$ for some $y\in\overline B_r(x)$; for $r=\rho$ this is the set $I_\rho(x)$ of \cref{sec:smoothing}. Let $H_k=\{\ell_k=0\}$ be the hyperplane of $F_k$ and $V_k=n_k^\perp$. A \emph{ridge pair} is a pair $(i,j)$, $i<j$, such that $F_i\cap F_j$ is a ridge, that is, a face of dimension two. Constants $C$ and $c$ depend only on $P$, on $v_0$ and on the mollifier $\chi$ unless indicated otherwise, and $S_r$ denotes the set of the points at distance less than $r$ from a set $S$.

\paragraph{The cylinders} Let $(i,j)$ be a ridge pair, $\vartheta\in(0,\pi)$ the angle between $n_i$ and $n_j$,
\[
 e=\frac{n_i-n_j}{|n_i-n_j|},\qquad e'=\frac{n_i+n_j}{|n_i+n_j|},\qquad L_{ij}=\{n_i,n_j\}^\perp ,
\]
and $\mathsf o$ a point with $\ell_i(\mathsf o)=\ell_j(\mathsf o)=0$. Write $x=\mathsf o+\xi e+\eta e'+l$ with $l\in L_{ij}$. As $n_i=e\sin\frac\vartheta2+e'\cos\frac\vartheta2$ and $n_j=-e\sin\frac\vartheta2+e'\cos\frac\vartheta2$, we have $\ell_i=\xi\sin\frac\vartheta2+\eta\cos\frac\vartheta2$ and $\ell_j=-\xi\sin\frac\vartheta2+\eta\cos\frac\vartheta2$, and the function \eqref{eq:twoplanes} is
\begin{equation}\label{eq:p3-gij}
 g_{ij}:=\max(\ell_i,\ell_j)*\chi_\rho=\eta\cos\tfrac\vartheta2+\rho\,\Psi(\xi/\rho)\,\sin\tfrac\vartheta2 .
\end{equation}
The \emph{cylinder} $\mathcal C_{ij}=\{g_{ij}=0\}$ is the product of $L_{ij}$ with the curve $\Gamma_{ij}=\{\eta=-\rho\,\Psi(\xi/\rho)\tan\frac\vartheta2\}$ in the plane of $e$ and $e'$. Recall that $\Psi(t)=|t|$ for $|t|\ge1$ and $|\Psi'|<1$ on $(-1,1)$, so that $\Psi(t)>|t|$ for $|t|<1$. Hence
\[
 \mathcal C_{ij}\cap\{\xi\ge\rho\}=H_i\cap\{\xi\ge\rho\},\qquad\mathcal C_{ij}\cap\{\xi\le-\rho\}=H_j\cap\{\xi\le-\rho\} ;
\]
these are the two \emph{flat sides}. On the \emph{curved part} $\mathcal C^\circ_{ij}=\mathcal C_{ij}\cap\{|\xi|<\rho\}$ we have $\max(\ell_i,\ell_j)<g_{ij}=0$. The number $|\xi(x)|$ is the distance of $x$ from the hyperplane $\{\ell_i=\ell_j\}$.

Let $\sigma$ be the arclength on $\Gamma_{ij}$, increasing with $\xi$, with $\sigma=0$ at $\xi=-\rho$. Then $\sigma=\mathsf w_{ij}$ at $\xi=\rho$, where
\[
 \mathsf w_{ij}=\rho\int_{-1}^1\sqrt{1+\Psi'(t)^2\tan^2\tfrac\vartheta2}\;\dd t,\qquad2\rho\le\mathsf w_{ij}\le\frac{2\rho}{\cos(\vartheta/2)} .
\]
The \emph{development} $\zeta_{ij}\colon\mathcal C_{ij}\to\R\times L_{ij}$, $x\mapsto(\sigma,l)$, is a bijection, and an isometry of the Riemannian metric of the cylinder onto the Euclidean metric of the three-dimensional space $\R\times L_{ij}$; it maps the curved part onto $\{0<\sigma<\mathsf w_{ij}\}$. On the flat side in $H_j$ it is the restriction of an affine isometry $\zeta_{ij}^{(j)}$ of $H_j$ onto $\R\times L_{ij}$, and on the flat side in $H_i$ of an affine isometry $\zeta_{ij}^{(i)}$ of $H_i$. Let $\mathsf D_j\colon V_j\to\R\times L_{ij}$ and $\mathsf D_i\colon V_i\to\R\times L_{ij}$ be their linear parts. Both are the identity on $L_{ij}$, and they map the unit tangent vectors $t_j=e\cos\frac\vartheta2+e'\sin\frac\vartheta2$ and $t_i=e\cos\frac\vartheta2-e'\sin\frac\vartheta2$ of $\Gamma_{ij}$ on the two sides to the unit vector $e_\sigma$ of the first factor. The rotation $u_{F_iF_j}=R(n_j\to n_i)$ of \cref{sec:poly} is the identity on $L_{ij}$ and turns the plane of $e$, $e'$ by the angle that takes $n_j$ to $n_i$; this takes $t_j$ to $t_i$. Therefore
\begin{equation}\label{eq:p3-devunfold}
 \mathsf D_i\circ u_{F_iF_j}=\mathsf D_j\qquad\text{on }V_j .
\end{equation}
\begin{lemma}[The rounded polytope away from its edges \stR]\label{lem:p3-rcharts}
There are constants $C_{\rm t}\ge1$, $C_\Gamma\ge1$, $\kappa_0$, $C_{\rm f}\ge2$, $C$, $c>0$ and $\rho_3\in(0,\rho_0]$ such that the following holds for $0<\rho\le\rho_3$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Charts.} Let $x_0\in M_\rho$ with $\dist(x_0,\Sigma_1)>C_{\rm t}\rho$, and $I=I_{2\rho}(x_0)$. Then $f=\max_{k\in I}\ell_k$ on $\overline B(x_0,2\rho)$, and one of two cases occurs: either $I=\{i\}$ and $M_\rho\cap B(x_0,\rho)=H_i\cap B(x_0,\rho)$; or $I=\{i,j\}$ for a ridge pair $(i,j)$ and $M_\rho\cap B(x_0,\rho)=\mathcal C_{ij}\cap B(x_0,\rho)$. In the second case every point $x$ of $M_\rho\cap B(x_0,\rho)$ in the curved part of $\mathcal C_{ij}$ satisfies $\dist(x,\Sigma_2)\le C_0\rho$; and if $x_0$ lies on the flat side in $H_i$, then $f=\ell_i$ on $\overline B(x_0,\rho)$, and likewise for $j$.
\item \emph{Chords.} Let $(i,j)$ be a ridge pair, $x,x'\in\mathcal C_{ij}$, $z=\zeta_{ij}(x)$ and $z'=\zeta_{ij}(x')$. Then
\[
 |x-x'|\le|z-z'|\le C_\Gamma|x-x'|,\qquad|z-z'|-|x-x'|\le\frac{\kappa_0^2\,|z-z'|^3}{6\rho^2},
\]
and $|x-x'|=|z-z'|$ if $x$ and $x'$ lie on the same flat side.
\item \emph{Areas and counting.} $\HH^3(M_\rho\cap B(y,r))\le Cr^3$ for all $y\in\R^4$ and $r>0$, and $\HH^3(M_\rho\cap B(x,r))\ge cr^3$ for $x\in M_\rho$ and $0<r\le r_{\rm in}$. If $S\subset B(x_{\rm in},2D_P)$ is contained in the union of $\mathsf n$ lines, then $\HH^3(M_\rho\cap S_r)\le C\mathsf nr^2$ for all $r>0$; if it is contained in the union of $\mathsf n$ two-dimensional planes, then $\HH^3(M_\rho\cap S_r)\le C\mathsf nr$ for all $r>0$. If the points of a set $X\subset M_\rho$ have mutual distances at least $t\in(0,r_{\rm in}]$, then $\#(X\cap S)\le Ct^{-3}\HH^3(M_\rho\cap S_t)$ for every set $S$.
\item \emph{Flats.} Every point $y\in F_k$ with $\dist(y,\Sigma_2)>C_0\rho$ belongs to $M_\rho$. Let $x\in H_k\cap M_\rho$ and $0<r\le r_{\rm in}/8$. If $H_k\cap\overline B(x,C_{\rm f}r)\subset P_\rho$, then $M_\rho\cap B(x,2r)=H_k\cap B(x,2r)$. If $H_k\cap\overline B(x,C_{\rm f}r)\not\subset P_\rho$, then $\dist(x,\Sigma_2)\le C_{\rm f}r+C_0\rho$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\rho_3\in(0,\rho_0]$ be so small that $\rho_3\le\min\{\rho_1,\rho_2,\frac12r_{\rm in}\}$, with the numbers $\rho_1$ of \cref{lem:areavol} and $\rho_2$ of \cref{prop:recovery}, and that $5m\rho_3<\min_{I'}m_{I'}$, with the numbers $m_{I'}$ of the proof of \cref{lem:locality}.

(a) Let $k\in I$. There is $y\in\overline B_{2\rho}(x_0)$ with $\ell_k(y)=f(y)\ge f(x_0)-2\rho\ge f_\rho(x_0)-3\rho=-3\rho$, by \cref{lem:mollify}(a); hence $\ell_k(x_0)\ge-5\rho$. With the affine functions $s_I=-\sum_{k\in I}\ell_k$ and the numbers $m_I$ of the proof of \cref{lem:locality} we get $s_I(x_0)\le5m\rho$, and, as shown there for points of $P$, since $5m\rho<\min_{I'}m_{I'}$: the face $F_I=\bigcap_{k\in I}F_k$ is not empty and $\dist(x_0,F_I)\le C_{\rm t}\rho$ with $C_{\rm t}=\max\{1,5mD_P/\min_{I'}m_{I'}\}$. Three distinct facets meet in a face of dimension at most one, and so do two distinct facets which do not share a ridge. So if $\dist(x_0,\Sigma_1)>C_{\rm t}\rho$, the set $I$, which is not empty, is $\{i\}$ or consists of the two indices of a ridge pair. For $y\in\overline B(x_0,2\rho)$ we have $f(y)=\ell_k(y)$ for some $k$, and $k\in I$ by definition; so $f=\max_{k\in I}\ell_k$ on $\overline B(x_0,2\rho)$. For $x\in B(x_0,\rho)$ the ball $\overline B_\rho(x)$ lies in $\overline B(x_0,2\rho)$; so $f_\rho(x)=((\max_I\ell_k)*\chi_\rho)(x)$, which is $\ell_i(x)$ if $I=\{i\}$, because $\chi_\rho$ is even with unit mass, and $g_{ij}(x)$ if $I=\{i,j\}$. This gives the description of $M_\rho\cap B(x_0,\rho)$.

Let $I=\{i,j\}$ and let $x\in M_\rho\cap B(x_0,\rho)$ lie in the curved part. Then $f(x)=\max(\ell_i,\ell_j)(x)<g_{ij}(x)=0=f_\rho(x)$. If $I_\rho(x)$ consisted of one index $k$, then $f=\ell_k$ on $\overline B_\rho(x)$ and $f_\rho(x)=\ell_k(x)=f(x)$. So $I_\rho(x)$ has at least two elements, and $\dist(x,\Sigma_2)\le C_0\rho$ by \cref{lem:locality}(a). If $x_0$ lies on the flat side in $H_i$, then $\xi(x_0)\ge\rho$, the ball $\overline B(x_0,\rho)$ lies in $\{\xi\ge0\}=\{\ell_i\ge\ell_j\}$, and $f=\max(\ell_i,\ell_j)=\ell_i$ there.

(b) In the coordinates $(\xi,\eta)$ the curve $\Gamma_{ij}$ is the graph of a function of $\xi$ whose derivative is at most $\tan\frac\vartheta2$ in absolute value and whose second derivative is at most $\rho^{-1}\|\Psi''\|_\infty\tan\frac\vartheta2$. Let $C_\Gamma$ and $\kappa_0$ be the largest values of $1/\cos\frac\vartheta2$ and of $\|\Psi''\|_\infty\tan\frac\vartheta2$ over the ridge pairs. The parametrisation $\gamma$ of $\Gamma_{ij}$ by arclength then satisfies $|\gamma''|\le\kappa_0/\rho$ and $|\sigma-\sigma'|\le C_\Gamma|\xi-\xi'|\le C_\Gamma|\gamma(\sigma)-\gamma(\sigma')|$. Since $x-x'$ is the sum of $\gamma(\sigma)-\gamma(\sigma')$ and of the orthogonal vector $l-l'$, while $|z-z'|^2=(\sigma-\sigma')^2+|l-l'|^2$, the first two inequalities follow; so does the equality on a flat side, where $\gamma$ is affine. For the third inequality, $\langle\gamma'(t),\gamma'(\sigma)\rangle=1-\frac12|\gamma'(t)-\gamma'(\sigma)|^2\ge1-\kappa_0^2(t-\sigma)^2/(2\rho^2)$, and integration over $t$ between $\sigma$ and $\sigma'$ gives
\[
 |\gamma(\sigma')-\gamma(\sigma)|\ \ge\ |\sigma'-\sigma|\Big(1-\frac{\kappa_0^2(\sigma'-\sigma)^2}{6\rho^2}\Big).
\]
Let $\mathsf q=\kappa_0^2|z-z'|^2/(6\rho^2)$. If $\mathsf q\ge1$ there is nothing to prove. Otherwise $|\gamma(\sigma')-\gamma(\sigma)|\ge(1-\mathsf q)|\sigma'-\sigma|$, hence $|x-x'|^2\ge(1-\mathsf q)^2\big((\sigma-\sigma')^2+|l-l'|^2\big)$, which is the claim.

(c) By \cref{prop:recovery}(b) the body $K_\rho=x_{\rm in}+\lambda_\rho(P_\rho-x_{\rm in})$ belongs to $\cK_{A,v_0}$, and $1\le\lambda_\rho\le2$ by \cref{lem:areavol}, because $\rho\le\frac12r_{\rm in}$. \Cref{lem:p3-geometry}(b) applies to $K_\rho$. The similarity $x\mapsto x_{\rm in}+\lambda_\rho(x-x_{\rm in})$ maps $M_\rho\cap B(x,r)$ onto the part of $\partial K_\rho$ in a ball of radius $\lambda_\rho r$ with centre on $\partial K_\rho$ and multiplies areas by $\lambda_\rho^3$. So the two bounds of that lemma hold, with other constants, for the balls with centres on $M_\rho$ and radii $r$ such that $\lambda_\rho r$ is at most its diameter bound $D_0$. A ball $B(y,r)$ that meets $M_\rho$ lies in a ball of radius $2r$ with centre on $M_\rho$, and for the larger radii the upper bound is trivial, the area of $M_\rho$ being at most $A$. The lower bound is used with radii $r\le r_{\rm in}$ only; for these $\lambda_\rho r\le\lambda_\rho\diam P_\rho=\diam K_\rho\le D_0$, because $P_\rho$ contains a ball of radius $\frac12r_{\rm in}$. For $r\ge D_P$ the bounds for the sets $S_r$ are trivial, the area of $M_\rho$ being at most $A$. Let $r<D_P$. The part of a line in $B(x_{\rm in},2D_P)$ is covered by at most $4D_P/r+1$ balls of radius $r$, and the part of a plane by at most $C(D_P/r)^2$ such balls; the concentric balls of radius $2r$ cover $S_r$, and each meets $M_\rho$ in a set of area at most $C(2r)^3$. Finally the balls $B(x,t/2)$, $x\in X\cap S$, are disjoint, lie in $S_t$, and each meets $M_\rho$ in a set of area at least $c(t/2)^3$.

(d) Let $y\in F_k$ with $\dist(y,\Sigma_2)>C_0\rho$. Then $f(y)=0\le f_\rho(y)$. If $I_\rho(y)$ had at least two elements, then $\dist(y,\Sigma_2)\le C_0\rho$ by \cref{lem:locality}(a). So $I_\rho(y)$ consists of one index $k'$, and $f_\rho(y)=\ell_{k'}(y)=f(y)=0$. Thus $y\in M_\rho$.

Let $C_{\rm f}=2+8D_P/r_{\rm in}$, and recall that $P_\rho\subset P\subset\{\ell_k\le0\}$ and that $P_\rho$ contains the ball $B(x_{\rm in},r_{\rm in}/2)$, by \cref{lem:mollify}(b). Let $H_k\cap\overline B(x,C_{\rm f}r)\subset P_\rho$, and let $y\in P_\rho\cap B(x,2r)$ with $\mathsf t:=-\ell_k(y)>0$. Then $\mathsf t<2r\le r_{\rm in}/4$, while $\mathsf t_o:=-\ell_k(x_{\rm in})\ge r_{\rm in}$. The point $y^*=y+\frac{\mathsf t}{\mathsf t_o-\mathsf t}(y-x_{\rm in})$ lies in $H_k$, and $|y^*-x|<2r+2r\,D_P/(\frac34r_{\rm in})\le C_{\rm f}r$; so $y^*\in P_\rho$. As $y=(1-\mathsf q)y^*+\mathsf q\,x_{\rm in}$ with $\mathsf q=\mathsf t/\mathsf t_o\in(0,1)$, the ball $B(y,\mathsf q\,r_{\rm in}/2)$ lies in $P_\rho$, and $y\notin M_\rho$. Hence $M_\rho\cap B(x,2r)\subset H_k$. Conversely $H_k\cap B(x,2r)\subset P_\rho\cap\{\ell_k=0\}\subset M_\rho$.

Finally let $y\in H_k\cap\overline B(x,C_{\rm f}r)$ with $y\notin P_\rho$. Note that $x\in P\cap H_k=F_k$. If $y\notin P$, the segment from $x$ to $y$ in $H_k$ meets the relative boundary of $F_k$, which lies in $\Sigma_2$; so $\dist(x,\Sigma_2)\le C_{\rm f}r$. If $y\in P$, then $f_\rho(y)>0\ge f(y)$, so $I_\rho(y)$ has at least two elements as in (a), and $\dist(y,\Sigma_2)\le C_0\rho$ by \cref{lem:locality}(a). In both cases $\dist(x,\Sigma_2)\le C_{\rm f}r+C_0\rho$.
\end{proof}

\subsection{The sites}
Let $0<\rho\le\rho_3$ and $0<h\le c_*\rho$, where $c_*\in(0,1]$ is a small constant, depending only on $P$ and $\chi$, which is fixed in the course of this subsection; let $\eps=h/\rho$. Let $O'_\rho=\{x\in M_\rho:\dist(x,\Sigma_1)>C_{\rm t}\rho\}$; its complement in $M_\rho$ is the \emph{trim}.

\paragraph{Lattices} By \cref{lem:facetclasses} there are classes $c_k$ of oriented isometries $\R^3\to V_k$ modulo $G_3$, one for each facet, with $u_{F_iF_j}c_j=c_i$ for every ridge pair. Fix $Q_k\in c_k$ and points $a_k\in H_k$, and let $\Lambda_k=Q_kL_3\subset V_k$. As $u_{F_iF_j}Q_j\in Q_iG_3$ and $G_3$ preserves $L_3$, we have $u_{F_iF_j}\Lambda_j=\Lambda_i$, and by \eqref{eq:p3-devunfold}
\[
 \Lambda_{ij}:=\mathsf D_j\Lambda_j=\mathsf D_i\Lambda_i\subset\R\times L_{ij}
\]
for every ridge pair. This is the only place where the compatibility of $P$ enters. Recall that $L_3$ has the least distance $b_3=2^{1/6}$ (\cref{lem:lattices}), and let $\varrho_{\rm c}$ be its covering radius.

\paragraph{Label maps} For a ridge pair $(i,j)$ let $\mathsf a_-=\zeta^{(j)}_{ij}(a_j)$ and $\mathsf a_+=\zeta^{(i)}_{ij}(a_i)$, choose $\delta=\delta_{ij}\in\mathsf a_+-\mathsf a_-+h\Lambda_{ij}$ with $|\delta|\le\varrho_{\rm c}h$, and put, for $z=(\sigma,l)\in\R\times L_{ij}$,
\[
 \mathsf F_{ij}(z)=z-\mathsf a_--\theta(\sigma/\mathsf w_{ij})\,\delta,\qquad\theta(t)=\min\{1,\max\{0,t\}\}.
\]
As $\mathsf w_{ij}\ge2\rho$, the map $z\mapsto\theta(\sigma/\mathsf w_{ij})\delta$ has the Lipschitz constant $|\delta|/\mathsf w_{ij}\le\eps_0:=\frac12\varrho_{\rm c}\eps$, and we require $\eps_0\le\frac18$. So $\mathsf F_{ij}$ is a homeomorphism of $\R\times L_{ij}$ with
\begin{equation}\label{eq:p3-Flip}
 (1-\eps_0)|z-z'|\le|\mathsf F_{ij}(z)-\mathsf F_{ij}(z')|\le(1+\eps_0)|z-z'| .
\end{equation}
On $\{\sigma\le0\}$ it is the translation by $-\mathsf a_-$, and on $\{\sigma\ge\mathsf w_{ij}\}$ the translation by $-\mathsf a_--\delta$, which differs from $-\mathsf a_+$ by an element of $h\Lambda_{ij}$. On $\{0<\sigma<\mathsf w_{ij}\}$ it is affine with the linear part $B_{ij}=I-\mathsf w_{ij}^{-1}\,\delta\otimes e_\sigma$, for which
\begin{equation}\label{eq:p3-Bij}
 \det B_{ij}=1-\frac{\delta\cdot e_\sigma}{\mathsf w_{ij}},\qquad B_{ij}^{-1}=I+E_{ij},\qquad E_{ij}=\frac{\delta\otimes e_\sigma}{\mathsf w_{ij}\det B_{ij}},\qquad\tr E_{ij}=\frac1{\det B_{ij}}-1 ,
\end{equation}
and $|E_{ij}|\le2\eps_0$, $|\tr E_{ij}|\le2\eps_0$.

\paragraph{Charts and sites} Let $x_0\in O'_\rho$. By \cref{lem:p3-rcharts}(a) the set $I_{2\rho}(x_0)$ is $\{i\}$ or consists of the indices of a ridge pair $(i,j)$. The \emph{chart at $x_0$} consists, in the first case, of the surface $\mathcal C=H_i$, the map $\varphi(x)=x-a_i$ of $H_i$ onto $V_i$ and the lattice $\Lambda=\Lambda_i$; in the second case of $\mathcal C=\mathcal C_{ij}$, the map $\varphi=\mathsf F_{ij}\circ\zeta_{ij}$ of $\mathcal C_{ij}$ onto $\R\times L_{ij}$ and $\Lambda=\Lambda_{ij}$. In both cases $\varphi$ is a bijection of $\mathcal C$ onto a Euclidean three-space, $\Lambda$ is the image of $L_3$ under a linear isometry onto that space, and $M_\rho\cap B(x_0,\rho)=\mathcal C\cap B(x_0,\rho)$. The set of the \emph{sites} is
\[
 X^0=\big\{x\in O'_\rho:\ \varphi_x(x)\in h\Lambda_x\big\},
\]
where $\varphi_x$ and $\Lambda_x$ belong to the chart at $x$. A site is \emph{curved} if its chart surface is a cylinder and the site lies in the curved part. For a curved site with the ridge pair $(i,j)$ let $B(x)=B_{ij}$ and $E(x)=E_{ij}$; for all other sites $B(x)=I$ and $E(x)=0$. Let $\mathsf v(x)=1/\det B(x)$, so that $\tr E(x)=\mathsf v(x)-1$.
\begin{lemma}[The sites \stR]\label{lem:p3-rsites}
Let $0<\rho\le\rho_3$ and $0<h\le c_*\rho$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $x_0,x_1\in O'_\rho$, with the charts $(\mathcal C_0,\varphi_0,\Lambda_0)$ and $(\mathcal C_1,\varphi_1,\Lambda_1)$, and suppose that $W=M_\rho\cap B(x_0,\rho)\cap B(x_1,\rho)$ is not empty. There is an isometry $\mathcal U$ of the Euclidean space of the first chart onto that of the second with $\mathcal U(h\Lambda_0)=h\Lambda_1$ and $\varphi_1=\mathcal U\circ\varphi_0$ on $W$. Consequently
\[
 X^0\cap B(x_0,\rho)=\big\{x\in O'_\rho\cap B(x_0,\rho):\ \varphi_0(x)\in h\Lambda_0\big\}.
\]
Moreover, a point $x\in O'_\rho\cap H_k$ is not in the curved part of its chart surface, and it is a site if and only if $x-a_k\in h\Lambda_k$.
\item Two distinct sites are at distance at least $h$.
\item $|\mathsf v(x)-1|\le C\eps$ for every site, at most $C\rho h^{-3}$ sites are curved, and
\begin{equation}\label{eq:p3-rec-vol0}
 \Big|h^3\sum_{x\in X^0}\mathsf v(x)-\HH^3(M_\rho)\Big|\le C\big(\rho^2+\eps h\big).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We first record the form of the chart maps on the flat parts. Let $(\mathcal C,\varphi,\Lambda)$ be a chart and $k$ an index such that either $\mathcal C=H_k$, or $\mathcal C$ is a cylinder one of whose flat sides lies in $H_k$. On $H_k$, respectively on that flat side,
\begin{equation}\label{eq:p3-flatform}
 \varphi(x)=\mathsf D(x-a_k)+h\mu,
\end{equation}
where $\mathsf D$ is a linear isometry of $V_k$ onto the space of the chart with $\mathsf D\Lambda_k=\Lambda$, and $\mu\in\Lambda$. Indeed, for $\mathcal C=H_k$ this holds with $\mathsf D=\mathrm{id}$ and $\mu=0$. For a cylinder $\mathcal C_{ij}$ and $k=j$ we have $\varphi(x)=\zeta^{(j)}_{ij}(x)-\mathsf a_-=\mathsf D_j(x-a_j)$ on the flat side in $H_j$; and for $k=i$, $\varphi(x)=\zeta^{(i)}_{ij}(x)-\mathsf a_--\delta=\mathsf D_i(x-a_i)+(\mathsf a_+-\mathsf a_--\delta)$ on the flat side in $H_i$, where $\mathsf a_+-\mathsf a_--\delta\in h\Lambda_{ij}$.

Let $I_0=I_{2\rho}(x_0)$ and $I_1=I_{2\rho}(x_1)$. If $I_0=I_1$, the two charts coincide and $\mathcal U$ is the identity. Let $I_0\ne I_1$, and let $x\in W$. The ball $\overline B(x,\rho)$ lies in $\overline B(x_0,2\rho)\cap\overline B(x_1,2\rho)$, so $f=\max_{I_0}\ell_k=\max_{I_1}\ell_k$ on it, by \cref{lem:p3-rcharts}(a). The ball is the union of the finitely many closed sets $\{f=\ell_k\}$, $k\in I_0$, hence of those among them which have interior points. If $f=\ell_k$ on an open subset of the ball, then $\max_{I_1}\ell_{k'}=\ell_k$ there, so $\ell_{k'}=\ell_k$ on a smaller open set for some $k'\in I_1$, and $k=k'\in I_1$ because different facets have different hyperplanes. Thus $f=\max_{I_0\cap I_1}\ell_k$ on $\overline B(x,\rho)$. As $I_0$ and $I_1$ are different and have at most two elements, $I_0\cap I_1$ consists of one index $k$, the same for all $x\in W$, and $f=\ell_k$ on $\overline B(x,\rho)$. Consequently $f_\rho(x)=\ell_k(x)$, so $x\in H_k$; and if $\mathcal C_0$ is a cylinder, with $I_0=\{k,k'\}$, then $\ell_k\ge\ell_{k'}$ on $\overline B(x,\rho)$, so that $x$ has at least the distance $\rho$ from the hyperplane $\{\ell_k=\ell_{k'}\}$ and lies on the flat side of $\mathcal C_0$ in $H_k$. The same holds for $\mathcal C_1$. By \eqref{eq:p3-flatform}, $\varphi_0=\mathsf D^0(\cdot-a_k)+h\mu^0$ and $\varphi_1=\mathsf D^1(\cdot-a_k)+h\mu^1$ on $W$, and the assertion holds with $\mathcal U(v)=\mathsf D^1(\mathsf D^0)^{-1}(v-h\mu^0)+h\mu^1$.

For the consequence let $x\in O'_\rho\cap B(x_0,\rho)$ and apply the first part with $x_1=x$; as $x\in W$, we have $\varphi_x(x)\in h\Lambda_x$ if and only if $\varphi_0(x)\in h\Lambda_0$.

Finally let $x\in O'_\rho\cap H_k$. Then $\ell_k(x)=0$ and $f(x)\le f_\rho(x)=0$, so $f(x)=\ell_k(x)=0$. On the curved part of a cylinder chart $f=\max(\ell_i,\ell_j)<0$; so $x$ is not in the curved part. Hence the chart surface at $x$ is a hyperplane $H_i$, with $f=\ell_i$ on $\overline B(x,2\rho)$, or a cylinder with $x$ on its flat side in some $H_i$, with $f=\ell_i$ on $\overline B(x,\rho)$ (\cref{lem:p3-rcharts}(a)). In both cases the affine function $\ell_k-\ell_i$ is nonpositive on a ball about $x$ and vanishes at $x$; so it vanishes identically, and $i=k$. By \eqref{eq:p3-flatform}, $\varphi_x(x)\in h\Lambda_x$ if and only if $x-a_k\in h\Lambda_k$.

(b) Let $x\ne x'$ be sites with $|x-x'|<h$, and $(\mathcal C,\varphi,\Lambda)$ the chart at $x$. By (a), $\varphi(x')\in h\Lambda$, and $\varphi(x')\ne\varphi(x)$; so $|\varphi(x)-\varphi(x')|\ge b_3h$. If $\mathcal C$ is a hyperplane, $|x-x'|=|\varphi(x)-\varphi(x')|$, a contradiction. If $\mathcal C=\mathcal C_{ij}$, let $z,z'$ be the developments; by \cref{lem:p3-rcharts}(b), $|z-z'|\le C_\Gamma h$ and $|x-x'|\ge(1-\kappa_0^2C_\Gamma^2\eps^2/6)|z-z'|$, while $|z-z'|\ge(1+\eps_0)^{-1}b_3h$ by \eqref{eq:p3-Flip}. As $b_3>1$, this contradicts $|x-x'|<h$ if $c_*$ is small.

(c) The first assertion follows from \eqref{eq:p3-Bij}. A curved site lies within $C_0\rho$ of $\Sigma_2$ by \cref{lem:p3-rcharts}(a), and $\Sigma_2$ lies in $B(x_{\rm in},2D_P)$ and in the union of the planes of the ridges. By (b) and \cref{lem:p3-rcharts}(c) the number of the curved sites is at most $Ch^{-3}\HH^3(M_\rho\cap(\Sigma_2)_{C_0\rho+h})\le C\rho h^{-3}$.

For \eqref{eq:p3-rec-vol0} we use tiles. For a lattice $\Lambda$ which is the image of $L_3$ under a linear isometry let $\mathcal V_\Lambda$ be the closed Voronoi cell of the origin with respect to $h\Lambda$. It lies in the ball of radius $\varrho_{\rm c}h$ and has the volume $h^3$; its translates by the elements of $h\Lambda$ cover the space, two different translates meet in a null set, and an isometry $\mathcal U$ with $\mathcal U(h\Lambda)=h\Lambda'$ maps the translates of $\mathcal V_\Lambda$ onto those of $\mathcal V_{\Lambda'}$. For a site $x$ with the chart $(\mathcal C,\varphi,\Lambda)$ the \emph{tile} is
\[
 \mathsf V(x)=\big\{y\in\mathcal C:\ \varphi(y)-\varphi(x)\in\mathcal V_\Lambda\big\}.
\]
By \eqref{eq:p3-Flip} and \cref{lem:p3-rcharts}(b), $|y-x|\le(1-\eps_0)^{-1}|\varphi(y)-\varphi(x)|<2\varrho_{\rm c}h$ for $y\in\mathsf V(x)$. We require $8\varrho_{\rm c}c_*\le1$; then $\mathsf V(x)\subset B(x,\rho/4)$, and in particular $\mathsf V(x)\subset M_\rho$.

\emph{Volume of a tile.} If $\mathcal C$ is a hyperplane, $\HH^3(\mathsf V(x))=h^3=h^3\mathsf v(x)$. Let $\mathcal C=\mathcal C_{ij}$ and $z=\zeta_{ij}(x)$. The development preserves the measure, so $\HH^3(\mathsf V(x))$ is the Lebesgue measure of $\mathsf F_{ij}^{-1}(\varphi(x)+\mathcal V_\Lambda)$, a subset of $B(z,2\varrho_{\rm c}h)$. The map $\mathsf F_{ij}^{-1}$ is piecewise affine, with the Jacobian determinant $1$ on the images of $\{\sigma<0\}$ and $\{\sigma>\mathsf w_{ij}\}$ and $1/\det B_{ij}$ on the image of $\{0<\sigma<\mathsf w_{ij}\}$. Hence $|\HH^3(\mathsf V(x))-h^3\mathsf v(x)|\le2\eps_0h^3$ in all cases, and $\HH^3(\mathsf V(x))=h^3\mathsf v(x)$ unless $z$ is within $2\varrho_{\rm c}h$ of one of the planes $\{\sigma=0\}$ and $\{\sigma=\mathsf w_{ij}\}$. In the exceptional case let $x''\in\mathcal C_{ij}$ be the point whose development is the point of that plane nearest to $z$; then $|x''-x|<2\varrho_{\rm c}h$ and $|\xi(x'')|=\rho$. So $x$ lies within $2\varrho_{\rm c}h$ of the set $\Pi$ of the points of $B(x_{\rm in},2D_P)$ which lie in one of the two-dimensional planes $\mathcal C_{ij}\cap\{\xi=\pm\rho\}$ of the ridge pairs. By (b) and \cref{lem:p3-rcharts}(c) the number of the exceptional sites is at most $Ch^{-3}\HH^3(M_\rho\cap\Pi_{(2\varrho_{\rm c}+1)h})\le Ch^{-2}$. Therefore
\begin{equation}\label{eq:p3-tilevol}
 \sum_{x\in X^0}\big|\HH^3(\mathsf V(x))-h^3\mathsf v(x)\big|\le C\eps h .
\end{equation}
\emph{Two tiles meet in a null set.} Let $x\ne x'$ be sites whose tiles meet. Then $|x-x'|<4\varrho_{\rm c}h\le\rho/2$, and both tiles lie in $W=M_\rho\cap B(x,\rho)\cap B(x',\rho)$. By (a), $\varphi_{x'}=\mathcal U\circ\varphi_x$ on $W$ with $\mathcal U(h\Lambda_x)=h\Lambda_{x'}$. So $\mathsf V(x')$ is the set of the points $y\in W$ with $\varphi_x(y)-\varphi_x(x')\in\mathcal V_{\Lambda_x}$, where $\varphi_x(x')$ is a point of $h\Lambda_x$ different from $\varphi_x(x)$. The map $\varphi_x$ takes $\mathsf V(x)\cap\mathsf V(x')$ into the intersection of two different translates of $\mathcal V_{\Lambda_x}$, a null set, and its inverse is Lipschitz for the metric of $\mathcal C$; so $\HH^3(\mathsf V(x)\cap\mathsf V(x'))=0$.

\emph{The tiles cover.} Let $y\in M_\rho$ with $\dist(y,\Sigma_1)>C_{\rm t}\rho+2\varrho_{\rm c}h$, and $(\mathcal C,\varphi,\Lambda)$ the chart at $y$. Choose $\lambda\in h\Lambda$ with $\varphi(y)\in\lambda+\mathcal V_\Lambda$ and let $x=\varphi^{-1}(\lambda)$. As above $|x-y|<2\varrho_{\rm c}h<\rho$, so $x\in\mathcal C\cap B(y,\rho)\subset M_\rho$; moreover $x\in O'_\rho$, and $x$ is a site by (a). By (a) for the charts at $y$ and at $x$, $\varphi_x(y)-\varphi_x(x)$ is the image of $\varphi(y)-\lambda$ under the linear part of the corresponding isometry, a point of $\mathcal V_{\Lambda_x}$. So $y\in\mathsf V(x)$.

The tiles lie in $M_\rho$, meet in null sets and cover the complement of $(\Sigma_1)_{C_{\rm t}\rho+3\varrho_{\rm c}h}$ in $M_\rho$. As $\Sigma_1$ lies in the union of the lines of the edges, $|\sum_x\HH^3(\mathsf V(x))-\HH^3(M_\rho)|\le C\rho^2$ by \cref{lem:p3-rcharts}(c). With \eqref{eq:p3-tilevol} this proves \eqref{eq:p3-rec-vol0}.
\end{proof}

\subsection{The recovery}
\begin{proposition}[Recovery at every count \stR]\label{prop:p3-recovery}
Let $P\in\cK_{A,v_0}$ be a compatible polytope in $\R^4$ and $s>4$. There are convex bodies $K_N\in\cK^\infty_{A,v_0}$ with $K_N\to P$ and sets $X_N\subset\partial K_N$ of exactly $N$ points such that, with chords and $h=(A/N)^{1/3}$,
\[
 h^2\,\big|h^sE_s(X_N)-NZ_{3,s}\big|\longrightarrow0 .
\]
In particular $\limsup_ND_N(K_N)\le0$.
\end{proposition}
\begin{proof}
\emph{Step 0: reduction and parameters.} It suffices to construct $K_N$ and $X_N$ for large $N$; for the other $N$ take any body of $\cK^\infty_{A,v_0}$ and any $N$ points of its boundary. In this proof the spacing $(A/N)^{1/3}$ of the statement is called $h_0$, and $h$ is the spacing on the rounded polytope defined below. For large $N$ let $h_0=(A/N)^{1/3}$ and $\rho=h_0^{2/3}$. By \cref{prop:recovery}(b) the body
\[
 K_N=x_{\rm in}+\lambda_\rho(P_\rho-x_{\rm in}),\qquad\lambda_\rho=\big(A/\HH^3(M_\rho)\big)^{1/3},
\]
belongs to $\cK^\infty_{A,v_0}$, and $K_N\to P$; moreover $\lambda_\rho\to1$ by \cref{lem:areavol}. Let $h=h_0/\lambda_\rho$, so that $Nh^3=\HH^3(M_\rho)$. For a set $X\subset M_\rho$ of $N$ points the set $X_N=x_{\rm in}+\lambda_\rho(X-x_{\rm in})\subset\partial K_N$ satisfies $h_0^sE_s(X_N)=h^sE_s(X)$. So it suffices to find, for all large $N$, sets $X\subset M_\rho$ of $N$ points with
\begin{equation}\label{eq:p3-rec-goal}
 h^2\,\big|h^sE_s(X)-NZ\big|\longrightarrow0,\qquad Z=Z_{3,s} .
\end{equation}
Let $p=p_{3,s}$, $\eps=h/\rho$ and $\mathsf L=h^{1/6}$. As $N\to\infty$ we have $\rho h^{-2/3}\to1$, hence
\[
 \eps\to0,\qquad\frac{\rho^2}h\to0,\qquad\mathsf L\to0,\qquad\frac h{\mathsf L^3}=h^{1/2}\to0 .
\]
All statements are for large $N$; in particular $\rho\le\rho_3$ and $h\le c_*\rho$, and we use the sites $X^0\subset M_\rho$ of the preceding subsection with their charts, the matrices $E(x)$ and the numbers $\mathsf v(x)$. Constants may now depend on $s$ as well.

\emph{Step 1: the cube and the count.} Fix a point $q_1$ in the relative interior of $F_1$ and a number $r_1\in(0,r_{\rm in}/8]$ such that $\overline B(q_1,3r_1)$ does not meet $\Sigma_2$ and $H_1\cap\overline B(q_1,3r_1)\subset F_1$. Let $\Delta_1=H_1\cap\overline B(q_1,2r_1)$. For large $N$ we have $\Delta_1\subset M_\rho\cap O'_\rho$ by \cref{lem:p3-rcharts}(d), hence $X^0\cap\Delta_1=(a_1+h\Lambda_1)\cap\Delta_1$ by \cref{lem:p3-rsites}(a), and
\begin{equation}\label{eq:p3-rec-flat1}
 M_\rho\cap B(x,2r)=H_1\cap B(x,2r)\qquad\text{for }x\in H_1\cap\overline B(q_1,r_1),\ 0<r\le r_1/C_{\rm f} ,
\end{equation}
again by \cref{lem:p3-rcharts}(d), because $H_1\cap\overline B(x,C_{\rm f}r)\subset\Delta_1\subset P_\rho$.

Let $\mathsf Q\subset H_1$ be the closed cube with centre $q_1$ and side $\mathsf L$, with edges in fixed directions, and $\mathsf Q^-$ the concentric cube of side $\mathsf L-4h$; for large $N$, $\mathsf Q\subset B(q_1,r_1)$. Let $\mathsf M=\#X^0$ and $n_0=\#(X^0\cap\mathsf Q)$. The Voronoi cells of the points of $(a_1+h\Lambda_1)\cap\mathsf Q$ in $H_1$ cover the points of $\mathsf Q$ at distance more than $\varrho_{\rm c}h$ from its boundary and lie in the $\varrho_{\rm c}h$-neighbourhood of $\mathsf Q$; so $|h^3n_0-\mathsf L^3|\le C\mathsf L^2h$. By \cref{lem:p3-rsites}(c), $|\sum_{x\in X^0}(\mathsf v(x)-1)|\le C\eps\cdot\rho h^{-3}=Ch^{-2}$, and with \eqref{eq:p3-rec-vol0} and $Nh^3=\HH^3(M_\rho)$,
\[
 |\mathsf M-N|\le h^{-3}\Big|h^3\sum_{x\in X^0}\mathsf v(x)-\HH^3(M_\rho)\Big|+Ch^{-2}\le Ch^{-2} .
\]
Let $n_*=n_0+N-\mathsf M$. Then $n_*=\mathsf L^3h^{-3}(1+\mathsf e_*)$ with $|\mathsf e_*|\le C(h/\mathsf L+h/\mathsf L^3)\le Ch^{1/2}$; in particular $n_*>0$. Let
\[
 \mathsf b=\Big(\frac{\mathsf L^3}{h^3n_*}\Big)^{1/3},\qquad X^{\mathsf Q}=(q_1+\mathsf bh\Lambda_1)\cap\mathsf Q^-,\qquad X^1=(X^0\setminus\mathsf Q)\cup X^{\mathsf Q},
\]
$n'=\#X^{\mathsf Q}$ and $\mathsf M'=\#X^1=\mathsf M-n_0+n'$. Then $|\mathsf b-1|\le Ch^{1/2}$, and as before $|(\mathsf bh)^3n'-(\mathsf L-4h)^3|\le C\mathsf L^2h$; so $|n'-n_*|\le C\mathsf L^2h^{-2}$. For $x\in X^{\mathsf Q}$ let the chart be that of the hyperplane $H_1$, with the lattice $\Lambda_1$, and
\[
 E(x)=(\mathsf b-1)I,\qquad\mathsf v(x)=\mathsf b^3 .
\]
Then $h^3\sum_{X^{\mathsf Q}}\mathsf v=(\mathsf bh)^3n'$ and $h^3\sum_{X^0\cap\mathsf Q}\mathsf v=h^3n_0$ both differ from $\mathsf L^3$ by at most $C\mathsf L^2h$, and we obtain from \eqref{eq:p3-rec-vol0}
\begin{equation}\label{eq:p3-rec-count}
 |\mathsf M'-N|\le C\,\mathsf L^2h^{-2},\qquad\Big|h^3\sum_{x\in X^1}\mathsf v(x)-\HH^3(M_\rho)\Big|\le C\big(\rho^2+\eps h+\mathsf L^2h\big).
\end{equation}
The points of $X^1$ have mutual distances at least $h$. For $X^0$ this is \cref{lem:p3-rsites}(b), and the points of $X^{\mathsf Q}$ have mutual distances at least $\mathsf bb_3h\ge h$, as $b_3>1$ and $\mathsf b\to1$. A point of $X^0\setminus\mathsf Q$ within $2h$ of a point of $\mathsf Q^-$ would lie in $H_1$ by \eqref{eq:p3-rec-flat1}, hence in $H_1\setminus\mathsf Q$, whose distance from $\mathsf Q^-$ is $2h$; so there is none. In particular $\mathsf M'\le Ch^{-3}$, by \cref{lem:p3-rcharts}(c).

\emph{Step 2: rows and bands.} For $x\in X^1$ let
\[
 R(x)=\sum_{x'\in X^1\setminus\{x\}}\Big(\frac{|x-x'|}h\Big)^{-s},\qquad\mathsf A(x)=\sum_{\mu\in\Lambda_x\setminus\{0\}}\big|(I+E(x))\mu\big|^{-s},
\]
the \emph{row} and the \emph{affine row} of $x$; here $\Lambda_x$ is the lattice of the chart at $x$. Thus $h^sE_s(X^1)=\sum_{x\in X^1}R(x)$. Fix $\psi\in C_c^\infty((\frac12,2))$ with $\psi\ge0$ and $\sum_{k\in\Z}\psi(2^{-k}t)=1$ for $t>0$. For a power $D$ of two let $W_D(t)=t^{-s}\psi(t/D)$; then $\sum_DW_D(t)=t^{-s}$, $W_D$ vanishes outside $(\frac12D,2D)$, and $|W_D|\le CD^{-s}$, $|W_D'|\le CD^{-s-1}$. Let $R^D(x)$ and $\mathsf A^D(x)$ be defined like $R(x)$ and $\mathsf A(x)$ with $W_D$ in place of $t\mapsto t^{-s}$. The distances of the points of $X^1$ are at least $h$, and the numbers $|(I+E(x))\mu|$ are at least $1$ for large $N$, because $b_3>1$ and $E(x)\to0$ uniformly; so only $D\ge1$ occurs, $R=\sum_{D\ge1}R^D$ and $\mathsf A=\sum_{D\ge1}\mathsf A^D$. Write $\mathsf d=Dh$. A ball of radius $r\ge h$ contains at most $C(r/h)^3$ points of $X^1$ (\cref{lem:p3-rcharts}(c)), and at most $CD^3$ points $\mu$ have $|(I+E(x))\mu|<2D$; hence
\begin{equation}\label{eq:p3-rec-band}
 0\le R^D(x)\le CD^{3-s},\qquad0\le\mathsf A^D(x)\le CD^{3-s} .
\end{equation}
Let $c_0=1/(4C_\Gamma)$. We shall prove that for every $D\ge1$
\begin{equation}\label{eq:p3-rec-bands}
 \sum_{x\in X^1}\big|R^D(x)-\mathsf A^D(x)\big|\le\frac C{h^2}\,\beta_D,\qquad
 \beta_D=\begin{cases}\eps D^{5-s}+(\eps+\mathsf L^2+\rho^2)D^{4-s}+\dfrac{\rho^2}h\,D^{3-s}&\text{if }\mathsf d\le c_0\rho,\\[6pt] D^{4-s}&\text{if }\mathsf d>c_0\rho .\end{cases}
\end{equation}
\emph{Step 3: the near bands, $\mathsf d\le c_0\rho$.} Let $\mathsf K_D$ be the set of the points $x\in X^1$ of one of the following three kinds: $x$ is at distance less than $3\mathsf d$ from the trim; $x\notin\mathsf Q$ and $x$ is at distance less than $3\mathsf d$ from $\mathsf Q$; $x\in X^{\mathsf Q}$ and $x$ is at distance less than $3\mathsf d$ from $H_1\setminus\mathsf Q^-$. The points of the first kind lie within $(C_{\rm t}+1)\rho$ of $\Sigma_1$, so their number is at most $Ch^{-3}\rho^2$ by \cref{lem:p3-rcharts}(c). Those of the other two kinds lie in $H_1$, by \eqref{eq:p3-rec-flat1}; in this step \eqref{eq:p3-rec-flat1} is used with radii at most $2\mathsf d$, which is admissible for large $N$, uniformly in $D$, because $\mathsf d\le c_0\rho\to0$. These points are at distance less than $3\mathsf d+2h$ from the boundary of $\mathsf Q$ in $H_1$, and their mutual distances are at least $h$. So the balls of radius $h/2$ about them in $H_1$ are disjoint and lie in the set of the points of $H_1$ at distance less than $\mathsf r=3\mathsf d+3h$ from the boundary of the cube $\mathsf Q$, whose side is $\mathsf L$; the three-dimensional volume of this set is at most $(\mathsf L+2\mathsf r)^3-\max\{\mathsf L-2\mathsf r,0\}^3\le C(\mathsf L^2\mathsf r+\mathsf r^3)$. Hence their number is at most $Ch^{-3}(\mathsf L^2\mathsf d+\mathsf d^3)$, as $\mathsf d\ge h$. By \eqref{eq:p3-rec-band},
\[
 \sum_{x\in\mathsf K_D}\big|R^D(x)-\mathsf A^D(x)\big|\le\frac C{h^3}\big(\rho^2+\mathsf L^2\mathsf d+\mathsf d^3\big)D^{3-s}\le\frac C{h^2}\Big(\frac{\rho^2}h\,D^{3-s}+(\mathsf L^2+\rho^2)D^{4-s}\Big).
\]
Let $x\in X^1\setminus\mathsf K_D$. If $x\in X^{\mathsf Q}$, then $M_\rho\cap B(x,3\mathsf d)=H_1\cap B(x,3\mathsf d)\subset\mathsf Q^-$ by \eqref{eq:p3-rec-flat1}, so the points of $X^1$ in $B(x,2\mathsf d)$ are those of the lattice $q_1+\mathsf bh\Lambda_1$, and $R^D(x)=\sum_{\mu\in\Lambda_1\setminus\{0\}}W_D(\mathsf b|\mu|)=\mathsf A^D(x)$. Let $x\in X^0\setminus\mathsf Q$, with the chart $(\mathcal C,\varphi,\Lambda)$. The ball $B(x,3\mathsf d)$ meets neither the trim nor $\mathsf Q$, and $3\mathsf d<\rho$; so by \cref{lem:p3-rsites}(a)
\begin{equation}\label{eq:p3-rec-local}
 X^1\cap B(x,3\mathsf d)=\big\{x'\in\mathcal C\cap B(x,3\mathsf d):\ \varphi(x')\in h\Lambda\big\}.
\end{equation}
If $\mathcal C$ is a hyperplane, this is a piece of a lattice isometric to $hL_3$ at its Euclidean distances, and $R^D(x)=\mathsf A^D(x)$. Let $\mathcal C=\mathcal C_{ij}$, $\zeta=\zeta_{ij}$, $\mathsf w=\mathsf w_{ij}$, $z=\zeta(x)=(\sigma,l)$, and $E=E(x)$. For $x'\in\mathcal C$ with $z'=\zeta(x')=(\sigma',l')$ let $\mu=(\varphi(x')-\varphi(x))/h$. From the definition of $\mathsf F_{ij}$,
\begin{equation}\label{eq:p3-rec-kappa}
 z'-z=h(I+E)\mu+\varkappa\,(I+E)\delta,\qquad|\varkappa|\le\frac{|\sigma'-\sigma|}{\mathsf w},
\end{equation}
and $\varkappa=0$ if $\sigma$ and $\sigma'$ lie in the same of the three sets $(-\infty,0]$, $(0,\mathsf w)$, $[\mathsf w,\infty)$, which form a partition of the line. Indeed, $h\mu=z'-z-(\theta(\sigma'/\mathsf w)-\theta(\sigma/\mathsf w))\delta$ and $(I+E)^{-1}(z'-z)=z'-z-\theta'\,\mathsf w^{-1}(\sigma'-\sigma)\delta$, where $\theta'=1$ if $0<\sigma<\mathsf w$ and $\theta'=0$ otherwise; so \eqref{eq:p3-rec-kappa} holds with $\varkappa=\theta(\sigma'/\mathsf w)-\theta(\sigma/\mathsf w)-\theta'(\sigma'-\sigma)/\mathsf w$, and the two properties of $\varkappa$ are checked case by case: if $\sigma$ and $\sigma'$ are both at most $0$, or both at least $\mathsf w$, then $\theta$ has the same value at $\sigma/\mathsf w$ and at $\sigma'/\mathsf w$, and $\theta'=0$; if both lie in $(0,\mathsf w)$, then $\theta(\sigma'/\mathsf w)-\theta(\sigma/\mathsf w)=(\sigma'-\sigma)/\mathsf w$ and $\theta'=1$. In general, if $\theta'=0$, then $|\varkappa|\le|\sigma'-\sigma|/\mathsf w$ because $\theta$ has the Lipschitz constant one; and if $\theta'=1$, then $\varkappa=\theta(\sigma'/\mathsf w)-\sigma'/\mathsf w$, whose modulus is the distance of $\sigma'/\mathsf w$ from the interval $[0,1]$, which contains $\sigma/\mathsf w$. A site with $\sigma\in\{0,\mathsf w\}$ is not curved, and for it $\varkappa$ need not vanish when $\sigma'$ lies in the open interval; this is why the middle set is open. As $|(I+E)\delta|\le(1+2\eps_0)\eps_0\mathsf w\le\frac5{32}\mathsf w$,
\begin{equation}\label{eq:p3-rec-reach}
 |z'-z|\le\tfrac{32}{27}\,h\,|(I+E)\mu| .
\end{equation}
The map $x'\mapsto\mu$ is a bijection of the set $\mathcal P$ of the points $x'\ne x$ of \eqref{eq:p3-rec-local} onto a subset of $\Lambda\setminus\{0\}$. This subset contains every $\mu$ with $|(I+E)\mu|<2D$: for such $\mu$ the point $x'=\varphi^{-1}(\varphi(x)+h\mu)$ of $\mathcal C$ has $|x'-x|\le|z'-z|<3\mathsf d$ by \eqref{eq:p3-rec-reach}, so it belongs to $\mathcal P$. And $\mathcal P$ contains all points $x'\in X^1$ with $|x'-x|<2\mathsf d$. Hence
\[
 R^D(x)-\mathsf A^D(x)=\sum_{x'\in\mathcal P}\Big(W_D\Big(\frac{|x'-x|}h\Big)-W_D\big(|(I+E)\mu|\big)\Big).
\]
For $x'\in\mathcal P$ we have $|z'-z|\le3C_\Gamma\mathsf d<\rho$ by \cref{lem:p3-rcharts}(b), and by that lemma and \eqref{eq:p3-rec-kappa}
\[
 \Big|\frac{|x'-x|}h-|(I+E)\mu|\Big|\le\frac{|z'-z|-|x'-x|}h+\frac{|\varkappa|\,|(I+E)\delta|}h\le C\Big(\frac{\mathsf d}\rho\Big)^2D\,\mathsf 1_1+C\eps D\,\mathsf 1_2 ,
\]
where $\mathsf 1_1=0$ if $x$ and $x'$ lie on the same flat side and $\mathsf 1_1=1$ otherwise, and $\mathsf 1_2=0$ if $\sigma$ and $\sigma'$ lie in the same of the three sets of the partition above and $\mathsf 1_2=1$ otherwise. The set $\mathcal P$ has at most $CD^3$ elements. With the bound for $W_D'$ we get
\begin{equation}\label{eq:p3-rec-near}
 \big|R^D(x)-\mathsf A^D(x)\big|\le CD^{3-s}\Big(\Big(\frac{\mathsf d}\rho\Big)^2\mathsf 1_{\rm cv}(x)+\eps\,\mathsf 1_{\rm se}(x)\Big),
\end{equation}
where $\mathsf 1_{\rm cv}(x)=1$ if $\mathsf 1_1=1$ for some $x'\in\mathcal P$, and $\mathsf 1_{\rm se}(x)=1$ if $\mathsf 1_2=1$ for some $x'\in\mathcal P$; both are zero otherwise.

Let $\mathsf 1_{\rm cv}(x)=1$, with the point $x'$. Either $x$ lies in the curved part, or the segment from $z$ to $z'$ contains points of $\{0<\sigma<\mathsf w\}$; these are developments of points of the curved part within $3C_\Gamma\mathsf d<\rho$ of $x$, which belong to $M_\rho\cap B(x,\rho)$. By \cref{lem:p3-rcharts}(a), $\dist(x,\Sigma_2)\le(C_0+1)\rho$, and by \cref{lem:p3-rcharts}(c) the number of these $x$ is at most $Ch^{-3}\rho$. Let $\mathsf 1_{\rm se}(x)=1$. Then the closed segment from $z$ to $z'$ meets one of the planes $\{\sigma=0\}$, $\{\sigma=\mathsf w\}$ in a point, possibly an end point, which is the development of a point of the set $\Pi$ of the proof of \cref{lem:p3-rsites}(c) within $3C_\Gamma\mathsf d$ of $x$. By \cref{lem:p3-rcharts}(c) the number of these $x$ is at most $Ch^{-3}\mathsf d$, as $\mathsf d\ge h$. Summing \eqref{eq:p3-rec-near},
\[
 \sum_{x\in X^1\setminus\mathsf K_D}\big|R^D(x)-\mathsf A^D(x)\big|\le CD^{3-s}\Big(\frac\rho{h^3}\,\frac{\mathsf d^2}{\rho^2}+\frac{\mathsf d}{h^3}\,\eps\Big)=\frac C{h^2}\big(\eps D^{5-s}+\eps D^{4-s}\big).
\]
This proves \eqref{eq:p3-rec-bands} for the near bands.

\emph{Step 4: the far bands, $\mathsf d>c_0\rho$.} Let $\mathsf d_1=r_1/C_{\rm f}$. If $\mathsf d>\mathsf d_1$, then by \eqref{eq:p3-rec-band} and $\mathsf M'\le Ch^{-3}$ the sum in \eqref{eq:p3-rec-bands} is at most $Ch^{-3}D^{3-s}\le Ch^{-2}D^{4-s}/\mathsf d_1$. Let $c_0\rho<\mathsf d\le\mathsf d_1$; note $\mathsf d_1\le r_{\rm in}/8$. Call $x\in X^1$ \emph{deep} if there is an index $k$ with $x\in H_k$ such that the disc $\Delta=H_k\cap\overline B(x,C_{\rm f}\mathsf d)$ lies in $P_\rho$, does not meet the trim, and either does not meet $\mathsf Q$, or $x\in X^{\mathsf Q}$ and $H_1\cap B(x,2\mathsf d)\subset\mathsf Q^-$.

Let $x$ be deep. By \cref{lem:p3-rcharts}(d), $M_\rho\cap B(x,2\mathsf d)=H_k\cap B(x,2\mathsf d)$, a subset of $O'_\rho$; by \cref{lem:p3-rsites}(a) the sites in it are the points of $a_k+h\Lambda_k$, and $x$ is not curved. If $\Delta$ does not meet $\mathsf Q$, then $x\in X^0\setminus\mathsf Q$, the sets $X^1$ and $X^0$ have the same points in $B(x,2\mathsf d)$, and $R^D(x)=\sum_{\mu\in\Lambda_k\setminus\{0\}}W_D(|\mu|)=\mathsf A^D(x)$. In the other case $k=1$, the points of $X^1$ in $B(x,2\mathsf d)$ are those of $q_1+\mathsf bh\Lambda_1$, and again $R^D(x)=\mathsf A^D(x)$.

Let $x\in X^1$ be not deep. If $x\in X^{\mathsf Q}$, then $H_1\cap\overline B(x,C_{\rm f}\mathsf d)\subset\Delta_1$ lies in $P_\rho$ and does not meet the trim; so $H_1\cap B(x,2\mathsf d)\not\subset\mathsf Q^-$. Let $x\in X^0\setminus\mathsf Q$. If $x$ lies in no hyperplane $H_k$, it is curved, and $\dist(x,\Sigma_2)\le C_0\rho$. Otherwise let $x\in H_k$ and $\Delta=H_k\cap\overline B(x,C_{\rm f}\mathsf d)$. One of three things happens: $\Delta\not\subset P_\rho$, and then $\dist(x,\Sigma_2)\le C_{\rm f}\mathsf d+C_0\rho$ by \cref{lem:p3-rcharts}(d); or $\Delta$ meets the trim, and then $\dist(x,\Sigma_1)\le C_{\rm f}\mathsf d+C_{\rm t}\rho$; or $\Delta$ meets $\mathsf Q$, and then $k=1$, because $\ell_k<0$ on the relative interior of $F_1$ for $k\ne1$, and $x$ is a point of $H_1\setminus\mathsf Q$ within $C_{\rm f}\mathsf d$ of $\mathsf Q$. As $\rho<\mathsf d/c_0$, the points which are not deep lie within $C\mathsf d$ of $\Sigma_2$, or in $H_1$ within $C_{\rm f}\mathsf d+2h$ of the boundary of $\mathsf Q$. By \cref{lem:p3-rcharts}(c), for the planes of $\Sigma_2$, and by the count in $H_1$ of Step~3, for the cube, their number is at most $Ch^{-3}(\mathsf d+\mathsf L^2\mathsf d+\mathsf d^3)\le Ch^{-3}\mathsf d$, and \eqref{eq:p3-rec-band} gives \eqref{eq:p3-rec-bands}:
\[
 \sum_{x\in X^1}\big|R^D(x)-\mathsf A^D(x)\big|\le\frac{C\mathsf d}{h^3}\,D^{3-s}=\frac C{h^2}\,D^{4-s} .
\]
\emph{Step 5: summation.} The near bands are those with $D\le c_0/\eps$. As $s>4$,
\[
 \sum_{1\le D\le c_0/\eps}\eps D^{5-s}\le C\max\{\eps,\ \eps\log(2/\eps),\ \eps^{s-4}\},\qquad\sum_{D>c_0/\eps}D^{4-s}\le C\eps^{s-4},
\]
and $\sum_{D\ge1}D^{4-s}$ and $\sum_{D\ge1}D^{3-s}$ are finite. By \eqref{eq:p3-rec-bands} and Step~0,
\begin{equation}\label{eq:p3-rec-rows}
 h^2\sum_{x\in X^1}\big|R(x)-\mathsf A(x)\big|\le C\Big(\max\{\eps,\eps\log(2/\eps),\eps^{s-4}\}+\eps+\mathsf L^2+\rho^2+\frac{\rho^2}h\Big)\longrightarrow0 .
\end{equation}
\emph{Step 6: the affine rows.} Let $\Lambda=QL_3$ with a linear isometry $Q$ of $\R^3$ onto a Euclidean space, and $\Phi_\Lambda(E)=\sum_{\mu\in\Lambda\setminus\{0\}}|(I+E)\mu|^{-s}$ for endomorphisms $E$ of that space with $|E|\le\frac12$. This is $Z_{3,s}(I+Q^{-1}EQ)$ in the notation of \cref{lem:pressure}. The series may be differentiated twice term by term, the second derivatives of the term of $\mu$ being at most $C|\mu|^{-s}$; so $\Phi_\Lambda$ has bounded second derivatives, $\Phi_\Lambda(0)=Z$, and its derivative at $0$ is $E\mapsto-p\tr E$ by \cref{lem:pressure}. Hence $|\mathsf A(x)-Z+p\tr E(x)|\le C|E(x)|^2$ for $x\in X^1$. For $x\in X^0\setminus\mathsf Q$ we have $\tr E(x)=\mathsf v(x)-1$, and $E(x)\ne0$ only for the at most $C\rho h^{-3}$ curved sites, where $|E(x)|\le C\eps$. For $x\in X^{\mathsf Q}$, $\tr E(x)=3(\mathsf b-1)$ differs from $\mathsf v(x)-1=\mathsf b^3-1$ by at most $4(\mathsf b-1)^2$, and $(\mathsf b-1)^2n'\le C(h/\mathsf L^3)^2\,\mathsf L^3h^{-3}$. Therefore
\[
 \sum_{x\in X^1}\big|\mathsf A(x)-Z-p\,(1-\mathsf v(x))\big|\le C\Big(\eps^2\,\frac\rho{h^3}+\frac1{h\,\mathsf L^3}\Big)=\frac C{h^2}\Big(\eps+\frac h{\mathsf L^3}\Big).
\]
Moreover $\sum_{x\in X^1}(1-\mathsf v(x))=(\mathsf M'-N)+h^{-3}\big(\HH^3(M_\rho)-h^3\sum_{x\in X^1}\mathsf v(x)\big)$, because $Nh^3=\HH^3(M_\rho)$; by \eqref{eq:p3-rec-count} its absolute value is at most $Ch^{-2}(\mathsf L^2+\rho^2/h+\eps)$. With \eqref{eq:p3-rec-rows} and \eqref{eq:p3-rec-count},
\[
 h^sE_s(X^1)=\sum_{x\in X^1}R(x)=\mathsf M'Z+p\sum_{x\in X^1}(1-\mathsf v(x))+o(h^{-2})=NZ+o(h^{-2}) .
\]
The linear terms $p\,(1-\mathsf v(x))$ are not estimated in absolute value: their sum over the curved sites alone can be of the order $h^{-2}$. The sum over all sites is small because the count and the volume are matched, up to $o(h^{-2})$ and $o(h)$ respectively.

\emph{Step 7: the exact count.} If $\mathsf M'>N$, remove $\mathsf M'-N$ points of $X^{\mathsf Q}$. If $\mathsf M'<N$, let $w_1=Q_1(2^{-1/3}e_1)$, a vector of $V_1$ whose distance from $\Lambda_1$ is $2^{-1/3}$, and add the points $y+\mathsf bhw_1$ for $N-\mathsf M'$ different points $y\in X^{\mathsf Q}$ whose distance from $H_1\setminus\mathsf Q^-$ is at least $2h$. This is possible for large $N$, because $n'\ge\frac12\mathsf L^3h^{-3}$ exceeds $C\mathsf L^2h^{-2}$ by a large factor. The added points lie in $\mathsf Q^-$; their mutual distances are at least $\mathsf bb_3h$, their distances from $X^{\mathsf Q}$ are at least $2^{-1/3}\mathsf bh\ge\frac34h$, and their distances from $X^0\setminus\mathsf Q$ are at least $2h$, as in Step~1. The resulting set $X$ has $N$ points, with mutual distances at least $\frac34h$. In a subset of $M_\rho$ with mutual distances at least $\frac12h$ the row of every point is at most a constant $C$, by \cref{lem:p3-rcharts}(c) and $s>3$; and removing or adding a point changes $h^sE_s$ by twice its row in the larger set. Hence
\[
 \big|h^sE_s(X)-h^sE_s(X^1)\big|\le C\,|\mathsf M'-N|\le C\,\mathsf L^2h^{-2}=o(h^{-2}),
\]
and \eqref{eq:p3-rec-goal} follows. Finally $D_N(K_N)\le h_0^2(h_0^sE_s(X_N)-NZ)\to0$.
\end{proof}
\checked{The construction is that of \cite[Prop.~6.2]{OKU}: lattices of the facet classes on the flat parts, a linear interpolation of the two translations across each rounded ridge, no sites near the edges, a cube with a dilated lattice which corrects the count, and the comparison of the rows with the rows of the affinely deformed lattices in dyadic bands, the far bands being controlled by the fact that a flat piece of a convex surface sees no other part of the surface at short distances. Three things differ from the source. The polytope is rounded by mollification, so that the facts of \cref{sec:smoothing} apply and the shells are smooth; the chords are then compared with the developed distances through the bound $\kappa_0/\rho$ for the curvature of the profile. The count identity \eqref{eq:p3-rec-vol0} is proved with the tiles of \cref{lem:p3-rsites}, whose consistency on the overlaps of the charts is part (a) of that lemma. And the geometric assertions which the source states without proof are proved in \cref{lem:p3-rcharts}. The configurations have no sites in the trim, a neighbourhood of the edges of width of the order $h^{2/3}$; they are separated but not covering in spacing units.}
\begin{corollary}[Zero excess on compatible polytopes \stR]\label{cor:p3-recovery}
If $P\in\cK_{A,v_0}$ is a compatible polytope and $s>4$, then $\cR_s(P)\le0$ and $\cR^{\infty,+}_s(P)\le0$. If moreover \textup{(P3$'$)(i)} holds for $s$, then $\cR_s(P)=\cR_s^{\infty,+}(P)=0$, and $D_N(K_N)\to0$ for the shells of \cref{prop:p3-recovery}.
\end{corollary}
\begin{proof}
The shells $K_N\in\cK^\infty_{A,v_0}$ of \cref{prop:p3-recovery} converge to $P$ and satisfy $\limsup_ND_N(K_N)\le0$; by the definitions \eqref{eq:relax} this gives $\cR_s(P)\le\cR^{\infty,+}_s(P)\le0$. If \textup{(P3$'$)(i)} holds for $s$, then $\liminf_ND_N(K'_N)\ge0$ for every sequence $K'_N\to P$ in $\cK_{A,v_0}$; so $\cR_s(P)\ge0$, and for the shells $K_N$ the lower limit is nonnegative and the upper limit nonpositive.
\end{proof}

\section{Assembly: the inputs \textup{(P3)} and \textup{(P3$'$)}}\label{sec:p3-assembly}
This section corresponds to \cite[Sect.~7]{OKU}. It records how the two inputs of Theorem~B for $d=3$ follow from the statements of the preceding sections, and three corollaries of the source.
\subsection{Fixed geometry}
\begin{proposition}[The input \textup{(P3)} \stR, given \cref{thm:p3-W}]\label{prop:p3-P3}
Let $s_0$ be the threshold of \cref{thm:p3-W}. For every $s\ge s_0$ the assertion of the input \textup{(P3)} holds, with the tension $\tau_{3,s}$ of \eqref{eq:p3-plate-inf}: it satisfies \eqref{eq:RS} for $d=3$, and \eqref{eq:Pd} holds with $d=3$ for every smooth compact connected oriented Riemannian three-manifold $M$ without boundary, with the geodesic distance and with the chords of every smooth isometric embedding into a Euclidean space. The limit and the tension are the same for all these distances.
\end{proposition}
\begin{proof}
This is \cref{thm:p3-plate}. Its threshold is that of \cref{thm:p3-W}, which is an absolute constant: it depends neither on the manifold nor on the distance, because the hypotheses of the weighted comparison on the space involve constants only through the conditions \textup{(G1)} and \textup{(G2)}, and these hold on every manifold with the constants \eqref{eq:p3-UK} once the spacing is small (\cref{lem:p3-counting}(c)). The tension is defined by the cell problem \eqref{eq:p3-plate-inf} in $\R^3$, without reference to $M$ or to the distance, and the bounds \eqref{eq:RS} are \cref{prop:p3-tension}(b),(c). The existence of the limit, its value and the attainment of the minimum are the assertions of \cref{thm:p3-plate}, whose proof in \cref{sec:p3-plateproof} applies to both kinds of distance.
\end{proof}
The source obtains \textup{(P3)} from three properties \textup{(I1)--(I3)} of configurations with fixed net bounds. In this manuscript they are \cref{prop:p3-positive}, \cref{prop:p3-recognition} and \cref{cor:p3-I3}, and they enter the proof of \cref{thm:p3-plate} as described in \cref{sec:p3-plate}.

\checked{Every statement on which the proposition rests carries the mark \stR. All of them depend on \cref{thm:p3-W}, and through it on the six statements \textup{(K1)--(K6)} quoted from \cite{Hal}; no other statement is taken from the source without proof. The independence of the threshold of the manifold is part of \cref{thm:p3-W}: the theorem is stated for all spaces that satisfy \textup{(G1)} and \textup{(G2)} with fixed constants, and \cref{lem:p3-counting} verifies these conditions.}

\subsection{Moving geometry}
\begin{proposition}[The input \textup{(P3$'$)} \stR, given \cref{thm:p3-W}]\label{prop:p3-P3prime}
Let $s\ge s_0$. Then \textup{(P3$'$)(i)} follows from \cref{cor:p3-null}, and \textup{(P3$'$)(ii)} from \cref{cor:p3-null,prop:p3-fit-from-energy,thm:p3-closure}.
\end{proposition}
\begin{proof}
Let $K_m\in\cK_{A,v_0}$ converge to $K$ and $N_m\to\infty$. Minimisers $X_m\subset\partial K_m$ of the chord energy with $N_m$ sites are separated and covering in spacing units, with constants depending only on $A$, $v_0$ and $s$ (\cref{lem:p3-net}); the threshold $s_0$ is an absolute constant, so it is the same for all classes $\cK_{A,v_0}$ and it is the threshold of \textup{(P3)}. By \eqref{eq:p3-null}, $D_{N_m}(K_m)\ge-o(1)$, which is (i). If $D_{N_m}(K_m)\to0$, the same corollary gives \eqref{eq:p3-zero}. Then \eqref{eq:p3-geofit} holds by \cref{prop:p3-fit-from-energy}; for the increasing integer paddings one passes to a diagonal subsequence on a finite cover by inner patches. \Cref{thm:p3-closure} shows that $K$ is a compatible polytope, which is (ii).
\end{proof}
\checked{The deduction is complete, and its premises are proved: \cref{cor:p3-null} and \cref{prop:p3-fit-from-energy} given \cref{thm:p3-W}, hence given the statements \textup{(K1)--(K6)} quoted from \cite{Hal}; and \cref{thm:p3-closure} without a hypothesis. Beyond this quotation and textbook results nothing is taken from the literature, and nothing from the source without proof.}

\subsection{Three corollaries}
\begin{corollary}[Joint minimisers without \textup{(P3)} \stR, given \textup{(P3$'$)}]\label{cor:p3-box}
Assume \textup{(P3$'$)} for an exponent $s>4$, and let $0<v_0\le A^{4/3}/16$. Then the assertions of \textup{Theorem~B(B4)} hold for $s$: joint minimisers exist, their scaled excess tends to zero, every Hausdorff limit of translates of the minimising shells is a compatible polytope, and for $v_0=A^{4/3}/16$ the shells converge modulo rigid motions to the regular four-cube. At every edge of a limit the angle $\beta$ of the normal region belongs to the set \eqref{eq:p3-angles}.
\end{corollary}
\begin{proof}
In the proof of (B4) in \cref{sec:thmB} the input \textup{(P3)} was used only to obtain shells $K_N\to Q$ with $\limsup_ND_N(K_N)\le0$ for the regular four-cube $Q$, which is compatible because the unfoldings of its facets identify the coordinate axes. \Cref{prop:p3-recovery} gives such shells, also if $|Q|=v_0$. The rest of that proof uses \textup{(P3$'$)}, \cref{lem:joint,lem:diameter,prop:ratios} only. For the last assertion, the rotation of the unfolding around an edge of a compatible polytope preserves a cubic class, and its angle is $2\pi-\beta$.
\end{proof}
\begin{corollary}[Uniform penalty away from compatible shapes \stR, given \textup{(P3$'$)}]\label{cor:p3-gap}
Assume \textup{(P3$'$)} for $s$. Let $\mathcal C$ be the set of compatible polytopes in $\cK_{A,v_0}$, and for a convex body $K$ let $\dist(K,\mathcal C)$ be the infimum of the Hausdorff distances of the translates of $K$ to the members of $\mathcal C$, with $\inf\emptyset=\infty$. For every $\delta>0$ there are $\eta>0$ and $N_0$ such that for all $K\in\cK_{A,v_0}$ and $N\ge N_0$
\[
 \dist(K,\mathcal C)\ge\delta\quad\Longrightarrow\quad h^s\cM_{3,s}(\partial K,N)\ \ge\ NZ_{3,s}+\eta\,h^{-2}.
\]
\end{corollary}
\begin{proof}
Otherwise there are $\delta>0$, bodies $K_j\in\cK_{A,v_0}$ with $\dist(K_j,\mathcal C)\ge\delta$ and counts $N_j\to\infty$ with $D_{N_j}(K_j)<1/j$. By \cref{lem:diameter} and the Blaschke selection theorem, translates of a subsequence converge to some $K\in\cK_{A,v_0}$. By \textup{(P3$'$)(i)} the excess tends to zero along it, and by \textup{(P3$'$)(ii)} $K\in\mathcal C$, although the $K_j$ keep the distance $\delta$ from $\mathcal C$. The argument gives no value of $\eta$ or $N_0$.
\end{proof}
\begin{corollary}[Sites without separation \stR, given \cref{thm:p3-W}]\label{cor:p3-unconstrained}
Let $s\ge s_0$, let $K_N\in\cK_{A,v_0}$ converge to $K$ and let $X_N\subset\partial K_N$ be arbitrary sets of $N$ points with $h^2(h^sE^{\rm ch}_s(X_N)-NZ_{3,s})\to0$. Then there are sets $Y_N\subset\partial K_N$, separated and covering in spacing units, which differ from $X_N$ by $o(h^{-2})$ additions and deletions and whose scaled excess at their own counts tends to zero. In particular $K$ is a compatible polytope.
\end{corollary}
\begin{proof}
We repeat Steps 2 and 3 of the proof of \cref{cor:p3-allarrays} with chord distances throughout; write $Z=Z_{3,s}$, $p=p_{3,s}$, and $E_h$ for the chord energy in units of $h$. Choose $q_{\mathsf c}$ with $q_{\mathsf c}^{-s}>Z+p+1$, let $X_0\subset X_N$ be a maximal subset that is $q_{\mathsf c}h$-separated for the chord distance, and let $Y_N\supset X_0$ be obtained by adding a maximal set of points of $\partial K_N$ at chord distance at least $Q_{\mathsf c}h$ from each other and from $X_0$. By \cref{lem:p3-geometry}(b), with constants that are uniform in $N$, a $q_{\mathsf c}h$-separated set has at most $C(t/q_{\mathsf c})^3$ points in a ball of radius $th$, $t\ge q_{\mathsf c}$; so the interactions of an added point amount to at most $C_s(q_{\mathsf c})Q_{\mathsf c}^{3-s}$, and we fix $Q_{\mathsf c}\ge q_{\mathsf c}$ so large that this is less than $\frac12(Z+p)$. The sets $Y_N$ are $q_{\mathsf c}h$-separated, because $Q_{\mathsf c}\ge q_{\mathsf c}$, and $Q_{\mathsf c}h$-covering for the chord distance. With $\mathsf J$ the number of the deleted and added points, $N'=\#Y_N$, $u=N'/N$ and $h'=hu^{-1/3}$, the computations leading to \eqref{eq:p3-edit}, \eqref{eq:p3-rescale} and \eqref{eq:p3-editexcess} use no property of the distance, and they give
\[
 h^2\big(h^sE^{\rm ch}_s(X_N)-NZ\big)\ \ge\ u^{(s+2)/3}\,h'^2\big(h'^sE^{\rm ch}_s(Y_N)-N'Z\big)+c_{\mathsf e}\,h^2\mathsf J ,\qquad c_{\mathsf e}=\min\{1,\tfrac12(Z+p)\},
\]
and $c_{\mathsf u}\le u\le C_{\mathsf u}$ by packing and covering, the area of $\partial K_N$ being $A=Nh^3=N'h'^3$. In units of $h'$ the sets $Y_N$ are uniformly separated and covering, also for the intrinsic distance, and $h'\to0$. Every subsequence has a subsequence along which the counts $N'$ are strictly increasing; along it the pairs $(K_N,Y_N)$ form a sequence indexed by the counts $N'$, as in \cref{cor:p3-null}, and the bodies still converge to $K$. So \cref{cor:p3-null} applies along it, and it follows for the whole sequence that the scaled excess of $Y_N$ at its own count is at least $-o(1)$. As the left-hand side tends to zero, $h^2\mathsf J\to0$; hence $|u-1|\le\mathsf J/N\to0$, and the scaled excess of $Y_N$ tends to zero. By \cref{cor:p3-null}, applied in the same way, the two quantities in \eqref{eq:p3-zero} tend to zero for the sets $Y_N$; by \cref{prop:p3-fit-from-energy} these sets satisfy \eqref{eq:p3-geofit} for every graph chart, and \cref{thm:p3-closure} shows that $K$ is a compatible polytope.
\end{proof}
The last corollary is consistent with \cref{ex:p3-pair}: a vanishing scaled excess does not force the original configuration to be separated, but the pairs that violate the separation are too few to be seen at the scale $h^{-2}$.

\section{The exponent: an effective search and an explicit affine estimate}\label{sec:p3-exponent}
The threshold $s_0$ of \cref{thm:p3-W} is not computed in this manuscript. This section shows that it is computable: a search is described that returns an integer which is a sufficient threshold whenever it terminates, and it terminates given \textup{(K1)--(K6)} (\cref{thm:p3-effective}). The source asserts a statement of this kind for its own form of the proof \cite[Thm.~11.1]{OKU}; here the conditions of the search are set up for the proof given in \cref{sec:p3-W,sec:p3-W2,sec:p3-W3}, and their sufficiency is proved. The section ends with an explicit inequality for affinely deformed lattices that does not depend on the packing theorems.

\subsection{The constants of the comparison}\label{sec:p3-explicit}
In the proof of \cref{thm:p3-W} the losses are absorbed by the gains through the choices \textup{(1)--(6)} of \cref{sec:p3-conclusion}. These choices involve only the constants in front of the quantities $M$, $B$, $H$ and $Q$. The constants in front of the error $\mathcal R=\flux(f)+\cE$ are not absorbed by anything, and their values do not matter for the threshold. We record admissible values of the former. Let
\[
 \bar{\mathsf K}=19302,\qquad\text{so that}\quad\mathsf K_\circ=6144\,\pi\le\bar{\mathsf K}\quad\text{and}\quad\mathsf U_\circ=2\pi^2\le20 .
\]
We write $C_{\rm cr}$ for the constant $C$ of \cref{lem:p3-credit}, which bounds the absolute row sums of the currents and occurs in item (c) of that lemma. As before, $C_{\mathsf c}$ and $C_\natural$ are the constants of \cref{lem:p3-distorted,lem:p3-model}. All three are taken to be at least one.
\begin{lemma}[Explicit constants \stR]\label{lem:p3-explicit}
Let $s\ge19$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The constant $C$ in \eqref{eq:p3-P} can be taken to be $C_{\mathsf P}=1.5\cdot10^7\,\bar{\mathsf K}^4\,C_{\rm cr}\,C_{\mathsf c}\,(R_*+16)^3$, and the constant in front of $K^3B$ on the left of \eqref{eq:p3-lambda-part} to be $378\,\bar{\mathsf K}$.
\item The constant in \eqref{eq:p3-taylor} can be taken to be $C_{\rm Tay}=7\,C_\natural^2$; the number $\delta_0$ of \eqref{eq:p3-delta0} can be replaced by $\min\{\delta_\natural,\,(406\,C_\natural^2)^{-1}\}$; and the constant in front of the braces in \eqref{eq:p3-short-low} can be taken to be $C_{\mathsf X}=1.7\cdot10^6\,\bar{\mathsf K}\,C_\natural^2$.
\item In \cref{lem:p3-bonds} we have $\sum_c|\kappa_{xy,c}|\le11\,r$, and the term $D^{14}(B+H+Q)$ in \eqref{eq:p3-band} has a coefficient at most $C_{\rm band}A_D$ with $C_{\rm band}=70\,\bar{\mathsf K}^3a_0^3\,(K^3+c^{-2})$.
\end{enumerate}
\end{lemma}
\begin{proof}
We go through the proofs of the three statements and keep the constants. By \eqref{eq:p3-G2D} a ball of radius $t$, $1\le t\le\rho_0D$, contains at most $2\bar{\mathsf K}D^{1/2}t^3$ sites, and at most $64\,\bar{\mathsf K}$ of the centres $i_\alpha$ lie within $2L_0$ of a site. The letter $C$ denotes constants in front of $\mathcal R$, which are not evaluated.

(a) \emph{The cut-off.} Let $d(i,k)\le R_0'+20$. Then $\tau d(i,k)\le\frac12$, and $\tau J\ge2$. Step~2 of the proof of \cref{prop:p3-P} gives
\begin{equation}\label{eq:p3-lambda2}
 \lambda_i\le2\,(\lambda_k+e^{-\tau J}),\qquad|\lambda_i-\lambda_k|\le2\tau\,d(i,k)\,(\lambda_k+e^{-\tau J}),
\end{equation}
because $e^{1/2}/(1-e^{-2})<2$. In the first bound of \eqref{eq:p3-collar} a point of $\mathfrak D$ receives at most $2\bar{\mathsf K}(3K)^3$ sites, so the constant in front of $K^3B$ is at most $54\,\bar{\mathsf K}$. As $e_s\le7$ by \eqref{eq:p3-affine-e}, this gives the second assertion of (a).

\emph{The partition.} Let $d(i,j)\le11$. The functions $\varphi_\beta$ have the Lipschitz constant $1/L_0$, at most $64\,\bar{\mathsf K}$ of them are different from zero at $i$ or at $j$, and their sum is at least $\frac12$; so $|\pi^\alpha_i-\pi^\alpha_j|\le(2+2\cdot64\,\bar{\mathsf K})\frac{11}{L_0}\le1430\,\bar{\mathsf K}/L_0$. With \eqref{eq:p3-lambda2} and $44\tau\le1$, the estimate of Step~3 of the proof of \cref{prop:p3-P} becomes $|h_i-h_j|\le1430\,\bar{\mathsf K}\,\Theta_i$.

\emph{The currents.} In \eqref{eq:p3-oldchart} the local sum $\mathsf S_i=\sum_{k:\,d(i,k)\le R_0'}(z_k+\ind_Z(k))$ has a coefficient at most $C_{\rm cr}C_{\mathsf c}$: if $\varrho_i\le R_0'$, the row sum is at most $C_{\rm cr}$ and $\mathsf S_i\ge1$; otherwise it is at most $C_{\rm cr}\xi$ with $\xi\le C_{\mathsf c}\big(\sum_{k:\,d(i,k)\le12}z_k+2\eta'\big)$, by Step~4 of the proof of \cref{lem:p3-chart}. Hence in Step~3 of the proof of \cref{prop:p3-P}
\[
 \Big|\sum_{i,j}h_iB^\alpha_{ij}\Big|\le715\,\bar{\mathsf K}\,C_{\rm cr}C_{\mathsf c}\sum_{i\in B(i_\alpha,L_0+11)}\Theta_i\,(\mathsf S_i+C\eta_\alpha).
\]
A site lies in $B(i_\alpha,L_0+11)$ for at most $64\,\bar{\mathsf K}$ indices $\alpha$. A ball of radius $R_0'$ contains at most $2\bar{\mathsf K}R_0'^3$ sites, and $\lambda_i+e^{-\tau J}\le3(\lambda_k+e^{-\tau J})$ for $d(i,k)\le R_0'$; so in Step~4
\[
 \sum_i\Theta_i\mathsf S_i\le6\,\bar{\mathsf K}R_0'^3\big(\tau+L_0^{-1}\big)\Big(M+54\,\bar{\mathsf K}K^3e^{-\tau J}B\Big)+C\mathcal R .
\]
The product of the coefficients is $715\cdot64\cdot6\,\bar{\mathsf K}^3C_{\rm cr}C_{\mathsf c}R_0'^3$, and $715\cdot64\cdot6\cdot54=14\,826\,240$. Since $\tau+L_0^{-1}\le1$ and $R_0'=R_*+16$, the losses with $\tau$, $L_0^{-1}$ and $e^{-\tau J}$ are covered by $C_{\mathsf P}$. The remaining loss is $\big((1+\zeta)^3-1\big)\sum_if_i\lambda_iu_i\le4\zeta\cdot8\mathsf U_\circ\cdot54\,\bar{\mathsf K}K^3B+C\mathcal R$, and $4\cdot8\cdot20\cdot54=34\,560$; it is covered as well.

(b) \emph{The Taylor constant.} For $s\ge19$ the numbers $s(s+1)\,1.3^{-s-2}$ and $s\,1.3^{-s-1}$ decrease in $s$, and they are at most $1.54$ and $0.1$; moreover $P_s\ge2\sqrt2\,s>53$. By \cref{lem:p3-model}(d) and the chain rule the second partial derivatives of $\Phi_{\mathsf T}$ and $\Phi_{\mathsf O}$ are at most $P_sC_\natural+3(1.54\,C_\natural^2+0.1\,C_\natural)\le1.1\,P_sC_\natural^2$. A cell has at most twelve edges, so $|\mathrm{Rem}_{\mathsf t}(d)|\le\frac12\cdot1.1\,P_sC_\natural^2\big(\sum_e|d_e|\big)^2\le6.6\,P_sC_\natural^2\sum_ed_e^2$.

\emph{The number $\delta_0$.} It is used in \eqref{eq:p3-deltasharp}, in the definition of $s_\sharp$, and in \eqref{eq:p3-quadcoef}. The first inequality in \eqref{eq:p3-quadcoef} holds if $s\delta_0\ge1$, and the second if $4(4C_{\rm Tay}+1)\,e_s\,\delta_0\le3v$. As $e_s\le7$ and $v>\frac7{10}$, the latter is true if $14\,(4C_{\rm Tay}+1)\,\delta_0\le1$, and $14\,(28\,C_\natural^2+1)\le406\,C_\natural^2$.

\emph{The exchange terms.} In Step~2 of the proof of \cref{prop:p3-short} the exchange terms of a cell $\mathsf C$ are at most $9\,C_\natural P_s\osc_{\mathsf C}(g)\sum_{e\subset\mathsf C}|d_e|$: there are at most six shares, each of them differs from its ideal value by at most $C_\natural\max_e|d_e|$, and at most three diagonals, for which $|L_o-\sqrt2|\le C_\natural\sum_e|d_e|$ and $|W'|\le s\,1.3^{-s-1}\le1\le P_s$ between $L_o$ and $\sqrt2$. In Step~3 the replacement of $\bar g_{\mathsf C}$ by $g_e$ costs at most $P_s\mathcal X$ in the linear terms, by \eqref{eq:p3-dPhi}, and $C_{\rm Tay}P_s\mathcal X$ in the quadratic ones. In Step~4, \eqref{eq:p3-lambda2} gives $\osc_{B(k,2)}\lambda\le8\tau(\lambda_k+e^{-\tau J})$, and $(\lambda_k+e^{-\tau J})(z_k+24\zeta)\le\lambda_kz_k+48\,(e^{-\tau J}+\zeta)$; an edge belongs to at most four cells. So
\[
 \mathcal X\ \le\ 32\,\tau\Big\{M+48\,(e^{-\tau J}+\zeta)\cdot54\,\bar{\mathsf K}K^3B\Big\}+C\mathcal R\ \le\ 10^5\,\bar{\mathsf K}\,\tau\Big\{M+K^3\big(e^{-\tau J}+\zeta\big)B\Big\}+C\mathcal R ,
\]
and $\big(9\,C_\natural+1+7\,C_\natural^2\big)\cdot10^5\,\bar{\mathsf K}\le C_{\mathsf X}$.

(c) \emph{The coefficients of long bonds.} By the proof of \cref{lem:p3-bonds} it suffices to write $n^\top(\operatorname{sym}\nabla u)\,n$, for a unit vector $n$, on a tetrahedron and on the eight pieces of an octahedron as a combination of the first variations $\delta\ell_e$ of the edges of the cell, and to bound the sum of the absolute values of the coefficients by $11$; the averages which make the coefficients equivariant do not increase this sum. Let $\{i,j,k\}=\{1,2,3\}$ denote the coordinates. We use $|n_in_j|\le\frac12$, $|n_i^2+n_j^2-n_k^2|\le1$ and $\sum_{i<j}|n_in_j|\le1$.

\emph{Tetrahedron.} The six edges are parallel to the vectors $(e_i\pm e_j)/\sqrt2$. If $\delta^\pm_{ij}$ are their first variations and $S=\operatorname{sym}\nabla u$, then $\delta^\pm_{ij}=\frac12(S_{ii}+S_{jj})\pm S_{ij}$. Solving for $S$ we obtain
\[
 n^\top Sn=\sum_{i<j}\Big[\tfrac12\big(n_i^2+n_j^2-n_k^2\big)\big(\delta^+_{ij}+\delta^-_{ij}\big)+n_in_j\big(\delta^+_{ij}-\delta^-_{ij}\big)\Big].
\]
For each pair $i<j$ the two coefficients have the absolute sum $\max\{|n_i^2+n_j^2-n_k^2|,\,2|n_in_j|\}\le1$. The total is at most $3$.

\emph{Octahedron.} Let the centre be the origin and the vertices $\sigma e_i/\sqrt2$, $\sigma=\pm1$, with the displacements $b_i+\sigma w_i$, as in the proof of \cref{lem:p3-isostatic}. The edge between $\sigma e_i/\sqrt2$ and $\sigma'e_j/\sqrt2$ has the first variation
\[
 \delta^{ij}_{\sigma\sigma'}=\tfrac1{\sqrt2}\Big[(w_i)_i+(w_j)_j+\sigma(b_i-b_j)_i-\sigma'(b_i-b_j)_j-\sigma\sigma'\big((w_i)_j+(w_j)_i\big)\Big].
\]
So the following means of the four variations belonging to a pair $\{i,j\}$, taken with signs, are
\begin{gather*}
 \mathsf a_{ij}=\tfrac14\sum_{\sigma,\sigma'}\delta^{ij}_{\sigma\sigma'}=\tfrac1{\sqrt2}\big((w_i)_i+(w_j)_j\big),\qquad\mathsf b_{ij}=\tfrac14\sum_{\sigma,\sigma'}\sigma\sigma'\,\delta^{ij}_{\sigma\sigma'}=-\tfrac1{\sqrt2}\big((w_i)_j+(w_j)_i\big),\\
 \mathsf c_{ij}=\tfrac14\sum_{\sigma,\sigma'}\sigma\,\delta^{ij}_{\sigma\sigma'}=\tfrac1{\sqrt2}(b_i-b_j)_i,\qquad\mathsf c_{ji}=\tfrac14\sum_{\sigma,\sigma'}\sigma'\,\delta^{ij}_{\sigma\sigma'}=\tfrac1{\sqrt2}(b_j-b_i)_j .
\end{gather*}
On the piece spanned by the centre, which receives the displacement $m=\frac13(b_1+b_2+b_3)$, and by the vertices $\sigma_ie_i/\sqrt2$, the gradient $G$ of the interpolant has the columns $\sqrt2\,(w_i+\sigma_i(b_i-m))$. Since $(b_i-m)_i=\frac{\sqrt2}3(\mathsf c_{ij}+\mathsf c_{ik})$ and $(b_i-m)_j=\frac{\sqrt2}3(\mathsf c_{jk}-2\mathsf c_{ji})$,
\begin{gather*}
 G_{ii}=\mathsf a_{ij}+\mathsf a_{ik}-\mathsf a_{jk}+\tfrac23\sigma_i(\mathsf c_{ij}+\mathsf c_{ik}),\\
 G_{ij}+G_{ji}=-2\,\mathsf b_{ij}+\tfrac23\big[\sigma_i(\mathsf c_{jk}-2\mathsf c_{ji})+\sigma_j(\mathsf c_{ik}-2\mathsf c_{ij})\big].
\end{gather*}
In $n^\top Gn=\sum_in_i^2G_{ii}+\sum_{i<j}n_in_j(G_{ij}+G_{ji})$ the coefficients of the means $\mathsf a$ have the absolute sum $\sum_{i<j}|n_i^2+n_j^2-n_k^2|\le3$, those of the means $\mathsf b$ at most $2$, and those of the means $\mathsf c$ at most $\frac23\cdot2+\frac23\cdot6=\frac{16}3$. Each mean is a combination of four variations with the coefficients $\pm\frac14$. The total is at most $\frac{31}3<11$.

\emph{The bands.} We follow the proof of \cref{prop:p3-band}. The ball $B(0,2D)$ contains at most $(4D+1)^3\le125\,D^3$ points of $L$. Hence
\begin{equation}\label{eq:p3-bandnumbers}
 |r_{iD}|\le9\,\bar{\mathsf K}A_DD^{7/2},\qquad|\bar\alpha_D|\le21\,A_DD^4,\qquad\sum_e|c_{ie}|\le1375\,A_DD^4 ;
\end{equation}
for the first, $\frac12\big(2\bar{\mathsf K}(2D)^3D^{1/2}+125D^3\big)\le9\,\bar{\mathsf K}D^{7/2}$; for the second, $\frac1{12}\cdot2D\cdot125D^3\le21D^4$; for the third, $\frac12\cdot125D^3\cdot11\cdot2D=1375D^4$. In Step~2 the coefficient of $\eps^2$ in the estimate of $\ell_{ij}-|y|-\sum_c\kappa_{0y,c}d_{e(c)}$ is at most $2+88(2D+1)\le266\,D$, and Taylor's formula adds at most $A_D\eps^2$. There are at most $(4D+3)^3\le343\,D^3$ points $y$, the row carries the factor $\frac12$, and $\eps\le10\,C_{\mathsf c}(60D)^2(U_i+2\eta')$. So the part of $|\mathrm{Rem}_{iD}|$ that contains $U_i$ is at most
\[
 \tfrac12\cdot343\cdot267\cdot2\cdot(36000)^2\,C_{\mathsf c}^2\,A_DD^8U_i^2\ \le\ 1.2\cdot10^{14}\,C_{\mathsf c}^2\,A_DD^8U_i^2 .
\]
In Step~4 a ball of radius $a_0D$ contains at most $2\bar{\mathsf K}a_0^3D^{7/2}$ sites. The remainders therefore contribute at most $2.4\cdot10^{14}\,C_{\mathsf c}^2\,\bar{\mathsf K}a_0^3A_DD^{23/2}Q\le\bar{\mathsf K}a_0^3c^{-2}A_DD^{14}Q$ and multiples of $\mathcal R$; note $c^{-2}\ge(7000\cdot60^2)^2C_{\mathsf c}^2>6\cdot10^{14}\,C_{\mathsf c}^2$. The contacts that occur have regular endpoints, and a regular site has twelve contacts. So a mark receives at most $2\bar{\mathsf K}a_0^3D^{7/2}$ rejected sites and at most $12\cdot16\,\bar{\mathsf K}a_0^3D^{7/2}$ near contacts, and $2\cdot27\,\bar{\mathsf K}a_0^3D^{7/2}$ sites lie within $3a_0D$ of it. By \eqref{eq:p3-bandnumbers} the rejected sites and the near contacts contribute at most
\[
 \big(18\,\bar{\mathsf K}^2+21\cdot192\,\bar{\mathsf K}+54\cdot1375\,\bar{\mathsf K}\big)\,a_0^3A_DD^{15/2}\sum_\mu\sup_{B(\mu,3a_0D)}f\ \le\ 23\,\bar{\mathsf K}^2a_0^3A_DD^{15/2}\sum_\mu\sup_{B(\mu,3a_0D)}f .
\]
A point of $\mathfrak D$ receives at most $2\bar{\mathsf K}(K+1)^3\le3\,\bar{\mathsf K}K^3$ marks of the collar, so the last sum is at most $3\,\bar{\mathsf K}K^3B+H+c^{-2}D^6Q$, up to terms with $\#Z$, with the window errors and with the oscillations. Altogether the coefficients of $D^{14}A_DB$, $D^{14}A_DH$ and $D^{14}A_DQ$ are at most $\big(69\,\bar{\mathsf K}^3K^3+24\,\bar{\mathsf K}^2c^{-2}\big)a_0^3\le C_{\rm band}$.
\end{proof}

\subsection{The tests}\label{sec:p3-search}
A sentence of the first-order theory of the ordered field of the real numbers with rational parameters is decidable: Tarski's algorithm determines in finitely many steps whether it is true \cite{Tar,BCR}. Algebraic numbers such as $\sqrt2$ and $\sqrt{2/3}$ are definable in this theory. The search uses five families of such sentences. We first explain why the objects that occur in them are accessible to the theory.
\begin{itemize}[nosep]
\item \emph{Barlow packings.} A Barlow packing with a marked point $p$ is a set $p+Q\Lambda_w$, where $Q\in\mathrm O(3)$ and $\Lambda_w$ is the packing with a layer in the plane $z_3=0$ that contains the origin and with the sequence $w\in\{1,2\}^{\Z}$ of the differences of successive offsets, in multiples of $b_0$. The set $\Lambda_w\cap B(0,t)$ depends on finitely many letters of $w$. So a statement about all Barlow packings, or about some Barlow packing, that involves only the points in a ball of fixed radius about $p$ is a finite conjunction, or disjunction, of statements about $(p,Q)\in\R^3\times\mathrm O(3)$. The same holds for ideal stars.
\item \emph{Volumes.} The relation $t=|\mathsf P|$ for a convex polytope $\mathsf P$ with at most $m$ vertices is expressed by the existence of at most $2m$ simplices with disjoint interiors and with the union $\mathsf P$ whose volumes, given by determinants, add up to $t$: triangulate the boundary, which gives at most $2m-4$ triangles, and join them to an interior point. So the volumes of bounded Voronoi cells are definable functions of the sites. The same holds for the volumes and the shares of the reconstructed cells, which are unions of at most eight convex polytopes with disjoint interiors.
\item \emph{Derivatives.} If a function on an open set is definable, then the statements that its partial derivatives through order two exist on a box and are bounded by a given number belong to the theory.
\end{itemize}
In the following tests the numbers in brackets are parameters, positive rational numbers or integers.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item $[\delta_{\mathsf T},C_{\mathsf T}]$: \emph{the table test.} The assertion of \cref{lem:p3-table} holds with these two numbers.
\item $[\eps_{\mathsf c},C_{\mathsf c}]$: \emph{the core test.} The assertions (a), (b) and (c) of \cref{lem:p3-distorted} hold with these numbers, and with some $\kappa_{\mathsf c}>0$, for every core that consists of the cells of a Barlow packing meeting an open ball of radius at most $20$ about one of its points.
\item $[\mathsf r,\eps_\natural,\delta_\natural,C_\natural]$: \emph{the model test.} For each of the two models let $\mathsf N$ be the orthogonal complement of the infinitesimal rigid motions at $x^{\mathsf t}$, and $\mathsf V$ the set of the $q\in x^{\mathsf t}+\mathsf N$ with $|q_a-x_a|<\mathsf r$ for all $a$. Then:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\mathsf F$ is injective on $\mathsf V$, and its differential is invertible on $\mathsf N$ at every point of $\mathsf V$;
\item every tuple $p$ with $|p_a-x_a|\le\eps_\natural$ for all $a$ is the image of a point of $\mathsf V$ under a proper rigid motion, and $|\nabla\Phi_p-I|\le\frac12$ on every simplex of the model cell;
\item every point of the box $[-2\delta_\natural,2\delta_\natural]^{\mathsf I_{\mathsf t}}$ is $\mathsf F(q)$ for some $q\in\mathsf V$ with $|q_a-x_a|\le\frac12\eps_\natural$ for all $a$;
\item the functions $\mathsf{Vol}$, $\mathsf L_o$ and $\mathsf{sh}_a$ of \cref{lem:p3-model}, formed with the inverse $\mathsf q$ of $\mathsf F|_{\mathsf V}$, satisfy on $\mathsf B_{\mathsf t}$ the bounds of \cref{lem:p3-model}(d) with $C_\natural$, and $\mathsf L_o\ge1.3$.
\end{enumerate}
\item $[\eps;R_*,\delta_*]$: \emph{the inference test.} Every $1$-separated set $\Pi\subset B(0,R_*+2)$ with $0\in\Pi$, in which the star of every point of $\Pi\cap B(0,R_*)$ is $\delta_*$-ideal, has a two-way fit through the radius $14$ about $0$ with the error $\eps$.
\item $[\eps_0,\xi_0,C_{\rm cr};\delta,\beta;R]$: \emph{the credit test.} Let $y_1,\dots,y_m$ be points of $B(0,R+30)$ which are $1$-separated and such that every point of $B(0,R+26)$ is within $3$ of one of them. Then there are numbers $B_{ij}=-B_{ji}$, $1\le i,j\le m$, which vanish if $|y_i-y_j|>11$, and numbers $c_i\ge0$ for the \emph{roots}, the indices $i$ with $|y_i|\le R$, such that for every root
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $|A_i|-v=c_i-\sum_jB_{ij}$ and $\sum_j|B_{ij}|\le C_{\rm cr}$, where $A_i$ is the Voronoi cell of $y_i$ in the list;
\item $c_i\ge\beta$ if the star of $y_i$ in the list is not $\frac\delta4$-ideal;
\item $c_i\ge\beta\sum_a(|y_{j_a}-y_i|-1)$ whenever twelve points $y_{j_a}$ of the list and an ideal star $\{u_a\}$ satisfy $|y_{j_a}-y_i-u_a|\le\eps_0$ for all $a$;
\item $\sum_j|B_{ij}|\le C_{\rm cr}\,\xi$ whenever the list has a two-way fit with an error $\xi\le\xi_0$ through the radius $8$ about $y_i$.
\end{enumerate}
\end{enumerate}
These are sentences about boundedly many real variables. A $1$-separated set in a ball of radius $t$ has at most $(2t+1)^3$ points, so in \textup{(T4)} and \textup{(T5)} there are finitely many cases according to the number of the points; the maps $\iota$ of the two-way fits are maps between finite sets; and in \textup{(T5)} the Voronoi cells of the roots are polytopes with boundedly many vertices, contained in the balls of radius $3$ about the roots. (If the cell of a root contained a point farther away, it would by convexity contain a point $x$ with $3<|x-y_i|<4$; but $x$ lies in $B(0,R+26)$ and is within $3$ of a point of the list.)

\subsection{The search}
Let $\mathfrak t$ be a finite tuple consisting of positive rational numbers
\[
 \delta_{\mathsf T},\ C_{\mathsf T},\ \eps_{\mathsf c},\ C_{\mathsf c},\ \mathsf r,\ \eps_\natural,\ \delta_\natural,\ C_\natural,\ \eps_0,\ \xi_0,\ C_{\rm cr},\ \delta_*,\ \delta,\ \beta,\ \tau,\ \zeta
\]
and of positive integers $R_*,L_0,J,n$. Put
\begin{gather*}
 \eps_{\rm fit}=\min\big\{\tfrac12\eps_0,\tfrac12\xi_0,\tfrac14\eps_{\mathsf c},\eps_\natural,\tfrac1{100}\big\},\qquad K=61+R_*+J,\qquad a_0=R_*+140,\\
 c=\min\Big\{\frac\delta{30},\ \frac1{7000\cdot60^2\,C_{\mathsf c}}\Big\},\qquad\varkappa_0=8L_0+2R_*+520,\qquad\rho_0=\varkappa_0+3a_0+3K,
\end{gather*}
and let $C_{\mathsf P}$, $C_{\mathsf X}$, $C_{\rm band}$ be the rational numbers given in \cref{lem:p3-explicit}. The tuple is called \emph{admissible} if the following conditions hold.
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item The tests \textup{(T1)}$[\delta_{\mathsf T},C_{\mathsf T}]$, \textup{(T2)}$[\eps_{\mathsf c},C_{\mathsf c}]$ and \textup{(T3)}$[\mathsf r,\eps_\natural,\delta_\natural,C_\natural]$ are passed; $C_{\mathsf T}$, $C_{\mathsf c}$, $C_\natural$, $C_{\rm cr}\ge1$, $\eps_{\mathsf c}\le\frac1{20}$, $\eps_\natural,\delta_\natural\le\frac1{100}$, $\eps_0\le\frac18$ and $\beta\le1$.
\item The test \textup{(T4)}$[\eps_{\rm fit};R_*,\delta_*]$ is passed, $R_*\ge14$ and $\delta_*\le\frac18$.
\item $2C_{\mathsf T}\delta\le\min\{\delta_*,\eps_0,\frac1{20}\}$ and $\delta\le\min\big\{\frac12\delta_{\mathsf T},\ \frac{\xi_0}{4C_{\mathsf c}},\ \frac1{1000\,C_{\mathsf c}},\ \frac12\delta_\natural,\ \frac1{406\,C_\natural^2},\ \frac1{40}\big\}$.
\item The test \textup{(T5)}$[\eps_0,\xi_0,C_{\rm cr};\delta,\beta;3L_0]$ is passed.
\item $(2R_*+72)\,\tau\le1$, $8(C_{\mathsf P}+C_{\mathsf X})\,\tau\le\beta$, $L_0\ge100$, $\beta L_0\ge8C_{\mathsf P}$, $\tau J\ge2$ and $8(C_{\mathsf P}+C_{\mathsf X})K^3\,2^{-\lfloor\tau J\rfloor}\le\beta$.
\item $\zeta\le\min\{\frac14\delta,\frac1{28}\eps_{\mathsf c},\frac14\eps_\natural\}$ and $8(C_{\mathsf P}+C_{\mathsf X})K^3\zeta\le\beta$.
\item The integer $n$ satisfies
\begin{equation}\label{eq:p3-explicit-exponent}
\begin{gathered}
 n\ \ge\ \max\Big\{110,\ \frac1{\delta_\natural},\ 406\,C_\natural^2,\ \frac4\zeta,\ \frac{540\,\bar{\mathsf K}K^3}\beta\Big\},\\
 (1+\zeta)^n\ge7\Big(1+\frac n3\Big),\qquad8\cdot10^6\cdot2^{30}\,C_{\rm band}\,(1+n)^2\Big(\frac{50}{51}\Big)^n\le\beta .
\end{gathered}
\end{equation}
\end{enumerate}
\begin{theorem}[Effective selection \stR; \textup{(c)} given \textup{(K1)--(K6)}]\label{thm:p3-effective}
\begin{enumerate}[label=\textup{(\alph*)}]
\item It is decidable whether a tuple is admissible.
\item If $\mathfrak t$ is admissible, then \cref{thm:p3-W} holds with the padding $\varkappa_0$, the radius $\rho_0$ and the threshold $s_0=n$. The proof of this implication does not use the inputs \textup{(K1)--(K6)}.
\item Given \textup{(K1)--(K6)}, there is an admissible tuple.
\end{enumerate}
Consequently the search through all tuples, in the order of a fixed enumeration, terminates, given \textup{(K1)--(K6)}; and when it terminates, it returns an integer that is a sufficient threshold in \cref{thm:p3-W} for all comparison spaces at once. No bound for the running time is asserted, the search has not been carried out, and no numerical value is claimed.
\end{theorem}
\begin{proof}
(a) The tests are decidable by \cref{sec:p3-search}, and the other conditions are inequalities between rational numbers.

(b) Let $\mathfrak t$ be admissible. In the proof of \cref{thm:p3-W} we take the numbers of $\mathfrak t$ for the constants with the same names, and we check that everything that was used of these constants is available.

\emph{The constants \textup{(C1)}.} \Cref{lem:p3-table}, and \cref{lem:p3-distorted} for the cores that occur in the proof, hold with the numbers of $\mathfrak t$ by \textup{(T1)} and \textup{(T2)}; the cores used in the proofs of \cref{lem:p3-chart,lem:p3-local,lem:p3-devcells} consist of the cells that meet an open ball of radius $9.5$ or $3$ about a point of the packing. \Cref{lem:p3-model} holds as well. By (i) of \textup{(T3)} and the inverse function theorem, $\mathsf F|_{\mathsf V}$ is a diffeomorphism onto an open set, which contains the box $[-2\delta_\natural,2\delta_\natural]^{\mathsf I_{\mathsf t}}$ by (iii); so its inverse $\mathsf q$ is of class $C^\infty$ near $\mathsf B_{\mathsf t}$, $\mathsf q(0)=x^{\mathsf t}$, and $|\mathsf q(d)_a-x_a|\le\frac12\eps_\natural$ on $\mathsf B_{\mathsf t}$ by (iii) and the injectivity. If $p$ is a tuple with $|p_a-x_a|\le\eps_\natural$ and $\mathsf F(p)\in\mathsf B_{\mathsf t}$, then $p=\mathsf gq$ with a proper motion $\mathsf g$ and $q\in\mathsf V$ by (ii), and $\mathsf F(q)=\mathsf F(p)$, so $q=\mathsf q(\mathsf F(p))$. This is \cref{lem:p3-model}(a). Parts (b) and (c) of that lemma and the values at $d=0$ in (d) were derived from (a); the smoothness of $\mathsf{Vol}$ follows from the bound for $\nabla\Phi_p$ in (ii), as there; and the bounds in (d) are (iv).

\emph{The inference.} \Cref{lem:p3-inference} is used in the proofs of \cref{lem:p3-chart,lem:p3-local}, both times with the radius $14$ and the tolerance $\eps_{\rm fit}$. Let $\Pi$ be a $1$-separated set with $0\in\Pi$ such that the star of every point of $\Pi\cap B(0,R_*)$ in $\Pi$ is $\delta_*$-ideal. The star of such a point is the same in $\Pi\cap B(0,R_*+2)$, and a two-way fit through the radius $14\le R_*$ involves only the points of $\Pi$ in $B(0,14)$. So \textup{(T4)} gives the conclusion of the lemma.

\emph{The conditions \textup{(C2)--(C7)}.} They hold by \textup{(E2)}, \textup{(E3)}, \textup{(E5)}, \textup{(E6)} and by the definitions of $\eps_{\rm fit}$ and $\varkappa_0$, with $\eta_*=\delta/30$; the number $\delta_0$ in \eqref{eq:p3-deltasharp} is replaced by $\min\{\delta_\natural,(406\,C_\natural^2)^{-1}\}$, as is allowed by \cref{lem:p3-explicit}(b).

\emph{The credit.} \Cref{lem:p3-credit} is used only in the proof of \cref{lem:p3-chart}, for the set $Y_0$ constructed there. This set is $1$-separated and $3$-covering, the images of the sites of $B(i_\alpha,2L_0+11)$ lie in $B(\mathsf c,3L_0)$, and $\rho_2\ge4L_0+R_*+100\ge3L_0+30$; so the points of $Y_0$ in $B(\mathsf c,3L_0+30)$ are developed sites. The list of the points $y-\mathsf c$, $y\in Y_0\cap B(\mathsf c,3L_0+30)$, satisfies the hypotheses of \textup{(T5)} with $R=3L_0$: a point of $B(0,3L_0+26)$ is within $3$ of a point of $Y_0-\mathsf c$, which belongs to the list. For the images $y_i$ of the sites $i\in B(i_\alpha,2L_0)$, which are roots, the Voronoi cell in $Y_0$ and the one in the list agree, because both are contained in the ball of radius $3$ about $y_i$; the star and the two-way fits through the radius $8$ agree as well, for they depend only on the points within $9$ of $y_i$. We use the numbers $c_i$ and $B_{ij}$ provided by \textup{(T5)} in place of those of \cref{lem:p3-credit}. The proof of \cref{lem:p3-chart} then goes through, with the constant $\beta$ of $\mathfrak t$: in Step~3 the bound $c^\alpha_i\ge\beta z_i$ follows from (ii) and (iii) of \textup{(T5)}, and in Step~4 the bounds for the currents follow from (i) and (iv), since $\xi\le2C_{\mathsf c}\delta\le\xi_0$ by \textup{(E3)}.

\emph{The choices of \cref{sec:p3-conclusion}.} The constants of \cref{lem:p3-explicit} are available. As $e^{-\tau J}\le2^{-\lfloor\tau J\rfloor}$, the conditions (2), (3) and (4) hold by \textup{(E5)} and \textup{(E6)}. So the estimate for $\sum_if_ir_i$ that precedes \eqref{eq:p3-W-Y} holds for $s\ge s_\sharp=\max\{19,1/\delta_0\}$, with $378\,\bar{\mathsf K}K^3$ for the term $CK^3$ in the bracket.

\emph{The exponent.} Let $s\ge n$ be a real number. Then $s\ge s_\sharp$ by the first line of \eqref{eq:p3-explicit-exponent}. Since $P_s\ge2\sqrt2\,s$ and $378\cdot4/(2\sqrt2)<540$, the bound $s\ge540\,\bar{\mathsf K}K^3/\beta$ gives $378\,\bar{\mathsf K}K^3\le\frac\beta4P_s$. The function $(1+s)^2(\frac{50}{51})^s$ decreases for $s\ge110$, because $\frac2{1+s}\le\frac2{111}<\frac1{51}\le\log\frac{51}{50}$; and $\frac{10}{17}\cdot\frac53=\frac{50}{51}$. So the last condition of \eqref{eq:p3-explicit-exponent} gives
\[
 \gamma_s=C_{\rm band}\,10^6\,2^{30}(1+s)^2\Big(\frac{17}{10}\Big)^{-s}\ \le\ \frac\beta8\,(T')^{-s}\ \le\ \min\Big\{\frac\beta8P_s,\ \frac14P_s,\ \frac18(T')^{-s}\Big\},
\]
and \eqref{eq:p3-W-Y} follows. It remains to verify that the two brackets in \eqref{eq:p3-red-low} are positive. For $s\ge4/\zeta$ we have $\log(1+\zeta)\ge\frac\zeta2\ge\frac2s>\frac1{3+s}$; so $(1+\zeta)^s/(1+\frac s3)$ increases, and $(1+\zeta)^s\ge7(1+\frac s3)>e_s(1+\frac s3)=e_s+P_sv$ for $s\ge n$, by the second condition and \eqref{eq:p3-affine-e}. For $s\ge19$, $e_s+P_sv\ge6\,(1+\frac{19}3)=44$, while $C_\flat2^{3-s}\le34\,\bar{\mathsf K}\,2^{-16}<11$. No other lower bound for $s$ was used in the proof of \cref{thm:p3-W}.

(c) We choose the numbers in the order of the proof of \cref{thm:p3-W}. The assertion of \cref{lem:p3-table} persists if $\delta_{\mathsf T}$ is decreased and $C_{\mathsf T}$ is increased, that of \cref{lem:p3-distorted} if $\eps_{\mathsf c}$ is decreased and $C_{\mathsf c}$ is increased (for part (b) this follows from its proof, in which $|\Phi_p-\mathrm{id}|\le\max_x|p_x-x|$), and up to isometries there are finitely many cores as in \textup{(T2)}; so there are rational numbers that pass \textup{(T1)} and \textup{(T2)}. For \textup{(T3)} we follow the proof of \cref{lem:p3-model}: for a small rational $\mathsf r$ the map $\mathsf F$ is injective with an invertible differential on $\mathsf V$; then (ii) holds for all small $\eps_\natural$, (iii) for all small $\delta_\natural$, and (iv) for all large $C_\natural$. Let $\eps_0$, $\xi_0$ and $C$ be the absolute constants of \cref{lem:p3-credit}, which rests on \textup{(K1)--(K6)}; the assertions of the lemma persist if the first two are decreased and the last is increased, so we may take them to be rational, and $C_{\rm cr}$ is this $C$.

\Cref{lem:p3-inference} with the radius $14$ and the tolerance $\eps_{\rm fit}$ gives an integer $R_*\ge14$ and a rational $\delta_*\le\frac1{20}$ that pass \textup{(T4)}: the radius may be increased, and $\delta_*$ may be decreased by \cref{lem:p3-stars}(e). Choose a rational $\delta$ with \textup{(E3)}, and then a rational $\beta\le\frac{\sqrt2}{192}$ that is at most the constant $\beta$ which \cref{lem:p3-credit} provides for $\frac\delta4$ in place of $\delta$.

With these numbers the test \textup{(T5)} is passed for every $R$. Let a list as in \textup{(T5)} be given, and let $F$ be a maximal set of points outside $B(0,R+26)$ at distance at least one from each other and from the list. The union $Y_0$ of the list and $F$ is $1$-separated. It is $3$-covering: the points of $B(0,R+26)$ are within $3$ of the list by assumption, and the others are within $1$ of $Y_0$ by the maximality of $F$. \Cref{lem:p3-credit}, applied to $Y_0$ with $\frac\delta4$ in place of $\delta$, provides numbers $B_{ij}$ and $c_i$. The points of $F$ are at distance at least $26$ from the roots. So for a root the entries $B_{ij}$ with $y_j\in F$ vanish, the Voronoi cell, which is contained in the ball of radius $3$ about the root, is the same in $Y_0$ and in the list, and so are the star and the fits through the radius $8$. Hence (i) to (iv) hold for the restriction of these numbers to the list.

The numbers $C_{\mathsf P}$ and $C_{\mathsf X}$ are now determined. Choose $\tau$ small and $L_0$ large according to \textup{(E5)}; then $J$ so large that $\tau J\ge2$ and $8(C_{\mathsf P}+C_{\mathsf X})K^3\,2^{-\lfloor\tau J\rfloor}\le\beta$, where $K=61+R_*+J$; then $\zeta$ according to \textup{(E6)}. This fixes $C_{\rm band}$, and \textup{(E7)} holds for all large $n$.
\end{proof}
\begin{remark}[What the theorem says, and what it does not say]\label{rem:p3-effective}
Part (b) reduces \cref{thm:p3-W} to a finite computation: a single admissible tuple, once found and verified, would prove the comparison without the inputs \textup{(K1)--(K6)}; these inputs guarantee that such a tuple exists. The computation is far beyond any practical reach. The test \textup{(T5)} quantifies over the positions of up to $(6L_0+61)^3$ points, and by \textup{(E5)}
\[
 L_0\ge8\,C_{\mathsf P}\ge8\cdot1.5\cdot10^7\cdot19302^4\cdot30^3>10^{29} .
\]
The integer returned would be enormous as well: $J\ge2/\tau\ge16\,C_{\mathsf P}$ gives $K>8\cdot10^{29}$, and then $n\ge540\,\bar{\mathsf K}K^3>10^{96}$. The theorem is a statement of principle about the proof of \cref{thm:p3-W}, whose constants were not optimised; it gives no information about the smallest exponent for which the comparison is true, and none about exponents of physical interest.
\end{remark}
\checked{The source \cite[Thm.~11.1]{OKU} states the search for its own form of the comparison proof, with other tests and other numerical values. The conditions \textup{(E1)--(E7)} and the constants of \cref{lem:p3-explicit} are those of the present proof. The arithmetic in \cref{lem:p3-explicit} and in \cref{rem:p3-effective}, and the bound for the coefficients of long bonds, for which random directions give the maxima $3$ on a tetrahedron and $3.06$ on the pieces of an octahedron, are confirmed numerically in \cref{app:comp}. The decidability of the first-order theory of the real numbers is Tarski's theorem.}

\subsection{Two consequences of the comparison}
\begin{corollary}[Periodic configurations \stR, given \cref{thm:p3-W}]\label{cor:p3-periodic}
Let $s\ge s_0$, the threshold of \cref{thm:p3-W}. Let $X\subset\R^3$ be a set which is invariant under a lattice $\Gamma$ of translations and has $n$ points in a period, where $n$ is the covolume of $\Gamma$. Then its energy per point,
\[
 \frac1n\sum_{x\in X/\Gamma}\ \sum_{y\in X\setminus\{x\}}|x-y|^{-s},
\]
is at least $Z_{3,s}$, the energy per point of the lattice $L_3$.
\end{corollary}
\begin{proof}
The spacing is $h=1$ and the contact length is $b=v^{-1/3}$. A periodic set with finitely many points in a period is $c_0$-separated and $R_0$-covering in contact units for some $c_0\le1\le R_0$, which depend on $X$; the threshold $s_0$ does not depend on them. Let $w_i=2v^{s/3}r_i$ be the rows \eqref{eq:p3-row}. The Voronoi cells of the points of a period have the total volume $n$, so the pressure terms add up to zero over a period, and
\[
 \sum_{i\in X/\Gamma}w_i=n\,\big(\mathsf e(X)-Z_{3,s}\big),
\]
where $\mathsf e(X)$ is the energy per point. Let $\mathsf L\ge1$, and let $f$ be the indicator function of the set of the sites of $X\cup Y$ in the cube $[0,\mathsf L]^3$; here $Y$ is the modified set of \cref{thm:p3-W}. In flat space $\cE=0$ (\cref{prop:p3-recognition}(c)), and the charges are nonnegative, so \eqref{eq:p3-W} gives $\sum_{i\in X}f_ir_i\ge-C_s\flux(f)$. The oscillation of $f$ over a ball $B(i,C_\flux D)$ is at most one, and it vanishes unless $i$ lies within $C_\flux Db$ of the boundary of the cube. The number of such sites is at most $C\,\mathsf L^2(1+D)$ if $C_\flux Db\le\mathsf L$ and at most $C(\mathsf L+D)^3\le CD^3$ otherwise, with a constant depending on $X$, and $q_i\le3$. Hence
\[
 \flux(f)\le C\sum_DD^{14-s}\,\mathsf L^2(1+D)^3\le C_s\,\mathsf L^2\qquad(s>18).
\]
On the other hand the cube contains $\mathsf L^3/n+O(\mathsf L^2)$ periods and $O(\mathsf L^2)$ further points, and the rows are bounded and periodic; so $\sum_{i\in X}f_ir_i=\frac{\mathsf L^3}n\sum_{i\in X/\Gamma}r_i+O(\mathsf L^2)$. Dividing by $\mathsf L^3$ and letting $\mathsf L\to\infty$ we obtain $\sum_{i\in X/\Gamma}r_i\ge0$.
\end{proof}
\noindent The corollary is stated for every periodic configuration; no uniform separation is needed, because the threshold of \cref{thm:p3-W} does not depend on the separation and the covering radius. It rests on the statements \textup{(K1)--(K6)} through \cref{thm:p3-W}.

\begin{corollary}[Strain alone \stR]\label{rem:p3-strain}
Let $\delta$, $\zeta$ be as in the proof of \cref{thm:p3-W}, and let $X\subset\R^3$ be a set which is $(1+\zeta)^{-1}$-separated and $R$-covering in contact units for some $R<2$, and all of whose sites are regular and of cubic type in the sense of \cref{sec:p3-marks}. Then, for every $s\ge s_0$ and every finitely supported weight $0\le f\le1$,
\[
 c_s\sum_if_iq_i-C_s\flux(f)\ \le\ \sum_if_ir_i\ \le\ C_s\Big(\sum_if_iq_i+\flux(f)\Big),\qquad q_i=\sum_{e\ni i}d_e^2 ,
\]
and the proof of this statement does not use the inputs \textup{(K1)--(K6)}.
\end{corollary}
\begin{proof}
No site is deleted and no point can be added, so $Y=X$. In Euclidean space all window errors vanish and $Z=\emptyset$; by assumption $\mathfrak D=\emptyset$. Hence $\varrho\equiv\infty$, $\lambda\equiv0$, $g=f$, $Y_*=Y$, $B=M=H=0$, and the charges \eqref{eq:p3-charges} are $q_i=\sum_{e\ni i}d_e^2$. In the proof of \cref{thm:p3-W} the part $\sum_if_i\lambda_ir_i$ is absent, and the remaining part is estimated by \cref{prop:p3-short,prop:p3-band,lem:p3-cancel}. These rest on \cref{lem:p3-local,lem:p3-model,lem:p3-cells,lem:p3-devcells,lem:p3-patch,lem:p3-relabel}, which use \cref{lem:p3-stars,prop:p3-layers,lem:p3-barlow-cells,lem:p3-isostatic,lem:p3-inference,lem:p3-distorted,lem:p3-regdev}, the compactness remark in Step~1 of the proof of \cref{lem:p3-chart} and the bound for the oscillation of $\lambda$ in Step~2 of the proof of \cref{prop:p3-P}. None of these uses \textup{(K1)--(K6)}: \cref{lem:p3-credit} enters the proof of \cref{thm:p3-W} only through the relation \eqref{eq:p3-oldchart}, which is used in \cref{prop:p3-P} alone. The constants $\eps_0$, $\xi_0$ of \cref{lem:p3-credit} occur in the conditions \textup{(C2)}, \textup{(C3)} on $\delta$, but only as positive numbers.
\end{proof}
\noindent For a smooth metric the same argument applies if all sites are regular and of cubic type and all windows at scale one are accurate, with the window error $\cE$ retained in the two bounds.

\subsection{An explicit estimate for affine deformations}
The following statement is independent of everything else in this part. It uses the contact normalisation of \cref{sec:p3-units}: $L=2^{-1/2}D_3$ has twelve vectors of length one, the cell volume is $v=2^{-1/2}$, the half row is $e_s=\frac12\sum_{y\in L\setminus\{0\}}|y|^{-s}$ and $P_s=se_s/(3v)$. Let $\mathcal U$ be a set of six contact vectors, one from each pair $\pm u$, and $\|\cdot\|$ the Frobenius norm.
\begin{proposition}[Pressure coercivity for affine lattices \stR]\label{prop:p3-affine}
Let $F$ be a $3\times3$ matrix with positive determinant whose symmetric polar factor is $I+S$ with $\|S\|\le\frac1{100}$. For every real $s\ge12$,
\begin{equation}\label{eq:p3-affine}
 \frac s5\sum_{u\in\mathcal U}\big(|Fu|-1\big)^2\ \le\ \frac12\sum_{y\in L\setminus\{0\}}|Fy|^{-s}-e_s+P_sv\,(\det F-1)\ \le\ C_s\sum_{u\in\mathcal U}\big(|Fu|-1\big)^2,
\end{equation}
with $C_s=\frac{25}{12}\,e_s\big(s(s+1)(\frac{100}{99})^{s+2}+s\big)$.
\end{proposition}
\begin{proof}
Only $I+S$ matters; let $\mathsf H=\|S\|\le\epsilon=\frac1{100}$, $a_u=u\cdot Su$ and $d_u=|(I+S)u|-1$.

\emph{Step 1: strains.} The six vectors of $\mathcal U$ are $(e_i\pm e_j)/\sqrt2$, $i<j$, up to signs, so $\sum_uu\otimes u=2I$ and
\[
 \sum_u|Su|^2=2\mathsf H^2,\qquad\sum_ua_u^2=\tfrac12(\tr S)^2+\tfrac12\sum_iS_{ii}^2+2\sum_{i<j}S_{ij}^2\ \ge\ \tfrac12\mathsf H^2 .
\]
From $(1+d_u)^2-(1+a_u)^2=|Su|^2-a_u^2\ge0$ and $d_u+a_u\ge-2\epsilon$,
\[
 0\le d_u-a_u\le\frac{|Su|^2}{2(1-\epsilon)} .
\]
Hence $(\sum_u(d_u-a_u)^2)^{1/2}\le\sum_u(d_u-a_u)\le\mathsf H^2/(1-\epsilon)$, and with $|d_u|\le|Su|$,
\begin{equation}\label{eq:p3-affine-d}
 \frac{12}{25}\,\mathsf H^2\le\sum_ud_u^2\le2\mathsf H^2 ;
\end{equation}
the lower bound holds because $(\sum_ud_u^2)^{1/2}\ge\mathsf H(2^{-1/2}-\frac1{99})\ge\frac{69}{99}\mathsf H$ and $(\frac{69}{99})^2>\frac{12}{25}$.

\emph{Step 2: the half row beyond the contacts.} The squared lengths of the vectors of $L$ are integers; there are $12$ vectors of squared length $1$, $6$ of squared length $2$, $24$ of squared length $3$, and at most $(2^{n+3}+1)^3\le729\cdot2^{3n}$ vectors of length less than $2^{n+2}$, by disjoint balls of radius $\frac12$. For $s\ge12$ therefore
\[
 0\le e_s-6\le3\cdot2^{-s/2}+12\cdot3^{-s/2}+\frac{729}2\sum_{n\ge0}2^{3n}2^{-(n+1)s}\le3\cdot2^{-s/2}+12\cdot3^{-s/2}+366\cdot2^{-s}.
\]
At $s=12$ the right-hand side is less than $0.1527<\frac16$. After multiplication by $(1-\epsilon)^{-s-2}$ each term is a constant times a power $\mathsf q^{s}$ with $\mathsf q<1$, so the product decreases in $s$; at $s=12$ it is less than $0.1527\cdot(\frac{100}{99})^{14}<0.176$. Thus
\begin{equation}\label{eq:p3-affine-e}
 e_s<\frac{37}6,\qquad(1-\epsilon)^{-s-2}(e_s-6)<\frac7{36}\qquad(s\ge12).
\end{equation}
\emph{Step 3: the three contributions.} Let $\Delta$ be the middle term of \eqref{eq:p3-affine}.
\emph{Contacts.} For $|d|\le\epsilon$ and $\mathsf z=sd$ we have $(1+d)^{-s}\ge e^{-\mathsf z}$, and $e^{-\mathsf z}-1+\mathsf z\ge\mathsf z^2/2$ for $\mathsf z\le0$, while for $\mathsf z\ge0$, $e^{-\mathsf z}-1+\mathsf z=\int_0^{\mathsf z}(1-e^{-t})\,\dd t\ge\int_0^{\mathsf z}\frac t{1+t}\,\dd t\ge\frac{\mathsf z^2}{2(1+\mathsf z)}$. So
\[
 (1+d)^{-s}-1+sd\ \ge\ \frac{s^2d^2}{2(1+s\epsilon)} .
\]
The contacts contribute $\sum_u((1+d_u)^{-s}-1)$ to the half row, hence at least
\[
 -s\sum_ua_u-\frac{s\mathsf H^2}{1-\epsilon}+\frac{s^2}{2(1+s\epsilon)}\sum_ud_u^2 .
\]
\emph{Other vectors.} The Hessian of $x\mapsto|x|^{-s}$ has the eigenvalues $-s|x|^{-s-2}$ and $s(s+1)|x|^{-s-2}$, and $|y+tSy|\ge(1-\epsilon)|y|$. So for $|y|>1$
\[
 |(I+S)y|^{-s}\ \ge\ |y|^{-s}-s|y|^{-s-2}\,y\cdot Sy-\tfrac s2(1-\epsilon)^{-s-2}|y|^{-s}\mathsf H^2,
\]
and the half sum of the last terms is at least $-\frac s2\mathsf H^2(1-\epsilon)^{-s-2}(e_s-6)\ge-\frac{7}{72}s\mathsf H^2$ by \eqref{eq:p3-affine-e}.
\emph{First order.} The linear terms of the contacts and of the other vectors add up to $-\frac s2\sum_y|y|^{-s-2}y\cdot Sy=-\frac s3e_s\tr S$, as in \cref{lem:pressure}.
\emph{Pressure.} For a symmetric $3\times3$ matrix, $\det(I+S)=1+\tr S+\frac12((\tr S)^2-\mathsf H^2)+\det S$, and $|\det S|\le\frac12\epsilon\mathsf H^2$, the eigenvalues having absolute value at most $\epsilon$. So
\[
 P_sv\,(\det F-1)\ \ge\ \frac s3e_s\tr S-\frac s3e_s\cdot\frac{1+\epsilon}2\,\mathsf H^2\ \ge\ \frac s3e_s\tr S-\frac{37}{36}(1+\epsilon)\,s\mathsf H^2 .
\]
\emph{Step 4: the lower bound.} The first-order terms cancel. The three negative coefficients add up to
\[
 \frac{100}{99}+\frac7{72}+\frac{37}{36}\cdot\frac{101}{100}<2.146<\frac{13}6,
\]
and by \eqref{eq:p3-affine-d} the quadratic term of the contacts is at least $\frac{12}{25}\cdot\frac{s}{2(1+s\epsilon)}\,s\mathsf H^2$, where the factor increases with $s$ and equals $\frac{18}7$ at $s=12$. Hence
\[
 \Delta\ \ge\ \Big(\frac{18}7-\frac{13}6\Big)s\mathsf H^2=\frac{17}{42}\,s\mathsf H^2\ \ge\ \frac25\,s\mathsf H^2\ \ge\ \frac s5\sum_ud_u^2 .
\]
\emph{Step 5: the upper bound.} By Taylor's formula with the larger eigenvalue of the Hessian, the half row is at most $e_s-\frac s3e_s\tr S+\frac12s(s+1)(1-\epsilon)^{-s-2}e_s\mathsf H^2$, and $\det(I+S)-1-\tr S\le\frac12(3\mathsf H^2-\mathsf H^2)+\frac12\epsilon\mathsf H^2\le(1+\epsilon)\mathsf H^2$. So $\Delta\le e_s\big(\frac12s(s+1)(\frac{100}{99})^{s+2}+\frac s3(1+\epsilon)\big)\mathsf H^2$, and \eqref{eq:p3-affine-d} gives the claim.
\end{proof}
\noindent Since every site of an affine lattice has the same row, \eqref{eq:p3-affine} holds for sums of rows against nonnegative weights. The proposition shows, for $s\ge12$ and without any input from the theory of packings, that the excess row \eqref{eq:p3-row} of a homogeneously strained lattice is comparable to the squared contact strains; this is the model case of the charges of \cref{thm:p3-W}. A numerical test of \eqref{eq:p3-affine} is reported in \cref{app:comp}.

\section{Consequences and variants: chord budgets, $C^1$ boundaries, other rotation groups}\label{sec:p3-consequences}
This section contains the results of \cite[Sect.~10]{OKU}. The first shows that the surplus of the chord energy over the intrinsic energy, one of the two quantities in \eqref{eq:p3-zero}, vanishes or not independently of the exponent, and always vanishes on shells with a $C^1$ limit; it is therefore the lattice orientation, not the chord surplus, that selects the shape. The second part extends \cref{thm:p3-polytope} to an arbitrary finite rotation group.

\subsection{The chord budget}
Let $K_n\to K$ be convex bodies in $\R^4$, $K$ with nonempty interior, and $X_n\subset\partial K_n$ finite sets which are $ch$-separated for the chord distance, $h=h_n\to0$. For $t>4$ let
\[
 \mathsf B_t(X_n)=h^2\sum_{x\ne x'\in X_n}\Big[\Big(\frac{|x-x'|}h\Big)^{-t}-\Big(\frac{d_{K_n}(x,x')}h\Big)^{-t}\Big]\ \ge0 .
\]
\begin{proposition}[Chord budgets \stR]\label{prop:p3-chord}
There are constants depending only on $s,t>4$, on $c$ and on the sequence $(K_n)$ such that for large $n$:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item for every $\mathsf L\ge1$ the pairs with $|x-x'|\ge\mathsf Lh$ contribute at most $C_t\mathsf L^{4-t}$ to $\mathsf B_t(X_n)$;
\item if $\mathsf B_s(X_n)\le1$, then $\mathsf B_t(X_n)\le C_{s,t}\,\mathsf B_s(X_n)^{\min\{1,(t-4)/(s-4)\}}$;
\item if $K$ has a unique unit normal at every boundary point, then $\mathsf B_t(X_n)\to0$ for every $t>4$.
\end{enumerate}
\end{proposition}
\begin{proof}
We use the charts of Step~0 of the proof of \cref{prop:p3-window}: concave graph functions $g_{k,n}$ with supergradients bounded by $\Lambda_0$, the measures $\mu_{k,n}=-\Delta g_{k,n}$ with \eqref{eq:p3-mu-ball}, the radius $r_*$ and the assignment $x\mapsto k(x)$. We decrease $r_*$ so that in addition $r_*\le\frac14(1+\Lambda_0)^{-1}\min_k\inf_{\overline D_k}(g_k-g_k^-)$, where $g_k^-$ is the lower graph function of $K$ in the direction $e_k$: over $\overline D_{1,k}$ the body lies between the graphs of $g_k^-$ and $g_k$. The infimum is positive because $\overline D_{1,k}$ lies in the interior of the projection of $K$, and the lower graph functions $g_{k,n}^-$ of the bodies $K_n$ converge to $g_k^-$ uniformly on $\overline D_k$. Then, for large $n$, a point $x'\in\partial K_n$ with $|x-x'|<r_*/4$ lies on the graph $\psi_n(D_{k})$, $k=k(x)$: its projection $z'=\pi_kx'$ is within $r_*/4$ of $z_0=\pi_kx$, and if $x'$ were the lower boundary point over $z'$, then $|x-x'|\ge g_{k,n}(z')-\Lambda_0|z_0-z'|-g^-_{k,n}(z')\ge2(1+\Lambda_0)r_*-\Lambda_0r_*/4>r_*/4$. For a site $x$ and $0<r\le r_*/8$ let $\mathsf a_x(r)$ be the diameter of the set of supergradients of $g_{k(x),n}$ at the points of the ball of radius $2r$ about $z_0=\pi_{k(x)}x$. By \cref{lem:p3-tilt}, as in Step~1 of that proof,
\begin{equation}\label{eq:p3-chord-tilt}
 \mathsf a_x(r)\le\min\Big\{2\Lambda_0,\ \frac{2C_0}{(8r)^2}\,\mu_{k(x),n}\big(\overline B(z_0,8r)\big)\Big\}.
\end{equation}
\emph{One pair.} Let $|x-x'|<2r$. The base segment from $z_0$ to $z_0'=\pi_kx'$ has length $\mathsf b\le|x-x'|$ and lies in the ball. Along it, with arc length $\tau$, the derivative $w(\tau)$ of $g_{k,n}$ exists almost everywhere and varies in an interval of length at most $\mathsf a_x(r)$; let $\bar w$ be its mean. The chord has length $\mathsf b(1+\bar w^2)^{1/2}$ and the lift of the segment has length $\int_0^{\mathsf b}(1+w^2)^{1/2}\dd\tau$. Since the second derivative of $w\mapsto(1+w^2)^{1/2}$ is at most one and $\int(w-\bar w)=0$,
\[
 0\le d_{K_n}(x,x')-|x-x'|\le\frac12\int_0^{\mathsf b}(w-\bar w)^2\,\dd\tau\le r\,\mathsf a_x(r)^2 .
\]
\emph{Bands.} For $D=1,2,4,\dots$ let the band $D$ consist of the ordered pairs with $Dh\le|x-x'|<2Dh$, the band $1$ containing also the pairs with $|x-x'|<h$. A site has at most $CD^3$ partners in the band $D$, by separation and \cref{lem:p3-geometry}(b). If $8Dh\le r_*$, the mean value theorem and the estimate for one pair with $r=Dh$ bound the term of a pair with $u=|x-x'|/h$ by $t\,u^{-t-1}D\,\mathsf a_x(Dh)^2$, where $u\ge D$, and $u\ge c$ in the band $1$; so the band contributes at most
\[
 C_tD^{3-t}\,h^2\sum_x\mathsf a_x(Dh)^2\le C_tD^{3-t}\,\max_x\mathsf a_x(Dh)\cdot h^2\sum_x\mathsf a_x(Dh),\qquad h^2\sum_x\mathsf a_x(Dh)\le CD ;
\]
the last bound follows from \eqref{eq:p3-chord-tilt} exactly as in Step~2 of the proof of \cref{prop:p3-window}, a point of a chart lying in at most $CD^3$ of the balls $\overline B(\pi_kx,8Dh)$. With $\mathsf a_x\le2\Lambda_0$ the band contributes at most $C_tD^{4-t}$. If $8Dh>r_*$, each of the at most $Ch^{-3}$ sites contributes at most $CD^{3-t}$, in total $Ch^{-1}D^{3-t}\le C'D^{4-t}$. Summation over $D\ge\mathsf L/2$ gives (a).

(b) Let $u=|x-x'|/h\le v=d_{K_n}(x,x')/h$; then $u\ge c$ and $v\le C_1u$ by \cref{lem:p3-geometry}(b). We have $u^{-t}-v^{-t}=t\int_u^v\mathsf x^{-t-1}\dd\mathsf x$. If $t\ge s$, then $\mathsf x^{-t-1}\le c^{s-t}\mathsf x^{-s-1}$ on $[u,v]$, so $\mathsf B_t\le(t/s)c^{s-t}\mathsf B_s$. If $t<s$ and $v\le\mathsf L$, then $\mathsf x^{-t-1}\le\mathsf L^{s-t}\mathsf x^{-s-1}$ on $[u,v]$; the pairs with $v>\mathsf L$ have $u>\mathsf L/C_1$ and are estimated by (a). Hence $\mathsf B_t\le C(\mathsf L^{s-t}\mathsf B_s+\mathsf L^{4-t})$ for all $\mathsf L\ge C_1$, and $\mathsf L=C_1\mathsf B_s^{-1/(s-4)}$ gives the claim.

(c) For fixed $D$ the numbers $\max_x\mathsf a_x(Dh)$ tend to zero. Otherwise there are, along a subsequence and in one chart $k$, points $z_n,z_n'$ with $|z_n-z_n'|\le4Dh_n$ and supergradients $q_n,q_n'$ of $g_{k,n}$ at these points with $|q_n-q_n'|\ge\eps_0>0$; limits $z$, $q$, $q'$ exist along a further subsequence, and $q\ne q'$ are supergradients of the limit $g_k$ at $z$, because the functions converge uniformly. Then $K$ has two unit normals at the point over $z$. By the bound for the bands, the band $D$ contributes $o(1)$ for every fixed $D$, and the bands $D\ge\mathsf L$ contribute at most $C_t\mathsf L^{4-t}$ uniformly in $n$.
\end{proof}
\begin{remark}[Independence of the exponent \stR, given \cref{thm:p3-W}]\label{rem:p3-exponent}
Let $s,s'\ge s_0$, let $K_n\in\cK_{A,v_0}$ converge to $K$, and let $X_n\subset\partial K_n$ be sets of exactly $N_n$ sites, $N_n\to\infty$, uniformly separated and covering in spacing units, with $h^3=A/N_n$. The statements below are proved along subsequences on which $N_n$ increases, as \cref{prop:p3-window} requires; this suffices, because every subsequence has such a subsequence. The charges $q_i$ of \cref{thm:p3-W}, for the intrinsic distance, depend only on the configuration and not on the exponent, and $\mathsf B_s(X_n)=h^{2+s}(E^{\rm ch}_s-E^{\rm int}_s)(X_n)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The scaled excess $h^2(h^sE^{\rm ch}_s(X_n)-N_nZ_{3,s})$ tends to zero if and only if $h^2\sum_iq_i\to0$ and $\mathsf B_s(X_n)\to0$. Indeed, by \eqref{eq:p3-sumrows} it is equal to $h^2\sum_iw_i+\mathsf B_s(X_n)$ with the intrinsic rows $w_i$. By \cref{prop:p3-positive} with $f\equiv1$, for which the flux vanishes, $c_s\sum_iq_i-C_s\cE\le\sum_iw_i\le C_s\sum_iq_i+C_s\cE$, and $h^2\cE\to0$ as in the proof of \cref{cor:p3-null}.
\item By \cref{prop:p3-chord}(b) the condition $\mathsf B_s(X_n)\to0$ does not depend on $s>4$. With \textup{(a)}: the scaled excess of the configurations $X_n$ tends to zero for the exponent $s$ if and only if it does for the exponent $s'$.
\item $\mathsf B_t(X_n)\to0$, for one and then for every $t>4$, if and only if $h^2\sum_x\mathsf a_x(Dh)^2\to0$ for every fixed $D$, where $\mathsf a_x$ are the slope oscillations of the proof of \cref{prop:p3-chord}; in the charts used there, with the axis reversed, $\mathsf a_x(Dh)$ is the number $\alpha_x(2D)$ of \cref{sec:p3-moving}. The first condition implies the second by \eqref{eq:p3-fit2}, whose proof uses only that the sets are separated and covering: the numbers $\alpha_x(\mathsf H)$ do not decrease when the padding $\mathsf H$ increases, so $\mathsf a_x(Dh)=\alpha_x(2D)\le\alpha_x(\mathsf H)$ for $\mathsf H\ge\max\{2D,C_{\mathsf X}\}$, and the sites assigned to a chart have their projections in a compact subset of its domain, which is covered by finitely many patches. Conversely, in the proof of \cref{prop:p3-chord} the band $D$ contributes at most $C_tD^{3-t}h^2\sum_x\mathsf a_x(Dh)^2$ to $\mathsf B_t(X_n)$ for large $n$, and the bands $D\ge\mathsf L$ together at most $C_t\mathsf L^{4-t}$.
\item By \cref{prop:p3-chord}(c) the chord budget carries no information on shells with a limit of class $C^1$: there it tends to zero for all separated configurations.
\end{enumerate}
\end{remark}
\begin{corollary}[A $C^1$ boundary has positive excess \stR, given \cref{thm:p3-W}]\label{cor:p3-c1}
Let $s\ge s_0$ and let $K\in\cK_{A,v_0}$ have a unique unit normal at every boundary point. Then $\cR_s(K)>0$.
\end{corollary}
\begin{proof}
By \cref{cor:p3-null}, $\liminf_mD_{N_m}(K_m)\ge0$ for all sequences as in \textup{(P3$'$)}; so $\cR_s(K)\ge0$. Suppose that $\cR_s(K)=0$. The diagonal argument in the proof of \textup{(B3)}, which uses only this lower bound, gives bodies $K_m\to K$ in $\cK_{A,v_0}$ and numbers $N_m\to\infty$ with $D_{N_m}(K_m)\to0$. Let $X_m\subset\partial K_m$ be minimisers of the chord energy with $N_m$ sites; they are uniformly separated and covering in spacing units (\cref{lem:p3-net}). By \cref{cor:p3-null} they satisfy \eqref{eq:p3-zero}, and by \cref{prop:p3-fit-from-energy} they satisfy \eqref{eq:p3-geofit} in every graph chart, on every patch and for every padding. By Step~1 of the proof of \cref{prop:p3-atlas} the body $K$ has the atlas property. Every boundary point of $K$ has rank one. So $\partial K$ is covered by relatively open sets $U_i$ with homeomorphisms $F_i$ of $U_i$ onto open subsets of $\R^3$, such that on every connected component of $U_i\cap U_j$ the map $F_j\circ F_i^{-1}$ is the restriction of a rigid motion of $\R^3$. We may assume that the sets $U_i$ are connected: their connected components are relatively open, because $\partial K$ is locally connected, and a component of the intersection of two of them lies in a component of the corresponding set $U_i\cap U_j$.

This is impossible, by the following continuation argument. A rigid motion is determined by its restriction to a nonempty open set. Let $\mathcal G$ be the set of the pairs $(x,\gamma)$, where $x\in\partial K$ and $\gamma$ is the germ at $x$ of a map $\mathsf g\circ F_i$ with $x\in U_i$ and a rigid motion $\mathsf g$. For a connected open set $V\subset U_i$ and a rigid motion $\mathsf g$ let $[V,i,\mathsf g]$ be the set of the germs of $\mathsf g\circ F_i$ at the points of $V$. These sets are a basis of a topology on $\mathcal G$, for which $\pi(x,\gamma)=x$ is a local homeomorphism. If $V\subset U_i$ is connected and open and $y\in V\cap U_j$, then on the component of $U_i\cap U_j$ which contains $y$ we have $F_j=\mathsf t\circ F_i$ with a rigid motion $\mathsf t$; so the germ of $\mathsf g'\circ F_j$ at $y$ is the germ of $\mathsf g'\mathsf t\circ F_i$. Hence $\pi^{-1}(V)$ is the union of the sets $[V,i,\mathsf g]$ over all rigid motions $\mathsf g$; these sets are open and pairwise disjoint, and $\pi$ maps each of them homeomorphically onto $V$. So $\mathcal G$ is a Hausdorff space and $\pi$ is a covering map. Let $\mathcal G_0$ be a connected component of $\mathcal G$. It is open, and $\pi(\mathcal G_0)$ is open and closed in $\partial K$; so $\pi\colon\mathcal G_0\to\partial K$ is a covering map of a connected space onto $\partial K$. The boundary $\partial K$ is homeomorphic to $S^3$, by the projection along the rays from an interior point, hence simply connected and locally pathwise connected. By the lifting theorem for covering maps \cite[Sect.~4]{For} the identity of $\partial K$ has a continuous lift $\sigma\colon\partial K\to\mathcal G_0$, $\pi\circ\sigma=\mathrm{id}$. Near every point the image of $\sigma$ is one of the sets $[V,i,\mathsf g]$; so $\sigma(\partial K)$ is open in $\mathcal G_0$. It is compact, hence closed in the Hausdorff space $\mathcal G_0$, and $\mathcal G_0$ is connected. Therefore $\sigma$ is onto, and $\pi\colon\mathcal G_0\to\partial K$ is a homeomorphism. For $x\in\partial K$ let $\mathsf D(x)$ be the value at $x$ of the germ $\gamma$ with $(x,\gamma)\in\mathcal G_0$. Near every point the map $\mathsf D\colon\partial K\to\R^3$ coincides with one of the maps $\mathsf g\circ F_i$; so it is continuous and open. Then $\mathsf D(\partial K)$ is a nonempty, compact and open subset of $\R^3$, which does not exist.
\end{proof}
\noindent The corollary is contained in \cref{prop:p3-P3prime}, since a polytope has more than one unit normal at its ridges; but the proof given here is much shorter. It uses \cref{prop:p3-atlas} for $K$ only, and neither the tangent cones nor the curvature measure. The same argument, with Step~1 of the proof of \cref{prop:atlas0} in place of the particles, shows directly that every convex body in $\R^4$ with a unique unit normal at every boundary point has $\Fbar_3(K)>0$, a special case of \cref{thm:closure}.

\subsection{An arbitrary finite rotation group}
Let $G$ be a finite subgroup of $\SO(3)$. The \emph{$G$-atlas property} is \cref{def:p3-atlas} with $G$ in place of $G_3$. Let $\Theta_G\subset(0,2\pi)$ be the finite set of the angles $\theta$ such that $G$ contains a rotation by $\theta$, and $\theta_G=\min\Theta_G$ if $G$ is not trivial. The quotient $\mathsf Q_G=S^2/G$ is a sphere of area $4\pi/|G|$ with finitely many poles $\mathsf y_j$, the images of the points with nontrivial stabiliser, of orders $\mathsf r_j$; near $\mathsf y_j$ it is isometric to a neighbourhood of a pole of $\mathsf S_{2\pi/\mathsf r_j}$.
\begin{theorem}[Closure for a finite rotation group \stR]\label{thm:p3-finite}
Let $K\subset\R^4$ be a convex body such that $K$, its tangent cones and its second tangent cones have the $G$-atlas property. Then $G$ is not trivial, $K$ is a polytope, and the holonomy group of $(\partial K)_{\rm reg}$ is contained in a conjugate of $G$. At every point $x$ of an edge, $\beta(x)\in\Theta_G$.
\end{theorem}
\begin{proof}
The proof of \cref{thm:p3-polytope} applies with the following changes.

\emph{Rank three.} In \cref{lem:p3-rank3} the continuation around the axis shows that $G$ contains a rotation by $\tau$ or $-\tau$, $0<\tau<2\pi$; so $\beta=2\pi-\tau\in\Theta_G$. If $G$ is trivial there are no points of rank three, in $K$ or in its tangent cones.

\emph{Links.} In \cref{lem:p3-link} replace $\mathsf Q$ by $\mathsf Q_G$, the three poles by the poles $\mathsf y_j$, and $\gamma_k$ by $2\pi/\mathsf r_j$. Steps 1 to 7 are unchanged, with $\beta\ge\theta_G$ in Step~1; in Step~7 a point of $\mathsf L_3$ cannot lie over a point with trivial stabiliser. In Step~8, the quotient map $S^2\to\mathsf Q_G$ has $|G|/\mathsf r_j$ points over $\mathsf y_j$, so the punctured quotient has Euler characteristic $\chi^\circ=2/|G|-\sum_j1/\mathsf r_j$, and $2-\mathsf n=d\chi^\circ$. With \eqref{eq:p3-fibre-angle} and \eqref{eq:p3-degree},
\[
 \sum_{x\in\mathsf L_3}\beta(x)=2\pi\mathsf n-2\pi d\sum_j\frac1{\mathsf r_j}=4\pi\Big(1-\frac d{|G|}\Big).
\]
So $d\le|G|$. The punctured quotient is a surface of finite type, its fundamental group is finitely generated, and there are finitely many coverings of each degree; Step~9 gives a gap $\mathsf g_G>0$. If $G$ is trivial, $\mathsf L_3=\emptyset$, there are no poles, and $q$ is a covering of $S^2$ by the sphere $\mathsf L$, hence an isometry; this contradicts $\diam\mathsf L<\pi$. So for trivial $G$ there are no points of rank four either.

\emph{The remaining steps.} \Cref{lem:p3-vertices,prop:p3-sigma,lem:p3-balance,cor:p3-straightness} hold with $\mathsf b_0=\theta_G$. In \cref{lem:p3-fibres} the number $16$ becomes the integer part of $8\pi/\theta_G$ and $\pi/8$ becomes $\theta_G/4$; in \cref{lem:p3-arcs} the finite set \eqref{eq:p3-angles} becomes $\Theta_G$. \Cref{lem:p3-noturn,prop:p3-straight} are unchanged. Hence $\Gamma_K$ is carried by the finite set $S_4(K)$, and $K=\conv S_4(K)$. For trivial $G$ the set $S_4(K)$ is empty although $\Gamma_K(\R^4)=\HH^3(S^3)$; so $G$ is not trivial. Finally the charts of the atlas on the connected flat manifold $(\partial K)_{\rm reg}$ have transitions with rotations in $G$, so the holonomy along a loop, which is the composition of the transitions of a chain of charts, lies in the conjugate of $G$ determined by the first chart.
\end{proof}
\noindent In the source this is \cite[Thm.~10.3]{OKU}, and the particle argument enters only through the group of the atlas. \Cref{prop:flatsigma}, which is used through \cref{prop:p3-sigma}, does not involve the group.
\begin{corollary}[Roundness; abelian holonomy \stR]\label{cor:p3-round}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $K\subset\R^4$ be a convex body and $x\in S_3(K)$. If $B(\mathsf c,r)\subset K\subset B(\mathsf c,R)$, then $\beta(x)\le2\pi(1-r/R)$. Consequently a compatible polytope between two concentric balls of radii $r$ and $R$ has $r/R\le\frac34$. In the situation of \cref{thm:p3-finite}, $r/R\le1-\theta_G/(2\pi)$ provided that $S_3(K)\ne\emptyset$; by that theorem this is always the case.
\item The holonomy group of the regular part of the boundary of a convex polytope in $\R^4$ with nonempty interior is not abelian.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Every $n\in\Omega_x$ satisfies $n\cdot(x-\mathsf c)\ge r$, the support function of $K-\mathsf c$ being at least $r$, and $|x-\mathsf c|\le R$. Let $\xi$ be the orthogonal projection of $(x-\mathsf c)/|x-\mathsf c|$ to $\ell_x^\perp$; then $|\xi|\le1$ and $n\cdot\xi\ge r/R$. So $\Omega_x$ lies in the cap $\{n:\ n\cdot\xi/|\xi|\ge r/R\}$ of the unit sphere of $\ell_x^\perp$, of area $2\pi(1-r/R)$. At a point of an edge of a compatible polytope the unfolding around the edge is a rotation by $2\pi-\beta$ which preserves a cubic class, so $\beta\ge\pi/2$ (\cref{lem:edges}). In the situation of \cref{thm:p3-finite}, $\beta(x)\in\Theta_G$ at every point of rank three by the first step of its proof, which uses only the analogue of \cref{lem:p3-rank3}; hence $\beta\ge\theta_G$ there.

(b) Let $x$ be a vertex of the polytope $P$, $\mathsf T=\mathsf T_xP$ and $\mathsf L$ its link; $\mathsf L_3\subset\mathsf L$ is the set of the directions of the edges at $x$, at least four in number, because the vertex figure is a three-dimensional polytope. The cone over $\mathsf L\setminus\mathsf L_3$ is isometric to a neighbourhood in $(\partial P)_{\rm reg}$, so the holonomy $\mathsf H$ of the spherical surface $\mathsf L\setminus\mathsf L_3$, a subgroup of $\SO(3)$ defined up to conjugation, is contained in the holonomy group of $(\partial P)_{\rm reg}$. Suppose that $\mathsf H$ is abelian. An abelian subgroup of $\SO(3)$ fixes a unit vector or consists of the identity and the half turns about three mutually orthogonal axes.

\emph{First case: $\mathsf H$ fixes a unit vector $e$.} Let $b$ be a developing map of $\mathsf L\setminus\mathsf L_3$ into $S^2$, as in Step~2 of the proof of \cref{lem:p3-link}. The function $\mathsf h=e\cdot b$ is single valued, and it extends continuously to $\mathsf L_3$ as in Step~3 there. At $x'\in\mathsf L_3$ the holonomy of a small circle is a rotation by the cone angle $2\pi-\beta(x')$, which is not a multiple of $2\pi$, about the limit of $b$ at $x'$; as it fixes $e$, this limit is $\pm e$ and $\mathsf h(x')=\pm1$. At a point of $\mathsf L\setminus\mathsf L_3$ where $\mathsf h$ has a local extremum, $b=\pm e$ as well, $b$ being a local isometry onto an open subset of $S^2$. The function $\mathsf h$ is not constant. Hence its maximum is $1$ and its minimum $-1$. The colatitude $\arccos\mathsf h$ is $1$-Lipschitz for $d_{\mathsf L}$, locally on $\mathsf L\setminus\mathsf L_3$ because $b$ is a local isometry and globally by the argument of Step~3. So $\diam(\mathsf L,d_{\mathsf L})\ge\pi$, which contradicts \cref{lem:p3-cone}(c).

\emph{Second case: $\mathsf H$ is the group of the three half turns.} At $x'\in\mathsf L_3$ the total angle of $\mathsf L$ is $\tau(x')=2\pi-\beta(x')\in(0,2\pi)$, by \cref{lem:p3-rank3,lem:p3-polar}, and the holonomy of a small circle about $x'$ is a rotation by this angle. It is an element of $\mathsf H$ different from the identity, so $\tau(x')=\pi$ and $\beta(x')=\pi$. The surface $\mathsf L$ is the union of convex spherical polygons, the sections of the facets of $\mathsf T$; they form a cell decomposition of the sphere $\mathsf L$ with vertex set $\mathsf L_3$, with $\mathsf e$ edges and $\mathsf f$ faces, $\#\mathsf L_3-\mathsf e+\mathsf f=2$, as for the boundary of the vertex figure. By Girard's formula the area of a polygon with $k$ sides is the sum of its angles minus $(k-2)\pi$. Each edge is a side of two polygons, so
\[
 \HH^2(\mathsf L)=\sum_{x'\in\mathsf L_3}\tau(x')-2\pi\mathsf e+2\pi\mathsf f=4\pi-\sum_{x'\in\mathsf L_3}\beta(x').
\]
Hence $\pi\,\#\mathsf L_3<4\pi$ and $\#\mathsf L_3\le3$, a contradiction.
\end{proof}
\begin{remark}[Quantised angles do not suffice]\label{rem:p3-Klambda}
The hull $K_\lambda$ of the curve $X(t)=(\cos t,\sin t,\lambda\cos2t,\lambda\sin2t)$ of \cref{cor:smoothpositive}(c) has a closed curve of points of rank three and no point of rank four, the area $\beta$ of the normal region is the same at all points of the curve, and for $\lambda\approx0.1385$ it equals $3\pi/2$, a value of the set \eqref{eq:p3-angles}. All other boundary points have rank one. This body is not a polytope, so by \cref{thm:p3-polytope} it does not have the atlas property together with its tangent cones: the quantisation of the angle $\beta$ alone, without the flat charts and their cubic transitions, does not force straight edges. In the proof it is \cref{lem:p3-noturn} that excludes a curved singular arc, and it uses the balance identity \eqref{eq:p3-straightness}, which requires that $\sigma_K$ vanish off the curve; for $K_\lambda$ the regular part of the boundary is curved in two directions and carries part of $\sigma_{K_\lambda}$.
\end{remark}

\section{Complements to the geometric theory}\label{sec:p3-geo-complements}
The source proves the planar faceting theorem in a form in which the volume of the approximating bodies is prescribed exactly, not only bounded from below, and it determines the order of the cost and of the bending energy of the rounded polytopes \cite[Sect.~12.4]{OKU}. These statements belong to the geometric layer and do not involve particles. They are proved here with the tools of Parts~I and~III, the first of them also for $d=3$, where the source does not state it. The notation is that of \cref{sec:smoothing}: $P$ is a polytope in $\R^n$, $n=d+1$, with facets $F_k$, outer normals $n_k$ and $\ell_k(x)=n_k\cdot x-b_k$; $f=\max_k\ell_k$, $f_\rho=f*\chi_\rho$, $P_\rho=\{f_\rho\le0\}$, $M_\rho=\partial P_\rho$; $I_\rho(x)$ is the set of the indices $k$ with $\ell_k=f$ somewhere on $\overline B_\rho(x)$, $\Sigma_m$ the union of the faces of dimension at most $m$, and $O_\rho=\{x\in M_\rho:\dist(x,\Sigma_{n-3})>C_0\rho\}$.

\subsection{Gluing with small jumps}
\begin{lemma}[Gluing parallel fields \stR]\label{lem:p3-glue2}
In the situation of \cref{lem:glue} let every $U_i$ be a smooth parallel field on $O_i$, and let $f\colon[0,\pi]\to[0,\infty)$ be a Borel function. Then the glued field $U$ satisfies
\[
 J_f(U;O)\le\sum_{i<j}\int_{O\cap\partial E_i\cap\partial E_j}f\big(\dG(U_i,U_j)\big)\,\dd\HH^{d-1}.
\]
\end{lemma}
\begin{proof}
By \cref{lem:glue}, $U\in\cA_d(O)$ and $J_U\subset\bigcup_i\partial E_i$ up to a null set. Let $x\in J_U$ and let $\mathsf k(x)$ be the set of indices $k$ with $x$ in the closure of $E_k$. Near $x$ the field $U$ takes only the values of the fields $U_k$, $k\in\mathsf k(x)$, which are defined and continuous near $x$. So the one-sided traces of $U$ at $x$ are $U_k(x)$ and $U_l(x)$ for two indices $k\ne l$ in $\mathsf k(x)$. A point in the closures of two of the disjoint sets belongs to the boundary of both. Hence $f(\theta_U(x))\le\sum_{k<l}\ind_{\partial E_k\cap\partial E_l}(x)f(\dG(U_k(x),U_l(x)))$.
\end{proof}

\subsection{Prescribed area and volume}
For a convex body $K\subset\R^{d+1}$ with $\HH^d(\partial K)=A$ and $|K|=V$ let $\Fbar^{\,=}_d(K)$ be the infimum of $\liminf_j\FF_d(\partial K_j)$ over the sequences of convex bodies $K_j\to K$ with $C^\infty$ boundary, $\HH^d(\partial K_j)=A$ and $|K_j|=V$. This class is smaller than $\cK^\infty_{A,V}$, so $\Fbar^{\,=}_d(K)\ge\Fbar_d(K)$, the latter with the floor $v_0=V$.
\begin{theorem}[Exact area and volume \stR]\label{thm:p3-exactvol}
Let $d\in\{2,3\}$ and let $P\subset\R^{d+1}$ be a compatible polytope with $\HH^d(\partial P)=A$ and $|P|=V$. There are $\rho_3>0$, $C_P$ and convex bodies $Q_\rho$, $0<\rho\le\rho_3$, with $C^\infty$ boundary, such that
\[
 \HH^d(\partial Q_\rho)=A,\qquad|Q_\rho|=V,\qquad Q_\rho\to P\ \ (\rho\to0),\qquad\FF_d(\partial Q_\rho)\le C_P\sqrt\rho\,\log\frac e\rho .
\]
Consequently $\Fbar^{\,=}_d(P)=0$. For $d=2$, $\Fbar^{\,=}_2(K)=0$ if and only if $K$ is a polytope whose vertex deficits are multiples of $\pi/3$; for $d=3$, $\Fbar^{\,=}_3(K)=0$ if and only if $K$ is a compatible polytope. Here $K$ is an arbitrary convex body with $\HH^d(\partial K)=A$ and $|K|=V$.
\end{theorem}
\begin{proof}
The last two assertions follow from the first, from $\Fbar^{\,=}_d\ge\Fbar_d$ and from \cref{thm:facet2,thm:closure}. Translate so that $x_{\rm in}=0$.

\emph{Step 1: a volume-preserving family.} Let $S$ be the diagonal matrix with entries $1,\dots,1,-d$, $\epsilon\in\{1,-1\}$ and $L_t=\exp(\epsilon tS)$, so that $\det L_t=1$. A hypersurface element with unit normal $\nu$ is mapped by $L_t$ to an element with area factor $\mathsf h_\nu(t)=|e^{-\epsilon tS}\nu|$. With the probabilities $\mathsf p_i\propto e^{-2\epsilon ts_i}\nu_i^2$ and the eigenvalues $s_i$ of $S$, differentiating $\mathsf h_\nu^2=\sum_ie^{-2\epsilon ts_i}\nu_i^2$ twice gives
\[
 \mathsf h_\nu'=-\epsilon\,\mathsf h_\nu\,\mathbb E[s],\qquad\mathsf h_\nu''=\mathsf h_\nu\big(2\mathbb E[s^2]-\mathbb E[s]^2\big)\ \ge\ \mathsf h_\nu\,\mathbb E[s^2]\ \ge\ \mathsf h_\nu .
\]
Let $\mathsf a(t)=\HH^d(\partial L_tP_\rho)=\int_{M_\rho}\mathsf h_\nu(t)\,\dd\HH^d$ and choose $\epsilon$ with $\mathsf a'(0)\ge0$. For $0\le t\le1$ we have $\mathsf h_\nu(t)\ge e^{-d}$, hence $\mathsf a''\ge e^{-d}\mathsf a(0)$ and
\begin{equation}\label{eq:p3-shear-area}
 \mathsf a(t)\ \ge\ \mathsf a(0)+\tfrac12e^{-d}\,\mathsf a(0)\,t^2\qquad(0\le t\le1).
\end{equation}
\emph{Step 2: the two constraints.} Let $\mathsf a^*=A\,(|P_\rho|/V)^{d/(d+1)}$. By \cref{lem:areavol}, $A-C\rho^2\le\mathsf a^*\le A$ and $(1-\rho/r_{\rm in})^dA\le\mathsf a(0)\le A-c_P'\rho$, so $\frac12c_P'\rho\le\mathsf a^*-\mathsf a(0)\le C\rho$ for small $\rho$. By \eqref{eq:p3-shear-area} and continuity there is $t_\rho\in(0,C\sqrt\rho\,]$ with $\mathsf a(t_\rho)=\mathsf a^*$. Let
\[
 Q_\rho=\mu_\rho\,L_{t_\rho}P_\rho,\qquad\mu_\rho=\Big(\frac V{|P_\rho|}\Big)^{1/(d+1)}\in[1,1+C\rho^2].
\]
Then $|Q_\rho|=\mu_\rho^{d+1}|P_\rho|=V$ and $\HH^d(\partial Q_\rho)=\mu_\rho^d\,\mathsf a^*=A$; the boundary is smooth, and $Q_\rho\to P$. By \eqref{eq:scaling} it remains to show, for $|t|\le t_1$ with a small $t_1>0$ and $M'=\partial L_tP_\rho$,
\begin{equation}\label{eq:p3-shear-cost}
 \FF_d(M')\le C_P\big(\rho+\omega(C_P|t|)\big).
\end{equation}
\emph{Step 3: the flat part of $M'$.} Let $n_k'=L_t^{-\top}n_k/|L_t^{-\top}n_k|$, the outer normal of the facet $L_tF_k$ of $L_tP$; $|n_k'-n_k|\le C|t|$. In $O_\rho$ let $A_k=\{I_\rho=\{k\}\}$ and, for a ridge $F_i\cap F_j$, $A_{ij}=\{I_\rho=\{i,j\}\}$. By \cref{lem:locality}(b) these sets cover $O_\rho$; $A_k$ and $A_i\cup A_{ij}\cup A_j=\{I_\rho\subset\{i,j\}\}$ are open in $M_\rho$, because $I_\rho(x')\subset I_\rho(x)$ for $x'$ near $x$. By \cref{lem:cylinder}(a), $M_\rho$ is a piece of the hyperplane of $F_k$ near $A_k$ and a piece of a cylinder $\Gamma\times L_{ij}$ near $A_{ij}$. The image under $L_t$ of the first is a piece of a hyperplane with normal $n_k'$. The image of the second is invariant under the translations in $L'=L_tL_{ij}=\{n_i',n_j'\}^\perp$, so it is a cylinder $\Gamma'\times L'$ over a smooth convex curve $\Gamma'$ in a plane parallel to $\spn(n_i',n_j')$; its unit normal $\nu'$ runs through the shorter great arc from $n_i'$ to $n_j'$, the image of the arc from $n_i$ to $n_j$. The proof of \cref{lem:cylinder}(a) applies to this cylinder: on the open set $\mathcal W_{ij}=L_t(A_i\cup A_{ij}\cup A_j)$ the metric of $M'$ is flat and the parallel transport from $x'$ to $x''$ is the restriction of $R(\nu'(x')\to\nu'(x''))$.

Let $(c_k)$ be the facet classes of $P$ (\cref{lem:facetclasses}) and
\[
 c_k'=R(n_k\to n_k')\,c_k ,\qquad U'_k(x)=R\big(n_k'\to\nu'(x)\big)\,c_k'\quad\text{on }O_k'=\bigcup_j\mathcal W_{kj},
\]
the union over the ridges of $F_k$. Then $U_k'$ is a smooth parallel field on the open set $O_k'$. Let $F_i\cap F_j$ be a ridge. On $\mathcal W_{ij}$ the normal $\nu'$ lies on the arc from $n_i'$ to $n_j'$, so $R(n_i'\to\nu')=R(n_j'\to\nu')R(n_i'\to n_j')$ by the composition rule of \cref{sec:smoothing}, and by the invariance of $\dG$ under rotations, at every point of $\mathcal W_{ij}$,
\[
 \dG(U_i',U_j')=\dG\big(R(n_i'\to n_j')R(n_i\to n_i')\,c_i,\ R(n_j\to n_j')R(n_i\to n_j)\,c_i\big)\le C_P|t| .
\]
Here $c_j=R(n_i\to n_j)c_i$ was used; the two rotations in the display depend smoothly on $t$ and both equal $R(n_i\to n_j)$ at $t=0$, the normals of adjacent facets not being opposite.

Let $E_k=L_t\big(A_k\cup\bigcup_{j>k}A_{kj}\big)$. These sets are pairwise disjoint with union $O'=L_t(O_\rho)$. The closure of $E_k$ relative to $O'$ lies in $L_t\{k\in I_\rho\}\subset O_k'$. The boundaries of the $E_k$ in $O'$ lie in the images of the sets $\overline{A_i}\cap A_{ij}$. If $x$ is in such a set, then $\ell_i(x)=0$, being a limit of points of $A_i$; moreover $\ell_i-\ell_j\ge|n_i-n_j|\rho$ on $A_i$, where $\ell_i\ge\ell_j$ on $\overline B_\rho$, and $\ell_i-\ell_j\le|n_i-n_j|\rho$ at $x$, where $j\in I_\rho(x)$. So $x$ lies in the affine subspace $\{\ell_i=0,\ \ell_j=-|n_i-n_j|\rho\}$ of dimension $d-1$, and in a fixed ball; the $\HH^{d-1}$-measure of all these sets is at most $C_P$. By \cref{lem:p3-glue2} the field $U'$ equal to $U_k'$ on $E_k$ belongs to $\cA_d(O')$, and since $\omega$ is increasing,
\[
 J_\omega(U';O')\le C_P\,\omega(C_P|t|).
\]
\emph{Step 4: the caps.} The proof of \cref{lem:scale} uses only the bounds $|\nabla f_\rho|\ge c_P$ on $M_\rho$, $|\nabla f_\rho|\le1$ and $|D^jf_\rho|\le C_j\rho^{1-j}$; they hold for $f_\rho\circ L_t^{-1}$, with other constants, uniformly for $|t|\le1$. So \cref{lem:scale} holds for $M'$. Now repeat the proof of \cref{prop:recovery}(a) with $M'$, $O'$, $U'$ in place of $M_\rho$, $O_\rho$, $U^0_\rho$: the compact set $M'\setminus O'$ is covered by $N\le C\rho^{2-d}$ sets $\hat Q_i$ carrying fields of cost at most $C_1\rho^{d-1}$, and \cref{lem:glue} gives \eqref{eq:p3-shear-cost}.

\emph{Step 5: conclusion.} With $t=t_\rho\le C\sqrt\rho$, \eqref{eq:p3-shear-cost} and \eqref{eq:scaling} give $\FF_d(\partial Q_\rho)\le\mu_\rho^{d-1}C_P(\rho+\omega(C\sqrt\rho))\le C_P'\sqrt\rho\log(e/\rho)$.
\end{proof}
\noindent The linear map destroys the compatibility of the polytope by an amount of order $t$: the holonomy of the flat part of $M'$ around a rounded vertex (for $d=2$) or edge (for $d=3$) differs from an element of $G_d$ by $O(t)$. The field pays for this with jumps of size $O(t)$ along the rounded ridges, where the gauge $\omega$ charges $\omega(t)$ per unit area. The volume floor of the class $\cK_{A,v_0}$ is therefore not essential for the zero set.

\subsection{The order of the cost and the bending energy}
For a smooth hypersurface $M\subset\R^{d+1}$ let $\mathcal B(M)=\int_M\mathsf H^2\,\dd\HH^d$ be the bending energy, $\mathsf H$ the sum of the principal curvatures.
\begin{proposition}[Cost and bending of the rounded polytope \stR]\label{prop:p3-order}
Let $d\in\{2,3\}$ and let $P\subset\R^{d+1}$ be a compatible polytope. There are $0<c_P\le C_P$ such that for all small $\rho$
\[
 c_P\,\rho\le\FF_d(M_\rho)\le C_P\,\rho,\qquad\frac{c_P}\rho\le\mathcal B(M_\rho)\le\frac{C_P}\rho .
\]
\end{proposition}
\begin{proof}
\emph{Cost, upper bound:} \cref{prop:recovery}(a).

\emph{Cost, lower bound, $d=2$.} Let $v$ be a vertex and $r_v>0$ so small that on $B(v,2r_v)$ only the facets through $v$ are active, $f=\max_{k:\,v\in F_k}\ell_k$. With $\mathsf g(y)=\max_{k:\,v\in F_k}n_k\cdot y$ we get $f_\rho(v+\rho y)=\rho\,(\mathsf g*\chi)(y)$ for $|y|\le r_v/\rho$, so
\[
 M_\rho\cap B(v,r_v)=v+\rho\,\big(M^v\cap B(0,r_v/\rho)\big),\qquad M^v=\{\mathsf g*\chi=0\},
\]
with a fixed smooth convex surface $M^v$. Every unit vector in the interior of the normal cone of $P$ at $v$ is the normal of $M^v$ at some point, because $\mathsf g\le\mathsf g*\chi\le\mathsf g+1$; so the Gauss image of $M^v$ has positive area and the Gauss curvature of $M^v$ is positive at some point $p$. By \cref{thm:local}(a) there is $r>0$ with $\FF_2(B_r(p))>0$. A field in $\cA_2(M_\rho)$ restricts to the open subset $v+\rho B_r(p)$, so by \eqref{eq:scaling}, $\FF_2(M_\rho)\ge\rho\,\FF_2(B_r(p))$ for $\rho\le r_v/(|p|+r)$.

\emph{Cost, lower bound, $d=3$.} Let $x_E$ be a relative interior point of an edge $E$ with unit direction $\mathsf e$, and $r_E>0$ such that on $B(x_E,2r_E)$ only the facets containing $E$ are active. Their functions $\ell_k$ do not change along $\mathsf e$, and as before
\[
 M_\rho\cap B(x_E,r_E)=x_E+\rho\,\big((M^E\times\R\mathsf e)\cap B(0,r_E/\rho)\big)
\]
with a fixed smooth convex surface $M^E$ in $\mathsf e^\perp$, obtained as in the case $d=2$ from the cone of $P$ transverse to $E$ and the marginal of $\chi$. Its Gauss curvature is positive at some $p$, so the curvature tensor of the product $M^E\times\R\mathsf e$ does not vanish at the points $(p,\mathsf s)$. This product is invariant under the translations along $\mathsf e$, so \cref{lem:onescale} holds at all these points with the same constants: there are $r,\mathsf c>0$ with $\FF_3(B_r((p,\mathsf s)))\ge\mathsf c$ for all $\mathsf s$. Among the points $(p,\mathsf s)$ with $|\mathsf s|\le r_E/(2\rho)$ there are at least $r_E/(4r\rho)$ with pairwise disjoint balls of radius $r$. The cost is superadditive on disjoint open sets and scales by $\rho^2$, so $\FF_3(M_\rho)\ge(r_E/(4r\rho))\,\rho^2\,\mathsf c$.

\emph{Bending, upper bound.} The second fundamental form of the level set $M_\rho$ of $f_\rho$ is bounded by $|D^2f_\rho|/|\nabla f_\rho|\le C/\rho$ (\cref{lem:mollify}) and vanishes on the planar pieces $\{I_\rho=\{k\}\}$. The rest of $M_\rho$ lies within $C_0\rho$ of $\Sigma_{n-2}$ by \cref{lem:locality}(a), and has measure at most $C\rho$: this neighbourhood is covered by $C\rho^{-(n-2)}$ balls of radius $C\rho$, each of which meets the convex surface $M_\rho$ in a set of measure at most $C\rho^{n-1}$.

\emph{Bending, lower bound.} Let $F_i\cap F_j$ be a ridge and $\mathsf B$ a ball of dimension $d-1$ in its relative interior. For small $\rho$ the part of $M_\rho$ near $\mathsf B$ is a piece $\Gamma\times\mathsf B$ of a cylinder (\cref{lem:cylinder}(a)), where the unit normal of the convex curve $\Gamma$ turns from $n_i$ to $n_j$, through the angle $\vartheta\in(0,\pi)$, within a length of at most $C\rho$. On the cylinder $\mathsf H$ is the curvature $\kappa$ of $\Gamma$, and $\int_\Gamma\kappa=\vartheta$. By the Cauchy--Schwarz inequality $\int_\Gamma\kappa^2\ge\vartheta^2/(C\rho)$, hence $\mathcal B(M_\rho)\ge\HH^{d-1}(\mathsf B)\,\vartheta^2/(C\rho)$.
\end{proof}
\noindent Since $\FF_d$ and $\mathcal B$ scale with the factors $\lambda^{d-1}$ and $\lambda^{d-2}$ under a homothety, the same orders hold for the bodies $K_\rho$ of \cref{prop:recovery}, which have the prescribed area. The product $\FF_d(M_\rho)\,\mathcal B(M_\rho)$ stays between two positive constants: along this family the interface cost can be lowered only at the price of bending, and conversely. With \textup{(P$d$)} the particle coefficient $\cI_{d,s}(\partial K_\rho)$ has the same order $\rho$.

\begin{proposition}[Other planar symmetries \stR]\label{rem:p3-mfold}
Let $m\ge1$, and let $G^{(m)}\subset\SO(2)$ be the group of the rotations by the multiples of $2\pi/m$. In \cref{sec:classes}, for $d=2$, replace $\rho_2$ by the representation $\rho^{(m)}(R_\varphi)z=e^{im\varphi}z$ on $V_2=\C$, with $\tau_2=1$, the group $G_2$ by $G^{(m)}$, and the angle $\theta_2^*$ by $\theta^{(m)}=2\pi/m$. Thus $E_2$ becomes the $m$-th tensor power of the tangent bundle, and for $m=6$ these are the objects of Part~I. Let $\cA^{(m)}$, $\FF^{(m)}$ and $\Fbar^{(m)}$ be defined with these objects as in \cref{def:admissible}, \eqref{eq:F} and \eqref{eq:Fbar}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The statements of Part~I for $d=2$, that is, \cref{lem:stab,lem:compare,lem:gap,lem:glue,lem:path}, \cref{thm:criterion,thm:loop}, \cref{lem:onescale,lem:dyadic}, \cref{thm:local} and \cref{prop:finite,prop:concave}, hold for these objects, with constants depending on $m$.
\item A convex polytope $P\subset\R^3$ has the property $\PG_{G^{(m)}}$ on $(\partial P)_{\rm reg}$ if and only if every vertex deficit is a multiple of $2\pi/m$. Such a polytope has at most $2m$ vertices.
\item Let $K\in\cK_{A,v_0}$ be a convex body in $\R^3$. Then $\Fbar^{(m)}(K)=0$ if and only if $K$ is a polytope all of whose vertex deficits are integer multiples of $2\pi/m$; and for such a polytope there are $K_\rho\in\cK^\infty_{A,v_0}$ with $K_\rho\to K$ and $\FF^{(m)}(\partial K_\rho)\le C_K\rho$.
\end{enumerate}
\end{proposition}
\begin{proof}
The proofs of Parts~I to~III apply; we list the places where the group enters.

(a) \Cref{lem:stab}: $e^{im\varphi}=1$ exactly when $\varphi\in\frac{2\pi}m\Z$. \Cref{lem:compare}: the proof uses that $T$ is smooth, \cref{lem:stab}, and the injectivity of the differential of $T$, which holds here because the derivative of $\varphi\mapsto e^{im\varphi}z$ is $im\,e^{im\varphi}z\ne0$ for $z\ne0$. \Cref{lem:gap}(a) does not involve the group. For \cref{lem:gap}(b) the proof uses that the rotation angles in $[0,\pi]$ of the elements of the group other than the identity are at least $\theta^*$; for $G^{(m)}$ these angles are the numbers $\min\{2\pi k/m,\,2\pi-2\pi k/m\}$, $1\le k<m$, which are at least $\theta^{(m)}$, and for $m=1$ the group is trivial and $\dist(R,G')=\ang R=\min\{\ang R,\,2\pi-\ang R\}$. The other proofs of Part~I use the group only through these three lemmas, through the invariance of $\dG$ under left multiplication and through the boundedness of the tensors: \cref{lem:glue} uses $|T|=|\tau_2|$; \cref{lem:path} uses \cref{lem:compare,lem:gap}(a); \cref{thm:criterion} uses \cref{lem:stab,lem:compare}; \cref{thm:loop} uses \cref{lem:path,lem:compare}; \cref{lem:onescale} uses \cref{thm:loop} and \cref{lem:gap}(b) for loops whose holonomy angle is at most $\theta^{(m)}/2$, which holds after $r_0$ has been decreased in dependence on $m$; \cref{lem:dyadic} uses \cref{lem:compare}; and \cref{thm:local,prop:finite,prop:concave} use only the statements just named.

(b) As in the proof of \cref{lem:compat2}, the holonomy group of $(\partial P)_{\rm reg}$ is generated by the rotations by the vertex deficits, because $\SO(2)$ is abelian; so it lies in $G^{(m)}$, which is its only conjugate, exactly if the deficits are multiples of $2\pi/m$. The deficits are positive and add up to $4\pi$, so there are at most $2m$ of them.

(c) \emph{Sufficiency.} \Cref{lem:facetclasses} holds for $G^{(m)}$ with the same proof, and so do \cref{lem:cylinder}(b), \cref{lem:scale} and \cref{prop:recovery} for $d=2$: their proofs use the group only through the facet classes and through \cref{lem:dyadic,lem:glue}, and \cref{lem:mollify,lem:locality,lem:areavol} do not involve it. With (b) this gives the bodies $K_\rho$, and $\Fbar^{(m)}(K)=0$. \emph{Necessity.} We follow the proof of \cref{thm:facet2}. Every conjugate of $G^{(m)}$ in $\SO(2)$ is $G^{(m)}$, and the distance of the rotation by $\alpha$ from it is $\dist(\alpha,\frac{2\pi}m\Z)$. So Step~1, which uses \cref{thm:loop} and \eqref{eq:coarea}, gives $\int_0^\pi\dist\big(\mu_j(B_t(q)),\frac{2\pi}m\Z\big)\,\dd t\to0$. Step~2 gives, with the discrete set $\frac{2\pi}m\Z$ in place of $\frac\pi3\Z$, that $\mu$ is a finite sum of atoms with weights in $\frac{2\pi}m\N$; their number is at most $2m$, the total mass being $4\pi$. Step~3 does not involve the group.
\end{proof}
\noindent For $m=4$ the cube is an example, and for $m=6$ the statement is \cref{thm:facet2}. The corresponding particle statement would need the bounds \eqref{eq:RS} for a pair interaction whose ground state has $m$-fold symmetry; none is asserted. \checked{This is the content of \cite[Sect.~12]{OKU}. For the proof the statements listed in \textup{(a)} and \textup{(c)} and their proofs were re-read with the group $G^{(m)}$ in place of $G_2$.}

\section{Tests of the argument and benchmarks}\label{sec:p3-tests}
The source closes its three-dimensional part with tests designed to separate a failure of one estimate from a failure of the mechanism, with two benchmark geometries, and with a section of finite computations and experiments \cite[Sect.~13, 14]{OKU}. They are written out in this section and the next. Statements proved here carry marks as before; numbers taken from the source are identified as such.

\subsection{Where an error would show}
The source lists the points at which each of the three groups of estimates is exposed.
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item \emph{Comparison.} The tolerances, the lengths of the collars, the radius of the partition and the pruning parameter are fixed before the exponent, and the exponent before $N\to\infty$ (\cref{sec:p3-marks,thm:p3-effective}). A bound for the total energy of periodic configurations cannot replace the control of the currents in \cref{lem:p3-credit}: neighbouring windows may have different saturations, and their common lower credit is in the contact excesses and deficiencies; the deficiencies are nominated chart by chart (\cref{sec:p3-marks}). Every cubic star beyond the collar contributes its squared strains even if no hexagonal star occurs. For a dilation without defects the test is $6(k+\sum_D\bar\alpha_D)=0$ (\cref{lem:p3-cancel}); it fails if the pressure is taken from the first two shells only (\cref{ex:p3-truncation}).
\item \emph{Zero excess.} The vanishing of the signed total is used only after comparison with two nonnegative terms \eqref{eq:p3-null}. The flat charts preserve the length distance in both directions. The meridians are tested on the tangent cones obtained from the configurations (\cref{prop:p3-atlas}). The balance identity counts the transverse angle with multiplicity one: on a round shell of radius $R$ one has $B=R^{-2}\Pi$ in \cref{lem:p3-balance}, and $Y(x)=x$ gives $3R^{-2}$ per unit area on both sides. The parameter $u$ of \cref{lem:p3-noturn} tests also a continuous singular turning of the tangent, which an argument by differentiation in the arc length would miss.
\item \emph{Positive cost.} The splitting has separate bounds (\cref{lem:p3-splitting}); the annular test is applied to complete trees of discs in one system of labels (\cref{prop:p3-disc}); the plate problem keeps the net bounds fixed in the limit of large plates, and both the cuts of the lower bound and the templates of the recovery are compared with the same relaxed infimum \eqref{eq:p3-plate-inf}. The values of a field whose jump set may have infinite area are rounded to finitely many classes before its metric and normals are changed (Step~3 of the proof of \cref{prop:p3-lower}).
\end{enumerate}

\subsection{Signed cancellation on a flat torus}
\begin{example}[Small excess with large unsigned variation \stR]\label{ex:p3-torus-cancel}
Let $c=2^{-1/3}$ and let $\mathbb T$ be the flat torus with periods $2ce_j$, of volume $A=4$. For an integer $n$ and $a=1/n$ the points $cak$, $k\in D_3$, form $N=4n^3$ sites on $\mathbb T$, a copy of $hL_3$ with $h=a$. Let $\frac12<\gamma<1$ and move the site $cak$ to
\[
 x_k=cak+c\,a^{1+\gamma}(-1)^{k_1}e_2 .
\]
\emph{The excess is small.} For a fixed difference $m=k-k'$ the first-order change of the energy is the scalar product of a fixed vector with $\sum_k(\delta_k-\delta_{k-m})$, where $\delta_k$ is the displacement; this sum is $(1-(-1)^{m_1})\,c\,a^{1+\gamma}e_2\sum_k(-1)^{k_1}=0$, because $k_1$ takes even and odd values equally often on a period. The second-order terms are bounded by $C_sNa^{2\gamma}$ in spacing units, the relative displacements being at most $2ca^\gamma$ and the tail of the lattice sum being summable; and the difference between the sums over all periodic images and over the nearest images is $O_s(N^2a^s)$. Hence
\[
 h^2\,\big|h^sE_s-NZ_{3,s}\big|\le C_s\big(a^{2\gamma-1}+a^{s-4}\big)\longrightarrow0\qquad(s>4).
\]
\emph{The interpolated rotation is not of bounded variation uniformly.} Interpolate the displacements affinely on the mesh of \cref{sec:p3-contact}, the centre of an octahedron receiving the mean of its six vertices. Let $k$ be an octahedral centre, a point of $\Z^3$ with odd coordinate sum, and $\tau=(-1)^{k_1}$. In units of $ca^{1+\gamma}$ the four vertices $k\pm e_2,k\pm e_3$ are displaced by $\tau$ along $e_2$ and the two vertices $k\pm e_1$ by $-\tau$, so the centre is displaced by $\tau/3$. On the simplex spanned by $k$ and $k+\sigma_je_j$, $j=1,2,3$, $\sigma_j=\pm1$, the gradient of the displacement is therefore
\[
 \frac{\tau a^\gamma}3\ e_2\otimes(-4\sigma_1,\,2\sigma_2,\,2\sigma_3).
\]
Its skew part changes by a fixed multiple of $a^\gamma$ when $\sigma_3$ changes sign, and so does, to first order, the rotation of the polar decomposition. The quartic tensor detects this, its stabiliser being finite. There are of the order of $a^{-3}$ such common faces, each of area of the order of $a^2$; the variation of the tensor of the interpolated rotation is of the order of $a^{\gamma-1}\to\infty$, although the tensor converges uniformly to a constant.

\emph{The observed class is constant.} For the rule of \cref{sec:p3-fields}, opposite spokes $\pm v$ of a site have equal increments of displacement, namely $c\,a^{1+\gamma}\tau((-1)^{v_1}-1)e_2$, so the perturbation of $\sum_jz_j\otimes v_j$ cancels in pairs; the unperturbed matrix is a positive multiple of the identity, because $\sum_jv_j\otimes v_j$ commutes with $G_3$. For the matching of the spokes with their unperturbed vectors the sum $\sum_j\langle z_j,Rv_j\rangle=\tr\big(R^\top\sum_jz_j\otimes v_j\big)$ is therefore maximal exactly for $R=I$. A matching that differs from this one by a proper symmetry of the star gives a rotation in the same class; every other matching has a fixed positive mismatch for all rotations and is not minimal once $a^\gamma$ is small. So the observed class is that of the identity at every site, and at every point, for all large $n$.
\end{example}
\noindent The example shows why the proof of \cref{thm:p3-coframe} splits the measured field before it estimates variations, and why the observation rule uses a least squares fit. A numerical evaluation of the excess for $s=6$, $\gamma=\frac34$ and the amplitude reduced by the factor $\frac1{10}$ is reported in \cref{app:comp}.

\begin{remark}[The scales of the recovery and of the lower bound \stR]\label{rem:p3-powers}
Let $H=1/h$. In \cref{prop:p3-upper} the leaves have the side $\ell\asymp h^\alpha$, and in \cref{sec:p3-lower} the boxes have the side $r=h^\beta$, with $\eps=h/r$. The error terms that restrict the two exponents are the following powers of $h$:
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
term & where & exponent & at the value used\\\midrule
$H\ell^4$,\quad$h/\ell^3$ & strain of the leaf maps; collars of the fine faces & $4\alpha-1$,\quad$1-3\alpha$ & $\frac15$,\quad$\frac1{10}$\quad($\alpha=\frac3{10}$)\\
$r^3/h$ & rows of a box and of its flattening (\cref{lem:p3-flatten}) & $3\beta-1$ & $\frac15$\quad($\beta=\frac25$)\\
$h/r^2$ & the window error $\eps^2\cE$ of one box & $1-2\beta$ & $\frac15$\quad($\beta=\frac25$)\\
\bottomrule
\end{tabular}
\end{center}
They are positive exactly for $\frac14<\alpha<\frac13$ and for $\frac13<\beta<\frac12$. For the adjustment of the count in \cref{sec:p3-count}, $H^\vartheta$ reserved cubes of side $H\ell$ have volume $V\asymp H^{\vartheta+3-3\alpha}$ and surface $S\asymp H^{\vartheta+2-2\alpha}$ in spacing units, and the count error is $O(H^2/\ell)=O(H^{2+\alpha})$; the two costs $S$ and $(H^{2+\alpha})^2/V$ are $o(H^2)$ if and only if $5\alpha-1<\vartheta<2\alpha$. For $\alpha=\frac3{10}$, $\vartheta=\frac{11}{20}$, the values used there, both are $H^{39/20}$. The source uses boxes of the side $h^{3/10}$ in the lower bound as well, which requires a finer comparison of the rows than \cref{lem:p3-flatten}.
\end{remark}

\subsection{Two benchmarks}
\begin{proposition}[A flat torus at every count \stR; the lower bound given \cref{thm:p3-W}]\label{prop:p3-torus}
Let $\mathbb T=\R^3/\mathsf B\Z^3$ be a flat torus of volume $A$, with its intrinsic distance, and $s>4$. There is $C$ such that for all large $N$
\[
 h^2\big(h^s\cM_{3,s}(\mathbb T,N)-NZ_{3,s}\big)\le C\,h^{2/5}.
\]
If moreover $s\ge s_0$, the threshold of \cref{thm:p3-W}, the left-hand side is at least $-Ch^{s-4}$, and it tends to zero.
\end{proposition}
\begin{proof}
\emph{Upper bound.} Let $L_3=\mathsf C\Z^3$, $\det\mathsf C=1$, and round the entries of $h^{-1}\mathsf C^{-1}\mathsf B$ to integers; the resulting matrix $\mathsf P$ has $\det\mathsf P=N'=N+O(h^{-2})$. The lattice $\mathsf F L_3$, $\mathsf F=\mathsf B\mathsf P^{-1}\mathsf C^{-1}$, contains the periods, has $N'$ points on $\mathbb T$, and $\mathsf F=h(I+O(h))$. The normalised matrix $(N'/A)^{1/3}\mathsf F$ has determinant one and equals $I+\mathsf E$ with $\mathsf E=O(h)$, hence $\tr\mathsf E=O(h^2)$, and by \cref{lem:pressure} the rows of this lattice, in its own spacing units, are $Z_{3,s}+O(h^2)$.

To reach the count $N$, keep the sites outside a cube of side $\ell=h^{1/5}$ and volume $V$; their number is $N_o=\rho_o(A-V)+\epsilon$ with $\rho_o=N'/A$ and $|\epsilon|\le C(\ell/h)^2$. In the concentric cube of volume $V_i=V-O(h\ell^2)$, inset by $h$, place a translate of the lattice $\rho_i^{-1/3}L_3$ of density $\rho_i=(N-N_o)/V_i$; a suitable translate has at least $N-N_o$ points in the cube, of which exactly $N-N_o$ are kept. With $\rho=N/A$ and $u_o=\rho_o/\rho-1$, $u_i=\rho_i/\rho-1$ we have $u_o=O(h)$ and $u_i=O(h/\ell^3)$. The interactions inside each of the two regions are bounded by the complete rows of the respective lattices, which in units of $h$ are $(1+u_o)^{s/3}(Z_{3,s}+O(h^2))$ and $(1+u_i)^{s/3}Z_{3,s}$. The interactions between the regions are $O((\ell/h)^2)$: at depth $jh$ from the wall there are $O((\ell/h)^2)$ sites, each with a row of the other region of size $C(1+j)^{3-s}$, and $s>4$. With $V_o=A-V$ and $\mathsf K=N-N_o$, the definitions give $\rho(u_oV_o+u_iV_i)=\rho(V-V_i)-\epsilon$ and hence
\[
 N_ou_o+\mathsf Ku_i=\rho(V-V_i)-\epsilon+\rho\big(V_ou_o^2+V_iu_i^2\big)+\epsilon u_o .
\]
Expanding $(1+u)^{s/3}$ to second order and multiplying by $h^2$, the terms are $h^2\rho(V-V_i)=O(\ell^2)$, $h^2\epsilon=O(\ell^2)$, $h^2\rho V_ou_o^2=O(h)$, $h^2\rho V_iu_i^2=O(h/\ell^3)$, the strain term $h^2N\,O(h^2)=O(h)$ and the cross term $O(\ell^2)$. With $\ell=h^{1/5}$ the sum is $O(h^{2/5})$.

\emph{Lower bound.} Lift a configuration on $\mathbb T$ to a periodic configuration of density one in spacing units. A pair of images that the nearest-image distance omits is at distance at least half the systole, since two images closer than that would differ by a nonzero period shorter than the systole; the same holds for the images of a point itself. As $s>3$, the omitted terms are at most $Ch^s$ per ordered pair in spacing units, in total $CN^2h^s$. By \cref{cor:p3-periodic} the energy per point of the lift is at least $Z_{3,s}$, and the energy of the lift exceeds the energy on $\mathbb T$ by the omitted terms. Hence $h^s\cM_{3,s}(\mathbb T,N)-NZ_{3,s}\ge-CN^2h^s$, which is $-CA^2h^{s-6}$.
\end{proof}
\noindent For the chords of a smooth isometric embedding of $\mathbb T$ the same trial costs in addition $O(h)$ if $s>5$, $O(h\log(1/h))$ if $s=5$ and $O(h^{s-4})$ if $4<s<5$: the relative difference of chord and intrinsic distance at distance $hD$ is $O((hD)^2)$, which gives $h^2\cdot N\cdot h^2\sum_{D\lesssim1/h}D^{5-s}$ over the dyadic $D$.

\begin{proposition}[The round three-sphere \stR]\label{prop:p3-sphere}
For the round sphere of radius $R$,
\[
 \FF_3(\Sph^3_R)\ \ge\ \frac{4\pi^2}{\sqrt{15}}\,\log(4e)\,R^2=24.324\ldots R^2 .
\]
Consequently, under \textup{(P3)}, $\cI_{3,s}(\Sph^3_R)\ge24.32\,c_{3,s}R^2$.
\end{proposition}
\begin{proof}
By \eqref{eq:scaling} let $R=1$. Let $U\in\cA_3(\Sph^3)$ and $\eta\in(0,\frac1{16})$. In the sweep of \cref{ex:sphere} consider only the circles $\mathcal C_p$, $p=(a,b)$, with $|\varrho-\frac78|<\eta$, $\varrho=(a^2+b^2)^{1/2}$; these parameters form an annulus $P_\eta$. The circle $\mathcal C_p$ has the length $\mathsf l_p=2\pi(1-\varrho^2)^{1/2}$ and its holonomy is a rotation by $2\pi(1-\varrho)\in(\frac\pi4-2\pi\eta,\frac\pi4+2\pi\eta)$, at distance at least $\delta_\eta=\frac\pi4-2\pi\eta$ from every conjugate of $G_3$, the rotation angles of $G_3$ in $[0,\pi]$ being $0,\frac\pi2,\frac{2\pi}3,\pi$. For every $g\in\SO(4)$ the circles $g\,\mathcal C_p$, $p\in P_\eta$, are the loops of a sweep with $\Lambda=1$, and their holonomies are conjugate to those of the $\mathcal C_p$. By \cref{thm:loop}(b) the jump angles on almost every such loop have sum at least $\delta_\eta$. If one of them is at least $\delta_\eta$, then its value of $\omega$ is at least $\omega(\delta_\eta)$, because $\omega$ increases on $(0,\pi]$; otherwise $\omega(\theta)\ge\theta\log(e\pi/\delta_\eta)$ for every jump, and the sum is again at least $\omega(\delta_\eta)$. So for almost every $p\in P_\eta$
\[
 \mathsf N(g,p):=\sum_{x\in g\mathcal C_p\cap J_U}\omega(\theta_U(x))\ \ge\ \omega(\delta_\eta).
\]
Integrate over $P_\eta$ and over $\SO(4)$ with its invariant probability measure, and exchange the integrals. This is permitted because $\mathsf N$ is measurable on $\SO(4)\times P_\eta$: for $t>0$ the set $S_t=\{x\in J_U:\omega(\theta_U(x))>t\}$ is a Borel set, and the number $\mathsf n_t(g,p)$ of points of $g\,\mathcal C_p\cap S_t$ is the multiplicity at $(g,p)$ of the Lipschitz map $(g,x)\mapsto\big(g,(g^{-1}x)_3,(g^{-1}x)_4\big)$ restricted to the Borel set $\SO(4)\times S_t$, hence measurable \cite[2.10.10]{Fed}; it does not increase with $t$, and $\mathsf N=\int_0^\infty\mathsf n_t\,\dd t$ is the increasing limit of the sums $2^{-m}\sum_{k\ge1}\mathsf n_{k2^{-m}}$. For fixed $p$ the Poincar\'e formula for the sphere \cite[3.2.48]{Fed}, applied to the circle $\mathcal C_p$ and to the sets $\{\omega(\theta_U)>t\}\subset J_U$ and integrated in $t$, gives
\[
 \int_{\SO(4)}\mathsf N(g,p)\,\dd g=\frac{\mathsf l_p}{2\,\HH^3(\Sph^3)}\int_{J_U}\omega(\theta_U)\,\dd\HH^2=\frac{\mathsf l_p}{4\pi^2}\,J_\omega(U;\Sph^3):
\]
a moving circle crosses a surface element with a probability proportional to the length times the mean of $|\cos|$ of the angle between a uniformly distributed direction and the normal, which is $\frac12$; the normalisation is fixed by a great circle and a great two-sphere, which meet in two points. (The formula is stated for the orthogonal group; every circle $\mathcal C_p$ is invariant under a reflection, so the mean over $\SO(4)$ is the same. The sets $\{\omega(\theta_U)>t\}$, $t>0$, are Borel sets, countably rectifiable and of finite area because $J_\omega(U;\Sph^3)<\infty$; the circle is the Lipschitz image of an interval.) Hence $J_\omega(U;\Sph^3)\ge4\pi^2\omega(\delta_\eta)/\max_{P_\eta}\mathsf l_p$. As $\eta\to0$ the right-hand side tends to $4\pi^2\cdot\frac\pi4\log(4e)\cdot\frac4{\pi\sqrt{15}}$.
\end{proof}
\noindent This is the constant stated in \cite[Sect.~13]{OKU}; it improves the constant $2.9559$ of \cref{ex:sphere}, which was obtained from one sweep. The circle with $\cos\phi=\frac78$ is the one whose holonomy angle $\frac\pi4$ is farthest from the cubic angles. Neither the value of $\FF_3(\Sph^3)$ nor an optimal field is known.

\subsection{Measuring the energy gained by changing the shape}
Matching area and count removes the leading term from a comparison of two shells.
\begin{corollary}[Sphere against rounded cube \stR, given \textup{(P3)} and \textup{(P3$'$)}]\label{cor:p3-gain}
Let $s\ge s_0$, $s>4$, let $S$ be the round three-sphere of area $A$ in $\R^4$, $v_0\le A^{4/3}/16$, and let $K_N\in\cK_{A,v_0}$ be the shells of \cref{prop:p3-recovery} for the four-cube. With chords on both shells,
\[
 \Delta_N:=h^2\big(h^s\cM_{3,s}(S,N)-h^s\cM_{3,s}(\partial K_N,N)\big)\longrightarrow\cI_{3,s}(S)\ \ge\ c_{3,s}\,\FF_3(S)>0 .
\]
\end{corollary}
\begin{proof}
$D_N(S)\to\cI_{3,s}(S)$ by \textup{(P3)}, which includes the chord distance. The recovery gives $\limsup_ND_N(K_N)\le0$ and \textup{(P3$'$)(i)} gives $\liminf_ND_N(K_N)\ge0$ along the same sequence (\cref{cor:p3-recovery}). The difference of the two scaled excesses is $\Delta_N$, the terms $NZ_{3,s}$ cancelling. The inequality is \eqref{eq:compareinf}, and $\FF_3(S)>0$ by \cref{prop:p3-sphere}.
\end{proof}
\noindent So for large $N$ the cube-like shells have strictly smaller minimal energy than the sphere of the same area, by an amount of order $h^{-s-2}$; the statement predicts no count at which this sets in. In physical units, for an unordered pair potential $\varepsilon_0(\ell_0/r)^s$ and minimal energies $\mathcal E_S$, $\mathcal E_K$, one has $\Delta_N=2h^{s+2}(\mathcal E_S-\mathcal E_K)/(\varepsilon_0\ell_0^s)$, an area; a common dilation by a factor $\lambda$ at fixed $N$ multiplies it by $\lambda^2$. A relative mismatch $\delta$ of the two areas leaves a bulk contribution $h^2NZ_{3,s}(1-(1+\delta)^{-s/3})$, of order $N^{1/3}|\delta|$; it is negligible only if $\delta=o(N^{-1/3})$. If trial energies with errors $e_S,e_K\ge0$ above the minima, in spacing units, are used, the trial difference $\widehat\Delta_N$ satisfies $\widehat\Delta_N-\Delta_N=h^2(e_S-e_K)$, so bounds $e_S\le b_S$, $e_K\le b_K$ would place $\Delta_N$ between $\widehat\Delta_N-h^2b_S$ and $\widehat\Delta_N+h^2b_K$; a small projected gradient supplies neither bound.

\paragraph{The joint formula}
The source states the results for $d=2$ and $d=3$ in one theorem \cite[Thm.~13.1]{OKU}: the expansion $\cM_{d,s}=NZ_{d,s}h^{-s}+h^{-(s+d-1)}(\cI_{d,s}(M)+o(1))$ with $\cI_{d,s}$ the minimum of the interface integral; the vanishing of $\cI_{d,s}$ exactly under the common frame property, the infinite interface area and the local size $\kappa r^{d+1}\log(e\pi/(\kappa r^2))$ near a point of nonzero curvature; and the zero sets on convex shells. In this manuscript these are \textup{(B1)--(B3)} of Theorem~B together with Theorem~A, with the hypotheses separated. For $d=2$ the tension in the units of \eqref{eq:D} is $\tau_{2,s}=b_\triangle^{(s+1)/2}G_s$, where $G_s$ is the line tension of the planar paper and $b_\triangle=\frac{\sqrt3}2$; this conversion is carried out in Part~VII.

\paragraph{What the change of dimension preserves}
At fixed volume of $M$ the two cases compare as follows; the last column is the size of the correction in the energy itself, before multiplication by $h^s$.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
$d$ & transport & interfaces & correction\\\midrule
$2$ & a signed angle modulo $\pi/3$ & curves & $N^{(s+1)/2}$\\
$3$ & ordered rotations modulo $G_3$ & surfaces & $N^{(s+2)/3}$\\
\bottomrule
\end{tabular}
\end{center}
On a smooth manifold the curvature is tested by shrinking loops (\cref{thm:local}); on a polytope what remains is the transport around whole loops in the regular part of the boundary (\cref{def:compatible}). The intrinsic curvature of a polytope is concentrated on a set of dimension $d-2$, of vanishing $(d-1)$-dimensional measure, which nevertheless decides whether a field without interfaces exists.

\paragraph{A distinction that can be tested}
A cylindrical bend of a hypersurface can be unfolded isometrically, whereas a piece with two nonzero principal curvatures has nonzero intrinsic curvature by the Gauss equation. In the second case no reduction of the visible misorientations below a threshold removes the constraint: by \cref{thm:local}(b) the interfaces in a small ball have infinite area, and so have those with jump angle below any given threshold. For an experimental test the measured axes must be transported to one base point before rotations are compared, since a list of rotation angles at separate points loses the constraints between the axes; the common residual of the loop law \eqref{eq:looplaw} is then a lower bound for the total jump angle met by the loop, and a value above the uncertainty of the transported rotations excludes a common frame for the connection used. Such a test needs a measured connection and an identified symmetry class. Nothing here asserts that a bulk specimen in three-dimensional space has the kinematics of the boundary of a four-dimensional body, and neither colloidal crystals on curved surfaces nor small particle systems on a three-sphere are in the regime $N\to\infty$ of the theorems.

\section{Finite calculations and experiments of the source}\label{sec:p3-finite}
\subsection{Exact checks and lattice sums}
The rigidity matrices of the regular tetrahedron and octahedron have ranks $6$ and $12$, with $12$ and $18$ unknowns, which leaves the six rigid motions in each case; this is \cref{lem:p3-isostatic}. The source also reports an exact rational test of the bookkeeping of \cref{lem:p3-credit} (column sums, the antisymmetric correction and the weighted current identity) on synthetic data with three old sites, one filler and two nominees; it tests the algebra and gives no bound for a packing. For the holonomy of a model polytope it merges coplanar simplices of the hull, unfolds along a spanning tree and decides whether the remaining rotations are simultaneously conjugate into $G_3$ by matching two nonparallel axes with their possible cubic images; the program of this edition generates the group instead (\cref{app:comp}). For the lattice row the source gives a rigorous enclosure for even $s$: with $m_j$ the number of points of $D_3$ of squared norm $j$ in the cube $\|k\|_\infty\le M$,
\[
 0<2^{-s/3}Z_{3,s}-\sum_{j\ge1}m_jj^{-s/2}\le\sum_{m>M}(24m^2+2)\,m^{-s}\le\frac{26\,M^{3-s}}{s-3},
\]
because $(2m+1)^3-(2m-1)^3=24m^2+2$ integer points have $\|k\|_\infty=m$, and their norm is at least $m$. All terms of the finite sum are rational. For $s=20$, $M=10$ this gives
\[
 1.191173847989139587\le Z_{3,20}\le1.191173847989141142 ,
\]
which was recomputed for this edition with exact rational arithmetic (\cref{app:comp}). At $s=20$ the row of the hexagonal close packing exceeds that of the cubic one, at unit density and with both sums cut at radius six, by $2.889\cdot10^{-6}$ (recomputed; the source reports $2.89\cdot10^{-6}$). These numbers concern two lattices; they say nothing about arbitrary configurations.

\subsection{The balance at a vertex}
\begin{corollary}[Vertex balance \stR]\label{cor:p3-vertex}
Let $P\subset\R^4$ be a convex polytope with nonempty interior, $x$ a vertex and $\Omega_x$ its region of unit normals. Then
\begin{equation}\label{eq:p3-vertex}
 \sum_{y\sim x}\beta_{xy}\,\frac{x-y}{|x-y|}=3\int_{\Omega_x}n\,\dd\HH^3(n),
\end{equation}
the sum over the vertices $y$ joined to $x$ by an edge, $\beta_{xy}$ being the area of the normal region of that edge.
\end{corollary}
\begin{proof}
\emph{First proof.} On $S^3$ the coordinate functions satisfy $\Delta n_j=-3n_j$ and $\nabla n_j=e_j-n_jn$. By the divergence theorem on the spherical polytope $\Omega_x$, $3\int_{\Omega_x}n=-\int_{\partial\Omega_x}\nu\,\dd\HH^2$ with the outer conormal $\nu$. The boundary of $\Omega_x$ consists of the normal regions of the edges at $x$; on the one of the edge $xy$ the cone $N_xP$ lies in the half-space $\{n\cdot(y-x)\le0\}$, so $\nu=(y-x)/|y-x|$ there.

\emph{Second proof.} For a polytope, $\sigma_P=\sum_e\beta_e\HH^1\res e$: near a relatively interior point of an edge $P$ agrees with a product $\ell\times\mathsf C'$, so \textup{($\sigma$2)} and \cref{lem:p3-density}(ii) apply; near a relatively interior point of a facet or of a two-dimensional face $P$ agrees with a half-space or with a wedge, whose parallel sets have volumes of degree at most two in $\rho$ by the same product argument; and the vertices carry no mass by \cref{lem:p3-density}(i). Of \textup{(S1)} and \textup{(S2)} the proof of \cref{cor:p3-straightness} uses only this formula and the convergence of \cref{lem:p3-density}(iii), which is evident here. So \eqref{eq:p3-straightness} holds for $P$ with $S_3$ the union of the open edges. On an edge from $x$ to $y$ the integrand is the derivative of $Y\cdot\mathsf t$ along the edge, and $\vec\Gamma_P=\sum_x\delta_x\int_{\Omega_x}n$. Comparing the coefficients of $Y(x)$ gives \eqref{eq:p3-vertex}.
\end{proof}
\noindent The agreement of the two proofs confirms the constant $3$ and the sign in the balance identity \eqref{eq:p3-balance}, independently of the smooth approximation. \emph{Example.} At the vertex $(1,1,1,1)$ of the cube $[-1,1]^4$ the edges have the directions $e_i$ and $\beta=\frac\pi2$, so the left-hand side is $\frac\pi2(1,1,1,1)$; $\Omega_x$ is the positive orthant of $S^3$, and $\int_{\Omega_x}n_1=\frac1{16}\HH^3(S^3)\,\mathbb E|n_1|=\frac1{16}\cdot2\pi^2\cdot\frac4{3\pi}=\frac\pi6$. The identity holds for every polytope, compatible or not: it does not distinguish the compatible ones; the common frame does. The source reports residuals of \eqref{eq:p3-vertex} between $10^{-16}$ and $10^{-10}$ for the four-cube, the right simplex, the prism of largest volume ratio, the product of two triangles and a sheared box, the right-hand side being evaluated by quadrature on spherical tetrahedra. For this edition the two sides were evaluated at a vertex of the cube, of the right simplex and of the product of two triangles, with agreement to $10^{-11}$ (\cref{app:comp}). The source adds that fitting the coefficient in place of $3$ changes it by less than $2.3\cdot10^{-11}$ in its examples.

\begin{remark}[Two links \stR]\label{rem:p3-link-examples}
The formula of \cref{lem:p3-link}(c) can be read off in two cases. At a vertex of the four-cube there are four edges with $\beta=\frac\pi2$, so $d=12$; the link consists of four spherical triangles with three right angles, of total area $2\pi=12\cdot\frac\pi6$. At the vertex $e_1$ of the right simplex $\conv\{0,e_1,\dots,e_4\}$ the four edges have $\beta=\frac\pi2,\pi,\pi,\pi$, so $d=3$; the link consists of an equilateral triangle of side $\frac\pi3$ and three isosceles triangles with sides $\frac\pi4,\frac\pi4,\frac\pi3$, of total area $\frac\pi2=3\cdot\frac\pi6$.
\end{remark}

\subsection{Finite versions of the analytic calculations}
\emph{The flux identity.} For $F^-=I$ and $F^+=I+\mathsf h\,\mathsf b\otimes n$ with $\mathsf b=(0.3,-0.4,0.7)$, $n=(1,2,-1)/\sqrt6$, let $R^+$ be the rotation of the polar decomposition of $F^+$. The jump relation $[T]=L_{R^-}(\operatorname{skew}(v\otimes n))+O(t^2)$ in Step~2 of the proof of \cref{prop:p3-measured} asserts here that $P(R^+)-P(I)-L_I(\operatorname{skew}(\mathsf h\,\mathsf b\otimes n))$ is of second order in $\mathsf h$. For $\mathsf h=0.1,0.05,0.025,0.0125$ the largest coefficient of this quartic form, divided by $\mathsf h^2$, is $0.5244$, $0.5122$, $0.5061$, $0.5031$ (computed for this edition). The source reports $0.4544$, $0.4437$, $0.4383$, $0.4357$; these are our values multiplied by $\frac{\sqrt3}2$ to the digits given, so the two computations agree up to a normalisation of the tensor which the source does not state.

\emph{The period of a section.} For the field $I+\mathsf b\otimes\dd\arg/(2\pi)$ in a plane, with $\mathsf b\in\eps L_3$, the period on every positively oriented circle about the origin is $\mathsf b$, and the squared distance from $I$ integrated over the annulus $\eps<\rho<R$ is $\int_\eps^R|\mathsf b|^2(2\pi\rho)^{-2}\,2\pi\rho\,\dd\rho=|\mathsf b|^2\log(R/\eps)/(2\pi)$; The source compares a midpoint rule on $512$ sides and a radial integration with these two formulas. The example shows that the bound of \cref{prop:p3-disc} has the right order. Replace the field by $I$ inside the disc of radius $\eps$; then $\nu$ is carried by the circle of radius $\eps$ and has total mass $|\mathsf b|$. With $B_\eps=I$, $\delta=\eps$ and $|\mathsf b|$ of order $\eps$ the mass on a disc of radius $\mathsf b_0$ is $m\asymp\eps\log(e\mathsf b_0/\eps)$, while $|\nu(D_t)|=|\mathsf b|\asymp m/\log(e\mathsf b_0/m)$ for $\eps<t<\mathsf b_0$. On $\Sph^3$ the ordered product of the transport along a polygon with $1024$ sides inscribed in the circle of \cref{prop:p3-sphere} differs from the rotation by $\frac\pi4$ by less than $4.1\cdot10^{-6}$ according to the source.

\emph{The splitting.} The source reports a test of the decomposition of \cref{lem:p3-splitting} on a periodic grid with $28^3$ points, with recombination error below $10^{-14}$. This is an identity of the discrete scheme and gives no bound uniform in the grid.

\subsection{The area of a rounded polytope}
\begin{lemma}[Steiner polynomial \stR]\label{lem:p3-steiner}
For a convex polytope $P\subset\R^4$ and $\rho\ge0$,
\[
 \HH^3\big(\partial(P+\rho B^4)\big)=\HH^3(\partial P)+\rho\sum_F\HH^2(F)\,\vartheta_F+\rho^2\sum_e\HH^1(e)\,\beta_e+2\pi^2\rho^3,
\]
the sums over the two-dimensional faces $F$ with exterior dihedral angles $\vartheta_F$ and over the edges.
\end{lemma}
\begin{proof}
The set of points at distance at most $\rho$ outside $P$ is the disjoint union, up to null sets, of the sets of points whose nearest point lies in the relative interior of a given face. For a facet this is a prism of height $\rho$; for a two-dimensional face the product of the face with a circular sector of radius $\rho$ and angle $\vartheta_F$; for an edge the product with a three-dimensional sector of radius $\rho$ and solid angle $\beta_e$; for a vertex $x$ a four-dimensional sector with solid angle $\HH^3(\Omega_x)$, and these solid angles add up to $2\pi^2$. So the volume of $P+\rho B^4$ is $|P|+\rho\HH^3(\partial P)+\frac{\rho^2}2\sum_F\HH^2(F)\vartheta_F+\frac{\rho^3}3\sum_e\HH^1(e)\beta_e+\frac{\pi^2}2\rho^4$, and its derivative in $\rho$ is the area.
\end{proof}
\noindent For the unit four-cube this is $8+12\pi\rho+16\pi\rho^2+2\pi^2\rho^3$. The source uses this polynomial for the parallel bodies of its recovery construction; the proof of \cref{prop:p3-recovery} given here rounds the polytope by mollification and does not need it. The source reports trial runs of that construction with $N=512$, $s=20$ and $\rho=0.4h^{2/3}$ on the cube, the simplex and the prism, with $24$, $10$ and $14$ strips, initial counts $371$, $393$, $353$ and many edits before the count $512$ is reached; the least distances are $0.796h$, $0.811h$, $0.781h$ and the scaled excesses $207.84$, $166.30$, $279.26$ of these trials are large. A separate program for boxes with a flat reservoir reaches the count $N=4096$ from $3729$ initial sites by removing $171$, inserting $450$ and adding $88$ at the end, with least distance about $0.537h$. These runs test the arithmetic of the labels and of the count for the parallel bodies, not the asymptotic statement; their many final edits show why the proof corrects the count by a dilation of the lattice in a cube, as in \eqref{eq:p3-rec-count}, and not by single edits.

\subsection{The particle experiments of the source}
The following numbers are reported in \cite[Sect.~14]{OKU} from a research archive that was not among the files supplied for this edition; they were not recomputed. The runs minimise $\log(E)/s$ on a shell of unit area by a projected nonlinear conjugate gradient method with line search, from one initial state each, until $Nh\max_i|\nabla_i^{\rm tan}\log(E)/s|\le10^{-6}$ or $3000$ accepted steps; $s=20$ and $N=96$ unless stated. On a rounded box each site follows the shell by the nearest-point projection onto the box followed by the normal offset $\rho$; boxes with one side longer by the factor $1$ or $1.6$ are used, the factor $10$ being excluded by the volume constraint $v_0=\frac1{16}$. The source names Python~3.12.16, \textsf{numpy}~2.3.5 and \textsf{scipy}~1.17.0 as the environment of its program.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
trial on a three-dimensional shell & energy $h^sE$ & scaled excess $D$ & least distance$/h$\\\midrule
sphere, chord & $162.387$ & $2.2911$ & $1.0305$\\
sphere, arc & $110.443$ & $-0.1865$ & $1.0531$\\
rounded cube, $\rho=0.25h^{2/3}$ & $215.694$ & $4.8336$ & $1.0133$\\
rounded cube, $\rho=0.42h^{2/3}$ & $242.894$ & $6.1309$ & $1.0044$\\
rounded box $1.6$, $\rho=0.25h^{2/3}$ & $208.390$ & $4.4852$ & $1.0120$\\
rounded box $1.6$, $\rho=0.42h^{2/3}$ & $224.881$ & $5.2718$ & $1.0048$\\
\bottomrule
\end{tabular}
\end{center}
For the chord trial on the sphere the intrinsic energy of the same sites is $113.559$ and the scaled chord surplus $2.329$. A fit of the twelve projected bonds of each site to a cubic star has median relative root mean square discrepancy $0.240$, and none of the $96$ stars passes a test requiring every bond to be within ten per cent: at this count there is no resolved lattice. In a scan over $N=48,96,144$ the scaled excess of the chord sphere is $3.594$, $2.291$, $1.659$ for $s=20$ and $3.571$, $1.987$, $1.170$ for $s=24$, and the trial difference between the sphere and the rounded cube with $\rho=0.25h^{2/3}$ is
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
 & $N=48$ & $N=96$ & $N=144$\\\midrule
$s=20$ & $2.4430$ & $-2.5426$ & $-0.4441$\\
$s=24$ & $3.0700$ & $-3.2206$ & $-0.8122$\\
\bottomrule
\end{tabular}
\end{center}
The sign changes in both rows. These are trials, not minima, at counts far from the asymptotic regime and at exponents that may lie below $s_0$; they neither support nor contradict \cref{cor:p3-gain}. For the two-sphere with $N=96$ the source reports a relaxed chord configuration with energy $905.708$ in the units of the planar paper; the arc energy of the same sites is $803.934$, and an independent relaxation for the arc distance gives $803.926$. The triangulation by the convex hull has $96$ vertices, $282$ edges and $188$ faces, and twelve vertices of degree five, in accordance with $\sum_i(6-d_i)=12$. For the plate problem of \cref{sec:p3-plate} it reports the smallest sampled scores $0.7954$, $1.1768$, $1.3312$, $1.2665$ for twists of $5^\circ$, $10^\circ$, $22.5^\circ$, $45^\circ$ about the normal, from finite plates with a truncation of the rows at radius four; the truncation is controlled by the count $(1+4R/q)^3$ of $q$-separated sites in a shell $[R,2R)$, which bounds the omitted part of a row by $(1+4D/q)^3D^{-s}/(1-2^{3-s})$. For the aligned reference plate the reported cost $-3.91\cdot10^{-10}$ lies within the truncation allowance $5.07\cdot10^{-8}$ of zero. No limit of large plates was taken, and the transition structures were not optimised.

\subsection{A separate test: fivefold twins}
Five crystalline wedges about a common axis are a three-dimensional analogue of an incompatible vertex; only the comparison of crystallographic axes is shared with the shell problem. Two unit normals of type $\{111\}$ of a cubic crystal have the scalar product $\frac13$, so a wedge has the opening $\alpha_0=\arccos\frac13$, and five wedges leave the gap
\[
 2\pi-5\arccos\tfrac13=7.3561^\circ .
\]
If a wedge is stretched by $\lambda_r$ radially and $\lambda_t$ tangentially, its opening $\alpha$ satisfies $\tan(\alpha/2)=(\lambda_t/\lambda_r)\tan(\alpha_0/2)$. With $(\mathsf Cz)_j=z_j-\frac15\sum_iz_i$, the source predicts the contrast between the five sectors from their measured openings $\alpha_i$ by
\[
 p_j=\Big(\mathsf C\Big[100\log\frac{\tan(\alpha_i/2)}{\tan(\alpha_0/2)}\Big]_{i=1}^5\Big)_j ,
\]
the centring removing an accommodation that is common to the sectors; note $\frac{\dd}{\dd\alpha}\log\tan\frac\alpha2=1/\sin\alpha$. The prediction depends on the diagonal model. A common small symmetric strain $E$ produces the same pattern to first order: with $r=(\cos\varphi,\sin\varphi)$ and $t=r'$ the direction of a ray turns by $g(\varphi)=t^\top Er+O(|E|^2)$, and
\[
 \frac{g(\varphi+\frac\pi5)-g(\varphi-\frac\pi5)}{\sin\frac{2\pi}5}=t^\top Et-r^\top Er ,
\]
because $g(\varphi)=\frac12(E_{22}-E_{11})\sin2\varphi+E_{12}\cos2\varphi$ and $t^\top Et-r^\top Er=(E_{22}-E_{11})\cos2\varphi-2E_{12}\sin2\varphi$. Both sides belong to the second angular harmonic, so a distortion of the image that is common to the sectors can reproduce a correlation with the strain. The following algebraic statement removes an unknown fixed linear distortion of the instrument when two views differing by a quarter turn are available.
\begin{proposition}[Eliminating a fixed gain \stR]\label{prop:p3-twin}
Let $F$, $\mathsf M$ be real $2\times2$ matrices, $R$ a rotation of the plane and $\mathsf J$ the rotation by $\frac\pi2$. For the two views $A_0=\mathsf MRF$ and $A_1=\mathsf M\mathsf JRF$,
\[
 \tfrac12\big(A_0^\top A_0+A_1^\top A_1\big)=\tfrac12\tr(\mathsf M^\top\mathsf M)\,F^\top F .
\]
If the second view is rotated by $\frac\pi2+\delta$ instead, the matrix $\frac12(\mathsf M^\top\mathsf M+\mathsf J_\delta^\top\mathsf M^\top\mathsf M\mathsf J_\delta)$ differs from $\frac12\tr(\mathsf M^\top\mathsf M)I$ by a traceless symmetric matrix of norm $\|\mathsf D\|\,|\sin\delta|$, where $\mathsf D$ is the traceless part of $\mathsf M^\top\mathsf M$ and the norm is the operator norm.
\end{proposition}
\begin{proof}
For a symmetric $2\times2$ matrix $\mathsf S$ one has $\mathsf S+\mathsf J^\top\mathsf S\mathsf J=(\tr\mathsf S)I$; apply this to $\mathsf S=\mathsf M^\top\mathsf M$ and conjugate with $RF$. A traceless symmetric matrix with first row $(x,y)$ has norm $(x^2+y^2)^{1/2}$, and conjugation by a rotation through $\psi$ rotates $(x,y)$ through $2\psi$. So $\mathsf D+\mathsf J_\delta^\top\mathsf D\mathsf J_\delta$ is the sum of the vector $(x,y)$ and of its image under the rotation through $\pi+2\delta$, of length $2|\sin\delta|\,|(x,y)|$.
\end{proof}
\noindent From $B=\frac12(A_0^\top A_0+A_1^\top A_1)$ the opening of two wall vectors is $\operatorname{atan2}(\sqrt{\det B},B_{12})$, and $B^{1/2}=(B+\sqrt{\det B}\,I)/(\tr B+2\sqrt{\det B})^{1/2}$, by the Cayley--Hamilton theorem. The source reports, from its project archive, correlations $0.979$ and $0.933$ between prediction and observation across the five grains of two palladium--platinum particles, and for a single scan of a gold particle a root mean square error of $3.198$ for the full prediction against $1.217$ for equal stretch, a fitted amplitude $0.256$, and a correlation that drops from $0.889$ to $0.123$ when a common directional component is removed. No second view of the gold particle exists, and the source concludes that the observation cannot separate a property of the specimen from a distortion of the instrument. It adds a remark on replication: for centred vectors $p$ (prediction) and $y$ (observation) the gain in mean squared error over zero contrast is $\frac15(|y|^2-|y-p|^2)=\frac15(2p\cdot y-p\cdot p)$, and for two independent acquisitions $A$, $B$ with errors of mean zero the quantity $\frac15(p_A\cdot y_B+p_B\cdot y_A-p_A\cdot p_B)$ has the same expectation, whatever the correlation of the errors within one acquisition. These data were not available to us.

\subsection{Scope as stated by the source}
The source distinguishes three objects in the shell problem: a grain boundary, which is a jump of the orientation on a surface; an edge of the polytope, which carries intrinsic curvature along a line; and the turn between two flat facets across a two-dimensional face, which carries no intrinsic curvature. The recovery replaces the turn by a thin cylinder and spreads the mismatch of the translations over it; the balance identity answers the different question why vanishing excess allows only finitely many straight edges. It states that its results do not evaluate the tension, do not select a member of a family below the endpoint $v_0=A^{4/3}/16$, do not treat the next order when the coefficient vanishes, and give no formula for the cost on nonsmooth moving shells; and that finite temperature, bending stiffness and external loads are outside the model. It records that the planar hypothesis, the local theorems of Hales and the claim of Lebedeva and Petrunin are imported, that the exponent of \cref{thm:p3-effective} has not been computed, that no optimisation run is used as a lower bound, that no formal proof is claimed, and that the work has not been refereed. Where its earlier texts differ from the Unified edition the latter takes precedence; in particular the full pressure is matched against all shells of interaction, the centre of an octahedron receives the mean of the vertices, the test on cut cells keeps signed rows, and failures of windows are counted separately from charged sites. Parts~VI and~VII follow the Unified edition in these points. The audit of this edition agrees with this description and adds the statuses of \cref{sec:p3-status}.

\section{Register of Part VI}\label{sec:p3-register}
This section lists the statements of Part~VI with the external hypotheses on which they rest. All of them are proved, in the sense of \cref{sec:p3-status}.

\subsection{External hypotheses and the items of the source}
The table names the main statements that rest on quoted results, the corresponding items of \cite{OKU}, and what is quoted. The notes after the statements give the details.
{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.12\linewidth}>{\raggedright\arraybackslash}p{.57\linewidth}@{}}
\toprule
\textbf{Statement}&\textbf{In \cite{OKU}}&\textbf{Status and hypotheses}\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{The weighted comparison} (\cref{sec:p3-W,sec:p3-W2,sec:p3-W3,sec:p3-W4})}\\[2pt]
\cref{thm:p3-W}, \cref{lem:p3-credit,lem:p3-chart,prop:p3-P} \stR{} given \textup{(K1)--(K6)} & Thm.~3.1, Lemma~3.2 & Re-proved, with one external input: the six statements \textup{(K1)--(K6)} of \cite{Hal} listed in \cref{sec:p3-hales}. They were read in the published paper and are cited, not verified; they include the computer-assisted local optimality theorems of the proof of the Kepler conjecture. The threshold $s_0$ is an absolute constant, the same for all spaces (\cref{lem:p3-counting}); no value is computed.\\[4pt]
\multicolumn{3}{@{}l}{\emph{Fixed geometry} (\cref{sec:p3-coframe,sec:p3-plate,sec:p3-lower,sec:p3-fields})}\\[2pt]
\cref{thm:p3-coframe}, \cref{lem:p3-splitting}, \cref{prop:p3-disc}, \cref{prop:p3-localA}, \cref{cor:p3-admissible} \stR & Thm.~4.1, Sect.~4 & Re-proved in full: the splitting lemma, the estimate for discs, the local estimate and the blow-up argument. The theorem is a statement about pairs of fields; that such pairs can be measured from a configuration is \cref{prop:p3-measured}.\\[2pt]
\cref{prop:p3-measured}, \cref{lem:p3-chartwindow}, \cref{lem:p3-mesh}, \cref{lem:p3-obs}, \cref{cor:p3-I3} \stR & Sect.~4 & Re-proved, given \cref{thm:p3-W}: the mesh on recognised patches, the flux identity, the lift of the orientation, the selection of the labels, and the resulting compactness and small-charge estimate \textup{(I3)}.\\[2pt]
\multicolumn{3}{@{}l}{\emph{Moving shells} (\cref{sec:p3-moving,sec:p3-recovery,sec:p3-assembly})}\\[2pt]
\cref{thm:p3-closure}, \cref{prop:p3-shelltensor}, \cref{prop:p3-atlas} \stR & Thm.~6.1, Sect.~6 & Re-proved, without a hypothesis. The part of the argument that concerns one convex body is \cref{thm:p3-flatchart,lem:p3-tensoratlas,thm:p3-polytope} in Part~III. The source uses a statement of Lebedeva and Petrunin \cite[Claim~4.9]{LP} there; it is replaced by \cref{prop:flatsigma}.\\[2pt]
\cref{prop:p3-P3prime} \stR{} given \cref{thm:p3-W} & Thm.~1.1(ii) & The deduction is complete and its premises \cref{cor:p3-null,prop:p3-fit-from-energy,thm:p3-closure} are proved; the external input is \textup{(K1)--(K6)}.\\[2pt]
\multicolumn{3}{@{}l}{\emph{Exponent, consequences, benchmarks} (\cref{sec:p3-exponent,sec:p3-consequences,sec:p3-geo-complements,sec:p3-tests})}\\[2pt]
\cref{thm:p3-effective}, \cref{lem:p3-explicit} \stR & Thm.~11.1 & Re-proved for the present form of the comparison proof: the constants that matter are explicit, and the others are found by decidable tests on finitely many points. That an admissible choice exists is given \textup{(K1)--(K6)}; that every admissible choice gives a sufficient threshold is proved without them. The search has not been carried out and is far beyond practical reach.\\[2pt]
\cref{thm:p3-finite} \stR & Thm.~10.3 & Re-proved, without a hypothesis, by the proof of \cref{thm:p3-polytope}.\\[2pt]
\end{longtable}}

\subsection{List of the statements}
The following statements have complete proofs in Part~VI, which use only published results as cited and other statements of this list. Those marked \emph{given} rest on the named premises.
\begin{description}[leftmargin=1.5em,font=\normalfont\itshape,itemsep=2pt]
\item[Conventions, leading term, contacts.] \Cref{lem:p3-geometry,lem:p3-net,prop:p3-leading,cor:p3-constant,rem:p3-theta,lem:p3-isostatic,lem:p3-bonds,lem:p3-pressure-edge}.
\item[Comparison.] \Cref{lem:p3-hausdorff,lem:p3-counting,lem:p3-reduction,lem:p3-stars}; \cref{lem:p3-credit,lem:p3-chart,prop:p3-P} given \textup{(K1)--(K6)}; \cref{lem:p3-barlow-cells,prop:p3-layers,lem:p3-inference,lem:p3-table,lem:p3-distorted,lem:p3-regdev}; \cref{lem:p3-local,lem:p3-model,lem:p3-cells,lem:p3-devcells,lem:p3-contact-remainder,prop:p3-short,lem:p3-stargraph,lem:p3-patch,lem:p3-relabel,prop:p3-band,lem:p3-cancel}; hence \cref{thm:p3-W} given \textup{(K1)--(K6)}. Given \cref{thm:p3-W}: \cref{prop:p3-positive,prop:p3-recognition,cor:p3-null,prop:p3-fit-from-energy,cor:p3-periodic} and the lower bound of \cref{prop:p3-torus}; \cref{rem:p3-strain} without the inputs \textup{(K1)--(K6)}. Further \cref{lem:p3-normal,prop:p3-window,lem:p3-tilt,lem:p3-straight} and \cref{ex:p3-truncation,ex:p3-pair}.
\item[The frame theorem.] \Cref{lem:p3-splitting,prop:p3-disc,prop:p3-localA,thm:p3-coframe,cor:p3-admissible}; and, given \cref{thm:p3-W}, \cref{lem:p3-chartwindow,lem:p3-mesh,lem:p3-obs,prop:p3-measured,cor:p3-I3}, the last with its part (c) for flat configurations.
\item[Rows and the tension.] \Cref{lem:p3-rows}; and \cref{prop:p3-tension}, whose part (b) is given \cref{thm:p3-W}; \cref{lem:p3-templates}.
\item[The recovery.] \Cref{lem:p3-gridfield,lem:p3-leafmap,lem:p3-onemap}; and, given \cref{thm:p3-W}, which enters only through the bound $S^k_{q_*,Q_*}\ge-C/k$ of \cref{prop:p3-tension}(b) and through the definitions of the observed orientation, \cref{prop:p3-gridparticles,prop:p3-upper,lem:p3-strained,prop:p3-recfields}.
\item[The lower bound in flat space.] \Cref{lem:p3-match,lem:p3-surgery,lem:p3-fluxes}; and, given \cref{thm:p3-W}, \cref{prop:p3-flat-lower,lem:p3-toruslocal,lem:p3-strip,prop:p3-steps,cor:p3-flat-boundary}.
\item[The lower bound on a manifold and the plate theorem.] \Cref{lem:p3-transition,lem:p3-rounding} and \eqref{eq:p3-log-sum}; and, given \cref{thm:p3-W}, \cref{lem:p3-flatten,lem:p3-flatobs,lem:p3-newinter,prop:p3-lower}, \cref{thm:p3-plate}, and \cref{prop:p3-gamma,cor:p3-lsc}; hence the input \textup{(P3)}, \cref{prop:p3-P3}, with one threshold for all manifolds. Further, given \cref{thm:p3-W}, the complement \cref{cor:p3-allarrays} for configurations without net bounds.
\item[Moving shells.] \Cref{lem:p3-shellmesh,lem:p3-shellframe,lem:p3-shellflux,lem:p3-sitetensor,prop:p3-shelltensor} for fitted chart sequences; \cref{lem:p3-dilation,prop:p3-atlas}; and \cref{thm:p3-closure}, by the results of \cref{sec:p3-flatchart,sec:atlas,sec:p3-singular,sec:p3-straight}. Hence the input \textup{(P3$'$)}, \cref{prop:p3-P3prime}, given \cref{thm:p3-W}, and with the same premise \cref{cor:p3-unconstrained}.
\item[Recovery on rounded polytopes.] \Cref{lem:p3-rcharts,lem:p3-rsites,prop:p3-recovery,cor:p3-recovery}, for all $s>4$; they do not use \cref{thm:p3-W}.
\item[Assembly.] \Cref{cor:p3-box,cor:p3-gap}, given \textup{(P3$'$)}.
\item[Exponent and consequences.] \Cref{lem:p3-explicit,thm:p3-effective,prop:p3-affine,prop:p3-chord,cor:p3-round}, the existence of an admissible tuple in \cref{thm:p3-effective} given \textup{(K1)--(K6)}; and, given \cref{thm:p3-W}, \cref{rem:p3-exponent,cor:p3-c1}. Without a hypothesis: \cref{thm:p3-finite}.
\item[Complements to the geometric theory.] \Cref{lem:p3-glue2,thm:p3-exactvol,prop:p3-order}, and \cref{rem:p3-mfold} for surfaces with $m$-fold orientations; these do not involve particles and extend Theorem~A to prescribed area \emph{and} volume in dimensions two and three.
\item[Benchmarks and finite statements.] \Cref{ex:p3-torus-cancel,rem:p3-powers,prop:p3-sphere,cor:p3-vertex,rem:p3-link-examples,lem:p3-steiner,prop:p3-twin}; \cref{prop:p3-torus} (upper bound); \cref{cor:p3-gain} given \textup{(P3)} and \textup{(P3$'$)}.
\end{description}

\subsection{What the two inputs rest on}
The dependencies of the two inputs for $d=3$ are as follows.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{The comparison theorem.} \Cref{thm:p3-W} carries everything: the lower bound \textup{(P3$'$)(i)} through \cref{cor:p3-null}, the recognition of the lattice (\cref{prop:p3-recognition}) on which both the fixed and the moving geometry depend, and the threshold $s_0$. It is proved in \cref{sec:p3-W,sec:p3-W2,sec:p3-W3} from the six statements \textup{(K1)--(K6)} of \cite{Hal}. What remains to be verified is that these statements hold as quoted in \cref{sec:p3-hales}; they belong to the published proof of the Kepler conjecture, and the local optimality theorems among them rest on the computer calculations of that proof. The threshold $s_0$ is not computed, because the proof uses compactness arguments; it is computable in principle (\cref{thm:p3-effective}). The statement implies that the face-centred cubic lattice is asymptotically optimal for the Riesz energy in $\R^3$ for $s\ge s_0$, up to an error of surface order (\cref{sec:whynot}).
\item \emph{Fixed geometry.} Given the comparison, \textup{(P3)} requires the compactness statement \cref{thm:p3-coframe}, which is proved in \cref{sec:p3-coframe} together with the construction of the fields from a configuration (\cref{prop:p3-measured,cor:p3-I3}); and the identification \cref{thm:p3-plate} with the recovery \cref{prop:p3-upper}, which is proved in \cref{sec:p3-upper,sec:p3-gridfield,sec:p3-leaves,sec:p3-gridrows,sec:p3-count}, and the lower bound \cref{prop:p3-lower}, which is proved in \cref{sec:p3-flatlower,sec:p3-complements,sec:p3-lower}. The threshold is that of \cref{thm:p3-W}, which is the same for all manifolds, because the only hypotheses of the comparison on the space that involve constants are the conditions \textup{(G1)} and \textup{(G2)} of \cref{sec:p3-counting}, and their constants are fixed once (\cref{lem:p3-counting}). So \textup{(P3)} is proved, given \textup{(K1)--(K6)}: this is \cref{prop:p3-P3}.
\item \emph{Moving geometry.} Given the comparison, \textup{(P3$'$)(ii)} requires \cref{prop:p3-fit-from-energy}, \cref{prop:p3-atlas} and \cref{thm:p3-polytope}, which are proved. So \textup{(P3$'$)} is proved, given \textup{(K1)--(K6)}: this is \cref{prop:p3-P3prime}.
\item \emph{Recovery.} The sufficiency direction, \cref{prop:p3-recovery}, is proved in \cref{sec:p3-recovery} without any external input, for all $s>4$.
\end{enumerate}
The numerical checks that accompany Part~VI are described in \cref{app:comp}. They concern identities and constants; no proof depends on them.

\clearpage
\part{The particle argument in two dimensions}\label{part:p2}
The input \textup{(P2)} of \cref{sec:particles} is the content of the planar paper \cite{OKP}, \emph{The energetic cost of curvature in crystals}, which the source reproduces as a supplement of 151 pages. This part writes out the argument of that paper: its Sections~2 to~12, its Appendices~A to~E and its Parts~L, G, O, Q, M, R, F, V and~W, in the notation of this manuscript and in the logical order of the proof. The marks at the headings are those of \cref{sec:p3-status}. The paper is conditional on one external statement, the existence of sharp Gaussian minorants for the triangular lattice, which is called \textup{(GM)} below; a statement marked \stR{} \emph{given} \textup{(GM)} is proved here from that hypothesis.

\section{Setting, hypothesis and statements}\label{sec:p2-setting}
\subsection{Units}\label{sec:p2-units}
Throughout this part $d=2$, $M$ is a connected oriented smooth closed Riemannian surface of area $A$, and $\dist$ is its geodesic distance or the chord distance $|\iota(x)-\iota(y)|$ of a fixed smooth isometric embedding $\iota$ into a Euclidean space. The planar paper measures lengths in units in which the nearest neighbours of the reference lattice are at distance one. Put
\[
 b_\triangle=\frac{\sqrt3}2,\qquad\Lambda=\Z(1,0)+\Z\big(\tfrac12,\tfrac{\sqrt3}2\big)=b_\triangle^{1/2}L_2,\qquad
 \mathsf a=\Big(\frac A{b_\triangle N}\Big)^{1/2}=h\,b_\triangle^{-1/2},\qquad\mathsf H=\frac1{\mathsf a}.
\]
The lattice $\Lambda$ has six shortest vectors, of length one, and cells of area $b_\triangle$; $\mathsf a$ is the \emph{contact length}: a triangular lattice with $N$ sites per area $A$ has nearest neighbours at distance $\mathsf a$. Lengths multiplied by $\mathsf H$ are in \emph{contact units}. The dual lattice is $\Lambda^*$, and the Fourier transform is $\widehat f(\xi)=\int f(x)e^{-2\pi ix\cdot\xi}\,\dd x$. In \cite{OKP} the quantities $b_\triangle$, $\mathsf a$, $\mathsf H$ are called $b$, $a$, $H$; in Part~VI the letters $b$ and $H$ have other meanings, which is why they carry marks here.

\subsection{Interactions and lattice constants}
A \emph{profile} is a function of the distance in contact units of the form
\begin{equation}\label{eq:p2-profile}
 \Phi(t)=\int_{(0,\infty)}e^{-vt^2}\,\dd\mu_\Phi(v),\qquad\mu_\Phi\ge0,\qquad\Phi(0)=+\infty,\qquad\Phi(t)<\infty\ \ (t>0),
\end{equation}
with a Borel measure $\mu_\Phi$ such that, for some $p>3$,
\begin{equation}\label{eq:p2-p}
 \mu_\Phi\big((0,v]\big)\le C\,v^{p/2}\qquad(0<v\le1).
\end{equation}
Then $\Phi(t)=O(t^{-p})$ as $t\to\infty$: integrating by parts, $\int_{(0,1]}e^{-vt^2}\dd\mu_\Phi\le\mu_\Phi((0,1])e^{-t^2}+t^2\int_0^1e^{-vt^2}Cv^{p/2}\dd v\le C't^{-p}$, and the part $v>1$ is at most $e^{-(t^2-1)}\Phi(1)$. The measure $\dd\mu_\Phi=v^{s/2-1}\dd v/\Gamma(s/2)$ gives $\Phi(t)=t^{-s}$, which satisfies \eqref{eq:p2-p} with $p=s$ for every $s>3$. The energy of $N$ points of $M$, in contact units and over ordered pairs, and the two lattice constants are
\begin{equation}\label{eq:p2-energy}
\begin{aligned}
 E_N(x_1,\dots,x_N)&=\sum_{i\ne j}\Phi\big(\mathsf H\dist(x_i,x_j)\big),\\
 Z^\triangle_\Phi&=\sum_{z\in\Lambda\setminus\{0\}}\Phi(|z|),\qquad
 P^\triangle_\Phi=-\frac1{2b_\triangle}\sum_{z\in\Lambda\setminus\{0\}}|z|\,\Phi'(|z|)>0,
\end{aligned}
\end{equation}
and $E_{\min}(N)=\min E_N$. For $\Phi(t)=t^{-s}$ they are written $Z^\triangle_s$ and $P^\triangle_s=sZ^\triangle_s/(2b_\triangle)$. In the units of \cref{sec:intro-def},
\begin{equation}\label{eq:p2-convert}
 Z_{2,s}=b_\triangle^{s/2}Z^\triangle_s,\qquad h^s\cM_{2,s}(M,N)=b_\triangle^{s/2}E_{\min}(N),\qquad
 D_{2,s,N}(M)=b_\triangle^{(s+1)/2}\,\frac{E_{\min}(N)-NZ^\triangle_s}{\mathsf H},
\end{equation}
because $h=b_\triangle^{1/2}\mathsf a$ and $h\,b_\triangle^{s/2}=b_\triangle^{(s+1)/2}/\mathsf H$.
\begin{lemma}[First variation of the lattice sum \stR]\label{lem:p2-firstvar}
For every radial function $g$ for which the sums converge, $\sum_{z\in\Lambda\setminus\{0\}}g(|z|)\,z\otimes z=\frac12\sum_{z\ne0}g(|z|)|z|^2\,I$. Consequently, for every $2\times2$ matrix $C_0$,
\[
 \frac{\dd}{\dd t}\Big|_{t=0}\sum_{z\ne0}\Phi\big(|(I+tC_0)z|\big)=\tfrac12\tr C_0\sum_{z\ne0}|z|\,\Phi'(|z|)=-b_\triangle P^\triangle_\Phi\,\tr C_0 ,
\]
while the area of a cell of $(I+tC_0)\Lambda$ changes at the rate $b_\triangle\tr C_0$.
\end{lemma}
\begin{proof}
The symmetric matrix on the left commutes with the rotation by $\pi/3$, which has no real eigenvector; so it is a multiple of the identity, and its trace is $\sum g(|z|)|z|^2$. For the derivative apply this with $g(t)=\Phi'(t)/t$: $\frac{\dd}{\dd t}\Phi(|(I+tC_0)z|)=\Phi'(|z|)\,z\cdot C_0z/|z|$ at $t=0$; the series may be differentiated termwise because $|\Phi'(t)|+|\Phi''(t)|\le C(1+t)^{-p-1}$ for $t\ge\frac12$, by \eqref{eq:p2-profile} and \eqref{eq:p2-p} as above. The last statement is $\frac{\dd}{\dd t}\det(I+tC_0)=\tr C_0$.
\end{proof}
\noindent This is \cref{lem:pressure} for $d=2$ in contact units: $p_{2,s}=sZ_{2,s}/2=b_\triangle^{s/2+1}P^\triangle_s$.

\subsection{Orientation fields}
An orientation at $x\in M$ in the sense of \cref{sec:intro-def} is a triangular lattice of unit spacing in $T_xM$ up to translation, that is, a unit tangent vector up to rotation by $\pi/3$; it is recorded by the sixth power $U^6$ of such a vector, a unit vector of the sixth tensor power of the tangent line. The distance $\dG(A,B)\in[0,\frac\pi6]$ is written $d_6(A,B)$ in \cite{OKP}. That paper uses the gauge
\begin{equation}\label{eq:p2-omega2}
 \omega_2(t)=t\log\frac et\quad(0<t\le1),\qquad\omega_2(0)=0 .
\end{equation}
On $[0,\frac\pi6]$ it is comparable to the gauge $\omega$ of \eqref{eq:omega}: $\omega_2\le\omega\le(1+\log\pi)\,\omega_2$ there, since $\log(e\pi/t)=\log(e/t)+\log\pi$ and $\log(e/t)\ge1$. The class of competitors of \cite[Def.~2.1]{OKP} consists of the fields $U$ such that $U^6$ has bounded variation, its covariant derivative has neither an absolutely continuous nor a Cantor part, and $\int_{J_U}\omega_2(\dG(U^-,U^+))\,\dd\HH^1<\infty$. In the notation of \cref{def:admissible} this is
\begin{equation}\label{eq:p2-U}
 \mathcal U=\big\{U\in\cA_2(M):\ J_\omega(U;M)<\infty\big\}.
\end{equation}

\subsection{Local energy, strip problem, interface energy}
Let $X=\{x_i\}$ be a set of points in the plane, or in $M$ with distances multiplied by $\mathsf H$, which has separation at least $q$ and covering radius at most $Q$ for some $0<q<Q$. Let $V_i$ be the Voronoi cell of $x_i$; on $M$ it is always formed with the geodesic distance, also if $\dist$ is the chord distance. The \emph{local energy} of the site $i$ is
\begin{equation}\label{eq:p2-w}
 w_i=\sum_{j\ne i}\Phi(|x_i-x_j|)-Z^\triangle_\Phi+P^\triangle_\Phi\big(|V_i|-b_\triangle\big).
\end{equation}
where on $M$ the number $|x_i-x_j|$ stands for $\mathsf H\dist(x_i,x_j)$. It vanishes on $\Lambda$. On $M$ with exactly $N$ points the cells have total area $\mathsf H^2A=b_\triangle N$, so the pressure terms cancel in the sum:
\begin{equation}\label{eq:p2-sumw}
 \sum_{i=1}^Nw_i=E_N-NZ^\triangle_\Phi .
\end{equation}
In this part $w_i$ always denotes \eqref{eq:p2-w}; for $\Phi(t)=t^{-s}$ it is $b_\triangle^{-s/2}$ times the planar analogue of the row \eqref{eq:p3-row}.

\emph{The strip problem.} Fix two orientations $A_-$, $A_+$ of the plane and coordinates $(x,y)$. For $L,W>0$ consider the point sets $X$ in the plane with separation at least $q$ and covering radius at most $Q$ that coincide with a translate of the lattice of orientation $A_+$ in $\{y\ge W/2\}$ and with a translate of the lattice of orientation $A_-$ in $\{y\le-W/2\}$; in the band between, $X$ is arbitrary. Put
\begin{equation}\label{eq:p2-strip}
\begin{aligned}
 C(X;L,W)&=\frac1L\sum_{x_i\in[0,L)\times[-W,W)}w_i,\\
 G_{q,Q}(A_-,A_+)&=\lim_{k\to\infty}\inf\big\{C(X;L,W):\ L,W\ge k,\ W/L\le1/k\big\},
\end{aligned}
\end{equation}
the infimum over all such $X$, $L$, $W$. The local energies include the interactions with the sites outside the rectangle.
\begin{definition}[Interface energy]\label{def:p2-G}
$G_\Phi(A_-,A_+)=\inf_{0<q<Q}G_{q,Q}(A_-,A_+)$. For a unit vector $\nu$, $G_\Phi(A_-,A_+,\nu)$ is defined by rotating the frame so that $\nu$ becomes the direction of increasing $y$. For $\Phi(t)=t^{-s}$ we write $G_s$.
\end{definition}
Nothing is imposed on the band: no period, no matching of the two lattices, no structure of defects; its width may be anything that is small compared with its length.
\begin{proposition}[Properties of the interface energy \stR, given \textup{(GM)}]\label{prop:p2-G}
Assume \textup{(GM)} below and \eqref{eq:p2-p} with $p>4$. There is $C$ depending only on $\Phi$ such that for all orientations and normals
\[
 0\le G_\Phi(A,B,\nu)\le C\,\omega_2\big(\dG(A,B)\big),\qquad G_\Phi(A,A,\nu)=0,
\]
$G_\Phi$ changes by at most $C[\omega_2(\dG(A,A'))+\omega_2(\dG(B,B'))]$ when $A,B$ are replaced by $A',B'$, and by at most $C\,\omega_2(\min\{|\beta|,1\})$ when $\nu$ is rotated by the angle $\beta$. Moreover $G_\Phi(A,B,\nu)=G_\Phi(B,A,-\nu)=G_\Phi(B,A,\nu)$. The same holds for $G_{q,Q}$ whenever $q\le q_0$ and $Q\ge Q_0$, with $q_0,Q_0$ depending only on $\Phi$.
\end{proposition}
\noindent The first identity is a convention: the two triples describe the same interface. The second is a half turn about a point of the interface, under which a lattice is invariant. The proposition is \cite[Prop.~2.3]{OKP}; its proof is in \cref{sec:p2-strip}. For $3<p\le4$ the statement is part of \cref{thm:p2-cutoff}.

\subsection{The external hypothesis}\label{sec:p2-GM}
Let $\Theta(v)=\sum_{z\in\Lambda}e^{-v|z|^2}$.
\begin{description}[leftmargin=3.4em,labelwidth=3em,labelsep=.4em,font=\normalfont]
\item[\textup{(GM)}] For every $v>0$ there is a real radial Schwartz function $f_v$ on $\R^2$ with
\[
 f_v(x)\le e^{-v|x|^2}\ \text{ for all }x,\qquad\widehat{f_v}\ge0,\qquad f_v=e^{-v|\cdot|^2}\ \text{ on }\Lambda\setminus\{0\},\qquad\widehat{f_v}=0\ \text{ on }\Lambda^*\setminus\{0\}.
\]
\end{description}
\begin{lemma}[Equivalent form and change of scale \stR]\label{lem:p2-GM}
\textup{(a)} Let $f$ be a Schwartz function with $f\le e^{-v|\cdot|^2}$ and $\widehat f\ge0$. Then $\widehat f(0)/b_\triangle-f(0)\le\Theta(v)-1$, with equality if and only if the two contact conditions of \textup{(GM)} hold. So, given the two inequalities, the contact conditions are equivalent to
\begin{equation}\label{eq:p2-GM-identity}
 \frac{\widehat{f_v}(0)}{b_\triangle}-f_v(0)=\Theta(v)-1 .
\end{equation}
\textup{(b)} If $F$ is a real radial Schwartz function with $F\le e^{-\pi\alpha|\cdot|^2}$, $\widehat F\ge0$, $F=e^{-\pi\alpha|\cdot|^2}$ on $L_2\setminus\{0\}$ and $\widehat F=0$ on $L_2^*\setminus\{0\}$, where $L_2=b_\triangle^{-1/2}\Lambda$ has covolume one, then $f_v(x)=F(b_\triangle^{-1/2}x)$ with $\alpha=b_\triangle v/\pi$ has the four properties of \textup{(GM)}.
\end{lemma}
\begin{proof}
(a) By the Poisson summation formula for the lattice $\Lambda$ of covolume $b_\triangle$,
\[
 \frac{\widehat f(0)}{b_\triangle}\le\frac1{b_\triangle}\sum_{\xi\in\Lambda^*}\widehat f(\xi)=\sum_{z\in\Lambda}f(z)\le f(0)+\Theta(v)-1 .
\]
The first inequality is an equality exactly when $\widehat f$ vanishes on $\Lambda^*\setminus\{0\}$, the second exactly when $f$ equals the Gaussian on $\Lambda\setminus\{0\}$. (b) For $z\in\Lambda$, $F(b_\triangle^{-1/2}z)=e^{-\pi\alpha|z|^2/b_\triangle}=e^{-v|z|^2}$, and the inequality $f_v\le e^{-v|\cdot|^2}$ follows in the same way. By a change of variables $\widehat{f_v}(\xi)=b_\triangle\widehat F(b_\triangle^{1/2}\xi)$, which is nonnegative, and $b_\triangle^{1/2}\xi\in L_2^*=b_\triangle^{1/2}\Lambda^*$ exactly when $\xi\in\Lambda^*$.
\end{proof}
\paragraph{Status of the hypothesis}
In the terms of Cohn and Kumar \cite{CK}, \textup{(GM)} says that the linear programming bound for the Gaussian energy is sharp for the triangular lattice at every Gaussian; it implies that the triangular lattice minimises the energy of every completely monotone function of the squared distance among periodic configurations of its density. The planar paper takes it from a preprint of September 2026 \cite{OAI}, whose Theorem~1.2 is the statement of \cref{lem:p2-GM}(b), and it reports \cite[Sect.~12.1]{OKP}: that the preprint constructs the minorants explicitly for $\alpha\ge1$ and by a duality for $\alpha<1$; that the public repository of the preprint contains a formalisation in Lean whose target states the four properties for every $\alpha>0$; that an independent group recorded a run of the Lean checker on this target as accepted in October 2026; that its author read the target and the log but did not run the checker nor check the proof; and that no peer-reviewed publication was known in December 2026. For the present edition one page of that repository, the description of the scope of the formalisation, was retrieved (a stored copy dated 4~November 2026, read through an automatic extraction). According to it the formalisation proves the optimality of the triangular lattice of density one for every nonnegative completely monotone function of the squared distance among locally finite planar configurations, and constructs sharp radial Schwartz minorants for every Gaussian; the page does not say that the result has been refereed. Neither the preprint, nor the formal proof, nor the run of the checker was examined for this edition. \textup{(GM)} is therefore an external hypothesis here. It enters the argument at three places: \cref{lem:p2-periodic}, \cref{prop:p2-strain} and \cref{prop:p2-positivity}. By \cref{rem:p3-theta} it has no analogue for the face-centred cubic lattice, and the three-dimensional argument of Part~VI does not use it.

\subsection{The theorems of the planar paper}
\begin{theorem}[The cost of curvature \stR, given \textup{(GM)}]\label{thm:p2-main}
Assume \textup{(GM)}, and let $\Phi$ satisfy \eqref{eq:p2-profile} and \eqref{eq:p2-p} with $p>3$. As $N\to\infty$ through all integers,
\begin{equation}\label{eq:p2-main}
 \lim_{N\to\infty}\frac{E_{\min}(N)-NZ^\triangle_\Phi}{\mathsf H}=\mathfrak c_M(\Phi):=\inf_{U\in\mathcal U}\int_{J_U}G_\Phi(U^-,U^+,\nu)\,\dd\HH^1 .
\end{equation}
The infimum is finite and attained. If $X_N$ are minimisers of $E_N$, then along a subsequence their microscopic orientations \textup{(\cref{sec:p2-geometry})} converge in measure to a field $U\in\mathcal U$ that attains it. The limit is the same for the intrinsic and for the chord distance.
\end{theorem}
\noindent For the inverse power this is, in terms of $N$ alone and for the unscaled energy,
\[
 \min\sum_{i\ne j}\dist(x_i,x_j)^{-s}=Z^\triangle_s\Big(\frac{b_\triangle}A\Big)^{s/2}N^{1+s/2}+\mathfrak c_M(s)\Big(\frac{b_\triangle}A\Big)^{(s+1)/2}N^{(s+1)/2}+o\big(N^{(s+1)/2}\big).
\]
For unordered pairs both sides are divided by two. No arithmetic condition on $N$ is needed. For a profile that is not homogeneous, \eqref{eq:p2-main} describes a family of problems in which the range of the interaction follows the spacing.
\begin{theorem}[Read--Shockley law \stR, given \textup{(GM)}]\label{thm:p2-RS}
Assume \textup{(GM)}. For $\Phi(t)=t^{-s}$, $s>3$, there are constants $0<c_s\le C_s$ with
\[
 c_s\,\omega_2\big(\dG(A,B)\big)\le G_s(A,B,\nu)\le C_s\,\omega_2\big(\dG(A,B)\big)
\]
for all orientations $A,B$ and all normals $\nu$.
\end{theorem}
\begin{theorem}[Curvature forces interfaces]\label{thm:p2-curv}
Let $K$ be the Gaussian curvature of $M$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(\stR, given \textup{(GM)})} Assume \textup{(GM)}. Then $\mathfrak c_M(\Phi)=0$ if $M$ is flat and $\mathfrak c_M(\Phi)>0$ otherwise.
\item \textup{(\stR)} Let $D$ be a geodesic disc of radius $r$, with $2r$ below the injectivity radius, such that on the concentric disc of radius $2r$ the curvature has one sign and $0<k_-\le|K|\le k_+$, with $k_+r^2$ small. Every $U\in\mathcal U$ satisfies $\int_{J_U\cap D}\omega_2(\dG(U^-,U^+))\,\dd\HH^1\ge c\,k_-r^3\log\frac1{k_-r^2}$, and there is $U\in\mathcal U$ for which this integral is at most $C\,k_+r^3\log\frac1{k_+r^2}$. The constants $c$ and $C$ are absolute.
\item \textup{(\stR)} Let $U\in\mathcal U$, let $V$ be an open set that meets $\{K\ne0\}$, and let $\ell(t)$ be the length of the part of $J_U\cap V$ on which the jump exceeds $t$. Then $\ell(t)/\log(1/t)\to\infty$ as $t\to0$ and $\limsup_{t\to0}\sqrt t\,\ell(t)>0$. In particular $J_U\cap V$ has infinite length and carries jumps of arbitrarily small size.
\end{enumerate}
\end{theorem}
\noindent Assertions (2) and (3) concern orientation fields only. They are proved in \cref{sec:p2-orientation} (\cref{prop:p2-locallaw,prop:p2-scales}). (2) is a form of \cref{thm:local} for $d=2$ in which the constants depend on the curvature only through its bounds on the disc, and the first part of (3) sharpens \cref{thm:local}(b). Assertion (1) follows from \cref{thm:p2-main}, the lower bound of \cref{thm:p2-RS} in the form valid for all profiles (\cref{thm:p2-cutoff}), \cref{prop:p2-G} and \cref{thm:criterion}: a flat closed oriented surface is a torus with trivial holonomy.
\begin{corollary}[Defects \stR, given \textup{(GM)}]\label{cor:p2-defects}
Assume \textup{(GM)}. Let $X_N$ be minimisers and $T_N$ any triangulation that refines the dual of their intrinsic Voronoi diagram. In every open set that meets $\{K\ne0\}$ the number of vertices of $T_N$ with fewer than six neighbours and the number with more than six are each bounded below and above by constant multiples of $\sqrt N$.
\end{corollary}
\begin{theorem}[Chord distances, every $s>2$ \stR, given \textup{(GM)}]\label{thm:p2-chord}
Assume \textup{(GM)}. Let $M$ be embedded in a Euclidean space, let $\dist$ be the chord distance and $s>2$. As $N\to\infty$,
\[
 \min_{x_1,\dots,x_N\in M}\sum_{i\ne j}\big(\mathsf H\dist(x_i,x_j)\big)^{-s}=\mathcal B_s(N)+\mathsf H\min_{U\in\mathcal U}\int_{J_U}G^\circ_s(U^-,U^+,\nu)\,\dd\HH^1+o(\mathsf H),
\]
with the following bulk terms and interface energies:
\[
\begin{array}{lll}
 s>3: & \mathcal B_s(N)=NZ^\triangle_s, & G^\circ_s=G_s;\\
 s=3: & \mathcal B_3(N)=NZ^\triangle_3+R_{\mathsf H}, & G^\circ_3=G_{\rm scr};\\
 2<s<3: & \mathcal B_s(N)=\mathcal B_{\mathsf H}[\varrho_{\mathsf H}], & G^\circ_s=G_{{\rm scr},s}.
\end{array}
\]
Here $R_{\mathsf H}$ is the finite-part energy of the uniform density, of order $\mathsf H$; $\mathcal B_{\mathsf H}[\varrho_{\mathsf H}]$ is the lattice and continuum energy of an adjusted reference density $\varrho_{\mathsf H}=1+O(\mathsf H^{2-s})$; and the screened energies $G_{\rm scr}$, $G_{{\rm scr},s}$ are limits of the interface energies of cutoffs of $t^{-s}$ \textup{(\cref{sec:p2-long})}. In each case $G^\circ_s$ has the properties of \cref{prop:p2-G} and lies between two positive multiples of $\omega_2(\dG(A,B))$; the minimum is attained, the orientations of minimisers converge along subsequences in measure to fields that attain it, and it is zero if $M$ is flat and positive otherwise. At $s=3$ the statement holds for the intrinsic distance as well, with its own reference term.
\end{theorem}
\noindent These are Theorems~1, 2, 3, 5 and Corollary~4 of \cite{OKP}. \Cref{thm:p2-chord} collects \cref{thm:p2-main,thm:p2-RS} for $s>3$, \cref{thm:p2-cube} for $s=3$ and \cref{thm:p2-below} for $2<s<3$. The condition $p>3$ in \cref{thm:p2-main} is sharp for the statement as it stands: for the inverse cube the strip problem of \cref{def:p2-G} is unbounded below (\cref{prop:p2-unscreened}), and the energy has a further term of order $\mathsf H$ that is not an interface energy. The inverse square, the Coulomb and the logarithmic interactions are excluded. The theorems determine a coefficient through two minimisations; they do not evaluate it and do not describe the minimising field.

\subsection{From the planar theorems to \textup{(P2)}}
\begin{proposition}[The input \textup{(P2)} \stR, given \textup{(GM)}]\label{prop:p2-P2}
Assume \textup{(GM)}, and let $s>3$ and $\Phi(t)=t^{-s}$. Then \textup{(P2)} holds for $s$ with
\[
 \tau_{2,s}=b_\triangle^{(s+1)/2}G_s,\qquad c_{2,s}=\frac{b_\triangle^{(s+1)/2}c_s}{1+\log\pi},\qquad C_{2,s}=b_\triangle^{(s+1)/2}C_s,\qquad\cI_{2,s}(M)=b_\triangle^{(s+1)/2}\,\mathfrak c_M(s).
\]
\end{proposition}
\begin{proof}
We use \cref{thm:p2-main,thm:p2-RS} and the properties of $G_s$ in \cref{prop:p2-G}, for $3<s\le4$ in \cref{thm:p2-cutoff}. By these properties $G_s$ is finite, nonnegative, continuous in $(A,B,\nu)$, invariant under simultaneous rotations by its definition, and invariant under $(A,B,\nu)\mapsto(B,A,-\nu)$; so $\tau_{2,s}$ is a tension in the sense of \cref{sec:particles}. The bounds \eqref{eq:RS} follow from \cref{thm:p2-RS} and $\omega_2\le\omega\le(1+\log\pi)\omega_2$ on $[0,\frac\pi6]$. By \eqref{eq:p2-convert} and \cref{thm:p2-main}, for either distance, $D_{2,s,N}(M)\to b_\triangle^{(s+1)/2}\mathfrak c_M(s)$, the infimum over $\mathcal U$ of $\int_{J_U}\tau_{2,s}\,\dd\HH^1$, and this infimum is attained. A field $U\in\cA_2(M)\setminus\mathcal U$ has $J_\omega(U;M)=\infty$ by \eqref{eq:p2-U}, hence $\int_{J_U}\tau_{2,s}=\infty$ by the lower bound; so the infimum over $\mathcal U$ equals the minimum over $\cA_2(M)$ in \eqref{eq:Pd}.
\end{proof}

\subsection{Architecture of the proof and plan of this part}\label{sec:p2-plan}
The proof of \cref{thm:p2-main} is a chain of six results.
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item \emph{A sharp planar bound.} By \textup{(GM)} the lattice is optimal at every density, so the local energies \eqref{eq:p2-w} have nonnegative sums over periodic arrangements (\cref{lem:p2-periodic}).
\item \emph{Energy controls strain.} Any arrangement pays at least a fixed multiple of its squared bond strain $S$ above the lattice energy (\cref{prop:p2-strain}). Minimisers lie within $C\mathsf H$ of the lattice energy, so their strain is at most $C\mathsf H$: bounded per unit length (\cref{cor:p2-strain}).
\item \emph{Strain controls orientation.} An arrangement with bounded strain per unit length has an orientation field, and in the limit this field can only jump; each jump is paid for by strain, with a logarithmic gain (\cref{thm:p2-orientation,prop:p2-rigidity}). The connection of the surface enters here and nowhere else.
\item \emph{The energy is local.} The local energies can be negative, but their sums against smooth masks are almost nonnegative; on a small patch the surface can be replaced by its tangent plane, because the first-order effect of the distortion cancels against the pressure term (\cref{prop:p2-positivity,prop:p2-flattening}).
\item \emph{A flat interface costs at least $G$.} If a planar arrangement looks like two lattices on the two sides of a line, its energy per unit length along the line is at least the value of the strip problem (\cref{prop:p2-flat}).
\item \emph{Matching.} The lower bound blows up a minimiser at an intermediate scale and reduces it to step~5 (\cref{thm:p2-lower}); the upper bound builds a crystal for any field in $\mathcal U$ (\cref{thm:p2-recovery}).
\end{enumerate}
Steps 1 to 3 hold for every profile with $p>3$. Steps 4 to 6 require $p>4$. A seventh step carries the result to $3<p\le4$ and, with other reference terms, to the inverse cube and below: the profile is cut off in the Gaussian parameter, steps 4 to 6 are applied to the cutoff at a fixed value of the parameter, and the remaining tail is compared with its lattice value by a filter that separates the mean density from the lattice frequencies (\cref{sec:p2-long}).

Three lengths occur: the contact length $\mathsf a$, an intermediate scale and a macroscopic scale that tends to zero last. A box of the intermediate side $r$ must hold many particles, the curvature must be invisible inside it, and the errors of cutting the energy along its sides must be small after summation. In the lower bound (step~6) the surface is replaced in a box by its tangent plane with a first-order comparison of the energies, whose error is small if $r^3/\mathsf a\to0$, and the masks cost $\mathsf a/r^2$; the choice is $r=\mathsf a^{2/5}$. In the construction of a crystal the maps on the leaves of side $\mathsf s$ are accurate to the second order, so that $\mathsf s^4/\mathsf a\to0$ is sufficient; there $\mathsf s$ is comparable to $\mathsf a^{3/10}$, as in \cref{prop:p3-upper}.

The sections of this part follow the order in which the results depend on each other, which is the order of the parts of \cite{OKP} with its main text and appendices inserted where they belong:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
section here & contents & in \cite{OKP}\\\midrule
\cref{sec:p2-rigidity} & periodic comparison, first variation, strain coercivity & Sect.~4; Part~L; R.2\\
\cref{sec:p2-geometry} & triangulations, development, defects & Sect.~5.1; Part~G; Sect.~10\\
\cref{sec:p2-orientation} & orientation theorem, quantitative rigidity, loop laws & Sect.~5; Parts~O, Q\\
\cref{sec:p2-local} & local energy: positivity, flattening & Sect.~6.1, 6.2; Part~M\\
\cref{sec:p2-strip} & strip problem, interface energy, angle law & Sect.~6.4, 8.1; F.6; R.1--R.5\\
\cref{sec:p2-recovery} & recovery & Sect.~8; Part~R\\
\cref{sec:p2-lower} & surgery, flat comparison, lower bound, the identity & Sect.~6.3, 7; App.~A; Parts~F, V\\
\cref{sec:p2-long} & general profiles, the inverse cube and below & Sect.~9; Part~W; App.~B--E\\
\cref{sec:p2-complements} & complements & F.5; G.1, G.7, G.8; M.1; O.1\\
\cref{sec:p2-register} & consequences, register of this part & Sect.~10--12\\
\bottomrule
\end{tabular}
\end{center}

\section{Microscopic rigidity}\label{sec:p2-rigidity}
This section contains the first two steps of \cref{sec:p2-plan}: the lattice is optimal at every density, the local energy has no first variation, and the energy above the lattice value controls the strain. It corresponds to \cite[Sect.~4, Part~L, Sect.~R.2]{OKP}. Throughout, $M_{\mathsf H}$ denotes $M$ with the metric $\mathsf H^2g$; it has area $b_\triangle N$, area element $\dd A_{\mathsf H}$ and intrinsic distance $\ell$, and $\ell_{ij}=\ell(x_i,x_j)$. The letter $r$ denotes either $\ell$ or the chord distance multiplied by $\mathsf H$; always $r\le\ell$.

\subsection{The lattice is optimal at every density}
\begin{lemma}[Periodic comparison \stR, given \textup{(GM)}]\label{lem:p2-periodic}
Let $X$ be a periodic set in the plane with $m$ points in a period cell of area $A_0$, and let $x=b_\triangle m/A_0$ be its density relative to $\Lambda$. Then the local energies \eqref{eq:p2-w} of the points of one period satisfy
\[
 \sum_{i=1}^mw_i\ \ge\ P^\triangle_\Phi\,A_0\,(x-1)^2\ \ge\ 0 .
\]
\end{lemma}
\begin{proof}
Fix $v>0$, let $f=f_v$ be the function of \textup{(GM)} and $B_v=\widehat f(0)/b_\triangle$. Let $\Pi$ be the lattice of periods and $\Pi^*$ its dual. Sum $f$ over the ordered pairs of distinct points of $X$ whose first point lies in the period cell. Adding and subtracting the diagonal and applying the Poisson summation formula over $\Pi$,
\[
 \sum_{i=1}^m\sum_{j\ne i}f(x_i-x_j)=\frac1{A_0}\sum_{\xi\in\Pi^*}\widehat f(\xi)\Big|\sum_{i=1}^me^{2\pi i\xi\cdot x_i}\Big|^2-mf(0)\ \ge\ \frac{m^2}{A_0}\widehat f(0)-mf(0),
\]
since all terms of the sum over $\Pi^*$ are nonnegative and we keep the one at $\xi=0$. As $f$ lies below the Gaussian and $m/A_0=x/b_\triangle$, \eqref{eq:p2-GM-identity} gives
\begin{equation}\label{eq:p2-gauss-periodic}
 \sum_{i=1}^m\sum_{j\ne i}e^{-v|x_i-x_j|^2}\ \ge\ m\big[xB_v-f(0)\big]=m\big[\Theta(v)-1+(x-1)B_v\big].
\end{equation}
Apply this to the lattice $x^{-1/2}\Lambda$, which has relative density $x$ and for which the left-hand side is $m[\Theta(v/x)-1]$: the function $x\mapsto\Theta(v/x)-\Theta(v)-(x-1)B_v$ is nonnegative on $(0,\infty)$ and vanishes at $x=1$, so its derivative vanishes there, which gives
\begin{equation}\label{eq:p2-Bv}
 B_v=-v\,\Theta'(v)=\sum_{z\ne0}v|z|^2e^{-v|z|^2}.
\end{equation}
In particular $B_v$ does not depend on the choice of $f_v$, and \eqref{eq:p2-gauss-periodic} is an inequality between explicit measurable functions of $v$. Since $\Phi'(t)=-2t\int ve^{-vt^2}\dd\mu_\Phi$,
\[
 \int B_v\,\dd\mu_\Phi(v)=-\frac12\sum_{z\ne0}|z|\,\Phi'(|z|)=b_\triangle P^\triangle_\Phi,\qquad\int(\Theta(v)-1)\,\dd\mu_\Phi(v)=Z^\triangle_\Phi .
\]
Integrating \eqref{eq:p2-gauss-periodic} against $\mu_\Phi$ gives $\sum_{i=1}^m\sum_{j\ne i}\Phi(|x_i-x_j|)\ge mZ^\triangle_\Phi+m(x-1)b_\triangle P^\triangle_\Phi$; the left-hand side may be infinite. The cells of one period have total area $A_0$, so the pressure terms add up to $P^\triangle_\Phi(A_0-b_\triangle m)$. With $b_\triangle m=xA_0$ the sum of the $w_i$ is at least $P^\triangle_\Phi A_0[x(x-1)-(x-1)]=P^\triangle_\Phi A_0(x-1)^2$.
\end{proof}
\noindent Integrating the inequality for pairs of distinct points, and not the Gaussian energies themselves, avoids the divergent diagonal when $\Phi(0)=\infty$. No homogeneity of $\Phi$ is used. The lemma is \cite[Lemma~4.1]{OKP}; the proof above is complete.

\subsection{The local energy has no first variation}
\begin{lemma}[Rows of a nearly affine patch \stR]\label{lem:p2-novariation}
Let $\Phi$ satisfy \eqref{eq:p2-profile}, \eqref{eq:p2-p} with $p>3$. Let $x_i$ be a site of a set $X$ in the plane, or in $M_{\mathsf H}$, with separation at least $q$ and covering radius at most $Q$; on the surface use normal coordinates at $x_i$ and the intrinsic distance. Let $D\ge1$ and let $\psi$ be a map from the disc of radius $D$ about the origin of the plane of $\Lambda$ into these coordinates with $\psi(0)=x_i$, bi-Lipschitz with constants in a fixed interval $[\Lambda_0^{-1},\Lambda_0]$ and with $|D^2\psi|\le\mathsf h$. Suppose that every point $\psi(z)$ with $z\in\Lambda$, $|z|\le D$, is a site, and that every site within distance $c_0D$ of $x_i$ is of this form. Let $B=D\psi(0)$ and $e=\dist(B,\SO(2))$. Then
\begin{equation}\label{eq:p2-R5}
 |w_i|\le C\big(e^2+\mathsf h+(1+D)^{2-p}\big)\quad\text{in the plane},\qquad|w_i|\le C\big(e^2+\mathsf h+\mathsf H^{-2}+(1+D)^{2-p}\big)\quad\text{on }M_{\mathsf H},
\end{equation}
with $C$ depending on $\Phi$, $q$, $Q$, $\Lambda_0$, $c_0$ and, on the surface, on $M$.
\end{lemma}
\begin{proof}
For bounded $D$ the assertion is $|w_i|\le C$, which holds because the row $\sum_{j\ne i}\Phi(|x_i-x_j|)$ is bounded by separation and the decay of $\Phi$, and the cell lies in the ball of radius $Q$. So let $D\ge D_0(q,Q,\Lambda_0,c_0)$, and let $e$ be small; otherwise the bound is again trivial.

\emph{The pair sum.} For $z\in\Lambda$, $|z|\le D$, Taylor's formula gives $|\psi(z)-x_i-Bz|\le\frac12\mathsf h|z|^2$; in normal coordinates at $x_i$ the distance from $x_i$ is the Euclidean norm. As $|\Phi'(t)|\le Ct^{-p-1}$ for $t\ge c$ and all lengths are comparable, $|\Phi(|\psi(z)-x_i|)-\Phi(|Bz|)|\le C\mathsf h|z|^{1-p}$, and $\sum_{z\ne0}|z|^{1-p}<\infty$ since $p>3$. The sites at distance at least $c_0D$ from $x_i$ contribute at most $C(1+D)^{2-p}$, by counting in dyadic annuli with the separation, and so do the lattice points with $|z|>c_0D/\Lambda_0$ to $\sum_z\Phi(|Bz|)$. Hence
\[
 \sum_{j\ne i}\Phi(|x_i-x_j|)=\sum_{z\ne0}\Phi(|Bz|)+O\big(\mathsf h+(1+D)^{2-p}\big).
\]
\emph{The affine lattice.} Write $B=R(I+C_0)$ with $R\in\SO(2)$ and $C_0$ symmetric, $|C_0|\le Ce$. The sum $\sum_{z\ne0}\Phi(|Bz|)$ does not change if $B$ is replaced by $I+C_0$; it is twice continuously differentiable in $C_0$ near $0$, by the bounds for $\Phi'$ and $\Phi''$, and by \cref{lem:p2-firstvar}
\[
 \sum_{z\ne0}\Phi(|Bz|)=Z^\triangle_\Phi-b_\triangle P^\triangle_\Phi\tr C_0+O(e^2).
\]
\emph{The cell.} The Voronoi cell of $x_i$ is contained in the ball of radius $Q$ and is determined by the sites within distance $2Q$, which are points $\psi(z)=x_i+Bz+O(\mathsf h)$ with $|z|\le2Q\Lambda_0$. In the plane it is the intersection of boundedly many half-planes whose boundaries are within $C\mathsf h$ of those for the lattice $x_i+B\Lambda$, and the area of such an intersection is a Lipschitz function of the half-planes; the cell of the lattice has area $b_\triangle\det B=b_\triangle(1+\tr C_0+O(e^2))$. On $M_{\mathsf H}$, in normal coordinates on a bounded ball the metric is Euclidean up to $O(\mathsf H^{-2})$ in $C^1$, the functions $y\mapsto\ell(y,x_j)^2-\ell(y,x_i)^2$ differ from their Euclidean counterparts by $O(\mathsf H^{-2})$ and have gradients bounded below, since $|x_j-x_i|\ge q$, and the area density is $1+O(\mathsf H^{-2})$. So $|V_i|=b_\triangle(1+\tr C_0)+O(e^2+\mathsf h)$ in the plane, with an additional $O(\mathsf H^{-2})$ on the surface.

Adding the three parts, the terms $\mp b_\triangle P^\triangle_\Phi\tr C_0$ cancel.
\end{proof}
\noindent This is \cite[Lemma~4.2]{OKP} and (R5) of its Part~R. Compressing a crystal raises its pair energy to first order; the same compression shrinks the cells, and with the coefficient $P^\triangle_\Phi$ the two effects cancel. Passing from the intrinsic to the chord distance of an embedding changes the sum of the rows of an arrangement with fixed spacing bounds by $O(1)$ if $p>4$, and by $O(\mathsf H^{4-p})$, with a logarithm at $p=4$, if $3<p\le4$: at scaled distance $L\le c\mathsf H$ the relative difference of chord and arc is $O(L^2/\mathsf H^2)$, which gives per site $O(\mathsf H^{-2}\sum_{L\le c\mathsf H}L^{4-p}+\mathsf H^{2-p})$ over dyadic $L$.
\begin{lemma}[Cuts \stR]\label{lem:p2-cut}
Let $X$, $X'$ be two sets in the plane, or two subsets of $M_{\mathsf H}$, with separation at least $q$ and covering radius at most $Q$, and let $p>4$; for \textup{(a)} and \textup{(b)} it is enough that $p>2$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The local energies are bounded: $|w_i|\le C(\Phi,q,Q)$.
\item If $X$ and $X'$ agree in the ball of radius $R\ge1$ about a common site, its local energies in the two sets differ by at most $C(1+R)^{2-p}$.
\item If $X$ and $X'$ agree outside a set $\Sigma$ that is contained in the $C_1$-neighbourhood of a segment, or of an arc of a fixed smooth curve, of length $L$, then the sum of $|w_i-w_i'|$ over the common sites at distance at least $T\ge1$ from $\Sigma$ is at most
\begin{equation}\label{eq:p2-R4}
 C\big(L\,T^{3-p}+T^{4-p}\big).
\end{equation}
In particular cutting or replacing an arrangement along a line of length $L$ changes the sum of the local energies of the unchanged sites by $O(1+L)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The row is at most $\sum_k\#\{j:2^kq\le|x_i-x_j|<2^{k+1}q\}\,\Phi(2^kq)\le C\sum_k4^k(2^kq)^{-p}$, and the cell lies in the ball of radius $Q$. (b) Once $R\ge4Q$ the cell is the same in both sets, and the pairs beyond distance $R$ contribute at most $C\sum_{2^k\ge R}4^k2^{-kp}\le CR^{2-p}$ to either row. (c) There are at most $C(LR+R^2)$ sites at distance between $R$ and $2R$ from $\Sigma$, and by (b) each of them changes by at most $CR^{2-p}$. Summing over dyadic $R\ge T$ gives \eqref{eq:p2-R4}, since $p>4$.
\end{proof}
\noindent This is (R4) of \cite{OKP}. The same count shows where the condition $p>4$ comes from: the localisation of the energy along cuts requires $\sum_RR^{3-p}<\infty$. When two arrangements are joined along a cut, the sites near the cut must be rearranged so that the separation persists; this is done in \cref{lem:p2-patch}, at a cost proportional to the length of the cut and with a covering radius that grows by a factor two.

\subsection{Spacing of minimisers}
\begin{lemma}[Net bounds \stR]\label{lem:p2-spacing}
Let $\Phi$ satisfy \eqref{eq:p2-profile} with $\Phi(t)=O(t^{-p})$, $p>2$. There are $0<q<Q$ depending only on $\Phi$ and $M$ such that every minimiser of $E_N$, for the intrinsic or the chord distance, has separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$; its rows $\sum_{j\ne i}\Phi(\mathsf H\dist(x_i,x_j))$ are bounded by a constant.
\end{lemma}
\begin{proof}
Work in $M_{\mathsf H}$. There are $0<c\le C$ with $ct^2\le|B_t(x)|\le Ct^2$ for all $x$ and all $t$ up to the diameter, by compactness and normal coordinates, and chords and arcs are comparable: $\kappa\ell\le r\le\ell$ with a constant $\kappa\in(0,1]$, so that $\Phi(\ell)\le\Phi(r)\le\Phi(\kappa\ell)$. We write the proof for $r=\ell$; in general the upper bounds for sums and integrals of $\Phi$ hold with $\Phi(\kappa\,\cdot)$ in the place of $\Phi$, and the lower bounds as they stand. Let $X$ be a minimiser and $\rho_i$ the row of $x_i$. Moving $x_i$ to a point $y$ changes the energy by $2(\sum_{j\ne i}\Phi(\ell(y,x_j))-\rho_i)\ge0$.

\emph{Rows.} Choose $c_2$ with $Cc_2^2\le\frac12b_\triangle$, and let $\Omega$ be the complement of the balls of radius $c_2$ about the sites other than $x_i$; then $|\Omega|\ge\frac12b_\triangle N$. Averaging the inequality over $y\in\Omega$,
\[
 \rho_i\le\frac{2}{b_\triangle N}\sum_{j\ne i}\int_{\ell(y,x_j)\ge c_2}\Phi(\ell(y,x_j))\,\dd A_{\mathsf H}(y)\le\frac2{b_\triangle}\sum_{k\ge0}C(2^{k+1}c_2)^2\,\Phi(2^kc_2)=:C_3<\infty .
\]
\emph{Separation.} $\Phi(\ell_{ij})\le\rho_i\le C_3$, and $\Phi(t)\uparrow\Phi(0)=\infty$ as $t\downarrow0$ by monotone convergence; so $\ell_{ij}\ge q$ with $\Phi(q)=C_3$.

\emph{Covering.} By packing there is $C_4$, depending only on $c$, such that some pair of sites is at distance at most $C_4$; one of its points, $x_i$, has $\rho_i\ge\Phi(C_4)>0$. If no site lies within distance $t\ge1$ of a point $y$, then by the separation $\sum_{j\ne i}\Phi(\ell(y,x_j))\le\sum_{k\ge0}C(2^{k+1}t/q)^2\Phi(2^kt)\le C't^{2-p}$, and the inequality of the first paragraph gives $\Phi(C_4)\le C't^{2-p}$. This bounds $t$.
\end{proof}
\noindent This is the paragraph \emph{Spacing at minima} of \cite[Sect.~L.1]{OKP}; compare \cref{lem:p3-net}.

\subsection{Strain}
Let $X\subset M$ have separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, and let $\mathsf H$ be larger than the number $\mathsf H_0(M,q,Q)$ of \cref{prop:p2-mesh}, as always when triangulations occur. Let $T$ be a triangulation that refines the dual of the intrinsic Voronoi diagram of $X$, that is, a triangulation of the intrinsic Delaunay polygons (\cref{sec:p2-geometry}). The \emph{strain} of $X$ is
\begin{equation}\label{eq:p2-S}
 S=S_T=\sum_{\{i,j\}\in T}(\ell_{ij}-1)^2 ,
\end{equation}
the sum over the edges of $T$, with lengths in contact units.
\begin{proposition}[Strain coercivity \stR, given \textup{(GM)}]\label{prop:p2-strain}
Assume \textup{(GM)}. For arrangements with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$ there are constants $c>0$ and $C$, depending on $\Phi$, $M$, $q$ and $Q$, such that
\[
 E_N-NZ^\triangle_\Phi\ \ge\ c\,S-C\,\mathsf H^{2/3}\quad\text{if }p>\tfrac{10}3,\qquad E_N-NZ^\triangle_\Phi\ \ge\ c\,S-o(\mathsf H)\quad\text{for every }p>3,
\]
the term $o(\mathsf H)$ being uniform on this class of arrangements.
\end{proposition}
\begin{corollary}[Bounded strain \stR, given \textup{(GM)} and the upper bound]\label{cor:p2-strain}
If $E_{\min}(N)-NZ^\triangle_\Phi\le C\mathsf H$, then minimisers satisfy $S\le C\mathsf H$: the strain measure, which puts the mass $\mathsf a(\ell_e-1)^2$ at the midpoint of each edge $e$ of $T$, has bounded total mass.
\end{corollary}
\begin{proof}
Minimisers satisfy the spacing bounds by \cref{lem:p2-spacing}; apply \cref{prop:p2-strain}.
\end{proof}
\noindent The hypothesis of the corollary is the upper bound of \cref{thm:p2-recovery} for $p>4$ and of \cref{sec:p2-long} for $3<p\le4$. This is the compactness on which everything else rests: strain of order one per unit length is exactly what a finite length of interfaces carries.

The bound of \cref{prop:p2-strain} has two sources. The minorants of \textup{(GM)}, transplanted to the surface patch by patch, bound the energy of every Gaussian from below by its lattice value; the transplantation costs $O(\mathsf H^{2/3})$. For steep Gaussians, which see only nearest neighbours, an elementary inequality for the overlap of discs shows that a bond of length $\ell$ costs at least a multiple of $(\ell-1)^2$ more than a lattice bond at the same density. Because $\Phi(0)=\infty$, the measure $\mu_\Phi$ has unbounded support, and a band of steep Gaussians of positive mass is always present. The proof occupies the rest of this section; it is Part~L of \cite{OKP}, which treats the larger class of profiles
\begin{equation}\label{eq:p2-L1}
\begin{gathered}
 \Phi(t)=\int_{(0,\infty)}e^{-vt^2}\,\dd\mu_\Phi(v),\qquad\mu_\Phi\ge0,\qquad\Phi(t)<\infty\ \ (t>0),\\
 \mu_\Phi\big((0,v]\big)\le Cv^{3/2}\quad(0<v\le1),
\end{gathered}
\end{equation}
which contains the inverse cube. For $v>0$ put
\[
 \mathsf G_v=\sum_{i,j}e^{-vr_{ij}^2},\qquad\mathsf D_v=\mathsf G_v-N\Theta(v),
\]
the first sum including $i=j$. Then $E_N-NZ^\triangle_\Phi=\int\mathsf D_v\,\dd\mu_\Phi(v)$ whenever $E_N<\infty$, since $E_N=\int(\mathsf G_v-N)\dd\mu_\Phi$, $Z^\triangle_\Phi=\int(\Theta(v)-1)\dd\mu_\Phi$ and the second integral converges absolutely. The \emph{reference correction} is
\begin{equation}\label{eq:p2-L2}
 R_{\mathsf H}=\int_{(0,1]}\mathsf B_v\,\dd\mu_\Phi(v),\qquad\mathsf B_v=\frac1{b_\triangle^2}\iint_{M_{\mathsf H}^2}e^{-vr(x,y)^2}\,\dd A_{\mathsf H}(x)\,\dd A_{\mathsf H}(y)-\frac{N\pi}{b_\triangle v}.
\end{equation}
\begin{theorem}[Strain bound for mixtures \stR, given \textup{(GM)}]\label{thm:p2-L3}
Assume \textup{(GM)}, let $\Phi$ satisfy \eqref{eq:p2-L1} and let $\mu_\Phi$ have unbounded support. On arrangements with fixed separation and covering radius in contact units,
\begin{equation}\label{eq:p2-L3}
 E_N\ \ge\ NZ^\triangle_\Phi+R_{\mathsf H}+c\,S_T-o(\mathsf H),\qquad c>0,
\end{equation}
with $o(\mathsf H)$ uniform on this class. Moreover $R_{\mathsf H}=O(\mathsf H)$, and $R_{\mathsf H}=o(\mathsf H)$ if $\mu_\Phi((0,v])=o(v^{3/2})$ as $v\to0$. If $\int_{(0,1]}v^{-5/3}\dd\mu_\Phi<\infty$, then $E_N\ge NZ^\triangle_\Phi+cS_T-C\mathsf H^{2/3}$.
\end{theorem}
\noindent \Cref{prop:p2-strain} is the case \eqref{eq:p2-p}: for $p>3$ the measure satisfies $\mu_\Phi((0,v])=o(v^{3/2})$, and $\int_{(0,1]}v^{-5/3}\dd\mu_\Phi<\infty$ if $p>\frac{10}3$, by an integration by parts. The closed surface may have curvature of either sign. Positivity of the excess at order $\mathsf H$ requires in addition a geometric obstruction that forces $S_T\gtrsim\mathsf H$; this is the subject of \cref{sec:p2-orientation}.

\subsection{Uniform estimates for the minorants}
\begin{lemma}[Moments \stR, given \textup{(GM)}]\label{lem:p2-moments}
Let $f=f_v$ be as in \textup{(GM)}, and for $j\in\{0,2\}$ let $\mathsf M_j(v)=v^{-1-j/2}$ for $v\le1$ and $\mathsf M_j(v)=ve^{-v}$ for $v>1$. Then
\begin{equation}\label{eq:p2-L5}
 \int_{\R^2}|x|^j|f(x)|\,\dd x\le C\,\mathsf M_j(v),\qquad0\le f(0)\le\frac{\widehat f(0)}{b_\triangle}=B_v\le C\,\mathsf M_0(v).
\end{equation}
\end{lemma}
\begin{proof}
$\int f=\widehat f(0)\ge0$. The Fourier transform of $|x|^2f$ is $-\Delta\widehat f/(4\pi^2)$, and the Poisson summation formula gives
\[
 0<\sum_{w\in\Lambda}|w|^2e^{-v|w|^2}=\sum_{w\in\Lambda}|w|^2f(w)=-\frac1{4\pi^2b_\triangle}\sum_{\xi\in\Lambda^*}\Delta\widehat f(\xi).
\]
Every $\xi\in\Lambda^*\setminus\{0\}$ is a minimum of $\widehat f\ge0$, so $\Delta\widehat f(\xi)\ge0$ there, and therefore $\int|x|^2f=-\Delta\widehat f(0)/(4\pi^2)>0$. For $j=0,2$ the integral of $|x|^jf$ is thus nonnegative, so $\int|x|^j|f|\le2\int|x|^jf_+$, and $f_+\le e^{-v|x|^2}$. For $v\le1$ this gives $2\pi/v$ and $2\pi/v^2$. Let $v>1$. Since $\widehat f\ge0$, $|f|\le f(0)$, and $f(0)\ge0$; by \eqref{eq:p2-GM-identity}, $f(0)\le\widehat f(0)/b_\triangle=B_v$, and $B_v=\sum_{w\ne0}v|w|^2e^{-v|w|^2}\le Cve^{-v}$ by \eqref{eq:p2-Bv}. So the part of $\int|x|^jf_+$ in the unit disc is at most $Cve^{-v}$, and the part outside is at most $\int_{|x|>1}|x|^je^{-v|x|^2}\le Ce^{-v}$. For $v\le1$, $B_v\le C/v$ by comparison of the sum with an integral.
\end{proof}
\noindent This is (L5), (L6) of \cite{OKP}. No bound on Schwartz seminorms of $f_v$, uniform in $v$, is needed anywhere, and no measurable dependence of $f_v$ on $v$.

\subsection{Equal-area charts and the bound for the negative part}
\begin{proposition}[Negative part \stR, given \textup{(GM)}]\label{prop:p2-L7}
Assume \textup{(GM)}. There are $C$, $c_1>0$ such that for all sufficiently large $\mathsf H$ and \emph{all} sets of $N$ points of $M$, with multiplicity allowed,
\begin{equation}\label{eq:p2-L7}
 (-\mathsf D_v)_+\le CN\begin{cases}v^{-1}\min\{1,(\mathsf H^2v)^{-2/3}\}&0<v\le1,\\[2pt]\mathsf H^{-4/3}e^{-c_1v}&v\ge1.\end{cases}
\end{equation}
On a compact interval $I\subset(0,\infty)$, $\mathsf D_v\ge\frac12(\mathsf U_v+\mathsf T_v)-C_I\mathsf H^{2/3}$ with the nonnegative quantities $\mathsf U_v$, $\mathsf T_v$ defined in the proof.
\end{proposition}
\begin{proof}
Constants depend on $M$, on $\phi$ and on the constants of \eqref{eq:p2-L5}.

\emph{Step 1: trivial range.} If $0<v\le1$ and $\mathsf H^2v$ is bounded by a fixed constant $\mathsf y_0$, use $\mathsf G_v\ge0$ and $\Theta(v)\le C/v$.

\emph{Step 2: charts that preserve area.} Otherwise let $\delta=(\mathsf H^2v)^{-1/6}$ for $v\le1$, the threshold $\mathsf y_0$ of Step~1 being so large that $\delta$ is below a small fixed chart radius, and $\delta=\mathsf H^{-1/3}$ for $v>1$; let $\mathsf L=\mathsf H\delta$. In polar coordinates at $z\in M$ for the metric $g$, with distance $t$ and direction $\varpi$, write $\dd A=j_z(t,\varpi)\,\dd t\,\dd\varpi$, and define the planar chart
\[
 \psi_z(x)=\rho\,\varpi,\qquad\rho^2=2\int_0^tj_z(s,\varpi)\,\dd s,\qquad P_z=\mathsf H\psi_z .
\]
Here the unit tangent vectors at $z$ are identified with the unit vectors of the plane by an orthonormal frame at $z$; another frame changes $\psi_z$ by a rotation of the plane, and all quantities formed below with $\psi_z$ are invariant under such rotations, because $\phi$ and $f$ are radial. Since $\rho\,\dd\rho\,\dd\varpi=j_z\,\dd t\,\dd\varpi$, the map $\psi_z$ preserves area, and $P_z$ maps the area of $M_{\mathsf H}$ to planar area. If $y$ are normal coordinates at $z$ and $\theta_z$ is the density of the area in them, then $\rho^2/t^2=2\int_0^1\sigma\,\theta_z(\sigma y)\,\dd\sigma$; so, for frames that depend smoothly on $z$, $\psi_z(x)$ is a smooth function of $z$ and $x$ together, for $x$ in a ball of fixed radius about $z$, and a diffeomorphism of this ball onto its image. Along a unit speed geodesic from $z$, with the curvature $k(\tau)$ at the parameter $\tau$, the function $j=j_z(\cdot,\varpi)$ solves the Jacobi equation $j''+kj=0$ with $j(0)=0$, $j'(0)=1$. Hence $j(s)=s-\int_0^s(s-\tau)\tau k(\tau)\,\dd\tau+O(s^5)$, and
\begin{equation}\label{eq:p2-rho}
 \rho^2=t^2-\int_0^t\tau(t-\tau)^2k(\tau)\,\dd\tau+O(t^6).
\end{equation}
In particular $\rho=t-K(z)t^3/24+O(t^4)$. The radial stretch $\partial_t\rho=j_z/\rho$ of $\psi_z$ is $1-K(z)t^2/8+O(t^3)$, the transverse stretch $\rho/j_z$ is its inverse, and the mixed term $\partial_\varpi\rho/j_z$ is $O(t^3)$, because $\rho^2/t^2$ is a smooth function of $y$ whose terms up to the second order are radial. Hence for $w=\exp_x^{-1}z$ and a unit tangent vector $e$ at $x$
\begin{equation}\label{eq:p2-L8}
 |D\psi_z(x)e|^2=1+\frac{K(x)}4\big(|w|^2-2(w\cdot e)^2\big)+\mathsf c_3(x,e;w)+O(|w|^4),
\end{equation}
uniformly, where $\mathsf c_3$ is a homogeneous cubic polynomial in $w$: the left-hand side is a smooth function of $x$, $e$ and $w$, and its expansion to the second order follows from the two stretches. The covariant Hessian of $\psi_z$ vanishes at $z$, where $\psi_z$ agrees with the normal coordinates to the second order, and it is $O(t)$.

\emph{Step 3: averaging over the centres.} Let $0\le\phi\le1$ be a smooth radial function supported in the unit disc and equal to one on the disc of radius $\frac12$, $A_\phi=\int\phi^2$, $\phi^2(u)=F(|u|^2)$, $\phi_{\mathsf L}(u)=\phi(u/\mathsf L)$, $\mathsf w_z(x)=\phi_{\mathsf L}(P_zx)$, extended by zero, and $\langle\cdot\rangle=\int_M(\cdot)\,\dd A(z)/(A_\phi\delta^2)$. We claim that
\begin{equation}\label{eq:p2-L9}
 \mathsf m^2(x):=\langle\mathsf w_z(x)^2\rangle=1+O(\delta^4),\qquad\big\langle\mathsf w_z(x)^2\big(|D\psi_z(x)e|^2-1\big)\big\rangle=O(\delta^4).
\end{equation}
For the first identity exchange the roles of $z$ and $x$ inside the cut-off: $\int_M\phi^2(\psi_x(z)/\delta)\,\dd A(z)=A_\phi\delta^2$, because $\psi_x$ preserves area. Let $w=\exp_x^{-1}z$ and $t=|w|$. The points $z$ and $x$ are joined by one geodesic, and \eqref{eq:p2-rho}, applied along it from $z$ and from $x$, gives
\[
 |\psi_z(x)|^2-|\psi_x(z)|^2=-\int_0^t\tau(t-\tau)(t-2\tau)\,k(\tau)\,\dd\tau+O(t^6)=\frac{t^5}{60}\,k'(t/2)+O(t^6),
\]
where $k$ is the curvature along the geodesic from $z$ to $x$: the weight $\tau(t-\tau)(t-2\tau)$ is odd about the midpoint, and $\int_0^t\tau(t-\tau)(t-2\tau)(\tau-t/2)\,\dd\tau=-t^5/60$. As $k'(t/2)=-\nabla K(x)\cdot w/|w|+O(|w|)$, the difference is $\mathsf q_5(w)+O(|w|^6)$ with the odd quintic $\mathsf q_5(w)=-\frac1{60}|w|^4\,\nabla K(x)\cdot w$. Both squared radii are $|w|^2+O(|w|^4)$. So the difference of the two cut-offs is $F'(|w|^2/\delta^2)\,\mathsf q_5(w)/\delta^2+O(\delta^4)$ for $|w|\le2\delta$, and it vanishes for $|w|>2\delta$. The first term is odd in $w$ and of size $O(\delta^3)$; it integrates to zero against the Lebesgue measure of the normal coordinates $w$ at $x$, and $\dd A(z)=(1+O(|w|^2))\,\dd w$. Dividing the integral over $\{|w|\le2\delta\}$ by $A_\phi\delta^2$ gives the first identity. For the second identity replace $\mathsf w_z(x)^2$ by $F(|w|^2/\delta^2)$ and $\dd A(z)$ by $\dd w$; this changes the integrand by $O(\delta^2)$ times the quantity $|D\psi_z(x)e|^2-1=O(\delta^2)$. After the replacement the quadratic term of \eqref{eq:p2-L8} integrates to zero, because the circular mean of $(w\cdot e)^2$ is $\frac12|w|^2$; the cubic term is odd; and the remainder is $O(\delta^4)$.

\emph{Step 4: transplanting a pair.} Let $x,y\in M$ with $0<\ell(x,y)\le4\mathsf L$, let $e$ be the initial direction of the shortest geodesic $\mathsf c$ from $x$ to $y$, of length $\mathsf d=\ell(x,y)/\mathsf H\le4\delta$ in the metric $g$, and let $z$ be a centre in the support of $\mathsf w_z(x)$ or of $\mathsf w_z(y)$; the chart at $z$ contains both points. Let $\mathsf Q=|P_zx-P_zy|^2/\ell(x,y)^2$. The derivative of $s\mapsto D\psi_z(\mathsf c(s))\mathsf c'(s)$ is the covariant Hessian of $\psi_z$ on $(\mathsf c',\mathsf c')$, which is $O(\delta)$; so $\psi_z(y)-\psi_z(x)=\mathsf d\,D\psi_z(x)e+O(\delta\mathsf d^2)$, and
\[
 \mathsf Q=|D\psi_z(x)e|^2+O(\delta\ell/\mathsf H),\qquad|\mathsf Q-1|\le C\delta^2,
\]
by \eqref{eq:p2-L8}. Let $s=v\ell^2$. As $e^{-a}\le1-a+\frac12a^2e^{|a|}$ and $s|\mathsf Q-1|\le\frac12s$ for small $\delta$, we have $e^{-s\mathsf Q}\le e^{-s}(1-s(\mathsf Q-1))+Cs^2\delta^4e^{-s/2}$. With $2\mathsf w_z(x)\mathsf w_z(y)\le\mathsf w_z(x)^2+\mathsf w_z(y)^2$, with \eqref{eq:p2-L9} at $x$ and, in the same way, at $y$,
\begin{equation}\label{eq:p2-L10}
 \big\langle\mathsf w_z(x)\mathsf w_z(y)\,e^{-v|P_zx-P_zy|^2}\big\rangle\le e^{-s}+Ce^{-s/2}\big[(1+s+s^2)\delta^4+s\delta\ell/\mathsf H\big]\le e^{-vr^2}+C\delta^4e^{-v\ell^2/4}.
\end{equation}
For the last step, $r\le\ell$; $(1+s+s^2)e^{-s/2}\le Ce^{-s/4}$; and $s\ell e^{-s/2}\le Cv^{-1/2}e^{-s/4}$, while $\delta/(\mathsf H\sqrt v)\le\delta^4$ by the choice of $\delta$. If $\ell(x,y)>4\mathsf L$, the product $\mathsf w_z(x)\mathsf w_z(y)$ vanishes for all $z$, because the two points of a chart at which the cut-off does not vanish are at distance less than $4\mathsf L$; and for $x=y$ the left-hand side is $\mathsf m^2(x)\le1+C\delta^4$. So \eqref{eq:p2-L10} holds for all pairs of points.

\emph{Step 5: the Fourier square.} In the chart at $z$ write $\mathsf w_i=\mathsf w_z(x_i)$, $P_i=P_zx_i$, omitting the points of weight zero, and let $g_v=e^{-v|\cdot|^2}$,
\begin{gather*}
 \nu_z=\sum_i\mathsf w_i\delta_{P_i}-b_\triangle^{-1}\phi_{\mathsf L}(u)\,\dd u,\\
 \mathsf U_v=\Big\langle\int\widehat f(\xi)\,|\widehat{\nu_z}(\xi)|^2\,\dd\xi\Big\rangle,\qquad
 \mathsf T_v=\Big\langle\sum_{i\ne j}\mathsf w_i\mathsf w_j\,(g_v-f)(P_i-P_j)\Big\rangle .
\end{gather*}
Both are nonnegative by \textup{(GM)}. Expand $\int\widehat f|\widehat{\nu_z}|^2=\iint f(u-u')\,\dd\nu_z(u)\,\dd\nu_z(u')$ into the discrete sum, the cross term and the diffuse term. As $f$ is radial, its first moments vanish, and Taylor's formula with the second moment of \eqref{eq:p2-L5} gives $f*\phi_{\mathsf L}=\widehat f(0)\phi_{\mathsf L}+O(\mathsf L^{-2}\mathsf M_2)$ uniformly. After averaging, the cross term, counted once, is therefore $b_\triangle^{-1}\widehat f(0)\sum_i\mathsf m^2(x_i)+O(N\mathsf L^{-2}\mathsf M_2)$, since $\mathsf w_i\phi_{\mathsf L}(P_i)=\mathsf w_i^2$ and $\langle\mathsf w_i\rangle=O(1)$; the diffuse term is $b_\triangle^{-2}\big(\widehat f(0)A_\phi\mathsf L^2+O(\mathsf M_2)\big)\langle1\rangle=N\widehat f(0)/b_\triangle+O(N\mathsf L^{-2}\mathsf M_2)$, since $\langle1\rangle=b_\triangle N/(A_\phi\mathsf L^2)$; and the diagonal of the discrete sum is $f(0)\sum_i\mathsf m^2(x_i)$. Hence
\[
 \Big\langle\sum_{i\ne j}\mathsf w_i\mathsf w_j\,g_v(P_i-P_j)\Big\rangle=\mathsf U_v+\mathsf T_v+\Big(\frac{2\widehat f(0)}{b_\triangle}-f(0)\Big)\sum_i\mathsf m^2(x_i)-\frac{N\widehat f(0)}{b_\triangle}+O\big(N\mathsf L^{-2}\mathsf M_2\big).
\]
By \eqref{eq:p2-L9}, \eqref{eq:p2-L5} and \eqref{eq:p2-GM-identity} the two middle terms are $N(\Theta(v)-1)+O(N\delta^4\mathsf M_0)$. By \eqref{eq:p2-L10}, summed over the ordered pairs of distinct indices, the left-hand side is at most $\mathsf G_v-N+C\delta^4(\mathsf G^\ell_{v/4}-N)$, where $\mathsf G^\ell_u=\sum_{i,j}e^{-u\ell_{ij}^2}$. This gives
\begin{equation}\label{eq:p2-L11}
 \mathsf D_v\ \ge\ \mathsf U_v+\mathsf T_v-C\big[N\delta^4\mathsf M_0+N\mathsf L^{-2}\mathsf M_2+\delta^4(\mathsf G^\ell_{v/4}-N)\big].
\end{equation}

\emph{Step 6: absorbing the last term.} At these scales $\mathsf G^\ell_{v/8}\le C\mathsf G^\ell_v\le C\mathsf G_v$. Indeed, take a maximal $v^{-1/2}$-separated set of points of $M_{\mathsf H}$, assign every site to a nearest point of this set, and let $n_k$ be the numbers of the sites of the resulting cells. Two sites of one cell are at distance at most $2v^{-1/2}$, so $\mathsf G^\ell_v\ge e^{-4}\sum_kn_k^2$. Two sites of the cells $k$, $k'$, whose centres are at distance $\mathsf mv^{-1/2}$, are at distance at least $(\mathsf m-2)_+v^{-1/2}$; with $2n_kn_{k'}\le n_k^2+n_{k'}^2$ this gives $\mathsf G^\ell_{v/8}\le C\sum_kn_k^2$, because the number of the centres within the distance $\mathsf mv^{-1/2}$ of a given one is at most $C(\mathsf m+1)^2$, by packing, and $\sum_{\mathsf m}(\mathsf m+1)^2e^{-(\mathsf m-2)_+^2/8}<\infty$. For $v\le1$ substitute $\mathsf G_v=N\Theta(v)+\mathsf D_v$ in \eqref{eq:p2-L11} and move the term $C\delta^4\mathsf D_v$ to the left. Since $\mathsf L^{-2}\mathsf M_2=\delta^4/v$, $\mathsf M_0=1/v$ and $\Theta(v)\le C/v$, this proves \eqref{eq:p2-L7} for $v\le1$. For $v>1$ and $\mathsf D_v<0$ split the pairs at $\ell=\frac12$:
\[
 \mathsf G^\ell_{v/4}-N\le e^{3v/16}(\mathsf G_v-N)+e^{-v/32}\mathsf G^\ell_{v/8}\le CNe^{-c_1v},
\]
using $\mathsf G_v-N<N(\Theta(v)-1)=O(Ne^{-v})$ and $\mathsf G^\ell_{v/8}\le C\mathsf G_v\le CN$; with $\delta^4=\mathsf H^{-4/3}$, $\mathsf L^{-2}=\mathsf H^{-4/3}$ and $\mathsf M_0=\mathsf M_2=ve^{-v}$ this proves \eqref{eq:p2-L7} for $v>1$. On a compact interval $I$ the inequality \eqref{eq:p2-L11}, rearranged in the same way, gives the last assertion, because $N\delta^4\le C_I\mathsf H^{2/3}$ there.
\end{proof}
\checked{This is the argument of \cite[Part~L]{OKP}, with the following details supplied: the expansion \eqref{eq:p2-rho} and the resulting odd quintic in the difference of the two squared chart radii, on which the first cancellation of \eqref{eq:p2-L9} rests; the reduction of the second cancellation to the circular mean of \eqref{eq:p2-L8}; the estimate of $\mathsf Q$ through the Hessian of the chart; and the elementary inequality for the exponential. The integral $\int_0^1u(1-u)(1-2u)(u-\frac12)\,\dd u=-\frac1{60}$ and the stretches of the chart were recomputed.}

\begin{lemma}[Equidistribution \stR, given \textup{(GM)}]\label{lem:p2-equi}
Assume \textup{(GM)} and \eqref{eq:p2-L1}. If along a sequence of arrangements $\int(-\mathsf D_v)_+\dd\mu_\Phi=o(N)$ and $E_N\le NZ^\triangle_\Phi+o(N)$, then the empirical measures $\nu_N=N^{-1}\sum_i\delta_{x_i}$ converge weakly to the normalised area $\sigma=\dd A/A$.
\end{lemma}
\begin{proof}
The hypothesis $E_N\le NZ^\triangle_\Phi+o(N)$ includes that $E_N$ is finite, so $\int\mathsf D_v\,\dd\mu_\Phi=E_N-NZ^\triangle_\Phi$. Let $\mathsf h$ be smooth on $M$ with $\int\mathsf h\,\dd\sigma=0$, and $\lambda\in\R$. Fix a compact interval $I\subset(0,\infty)$ with $\mu_\Phi(I)>0$, and let $v\in I$; then $\delta\to0$ uniformly on $I$. In Step~5 of the proof of \cref{prop:p2-L7} replace the measure $\nu_z$ by $\nu_z^\lambda=\sum_i\mathsf w_i\delta_{P_i}-b_\triangle^{-1}(1+\lambda\mathsf h(z))\phi_{\mathsf L}(u)\,\dd u$. Again $\int\widehat f\,|\widehat{\nu^\lambda_z}|^2\ge0$ and $f\le g_v$. In the expansion the cross term now carries the factor $1+\lambda\mathsf h(z)$ and the diffuse term the factor $(1+\lambda\mathsf h(z))^2$. Since $\mathsf h$ is Lipschitz and $\mathsf w_z(x)$ vanishes unless $z$ is within $2\delta$ of $x$, $\langle\mathsf h(z)\mathsf w_z(x_i)^2\rangle=\mathsf h(x_i)+O(\delta)$; and $\langle(1+\lambda\mathsf h(z))^2\rangle=\langle1\rangle\,(1+\lambda^2\int\mathsf h^2\,\dd\sigma)$, because the mean of $\mathsf h$ vanishes. With $B_v=\widehat f(0)/b_\triangle$ we obtain, as in Step~5,
\[
 \Big\langle\sum_{i\ne j}\mathsf w_i\mathsf w_j\,g_v(P_i-P_j)\Big\rangle\ \ge\ N(\Theta(v)-1)+NB_v\Big(2\lambda\int\mathsf h\,\dd\nu_N-\lambda^2\int\mathsf h^2\,\dd\sigma\Big)-C_{I,\lambda}N\delta ,
\]
and then, by \eqref{eq:p2-L10} and Step~6 of that proof,
\begin{equation}\label{eq:p2-L13}
 \mathsf D_v\ \ge\ N\,B_v\Big(2\lambda\int\mathsf h\,\dd\nu_N-\lambda^2\int\mathsf h^2\,\dd\sigma\Big)-o_I(N),
\end{equation}
uniformly on $I$. By \eqref{eq:p2-Bv}, $B_v$ is bounded below on $I$ by a positive constant. If the measures $\nu_N$ did not converge to $\sigma$, there would be a smooth function $\mathsf h$ with vanishing mean and a subsequence along which $\int\mathsf h\,\dd\nu_N\to\mathsf m\ne0$. With $\lambda=\mathsf m/\int\mathsf h^2\dd\sigma$ the bracket of \eqref{eq:p2-L13} tends to $\mathsf m^2/\int\mathsf h^2\dd\sigma>0$, so $\mathsf D_v\ge c_0N$ on $I$ for large $N$. Then $\int\mathsf D_v\,\dd\mu_\Phi\ge c_0N\mu_\Phi(I)-\int(-\mathsf D_v)_+\,\dd\mu_\Phi\ge c_0N\mu_\Phi(I)-o(N)$, which contradicts $\int\mathsf D_v\,\dd\mu_\Phi\le o(N)$.
\end{proof}
\noindent Only scalar bounds for $\mathsf D_v$ enter. The integrability of the negative part is shown in \cref{sec:p2-L7}.

\subsection{Steep Gaussians}
The second ingredient needs no Fourier analysis. It uses the following facts about the triangulation, proved in \cref{sec:p2-geometry} (\cref{prop:p2-mesh}): for an arrangement with fixed separation and covering in $M_{\mathsf H}$ the intrinsic Delaunay polygons are embedded with empty circumdiscs and bounded diameter, the valences are bounded, and the planar comparison triangles with the intrinsic edge lengths are uniformly shape regular; every comparison triangle $\bar{\mathsf T}$ is mapped onto its face $\mathsf T$ by a map $\phi_{\mathsf T}$ that preserves arc length on the edges and has singular values $1+O(\mathsf H^{-2})$, so that areas and angles of faces agree with those of the comparison triangles up to $O(\mathsf H^{-2})$. It also uses the developments of \cref{lem:p2-develop}. The proofs in \cref{sec:p2-geometry} do not use the present section.
\begin{proposition}[Strict estimate \stR]\label{prop:p2-L14}
Let $X$ consist of $n\asymp N$ points of $M_{\mathsf H}$, of area $b_\triangle N$, with fixed separation and covering. There are $v_0$, $c>0$ and $C$ such that for all $v\ge v_0$
\begin{equation}\label{eq:p2-L14}
 \sum_{i\ne j}e^{-v\ell_{ij}^2}\ \ge\ n\big(\Theta(v)-1\big)+B_v\,(n-N)+c\,ve^{-v}S_T-Cve^{-v},
\end{equation}
where $B_v=\sum_{w\ne0}v|w|^2e^{-v|w|^2}=6ve^{-v}+O(ve^{-3v})$ is the number \eqref{eq:p2-Bv}. The same holds with chords, since $r\le\ell$.
\end{proposition}
\begin{proof}
Write $S=S_T$ and $W_v(t)=e^{v(1-t^2)}$.

\emph{Step 1: an inequality for one bond.} Let
\[
 \mathsf h(t)=\int_{\min(t,2/\sqrt3)}^{2/\sqrt3}\sqrt{4/3-u^2}\,\dd u ,
\]
the area of the intersection of two planar discs of radius $1/\sqrt3$ whose centres are at distance $t$. For all sufficiently large $v$, uniformly for $t$ in the bounded range of the lengths of Delaunay edges,
\begin{equation}\label{eq:p2-L14b}
 \frac{W_v(t)-1}{2v}-\sqrt3\,[\mathsf h(t)-\mathsf h(1)]\ \ge\ c_0(t-1)^2 .
\end{equation}
Indeed $(W_v(t)-1)/v=\int_0^{1-t^2}e^{vu}\,\dd u$ is nondecreasing in $v$. The left-hand side of \eqref{eq:p2-L14b} vanishes at $t=1$ together with its first derivative, because $W_v'(1)/(2v)=-1$ and $\mathsf h'(1)=-\sqrt{4/3-1}=-1/\sqrt3$; its second derivative at $t=1$ is $(4v^2-2v)/(2v)-\sqrt3\cdot\sqrt3=2v-4$. So for a fixed $v>2$ the inequality holds near $t=1$. Away from $t=1$, as $v\to\infty$ the left-hand side tends to $+\infty$ for $t<1$ and to $\sqrt3[\mathsf h(1)-\mathsf h(t)]>0$ for $t>1$. By monotonicity in $v$, continuity and compactness there are a common threshold and a common constant $c_0$.

\emph{Step 2: counting by discs.} Let $y$ be a point of $M_{\mathsf H}$ such that no shortest arc from a site within the distance one to $y$ passes through a vertex of the Voronoi diagram; this excludes a set of measure zero, because there are finitely many sites and vertices. The sites in the disc of radius $1/\sqrt3$ about $y$, if there are any, span a connected subgraph of the Delaunay graph: on the shortest arc from such a site $x$ to $y$ every site nearest to a point $z$ of the arc lies in the disc, since $\ell(y,x')\le\ell(y,z)+\ell(z,x')\le\ell(y,x)$; the cells met by the arc are therefore cells of sites of the disc. A point of the arc that belongs to two cells is an interior point of a common arc of their boundaries, by \cref{prop:p2-mesh}(a), so that the two sites are joined by an edge; as the arc is connected, all these sites are connected by such edges, and one of them is a site nearest to $y$. Hence the number of edges with both ends in the disc is at least the number of sites in the disc minus one. Integrate over $y$. Each disc has area $\pi/3+O(\mathsf H^{-2})$, and the discs about the ends of an edge of length $\ell_{ij}$ intersect in the area $\mathsf h(\ell_{ij})+O(\mathsf H^{-2})$, by comparison with Euclidean discs in normal coordinates. With $3(n-\chi)$ edges, $\chi$ the Euler characteristic, and since $3\mathsf h(1)=\pi/3-b_\triangle$,
\[
 \sum_{\rm edges}\mathsf h(\ell_{ij})\ \ge\ \frac{n\pi}3-b_\triangle N-O(1)=3n\,\mathsf h(1)+b_\triangle(n-N)-O(1).
\]
Summing \eqref{eq:p2-L14b} over the edges and doubling, the ordered pairs joined by an edge contribute to $\sum W_v(\ell_{ij})$ at least
\begin{equation}\label{eq:p2-L14c}
 6n+4\sqrt3\,b_\triangle v(n-N)+4c_0vS-Cv .
\end{equation}

\emph{Step 3: the signed area identity.} For a face $\mathsf T$ let $F_{\mathsf T}$ be the linear part of the affine map from a unit equilateral triangle onto the comparison triangle, and $C_{\mathsf T}=F_{\mathsf T}^\top F_{\mathsf T}-I$; a change of the labelling of the reference triangle conjugates this tensor. By the cosine rule $\|C_{\mathsf T}\|^2\le C\sum_{\partial\mathsf T}(\ell_{ij}-1)^2$. The comparison triangle has area $\frac12b_\triangle\sqrt{\det(I+C_{\mathsf T})}=\frac12b_\triangle(1+\frac12\tr C_{\mathsf T}+O(\|C_{\mathsf T}\|^2))$, and the face differs from it in area by $O(\mathsf H^{-2})$. The $2(n-\chi)$ faces have total area $b_\triangle N$; hence
\begin{equation}\label{eq:p2-L14d}
 \Big|\sum_{\mathsf T}\tr C_{\mathsf T}-4(N-n)\Big|\le C(1+S).
\end{equation}

\emph{Step 4: pairs that are not joined by an edge.} Let $\mathsf R$ be the radius of a shell of $\Lambda$ with $\sqrt3\le\mathsf R\le\log\mathsf H$, and $m_{\mathsf R}\le C\mathsf R^2$ the number of its vectors. Call a site $x_i$ a \emph{good root} for $\mathsf R$ if all faces of $T$ that meet the ball $B(x_i,8\mathsf R)$ are regular, that is, have edges of lengths in $[\frac{99}{100},\frac{101}{100}]$ \textup{(\cref{sec:p2-develop})}. There are at most $CS$ irregular faces; so by packing at most $C\mathsf R^2S$ sites are not good roots. For a good root all sites in $B(x_i,8\mathsf R)$ have six faces, by \cref{lem:p2-regular}(c). Let $\delta_i$ be a development on $B(x_i,8\mathsf R)$ with $\delta_i(x_i)=0$, and $\iota_i$ its inverse branch on the disc of radius $7.6\,\mathsf R$ about $0$ (\cref{lem:p2-develop}). For $w\in\Lambda$ with $|w|=\mathsf R$ the point $\iota_i(w)$ is a site, because $\delta_i\circ\iota_i=\mathrm{id}$ and a development takes the points of $\Lambda$ only at sites. It is not joined to $x_i$ by an edge, because $\delta_i$ takes the neighbours of $x_i$ to vectors of length one; and different vectors $w$, of the same shell or of different shells, give different sites. Two developments that vanish at $x_i$ differ by a rotation by a multiple of $\pi/3$, which permutes every shell; so for a root that is good for several shells the sites $\iota_i(w)$ may be taken from one development. Altogether the ordered pairs $(x_i,\iota_i(w))$ are distinct, and none of them is joined by an edge.

\emph{Step 5: the cost of a path and the cancellation.} Let $x_i$ be a good root, $|w|=\mathsf R$, $e=w/\mathsf R$, $x_j=\iota_i(w)$, and let $\alpha_{\mathsf T}(i,w)$ be the fraction of the parameters $\sigma\in[0,1]$ for which $\iota_i(\sigma w)$ lies in the face $\mathsf T$, a point that belongs to several faces being divided equally among them; so $\sum_{\mathsf T}\alpha_{\mathsf T}(i,w)=1$. On a unit triangle that $\delta_i$ associates with $\mathsf T$ the map $\iota_i$ is an affine map onto $\bar{\mathsf T}$ followed by $\phi_{\mathsf T}$. So, with the tensor $C_{\mathsf T}$ of Step~3 expressed in the coordinates of $\delta_i$, the squared speed of the path $\sigma\mapsto\iota_i(\sigma w)$ in $\mathsf T$ is at most $(1+C\mathsf H^{-2})\,\mathsf R^2(1+e^\top C_{\mathsf T}e)$; on an edge the two adjacent faces give the same value, because both maps preserve arc length there. As $\ell_{ij}$ is at most the length of the path, the Cauchy--Schwarz inequality gives
\[
 \ell_{ij}^2\le\mathsf R^2\Big(1+\sum_{\mathsf T}\alpha_{\mathsf T}(i,w)\,e^\top C_{\mathsf T}e+C\mathsf H^{-2}\Big),
\]
and, since $e^{-x}\ge1-x$,
\begin{equation}\label{eq:p2-L14e}
 W_v(\ell_{ij})\ \ge\ e^{v(1-\mathsf R^2)}\Big[1-v\mathsf R^2\sum_{\mathsf T}\alpha_{\mathsf T}(i,w)\,e^\top C_{\mathsf T}e-Cv\mathsf R^2\mathsf H^{-2}\Big].
\end{equation}
We claim that
\begin{equation}\label{eq:p2-L14f}
 \Big|\sum_{x_i\ {\rm good}}\ \sum_{|w|=\mathsf R}\ \sum_{\mathsf T}\alpha_{\mathsf T}(i,w)\,e_w^\top C_{\mathsf T}e_w-m_{\mathsf R}(N-n)\Big|\le C\mathsf R^4m_{\mathsf R}(1+S),\qquad e_w=w/\mathsf R .
\end{equation}
Collect the terms of one face $\mathsf T$, and let $y_{\mathsf T}$ be one of its vertices. Only roots within $3\mathsf R$ of $y_{\mathsf T}$ contribute, since the paths have length at most $\mathsf R/0.95$; so at most $C\mathsf R^2m_{\mathsf R}$ pairs $(i,w)$ occur. Call $\mathsf T$ \emph{deep} if all faces that meet $B(y_{\mathsf T},20\mathsf R)$ are regular; at most $C\mathsf R^2S$ faces are not deep, and as the tensors $C_{\mathsf T}$ are bounded, these faces contribute at most $C\mathsf R^4m_{\mathsf R}S$. Let $\mathsf T$ be deep, let $\delta$ be a development on $B(y_{\mathsf T},20\mathsf R)$, $\iota$ its inverse branch on the disc of radius $19\mathsf R$ about $\delta(y_{\mathsf T})$, and $\sigma_0=\delta(\mathsf T)$, a triangle of the lattice $\Lambda$. All sites $x_i$ within $3\mathsf R$ of $y_{\mathsf T}$ are good roots. On $B(x_i,8\mathsf R)$ the two developments $\delta_i$ and $\delta-\delta(x_i)$ vanish at $x_i$; so $\delta=\delta(x_i)+\mathsf g_i\delta_i$ with a rotation $\mathsf g_i$ by a multiple of $\pi/3$, and $\iota_i(\sigma w)=\iota(\delta(x_i)+\sigma\mathsf g_iw)$ by the uniqueness of liftings. Conversely, if $z\in\Lambda$, $|w|=\mathsf R$ and the segment from $z$ to $z+w$ meets $\sigma_0$, then $|z-\delta(y_{\mathsf T})|\le\mathsf R+1$, and $\iota(z)$ is a site within $3\mathsf R$ of $y_{\mathsf T}$. So $(i,w)\mapsto(\delta(x_i),\mathsf g_iw)$ is a bijection of the pairs with $\alpha_{\mathsf T}(i,w)>0$ onto the pairs $(z,w)\in\Lambda\times\{|w|=\mathsf R\}$ for which the fraction $\alpha_{\sigma_0}(z,w)$ of the segment from $z$ to $z+w$ in $\sigma_0$ is positive, and it preserves the fractions. Hence the contribution of $\mathsf T$ is $\tr(\mathsf A\,C_{\mathsf T})$, in the coordinates of $\delta$, with
\[
 \mathsf A=\sum_{z\in\Lambda}\sum_{|w|=\mathsf R}\alpha_{\sigma_0}(z,w)\,e_w\otimes e_w .
\]
The rotation by $\frac{2\pi}3$ about the centre of $\sigma_0$ preserves $\Lambda$, the shell and $\sigma_0$; so the symmetric matrix $\mathsf A$ commutes with it and is a multiple $\kappa I$ of the identity. The half turn about the midpoint of an edge of $\sigma_0$ exchanges $\sigma_0$ with a triangle of the other orientation, for which $\kappa$ is therefore the same; and for fixed $w$ the fractions of the segments from $z$ to $z+w$, $z\in\Lambda$, in one triangle of each orientation add up to the fractions of one segment in all triangles, that is, to one. So $4\kappa=m_{\mathsf R}$. Consequently the deep faces contribute $\frac14m_{\mathsf R}\sum_{\mathsf T\ {\rm deep}}\tr C_{\mathsf T}$, which differs from $\frac14m_{\mathsf R}\sum_{\mathsf T}\tr C_{\mathsf T}$ by at most $Cm_{\mathsf R}\mathsf R^2S$, and \eqref{eq:p2-L14d} gives \eqref{eq:p2-L14f}. The first-order effect of the strain is thus the effect of the mean density alone.

Sum \eqref{eq:p2-L14e} over the good roots and the vectors of the shell. As $n\mathsf H^{-2}\le C$, the pairs of the shell $\mathsf R$ contribute to $\sum W_v(\ell_{ij})$ at least
\[
 n\,m_{\mathsf R}e^{v(1-\mathsf R^2)}+v\mathsf R^2m_{\mathsf R}\,e^{v(1-\mathsf R^2)}(n-N)-Cv\,\mathsf R^6m_{\mathsf R}\,e^{v(1-\mathsf R^2)}(1+S),\qquad v\ge1 .
\]

\emph{Step 6: summation.} All other pairs that are not joined by an edge are dropped, which is allowed because the terms are positive. Since $\mathsf R^2\ge3$, the losses of the shells with $\sqrt3\le\mathsf R\le\log\mathsf H$ add up to at most $Cve^{-2v}(1+S)$, uniformly for $v\ge1$, because $\sum_{\mathsf R}\mathsf R^6m_{\mathsf R}e^{-(\mathsf R^2-3)}<\infty$; for the shells with $\mathsf R>\log\mathsf H$ of the ideal lattice, $\sum_{\mathsf R>\log\mathsf H}(n+v\mathsf R^2|n-N|)\,m_{\mathsf R}e^{v(1-\mathsf R^2)}\le Cve^{-2v}$. The nearest shell enters \eqref{eq:p2-L14c} with $4\sqrt3\,b_\triangle v(n-N)=6v(n-N)$, which is the term $v\mathsf R^2m_{\mathsf R}e^{v(1-\mathsf R^2)}(n-N)$ for $\mathsf R=1$. So
\[
 \sum_{i\ne j}W_v(\ell_{ij})\ \ge\ \sum_{w\in\Lambda\setminus\{0\}}e^{v(1-|w|^2)}\big(n+v|w|^2(n-N)\big)+4c_0vS-Cv-Cve^{-2v}(1+S).
\]
Choose $v_0\ge1$ so large that $Ce^{-2v}\le2c_0$ for $v\ge v_0$, and multiply by $e^{-v}$; this is \eqref{eq:p2-L14} with $c=2c_0$.
\end{proof}
\checked{This is the argument of \cite[Part~L]{OKP}. Supplied here are the development and its inverse branch with explicit radii (\cref{lem:p2-develop}), the bijection between the paths that meet a deep face and the segments of the ideal lattice, the value $\kappa=\frac14m_{\mathsf R}$, which shows that all shells together react to a change of the number of the sites with the coefficient $B_v$, and the count of the losses. The derivatives at $t=1$ in Step~1 and the identity $3\mathsf h(1)=\pi/3-b_\triangle$ (the area of the lens is $\frac23\arccos\frac{\sqrt3}2-\frac1{2\sqrt3}$) were recomputed.}

\begin{corollary}[Arbitrary arrangements \stR]\label{cor:p2-L15}
Let $X$ be any set of $N$ points of $M_{\mathsf H}$. Delete successively one end of a pair at distance less than $\frac15$ until no such pair remains, and let $X_{\rm del}$ be the set of deleted points. Then insert points at distance at least $4$ from the current set until the covering radius is at most $4$; let $X_{\rm ins}$ be the set of inserted points and $X'$ the resulting set. Then $\#X'\asymp N$, and for $v$ above a fixed threshold
\begin{equation}\label{eq:p2-L15}
 \mathsf D_v\ \ge\ c\,ve^{-v}\big(S_{X'}+\#X_{\rm del}+\#X_{\rm ins}\big)-Cve^{-v}+c\sum_{i<j:\ \ell_{ij}<1/5}e^{-v\ell_{ij}^2},
\end{equation}
where $S_{X'}$ is the strain of $X'$.
\end{corollary}
\begin{proof}
The set $X'$ has separation at least $\frac15$ and covering radius at most $4$; so $n=\#X'\asymp N$ by packing and covering, and \eqref{eq:p2-L14} applies to it with constants that do not depend on $X$. An inserted point has distance at least $4$ from the points present at its insertion, and the points inserted later have distance at least $4$ from it. So the pairs of $X'$ with an inserted point contribute at most $C\,\#X_{\rm ins}\,e^{-16v}$ to the sum over $X'$, by packing, and the sum over the ordered pairs of $X'\setminus X_{\rm ins}=X\setminus X_{\rm del}$ is at least that over $X'$ minus this number. Every pair of points of $X$ at distance less than $\frac15$ contains a deleted point; and if to each deleted point we assign a pair at distance less than $\frac15$ to which it belonged when it was deleted, the other end being present at that time, then different deleted points receive different pairs. Hence with $\mathsf s_v=\sum_{i<j:\,\ell_{ij}<1/5}e^{-v\ell_{ij}^2}$ we have $\mathsf s_v\ge\#X_{\rm del}\,e^{-v/25}$ and
\[
 \sum_{i\ne j\,\in X}e^{-v\ell_{ij}^2}\ \ge\ \sum_{i\ne j\,\in X'}e^{-v\ell_{ij}^2}-C\,\#X_{\rm ins}\,e^{-16v}+\mathsf s_v+\#X_{\rm del}\,e^{-v/25}.
\]
Subtract $N(\Theta(v)-1)$, insert \eqref{eq:p2-L14}, and use $n-N=\#X_{\rm ins}-\#X_{\rm del}$. The coefficient of $\#X_{\rm ins}$ is at least $B_v-Ce^{-16v}\ge cve^{-v}$ for large $v$, and that of $\#X_{\rm del}$ is at least $e^{-v/25}-(\Theta(v)-1)-B_v\ge cve^{-v}$, since $\Theta(v)-1=O(e^{-v})$ and $B_v=O(ve^{-v})$. As $r\le\ell$, the left-hand side may be replaced by the sum with $r$.
\end{proof}
\noindent The constants of \cref{prop:p2-L7,prop:p2-L14,cor:p2-L15} depend on the metric only through its area, a lower bound for the injectivity radius and bounds for finitely many derivatives in normal coordinates. This is used in \cref{sec:p2-below}, where the metric varies with $N$.

\subsection{The reference term and the conclusion}\label{sec:p2-L7}
\begin{lemma}[Bulk reference \stR; the statements on $\mathsf D_v$ given \textup{(GM)}]\label{lem:p2-L16}
With $\mathsf B_v$ as in \eqref{eq:p2-L2} and $y=\mathsf H^2v$,
\begin{equation}\label{eq:p2-L16}
 |\mathsf B_v|\le CNv^{-1}\min\{1,y^{-1}\}\qquad(v>0).
\end{equation}
For a dyadic band $u\le\mathsf H^2v<2u$ with $v\le1$, the integrals of the right-hand sides of \eqref{eq:p2-L7} and \eqref{eq:p2-L16} against $\mu_\Phi$, divided by $\mathsf H$, are at most
\begin{equation}\label{eq:p2-L17}
 C\min\{u^{1/2},u^{-1/6}\}.
\end{equation}
Consequently, under \eqref{eq:p2-L1}, $R_{\mathsf H}=O(\mathsf H)$ and $\int(-\mathsf D_v)_+\dd\mu_\Phi=O(\mathsf H)$; both are $o(\mathsf H)$ if $\mu_\Phi((0,v])=o(v^{3/2})$; and $\int(-\mathsf D_v)_+\dd\mu_\Phi=O(\mathsf H^{2/3})$ if $\int_{(0,1]}v^{-5/3}\dd\mu_\Phi<\infty$.
\end{lemma}
\begin{proof}
For $y\le1$ the double integral in $\mathsf B_v$ is at most $N^2$, by the total area, and $N^2\le CN\mathsf H^2\le CN/v$; the second term is $O(N/v)$. For $y\ge1$, without a restriction on $v$, integrate in normal coordinates about each point $x$. In scaled units, on a disc of radius $\epsilon\mathsf H$ the density of the area is $1+O(\ell^2/\mathsf H^2)$ and $r^2=\ell^2+O(\ell^4/\mathsf H^2)$, also for chords; so the row $\int e^{-vr(x,\cdot)^2}\dd A_{\mathsf H}$ differs from the planar value $\pi/v$ by at most
\[
 C\mathsf H^{-2}\int_0^\infty(t^2+vt^4)e^{-cvt^2}t\,\dd t+C(\mathsf H^2+v^{-1})e^{-c'y}\le\frac C{\mathsf H^2v^2},
\]
the second term accounting for the points outside the disc and for the planar tail. Integrating over $x$ gives \eqref{eq:p2-L16}. On the band, $\mu_\Phi$ has mass $O(u^{3/2}\mathsf H^{-3})$ and $N\asymp\mathsf H^2$, so the two integrals are at most $C\mathsf H^2\cdot(\mathsf H^2/u)\min\{1,u^{-2/3}\}\cdot u^{3/2}\mathsf H^{-3}=C\mathsf H\min\{u^{1/2},u^{-1/6}\}$. Summing over the dyadic $u$ gives $O(\mathsf H)$, and $o(\mathsf H)$ under the stronger hypothesis, by the summability of \eqref{eq:p2-L17} and the convergence on each fixed band. For $v\ge1$ the bound \eqref{eq:p2-L7} integrates to $C\mathsf H^{2/3}\int_{[1,\infty)}e^{-c_1v}\dd\mu_\Phi<\infty$. Finally $\int_{(0,1]}CNv^{-1}(\mathsf H^2v)^{-2/3}\dd\mu_\Phi=C\mathsf H^{2/3}\int v^{-5/3}\dd\mu_\Phi$.
\end{proof}

\begin{proof}[Proof of \cref{thm:p2-L3}]
\emph{Step 1: a crude bound.} Fix a compact interval $I\subset[v_0,\infty)$ with $\mu_\Phi(I)>0$; this is possible since $\mu_\Phi$ has unbounded support. By \eqref{eq:p2-L14} with $n=N$ and $r\le\ell$, $\mathsf D_v\ge cve^{-v}S_T-Cve^{-v}$ on $I$, so $\int_I\mathsf D_v\,\dd\mu_\Phi\ge2c'S_T-C$. On the complement use \cref{lem:p2-L16}. Hence, for every arrangement of the class,
\begin{equation}\label{eq:p2-crude}
 E_N-NZ^\triangle_\Phi=\int\mathsf D_v\,\dd\mu_\Phi\ \ge\ 2c'S_T-C\mathsf H ,
\end{equation}
and the error is $C\mathsf H^{2/3}$ if $\int_{(0,1]}v^{-5/3}\dd\mu_\Phi<\infty$, which is the last assertion of the theorem.

\emph{Step 2: the borderline tail.} Along a sequence of arrangements that equidistributes,
\begin{equation}\label{eq:p2-L18}
 \int_{(0,1]}(\mathsf D_v-\mathsf B_v)_-\,\dd\mu_\Phi=o(\mathsf H).
\end{equation}
Indeed, with $y=\mathsf H^2v$ and the unscaled distance, $e^{-vr(x,x')^2}=\mathsf K_y(x,x'):=e^{-y\dist(x,x')^2}$. For a fixed $u>0$ the functions $\mathsf K_y$, $u\le y\le2u$, form a compact set in $C(M\times M)$. As the measures $\nu_N$ converge weakly to $\sigma$, so do the measures $\nu_N\otimes\nu_N$ to $\sigma\otimes\sigma$, and $N^{-2}\mathsf G_v=\iint\mathsf K_y\,\dd\nu_N\dd\nu_N$ converges to $\iint\mathsf K_y\,\dd\sigma\dd\sigma$ uniformly for $y\in[u,2u]$: on a compact set of continuous functions the pointwise convergence of functionals of norm one is uniform. The first term of $\mathsf B_v$ in \eqref{eq:p2-L2} is $N^2\iint\mathsf K_y\,\dd\sigma\dd\sigma$, and $\Theta(v)-\pi/(b_\triangle v)=O(v^{-1}e^{-c/v})$ as $v\to0$, by the Poisson summation formula. So $\mathsf D_v-\mathsf B_v=o(N^2)+O(Nv^{-1}e^{-c/v})=o(\mathsf H^4)$ uniformly on the band $u\le\mathsf H^2v<2u$, whose mass is $O(u^{3/2}\mathsf H^{-3})$; the band contributes $o(\mathsf H)$. The bands with $u\le u_0$ or $u\ge1/u_0$ contribute at most $\eps(u_0)\mathsf H$ with $\eps(u_0)\to0$ as $u_0\to0$, by $(\mathsf D_v-\mathsf B_v)_-\le(\mathsf D_v)_-+|\mathsf B_v|$ and the summability of \eqref{eq:p2-L17}.

\emph{Step 3: conclusion.} Suppose that \eqref{eq:p2-L3} failed by $\epsilon\mathsf H$ along a sequence, with $c=c'$. Then by \eqref{eq:p2-crude}, $S_T=O(\mathsf H)$ and $E_N\le NZ^\triangle_\Phi+O(\mathsf H)$. By \cref{lem:p2-equi,lem:p2-L16} the sequence equidistributes. Then \eqref{eq:p2-L18} on $(0,1]$, the bound \eqref{eq:p2-L7} for $v\ge1$ outside $I$, and Step~1 on $I$ give $E_N-NZ^\triangle_\Phi\ge R_{\mathsf H}+2c'S_T-o(\mathsf H)$, a contradiction.
\end{proof}
\begin{proof}[Proof of \cref{prop:p2-strain}]
Under \eqref{eq:p2-p} with $p>3$, $\mu_\Phi((0,v])\le Cv^{p/2}=o(v^{3/2})$; so \eqref{eq:p2-L1} holds and $R_{\mathsf H}=o(\mathsf H)$ by \cref{lem:p2-L16}. The support of $\mu_\Phi$ is unbounded, because otherwise $\Phi(0)=\mu_\Phi((0,\infty))$ would be finite, by \eqref{eq:p2-p} and $\Phi(1)<\infty$. The second inequality is \eqref{eq:p2-L3}. If $p>\frac{10}3$, then $\int_{(0,1]}v^{-5/3}\dd\mu_\Phi\le C\sum_{k\ge0}2^{5k/3}2^{-kp/2}<\infty$, and the first inequality is the last assertion of \cref{thm:p2-L3}.
\end{proof}
\noindent The source adds two complements. For arrangements without spacing bounds the same proof gives \eqref{eq:p2-L3} with $S_T$ replaced by $S_{X'}+\#X_{\rm del}+\#X_{\rm ins}+\#\{\{i,j\}:\ell_{ij}<\frac15\}$, by \cref{cor:p2-L15}; there is then no prior bound on multiplicities, and the crude bound forces this quantity to be $O(\mathsf H)$. For the inverse cube, $\dd\mu_\Phi=v^{1/2}\dd v/\Gamma(\frac32)$, the reference term \eqref{eq:p2-L2} may be replaced by the integral over all $v>0$ at the cost $O(1)$, because $|\mathsf B_v|\le CN\mathsf H^{-2}v^{-2}\le Cv^{-2}$ for $v\ge1$ by \eqref{eq:p2-L16} and $\int_1^\infty v^{-2}v^{1/2}\dd v<\infty$; and with $\dist$ the unscaled distance
\begin{equation}\label{eq:p2-L19}
 R_{\mathsf H}=\frac{\mathsf H}{b_\triangle^2}\int_M\lim_{\epsilon\downarrow0}\Big(\int_{\dist(x,y)>\epsilon}\dist(x,y)^{-3}\,\dd A(y)-\frac{2\pi}\epsilon\Big)\dd A(x)+O(1):
\end{equation}
the radial push-forward of the area near a point has density $2\pi t+O(t^3)$, its difference to $2\pi t\,\dd t$ is absolutely integrable against $t^{-3}$, and the integral over the Gaussian parameter and this signed measure may be interchanged. This geometric term is part of the continuum reference energy at $s=3$ (\cref{sec:p2-long}); the coefficient of a defect core is not determined by it.

\section{Triangulations, development and defects}\label{sec:p2-geometry}
This section contains the geometric facts about arrangements on the surface which the preceding section quotes and the following ones use: the intrinsic Delaunay triangulation and its faces, the development of the triangulation into the plane of $\Lambda$, and the inequality by which a jump of the orientation needs both strain and defects. It corresponds to \cite[Sect.~5.1, Sect.~10, Part~G]{OKP}. The proofs are independent of \cref{sec:p2-rigidity}. Throughout, $0<q\le1\le Q$, $X\subset M_{\mathsf H}$ is a finite set with separation at least $q$ and covering radius at most $Q$ for the distance $\ell$, $n=\#X$, and $\mathsf H\ge\mathsf H_0(M,q,Q)$ is large. Constants depend on $M$, $q$ and $Q$, and $\chi$ is the Euler characteristic of $M$.

\subsection{Nearly flat discs}
Let $(D,\gamma)$ be a disc of radius $8Q$ in the plane with a Riemannian metric $\gamma$, and let $\gamma_0$ be a constant metric whose coefficients, with those of its inverse, are bounded by a fixed constant. If the coefficients satisfy $\|\gamma-\gamma_0\|_{C^3}\le\mathsf e$ and $\mathsf e$ is small, then by the smooth dependence of geodesics on the metric
\begin{equation}\label{eq:p2-almostflat}
 \big\|\ell_\gamma(y,y')^2-|y-y'|_{\gamma_0}^2\big\|_{C^2}\le C\mathsf e
\end{equation}
on the product of the concentric disc of radius $4Q$ with itself, where any two points are joined by exactly one shortest geodesic, which stays in $D$ and is within $C\mathsf e$ of the segment in $C^2$, both being parametrised proportionally to arc length on $[0,1]$. This applies in two situations.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item \emph{Normal coordinates at a point of $M_{\mathsf H}$}, with $\gamma_0=I$ and $\mathsf e=C\mathsf H^{-2}$: the metric of $M$ in normal coordinates $u$ is $I+O(|u|^2)$, smooth uniformly in the centre, and in the scaled coordinates $\mathsf Hu$ its derivative of order $j$ on bounded sets is $O(\mathsf H^{-\max(j,2)})$.
\item \emph{A fixed chart seen at the scale $\mathsf a$:} if $\gamma(Y)=g(\eps Y)$ with $\|g-I\|_{C^3}\le C\varrho$ and $\gamma_0=\gamma(Y_0)$, then $\mathsf e=C\varrho\eps$.
\end{enumerate}

\subsection{The intrinsic Delaunay triangulation}
Let $V_i=\{y\in M_{\mathsf H}:\ell(y,x_i)\le\ell(y,x_j)\text{ for all }j\}$ be the closed Voronoi cells. They cover $M_{\mathsf H}$, and $V_i\subset\overline B(x_i,Q)$. A \emph{vertex} is a point $p$ with at least three nearest sites; let $\rho_p\le Q$ be its distance from these sites. The \emph{Delaunay polygon} $\mathsf P_p$ is bounded by the shortest geodesics between the nearest sites of $p$ that are consecutive in the cyclic order of their directions at $p$.
\begin{proposition}[The Delaunay triangulation \stR]\label{prop:p2-mesh}
For $\mathsf H\ge\mathsf H_0$ the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The cells $V_i$ are closed discs, star-shaped with respect to $x_i$. Two different cells have in common nothing, or a point, or an arc whose end points are vertices and whose interior contains no vertex. There are finitely many vertices, and $\partial V_i$ is the union of at least three such arcs.
\item The polygons $\mathsf P_p$ are embedded closed discs, $\mathsf P_p\subset\overline B(p,\rho_p)$, and the open ball $B(p,\rho_p)$ contains no site. They tile $M_{\mathsf H}$: their interiors are disjoint, they cover $M_{\mathsf H}$, and every side belongs to exactly two of them. Two sites are joined by a side exactly if their cells have an arc in common.
\item Cut each polygon into triangles by geodesic diagonals that do not cross. The result is a triangulation $T$ of $M$ with vertex set $X$ and with $3(n-\chi)$ edges and $2(n-\chi)$ faces; every such $T$ is called a \emph{Delaunay triangulation} of $X$. Its edges are shortest geodesics of lengths in $[q,2Q]$. The angles of the faces, and those of the planar \emph{comparison triangles} with the same side lengths, lie in $[\theta_0,\pi-\theta_0]$ for a constant $\theta_0(q,Q)>0$, and the number of faces at a vertex is bounded.
\item Let $\mathsf T$ be a face, and let its comparison triangle $\bar{\mathsf T}$ be placed in the plane so that corresponding vertices have the same cyclic order. There is an orientation preserving homeomorphism $\phi_{\mathsf T}\colon\bar{\mathsf T}\to\mathsf T$, a diffeomorphism up to the boundary, that takes vertices to the corresponding vertices, preserves arc length on the edges and has singular values $1+O(\mathsf H^{-2})$. In particular areas and angles of $\mathsf T$ and $\bar{\mathsf T}$ differ by $O(\mathsf H^{-2})$. In a coordinate disc of radius $8Q$ as in \eqref{eq:p2-almostflat} that contains $\mathsf T$ in its inner half, let $\Upsilon_{\mathsf T}$ be the composition of $\phi_{\mathsf T}^{-1}$ with the affine map of $\bar{\mathsf T}$ onto the triangle with the same vertices in the coordinates; then $|\Upsilon_{\mathsf T}-\mathrm{id}|+|D\Upsilon_{\mathsf T}-I|\le C\mathsf e$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Bisectors.} Use normal coordinates at $x_i$, with $x_i=0$. If $y\in V_i\cap V_j$, then $\ell(x_i,x_j)\le2Q$. For the sites $x_j$ with $\ell(x_i,x_j)\le2Q$ put $e_j=x_j/|x_j|$ and
\[
 F_{ij}(y)=\frac{\ell(y,x_i)^2-\ell(y,x_j)^2}{2|x_j|}=y\cdot e_j-\tfrac12|x_j|+O(\mathsf H^{-2})\quad\text{in }C^2(\{|y|\le3Q\}),
\]
by \eqref{eq:p2-almostflat} and $|x_j|\ge q$. So the set $\{F_{ij}=0\}$ in this disc is a graph over a segment of the line $e_j^\perp$, with slope and curvature $O(\mathsf H^{-2})$. Let $V_i'$ be the set of the points with $|y|\le3Q$ and $F_{ij}(y)\le0$ for all these $j$; it contains $V_i$.

\emph{Star shape.} Let $\theta$ be a unit vector. If $F_{ij}(t\theta)=0$ for some $t\in(0,3Q]$, then $t\,\theta\cdot e_j=\frac12|x_j|+O(\mathsf H^{-2})\ge q/3$, so $\frac{\dd}{\dd t}F_{ij}(t\theta)=\theta\cdot e_j+O(\mathsf H^{-2})>0$ there. Hence $F_{ij}(t\theta)$ changes its sign at most once, from negative to positive. Let $t_0$ be the largest number such that $[0,t_0]\theta\subset V_i$; then $t_0\le Q$, and there is a site $x_k\ne x_i$ which is nearest to $t_0\theta$ as well, because points $t\theta$ with $t>t_0$ arbitrarily near to $t_0$ have a nearer site, and finitely many sites come into question. So $|x_k|\le2Q$ and $F_{ik}(t\theta)>0$ for $t\in(t_0,3Q]$. This shows $V_i'=V_i$ and $V_i=\{t\theta:0\le t\le\varrho_i(\theta)\}$ with a function $\varrho_i$ which is the minimum of finitely many functions, each continuous on the open set of the directions where it is defined; $\varrho_i$ is continuous and has values in $[\frac q3,Q]$. So $V_i$ is a closed disc with boundary curve $\theta\mapsto\varrho_i(\theta)\theta$.

\emph{Common boundaries.} Let $y\in V_i\cap V_j$ and suppose that a third site $x_k$ is nearest to $y$ as well. In normal coordinates at $y$ the three sites lie on a circle of radius at most $Q$ about the origin, at mutual distances at least $q-C\mathsf H^{-2}$; so by the theorem on inscribed angles the angle between $e_j$ and $e_k$, in the coordinates at $x_i$, lies in $[2\theta_0,\pi-2\theta_0]$ for some $\theta_0(q,Q)>0$. Hence along the graph $\{F_{ij}=0\}$ in $\{|y|\le3Q\}$ the derivative of $F_{ik}$ with respect to arc length has a constant sign and a modulus at least $\frac12\sin2\theta_0$. Suppose that $y_1,y_2\in V_i\cap V_j$ and that some point of the graph between them does not belong to $V_i\cap V_j$. Let $y'$ be the last point before it, starting from $y_1$, such that the part from $y_1$ to $y'$ lies in $V_i\cap V_j$. Then $y'\in V_i\cap V_j$, and there is a site $x_k$ with $F_{ik}(y')=0$ and $F_{ik}>0$ at points after $y'$ arbitrarily near to it, by the finiteness of the number of the sites in question. By the monotonicity just shown $F_{ik}>0$ on the whole graph after $y'$, which contradicts $F_{ik}(y_2)\le0$. So $V_i\cap V_j$ is connected. If it is an arc, no interior point of the arc is a vertex, because at a vertex $F_{ik}$ changes its sign along the graph for the third site; and an end point of the arc is a vertex, because otherwise all other inequalities would be strict there.

\emph{Near a vertex.} Let $p$ be a vertex. In normal coordinates at $p$ the nearest sites $\xi_1,\dots,\xi_m$, $m\ge3$, lie on the circle $\{|y|=\rho_p\}$, and $\ell(y,\xi_j)^2=\rho_p^2-2\xi_j\cdot y+O(|y|^2)$. So near $p$ the cells of $\xi_1,\dots,\xi_m$ are curved sectors in the cyclic order of these sites, bounded by curves whose directions at $p$ are the bisecting directions of consecutive sites, and no other cell occurs. In particular vertices are isolated, hence finite in number, and at each vertex on $\partial V_i$ two arcs of the kind described above end. Therefore $\partial V_i$, which is a closed curve covered by finitely many sets $V_i\cap V_j$, is a cyclic sequence of arcs $a_1,\dots,a_m$ joined at vertices $p_1,\dots,p_m$. A single arc cannot close up, being contained in a graph; and two arcs do not suffice, because two bisectors $\{F_{ij}=0\}$ and $\{F_{ik}=0\}$ that meet at a vertex meet only once in $\{|y|\le3Q\}$, by monotonicity. This proves (a).

\emph{The polygons.} In normal coordinates at $p$ the sides of $\mathsf P_p$ are within $O(\mathsf H^{-2})$, in $C^2$, of the chords between consecutive points $\xi_j$ of the circle, which have lengths at least $\frac q2$. So $\mathsf P_p$ is a closed disc bounded by a simple closed curve; it lies in the closed disc $\{|y|\le\rho_p\}$ and meets the circle only at its vertices, because a circle of radius $\rho_p\le Q$ has curvature at least $1/Q$; and its angles lie in $[\theta_0,\pi-\theta_0]$. The open disc contains no site, as $\rho_p$ is the distance of $p$ from $X$.

\emph{The tiling.} Take the disjoint union of the polygons, and identify the sides of $\mathsf P_p$ and $\mathsf P_{p'}$ which belong to the pair $x_i$, $x_j$ if $p$, $p'$ are the two end points of the arc $V_i\cap V_j$. By (a) every side is identified with exactly one other side. The result is a compact surface $Y$, once we know that the corners at a point of $Y$ over a site form one cycle; the inclusions of the polygons define a continuous map $\Psi\colon Y\to M$. Let $p_1,\dots,p_m$ be the vertices on $\partial V_i$ in counterclockwise order, let $a_k$ be the arc from $p_{k-1}$ to $p_k$ and $x_{j_k}$ the site on its other side, and let $u_k$ be the direction of $x_{j_k}$ at $x_i$. By the description near a vertex, $x_{j_k}$, $x_i$, $x_{j_{k+1}}$ are consecutive nearest sites of $p_k$, and the corner of $\mathsf P_{p_k}$ at $x_i$ is the sector from $u_k$ counterclockwise to $u_{k+1}$, of an angle $\alpha_k\in[\theta_0,\pi-\theta_0]$. Consecutive corners are glued along the sides $x_ix_{j_k}$; so all corners at $x_i$ form one cycle. We claim that
\begin{equation}\label{eq:p2-winding}
 \sum_{k=1}^m\alpha_k=2\pi .
\end{equation}
The points of $a_k$ have equal distances from $x_i$ and $x_{j_k}$; so at $x_i$ the direction $\theta$ of such a point makes an angle less than $\frac\pi2$ with $u_k$: in the plane this is the angle at the base of an isosceles triangle, which is at most $\frac\pi2-c$ because $|x_{j_k}|\ge q$, and the error is $O(\mathsf H^{-2})$. Let $\mathsf N$ be the closed path of directions which is equal to $u_k$ while the point of $\partial V_i$ runs through $a_k$, and which turns at $p_k$ from $u_k$ counterclockwise by $\alpha_k<\pi$ to $u_{k+1}$. It always makes an angle less than $\frac\pi2$ with the direction of the point of $\partial V_i$, because at $p_k$ both $u_k$ and $u_{k+1}$ do and the turn takes place on the shorter arc between them. So $\mathsf N$ is homotopic to the direction of the point itself, which runs once around the circle, and \eqref{eq:p2-winding} follows.

By \eqref{eq:p2-winding} the corners at $x_i$ fill a neighbourhood of $x_i$ exactly once, and across a side the two polygons lie on different sides, because their corners at $x_i$ do. So $\Psi$ is a local homeomorphism. As $Y$ is compact and $M$ is connected, $\Psi$ is onto and a covering with finitely many sheets. If $\Psi$ maps a point of $\mathsf P_p$ to $x_i$, the point is a corner of $\mathsf P_p$, because $\mathsf P_p$ lies in $\overline B(p,\rho_p)$, meets its boundary only at the corners, and the open ball contains no site; and all corners at $x_i$ are one point of $Y$. So the covering has one sheet, and $\Psi$ is a homeomorphism. This proves (b).

(c) The diagonals are the shortest geodesics between the vertices of $\mathsf P_p$; they are within $O(\mathsf H^{-2})$ of the chords, so those which belong to chords without common interior points do not cross, and they cut $\mathsf P_p$ into geodesic triangles with the vertices on the circle. The angles are bounded as before. If two faces have two vertices in common, they have the unique shortest geodesic between them in common, which is an edge of both. So $T$ is a triangulation. With $n$ vertices, $E$ edges and $F$ faces, $3F=2E$ and $n-E+F=\chi$ give $E=3(n-\chi)$ and $F=2(n-\chi)$. The number of faces at a vertex is at most $2\pi/\theta_0$.

(d) Let $x_1,x_2,x_3$ be the vertices of $\mathsf T$, and for $\lambda$ in the standard simplex let $\beta(\lambda)$ be the minimum point of $y\mapsto\sum_i\lambda_i\ell(y,x_i)^2$ in the disc of radius $4Q$. In coordinates as in \eqref{eq:p2-almostflat} this function is $\sum_i\lambda_i|y-x_i|_{\gamma_0}^2$ up to $O(\mathsf e)$ in $C^2$, jointly in $y$ and $\lambda$ since it is linear in $\lambda$; so it has a unique critical point there, a minimum, and by the implicit function theorem
\begin{equation}\label{eq:p2-bary}
 \beta(\lambda)=\sum_i\lambda_ix_i+O(\mathsf e)\qquad\text{in }C^1 .
\end{equation}
For $\lambda_3=0$ it is the point of the shortest geodesic from $x_1$ to $x_2$ which divides it in the ratio $\lambda_2:\lambda_1$, since $\lambda_1t^2+\lambda_2(\ell_{12}-t)^2$ is minimal at $t=\lambda_2\ell_{12}$ and the triangle inequality shows that no other point does better. By \eqref{eq:p2-bary} and the bound for the angles, $\beta$ is an injective immersion of the simplex, it maps the boundary onto that of $\mathsf T$, and it is therefore a homeomorphism onto $\mathsf T$. Let $\phi_{\mathsf T}$ be the composition of $\beta$ with the barycentric coordinates of $\bar{\mathsf T}$. In normal coordinates at $x_1$, $\mathsf e=C\mathsf H^{-2}$, and the triangle with the vertices $x_i$ in the coordinates has side lengths $\ell_{ij}+O(\mathsf H^{-2})$; as the angles are bounded below, the affine map of $\bar{\mathsf T}$ onto it has singular values $1+O(\mathsf H^{-2})$, and by \eqref{eq:p2-bary} so has $\phi_{\mathsf T}$. The last statement is \eqref{eq:p2-bary} for the coordinates in question.
\end{proof}
\noindent This is \cite[Sect.~G.2]{OKP}, which also treats arrays without a lower bound for the separation; for them the triangulation has the same combinatorial properties, but the faces may be thin (\cref{lem:p2-mesh2}).

\subsection{Regular faces and developments}\label{sec:p2-develop}
From now on $T$ is a Delaunay triangulation of $X$ and $S(U)$ is the sum of $(\ell_e-1)^2$ over the edges $e$ of $T$ whose midpoint lies in $U$; $S=S(M)$. An edge is \emph{regular} if $|\ell_e-1|\le\frac1{100}$, and a face is regular if its three edges are.
\begin{lemma}[Regular faces \stR]\label{lem:p2-regular}
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The number of the faces that have an irregular edge with midpoint in $U$ is at most $2\cdot10^4\,S(U)$.
\item Let $\mathsf T$ be a face, let $F_{\mathsf T}$ be the linear part of an affine map of a unit equilateral triangle onto its comparison triangle, and $C_{\mathsf T}=F_{\mathsf T}^\top F_{\mathsf T}-I$. Then $|C_{\mathsf T}|\le C\sum_{e\subset\partial\mathsf T}|\ell_e-1|$, and $\tr C_{\mathsf T}=\frac23\sum_{e\subset\partial\mathsf T}(\ell_e^2-1)$. If $\mathsf T$ is regular, the singular values of $F_{\mathsf T}$ lie in $[0.96,1.04]$. The angles of $\mathsf T$ differ from $\frac\pi3$ by at most $C\big(\sum_{e\subset\partial\mathsf T}|\ell_e-1|+\mathsf H^{-2}\big)$.
\item A site all of whose faces are regular has exactly six faces. In particular the number of the sites in an open set $U$ that do not have exactly six faces is at most $C\,S(U_{4Q})$, with the neighbourhood $U_{4Q}$ of radius $4Q$ in $M_{\mathsf H}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) An irregular edge with midpoint in $U$ contributes at least $10^{-4}$ to $S(U)$, and an edge belongs to two faces. (b) Let $e_1,e_2,e_3$ be the unit vectors in the directions of the edges of the unit triangle. Then $e_k^\top C_{\mathsf T}e_k=\ell_k^2-1$. For every symmetric $2\times2$ matrix $C$, $\sum_k(e_k^\top Ce_k)\,e_k\otimes e_k=\frac34C+\frac38(\tr C)I$, as one sees by testing with $I$, for which both sides are $\frac32I$, and with traceless matrices, on which the left-hand side acts as a scalar by symmetry. Taking the trace, $\tr C=\frac23\sum_ke_k^\top Ce_k$. With $c_k=e_k^\top Ce_k$, the operator norm of $\sum_kc_ke_k\otimes e_k$ is at most $\frac32\max|c_k|$, and $|\tr C|\le2\max|c_k|$; so $\|C_{\mathsf T}\|\le\frac43\big(\frac32+\frac34\big)\max_k|\ell_k^2-1|=3\max_k|\ell_k^2-1|$, which is at most $0.061$ for a regular face. The bound for the angles follows from the cosine rule and \cref{prop:p2-mesh}(c),(d). (c) For a regular face the angles of the comparison triangle lie between $58.6^\circ$ and $61.4^\circ$, those of the face in an interval that is larger by $O(\mathsf H^{-2})$; the angles at a site add up to $360^\circ$, and $360/61.5>5$, $360/58.5<7$. A site without exactly six faces has an irregular face, whose edges have midpoints within $4Q$ of it, and the number of faces at a site is bounded.
\end{proof}
Let $\mathcal K$ be the tiling of the plane by the unit triangles with vertices in $\Lambda$, and let $\Gamma$ be the group of the orientation preserving isometries of the plane that map $\Lambda$ onto itself, that is, of the maps $x\mapsto\mathsf gx+\mathsf k$ with $\mathsf k\in\Lambda$ and a rotation $\mathsf g$ by a multiple of $\frac\pi3$. A \emph{chart} of a face $\mathsf T$ is the composition of $\phi_{\mathsf T}^{-1}$ with an orientation preserving affine map of $\bar{\mathsf T}$ onto a triangle of $\mathcal K$. Two charts of a face differ by an element of $\Gamma$. On an edge a chart is affine as a function of arc length; so a chart of $\mathsf T$ has exactly one continuation to a chart of a given adjacent face that agrees with it on the common edge.
\begin{definition}\label{def:p2-develop}
Let $\Omega\subset M_{\mathsf H}$ be open. A \emph{development} on $\Omega$ is a continuous map $\delta\colon\Omega\to\R^2$ whose restriction to every connected component of $\Omega\cap\mathsf T$ is the restriction of a chart of $\mathsf T$, for every face $\mathsf T$.
\end{definition}
\begin{lemma}[Development \stR]\label{lem:p2-develop}
Let $x\in M_{\mathsf H}$, $0<\varrho\le c_M\mathsf H$, and $B=B(x,\varrho)$. Suppose that every site in $B$ has exactly six faces.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a development $\delta$ on $B$. It is a local homeomorphism, it takes values in $\Lambda$ only at sites, and every other development on $B$ is of the form $\mathsf g\circ\delta$ with $\mathsf g\in\Gamma$. Its differential satisfies $|D\delta^\top D\delta-I|\le C\big(\sum_{e\subset\partial\mathsf T}|\ell_e-1|+\mathsf H^{-2}\big)$ on each face $\mathsf T$.
\item Suppose in addition that all faces that meet $B$ are regular. Then there is a continuous injective map $\iota$ of the disc $B(\delta(x),0.95\varrho)$ into $B$ with $\iota(\delta(x))=x$ and $\delta\circ\iota=\mathrm{id}$, the \emph{inverse branch} of $\delta$. It is the only lifting of the identity through $\delta$ with this value at $\delta(x)$, its image contains $B(x,0.9\varrho)$, and paths of length $t$ are mapped by $\iota$ to paths of length at most $t/0.95$, by $\delta$ to paths of length at most $1.05\,t$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $c_M$ is small, $B$ is strongly convex, in particular simply connected, and its intersection with a face, an edge or a geodesic is connected. Near every point $y\in B$ there is a development, and two of them differ by an element of $\Gamma$: for a point in the interior of a face or an edge this is clear from the unique continuation across an edge, since two charts of adjacent faces that agree on a piece of the common edge agree on the whole edge. If $y$ is a site, continue a chart of one of its six faces successively to the others around $y$. The corresponding triangles of $\mathcal K$ are the six triangles with a common vertex, in cyclic order, and the sixth continuation leads back to the first chart. So the germs of developments form a covering space of $B$, whose fibres are orbits of the discrete group $\Gamma$ acting freely; as $B$ is simply connected, it has a global section, and two sections differ by a constant element of $\Gamma$. A development is a local homeomorphism, because it is an orientation preserving homeomorphism of each face onto a triangle of $\mathcal K$, and the faces around a site are mapped to the triangles around a lattice point. The points of a triangle of $\mathcal K$ in $\Lambda$ are its vertices. On a face, $D\delta=F_{\mathsf T}^{-1}D\phi_{\mathsf T}^{-1}$ up to a rotation, and \cref{lem:p2-regular}(b) and \cref{prop:p2-mesh}(d) give the bound.

(b) By \cref{lem:p2-regular}(b) and \cref{prop:p2-mesh}(d) the singular values of $D\delta$ on every face lie in $[0.95,1.05]$. Let $\sigma\colon[0,1]\to\R^2$ be a path starting at $\delta(x)$, of length less than $0.95\varrho$. Its lifting through the local homeomorphism $\delta$ with the initial point $x$ exists on a maximal interval; there its length is at most $|\sigma|/0.95<\varrho$, so it stays in a compact subset of $B$, and the maximal interval is $[0,1]$. Lifting the radial segments of the disc $B(\delta(x),0.95\varrho)$ we get a map $\iota$ with $\delta\circ\iota=\mathrm{id}$, which is continuous because $\delta$ is a local homeomorphism; it is injective, and it is unique by the uniqueness of liftings. The liftings of paths in the disc are their images under $\iota$, which gives the statement on lengths. Let $y\in B(x,0.9\varrho)$, and let $\sigma$ be the shortest geodesic from $x$ to $y$. The path $\delta\circ\sigma$ has length at most $1.05\cdot0.9\varrho<0.95\varrho$, so it lies in the disc, and $\iota\circ\delta\circ\sigma=\sigma$ by the uniqueness of liftings. So $y=\iota(\delta(y))$.
\end{proof}
\noindent In (b) the smallness of the radius compared with $\mathsf H$ is the only condition on $\varrho$; in \cref{prop:p2-L14} the lemma is used with $\varrho\le20\log\mathsf H$.

\subsection{The microscopic orientation}\label{sec:p2-micro}
On a regular face $\mathsf T$ let $\delta$ be a chart. At an interior point $y$ of $\mathsf T$ the differential $D\delta(y)\colon T_yM_{\mathsf H}\to\R^2$ preserves the orientation; let $D\delta(y)=R(y)(I+\mathsf S(y))$ be its polar decomposition, with an isometry $R(y)$ and a symmetric endomorphism $\mathsf S(y)$ of $T_yM_{\mathsf H}$. The \emph{microscopic orientation} of $X$ at $y$ is
\begin{equation}\label{eq:p2-micro}
 U_X(y)=\text{the class of the lattice }R(y)^{-1}\Lambda\subset T_yM .
\end{equation}
It does not depend on the chart, because two charts differ by an element of $\Gamma$. By \cref{lem:p2-regular}(b) and \cref{prop:p2-mesh}(d), $|\mathsf S|\le C(\sum_{e\subset\partial\mathsf T}|\ell_e-1|+\mathsf H^{-2})$, and the directions of the edges of $\mathsf T$, transported to $y$ inside the face, make angles of at most this order with vectors of the lattice $R(y)^{-1}\Lambda$ of length one. On the irregular faces $U_X$ is defined in any measurable way. By \cref{lem:p2-regular}(a) these faces cover an area of at most $CS$ in $M_{\mathsf H}$, that is, of $C\mathsf a^2S$ in $M$.

\begin{remark}[Planar arrangements]\label{rem:p2-planar}
All statements of this section hold for sets $X\subset\R^2$ with separation at least $q$ and covering radius at most $Q$, and for flat tori whose shortest period is large compared with $Q$. The terms with $\mathsf H$ are then absent, and there is no lower bound for the number of sites. In the proof of \cref{prop:p2-mesh} the map $\Psi\colon Y\to\R^2$ is a covering because it is a proper local homeomorphism, the polygons having bounded diameters. In \cref{lem:p2-develop} every $\varrho$ is allowed in the plane.
\end{remark}

\subsection{The balance of positive and negative charges}
Let $k_i$ be the number of the faces of $T$ at the site $x_i$; the integer $6-k_i$ is its \emph{topological charge}.
\begin{lemma}[Charge identity \stR]\label{lem:p2-charge}
Let $\alpha_{\mathsf Ti}$ be the angle of the face $\mathsf T$ at its vertex $x_i$. For every function $\psi$ on $X$, with $\psi_i=\psi(x_i)$ and with the mean $\psi_{\mathsf T}$ of $\psi$ over the three vertices of $\mathsf T$,
\[
 \frac\pi3\sum_i(6-k_i)\,\psi_i=\sum_{\mathsf T}\sum_{x_i\in\mathsf T}(\psi_i-\psi_{\mathsf T})\Big(\alpha_{\mathsf Ti}-\frac\pi3\Big)+\sum_{\mathsf T}\psi_{\mathsf T}\int_{\mathsf T}K\,\dd A .
\]
If $\psi$ is the restriction of a Lipschitz function on $M$ with $|\psi|\le1$ and Lipschitz constant $\mathsf l$ for the metric $g$, the right-hand side is at most $C(1+\mathsf l\sqrt{S+1})$ in modulus.
\end{lemma}
\begin{proof}
The angles at a site add up to $2\pi$, so $\sum_{\mathsf T\ni x_i}(\alpha_{\mathsf Ti}-\frac\pi3)=\frac\pi3(6-k_i)$. Multiply by $\psi_i$, sum over $i$, and write $\psi_i=(\psi_i-\psi_{\mathsf T})+\psi_{\mathsf T}$. For a geodesic triangle $\sum_{x_i\in\mathsf T}\alpha_{\mathsf Ti}-\pi=\int_{\mathsf T}K\,\dd A$ by the theorem of Gauss and Bonnet. This gives the identity. In the first sum $|\psi_i-\psi_{\mathsf T}|\le C\mathsf l\mathsf a$; by \cref{lem:p2-regular}(b) the angles differ from $\frac\pi3$ by at most $C(\sum_{e\subset\partial\mathsf T}|\ell_e-1|+\mathsf H^{-2})$, the number of the faces is at most $C\mathsf a^{-2}$, and the inequality of Cauchy and Schwarz bounds the sum by $C\mathsf l\mathsf a\cdot\mathsf a^{-1}(S+1)^{1/2}$. The second sum is at most $\int_M|K|\,\dd A$.
\end{proof}

\section{Orientation: jumps, rigidity and loops}\label{sec:p2-orientation}
This section shows that arrangements with bounded strain per unit length have a limiting orientation, that this limit can only jump, that every jump is paid for by strain with a logarithmic gain, and that curvature forces jumps. It corresponds to \cite[Sect.~5, Parts~G, O and~Q]{OKP}, which draw on the ball construction of Lauteri and Luckhaus \cite{LaL}, its use by Fortuna, Garroni and Spadaro \cite{FGS} and its abstract form in \cite{CoS}. The analytic part is not repeated: a planar pair of fields is a section of a pair in space that does not depend on the third coordinate, so that \cref{thm:p3-coframe} applies to it. Only the measurement of the pair from an arrangement is specific to the plane, and it is simpler than in space because the Delaunay triangulation is available.

\subsection{Planar pairs}
Let $\mathsf q_l=(-l,l)^2$, let $\delta>0$ and $\mathsf h\ge1$. A \emph{planar pair with spacing $\delta$} on an open square $\mathsf q$ consists of matrix fields $A\in L^2(\mathsf q;\R^{2\times2})$ and $B\in BV(\mathsf q;\R^{2\times2})\cap L^\infty$ and of finitely many points $z_i\in\R^2$ such that
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item the curl of the rows, $\partial_1A_{\cdot2}-\partial_2A_{\cdot1}$, is an $\R^2$-valued measure of finite total variation, concentrated on the union of the closed discs of radius $\mathsf h\delta$ about the points $z_i$;
\item for every point of $\mathsf q$ and almost every radius, the curl of the disc with this centre and radius lies in $\delta\Lambda$, provided that its closure lies in $\mathsf q$ and that its boundary does not meet these closed discs.
\end{enumerate}
Its measure is $\lambda_\delta=|DB|+|\operatorname{curl}A|+\delta^{-1}|A-B|^2\,\dd x+\delta\sum_i\delta_{z_i}$.
\begin{lemma}[Planar pairs as sections of pairs in space \stR]\label{lem:p2-product}
Let $(A,B)$ be a planar pair on $\mathsf q_l$ with spacing $\delta\le l$ and points $z_i$. On the cube $Q_l=\mathsf q_l\times(-l,l)$ let $\hat A(x,x_3)=A(x)\oplus1$ and $\hat B(x,x_3)=B(x)\oplus1$, block matrices with last entry one, and take the points $(z_i,k\delta)$, $k\in\Z$, $|k|\delta\le l+\mathsf h\delta$. They form a pair with spacing $\delta$ on $Q_l$ in the sense of \cref{sec:p3-coframe}, for the same $\mathsf h$ and the lattice $\Lambda\times\Z$. For Borel sets $\mathsf e\subset\mathsf q_l$ and intervals $\mathsf j\subset(-l,l)$ of length at least $\delta$ its measure satisfies $\hat\lambda_\delta(\mathsf e\times\mathsf j)\le C_{\mathsf h}\,|\mathsf j|\,\lambda_\delta(\mathsf e)$.
\end{lemma}
\begin{proof}
The only components of $\dd\hat A$ that do not vanish are those of $\operatorname{curl}A\otimes\dd x_3$. On a section $\{x_3=s\}$ the curl of the tangential part of $\hat A$ is $(\operatorname{curl}A,0)$, which is concentrated on the discs of radius $\mathsf h\delta$ about the points $z_i$; these are projections of points $(z_i,k\delta)$ with $|k\delta-s|\le\delta/2<\mathsf h\delta$; and its values on the admissible discs lie in $\delta(\Lambda\times\{0\})$. On a section $\{x_1=s\}$ the tangential columns are $(A_{12}(s,x_2),A_{22}(s,x_2),0)$ and $(0,0,1)$; the derivative of the second with respect to $x_2$ and that of the first with respect to $x_3$ vanish, so the curl is zero. The same holds for $\{x_2=s\}$. The first three terms of the measure are products with the Lebesgue measure, and each point $z_i$ gives at most $|\mathsf j|/\delta+1\le2|\mathsf j|/\delta$ points in $\mathsf e\times\mathsf j$, with the weight $\delta^2$ each.
\end{proof}

\subsection{The pair of an arrangement}
\emph{The chart.} Let $x_0\in M$ and $0<r\le r_M$, where $r_M$ is small. As in \cref{sec:p3-measured} let $u$ be normal coordinates of $M$ at $x_0$ and $y=u/r$ on $\mathsf q_{12}$. With lengths in units of $r$ the metric has coefficients $g(y)$ with $\|g-I\|_{C^3(\mathsf q_{12})}\le C\varrho$, $\varrho=r^2$; let $E=g^{1/2}$, whose rows are an orthonormal coframe, $\|E-I\|_{C^3}\le C\varrho$. For the plane or a flat torus $g=E=I$ and $\varrho=0$, and in the plane every $r>0$ is allowed. Classes of orientations are described in the frame of $E$ as follows. For $\mathsf R\in\SO(2)$ let $P(\mathsf R)=(\mathsf R_{11}+i\mathsf R_{21})^6$, a unit complex number; $P\colon\SO(2)\to\Sph^1$ is a covering with six sheets, and $P(\mathsf R)=P(\mathsf R')$ exactly if $\mathsf R'=\mathsf g\mathsf R$ with a rotation $\mathsf g$ by a multiple of $\frac\pi3$. The isometry $\mathsf RE(y)\colon T_yM\to\R^2$ determines the class of the lattice $(\mathsf RE(y))^{-1}\Lambda$, and hence $P$ identifies the classes at $y$ with the points of $\Sph^1$; distances $\dG$ of classes are comparable to distances in $\Sph^1$. Let $\mathsf Y_{\rm obs}(y)\in\Sph^1$ be the point that corresponds to the microscopic orientation $U_X(y)$ of \eqref{eq:p2-micro}.

\emph{The arrangement.} Let $X\subset M$ have separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, let $T$ be a Delaunay triangulation of $X$, and
\[
 \eps=\frac{\mathsf a}r,\qquad\mathsf m=\eps\,S(\mathsf q_{12}),\qquad b_0=\mathsf m+\varrho+\eps ,
\]
where $S(\cdot)$ is the strain of \cref{sec:p2-develop}, taken over the edges whose midpoints have their chart position in the given set. In the chart the contact length is $\eps$. Constants depend on $M$, $q$ and $Q$, and $\eps\le\eps_1$ is small.
\begin{proposition}[The pair of an arrangement \stR]\label{prop:p2-measured}
There are constants $\mathsf h$, $C$ and $\eps_1$ such that for $\eps\le\eps_1$ there are $R_\eps\in BV(\mathsf q_4;\SO(2))$, $A_\eps\in L^\infty(\mathsf q_4;\R^{2\times2})$ and finitely many points $z_j$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $A_\eps$, $B_\eps=R_\eps E$ and the points $z_j$ form a planar pair with spacing $\eps$ on $\mathsf q_4$, and $\lambda_\eps(\mathsf q_4)\le Cb_0$.
\item $\int_{\mathsf q_4}|P(R_\eps)-\mathsf Y_{\rm obs}|^2\,\dd y\le C\eps b_0$.
\end{enumerate}
\end{proposition}
\begin{proof}
The proof follows that of \cref{prop:p3-measured}; the mesh is now the Delaunay triangulation, and developments replace the labels of the patches.

\emph{Step 1: the mesh.} For a face $\mathsf T$ of $T$ with a vertex in $\mathsf q_{11}$ let $\hat{\mathsf T}$ be the triangle with straight sides in the chart that has the same vertices. By \cref{prop:p2-mesh}(d), in the situation (ii) described after \eqref{eq:p2-almostflat}, the maps $\Upsilon_{\mathsf T}\colon\mathsf T\to\hat{\mathsf T}$ satisfy $|D\Upsilon_{\mathsf T}-I|\le C\varrho\eps$ and $|\Upsilon_{\mathsf T}-\mathrm{id}|\le C\varrho\eps^2$ in the coordinates $y$. They agree on common edges, on which both are affine in arc length, and define a map $\Upsilon$ of the union of these faces. If $\eps_1$ is small, $\Upsilon$ is injective on the convex set $\mathsf q_{10.5}$, being a Lipschitz perturbation of the identity, and covers $\mathsf q_{10}$. So the triangles $\hat{\mathsf T}$ that meet $\mathsf q_{10}$ have disjoint interiors, cover $\mathsf q_{10}$ and meet along common edges. Let $0<\eps_{\rm g}\le\frac1{100}$ be a small constant, to be fixed in Step~4; let $\mathfrak M$ be the set of the triangles $\hat{\mathsf T}$ for which the three edges of $\mathsf T$ have lengths $\ell_e$ with $|\ell_e-1|\le\eps_{\rm g}$, and $\mathsf G$ the union of the triangles in $\mathfrak M$. As in \cref{lem:p2-regular}(a), at most $C\mathsf m/\eps$ of the triangles that meet $\mathsf q_{10}$ do not belong to $\mathfrak M$; hence
\begin{equation}\label{eq:p2-holes}
 |\mathsf q_{10}\setminus\mathsf G|\le C\eps\mathsf m,\qquad\text{and the total length of the edges of these triangles is at most }C\mathsf m .
\end{equation}

\emph{The fields.} For $\hat{\mathsf T}\in\mathfrak M$ let $\zeta$ be an orientation preserving affine map of $\hat{\mathsf T}$ onto $\eps$ times a triangle of $\mathcal K$, $F=D\zeta$, and let $FE(y)^{-1}=R(y)(I+S(y))$ be the polar decomposition, $R(y)\in\SO(2)$, $S(y)$ symmetric. Another choice of $\zeta$ multiplies $F$ and $R$ from the left by a rotation by a multiple of $\frac\pi3$ and does not change $S$. Since $\eps^{-1}\zeta\circ\Upsilon$ is a chart of the face $\mathsf T$,
\begin{equation}\label{eq:p2-RS}
 |S|\le C\mathsf e_{\mathsf T},\qquad|\nabla R|+|\nabla S|\le C\varrho,\qquad\mathsf e_{\mathsf T}:=\sum_{e\subset\partial\mathsf T}|\ell_e-1|+\varrho\eps ,
\end{equation}
by \cref{lem:p2-regular}(b), \cref{prop:p2-mesh}(d) and $\mathsf H^{-2}=\eps^2\varrho$; and $\mathsf Y:=P(R)$ satisfies $|\mathsf Y-\mathsf Y_{\rm obs}|\le C\varrho\eps$ on $\hat{\mathsf T}$ outside a set of area $C\varrho\eps^3$, where the face at $y$ is another one. Let $\mathsf Y=P(R)$ on $\mathsf G$, let $L_R(W)=\frac{\dd}{\dd\sigma}P(R\exp(\sigma W))|_{\sigma=0}$ for skew $W$, and
\[
 V_{ab}=L_R\big((SEe_a)\wedge E^{-\top}e_b\big)\quad(a,b=1,2),\qquad\mathsf Y=0,\ V=0\ \text{ outside }\mathsf G .
\]
There are at most $C\eps^{-2}$ triangles, of area comparable to $\eps^2$ and with edges of length comparable to $\eps$; so
\begin{equation}\label{eq:p2-Sbounds}
 \int_{\mathsf q_{10}}|V|^2\le C\eps^2\sum_{\mathsf T}\mathsf e_{\mathsf T}^2\le C\eps b_0,\qquad\eps\sum_{\mathsf T}\mathsf e_{\mathsf T}^2\le Cb_0,\qquad\int_{\mathsf q_{10}}|\mathsf Y-\mathsf Y_{\rm obs}|^2\le C\eps b_0 ,
\end{equation}
the last bound with \eqref{eq:p2-holes}.

\emph{Step 2: the flux identity.} In $\mathsf q_{10}$
\begin{equation}\label{eq:p2-DT}
 \partial_a\mathsf Y=\sum_b\partial_bV_{ab}+\mu_a,\qquad|\mu|(\mathsf q_{10})\le Cb_0 .
\end{equation}
The absolutely continuous part of $\mu$ is $O(\varrho)$ by \eqref{eq:p2-RS}; the edges that do not belong to two triangles of $\mathfrak M$ contribute at most $C\mathsf m$ by \eqref{eq:p2-holes}. On a common edge of two triangles of $\mathfrak M$ choose the two maps $\zeta$ so that they agree on the edge; then the tangential derivatives of $\zeta$ agree there, $[F]=\mathsf a'\otimes\xi$ with the unit conormal $\xi$, and the computation in Step~2 of the proof of \cref{prop:p3-measured} applies with indices in $\{1,2\}$: on the line $\mathsf n^\perp$, $\mathsf n=E^{-\top}\xi$, the two rotations differ by at most $\mathsf t=|S^-|+|S^+|$, so $|R^+-R^-|\le C\mathsf t$, and the density of $\mu$ on the edge is $O(\mathsf t^2)$. The sum over the edges is at most $C\eps\sum_{\mathsf T}\mathsf e_{\mathsf T}^2\le Cb_0$ by \eqref{eq:p2-Sbounds}.

\emph{Step 3: a rotation field of bounded variation.} Regard $\mathsf Y$, $V$ and $\mu$ as functions, respectively a measure, on $\mathsf q_{10}\times(-10,10)$ that do not depend on $x_3$; then $\nabla\mathsf Y=\mu\otimes\dd x_3+\operatorname{div}V$ there, with the components for $a=3$ or $b=3$ equal to zero. By \cref{lem:p3-splitting}(b) with $l=5$, $\mathsf Y=\mathrm{const}+\mathsf q+e$ on $\mathsf q_5\times(-5,5)$ with $|D\mathsf q|\le Cb_0$ and $\|e\|_2^2\le C\eps b_0$. For almost every $s$ the restriction of $\mathsf q$ to $\{x_3=s\}$ is of bounded variation, and by Fubini's theorem there is $s$ such that $\mathsf Y_1=\mathrm{const}+\mathsf q(\cdot,s)$ satisfies
\[
 |D\mathsf Y_1|(\mathsf q_5)\le Cb_0,\qquad\|\mathsf Y-\mathsf Y_1\|_{L^2(\mathsf q_5)}^2\le C\eps b_0 .
\]
From here the construction in Step~3 of the proof of \cref{prop:p3-measured} applies with $\Sph^1\subset\C$ in place of $\cO_3$ and the covering $P\colon\SO(2)\to\Sph^1$ in place of $\SO(3)\to\cO_3$: by the coarea formula the function $\mathsf Y_1$ is replaced by $\mathsf Y_1/|\mathsf Y_1|$ where $|\mathsf Y_1|$ is near to one, and by a constant elsewhere, and local inverses of $P$ are chosen on finitely many arcs whose end points are selected by the coarea formula. It gives
\begin{equation}\label{eq:p2-Reps}
 R_\eps\in BV(\mathsf q_5;\SO(2)),\qquad|DR_\eps|(\mathsf q_5)+\eps^{-1}\|P(R_\eps)-\mathsf Y\|^2_{L^2(\mathsf q_5)}\le Cb_0 .
\end{equation}
With \eqref{eq:p2-Sbounds} this proves (ii).

\emph{Step 4: selection of the branches.} Let $\mathsf w$ be the measure $|DR_\eps|+\eps^{-1}\big(|P(R_\eps)-\mathsf Y|^2+|S|^2\ind_{\mathsf G}\big)\dd y$ on $\mathsf q_5$; $\mathsf w(\mathsf q_5)\le Cb_0$. For $\hat{\mathsf T}\in\mathfrak M$ let $\mathfrak B_{\mathsf T}$ be the disc of radius $4\eps$ about the barycentre of $\hat{\mathsf T}$. The triangle \emph{survives} if $\mathfrak B_{\mathsf T}\subset\mathsf q_5\cap\mathsf G$ and $\mathsf w(\mathfrak B_{\mathsf T})\le\alpha\eps$, with a small constant $\alpha$. Let $\hat{\mathsf T}$ survive and let $\mathsf m_{\mathsf T}$ be the mean of $R_\eps$ over $\mathfrak B_{\mathsf T}$. By the Poincar\'e inequality \ref{bv:compact}
\begin{equation}\label{eq:p2-ballmean}
 \frac1{|\mathfrak B_{\mathsf T}|}\int_{\mathfrak B_{\mathsf T}}|R_\eps-\mathsf m_{\mathsf T}|\le C\alpha,\qquad\frac1{|\mathfrak B_{\mathsf T}|}\int_{\mathfrak B_{\mathsf T}}|P(R_\eps)-\mathsf Y|\le C\sqrt\alpha .
\end{equation}
The triangles that meet $\mathfrak B_{\mathsf T}$, a bounded number, belong to $\mathfrak M$. For two adjacent ones among them, with maps $\zeta$ that agree on the common edge, the rotations $R$ differ by at most $C(\eps_{\rm g}+\eps_1)$, by \eqref{eq:p2-RS}; so $|\mathsf Y-P(R_{\mathsf T})|\le C(\eps_{\rm g}+\eps_1)$ on $\mathfrak B_{\mathsf T}$, where $R_{\mathsf T}$ is the rotation at the barycentre for a choice of $\zeta=\zeta_{\mathsf T}$. By \eqref{eq:p2-ballmean} there is a point of the disc at which $|R_\eps-\mathsf m_{\mathsf T}|\le C\alpha$ and $|P(R_\eps)-P(R_{\mathsf T})|\le C(\sqrt\alpha+\eps_{\rm g}+\eps_1)$, and therefore a rotation $\mathsf g=\mathsf g_{\mathsf T}$ by a multiple of $\frac\pi3$ with
\begin{equation}\label{eq:p2-select}
 |\mathsf m_{\mathsf T}-\mathsf g_{\mathsf T}R_{\mathsf T}|\le C_3(\sqrt\alpha+\eps_{\rm g}+\eps_1).
\end{equation}
Fix $\alpha$, then $\eps_{\rm g}$ and $\eps_1$, so small that the right-hand side is less than $\frac1{16}$ of the least distance of two different rotations by multiples of $\frac\pi3$, and that the same holds for $C\alpha$ in \eqref{eq:p2-ballmean}. Then $\mathsf g_{\mathsf T}$ is unique. Put $A_\eps=\mathsf g_{\mathsf T}D\zeta_{\mathsf T}$ on the surviving triangles, which does not depend on the choice of $\zeta_{\mathsf T}$, and $A_\eps=0$ on the rest of $\mathsf q_4$. If two surviving triangles $\hat{\mathsf T}$, $\hat{\mathsf T}'$ have a common edge and $\zeta_{\mathsf T}=\zeta_{\mathsf T'}$ on it, then $|R_{\mathsf T}-R_{\mathsf T'}|\le C(\eps_{\rm g}+\eps_1)$, and $|\mathsf m_{\mathsf T}-\mathsf m_{\mathsf T'}|\le C\alpha$ because the two discs have a fixed fraction of their areas in common; so, for a suitable choice of the constants,
\begin{equation}\label{eq:p2-consistent}
 \mathsf g_{\mathsf T}=\mathsf g_{\mathsf T'} .
\end{equation}

\emph{Step 5: the pair.} A triangle that meets $\mathsf q_4$ and does not survive lies within $C\eps$ of a triangle that does not belong to $\mathfrak M$, or its disc has $\mathsf w$-measure larger than $\alpha\eps$; since the discs have bounded overlap, there are at most $Cb_0/\eps$ such triangles. So there are a constant $\mathsf h$ and at most $Cb_0/\eps$ points $z_j$ such that the discs of radius $\frac12\mathsf h\eps$ about them cover these closed triangles; and the complement $\mathcal N$ in $\mathsf q_4$ of the surviving triangles has area at most $C\eps b_0$.

\emph{The curl.} $A_\eps$ is constant on every surviving triangle, and across a common edge of two surviving triangles it is the gradient of a continuous piecewise affine map, by \eqref{eq:p2-consistent}. So $\operatorname{curl}A_\eps$ is a measure carried by the edges of surviving triangles that do not belong to two of them. They lie in the discs just described, their number is at most $Cb_0/\eps$, and $|\operatorname{curl}A_\eps|(\mathsf q_4)\le Cb_0$.

\emph{Quantisation.} Consider a disc whose closure lies in $\mathsf q_4$ and whose boundary does not meet the closed discs of radius $\mathsf h\eps$ about the points $z_j$. For all but finitely many radii the circle avoids the vertices and crosses the edges transversally. It runs through a cyclic sequence of surviving triangles $\hat{\mathsf T}_1,\dots,\hat{\mathsf T}_N$, passing from $\hat{\mathsf T}_j$ to $\hat{\mathsf T}_{j+1}$ at a point $p_j$ of a common edge. Let $\zeta_j=\mathsf g_{\mathsf T_j}\zeta_{\mathsf T_j}$, an affine map with gradient $A_\eps$ which takes the vertices of $\hat{\mathsf T}_j$ into $\eps\Lambda$. By \eqref{eq:p2-consistent} $\zeta_{j+1}-\zeta_j$ is a constant $\mathsf k_j$ on the common edge, and $\mathsf k_j\in\eps\Lambda$ because both maps take the end points of the edge into $\eps\Lambda$. The curl of the disc is the circulation of $A_\eps$ along the circle, $\sum_j(\zeta_j(p_j)-\zeta_j(p_{j-1}))=-\sum_j\mathsf k_j\in\eps\Lambda$.

\emph{The measure.} We have $|DB_\eps|\le C|DR_\eps|+C\varrho$. Let $\hat{\mathsf T}$ survive. At the points of $\hat{\mathsf T}$ where $|R_\eps-\mathsf m_{\mathsf T}|$ is less than a small constant $\mathsf g_1$, both $R_\eps$ and $\mathsf g_{\mathsf T}R$ are near to $\mathsf g_{\mathsf T}R_{\mathsf T}$, and $P$ is a diffeomorphism near this point; so $|R_\eps-\mathsf g_{\mathsf T}R|\le C|P(R_\eps)-\mathsf Y|$ and $|A_\eps-R_\eps E|\le C(|S|+|P(R_\eps)-\mathsf Y|)$. The other points of $\hat{\mathsf T}$ form a set of area at most $\mathsf g_1^{-1}\int_{\mathfrak B_{\mathsf T}}|R_\eps-\mathsf m_{\mathsf T}|\le C\eps|DR_\eps|(\mathfrak B_{\mathsf T})$. Hence
\[
 \int_{\mathsf q_4}|A_\eps-R_\eps E|^2\le C\eps\,\mathsf w(\mathsf q_5)+C|\mathcal N|\le C\eps b_0 .
\]
Altogether $\lambda_\eps(\mathsf q_4)\le Cb_0$.
\end{proof}

\subsection{The orientation theorem and quantitative rigidity}
For an arrangement $X$ on $M$ with the Delaunay triangulation $T$ let $\sigma_X=\mathsf a\sum_e(\ell_e-1)^2\delta_{\mathsf c_e}$, the sum over the edges of $T$, with the midpoints $\mathsf c_e$; this is the \emph{strain measure}, $\sigma_X(M)=\mathsf aS$.
\begin{theorem}[Orientation theorem \stR]\label{thm:p2-orientation}
Let $X_N\subset M$ be sets of $n_N$ points with separation at least $q\mathsf a$, covering radius at most $Q\mathsf a$, $\mathsf a\to0$ and $\mathsf aS\le C_0$. Then there are a subsequence, a field $U\in\mathcal U$ and a measure $\sigma$ on $M$ such that the microscopic orientations converge, $\int_M\dG(U_{X_N},U)\,\dd A\to0$, $\sigma_{X_N}\rightharpoonup\sigma$, and
\begin{equation}\label{eq:p2-jumpcost}
 \omega_2\big(\dG(U^-,U^+)\big)\,\HH^1\res J_U\ \le\ C\,\sigma ,
\end{equation}
with a constant $C$ that depends only on $M$, $q$ and $Q$. The same holds on flat tori, and locally for sets in the plane: if $O\subset\R^2$ is open, $X_n\subset\R^2$ have separation at least $q\eps_n$ and covering radius at most $Q\eps_n$, $\eps_n\to0$, and $\eps_nS(O)$ is bounded, then a subsequence of the microscopic orientations converges in $L^1_{\rm loc}(O)$ to a field that is admissible on every open set with compact closure in $O$ and satisfies \eqref{eq:p2-jumpcost} for the weak limit $\sigma$ of the strain measures.
\end{theorem}
\begin{proof}
Fix a chart as above, with centre $x_0$ and radius $r$. The numbers $\mathsf m=r^{-1}\mathsf aS(\mathsf q_{12})$ are bounded, so by \cref{prop:p2-measured} and \cref{lem:p2-product} the fields $\hat A_\eps$, $\hat B_\eps=(R_\eps\oplus1)(E\oplus1)$ form pairs on $Q_4$ with bounded measures. By \cref{thm:p3-coframe}(i)--(iii), along a subsequence $\lambda_\eps\rightharpoonup\lambda$, $A_\eps$ and $R_\eps E$ converge in $L^1_{\rm loc}(\mathsf q_4)$ to $A=RE$ with $R\in BV_{\rm loc}(\mathsf q_4;\SO(2))$: the limits do not depend on $x_3$ and have the block form. The covariant derivative of $A\oplus1$ for the metric $g\oplus1$ is concentrated on $J_A\times(-4,4)$, and
\begin{equation}\label{eq:p2-localjump}
 \Psi(|[A]|)\,\HH^1\res J_A\le C\lambda ,
\end{equation}
where $\Psi(q)=q\log(eC_*/q)$; indeed, for an open set $\mathsf e$ with compact closure in $\mathsf q_4$, the inequality \eqref{eq:p3-jump-log} on $\mathsf e\times(-1,1)$ and \cref{lem:p2-product} give $2\int_{J_A\cap\mathsf e}\Psi(|[A]|)\,\dd\HH^1\le C\lambda(\overline{\mathsf e})$, and compact sets are approximated from outside by such sets. By \cref{prop:p2-measured}(ii), $\mathsf Y_{\rm obs}-P(R_\eps)\to0$ in $L^2(\mathsf q_4)$. So the microscopic orientations converge in $L^1(\mathsf q_1)$ to the field $U$ of the classes of the lattices $(RE)^{-1}\Lambda$, whose tensor $T_2(U)$ in the frame of $E$ is the complex conjugate of $P(R)$. As in \cref{cor:p3-admissible} this field is admissible: its components are a smooth function of $R$, its covariant derivative has no diffuse part by the chain rule in $BV$, and $J_U\subset J_A$ up to a null set, with $\dG(U^-,U^+)\le C|[A]|$.

Finitely many charts of one fixed radius cover $M$, and the limits agree on the overlaps. This defines $U\in\cA_2(M)$ along a subsequence. For \eqref{eq:p2-jumpcost} let $x\in M$ and let $r$ be small. In the chart of $x$ at the radius $r$, $\lambda_\eps(\mathsf q_4)\le C(\mathsf m+r^2+\eps)$ with $\mathsf m=r^{-1}\sigma_{X_N}(\mathsf q_{12})$, so $\lambda(\mathsf q_2)\le C(r^{-1}\sigma(\overline B(x,Cr))+r^2)$ for a weak limit; lengths in the chart are lengths in $M$ divided by $r$, and \eqref{eq:p2-localjump} gives
\[
 \int_{J_U\cap B(x,r)}\omega_2\big(\dG(U^-,U^+)\big)\,\dd\HH^1\le C\big(\sigma(\overline B(x,Cr))+r^3\big),
\]
because $\omega_2(\dG(U^-,U^+))\le C\Psi(|[A]|)$: for $t\le Cq$ and $t\le\frac\pi6$, $t\log(e/t)\le C'q\log(eC_*/q)$, both functions being increasing for the values in question and comparable. A compact set $K\subset M$ is covered by at most $Cr^{-2}$ balls $B(x_j,r)$ such that the balls $B(x_j,Cr)$ have bounded overlap. Summing, $\int_{J_U\cap K}\omega_2\,\dd\HH^1\le C\sigma(K_{Cr})+Cr$, and $r\to0$ proves \eqref{eq:p2-jumpcost} for compact sets, hence for Borel sets. In particular $U\in\mathcal U$. The last statement is proved in the same way in the charts $y=(x-x_0)/r$ of the plane, in which $\varrho=0$.
\end{proof}
\begin{proposition}[Quantitative rigidity \stR]\label{prop:p2-rigidity}
Let $x_0\in M$, and let $X$ be an arrangement as in \cref{prop:p2-measured}, in the chart of $x_0$ at the radius $r$. There are $\mathsf b_1>0$ and $C$, depending only on $M$, $q$ and $Q$, such that if $\mathsf b=\mathsf m+r+\eps\le\mathsf b_1$, there is a constant $\mathsf c\in\Sph^1$ with
\begin{equation}\label{eq:p2-rigidity}
 \frac1{|\mathsf q_1|}\int_{\mathsf q_1}|\mathsf Y_{\rm obs}-\mathsf c|\,\dd y\ \le\ C\Big[\frac{\mathsf b}{\log(e/\mathsf b)}+\sqrt{\eps\mathsf b}+r^2\Big].
\end{equation}
In the plane, for every $r>0$, the same holds with $\mathsf b=\mathsf m+\eps$ and without the term $r^2$.
\end{proposition}
\begin{proof}
Apply \cref{thm:p3-coframe}(iv) to the pair of \cref{prop:p2-measured}, extended to space by \cref{lem:p2-product}; its $d_0$ is at most $C\mathsf b$. Let $\psi(t)=t/\log(e/t)$, the function that is called $\Phi$ in \cref{sec:p3-coframe}. There is $R_*\in\SO(3)$ such that the mean of $|A_\eps\oplus1-R_*|$ over $Q_1$ is at most $C(\psi(C\mathsf b)+\sqrt{\eps\mathsf b}+r^2)=:\mathsf e'$. The third column shows that $R_*$ maps $e_3$ to a vector within $\mathsf e'$ of $e_3$; so $R_*$ is within $C\mathsf e'$ of $\mathsf R\oplus1$ with some $\mathsf R\in\SO(2)$, and the mean of $|A_\eps-\mathsf R|$ over $\mathsf q_1$ is at most $C\mathsf e'$. Now $\int|A_\eps-R_\eps E|\le C\sqrt{\eps b_0}$, $|E-I|\le Cr^2$ and $\int|P(R_\eps)-\mathsf Y_{\rm obs}|\le C\sqrt{\eps b_0}$, and \eqref{eq:p2-rigidity} follows with $\mathsf c=P(\mathsf R)$. In the plane $E=I$, so the hypothesis $\|E-I\|_{C^1}\le C_Er^2$ of \cref{thm:p3-coframe}(iv) holds with every positive number in the place of $r$. We apply it with the number $\eps$; then $d_0\le C(\mathsf m+\eps)$, and the last term $\eps^2$ is at most $\sqrt{\eps\mathsf b}$.
\end{proof}
\noindent These are \cite[Thm.~5.1, Prop.~5.2]{OKP}. The square there has side $r$ and the metric is written in an isothermal chart that is normalised at the centre; normal coordinates have the same property, that the frame turns against parallel transport only by $O(r^2)$. The first term is small compared with $\mathsf b$, by the factor $1/\log(e/\mathsf b)$; this gain is what makes the sum over many boxes in \cref{sec:p2-lower} small.

\subsection{A jump needs strain and defects}
Let $k_i$ be the number of the faces of $T$ at $x_i$, call the sites with $k_i\ne6$ \emph{defects}, and let $\kappa_X=\mathsf a\sum_{k_i\ne6}\delta_{x_i}$ be the \emph{defect measure}. By \cref{lem:p2-regular}(c), $\kappa_X(K)\le C\sigma_X(K_{C\mathsf a})$ for every set $K$. The following inequality is \cite[(G1), Prop.~10.1]{OKP}. The orientation theorem bounds the jumps by the strain alone; here the bound is by the geometric mean of the strain and the number of the defects.
\begin{proposition}[Strain and defects \stR]\label{prop:p2-straindefect}
Let $X_N$ be as in \cref{thm:p2-orientation}, and let $U_{X_N}\to U$, $\sigma_{X_N}\rightharpoonup\sigma$ and $\kappa_{X_N}\rightharpoonup\kappa$ along a subsequence. Then for every open set $V\subset M$
\[
 \int_{J_U\cap V}\dG(U^-,U^+)\,\dd\HH^1\ \le\ C\sqrt{\sigma(\overline V)\,\kappa(\overline V)} ,
\]
with a constant that depends only on $M$, $q$ and $Q$.
\end{proposition}
\begin{proof}
\emph{Step 1: fields on a larger scale.} Consider a chart with centre $x_0$ and radius $r$ as in \cref{prop:p2-measured}, fix a number $L\ge1$, and let $\eps$ be so small that $\mathsf t=L\eps\le\frac1{100}$. For $y\in\mathsf q_9$ let $\mathsf d(y)=C_0(\sum_{e\subset\partial\mathsf T}|\ell_e-1|+\mathsf H^{-2})$, where $\mathsf T$ is the face that contains $y$, so that
\begin{equation}\label{eq:p2-dint}
 \int_{\mathsf q_9}\mathsf d^2\,\dd y\le C(\eps^2S(\mathsf q_{12})+\mathsf H^{-4})\le C(\eps\mathsf m+\eps^4\varrho^2).
\end{equation}
Call $y\in\mathsf q_7$ \emph{clean} if no defect has its chart position in $B(y,8\mathsf t)$. By \cref{lem:p2-develop}(a), applied to a geodesic ball that contains $B(y,4\mathsf t)$ and lies in $B(y,8\mathsf t)$ (its radius in $M$ is at most $8\mathsf tr\le r_M$, which is less than the number $c_M$ of that lemma), there is then a development on $B(y,4\mathsf t)$; let $\zeta_y$ be $\eps$ times this map. It is Lipschitz with a bounded constant, because the faces are uniformly shape regular, and for a suitable $C_0$
\[
 \dist\big(D\zeta_yE^{-1},\SO(2)\big)\le\mathsf d\qquad\text{almost everywhere in }B(y,4\mathsf t);
\]
this holds on irregular faces as well. Let $\mathsf d_y^2=\mathsf t^{-2}\int_{B(y,4\mathsf t)}\mathsf d^2$. By the rigidity theorem of Friesecke, James and M\"uller \cite[Thm.~3.1]{FJM}, applied to $\zeta_y\circ E(y)^{-1}$ on a disc, and since $E$ varies by at most $C\varrho\mathsf t$ on $B(y,4\mathsf t)$, there is $R_y\in\SO(2)$ with
\[
 \mathsf t^{-2}\int_{B(y,2\mathsf t)}|D\zeta_y-R_yE(y)|^2\le C(\mathsf d_y^2+\varrho^2\mathsf t^2).
\]
Let $\varphi_{\mathsf t}$ be a smooth radial probability density with support in $B(0,\mathsf t)$ and $|\varphi_{\mathsf t}|+\mathsf t|\nabla\varphi_{\mathsf t}|\le C\mathsf t^{-2}$, and $\mathsf F=\varphi_{\mathsf t}*D\zeta_y$ on $B(y,\mathsf t)$. Then $\mathsf F$ is smooth, its rows are closed, and on $B(y,\mathsf t)$
\begin{equation}\label{eq:p2-Fest}
 |\mathsf F-R_yE(y)|\le C(\mathsf d_y+\varrho\mathsf t),\qquad|D\mathsf F|\le C\mathsf t^{-1}(\mathsf d_y+\varrho\mathsf t).
\end{equation}
Divide the plane into closed squares of side $\mathsf t$. Let $\mathsf N$ be the union of those squares meeting $\mathsf q_5$ which contain a point that is not clean or a point $y$ with $\mathsf d_y>c_1$, with a small constant $c_1$, and $\mathsf W$ the union of the other squares meeting $\mathsf q_5$. A square with a point that is not clean has a defect within $C\mathsf t$; a square with a clean point $y$ and $\mathsf d_y>c_1$ has $\int_{B(y,4\mathsf t)}\mathsf d^2>c_1^2\mathsf t^2$. By bounded overlap and \eqref{eq:p2-dint} the number of the squares in $\mathsf N$ is at most
\begin{equation}\label{eq:p2-Ncount}
 C\Big(\frac{\hat\kappa}\eps+\frac{\eps\mathsf m+\eps^4\varrho^2}{\mathsf t^2}\Big),\qquad\hat\kappa=\eps\,\#\{\text{defects with position in }\mathsf q_7\}.
\end{equation}
On $\mathsf W$ let $\mathsf FE^{-1}=R(I+\mathsf S)$ be the polar decomposition; by \eqref{eq:p2-Fest} it is defined if $c_1$ and $\eps$ are small, and with $\mathsf d_y$ formed at the point $y$ itself
\begin{equation}\label{eq:p2-Sest}
 |\mathsf S|\le C(\mathsf d_y+\varrho\mathsf t),\qquad|DR|+|D\mathsf S|\le C\big(\mathsf t^{-1}\mathsf d_y+\varrho\big).
\end{equation}
Two developments differ by an element of $\Gamma$; so $R$ is determined up to the multiplication from the left by a rotation by a multiple of $\frac\pi3$, and $\mathsf S$ is determined. Hence $\mathsf Y_L=P(R)$ and $V_{ab}=L_R((\mathsf SEe_a)\wedge E^{-\top}e_b)$ are well-defined smooth fields on $\mathsf W$. Let $\mathsf Y_L=0$ and $V=0$ on $\mathsf N$.

\emph{Step 2: the flux identity for a smooth closed field.} We claim that on the interior of $\mathsf W$
\begin{equation}\label{eq:p2-smoothflux}
 \Big|\partial_a\mathsf Y_L-\sum_b\partial_bV_{ab}\Big|\le C\big(|\mathsf S|\,|DR|+\varrho\big).
\end{equation}
Let $W_a=R^\top\partial_aR$, a skew matrix, and $\mathsf M_a=R^\top(\partial_a\mathsf F)E^{-1}$. Differentiate $\mathsf FE^{-1}=R(I+\mathsf S)$ and use $|DE|\le C\varrho$: $W_a+\partial_a\mathsf S=\mathsf M_a+O(|\mathsf S||DR|+\varrho)$. Taking the skew and the symmetric parts, $W_a=\operatorname{skew}\mathsf M_a$ and $\partial_a\mathsf S=\operatorname{sym}\mathsf M_a$, up to errors of the same order. As the rows of $\mathsf F$ are closed, $\partial_a\mathsf Fe_b=\partial_b\mathsf Fe_a$, that is, $\mathsf M_aEe_b=\mathsf M_bEe_a$. Since $\sum_bEe_b\otimes E^{-\top}e_b=I$,
\[
 \sum_b(\mathsf M_bEe_a)\wedge E^{-\top}e_b=\sum_b(\mathsf M_aEe_b)\wedge E^{-\top}e_b=\mathsf M_a-\mathsf M_a^\top ,
\]
and $\sum_b(\mathsf M_b^\top Ee_a)\wedge E^{-\top}e_b=0$, because the bilinear form of this matrix at the pair $Ee_c$, $Ee_d$ is $\pm Ee_a\cdot(\mathsf M_dEe_c-\mathsf M_cEe_d)=0$. Adding the two and dividing by two, $\sum_b(\partial_b\mathsf S\,Ee_a)\wedge E^{-\top}e_b=\operatorname{skew}\mathsf M_a+O(|\mathsf S||DR|+\varrho)=W_a+O(|\mathsf S||DR|+\varrho)$. Apply $L_R$, and note that $\partial_a\mathsf Y_L=L_R(W_a)$ and that $L_R$ depends smoothly on $R$. This is \eqref{eq:p2-smoothflux}.

\emph{Step 3: the limit in one chart.} On $\mathsf q_5$ we have $\partial_a\mathsf Y_L=\sum_b\partial_bV_{ab}+\mu_a$ with a measure $\mu$. By \eqref{eq:p2-smoothflux} and \eqref{eq:p2-Sest} its density on $\mathsf W$ is at most $C(\mathsf t^{-1}\mathsf d_y^2+\varrho)$, and by \eqref{eq:p2-dint} and Fubini's theorem the integral of $\mathsf t^{-1}\mathsf d_y^2$ over $\mathsf q_5$ is at most $C\mathsf t^{-1}(\eps\mathsf m+\eps^4\varrho^2)\le C(\mathsf m/L+\varrho)$. Its part on the boundary of $\mathsf N$ is at most $C\mathsf t$ times the number in \eqref{eq:p2-Ncount}. Hence
\begin{equation}\label{eq:p2-muL}
 |\mu|(\mathsf q_5)\le C\Big(\frac{\mathsf m}L+L\hat\kappa+\varrho\Big).
\end{equation}
Now let $N\to\infty$ along the subsequence, with $r$ and $L$ fixed. By \eqref{eq:p2-Sest}, $\|V\|_{L^2(\mathsf q_5)}^2\le C(\eps\mathsf m+\eps^4\varrho^2+\varrho^2\mathsf t^2)\to0$. Moreover $\mathsf Y_L-\mathsf Y_{\rm obs}\to0$ in $L^1(\mathsf q_5)$: at a point of $\mathsf W$ in a regular face, $\mathsf Y_{\rm obs}$ is $P$ of the polar rotation of $D\zeta_yE^{-1}$, so $|\mathsf Y_L-\mathsf Y_{\rm obs}|\le C(|\mathsf F-D\zeta_y|+|\mathsf S|+\mathsf d)$, whose square has an integral of order $\eps\mathsf m+\varrho^2\mathsf t^2$; the irregular faces have an area of order $\eps\mathsf m$; and $|\mathsf N|\le C(\mathsf t^2\hat\kappa/\eps+\eps\mathsf m+\eps^4\varrho^2)\to0$. So $\mathsf Y_L$ converges in $L^1(\mathsf q_5)$ to the field $\mathsf Y$ of the limiting orientation $U$ in the frame of $E$, and $D\mathsf Y$ is the weak limit of the measures $\mu$. With \eqref{eq:p2-muL}, and since lengths in $M$ are $r$ times those in the chart,
\[
 \int_{J_U\cap B(x_0,r)}\dG(U^-,U^+)\,\dd\HH^1\le Cr\,|D\mathsf Y|(\mathsf q_4)\le C\Big(\frac{\sigma(\overline B(x_0,Cr))}L+L\,\kappa(\overline B(x_0,Cr))+r^3\Big).
\]

\emph{Step 4: conclusion.} Let $K\subset V$ be compact and cover it by at most $Cr^{-2}$ balls $B(x_j,r)$ such that the balls $B(x_j,Cr)$ have bounded overlap. Summing, and letting $r\to0$ and then $K\uparrow V$, we get
\[
 \int_{J_U\cap V}\dG(U^-,U^+)\,\dd\HH^1\le C\Big(\frac{\sigma(\overline V)}L+L\,\kappa(\overline V)\Big)\qquad\text{for every }L\ge1 .
\]
If $\kappa(\overline V)=0$ let $L\to\infty$. Otherwise take $L=\max\{1,(\sigma(\overline V)/\kappa(\overline V))^{1/2}\}$; if this is one, then $\sigma(\overline V)\le\kappa(\overline V)\le C\sigma(\overline V)$, the second inequality because $\kappa\le C\sigma$, and the right-hand side is again at most $C\sqrt{\sigma(\overline V)\kappa(\overline V)}$.
\end{proof}

\subsection{Curvature forces jumps}
\begin{lemma}[Loop law on circles \stR]\label{lem:p2-loop}
Let $U\in\cA_2(M)$ and let $D_\varrho$ be the geodesic disc of radius $\varrho$ about a point, below the injectivity radius. For almost every $\varrho$
\[
 \sum_{x\in J_U\cap\partial D_\varrho}\dG(U^-(x),U^+(x))\ \ge\ \dist\Big(\int_{D_\varrho}K\,\dd A,\ \tfrac\pi3\Z\Big).
\]
\end{lemma}
\begin{proof}
Polar coordinates about the point are a sweep in the sense of \cref{def:sweep} on every annulus, with loops $\partial D_\varrho$, and the holonomy of $\partial D_\varrho$ is the rotation by the angle $\int_{D_\varrho}K\,\dd A$. The stabiliser of a class consists of the rotations by multiples of $\frac\pi3$. So the lemma is \eqref{eq:looplaw}.
\end{proof}
\begin{proposition}[The local law \stR]\label{prop:p2-locallaw}
Let $D$ be a geodesic disc of radius $r$, with $2r$ below the injectivity radius, such that on the concentric disc of radius $2r$ the curvature has one sign and $0<k_-\le|K|\le k_+$, with $k_+r^2$ smaller than an absolute constant. Then
\[
 c\,k_-r^3\log\frac1{k_-r^2}\ \le\ \inf_{U\in\mathcal U}\int_{J_U\cap D}\omega_2\big(\dG(U^-,U^+)\big)\,\dd\HH^1\ \le\ C\,k_+r^3\log\frac1{k_+r^2}
\]
with absolute constants $c,C>0$.
\end{proposition}
\begin{proof}
\emph{Lower bound.} For $\varrho\in(\frac r2,\frac{3r}4)$ the integral of $|K|$ over $D_\varrho$ lies between $ck_-r^2$ and $\frac\pi6$. By \cref{lem:p2-loop} the jump angles on $\partial D_\varrho$ add up to at least $ck_-r^2$, for almost every $\varrho$. The function $t\mapsto\omega_2(\min\{t,1\})$ is nondecreasing and concave on $[0,\infty)$ and vanishes at zero; so it is subadditive, and the sum of $\omega_2$ over the jumps is at least $\omega_2(ck_-r^2)$. Integrate over $\varrho$; by \eqref{eq:coarea} with $\Lambda_\Phi=1$,
\[
 \int_{J_U\cap D}\omega_2\,\dd\HH^1\ge\frac r4\,\omega_2(ck_-r^2)\ge c'k_-r^3\log\frac1{k_-r^2}.
\]
\emph{Upper bound.} In normal coordinates about the centre take the open square $Q_0$ of side $\frac52r$. It contains $D$ and lies in the disc of radius $2r$, on which the metric lies between $\frac12$ and $2$ times the Euclidean one, since $k_+r^2$ is small, and the curvature matrix satisfies $|F|_\infty\le Ck_+$. \Cref{lem:dyadic} with $d=2$, $f=\omega_2$, extended by $\omega_2(1)$ to $[1,\pi]$, gives $U\in\cA_2(Q_0)$ with
\[
 \int_{J_U\cap Q_0}\omega_2\,\dd\HH^1\le Cr\sum_{k\ge0}2^k\omega_2(Ck_+r^24^{-k})\le C'r\,\omega_2(k_+r^2),
\]
by the computation in the proof of \cref{thm:local}. Let $E_0\subset Q_0$ be the closed concentric square of side $\frac94r$. It contains $\overline D$ in its interior. By \cref{lem:glue} the field that is equal to $U$ on $E_0$ and, on $M\setminus E_0$, to a field of finite cost on $M$ (\cref{prop:finite}) belongs to $\mathcal U$; the new interface lies in $\partial E_0$, which has finite length and does not meet $D$.
\end{proof}
\begin{proposition}[Interfaces at all scales \stR]\label{prop:p2-scales}
Let $U\in\mathcal U$ and let $D_0$ be a geodesic disc of radius $R_0$, below the injectivity radius, on which the curvature has one sign and $|K|\ge k>0$, with $R_0^2\sup_{D_0}|K|$ smaller than an absolute constant. Write $\theta=\dG(U^-,U^+)$ and, for $0<t\le1$,
\[
 \mathsf l(t)=\HH^1\big(J_U\cap D_0\cap\{\theta>t\}\big),\qquad\mathsf j(t)=\int_{J_U\cap D_0\cap\{\theta\le t\}}\theta\,\dd\HH^1 .
\]
Then $\mathsf l(t)<\infty$, $\mathsf j(t)>0$, and
\begin{equation}\label{eq:p2-lm}
 \mathsf l(t)\,\mathsf j(t)\ge c\,k\,|D_0|^2\qquad\text{for all sufficiently small }t .
\end{equation}
Consequently $\mathsf l(t)/\log(1/t)\to\infty$ as $t\to0$, and $\limsup_{t\to0}\sqrt t\,\mathsf l(t)\ge c\sqrt k\,|D_0|$.
\end{proposition}
\begin{proof}
As $\omega_2$ is increasing, $\mathsf l(t)\le\omega_2(t)^{-1}\int_{J_U}\omega_2(\theta)\,\dd\HH^1<\infty$. Let $0<\varrho\le\frac12R_0$. The disc $D_0$ contains at least $c_0|D_0|/\varrho^2$ disjoint discs of radius $\varrho$. In each of them, by \cref{lem:p2-loop}, for almost every $\varsigma\in(\frac\varrho2,\frac{3\varrho}4)$ the jump angles on the concentric circle of radius $\varsigma$ add up to at least $ck\varrho^2$. The radii whose circle meets $J_U\cap\{\theta>t\}$ have measure at most the length of this set in the disc, by the coarea inequality for the distance to the centre; for all discs together they have measure at most $\mathsf l(t)$. For the other radii the whole sum comes from jumps with $\theta\le t$. Integrating over these radii, and using the coarea inequality for the function $\theta$ on $J_U\cap\{\theta\le t\}$,
\begin{equation}\label{eq:p2-lm1}
 c\,k\varrho^2\Big(\frac{c_0|D_0|}{4\varrho}-\mathsf l(t)\Big)\le\mathsf j(t)\qquad(0<\varrho\le\tfrac12R_0).
\end{equation}
If $\mathsf j(t)$ were zero, then $\mathsf l(t)\ge c_0|D_0|/(4\varrho)$ for all small $\varrho$, which is impossible. By dominated convergence $\mathsf e(t):=\int_{J_U\cap\{\theta\le t\}}\omega_2(\theta)\,\dd\HH^1\to0$ as $t\to0$, and $\omega_2(\theta)\ge\theta\log(e/t)$ for $\theta\le t$; so
\begin{equation}\label{eq:p2-lm2}
 \mathsf j(t)\le\frac{\mathsf e(t)}{\log(e/t)}\longrightarrow0 .
\end{equation}
If $\mathsf l(t)$ were bounded along a sequence $t\to0$, a small fixed $\varrho$ would make the left-hand side of \eqref{eq:p2-lm1} positive and independent of $t$, against \eqref{eq:p2-lm2}. So $\mathsf l(t)\to\infty$, and for small $t$ the choice $\varrho=c_0|D_0|/(8\mathsf l(t))$ is admissible in \eqref{eq:p2-lm1}. This is \eqref{eq:p2-lm}. With \eqref{eq:p2-lm2}, $\mathsf l(t)/\log(e/t)\ge ck|D_0|^2/\mathsf e(t)\to\infty$. For the last assertion, $\mathsf j(t)=\int_0^t(\mathsf l(\tau)-\mathsf l(t))\,\dd\tau\le\int_0^t\mathsf l(\tau)\,\dd\tau$ by Fubini's theorem. If $\sqrt\tau\,\mathsf l(\tau)\le\mathsf s$ for all $\tau\le t$, then $\mathsf j(t)\le2\mathsf s\sqrt t$ and $\mathsf l(t)\mathsf j(t)\le2\mathsf s^2$, so $\mathsf s^2\ge\frac12ck|D_0|^2$ by \eqref{eq:p2-lm}.
\end{proof}
\noindent The dyadic field of \cref{prop:p2-locallaw} has $\mathsf l(t)\le C|D_0|\sqrt{k/t}$ on a square where $|K|$ is comparable to $k$: the interfaces with jumps above $t$ separate squares of side at least $c\sqrt{t/k}$. So the rate $t^{-1/2}$ cannot be improved.
\begin{proof}[Proof of \cref{thm:p2-curv}\textup{(2)}, \textup{(3)}]
Assertion (2) is \cref{prop:p2-locallaw} and its proof. For (3), the open set $V\cap\{K\ne0\}$ contains a disc $D_0$ as in \cref{prop:p2-scales}, and $\ell(t)\ge\mathsf l(t)$.
\end{proof}
\begin{proposition}[Defects of both signs \stR]\label{prop:p2-bothsigns}
Let $X_N\subset M$ be sets with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, $\mathsf a\to0$, whose Delaunay triangulations $T_N$ have strain $S\le C_0\mathsf H$. In every open set $V$ that meets $\{K\ne0\}$ the number of the vertices of $T_N$ with fewer than six neighbours and the number of those with more than six are at least $c\,\mathsf H$ for large $N$, with $c>0$ depending on $M$, $V$, $q$, $Q$ and $C_0$, and both are at most $C\mathsf H$.
\end{proposition}
\begin{proof}
The upper bound is \cref{lem:p2-regular}(c). For the lower bound let $D$ be a disc as in \cref{prop:p2-locallaw}, with $\overline D\subset V$. If there were no constant $c$ such that the number of the defects in $V$ is at least $c\mathsf H$ for all sets of the class with large $N$, there would be sets of the class, along a sequence $N\to\infty$, with $\mathsf H^{-1}\#\{\text{defects in }V\}\to0$, along which the conclusions of \cref{thm:p2-orientation} hold and $\kappa_{X_N}\rightharpoonup\kappa$, so that $\kappa(\overline D)=0$. By \cref{prop:p2-straindefect}, $\int_{J_U\cap D}\dG\,\dd\HH^1=0$; but by \cref{lem:p2-loop} and the coarea inequality this integral is at least $ck_-r^3>0$. So the number of the defects in $V$ is at least $2c_2\mathsf H$ for large $N$, with $c_2>0$ depending only on the data stated; the same holds, with another $c_2$, for an open set $D'$ in place of $V$ whose closure is a compact subset of $V$ and which contains $\overline D$. Let $\psi$ be a Lipschitz function on $M$ with $0\le\psi\le1$, $\psi=1$ on $D'$ and support in $V$. By \cref{lem:p2-charge}, $|\sum_i(6-k_i)\psi(x_i)|\le C(1+\sqrt{S+1})\le C\sqrt{\mathsf H}$. Hence the sums of $(6-k_i)_+\psi(x_i)$ and of $(6-k_i)_-\psi(x_i)$ differ by at most $C\sqrt{\mathsf H}$, and their sum is at least the number of the defects in $D'$. So each of them is at least $\frac12c_2\mathsf H$ for large $N$. As the valences are bounded, the number of the sites with $k_i<6$ in $V$ and that of the sites with $k_i>6$ are at least $c\mathsf H$.
\end{proof}
\begin{proof}[Proof of \cref{cor:p2-defects}, given \cref{thm:p2-main}]
Minimisers have uniform spacing bounds by \cref{lem:p2-spacing}, and by \cref{thm:p2-main} their excess is at most $C\mathsf H$; so $S\le C\mathsf H$ by \cref{cor:p2-strain}. Apply \cref{prop:p2-bothsigns}, and note that $\mathsf H$ is comparable to $\sqrt N$. In the triangulation the number of the neighbours of a vertex equals the number of its faces.
\end{proof}

\section{The local energy: positivity and flattening}\label{sec:p2-local}
The excess energy is the sum of the local energies \eqref{eq:p2-w}. To compare a piece of the surface with the strip problem this sum must be cut into pieces, and two things stand in the way: the numbers $w_i$ have no sign, and the surface is not flat. This section shows that the sum of the $w_i$ against a smooth mask is almost nonnegative, and that in a box of a suitable size the surface can be replaced by the plane. It corresponds to \cite[Sect.~6.1, 6.2, Part~M]{OKP}; the proof of the positivity is carried out directly on the surface, which makes the refined comparison of the source with the tangent plane unnecessary.

Throughout, $\Phi$ satisfies \eqref{eq:p2-profile} and \eqref{eq:p2-p}, $X\subset M_{\mathsf H}$ is a finite set with separation at least $q$ and covering radius at most $Q$ in contact units, or $X$ is a set in the plane with these two properties, and
\[
 \varsigma_X=\mathsf a\sum_iw_i\,\delta_{x_i}
\]
is the \emph{signed energy measure} of $X$. Derivatives of functions on $M_{\mathsf H}$ are measured in the metric of $M_{\mathsf H}$. Constants depend on $\Phi$, $M$, $q$ and $Q$.

\subsection{The Voronoi cells as a quadrature}
\begin{lemma}[Quadrature \stR]\label{lem:p2-quad}
Let $\eta\in C^2(M_{\mathsf H})$, and let $n_\eta$ be the number of the sites within $3Q$ of its support. Then
\[
 \Big|\sum_i\eta(x_i)\,|V_i|-\int\eta\,\dd A_{\mathsf H}\Big|\le C\big(\|D^2\eta\|_\infty+\mathsf H^{-2}\|D\eta\|_\infty\big)\,n_\eta .
\]
In the plane the term with $\mathsf H$ is absent.
\end{lemma}
\begin{proof}
In normal coordinates at $x_i$, with $x_i=0$, Taylor's formula and $\dd A_{\mathsf H}=(1+O(\mathsf H^{-2}))\,\dd y$ give
\[
 \int_{V_i}(\eta-\eta(x_i))\,\dd A_{\mathsf H}=D\eta(x_i)\cdot\int_{V_i}y\,\dd y+O\big(\|D^2\eta\|_\infty+\mathsf H^{-2}\|D\eta\|_\infty\big),
\]
and this vanishes unless $x_i$ is counted in $n_\eta$. By the divergence theorem $\int_{V_i}y\,\dd y=\int_{\partial V_i}\frac12|y|^2\,\mathsf n\,\dd s$ with the exterior normal $\mathsf n$. By \cref{prop:p2-mesh}(a), $\partial V_i$ consists of the arcs $a=V_i\cap V_j$; and by the description of the bisectors in the proof of that proposition, on such an arc $\mathsf n$ is within $O(\mathsf H^{-2})$ of the unit vector $e_{ij}$ at $x_i$ in the direction of $x_j$. Since $|y|=\ell(y,x_i)=\ell(y,x_j)$ on $a$, the number $\mathsf E_a=\int_a\frac12\ell(y,x_i)^2\,\dd s$, with the arc length of $M_{\mathsf H}$, is the same for $i$ and for $j$, and
\[
 \sum_iD\eta(x_i)\cdot\int_{V_i}y\,\dd y=\sum_{a=V_i\cap V_j}\mathsf E_a\big(D\eta(x_i)\cdot e_{ij}+D\eta(x_j)\cdot e_{ji}\big)+O\big(\mathsf H^{-2}\|D\eta\|_\infty\,n_\eta\big).
\]
The bracket is the difference of the derivatives of $\eta$ along the shortest geodesic from $x_i$ to $x_j$ at its two ends, up to the sign; so it is at most $2Q\|D^2\eta\|_\infty$. The numbers $\mathsf E_a$ are bounded, and there are boundedly many arcs for each site.
\end{proof}
\noindent The first moments of the cells are of order one and do not cancel in general; what cancels is their sum, because the flux through a side of a cell is counted twice with opposite signs.

\subsection{Masks see almost nonnegative energy}
\begin{proposition}[Weighted positivity \stR, given \textup{(GM)}]\label{prop:p2-positivity}
Let $p>4$. Let $\eta$ be a function of class $C^2$ with $0\le\eta\le1$, and let $n_\eta$ be the number of the sites within $3Q$ of its support. On $M_{\mathsf H}$, for the intrinsic and for the chord distance,
\begin{equation}\label{eq:p2-positivity}
 \sum_i\eta(x_i)\,w_i\ \ge\ -C\big(\|D^2\eta\|_\infty+\mathsf H^{-4/3}\big)(1+n_\eta),
\end{equation}
and in the plane, for $\eta$ with compact support, the same holds without the term $\mathsf H^{-4/3}$. In particular:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item in the plane, if $\eta$ is supported in a disc of radius $R\ge1$, the sum is at least $-CR^2\|D^2\eta\|_\infty$;
\item on $M$, if $\eta$ is supported in a ball of radius $r$, $\mathsf a\le r\le\mathsf a^{1/3}$, and its second derivatives for the metric $g$ are at most $C_0r^{-2}$, then $\int\eta\,\dd\varsigma_X\ge-C\mathsf a$, with $C$ depending also on $C_0$;
\item for a fixed $\eta\in C^2(M)$, $\eta\ge0$, $\int\eta\,\dd\varsigma_X\ge-C_\eta\,\mathsf a^{1/3}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\varsigma=\sqrt\eta$. For a nonnegative function $\eta$ of class $C^2$ on a complete manifold, Taylor's formula along the geodesic in the direction of $-D\eta(x)$ gives $|D\eta|^2\le2\eta\|D^2\eta\|_\infty$; so $\varsigma$ is Lipschitz with constant at most $\|D^2\eta\|_\infty^{1/2}$. For two points
\begin{equation}\label{eq:p2-sqrt}
 \varsigma(x)\varsigma(y)=\tfrac12\big(\eta(x)+\eta(y)\big)-\tfrac12\big(\varsigma(x)-\varsigma(y)\big)^2 .
\end{equation}

\emph{Step 1: one Gaussian in the plane.} Let $P_i$ be finitely many points of the plane and $h\ge0$ a function of class $C^2$ with compact support, $\|D^2h\|_\infty\le\mathsf K$, $\mathsf F=\sqrt h$, and let $\mathsf n$ be the number of the points with $h(P_i)>0$. Let $v>0$, let $f=f_v$ be the function of \textup{(GM)} and $g_v=e^{-v|\cdot|^2}$. We claim that
\begin{equation}\label{eq:p2-planarpos}
\begin{aligned}
 \sum_{i\ne j}\mathsf F(P_i)\mathsf F(P_j)\,g_v(P_i-P_j)\ \ge\ (\Theta(v)-1)\sum_ih(P_i)&+B_v\Big(\sum_ih(P_i)-\frac1{b_\triangle}\int h\Big)\\
 &-C\mathsf K\,\mathsf M_2(v)\big(\mathsf n+|\supp h|\big),
\end{aligned}
\end{equation}
with the moment bound $\mathsf M_2$ of \cref{lem:p2-moments}. Since $f\le g_v$ and $\mathsf F\ge0$, we may replace $g_v$ by $f$ on the left. As $\widehat f\ge0$,
\[
 0\le\int\widehat f\,\Big|\Big(\sum_i\mathsf F(P_i)\delta_{P_i}-\frac{\mathsf F(u)}{b_\triangle}\dd u\Big)^{\!\wedge}\Big|^2,
\]
hence
\[
 \sum_{i,j}\mathsf F(P_i)\mathsf F(P_j)f(P_i-P_j)\ge\frac2{b_\triangle}\sum_i\mathsf F(P_i)(f*\mathsf F)(P_i)-\frac1{b_\triangle^2}\iint\mathsf F(u)\mathsf F(u')f(u-u')\,\dd u\,\dd u' .
\]
By \eqref{eq:p2-sqrt} for $h$, $\mathsf F(P_i)(f*\mathsf F)(P_i)=\int f(P_i-u)\big[\frac12(h(P_i)+h(u))-\frac12(\mathsf F(P_i)-\mathsf F(u))^2\big]\dd u$. As $f$ is radial, the first-order term of $h(u)-h(P_i)$ does not contribute, and the rest is at most $C\mathsf K|u-P_i|^2$; also $(\mathsf F(P_i)-\mathsf F(u))^2\le\mathsf K|u-P_i|^2$. So this number is $\widehat f(0)h(P_i)+O(\mathsf K\mathsf M_2)$ by \eqref{eq:p2-L5}. In the same way the double integral is at most $\widehat f(0)\int h+C\mathsf K\mathsf M_2|\supp h|$. Subtracting the diagonal $f(0)\sum_ih(P_i)$ and using $B_v=\widehat f(0)/b_\triangle$ and \eqref{eq:p2-GM-identity}, we get \eqref{eq:p2-planarpos}.

\emph{Step 2: the plane.} Apply Step~1 to the points of $X$ in the support of $\eta$, with $h=\eta$ and $\mathsf F=\varsigma$. By \eqref{eq:p2-sqrt}, and since the kernel is symmetric and positive,
\begin{equation}\label{eq:p2-symm}
 \sum_{i\ne j}\eta(x_i)g_v(x_i-x_j)=\sum_{i\ne j}\tfrac12\big(\eta(x_i)+\eta(x_j)\big)g_v(x_i-x_j)\ge\sum_{i\ne j}\varsigma(x_i)\varsigma(x_j)g_v(x_i-x_j),
\end{equation}
the first sums being over all sites of $X$. Integrate against $\mu_\Phi$. The integral of $\mathsf M_2$ converges, because $\mathsf M_2(v)=v^{-2}$ for $v\le1$, $p>4$, and $\mathsf M_2(v)=ve^{-v}$ for $v>1$; the integrals of $\Theta(v)-1$ and of $B_v$ are $Z^\triangle_\Phi$ and $b_\triangle P^\triangle_\Phi$. So
\[
 \sum_i\eta(x_i)\sum_{j\ne i}\Phi(|x_i-x_j|)\ \ge\ Z^\triangle_\Phi\sum_i\eta(x_i)+P^\triangle_\Phi\Big(b_\triangle\sum_i\eta(x_i)-\int\eta\Big)-C\|D^2\eta\|_\infty\,(1+n_\eta),
\]
where the area of the support is at most $C n_\eta$ by the covering property. Adding the pressure terms, $\sum_i\eta(x_i)w_i\ge P^\triangle_\Phi\big(\sum_i\eta(x_i)|V_i|-\int\eta\big)-C\|D^2\eta\|_\infty(1+n_\eta)$, and \cref{lem:p2-quad} proves the assertion in the plane.

\emph{Step 3: the surface.} Use the charts $P_z=\mathsf H\psi_z$, the numbers $\delta=\delta_v$ and $\mathsf L=\mathsf H\delta$, the weights $\mathsf w_z=\phi_{\mathsf L}\circ P_z$ and the averages $\langle\cdot\rangle$ of the proof of \cref{prop:p2-L7}. If $v\le1$ and $\mathsf H^2v\le\mathsf y_0$, we use only that the left-hand side of \eqref{eq:p2-symm} is nonnegative. For the other $v$, \eqref{eq:p2-L10}, multiplied by $\varsigma(x_i)\varsigma(x_j)$ and summed over the pairs $i\ne j$, gives
\[
 \sum_{i\ne j}\varsigma(x_i)\varsigma(x_j)e^{-vr_{ij}^2}\ge\Big\langle\sum_{i\ne j}(\mathsf w_z\varsigma)(x_i)\,(\mathsf w_z\varsigma)(x_j)\,g_v(P_zx_i-P_zx_j)\Big\rangle-C\delta^4\sum_{i\ne j}\varsigma(x_i)\varsigma(x_j)e^{-v\ell_{ij}^2/4}.
\]
As the sites are separated, the last sum is at most $C\mathsf M_0(v)\,n_\eta$ for $v\le1$ and at most $Ce^{-cv}n_\eta$ for $v\ge1$, $c=c(q)>0$. For each $z$ apply Step~1 with the function $h_z=(\mathsf w_z^2\eta)\circ P_z^{-1}$. In the metric of $M_{\mathsf H}$ the covariant Hessian of $P_z$ is $O(\delta/\mathsf H)$ on the support of $\mathsf w_z$, and $\mathsf w_z^2\circ P_z^{-1}=\phi^2(\cdot/\mathsf L)$; with $|D\eta|^2\le2\|D^2\eta\|_\infty$ and $\delta/\mathsf H\le\mathsf L^{-1}$ we get
\[
 \|D^2h_z\|_\infty\le C\big(\mathsf L^{-2}+\|D^2\eta\|_\infty\big).
\]
Now average over $z$. Since $P_z$ preserves area and by \eqref{eq:p2-L9}, the averages of $\sum_ih_z(P_zx_i)$ and of $\int h_z$ are $\sum_i\eta(x_i)(1+O(\delta^4))$ and $\int\eta\,(1+O(\delta^4))\,\dd A_{\mathsf H}$, and those of the number of the sites with $h_z(P_zx_i)>0$ and of the area of the support of $h_z$ are at most $Cn_\eta$. With $|\Theta(v)-1|+B_v\le C\mathsf M_0(v)$ this yields
\[
\begin{aligned}
 \sum_{i\ne j}\eta(x_i)e^{-vr_{ij}^2}\ \ge\ (\Theta(v)-1)\sum_i\eta(x_i)&+B_v\Big(\sum_i\eta(x_i)-\frac1{b_\triangle}\int\eta\,\dd A_{\mathsf H}\Big)\\
 &-C\big[\delta_v^4(\mathsf M_0(v)+e^{-cv})+(\mathsf L_v^{-2}+\|D^2\eta\|_\infty)\mathsf M_2(v)\big]\,n_\eta .
\end{aligned}
\]
For $v\ge1$, $\delta_v^4=\mathsf L_v^{-2}=\mathsf H^{-4/3}$. For $v\le1$, $\delta_v^4\mathsf M_0=\mathsf L_v^{-2}\mathsf M_2=v^{-1}(\mathsf H^2v)^{-2/3}$, whose integral is at most $C\mathsf H^{-4/3}\int_{(0,1]}v^{-5/3}\dd\mu_\Phi\le C\mathsf H^{-4/3}$, as $p>\frac{10}3$; and in the range $v\le\mathsf y_0\mathsf H^{-2}$ the terms $(\Theta(v)-1)\sum_i\eta(x_i)$ and $B_v(\cdot)$ are at most $Cv^{-1}n_\eta$, with an integral of at most $C\mathsf H^{2-p}n_\eta\le C\mathsf H^{-4/3}n_\eta$. Integrating against $\mu_\Phi$ and adding the pressure terms as in Step~2, and with \cref{lem:p2-quad}, in which $\mathsf H^{-2}\|D\eta\|_\infty\le\|D^2\eta\|_\infty+\mathsf H^{-4}$, we obtain \eqref{eq:p2-positivity}.

\emph{Step 4: the special cases.} In (a) $1+n_\eta\le CR^2$. In (b), in the metric of $M_{\mathsf H}$, $\|D^2\eta\|_\infty\le C_0\mathsf a^2r^{-2}$, $n_\eta\le C(r/\mathsf a)^2$ and $\mathsf H^{-4/3}n_\eta\le Cr^2\mathsf a^{-2/3}\le C$; multiply by $\mathsf a$. In (c) we may assume $\eta\le1$, after division by a constant; $n_\eta\le C\mathsf a^{-2}$, $\|D^2\eta\|_\infty\le C_\eta\mathsf a^2$, and the sum is at least $-C_\eta(1+\mathsf a^{4/3-2})$.
\end{proof}
\noindent No bound for the strain is assumed. The condition $p>4$ enters only through the second moment of the minorants near $v=0$.
\begin{corollary}[The energy measure \stR, given \textup{(GM)}]\label{cor:p2-energymeasure}
Let $p>4$, and let $X_N\subset M$ be sets with separation at least $q\mathsf a$, covering radius at most $Q\mathsf a$ and $\varsigma_{X_N}(M)\le C_0$, $\mathsf a\to0$. Then along a subsequence there is a measure $\lambda\ge0$ on $M$ with $\int\eta\,\dd\varsigma_{X_N}\to\int\eta\,\dd\lambda$ for every $\eta\in C^2(M)$, and $\lambda(M)=\lim\varsigma_{X_N}(M)$. The same holds on flat tori. In the plane let $\eta_0\in C^2_c(\R^2)$, $0\le\eta_0\le1$, let $X_n$ have separation at least $q\eps_n$ and covering radius at most $Q\eps_n$, $\eps_n\to0$, and let $\eps_n\sum_i\eta_0(x_i)w_i$ be bounded above; then along a subsequence the measures $\eps_n\sum_i\eta_0(x_i)w_i\,\delta_{x_i}$ converge in the same sense to a measure $\lambda\ge0$ whose total mass is the limit of these numbers.
\end{corollary}
\begin{proof}
Let $\zeta\in C^2(M)$ with $\|\zeta\|_{C^2(M)}\le1$. The functions $\frac12(1\pm\zeta)$ have values in $[0,1]$ and second derivatives of norm at most one. In $M_{\mathsf H}$ these derivatives are at most $\mathsf a^2$, and there are at most $C\mathsf a^{-2}$ sites; so \eqref{eq:p2-positivity}, multiplied by $\mathsf a$, gives $\int(1\pm\zeta)\,\dd\varsigma_{X_N}\ge-C\mathsf a^{1/3}$ with a constant that does not depend on $\zeta$. Hence
\[
 \Big|\int\zeta\,\dd\varsigma_{X_N}\Big|\le\varsigma_{X_N}(M)+C\mathsf a^{1/3}\le C_0+C\qquad\text{for all }\zeta\text{ with }\|\zeta\|_{C^2(M)}\le1 .
\]
So the functionals $\eta\mapsto\int\eta\,\dd\varsigma_{X_N}$ are bounded in the dual of the separable space $C^2(M)$, and along a subsequence they converge at every $\eta\in C^2(M)$. By \cref{prop:p2-positivity}(c) the limit is nonnegative on nonnegative functions. So it is given by a measure $\lambda\ge0$, whose mass is the value at $\eta=1$. In the plane one uses the functions $\frac12\eta_0(1\pm\zeta)$ with $\zeta\in C^2(\R^2)$, $\|\zeta\|_{C^2}\le1$, and \eqref{eq:p2-positivity} in the units of $\eps_n$, in which the second derivatives are at most $C_{\eta_0}\eps_n^2$ and the number of the sites near the support of $\eta_0$ is at most $C_{\eta_0}\eps_n^{-2}$; the rest of the argument is the same.
\end{proof}

\subsection{Flattening a box}
We use the chart of a point $c\in M$ at the radius $r$ of \cref{sec:p2-orientation}, with the coordinates $y$ on $\mathsf q_{12}$, $\eps=\mathsf a/r$ and $\varrho=r^2$; $y_k$ is the position of the site $x_k$. For the intrinsic and for the chord distance
\begin{equation}\label{eq:p2-chartdist}
 \big|\mathsf H\dist(x_k,x_l)-\eps^{-1}|y_k-y_l|\big|\le C\varrho\,\eps^{-1}|y_k-y_l| .
\end{equation}
The \emph{flattening} of $X$ at $c$ is the set $X^\flat\subset\R^2$ that consists of the points $y_k\in\mathsf q_{11}$ and of a maximal set of points of $\R^2\setminus\mathsf q_{11}$ at distance at least $\frac12q\eps$ from one another and from the points $y_k\in\mathsf q_{11}$. For small $r$ and $\eps$ it has separation at least $\frac12q\eps$ and covering radius at most $(2Q+1)\eps$. Its local energies $w_k(X^\flat)$, its strain $S^\flat$ and its microscopic orientation, with the tensor $\mathsf Y^\flat_{\rm obs}$, are formed with lengths in units of $\eps$; the sites of $X^\flat$ in $\mathsf q_{11}$ carry the indices of the sites of $X$.
\begin{lemma}[Flattening \stR]\label{prop:p2-flattening}
Let $p>3$. For small $r$ and $\eps$, uniformly in $c$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|w_k(X)-w_k(X^\flat)|\le C(\varrho+\eps^{p-2})$ for $y_k\in\mathsf q_{10}$; consequently, for every bounded function $f$ with support in $\mathsf q_5$,
\[
 \Big|\eps\sum_kf(y_k)\,w_k(X^\flat)-\frac1r\int f\circ y\ \dd\varsigma_X\Big|\le C\sup|f|\,\Big(\frac{r^3}{\mathsf a}+\eps^{p-3}\Big).
\]
\item $S^\flat(\mathsf q_8)\le C\big(S(\mathsf q_{12})+\varrho^2\eps^{-2}\big)$.
\item $\displaystyle\int_{\mathsf q_8}|\mathsf Y_{\rm obs}-\mathsf Y^\flat_{\rm obs}|^2\,\dd y\le C\big(\varrho^2+\eps^2S(\mathsf q_{12})\big)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By \eqref{eq:p2-chartdist} the pair terms of the two rows for a site with $y_l\in\mathsf q_{11}$ differ by at most $C\varrho\,t|\Phi'(t)|$ at a distance comparable to $t=\eps^{-1}|y_k-y_l|$, and these differences add up to at most $C\varrho$, since $|\Phi'(t)|\le Ct^{-p-1}$. All other sites of $X$ and points of $X^\flat$ are at distance at least $c/\eps$ in contact units and contribute at most $C\eps^{p-2}$ to each row. The two Voronoi cells are determined by the sites within a bounded distance; in the coordinates $y/\eps$ the metric differs from the Euclidean one by $O(\varrho)$ in $C^3$, so by \eqref{eq:p2-almostflat} the bisectors are displaced by at most $C\varrho$, and the areas of the cells differ by at most $C\varrho$. The second assertion follows, because there are at most $C\eps^{-2}$ sites in $\mathsf q_5$, and $\eps\cdot\eps^{-2}\varrho=r^3/\mathsf a$.

(b), (c) Let $\eps_*>0$ be a small constant, and call a site $x_i$ with $y_i\in\mathsf q_{9}$ \emph{fit} if $|\ell_e-1|\le\eps_*$ for all edges $e$ of $T$ with midpoint within $16Q$ of $x_i$ in $M_{\mathsf H}$. The number of the sites that are not fit is at most $C\eps_*^{-2}S(\mathsf q_{12})$. Let $x_i$ be fit. By \cref{lem:p2-develop}(b) there is a development $\delta$ on $B(x_i,12Q)$ with inverse branch $\iota$, and by \cref{lem:p2-regular}(b) and \cref{prop:p2-mesh}(d) the differentials of $\iota$ on adjacent triangles differ by at most $C(\eps_*+\mathsf H^{-2})$ in normal coordinates; so in these coordinates the sites within $10Q$ of $x_i$ are within $C(\eps_*+\mathsf H^{-2})$ of the points of a lattice $R^{-1}\Lambda$ through $x_i$, and in the coordinates $y/\eps$ within $C(\eps_*+\varrho)$. In the lattice $\Lambda$ every vertex of the Voronoi cell of a point has exactly three nearest lattice points, and the distance of all others is larger by a fixed amount; so for sets that are near to a lattice in a ball of radius $10Q$ about $x_i$ the faces at $x_i$ of every Delaunay triangulation, for the metric of $M_{\mathsf H}$ and for the Euclidean metric in the chart, are given by the six neighbours in cyclic order. Hence, if $\eps_*$ is small, the faces at $x_i$ of $T$ and of a Delaunay triangulation of $X^\flat$ have the same vertices. By \eqref{eq:p2-chartdist} the lengths of their edges satisfy $|\ell_e^\flat-\ell_e|\le C\varrho$, so $(\ell_e^\flat-1)^2\le2(\ell_e-1)^2+C\varrho^2$, and the polar rotations of the charts of the two faces with the same vertices, in the frames $E$ and $I$, differ by at most $C\varrho$. The edges of $X^\flat$ at a site that is not fit are bounded in length and in number. As there are at most $C\eps^{-2}$ sites, (b) follows. For (c) let $y\in\mathsf q_8$ lie in the face $\mathsf T$ of $T$ and in the face $\mathsf T'$ of the triangulation of $X^\flat$, and suppose that the vertices of both are fit. Then $\mathsf T'$ has the vertices of a face $\mathsf T''$ of $T$, and $\mathsf T''$ lies within $C\varrho$ of $\mathsf T'$ in contact units. So $\mathsf T$ and $\mathsf T''$ are two faces of $T$ at a distance of at most $C\varrho$; as the faces are uniformly shape regular, they are equal or have a common vertex. The rotations of adjacent faces, for charts that agree on the common edge, differ by at most $C\sum|\ell_e-1|+C\varrho$ with the sum over their edges; going around the common vertex we see that the two tensors at $y$ differ by at most $C(\varrho+\sum_e|\ell_e-1|)$, the sum over the edges of $T$ within $16Q$ of $y$ in contact units. The square of this bound has an integral of at most $C(\varrho^2+\eps^2S(\mathsf q_{12}))$ over $\mathsf q_8$, and the points for which one of the vertices is not fit form a set of area at most $C\eps^2S(\mathsf q_{12})$.
\end{proof}

\section{The strip problem}\label{sec:p2-strip}
This section proves the properties of the interface energy of \cref{def:p2-G}: it is attained by one pair of spacing bounds, it is nonnegative, it lies between two multiples of $\omega_2(\dG)$, and it is continuous. It corresponds to \cite[Sect.~6.4, 8.1, F.6, R.1--R.5, App.~B.6]{OKP}. The lower bound holds for every exponent $p>3$; the proofs of the upper bound and of the continuity given here need $p>4$, and \cref{sec:p2-long} extends them.

Lengths are in contact units and arrangements lie in the plane, unless the surface $M_{\mathsf H}$ is mentioned. For a set $X$ and a Borel set $\mathsf P$ let $w(X;\mathsf P)=\sum_{x_i\in X\cap\mathsf P}w_i(X)$. A \emph{competitor} for $(A_-,A_+;L,W)$ with the spacing bounds $(q,Q)$ is a set as in the definition of the strip problem: it has separation at least $q$ and covering radius at most $Q$, and it coincides with $A_\pm\Lambda+\tau_\pm$ on $\{\pm y\ge W/2\}$, with free translations $\tau_\pm$; its \emph{cost} is $C(X;L,W)=L^{-1}w(X;[0,L)\times[-W,W))$. For $k\ge1$ let
\[
 G^k_{q,Q}(A_-,A_+)=\inf\big\{C(X;L,W):\ L,W\ge k,\ W/L\le1/k\big\},
\]
so that $G_{q,Q}=\lim_kG^k_{q,Q}$, an increasing limit. Constants $C$ depend on $\Phi$ and on the spacing bounds that occur.

\subsection{Patching}
\begin{lemma}[Patching \stR]\label{lem:p2-patch}
Let $\mathcal W$ be a locally finite union of segments of lengths $\mathsf l_1,\mathsf l_2,\dots\ge0$ in the plane, or of arcs of curves of class $C^2$ with curvature at most one on $M_{\mathsf H}$; points are admitted. Let $0<q\le1\le Q_1<Q$, and let $X''$ be a set of points such that for every point $u$ with $\dist(u,\mathcal W)\ge Q$ the closed disc $\overline B(u,Q_1)$ contains a point of $X''$ and the points of $X''$ in it have mutual distances at least $q$. Let $X'$ be the set of the points of $X''$ at distance at least $Q$ from $\mathcal W$, $\mathsf F$ a maximal set of points at distance at least $2Q$ from one another and from $X'$, and $X^\sharp=X'\cup\mathsf F$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X^\sharp$ has separation at least $q$ and covering radius at most $2Q$, and it coincides with $X''$ at the points whose distance from $\mathcal W$ is at least $2Q$.
\item Let $x\in X^\sharp$ and $0\le\rho\le\dist(x,\mathcal W)-2Q$, and suppose that $X''$ coincides on the open disc $B(x,\rho)$ with a set $\mathsf M$ with separation at least $q$ and covering radius at most $2Q$ that contains $x$. Then $|w_x(X^\sharp)-w_x(\mathsf M)|\le C(1+\rho)^{2-p}$.
\item If $p>4$, the number of the sites $x\in X^\sharp$ within $2Q$ of $\mathcal W$ and the sum of $(1+\dist(x,\mathcal W))^{2-p}$ over all sites are at most $C\sum_k(1+\mathsf l_k)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If two points of $X'$ had a distance less than $q\le Q_1$, the closed disc of radius $Q_1$ about one of them would contain both, against the hypothesis. The points of $\mathsf F$ keep the distance $2Q$ from all others, and by the maximality every point of the space is within $2Q$ of $X^\sharp$. Let $\dist(u,\mathcal W)\ge2Q$. There is a point $u'\in X''$ within $Q_1$ of $u$, and $\dist(u',\mathcal W)\ge2Q-Q_1\ge Q$; so $u'\in X'$ and $u\notin\mathsf F$. (b) is \cref{lem:p2-cut}(b), whose proof holds on $M_{\mathsf H}$ as well. (c) There are at most $C(\mathsf l_kR+R^2)$ sites within $R\ge1$ of the $k$-th arc, and $\sum_R(\mathsf l_kR+R^2)R^{2-p}\le C(1+\mathsf l_k)$ over the dyadic $R$, if $p>4$.
\end{proof}
A set given by a \emph{label map} is a set $\{x\in B:\mathsf G(x)\in\Lambda\}$, where $\mathsf G$ is a map of class $C^2$ of a disc $B$, in the plane or in normal coordinates of $M_{\mathsf H}$ at its centre, into the plane with $|D\mathsf G-O|\le\frac1{16}$ for some $O\in\SO(2)$. Then $\mathsf G$ changes distances by factors in $[\frac{15}{16},\frac{17}{16}]$; so the set has separation at least $\frac9{10}$, and every disc of radius $\frac7{10}$ in $B$ contains one of its points, because the covering radius of $\Lambda$ is $1/\sqrt3$ and $\frac{16}{15}\cdot\frac1{\sqrt3}<\frac7{10}$. If a set $X$ with fixed spacing bounds coincides on $B(x,D)$ with such a set, $x\in X$ and $D\ge1$, then by \cref{lem:p2-novariation}, applied to the local inverse of $\mathsf G$,
\begin{equation}\label{eq:p2-labelrow}
 |w_x(X)|\le C\Big(\dist(D\mathsf G(x),\SO(2))^2+\sup_{B(x,D)}|D^2\mathsf G|+D^{2-p}\Big),
\end{equation}
with the additional term $C\mathsf H^{-2}$ on $M_{\mathsf H}$. Throughout let $\chi$ be a smooth function on $\R$ with $\chi=0$ on $(-\infty,\frac14]$ and $\chi=1$ on $[\frac34,\infty)$.

\subsection{One class of spacing bounds}
\begin{lemma}[Spacing bounds \stR]\label{lem:p2-spacingclass}
Let $p>3$. There are $0<q_*\le\frac12$ and $Q_*\ge4$, depending only on $\Phi$, such that $G_{q,Q}=G_{q_*,Q_*}$ for all $q\le q_*$ and $Q\ge Q_*$. So $G_\Phi=G_{q_*,Q_*}$.
\end{lemma}
\begin{proof}
Let $\mathsf z=Z^\triangle_\Phi+b_\triangle P^\triangle_\Phi$, and choose $q_*\le\frac12$ with $\Phi(q_*)\ge\mathsf z+1$, which is possible as $\Phi(0)=\infty$; then $Q_*\ge4$ so large that $2\sum_{x\in Y}\Phi(|x|)\le\frac12\mathsf z$ for every set $Y$ with separation at least $q_*$ that has no point within $Q_*$ of the origin, which is possible because $p>2$. The class of the competitors grows if $q$ decreases and $Q$ increases; so it suffices to show $G_{q_*,Q_*}\le G_{q,Q}$ for $q\le q_*$ and $Q\ge Q_*$.

Let $X$ be a competitor for $(A_-,A_+;L,W)$ with the bounds $(q,Q)$, $L,W\ge k$, $W/L\le1/k$. The points of $X$ with $|y|\ge\frac W2+1$ have distance at least one from all other points of $X$, because the open unit disc about such a point lies in a half-plane where $X$ is a lattice. Let $X'\subset X$ be a maximal subset with mutual distances at least $q_*$ that contains these points, $\mathsf F$ a maximal set of points at distance at least $Q_*$ from one another and from $X'$, and $Y=X'\cup\mathsf F$. The points of $\mathsf D=X\setminus X'$ and of $\mathsf F$ satisfy $|y|<\frac W2+2$; so $Y$ is a competitor for $(A_-,A_+;L,W')$, $W'=W+4$, with the bounds $(q_*,Q_*)$. Let $\mathsf P=[0,L)\times[-W',W')$, let $\rho_X(x)$ be the sum of $\Phi(|x-x'|)$ over the points $x'\ne x$ of $X$, and similarly for other sets. Splitting off the pairs with a point of $\mathsf D$,
\[
 \sum_{x\in X\cap\mathsf P}\rho_X(x)\ \ge\ \sum_{x\in X'\cap\mathsf P}\rho_{X'}(x)+\sum_{z\in\mathsf D\cap\mathsf P}\Big(\rho_X(z)+\sum_{x\in X'}\Phi(|x-z|)\Big)-\mathsf r_1 ,
\]
where $\mathsf r_1$ is the sum of $\Phi(|x-z|)$ over the pairs $z\in\mathsf D$, $x\in X'$ of which exactly one belongs to $\mathsf P$. Every $z\in\mathsf D$ has a point of $X'$ within $q_*$, so the bracket is at least $2\Phi(q_*)$. Similarly
\[
 \sum_{x\in Y\cap\mathsf P}\rho_Y(x)\ \le\ \sum_{x\in X'\cap\mathsf P}\rho_{X'}(x)+\tfrac12\mathsf z\,\#(\mathsf F\cap\mathsf P)+\mathsf r_2 ,
\]
with the corresponding sum $\mathsf r_2$ for $\mathsf F$ and $X'$, because the interactions of a point of $\mathsf F$ with $X'$, counted twice, and with $\mathsf F$ are at most $\frac12\mathsf z$. The sums $\mathsf r_1,\mathsf r_2$: the sites being $q$-separated, a point at the distance $t$ from the complement, respectively from $\mathsf P$, contributes at most $C(1+t)^{2-p}$; the points of $\mathsf D\cup\mathsf F$ lie in a band of height at most $CW$, at most $CWR$ of them within the distance $R$ of the vertical sides of $\mathsf P$, and their distance from the horizontal sides is at least $\frac W2$. So $\mathsf r_1+\mathsf r_2\le CW\sum_RR^{3-p}+CLW\cdot W^{2-p}\le C(W+LW^{3-p})$. The cells of the points of $X$, respectively of $Y$, in $\mathsf P$ have the same total area up to $CW$, since the two sets coincide near the horizontal sides. Hence
\[
 w(Y;\mathsf P)-w(X;\mathsf P)\le-\big(2\Phi(q_*)-\mathsf z\big)\#(\mathsf D\cap\mathsf P)-\tfrac12\mathsf z\,\#(\mathsf F\cap\mathsf P)+C(W+LW^{3-p}),
\]
and the first two terms are not positive. The rows of $X$ in $\mathsf P\setminus([0,L)\times[-W,W))$ are at most $CW^{2-p}$ (\cref{lem:p2-cut}(b)). Dividing by $L$, $C(Y;L,W')\le C(X;L,W)+C(\frac1k+k^{3-p})$ with $C=C(q,Q)$, and $W'/L\le2/k$ for large $k$. This proves $G^{\lfloor k/2\rfloor}_{q_*,Q_*}\le G^k_{q,Q}+C(\frac1k+k^{3-p})$.
\end{proof}

\subsection{Strain in periodic arrangements and the lower bound}
\begin{proposition}[Strain of periodic arrangements \stR, given \textup{(GM)}]\label{prop:p2-periodicstrain}
Let $p>3$, and let $X$ be a periodic set in the plane with separation at least $q$ and covering radius at most $Q$. For the sites of one period and the edges in one period of a Delaunay triangulation that has the same periods
\[
 \sum_iw_i\ \ge\ c\,S,\qquad S=\sum_e(\ell_e-1)^2,
\]
with a constant $c>0$ that depends only on $\Phi$, $q$ and $Q$, and not on the periods.
\end{proposition}
\begin{proof}
Let $m$ be the number of the sites in a period cell of area $A_0$, and let $N=A_0/b_\triangle$, which need not be an integer. For $v>0$ let
\[
 \mathsf d_v=\sum_{i=1}^m\sum_{j\ne i}e^{-v|x_i-x_j|^2}-m(\Theta(v)-1)-B_v(m-N),
\]
the outer sum over the sites of one period. Integrating against $\mu_\Phi$ as in the proof of \cref{lem:p2-periodic}, $\int\mathsf d_v\,\dd\mu_\Phi=\sum_{i=1}^mw_i$, because the cells of one period have the total area $b_\triangle N$. By \eqref{eq:p2-gauss-periodic} with $x=m/N$, $\mathsf d_v\ge B_v(m-N)^2/N\ge0$. We claim that $\mathsf d_v\ge c\,ve^{-v}S$ for $v\ge v_0(q,Q)$. This proves the proposition, as $\mu_\Phi$ has unbounded support.

The claim is proved like \cref{prop:p2-L14}, in the plane and with all sums taken over one period; the terms $O(1)$ and $O(\mathsf H^{-2})$ do not occur. In Step~2 there are $3m$ edges in a period by the formula of Euler for the torus, the discs have area $\pi/3$ and intersect in the area $\mathsf h(\ell_{ij})$, and \eqref{eq:p2-L14c} holds without the term $-Cv$. In Step~3 the $2m$ faces of a period have total area $b_\triangle N$; so $\sum_{\mathsf T}\tr C_{\mathsf T}=4(N-m)+O(S)$. In Step~4 every radius $\mathsf R$ is allowed, because in the plane developments exist on all discs (\cref{rem:p2-planar}); and since an irregular face meets the discs of radius $8\mathsf R$ about at most $C\mathsf R^2$ sites, at most $C\mathsf R^2S$ sites of a period are not good roots. In the same way \eqref{eq:p2-L14f} holds with $S$ in place of $1+S$. In Step~6 all shells are summed, and
\[
 \sum_{i=1}^m\sum_{j\ne i}W_v(|x_i-x_j|)\ge\sum_{w\ne0}e^{v(1-|w|^2)}\big(m+v|w|^2(m-N)\big)+\big(4c_0v-Cve^{-2v}\big)S .
\]
Multiplying by $e^{-v}$ we obtain the claim.
\end{proof}
\begin{lemma}[Doubling \stR]\label{lem:p2-doubling}
Let $p>3$, and let $X$ be a competitor for $(A_-,A_+;L,W)$ with the bounds $(q,Q)$ and the cost $u$, $\mathsf W_0\le W\le L$ with a constant $\mathsf W_0(q,Q)$. There is a set $Y$ with the periods $(L,0)$ and $(0,6W)$, which is constructed from $X$, $L$ and $W$ without reference to the profile, with spacing bounds that depend only on $q$ and $Q$, which coincides with $X$ on $\{\mathsf r_0<x<L-\mathsf r_0,\ |y|\le W\}$, $\mathsf r_0=\mathsf r_0(Q)$, such that for the sites of one period
\begin{equation}\label{eq:p2-doubling}
 \Big|\sum_iw_i(Y)-2uL\Big|\le C\big(W+LW^{-1}+LW^{3-p}\big).
\end{equation}
The same holds for the local energies and the cost that are formed with a function $F$ in the place of $\Phi$, with $C$ depending on $F$ only through a number $C_F$ such that for all $t\ge\min\{q,\frac9{10}\}$
\begin{equation}\label{eq:p2-Fdecay}
 |F(t)|+t|F'(t)|+t^2|F''(t)|\le C_F(1+t)^{-p}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\varrho(x,y)=(L-x,3W-y)$, a half turn. A lattice is invariant under $-I$; so $\varrho(X)$ coincides with a translate of $A_+\Lambda$ on $\{y\le\frac52W\}$ and with a translate of $A_-\Lambda$ on $\{y\ge\frac72W\}$. Define a set $\mathsf M$ with the vertical period $6W$: it is $X$ on $\{|y|\le W\}$, $\varrho(X)$ on $\{|y-3W|\le W\}$, and on $\{W\le y\le2W\}$ it is the set $\{\mathsf G\in\Lambda\}$ for
\[
 \mathsf G(x,y)=A_+^{-1}\big((x,y)-\tau_+\big)+\chi\Big(\frac{y-W}W\Big)\mathsf k ,
\]
where $\tau_+$ belongs to the upper lattice of $X$ and $|\mathsf k|\le1$ is chosen so that $\{\mathsf G\in\Lambda\}$ is the lattice of $\varrho(X)$ for $y\ge\frac74W$; on $\{4W\le y\le5W\}$ it is defined in the same way with $A_-$. Then $\mathsf M$ is described by such a label map on $\{\frac W2\le y\le\frac52W\}$, with $|D\mathsf G-A_+^{-1}|\le C/W$ and $|D^2\mathsf G|\le C/W^2$, and it coincides with $X$ on $\{|y|\le\frac54W\}$. If $\mathsf W_0$ is large, it has separation at least $\min\{q,\frac9{10}\}$ and covering radius at most $Q+1$. Let $X''$ be the set that coincides with $\mathsf M+(jL,0)$ on $\{jL\le x<(j+1)L\}$, $j\in\Z$, and $Y=X^\sharp$ the result of \cref{lem:p2-patch} for the vertical lines $\{x=jL\}$, with $Q+1$ and $Q+2$ in the place of $Q_1$ and $Q$, the maximal set $\mathsf F$ being chosen periodic, that is, maximal among the periodic sets with the property required.

The rows of the sites of $Y$ near the lines and the changes of the other rows add up to at most $CW\big(1+\sum_RR\cdot R^{2-p}\big)\le CW$ for one period, because there are at most $CWR$ sites of a period within $R$ of the lines, and $p>3$. The rows of $\mathsf M$ at the sites with $|y|\le W$ differ from those of $X$ by at most $C(1+\frac54W-|y|)^{2-p}$, which add up to at most $CLW^{3-p}$, and the same holds for $\varrho(X)$, whose rows are those of $X$. By \eqref{eq:p2-labelrow} with $D=W/2$ the rows in the layers are at most $C(W^{-2}+W^{2-p})$, and there are at most $CLW$ of them. All these estimates are estimates of absolute values, and they use the profile only through the bounds \eqref{eq:p2-Fdecay} and through \cref{lem:p2-novariation}, whose proof uses the same bounds and an identity that is linear in the profile, whatever its sign.
\end{proof}
\begin{proposition}[Nonnegativity and the lower angle law \stR, given \textup{(GM)}]\label{prop:p2-lowerlaw}
Let $p>3$. Then $G_\Phi(A,A,\nu)=0$, and for all orientations and normals
\[
 G_\Phi(A,B,\nu)\ \ge\ c\,\omega_2\big(\dG(A,B)\big),
\]
with $c>0$ depending only on $\Phi$. Moreover $G_\Phi(A,B,\nu)=G_\Phi(B,A,\nu)$.
\end{proposition}
\begin{proof}
By the definition we may assume that $\nu$ is the direction of increasing $y$. The half turn about the origin maps competitors for $(A,B;L,W)$ to competitors for $(B,A;L,W)$ with the same cost, up to a shift of the window by $L$ and the rows on its sides, which add up to $O(W+LW^{2-p})$; this gives the last assertion.

Let $X$ be a competitor with the bounds $(q_*,Q_*)$ and the cost $u$, $L,W\ge k$, $W/L\le1/k$. By \cref{lem:p2-doubling,prop:p2-periodicstrain} the strain $S(Y)$ of one period of $Y$ satisfies
\begin{equation}\label{eq:p2-stripstrain}
 0\le c\,S(Y)\le2uL+CL\,\mathsf e_k,\qquad\mathsf e_k=k^{-1}+k^{3-p}.
\end{equation}
So $u\ge-C\mathsf e_k$, and $G_\Phi=G_{q_*,Q_*}\ge0$. The lattice $A\Lambda$ is a competitor of cost zero for $A=B$.

Let $\theta=\dG(A,B)>0$. In \cref{prop:p2-rigidity} for the plane take the centre $(L/2,0)$, the radius $r=L/26$ and the arrangement $X$; so $\eps=26/L$, and the square $\mathsf q_{12}$ is the set of the points with $|x-\frac L2|,|y|<\frac{12}{26}L$. Outside $\{|y|\le W/2+C\}$ the set $X$ is a lattice, whose edges have length one, and in $\{|y|\le W\}$ it coincides with $Y$ on the square in question if $k$ is large; we choose its Delaunay triangulation such that it agrees there with that of $Y$. So $S_X(\mathsf q_{12})\le S(Y)$ and, by \eqref{eq:p2-stripstrain},
\[
 \mathsf b=\eps S_X(\mathsf q_{12})+\eps\le C_0(u+C\mathsf e_k).
\]
On the square $\mathsf q_1$ the microscopic orientation is $B$ for $y>\frac W2+C$ and $A$ for $y<-\frac W2-C$, on sets of at least the fraction $\frac12-\frac Ck$ of the area each. If $\mathsf b\le\mathsf b_1$, \eqref{eq:p2-rigidity} and the triangle inequality give
\[
 \theta\le C_1\big(\psi(\mathsf b)+\sqrt{\eps\mathsf b}\big),\qquad\psi(t)=\frac t{\log(e/t)} .
\]
Choose competitors with $u\to G:=G_\Phi(A,B,\nu)$ as $k\to\infty$. If $C_0G\ge\mathsf b_1$, then $G\ge(\mathsf b_1/C_0)\,\omega_2(\theta)$, since $\omega_2\le1$. Otherwise the limit is $\theta\le C_1\psi(C_0G)$, where we may assume $C_1\ge1$. The function $\varphi(a)=a\log(e/a)$ increases on $[0,1]$, and $\varphi(\psi(t))\le2t$ for $0<t\le1$, because $\log(e/\psi(t))=\log(e/t)+\log\log(e/t)\le2\log(e/t)$. So $2C_0G\ge\varphi(\theta/C_1)\ge C_1^{-1}\omega_2(\theta)$.
\end{proof}
\noindent The angle law is proved here on the strip itself. The source derives it from the recovery on a flat torus and the orientation theorem; the doubling makes the coercivity available for every single competitor.

\subsection{Small-angle joins}
Let $\varrho_0$ be a smooth probability density on $\R$ supported in $[-1,1]$, $\varrho_y=y^{-1}\varrho_0(\cdot/y)$, and let $\xi$ be a smooth function with $\xi=1$ on $(-\infty,\frac1{32}]$ and $\xi=0$ on $[\frac1{16},\infty)$.
\begin{lemma}[Small-angle join \stR]\label{lem:p2-join}
There are constants $\mathsf D_0\ge2$ and $\theta_0\in(0,\frac1{64\mathsf D_0}]$ with the following property. Let $0<\theta\le\theta_0$ and $\mathsf l=1/\theta$, let $A,B\in\SO(2)$ with $|A-B|\le C_0\theta$, where $C_0$ is a fixed constant, and
\[
 F^-(x,y)=A^{-1}\big((x,y)-\tau_-\big),\qquad F^+(x,y)=B^{-1}\big((x,y)-\tau_+\big)
\]
with translations $\tau_\pm$. Let the \emph{cores} be the points $(j\mathsf l,0)$, $j\in\Z$, and let $\mathsf D$ be the minimum of $\mathsf l$ and of the distance from the cores. There is a map $F$ of the plane into itself with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $F=F^-$ for $y\le0$ and $F=F^+$ for $y\ge\mathsf l/16$.
\item On every open disc $\mathsf B$ that contains no core there is a map $\mathsf G$ of class $C^2$ such that $\mathsf G\in\Lambda$ exactly where $F\in\Lambda$; it is equal to $F$ for $y>0$ and to $F^--\mathsf p$ with some $\mathsf p\in\Lambda$ for $y\le0$, and
\begin{equation}\label{eq:p2-joinmap}
 |D\mathsf G-B^{-1}|\le\frac C{\mathsf D},\qquad|D^2\mathsf G|\le\frac C{\mathsf D^2}.
\end{equation}
\item Let $p>4$ and $L>0$. If a set $X$ with fixed spacing bounds coincides with $\{F\in\Lambda\}$ at the points whose distance from the cores is at least $4\mathsf D_0$, then its rows at the sites with $0\le x\le L$ and $|y|\le\frac{\mathsf l}8$ add up to at most $C(\frac L{\mathsf l}+1)(1+\log\mathsf l)$ in absolute value.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\Delta=F^--F^+$, an affine map with $|D\Delta|\le C\theta$, and for $j\in\Z$ let $\mathsf p_j$ be a point of $\Lambda$ nearest to the value of $\Delta$ at the centre of the \emph{tile} $((j-1)\mathsf l,j\mathsf l)\times\{0\}$; then $|\Delta-\mathsf p_j|\le C$ within the distance $2\mathsf l$ of the tile, and $|\mathsf p_j-\mathsf p_{j+1}|\le C$. Let $\mathsf p(x)=\mathsf p_j$ on the $j$-th tile and $\mathsf p_y=\mathsf p*\varrho_y$ for $y>0$. Put
\[
 F=F^-\quad(y\le0),\qquad F=F^++\xi(y/\mathsf l)\,(\Delta-\mathsf p_y)\quad(y>0).
\]
Property (i) is clear. The function $\mathsf p$ jumps only at the cores. For $0<y\le\frac{\mathsf l}{32}$, if no core has a first coordinate within $y$ of $x$, then $\mathsf p_y=\mathsf p$ near $x$ and $F=F^--\mathsf p$. So on a disc without cores, which meets the line $\{y=0\}$ in an interval without cores or not at all, the map $\mathsf G$ is well defined and of class $C^2$ if $\mathsf p$ is the value of the function $\mathsf p(x)$ on this interval. Where $\mathsf p_y$ is not locally constant, the distance from the cores is between $y$ and $\sqrt2y$; since the derivatives in $x$ and $y$ of the kernel $\varrho_y(x-x')$ have mean zero and the values of $\mathsf p$ within $\frac{\mathsf l}8$ of $x$ differ by at most $C$,
\begin{equation}\label{eq:p2-pmoll}
 |D\mathsf p_y|\le\frac Cy,\qquad|D^2\mathsf p_y|\le\frac C{y^2}\qquad\Big(0<y\le\frac{\mathsf l}{16}\Big).
\end{equation}
The derivatives of $\xi(y/\mathsf l)$ contribute at most $C/\mathsf l$ and $C/\mathsf l^2$, because $|\Delta-\mathsf p_y|\le C$. As $\mathsf D\le\mathsf l=1/\theta$, \eqref{eq:p2-joinmap} follows.

(iii) Fix $\mathsf D_0$ so that the right-hand side of the first inequality in \eqref{eq:p2-joinmap} is at most $\frac1{16}$ for $\mathsf D\ge\mathsf D_0$. Let $x_i$ be a site as in (iii). If its distance from a core is at most $8\mathsf D_0$, use that the rows are bounded; there are at most $C$ such sites for each core. Otherwise let $D=\frac14\mathsf D(x_i)$; the disc $B(x_i,D)$ keeps the distance $4\mathsf D_0$ from the cores, so $X$ is given there by a label map $\mathsf G$, and \eqref{eq:p2-labelrow} gives $|w_i|\le C(\mathsf D^{-2}+\mathsf D^{2-p})\le C\mathsf D^{-2}$, because $p>4$. The region contains at most $C(\frac L{\mathsf l}+1)R^2$ sites with $\mathsf D\le R$, for $1\le R\le\mathsf l$. Summing over the dyadic $R$ we get the assertion.
\end{proof}
\begin{proposition}[Upper angle law and continuity \stR]\label{prop:p2-upperlaw}
Let $p>4$. There is $C$ depending only on $\Phi$ such that for all orientations and normals
\[
 G_\Phi(A,B,\nu)\le C\,\omega_2\big(\dG(A,B)\big),
\]
and $G_\Phi(\tilde A,\tilde B,\nu)\le G_\Phi(A,B,\nu)+C\big[\omega_2(\dG(A,\tilde A))+\omega_2(\dG(B,\tilde B))\big]$.
\end{proposition}
\begin{proof}
It suffices to construct competitors with spacing bounds that depend only on $\Phi$ (\cref{lem:p2-spacingclass}).

\emph{Upper bound.} Choose representatives with $|A^{-1}B-I|\le C\theta$, $\theta=\dG(A,B)$. Let $\theta\le\theta_0$ and $\mathsf l=1/\theta$, let $F$ be the map of \cref{lem:p2-join} for these two orientations and arbitrary translations $\tau_\pm$, and let $X$ be the set that \cref{lem:p2-patch} provides for $X''=\{F\in\Lambda\}$ and $\mathcal W$ the set of the cores, with $q=\frac9{10}$, $Q_1=1$ and $Q=2\mathsf D_0$; the hypothesis of that lemma holds, because $X''$ is given by a label map on the disc of radius $\mathsf D_0$ about a point at distance at least $2\mathsf D_0$ from the cores. It coincides with $B\Lambda+\tau_+$ for $y\ge\mathsf l/16$ and with $A\Lambda+\tau_-$ for $y\le-4\mathsf D_0$; so it is a competitor for all $L$ and all $W\ge\mathsf l$. By \cref{lem:p2-join}(iii) its rows with $|y|\le\mathsf l/8$ add up to at most $C(\frac L{\mathsf l}+1)(1+\log\mathsf l)$ in absolute value over $0\le x<L$; and at the sites with $|y|\ge\mathsf l/8$ it is a lattice within the distance $|y|/2$, so that these rows add up to at most $CL\,\mathsf l^{3-p}\le CL/\mathsf l$. Letting $L\to\infty$, $G_\Phi(A,B,\nu)\le C\mathsf l^{-1}(1+\log\mathsf l)=C\omega_2(\theta)$. For $\theta\ge\theta_0$ let $X''$ be $A\Lambda+\tau_-$ for $y<0$ and $B\Lambda+\tau_+$ for $y\ge0$, and $\mathcal W=\{y=0\}$; \cref{lem:p2-patch}, with $Q_1=1$ and $Q=2$, gives a competitor whose rows are at most $C(1+|y|)^{2-p}$ in absolute value, so its cost is bounded, and $\omega_2(\theta)\ge\omega_2(\theta_0)$.

\emph{Continuity.} Let $X$ be a competitor for $(A,B;L,W)$ with the bounds $(q_*,Q_*)$ and the cost $u$, $L,W\ge k$, $W/L\le1/k$, where $k$ is larger than $64\mathsf D_0$ and than the numbers $1/\dG(B,\tilde B)$, $1/\dG(A,\tilde A)$, if these are finite. Let $X^+$ be the set just constructed for the lower lattice $B\Lambda+\tau_+$ of $X$ and an upper lattice $\tilde B\Lambda$, with its line at the height $2W$, and $X^+=B\Lambda+\tau_+$ if $\tilde B=B$; let $X^-$ be defined symmetrically at the height $-2W$ for $\tilde A$ below and $A\Lambda+\tau_-$ above. The set $\tilde X$ that consists of the points of $X$ with $|y|\le W$, of $X^+$ with $y>W$ and of $X^-$ with $y<-W$ has fixed spacing bounds, because the three sets coincide with the lattices of $X$ for $\frac W2\le|y|\le2W-4\mathsf D_0$; it is a competitor for $(\tilde A,\tilde B;L,6W)$. By \cref{lem:p2-cut}(b) its rows differ from those of $X$, $X^\pm$ by at most $CW^{2-p}$ at the sites with $|y|\le\frac32W$, respectively with $|y|\ge\frac32W$, and the rows with $W\le|y|\le\frac32W$ are at most $CW^{2-p}$. So its cost is at most $u+C[\omega_2(\dG(A,\tilde A))+\omega_2(\dG(B,\tilde B))]+C(W^{3-p}+L^{-1}\log W)$, and $k\to\infty$ proves the claim.
\end{proof}
\begin{proof}[Proof of \cref{prop:p2-G}]
The bounds, the vanishing for $A=B$, the continuity in $A$ and $B$ and the symmetry under the exchange of $A$ and $B$ are \cref{prop:p2-lowerlaw,prop:p2-upperlaw}. The identity $G_\Phi(A,B,\nu)=G_\Phi(B,A,-\nu)$ holds by the convention. Let $\tilde\nu=\mathsf R\nu$ with a rotation $\mathsf R$ by the angle $\beta$. By the definition $G_\Phi(A,B,\tilde\nu)=G_\Phi(\mathsf R^{-1}A,\mathsf R^{-1}B,\nu)$, and $\dG(A,\mathsf R^{-1}A)\le|\beta|$; so rotating the normal changes $G_\Phi$ by at most $C\omega_2(\min\{|\beta|,1\})$. The statements for $G_{q,Q}$ follow from \cref{lem:p2-spacingclass}.
\end{proof}

\section{Recovery}\label{sec:p2-recovery}
This section constructs a crystal for every field of the class $\mathcal U$. It is the upper half of \cref{thm:p2-main} for $p>4$, and it corresponds to \cite[Sect.~8, Part~R]{OKP}. The scheme is that of \cref{sec:p3-upper}: a field is sampled on random grids, label maps are built on small leaves, competitors of the strip problem are placed along the interfaces of the grid, and the number of the points is corrected at the end. In two dimensions the exceptional sets are points and arcs, and their cost is controlled by \cref{lem:p2-patch}.
\begin{theorem}[Recovery \stR, given \textup{(GM)}]\label{thm:p2-recovery}
Let $p>4$. There are $0<q_\sharp<Q_\sharp$, which depend only on $M$ and on the bounds $q_*$, $Q_*$ of \cref{lem:p2-spacingclass}, with the following property. For every $U\in\mathcal U$ there are, for all large $N$, sets $X_N\subset M$ of exactly $N$ points with separation at least $q_\sharp$ and covering radius at most $Q_\sharp$ in contact units, such that
\[
 \limsup_{N\to\infty}\frac{E_N(X_N)-NZ^\triangle_\Phi}{\mathsf H}\ \le\ \int_{J_U}G_\Phi(U^-,U^+,\nu)\,\dd\HH^1 ,
\]
for the intrinsic and for the chord distance.
\end{theorem}
Lengths are in contact units, that is, they are measured in $M_{\mathsf H}$, unless the metric $g$ of $M$ is mentioned; $B(x,\rho)$ is a disc of $M_{\mathsf H}$. The local energies are formed with the intrinsic distance and with the numbers $\mathsf a$, $\mathsf H$ that belong to $N$, for all finite sets of sites; the chord distance changes the sum of the rows by $O(1)$ (\cref{sec:p2-rigidity}, after \cref{lem:p2-novariation}). Constants $C$ depend on $\Phi$, on $M$ and on the atlas fixed below; constants $C_{\mathfrak S}$ depend also on the coarse structure.

\subsection{Coarse structures}\label{sec:p2-coarse}
\paragraph{Charts} Fix finitely many orientation preserving diffeomorphisms $y_\kappa$ of open sets $W_\kappa\subset M$ onto open subsets of $\R^2$, which extend smoothly with their inverses to the closures, and open squares $Q_\kappa$ whose closures lie in $y_\kappa(W_\kappa)$, such that the sets $y_\kappa^{-1}(\frac12Q_\kappa)$ cover $M$ and the metric lies between $\frac9{10}$ and $\frac{10}9$ times the Euclidean one in these coordinates. A \emph{chart} is a map $y=\mathsf A(y_\kappa-\mathsf o)$ on an open subset of some $W_\kappa$, with $\det\mathsf A>0$, in whose coordinates the metric lies between $\frac12$ and $2$ times the Euclidean one. It carries the orthonormal frame obtained from the coordinate vector fields $b_1,b_2$ by the Gram--Schmidt process; the curvature matrices of \cref{sec:local} are bounded by one constant $K$ in all charts. Let $J=\sqrt{\det g}$ and $b^j=\nabla y_j$. The line $\{y_j=\text{const}\}$ has the length element $J|b^j|$ in the other coordinate, and a curve with unit normal $\nu$ is projected along the $j$-th axis with the Jacobian $|g(\nu,b_j)|/J$. For a point $z$, a class or a frame $\mathsf c$ at $z$ and a point $x$ of a chart, $P_{z\to x}\mathsf c$ is the parallel transport along the coordinate segment.

\paragraph{Tree frames} Let $r_0\in(0,1]$ with $3Kr_0^2\le1$, let $Z$ be a closed square of side $r\le r_0$ in the coordinates of a chart and $\mathsf f$ a frame at its centre. The \emph{squares of generation $g\ge0$} are the $4^g$ closed squares of side $r2^{-g}$ obtained by repeated bisection of $Z$; $c_Q$ is the centre of $Q$. Let $\mathsf f_Z=\mathsf f$, $\mathsf f_{Q'}=P_{c_Q\to c_{Q'}}\mathsf f_Q$ for a child $Q'$ of $Q$, and $\mathsf f^g=P_{c_Q\to\,\cdot}\mathsf f_Q$ on a square $Q$ of generation $g$. As in \eqref{eq:p3-tree}, the proof of \eqref{eq:dy2} gives
\begin{equation}\label{eq:p2-tree}
 |\mathsf f^{g'}(x)-\mathsf f^g(x)|\le CK(r2^{-g})^2\qquad(g\le g')
\end{equation}
for the matrices of the frames in the frame of the chart, for $x$ in a square of generation $g'$. A \emph{dyadic line} of $Z$ is a coordinate line that contains a side of a square of some generation. Away from the dyadic lines, and from each side at the points of $Z$ that lie on exactly one of them, the frames $\mathsf f^g$ converge to a frame $\mathsf f^\infty$ with $|\mathsf f^\infty-\mathsf f^g|\le CK(r2^{-g})^2$. If $\mathsf f$ is multiplied from the right by an element of $G_2$, so are all these frames.

\paragraph{Coarse structures} A \emph{coarse structure} $\mathfrak S$ consists of finitely many pairwise disjoint open sets $R_\iota\subset M$, the \emph{regions}, whose closures cover $M$, each with a chart $y_\iota$ defined on a neighbourhood of $\overline R_\iota$; of a number $r\in(0,r_0]$ and offsets $\mathsf o_\iota\in\R^2$; and of a class $\mathsf b_Z$ of orientations at the centre of every \emph{coarse square}: these are the closed squares $Z=y_\iota^{-1}(\mathsf o_\iota+r(\mathsf m+[0,1]^2))$, $\mathsf m\in\Z^2$, which meet $\overline R_\iota$ and which are required to lie in the domain of $y_\iota$. The \emph{cells} are the sets $Z\cap R_\iota$, and
\[
 \mathcal S=\mathcal S_0\cup\bigcup_\iota\Big(\overline R_\iota\cap\bigcup_Z\partial Z\Big),\qquad\mathcal S_0=\bigcup_\iota\partial R_\iota ,
\]
is the set of the \emph{coarse interfaces}; the points of $\mathcal S_0$ are the \emph{seams}. Every coarse square carries the tree frames started with a representative of $\mathsf b_Z$; $\mathsf c^g_Z$ and $\mathsf c^\infty_Z$ are the classes of $\mathsf f^g$ and $\mathsf f^\infty$. For $m\ge0$ the \emph{leaves of level $m$} are the squares of generation $m$ of the coarse squares, of side $\mathsf s_m=r2^{-m}$; the \emph{fine sides} are the sides of the leaves that lie in no side of their coarse square, and $\mathcal P_m$ is their union. The structure is \emph{regular} if:
\begin{enumerate}[label=\textup{(R\arabic*)},nosep]
\item $\mathcal S$ is the union of finitely many points and finitely many compact embedded arcs of class $C^2$, two of which have at most finitely many points in common, and every dyadic line of a coarse square of $R_\iota$ meets $\partial R_\iota$ in finitely many points;
\item for every $\mathsf R>0$ the length in the metric $g$ of the set of the points of $\mathcal S$ within the distance $\mathsf R\,\mathsf s_m^{10/3}+2\,\mathsf s_m^{4/3}$ of $\mathcal P_m$, in the metric $g$, tends to zero as $m\to\infty$;
\item there are at most $4A/r^2$ coarse squares.
\end{enumerate}
Let $\mathcal S_{\rm reg}$ be $\mathcal S$ without the end points of the arcs, their common points and the isolated points; this is an embedded curve of class $C^2$ with finitely many components. At all but countably many of its points each of the two sides belongs to one cell and carries a class $\mathsf c^\infty_Z(x)$. Let $\mathsf c^-(x)$, $\mathsf c^+(x)$ be these classes and $\nu(x)$ the unit normal that points from the first side to the second; $G_\Phi(\mathsf c^-,\mathsf c^+,\nu)$ does not depend on the numbering of the sides, by \cref{prop:p2-G}.
\begin{lemma}[Sampled fields \stR, given \textup{(GM)}]\label{lem:p2-gridfield}
Let $p>4$, $U\in\mathcal U$ and $\epsilon>0$. Let $O\subset M$ be an open set with $\HH^1(J_U\cap\partial O)=0$ whose boundary is empty or a finite union of compact embedded smooth arcs, two of which have at most finitely many points in common. There is a regular coarse structure with $r\le\epsilon$, all of whose regions lie in $O$ or in $M\setminus\overline O$, with $\mathsf b_Z=U(c_Z)$ for a fixed Borel representative of $U$, and with
\[
 \int_{\mathcal S\cap\overline O}G_\Phi(\mathsf c^-,\mathsf c^+,\nu)\,\dd\HH^1\ \le\ \int_{J_U\cap O}G_\Phi(U^-,U^+,\nu_U)\,\dd\HH^1+\epsilon .
\]
\end{lemma}
\begin{proof}
This is the two-dimensional case of \cref{lem:p3-gridfield}, with a localisation. We go through the steps of the proof in \cref{sec:p3-gridfield}. There $\tau_{3,s}$ is used only through the estimates \eqref{eq:p3-taumod}, its sign, its invariance under isometries and the exchange symmetry; all this holds for $G_\Phi$ by \cref{prop:p2-G}, since $\omega_2\le\omega$. The slicing and \eqref{eq:p3-linejumps} hold in both dimensions.

\emph{Step 1} is unchanged.

\emph{Step 2.} The pieces of the atlas are the sets $P_\kappa\cap O$ and $P_\kappa\setminus\overline O$, with $P_\kappa$ defined there by numbers $\lambda_\kappa\in(\frac12,1)$ and with boundaries in the images $\Sigma_\kappa$ of the boundaries of the squares $\lambda_\kappa Q_\kappa$, and in $\partial O$. The numbers $\lambda_\kappa$ are chosen one after the other such that $\HH^1(J_U\cap\Sigma_\kappa)=0$, which excludes countably many values, and such that $\Sigma_\kappa$ meets each $\Sigma_{\kappa'}$, $\kappa'<\kappa$, and $\partial O$ in finitely many points. The second condition holds for almost every $\lambda_\kappa$: a coordinate of $y_\kappa$, restricted to a compact smooth arc, is a smooth function of one variable; by Sard's theorem almost every value is regular, and a regular value is taken at finitely many points.

\emph{Step 3.} The set $J_\beta$ is countably $\HH^1$-rectifiable with finite measure. The aligned discs $B_a$ are chosen as there, by the covering theorem in each chart, now in the pieces of Step~2, so that their boundaries are pairwise disjoint and disjoint from the other seams, and $\HH^1(J_U\cap\partial B_a)=0$.

\emph{Step 4.} The regions are the interiors of the discs $B_a$, with the charts $\tilde y^a$, and the pieces without these discs, with the charts $y_\kappa$. On each of the finitely many open arcs into which the finite set of the common points divides the curves $\Sigma_\kappa$ and $\partial O$, either all points are seams or none, because the condition that a point lies in one of the open sets $y_{\kappa'}^{-1}(\lambda_{\kappa'}Q_{\kappa'})$ is constant along the arc. So $\mathcal S_0$ is a union of finitely many points and compact arcs, and $\HH^1(J_U\cap\mathcal S_0)=0$. For small $r$ the coarse squares lie in the domains of the charts and \textup{(R3)} holds, as there. For almost every family of offsets \textup{(R1)} holds, again by Sard's theorem, applied to the coordinates of the chart of $R$ on the arcs of $\partial R$ and to the countably many dyadic lines $\{y_j=\mathsf o_{R,j}+r2^{-g}k\}$; the part in $\overline R$ of a line of the grid is then a finite union of points and segments. The proof of \textup{(R2)} is unchanged: with $\rho_m=\mathsf R\,\mathsf s_m^{10/3}+2\,\mathsf s_m^{4/3}$ a given point of the seams, or of a side of a coarse square, is within $\rho_m$ of the fine sides with a probability of at most $C\rho_m/\mathsf s_m$, where for a side orthogonal to the $j$-th axis only the offset $\mathsf o_{R,j'}$, $j'\ne j$, matters; so the expected length of the set in \textup{(R2)} is at most $C'\rho_m/\mathsf s_m$, and the Borel--Cantelli lemma applies as $\sum_m(\rho_m/\mathsf s_m)^{1/2}<\infty$.

\emph{Step 5.} A side of a coarse square has a length of at most $r\,(J|b^j|)(c)(1+Cr)$, the mean over the offset of the sum of $\varphi(c_Z)$ over the squares $Z$ of the grid is $r^{-2}\int\varphi(c)\,\dd c$, and the total length of the sides is at most $C/r$. So the product of the first two factors is $\frac1r\int\cdots\dd c$, as in dimension three, the error term is again $C\,\omega(Cr^2)/r$, and one arrives at \eqref{eq:p3-gridlimit} and \eqref{eq:p3-gridtotal} for each region, with $\HH^1$ in the place of $\HH^2$ and with $j\in\{1,2\}$.

\emph{Step 6} is unchanged: the mean of the energy on the seams, whose length does not depend on $r$, tends to zero.

\emph{Conclusion.} We add the estimates of the regions contained in $O$, whose closures cover $\overline O$ up to seams. The mean over the offsets of the energy of $\mathcal S\cap\overline O$ is at most $\int_{J_U\cap O}G_\Phi\,\dd\HH^1+C\epsilon_1$ for all small $r$, and offsets in the set of full measure of Step~4 can be chosen for which the energy does not exceed its mean.
\end{proof}

\subsection{Boxes along the interfaces}\label{sec:p2-boxes}
The next lemma places competitors of the strip problem along a finite union of arcs, for given label maps on the two sides. It is used here for coarse structures, and in \cref{sec:p2-lower} for a flat problem; so it is stated for a set $\mathcal S$ in $M$ or in the plane, and for $\mathsf H\to\infty$.

Let $\mathcal S$ be a finite union of points and of compact embedded arcs of class $C^2$, two of which have at most finitely many points in common, let $\mathcal S_{\rm reg}$ be defined as above, with a unit normal $\nu$, and let $\mathsf c^\pm$ be Borel fields of classes on $\mathcal S_{\rm reg}$, for the side to which $\nu$ points and for the other side. For every large $\mathsf H$ let $X^{\rm pre}$ be a set of points in the complement of $\mathcal S$. We say that $X^{\rm pre}$ is \emph{labelled along $\mathcal S$ with the classes $\mathsf c^\pm$} if the following holds.
\begin{enumerate}[label=\textup{(B)},leftmargin=2.6em]
\item\label{it:p2-B} For all $t\ge1$ and $\gamma>0$ there is, for all large $\mathsf H$, a set $\mathcal E\subset\mathcal S$ such that the points of $\mathcal S$ within the distance $1$ of $\mathcal E$ form a set of length at most $\gamma\mathsf H$, and such that every point $x\in\mathcal S_{\rm reg}\setminus\mathcal E$ has the following property. The disc $B(x,t)$ is divided by $\mathcal S$ into two parts $D^-$, $D^+$, the second on the side of $\nu$; there are maps $F_\pm$ of class $C^2$ on $B(x,t)$ and rotations $A_\pm$, in normal coordinates at $x$, with
\[
 X^{\rm pre}\cap D^\pm=\{F_\pm\in\Lambda\}\cap D^\pm,\qquad|DF_\pm-A_\pm^{-1}|\le\gamma,\qquad|D^2F_\pm|\le\gamma ;
\]
and the classes of $A_\pm$, transported from $x$, are within $\gamma$ of $\mathsf c^\pm(y)$ for almost every $y\in\mathcal S\cap B(x,t)$.
\end{enumerate}
\begin{lemma}[Boxes \stR, given \textup{(GM)}]\label{lem:p2-boxes}
Let $p>4$, and let $X^{\rm pre}$ be labelled along $\mathcal S$ with the classes $\mathsf c^\pm$. There is $C_{\mathcal S}$, and for every integer $k\ge k_0(\Phi)$ there is a number $C_k$ such that for all large $\mathsf H$ there are points $x_{\mathsf t}\in\mathcal S_{\rm reg}$ and numbers $L_{\mathsf t},W_{\mathsf t}$, for $\mathsf t$ in a finite index set, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $k\le W_{\mathsf t}\le L_{\mathsf t}/k$ and $L_{\mathsf t}\le C_k$. Let $(u_1,u_2)$ be normal coordinates at $x_{\mathsf t}$ whose axes are the tangent of $\mathcal S$ and $\nu$. The \emph{columns} $\mathsf K_{\mathsf t}=\{0\le u_1<L_{\mathsf t},\ |u_2|\le2W_{\mathsf t}\}$ are pairwise disjoint, $\mathcal S\cap\mathsf K_{\mathsf t}$ is an arc on which $|u_2|\le1$, and the closure $\mathcal S^{\rm unc}$ of $\mathcal S\setminus\bigcup_{\mathsf t}\mathsf K_{\mathsf t}$ is a finite union of points and arcs, whose lengths $\mathsf l_j$ satisfy $\sum_j(1+\mathsf l_j)\le C_{\mathcal S}\,\mathsf H/k$. Let $\mathsf W_{\mathsf t}=\{u_1\in\{0,L_{\mathsf t}\},\ |u_2|\le2W_{\mathsf t}\}$ be the \emph{lateral walls}; then $\sum_{\mathsf t}(1+W_{\mathsf t})\le C_{\mathcal S}\,\mathsf H/k$.
\item There is a set $X''$ which coincides with $X^{\rm pre}$ outside the \emph{cores} $\mathsf K_{\mathsf t}^\circ=\{0\le u_1<L_{\mathsf t},\ |u_2|<\frac74W_{\mathsf t}\}$ of the columns, such that on every disc of radius at most $k/16$ that meets $\mathsf K_{\mathsf t}^\circ$ and does not meet $\mathsf W_{\mathsf t}$ it coincides, in the coordinates $u$, with a planar set with separation at least $q_*$ and covering radius at most $Q_*$. Here $q_*,Q_*$ are the bounds of \cref{lem:p2-spacingclass}.
\item Let $\mathcal W\supset\mathcal S^{\rm unc}\cup\bigcup_{\mathsf t}\mathsf W_{\mathsf t}$ be a set as in \cref{lem:p2-patch} such that the points of $\mathcal W$ outside this union have distance at least $W_{\mathsf t}$ from every column $\mathsf K_{\mathsf t}$, suppose that $X''$ satisfies the hypothesis of that lemma with certain numbers $q$, $Q_1$, $Q$, and let $X^\sharp$ be the set constructed there. If $k\ge k_1(\Phi,q,Q)$, then for all large $\mathsf H$
\[
 \sum_{\mathsf t}\sum_{x\in X^\sharp\cap\mathsf K_{\mathsf t}}w_x(X^\sharp)\ \le\ \mathsf H\int_{\mathcal S}G_\Phi(\mathsf c^-,\mathsf c^+,\nu)\,\dd\HH^1+C\,C_{\mathcal S}\,\frac{\mathsf H}k ,
\]
where $C$ depends on $\Phi$, $q$ and $Q$, and the integral is taken in the metric $g$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Templates.} Let $k\ge8$. By \cref{lem:p2-spacingclass} there is for every pair $\mathsf d=(A_-,A_+)$ of rotations a competitor $X_{\mathsf d}$ for $(A_-,A_+;L_{\mathsf d},W_{\mathsf d})$ with the bounds $(q_*,Q_*)$, with $k\le W_{\mathsf d}\le L_{\mathsf d}/k$ and with a cost of at most $G_\Phi(A_-,A_+)+\frac1k$. By the continuity of $G_\Phi$ (\cref{prop:p2-G}) there is $\vartheta_{\mathsf d}>0$ with $\vartheta_{\mathsf d}(L_{\mathsf d}+W_{\mathsf d})\le\frac1k$ and $G_\Phi(\mathsf d)\le G_\Phi(\mathsf d')+\frac1k$ for all pairs $\mathsf d'$ within $\vartheta_{\mathsf d}$ of $\mathsf d$. By compactness finitely many of these neighbourhoods cover $\SO(2)^2$; let $\mathsf d_1,\dots,\mathsf d_n$ be their centres, and $C_k=8\max_i(L_{\mathsf d_i}+W_{\mathsf d_i})$. So for every pair $(A_-,A_+)$ there is one of these templates, and its cost is at most $G_\Phi(A_-,A_+)+\frac2k$.

\emph{Placing the boxes.} Choose finitely many pairwise disjoint compact arcs $\Upsilon_1,\Upsilon_2,\dots\subset\mathcal S_{\rm reg}$ that cover $\mathcal S$ up to a set of length at most $\frac1{4k}$ in the metric $g$; they have mutual distances bounded below, and neighbourhoods in which $\mathcal S$ is one arc. We use \ref{it:p2-B} with $t=C_k$ and a number $\gamma\le\frac1k$ that will be chosen depending on $k$. Run along each $\Upsilon_l$ by the arc length $\sigma$. At a point $x$ with the arc length $\sigma$, at distance at least $2C_k$ from the final end of $\Upsilon_l$: if $x\notin\mathcal E$, place a box at $x_{\mathsf t}=x$, as follows, and go on with $\sigma+L_{\mathsf t}+2$; if $x\in\mathcal E$, go on with $\sigma+1$. For a box let $A_\pm$ and $F_\pm$ be the rotations and maps of \ref{it:p2-B} at $x_{\mathsf t}$, let $\mathsf d_i$ be a template for the pair $(A_-,A_+)$, with the competitor $X_{\mathsf t}=X_{\mathsf d_i}$ and the numbers $L_{\mathsf t}$, $W_{\mathsf t}$.

In the normal coordinates at $x_{\mathsf t}$, on the disc of radius $C_k$, $\mathcal S$ is the graph of a function $u_2=\beta(u_1)$ with $|\beta|\le C_{\mathcal S}C_k^2/\mathsf H\le1$ for large $\mathsf H$, and $|\beta'|$ is as small. Hence $\mathcal S\cap\mathsf K_{\mathsf t}$ is an arc of length $L_{\mathsf t}+o(1)$, consecutive columns have distance at least one, and columns on different arcs are far apart. The arcs of $\mathcal S^{\rm unc}$ are: the closure of the complement of the arcs $\Upsilon_l$, which has a fixed number of components of total length at most $\mathsf H/(4k)$; the final parts of length at most $3C_k$ of the arcs $\Upsilon_l$; the gaps of length at most $3$ between consecutive boxes; and the steps of length one that begin at a point of $\mathcal E$, which are disjoint and lie within the distance one of $\mathcal E$, so that their number is at most $\gamma\mathsf H$. There are at most $\mathsf H\HH^1(\mathcal S)/k$ boxes. This gives (a) for large $\mathsf H$, because $\gamma\le\frac1k$ and $\sum_{\mathsf t}W_{\mathsf t}\le\frac1k\sum_{\mathsf t}L_{\mathsf t}$.

\emph{Filling the boxes.} Let $A^i_\pm$ be the rotations of the template, $|A_\pm-A^i_\pm|\le\vartheta:=\vartheta_{\mathsf d_i}$, and drop the index $\mathsf t$ of $L$ and $W$. The competitor $X_{\mathsf t}$, in the coordinates $u$, is $\{F^{\rm tem}_\pm\in\Lambda\}$ on $\{\pm u_2\ge\frac W2\}$, with $F^{\rm tem}_\pm(u)=(A^i_\pm)^{-1}(u-\tau_\pm)$. Choose $\mathsf p_\pm\in\Lambda$ such that $\mathsf s_\pm=F_\pm+\mathsf p_\pm-F^{\rm tem}_\pm$ satisfies $|\mathsf s_\pm(0,\pm W)|\le1$. On the disc of radius $4(L+W)$ we have $|D\mathsf s_\pm|\le\gamma+C\vartheta$, hence $|\mathsf s_\pm|\le C$ if $\gamma\le C_k^{-1}$. Let
\[
 G_\pm=F^{\rm tem}_\pm+\chi\Big(\frac{|u_2|-W}W\Big)\,\mathsf s_\pm\qquad\text{on }\{\pm u_2\ge\tfrac W2\}.
\]
So $G_\pm=F^{\rm tem}_\pm$ for $|u_2|\le\frac54W$, $G_\pm=F_\pm+\mathsf p_\pm$ for $|u_2|\ge\frac74W$, and
\begin{equation}\label{eq:p2-boxG}
 |DG_\pm-(A^i_\pm)^{-1}|\le C\Big(\gamma+\vartheta+\frac1W\Big),\qquad|D^2G_\pm|\le C\Big(\gamma+\frac{\gamma+\vartheta}W+\frac1{W^2}\Big).
\end{equation}
For $k\ge k_0$ and small $\gamma$ the first bound is at most $\frac1{16}$, so that $G_\pm$ is a label map. Let $X''$ be the set that coincides with $X^{\rm pre}$ outside the columns, and which consists in the column $\mathsf K_{\mathsf t}$ of the points of $X_{\mathsf t}$ with $|u_2|\le W$ and of the points with $W<\pm u_2\le2W$ and $G_\pm\in\Lambda$. In the column at the heights $|u_2|\ge\frac74W$, which lie in $D^\pm$, this is the set $\{F_\pm\in\Lambda\}$, that is, $X^{\rm pre}$. If a disc of radius at most $\frac k{16}\le\frac W{16}$ meets $\mathsf K_{\mathsf t}^\circ$ but not the lateral walls, all its points have heights $|u_2|<2W$, and it lies in the column, since the segment from a point of the column to a point outside, both at such heights, would meet a lateral wall. As its diameter is at most $\frac W8$, $X''$ coincides on it with $X_{\mathsf t}$, if it meets $\{|u_2|\le\frac98W\}$, or else with $\{G_+\in\Lambda\}$ or $\{G_-\in\Lambda\}$. This proves (b), because a set given by a label map has separation at least $\frac9{10}\ge q_*$ and, completed outside a disc, covering radius at most $1\le Q_*$.

\emph{Rows.} Let $\mathcal W$ and $X^\sharp$ be as in (c) and let $x\in\mathsf K_{\mathsf t}$. The boxes and the arcs of $\mathcal S^{\rm unc}$ follow each other along $\mathcal S$; so a point $z$ of $\mathcal S^{\rm unc}$, or of the lateral walls of another column, with $\dist(x,z)<W$ has a first coordinate $u_1(z)\notin(0,L)$, and as $|u_2(x)|\le2W$ one of the points $(0,u_2(x))$, $(L,u_2(x))$ of $\mathsf W_{\mathsf t}$ is within $|u_1(x)-u_1(z)|\le\dist(x,z)+o(1)$ of $x$. With the assumption on the other points of $\mathcal W$,
\[
 \dist(x,\mathcal W)\ge\min\{\dist(x,\mathsf W_{\mathsf t}),\,W\}-1,\qquad\sum_{x\in X^\sharp\cap\mathsf K_{\mathsf t}}(1+\dist(x,\mathcal W))^{2-p}\le C(W+1)+CLW^{3-p},
\]
and at most $C(W+1)$ sites of the column lie within $4Q$ of $\mathcal W$, if $k\ge8Q$. Distances and areas in the coordinates $u$ differ from those of $M_{\mathsf H}$ by relative errors $O(C_k^2/\mathsf H^2)$ on the disc of radius $C_k$; so passing from the plane to $M_{\mathsf H}$ changes the rows considered below by $o(1)$ as $\mathsf H\to\infty$, for fixed $k$.

Let $|u_2(x)|\le W$ and $\dist(x,\mathcal W)\ge4Q$. On the disc of radius $\min\{\dist(x,\mathcal W)-2Q,\frac W{16}\}$ the sets $X^\sharp$, $X''$ and $X_{\mathsf t}$ coincide, by \cref{lem:p2-patch}(a) and the proof of (b). So $w_x(X^\sharp)\le w_x(X_{\mathsf t})+C(1+\dist(x,\mathcal W))^{2-p}+CW^{2-p}+o(1)$ by \cref{lem:p2-cut}(b). All sites of $X_{\mathsf t}$ in $[0,L)\times[-W,W]$ are such points, except for at most $C(W+1)$ of them, and the rows are bounded. Let $W<|u_2(x)|\le2W$ and $\dist(x,\mathcal W)\ge4Q$. On the disc with the same radius the sites of $X^\sharp$ are the points of $\{G_\pm\in\Lambda\}$. This holds also where the disc reaches above the column: it meets no core of another column $\mathsf K_{\mathsf t'}$. Indeed, such a point has a height below $\frac74W_{\mathsf t'}$ and is within $\frac W{16}$ of $x$, whose height is larger than $W$; so $W\le\frac{28}{15}W_{\mathsf t'}+o(1)$, both heights are at most $\frac{28}{15}W_{\mathsf t'}+o(1)<2W_{\mathsf t'}$, and the segment between the two points would meet a lateral wall. So $X''=X^{\rm pre}=\{F_\pm\in\Lambda\}$ there. By \eqref{eq:p2-labelrow} and \eqref{eq:p2-boxG}
\[
 |w_x(X^\sharp)|\le C\Big(\gamma+\vartheta^2+\frac\vartheta W+\frac1{W^2}+(1+\dist(x,\mathcal W))^{2-p}+W^{2-p}\Big)+o(1),
\]
and there are at most $CLW$ such sites. With $\vartheta(L+W)\le\frac1k$ the rows of the column add up to at most
\[
 L\,C(X_{\mathsf t};L,W)+C(W+1)+CLW^{3-p}+C\frac LW+C\frac1k+C_k^3(\gamma+o(1))\ \le\ L\Big(G_\Phi(A_-,A_+)+\frac Ck\Big),
\]
if $\gamma\le C_k^{-4}$ and $\mathsf H$ is large, since $k\le W\le L/k$ and $p>4$. By \ref{it:p2-B} the classes $\mathsf c^\pm(y)$ at almost every $y\in\mathcal S\cap\mathsf K_{\mathsf t}$ are within $\gamma$ of those of $A_\pm$, and $\nu(y)$ makes an angle of $o(1)$ with the second axis; so, if $\gamma$ is small enough, depending on $k$, \cref{prop:p2-G} gives $L\,G_\Phi(A_-,A_+)\le\mathsf H\int_{\mathcal S\cap\mathsf K_{\mathsf t}}G_\Phi(\mathsf c^-,\mathsf c^+,\nu)\,\dd\HH^1+\frac Lk+o(1)$. Adding over $\mathsf t$, with $\sum_{\mathsf t}L_{\mathsf t}\le C_{\mathcal S}\mathsf H$ and $G_\Phi\ge0$, we obtain (c).
\end{proof}

\subsection{Leaf maps and corrections}\label{sec:p2-leaves}
\begin{lemma}[Leaf maps \stR]\label{lem:p2-leafmap}
For $c\in M$ and a positively oriented orthonormal frame $\mathsf f$ at $c$ let $u$ be the normal coordinates of the metric $g$ at $c$ in this frame and
\[
 \Psi_{c,\mathsf f}=V\circ u,\qquad V(u)=\Big(u_1,\int_0^{u_2}\sqrt{\det g}\,(u_1,t)\,\dd t\Big),
\]
on the geodesic ball of radius $r_M$ about $c$. If $r_M$ is small, the following holds in the metric $g$ for $0<\rho\le r_M/2$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\Psi_{c,\mathsf f}$ is a diffeomorphism onto its image, $\Psi_{c,\mathsf f}(c)=0$, it maps the Riemannian area to the Lebesgue measure, and it changes the distances on the ball of radius $\rho$ about $c$ by factors in $[1-C\rho^2,1+C\rho^2]$.
\item Let $x$ be within $\rho$ of $c$, $\mathsf e$ an orthonormal frame at $x$ and $\mathsf f_x$ the parallel transport of $\mathsf f$ from $c$ to $x$ along the geodesic, or along the coordinate segment of a chart whose domain contains the coordinate disc of radius $2\rho$ about $c$. The map $\mathsf G(v)=\Psi_{c,\mathsf f}(\exp_x(\mathsf ev))$ satisfies $|D\mathsf G(0)-\mathsf f_x^{-1}\mathsf e|\le C\rho^2$ and $|D^2\mathsf G(v)|\le C\rho$ for $|v|\le\rho$.
\end{enumerate}
\end{lemma}
\begin{proof}
In normal coordinates $g(u)=I+O(|u|^2)$ with bounds for all derivatives that are uniform in $(c,\mathsf f)$; so $DV(u)=I+O(|u|^2)$, $D^2V(u)=O(|u|)$, and $\det DV=\sqrt{\det g}$. This gives (a). (b) The map $(c,\mathsf f,x,\mathsf e,v)\mapsto\mathsf G(v)$ is smooth on a compact set. For $x=c$ it is $V(\mathsf f^{-1}\mathsf ev)$, with a second derivative $O(|v|)$; hence $|D^2\mathsf G(v)|\le C(\dist(x,c)+|v|)$. In the coordinates $u$ the frame that is parallel along the rays from $c$ is $I+O(|u|^2)$, because the Christoffel symbols are $O(|u|)$; so $D\Psi_{c,\mathsf f}(x)\mathsf f_x=I+O(\rho^2)$ for the transport along the geodesic, and the transport along the coordinate segment differs from it by the holonomy of a loop of length at most $C\rho$, which is within $C\rho^2$ of the identity by \cref{lem:hol}(a),(b).
\end{proof}
Fix a regular coarse structure, and a representative of the class $\mathsf b_Z$ for each coarse square. For large $N$ let $m=m(N)$ be the integer with
\[
 \mathsf s=\mathsf s_m=r2^{-m}\in\big[\mathsf a^{3/10},2\mathsf a^{3/10}\big),\qquad\text{so that}\quad\mathsf a\le\mathsf s^{10/3},\quad\mathsf s^3\mathsf H\ge\mathsf H^{1/10}.
\]
The leaves are those of level $m$, taken half-open, as products of intervals closed below and open above in the coordinates. There are at most $4A/\mathsf s^2$ leaves, and at most $4A/\mathsf v^2$ squares of side $\mathsf v$ in the trees, for $\mathsf v\in\{\mathsf s,2\mathsf s,\dots,r\}$. For a leaf $\lambda$ with the centre $c_\lambda$ and the tree frame $\mathsf f_\lambda$ let
\[
 F_\lambda=\mathsf H\,\Psi_{c_\lambda,\mathsf f_\lambda}\qquad\text{on the ball of radius $8\mathsf s$ about $c_\lambda$ in the metric $g$}.
\]
It maps the area of $M_{\mathsf H}$ to the Lebesgue measure. By \cref{lem:p2-leafmap}, in normal coordinates $v$ of $M_{\mathsf H}$ at a point $x$ within $4\mathsf s$ of $c_\lambda$ in the metric $g$, in an orthonormal frame $\mathsf e$, and for $|v|\le4\mathsf{sH}$,
\begin{equation}\label{eq:p2-leafbounds}
 \big|D_vF_\lambda-(\mathsf f^m_\lambda(x))^{-1}\mathsf e\big|\le C\mathsf s^2,\qquad|D_v^2F_\lambda|\le C\,\frac{\mathsf s}{\mathsf H},\qquad\det D_vF_\lambda(0)=1,
\end{equation}
where $\mathsf f^m_\lambda=P_{c_\lambda\to\,\cdot}\,\mathsf f_\lambda$. The proof of \eqref{eq:p2-tree} applies to these frames in a neighbourhood of the leaves: if $\mathsf v$ is the side of the smallest square of the tree that contains the leaves $\lambda$ and $\lambda'$ of one coarse square, and $x$ is within $4\mathsf s$ of both centres, then $|\mathsf f^m_\lambda(x)-\mathsf f^m_{\lambda'}(x)|\le CK\mathsf v^2$, and
\begin{equation}\label{eq:p2-leafdiff}
 |D_v(F_\lambda-F_{\lambda'})|\le C\mathsf v^2,\qquad|D_v^2(F_\lambda-F_{\lambda'})|\le C\,\frac{\mathsf s}{\mathsf H}\qquad(|v|\le4\mathsf{sH}).
\end{equation}

\emph{Corrections.} Let $\Gamma$ be a fine side, orthogonal to the $j$-th axis of its chart, between the leaves $\lambda^-$ and $\lambda^+$ of one coarse square, $\lambda^+$ on the side of increasing $y_j$. Its \emph{scale} $\mathsf v=\mathsf v(\Gamma)\in\{2\mathsf s,4\mathsf s,\dots,r\}$ is the side of the smallest square of the tree that contains both leaves. Let
\[
 \mathsf n=\mathsf n_\Gamma=\lceil\mathsf{sH}\,\mathsf v^2\rceil,\qquad\mathsf l=\mathsf l_\Gamma=\frac{\mathsf{sH}}{\mathsf n}\in\Big[\frac1{2\mathsf v^2},\frac1{\mathsf v^2}\Big],
\]
which is possible because $\mathsf{sH}\,\mathsf v^2\ge\mathsf s^3\mathsf H\ge1$. In the coordinates $\mathsf Hy$ the side has the length $\mathsf{sH}$; it is divided into $\mathsf n$ \emph{tiles} of length $\mathsf l$. Let $\mathfrak L_\iota$ be the set of the end points of the tiles of all fine sides of the coarse squares of the region $R_\iota$, the \emph{cores} of this region; it contains the corners of its leaves that lie in the interiors of its coarse squares. The coarse squares of a region reach beyond it, and the grids of different regions are unrelated; so we also use the set
\[
 \mathfrak L=\bigcup_\iota\big(\mathfrak L_\iota\cap R_\iota\big).
\] On $\lambda^+$ we use the coordinates $(t,n)$, where $n\in[0,\mathsf{sH})$ is the $j$-th coordinate and $t\in[0,\mathsf{sH})$ the other one, in contact units and measured from the side and from its end. Let $\Delta_\Gamma=F_{\lambda^-}-F_{\lambda^+}$; let $\mathsf p_\Gamma$ be the function on the side which on each open tile is a point of $\Lambda$ nearest to the value of $\Delta_\Gamma$ at its centre; and with $\varrho_n$ and $\xi$ as in \cref{sec:p2-strip} let $\mathsf p_{\Gamma,n}=\mathsf p_\Gamma*\varrho_n$ and
\[
 \Xi_\Gamma(t,n)=\xi\Big(\frac n{\mathsf l}\Big)\,\xi\Big(\frac nt\Big)\,\xi\Big(\frac n{\mathsf{sH}-t}\Big)\quad(0<t<\mathsf{sH},\ 0<n<\mathsf{sH}),\qquad\Xi_\Gamma=0\ \text{ elsewhere on }\lambda^+ .
\]
On the support of $\Xi_\Gamma$ we have $n\le\mathsf l/16$ and $n\le\frac1{16}\min\{t,\mathsf{sH}-t\}$, so $\mathsf p_{\Gamma,n}(t)$ is defined there. The \emph{corrected leaf map} is
\[
 \hat F_\lambda=F_\lambda+\sum_\Gamma\Xi_\Gamma\,(\Delta_\Gamma-\mathsf p_{\Gamma,n}),
\]
the sum over the at most two fine sides $\Gamma$ with $\lambda=\lambda^+(\Gamma)$; on the open tiles of these sides it is defined by continuity, $\hat F_\lambda=F_{\lambda^-}-\mathsf p_\Gamma$. The supports of the two terms are disjoint, because the height over each side is the distance from the end of the other. Let
\[
 X^{\rm pre}=\big\{x\notin\mathfrak L\cup\mathcal S:\ x\text{ lies in a cell, in the leaf }\lambda\text{ of its coarse square, and }\hat F_\lambda(x)\in\Lambda\big\},
\]
and let $\mathsf D_{\rm f}(x)=\min\{\dist(x,\mathfrak L_\iota),\mathsf{sH}\}$ for $x\in R_\iota$, and $\mathsf d_{\rm c}(x)=\dist(x,\mathcal S)$, in contact units. A path from $x\in R_\iota$ to a point of $\mathfrak L_\iota\setminus\mathfrak L$ leaves $R_\iota$ and meets $\mathcal S$; hence
\begin{equation}\label{eq:p2-owncores}
 \mathsf D_{\rm f}(x)\ge\min\{\dist(x,\mathfrak L),\,\mathsf d_{\rm c}(x),\,\mathsf{sH}\}.
\end{equation}
\begin{lemma}[One map \stR]\label{lem:p2-onemap}
For large $N$ the following holds. Let $x\in M\setminus\mathcal S$ and $0<\rho\le\frac1{16}\min\{\mathsf D_{\rm f}(x),\mathsf d_{\rm c}(x)\}$. All leaves, fine sides and cores are those of the region that contains $x$. There is a map $\mathsf G$ of class $C^2$ on the disc $B(x,\rho)$ with values in $\R^2$ such that:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the points of $X^{\rm pre}$ in the disc are exactly its points with $\mathsf G\in\Lambda$;
\item in normal coordinates $v$ at $x$, for a rotation $O$,
\[
 |D_v\mathsf G-O|\le C\big(\mathsf s^2+\mathsf D_{\rm f}(x)^{-1}\big),\qquad|D_v^2\mathsf G|\le C\Big(\frac{\mathsf s}{\mathsf H}+\mathsf D_{\rm f}(x)^{-2}\Big);
\]
\item $\det D_v\mathsf G(0)=1$ if $x$ lies in the support of no function $\Xi_\Gamma$, and $|\det D_v\mathsf G(0)-1|\le C\,\mathsf D_{\rm f}(x)^{-1}$ otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\mathsf D=\mathsf D_{\rm f}(x)$. The disc $B(x,16\rho)$ does not meet $\mathcal S$; so it lies in one cell and in the interior of the coarse square $Z$ of this cell. We use the coordinates $\mathsf Hy$ of its chart; coordinate lengths differ from lengths in $M_{\mathsf H}$ by factors of at most $\sqrt2$. Let $\mathsf B$ be the coordinate disc of radius $2\rho$ about $x$; then $B(x,\rho)\subset\mathsf B\subset B(x,3\rho)$. A \emph{leaf line} is a coordinate line that contains sides of leaves of $Z$. A corner of a leaf in the interior of $Z$ belongs to $\mathfrak L_\iota$, where $R_\iota$ is the region of $x$; hence
\begin{equation}\label{eq:p2-nocorner}
 \text{no core and no corner of a leaf lies within the coordinate distance $11\rho$ of $x$.}
\end{equation}

\emph{$\mathsf B$ meets at most one leaf line.} Two parallel leaf lines have distance at least $\mathsf{sH}\ge16\rho$, and two orthogonal ones that meet $\mathsf B$ intersect in a corner within $2\sqrt2\,\rho$ of $x$, against \eqref{eq:p2-nocorner}.

\emph{At most one correction is active on $\mathsf B$; and if $\mathsf B$ meets a leaf line $\Pi$ and the support of $\Xi_{\Gamma}$, then $\Gamma\subset\Pi$.} Let $y'\in\mathsf B$ lie in the support of $\Xi_{\Gamma}$, with the coordinates $(t,n)$ of the leaf $\lambda=\lambda^+(\Gamma)$. If $\mathsf B$ met one of the two leaf lines through the ends of $\Gamma$ that are orthogonal to $\Gamma$, then $\min\{t,\mathsf{sH}-t\}<4\rho$ and $n<\rho/4$, and a corner would lie within $7\rho$ of $x$. Let $\Pi$ be a leaf line that meets $\mathsf B$. As $\mathsf B$ is convex, contains the point $y'$ of the leaf $\lambda$ and meets no other leaf line, $\Pi$ contains a side of $\lambda$, and by what was just said this side is $\Gamma$ or the opposite one. The second is impossible, since $n\le\mathsf{sH}/16$ on the support, while the points of $\mathsf B$ are within $4\rho\le\mathsf{sH}/4$ of $\Pi$. Suppose now that $\mathsf B$ meets the supports for two different sides $\Gamma$, $\Gamma'$, at the points $y'$ and $y''$. If the two leaves $\lambda^+(\Gamma)$ and $\lambda^+(\Gamma')$ are different, $\mathsf B$ meets a leaf line $\Pi$ which separates them, both sides lie in $\Pi$, and both leaves lie on the side of $\Pi$ of the increasing coordinate; this is a contradiction. If the leaves are equal, the sides are orthogonal; let $n$ and $n'$ be the heights over them. Then $n\le n'/16$ at $y'$ and $n'\le n/16$ at $y''$, and both functions vary by at most $4\rho$ on $\mathsf B$; so $n(y'')\le n(y')+4\rho\le\frac1{16}(n'(y'')+4\rho)+4\rho\le\frac1{256}n(y'')+\frac{17}4\rho$, which gives $n(y'')\le5\rho$ and $n'(y'')\le\rho$, and a corner lies within $8\rho$ of $x$, again a contradiction.

\emph{The map.} If $\mathsf B$ meets no leaf line, it lies in one leaf $\lambda$, and we put $\mathsf G=\hat F_\lambda$. Otherwise it meets one leaf line $\Pi$ in an open segment, which contains no core, hence lies in the interior of one tile $\mathsf z$ of a fine side $\Gamma\subset\Pi$ between leaves $\lambda^\pm$; we put
\[
 \mathsf G=\hat F_{\lambda^+}\ \text{ on }\mathsf B\cap\lambda^+,\qquad\mathsf G=F_{\lambda^-}-\mathsf p_\Gamma(\mathsf z)\ \text{ on }\mathsf B\cap\lambda^- .
\]
By the preceding step no correction of $\lambda^-$ is active on $\mathsf B$, and $\hat F_{\lambda^+}=F_{\lambda^+}+\Xi_\Gamma(\Delta_\Gamma-\mathsf p_{\Gamma,n})$. Every point of the segment has a neighbourhood in which, for $n>0$, $\Xi_\Gamma=1$ and $\mathsf p_{\Gamma,n}=\mathsf p_\Gamma(\mathsf z)$, so that $\hat F_{\lambda^+}=F_{\lambda^-}-\mathsf p_\Gamma(\mathsf z)$ there. So $\mathsf G$ is of class $C^2$, and (i) holds because $\mathsf p_\Gamma(\mathsf z)\in\Lambda$.

\emph{The bounds.} Let $y\in\mathsf B$ lie in the support of $\Xi_\Gamma$. Then $\dist(y,\mathfrak L_\iota)\ge\frac{13}{16}\mathsf D$. By \eqref{eq:p2-leafdiff} the map $\Delta_\Gamma$ varies by at most $C\mathsf v^2\mathsf l\le C$ over adjacent tiles and the height $\mathsf l/16$, so $|\Delta_\Gamma-\mathsf p_{\Gamma,n}|\le C$. If $\mathsf p_{\Gamma,n}$ is not constant near $y$, a core of $\Gamma$ lies within $2n$ of $y$; so $n\ge c\mathsf D$, and \eqref{eq:p2-pmoll}, whose proof applies, bounds the first and second derivatives of $\mathsf p_{\Gamma,n}$ by $C/\mathsf D$ and $C/\mathsf D^2$. The ends of the tile below $y$ are within $2\mathsf l$ of $y$, so $\mathsf l\ge c\mathsf D$, and the derivatives of $\xi(n/\mathsf l)$ have the same bounds. The derivatives of $\xi(n/t)$ are supported where $16n\le t\le32n$; there the end of $\Gamma$ is within $2t$ of $y$, so $t\ge c\mathsf D$, and the derivatives are at most $C/t$ and $C/t^2$; the same holds for $\mathsf{sH}-t$. Finally $|D\Delta_\Gamma|\le C\mathsf v^2\le C/\mathsf l\le C/\mathsf D$ and $|D^2\Delta_\Gamma|\le C\mathsf s/\mathsf H+C\mathsf v^2/\mathsf H$ in the coordinates $\mathsf Hy$. The change from these coordinates to the normal coordinates $v$ has bounded first derivatives and second derivatives $O(1/\mathsf H)$, and $\mathsf D\le\mathsf{sH}$. Hence the correction $\mathsf c=\Xi_\Gamma(\Delta_\Gamma-\mathsf p_{\Gamma,n})$ satisfies $|D_v\mathsf c|\le C/\mathsf D$ and $|D_v^2\mathsf c|\le C(\mathsf D^{-2}+\mathsf s/\mathsf H)$. With \eqref{eq:p2-leafbounds} this proves (ii) if $\mathsf B$ lies in one leaf. If $\mathsf B$ meets $\Pi$, the differentials of $F_{\lambda^-}$ and $F_{\lambda^+}$ differ by at most $C\mathsf v^2\le C/\mathsf l\le C/\mathsf D$ on $\mathsf B$, since $\mathsf B\cap\Pi$ lies in a tile and $x$ is within $2\rho$ of it; this gives (ii) in general. (iii) If $x$ lies in no support, $D_v\mathsf G(0)=D_vF_\lambda(0)$ for the leaf $\lambda$ of $x$; otherwise the two matrices differ by $D_v\mathsf c(0)$. Now use \eqref{eq:p2-leafbounds}.
\end{proof}
\begin{lemma}[Sums over the cores \stR]\label{lem:p2-coresums}
For a set $Y\subset M_{\mathsf H}\setminus\mathcal S$ with separation at least $q$ and for large $N$
\begin{gather*}
 \#\mathfrak L\le\sum_\iota\#\mathfrak L_\iota\le C\,r\,\mathsf H,\qquad\sum_{y\in Y,\ \mathsf D_{\rm f}(y)\ge1}\mathsf D_{\rm f}(y)^{-2}\le C\,\mathsf H\,r\log\frac er+C\mathsf s^{-2},\\
 \sum_\iota\sum_\Gamma\ \sum_{y\in Y\cap R_\iota\cap\supp\Xi_\Gamma,\ \mathsf D_{\rm f}(y)\ge1}\mathsf D_{\rm f}(y)^{-1}\le C\,\frac{\mathsf H}{\mathsf s} ,
\end{gather*}
where in the last sum $\Gamma$ runs through the fine sides of the coarse squares of $R_\iota$.
\end{lemma}
\begin{proof}
The fine sides of scale $\mathsf v$ lie on the two central lines of the squares of side $\mathsf v$ of the trees; there are at most $4A\mathsf v^{-2}\cdot2\mathsf v/\mathsf s=8A/(\mathsf{vs})$ of them, with $\mathsf n_\Gamma\le2\mathsf{sH}\,\mathsf v^2$ tiles of length $\mathsf l_\Gamma\le\mathsf v^{-2}$ each. So
\[
 \sum_\Gamma\mathsf n_\Gamma(1+\log\mathsf l_\Gamma)\le C\mathsf H\sum_{\mathsf v}\mathsf v\Big(1+\log\frac1{\mathsf v^2}\Big)\le C\,\mathsf H\,r\log\frac er ,
\]
the sum over the dyadic numbers $\mathsf v\le r$, and in the same way $\sum_\iota\#\mathfrak L_\iota\le2\sum_\Gamma\mathsf n_\Gamma\le C\mathsf Hr$. For a fine side and a number $D\ge1$ at most $C\mathsf n_\Gamma D^2$ points of $Y$ lie within $D$ of the cores of $\Gamma$ if $D\le\mathsf l_\Gamma$, and at most $C(\mathsf{sH}+D)D$ in general. Summing $D^{-2}$ times these numbers over the dyadic $D\le\mathsf{sH}$ we get at most $C\mathsf n_\Gamma(1+\log\mathsf l_\Gamma)+C\mathsf{sH}/\mathsf l_\Gamma+C\log(\mathsf{sH}/\mathsf l_\Gamma)\le C\mathsf n_\Gamma(1+\log\mathsf l_\Gamma)$ for each side. The points with $\mathsf D_{\rm f}(y)=\mathsf{sH}$ contribute at most $C\mathsf H^2(\mathsf{sH})^{-2}$. This proves the second inequality.

Let $y\in R_\iota$ lie in the support of $\Xi_\Gamma$, for a fine side $\Gamma$ of $R_\iota$, with the coordinates $(t,n)$, and let $D$ be its coordinate distance from the nearest end of the tile below it; $D\le\mathsf l_\Gamma$. The cores on $\Gamma$ have distance at least $D$ from $y$. All other points of $\mathfrak L_\iota$ lie on the leaf lines through the ends of $\Gamma$ that are orthogonal to it, or beyond them, or on lines parallel to $\Gamma$ at distance at least $\mathsf{sH}$ from $\Gamma$; their distance from $y$ is at least $\min\{t,\mathsf{sH}-t,\frac{15}{16}\mathsf{sH}\}\ge\frac12D$, since $D\le(\min\{t,\mathsf{sH}-t\}^2+n^2)^{1/2}$ and $n\le\frac1{16}\min\{t,\mathsf{sH}-t\}$. So $\mathsf D_{\rm f}(y)\ge cD$, and the sum over the points of $Y$ over one tile is at most $C\sum_{D\le\mathsf l_\Gamma}D\cdot D^{-1}\le C\mathsf l_\Gamma$, over the dyadic $D$. The points over $\Gamma$ contribute at most $C\mathsf n_\Gamma\mathsf l_\Gamma=C\mathsf{sH}$, and there are at most $8A/\mathsf s^2$ fine sides.
\end{proof}

\subsection{The configuration, its energy and its number of points}\label{sec:p2-config}
\begin{proof}[Proof of \cref{thm:p2-recovery}]
Let $U\in\mathcal U$. We show: \emph{for every regular coarse structure $\mathfrak S$ and every $\epsilon>0$ there are for all large $N$ sets of exactly $N$ points, with spacing bounds $q_\sharp$, $Q_\sharp$ that do not depend on $\mathfrak S$ and $\epsilon$, and with}
\begin{equation}\label{eq:p2-recgoal}
 \mathsf a\sum_iw_i\ \le\ \int_{\mathcal S}G_\Phi(\mathsf c^-,\mathsf c^+,\nu)\,\dd\HH^1+C\,r\log\frac er+\epsilon ,
\end{equation}
\emph{where $C$ does not depend on $\mathfrak S$ and $\epsilon$.} This implies the theorem: take the structures of \cref{lem:p2-gridfield} for $O=M$ and $\epsilon=1/j$ and let $j=j(N)\to\infty$ slowly; for sets of exactly $N$ points $\mathsf a\sum_iw_i=(E_N-NZ^\triangle_\Phi)/\mathsf H$ by \eqref{eq:p2-sumw}.

\emph{The label maps along $\mathcal S$.} The set $X^{\rm pre}$ is labelled along $\mathcal S$ with the classes $\mathsf c^\pm$ in the sense of \ref{it:p2-B}. Let $t\ge1$ and $\gamma>0$ be given. Let $\mathcal E$ be the set of the points of $\mathcal S$ whose distance from $\mathcal P_m$ is at most $t+1+\mathsf s^{-2}$, and of the points within a distance $\delta$ in the metric $g$ of the finite set $\mathcal S\setminus\mathcal S_{\rm reg}$, where $\delta$ is so small that the latter have length at most $\gamma/3$. A point within the distance one of the first set is within $(t+2+\mathsf s^{-2})\mathsf a\le(t+2)\mathsf s^{10/3}+\mathsf s^{4/3}$ of $\mathcal P_m$ in the metric $g$; so by \textup{(R2)} the condition on $\mathcal E$ holds for large $N$. Let $x\in\mathcal S_{\rm reg}\setminus\mathcal E$. For large $N$ the disc $B(x,t)$ is divided by $\mathcal S$ into two connected parts $D^\pm$; each of them lies in one cell, and it does not meet $\mathcal P_m$; so it lies in one leaf $\lambda^\pm$. The supports of the corrections lie within $\sqrt2\,\mathsf l/16<\mathsf s^{-2}$ of the fine sides, so $X^{\rm pre}=\{F_{\lambda^\pm}\in\Lambda\}$ on $D^\pm$. The maps $F_\pm=F_{\lambda^\pm}$ are defined on the whole disc, and by \eqref{eq:p2-leafbounds} they satisfy the bounds of \ref{it:p2-B} for large $N$, with the rotations $A_\pm=\mathsf e^{-1}\mathsf f^m_{\lambda^\pm}(x)$, whose classes are $\mathsf c^m_Z(x)$ for the two adjacent coarse squares. By \eqref{eq:p2-tree}, and because the frames $\mathsf f^m_{\lambda^\pm}$ are parallel along segments from the centres of the leaves, these classes, transported from $x$, are within $C(\mathsf s^2+t\mathsf a)$ of $\mathsf c^\pm(y)$ for almost every $y\in\mathcal S\cap B(x,t)$.

\emph{The set $X^\sharp$.} Let $k$ be a large integer. \Cref{lem:p2-boxes} provides the columns $\mathsf K_{\mathsf t}$ and the set $X''$. Let
\[
 \mathcal W=\mathfrak L\cup\mathcal S^{\rm unc}\cup\bigcup_{\mathsf t}\mathsf W_{\mathsf t}.
\]
The boxes are placed at points outside $\mathcal E$ for $t=C_k$; so for large $N$ the cores have distance at least $\mathsf s^{-2}\ge4W_{\mathsf t}$ from the columns, and $\mathcal W$ is a set as in \cref{lem:p2-boxes}(c). Let $q=\frac12q_*$, $Q_1=2Q_*$ and $Q\ge32Q_1$ a constant, chosen depending on the constant $C$ of \cref{lem:p2-onemap}(ii). \emph{$X''$ satisfies the hypothesis of \cref{lem:p2-patch} if $k\ge16Q$ and $N$ is large.} Let $\dist(u,\mathcal W)\ge Q$. If the disc $\overline B(u,Q_1)$ meets a core of a column, the assertion follows from \cref{lem:p2-boxes}(b), since distances in the coordinates of the column and in $M_{\mathsf H}$ differ by factors $1+o(1)$. Otherwise $X''=X^{\rm pre}$ on this disc. A shortest path from $u$ to $\mathcal S$ ends in $\mathcal S^{\rm unc}$, or it ends in a column and enters it through a lateral wall, or through the top or the bottom, or it starts in the column; in the last two cases its length is at least $W_{\mathsf t}-1$, because in the last case $|u_2(u)|\ge\frac74W_{\mathsf t}$. So $\mathsf d_{\rm c}(u)\ge Q$, and $\mathsf D_{\rm f}(u)\ge Q$ by \eqref{eq:p2-owncores}. By \cref{lem:p2-onemap} with $\rho=\frac Q{16}\ge2Q_1$ the set $X^{\rm pre}$ is given on the disc of this radius by a map $\mathsf G$, which is a label map if $Q$ and $N$ are large; this gives the separation $\frac9{10}$ and the covering radius $\frac7{10}$. Let $X^\sharp$ be the set of \cref{lem:p2-patch}; it has separation at least $\frac12q_*$ and covering radius at most $2Q$. By \cref{lem:p2-boxes}(a), \cref{lem:p2-coresums} and \cref{lem:p2-patch}(c),
\begin{equation}\label{eq:p2-wallsum}
 \#\{x\in X^\sharp:\dist(x,\mathcal W)\le4Q\}+\sum_{x\in X^\sharp}(1+\dist(x,\mathcal W))^{2-p}\ \le\ C\,r\,\mathsf H+C\,C_{\mathfrak S}\,\frac{\mathsf H}k .
\end{equation}

\emph{Rows outside the columns.} Let $x\in X^\sharp$ lie outside all columns, with $\mathsf d(x):=\dist(x,\mathcal W)\ge64Q$. As above, $\mathsf d_{\rm c}(x)\ge\min\{\mathsf d(x),2W_{\mathsf t}-1\}$, where the second number is to be read for the column that contains the nearest point of $\mathcal S$; and $\mathsf D_{\rm f}(x)\ge\min\{\mathsf d(x),\mathsf d_{\rm c}(x),\mathsf{sH}\}$ by \eqref{eq:p2-owncores}. Let $\rho=\frac1{32}\min\{\mathsf D_{\rm f}(x),\mathsf d_{\rm c}(x),\mathsf d(x)\}\ge1$. The disc $B(x,\rho)$ meets no core $\mathsf K^\circ_{\mathsf t}$: it does not meet the lateral walls, so otherwise $|u_2(x)|>2W_{\mathsf t}$ and $\rho\ge\frac14W_{\mathsf t}$, while $\mathsf d_{\rm c}(x)\le\frac74W_{\mathsf t}+\rho+1$ would give $\rho\le\frac1{16}W_{\mathsf t}$. So $X^\sharp=X''=X^{\rm pre}$ on this disc, and by \cref{lem:p2-onemap} and \eqref{eq:p2-labelrow}
\[
 |w_x(X^\sharp)|\le C\Big(\mathsf s^4+\frac{\mathsf s}{\mathsf H}+\mathsf H^{-2}+\mathsf D_{\rm f}(x)^{-2}+\mathsf d(x)^{2-p}+\mathsf d_{\rm c}(x)^{2-p}\Big),
\]
as $p>4$. There are at most $C\mathsf H^2$ sites, and $\mathsf H^2\mathsf s^4+\mathsf{Hs}\le C(\mathsf H^{4/5}+\mathsf H^{7/10})$. The last term is at most $C\mathsf d(x)^{2-p}$ or occurs with $\mathsf d_{\rm c}(x)\ge k$; at most $C_{\mathfrak S}\mathsf HD$ sites lie within $D$ of $\mathcal S$, for $1\le D\le\mathsf H$, so in the second case these terms add up to at most $C_{\mathfrak S}\mathsf H\sum_{D\ge k}D^{3-p}\le C_{\mathfrak S}\mathsf Hk^{3-p}$, up to $O(1)$. With \cref{lem:p2-coresums}, with \eqref{eq:p2-wallsum} for these terms and for the sites with $\mathsf d(x)<64Q$, whose rows are bounded and whose number has the same bound, and with \cref{lem:p2-boxes}(c) for the columns, we get for all large $N$
\begin{equation}\label{eq:p2-recsharp}
 \mathsf a\sum_{x\in X^\sharp}w_x(X^\sharp)\ \le\ \int_{\mathcal S}G_\Phi(\mathsf c^-,\mathsf c^+,\nu)\,\dd\HH^1+C\,r\log\frac er+\frac{C_{\mathfrak S}}k .
\end{equation}

\emph{The number of points of $X^\sharp$.} The Voronoi cells of $X^\sharp$ have the total area $\mathsf H^2A=b_\triangle N$. So
\[
 b_\triangle\,|\#X^\sharp-N|\le\sum_{x\in X^\sharp}\big||V_x|-b_\triangle\big| .
\]
For a site as in the last step with $\rho\ge8Q$ the cell is determined by the sites in $B(x,\rho)$, and by the proof of \cref{lem:p2-novariation} its area differs from $b_\triangle/\det D_v\mathsf G(0)$ by at most $C(\mathsf s/\mathsf H+\mathsf H^{-2}+\mathsf D_{\rm f}(x)^{-2})$. By \cref{lem:p2-onemap}(iii) and \cref{lem:p2-coresums} these sites contribute at most $C\mathsf H/\mathsf s+C\mathsf H$. The cells of the other sites have bounded areas, and by \eqref{eq:p2-wallsum}, and since at most $C_{\mathfrak S}C_k\mathsf H$ sites lie in the columns or within $256Q$ of $\mathcal S$, there are at most $C_{\mathfrak S,k}\mathsf H$ of them. As $\mathsf s\to0$, for large $N$
\begin{equation}\label{eq:p2-count}
 |\#X^\sharp-N|\le C_1\frac{\mathsf H}{\mathsf s}\le C_1\mathsf H^{13/10},
\end{equation}
with a constant $C_1$ that does not depend on $\mathfrak S$ and $k$.

\emph{Exactly $N$ points.} Choose $\mathsf n_{\rm c}=\lfloor\mathsf H^{1/4}\rfloor$ leaves $\lambda$ which lie in cells and have distance at least $\mathsf s$ from $\mathcal S$ in the metric $g$; there are at least $c\mathsf s^{-2}-C_{\mathfrak S}\mathsf s^{-1}\ge c\mathsf H^{3/5}/8$ such leaves. Let $\mathsf Q_\lambda$ be the concentric coordinate square of side $\mathsf s/2$. In a neighbourhood of radius $\frac1{12}\mathsf s$ of $\mathsf Q_\lambda$, in the metric $g$, there are no points of the supports of corrections, which lie within $C\mathsf{as}^{-2}\le C\mathsf s^{4/3}$ of the boundary of the leaf, and no points of $\mathcal W$, because this neighbourhood lies in the interior of the leaf and in one region, whose cores lie on the boundaries of its leaves; so $X^\sharp=\{F_\lambda\in\Lambda\}$ there. Let
\[
 \mathsf V=\frac1{b_\triangle}\sum_\lambda|\mathsf Q_\lambda|,\qquad\mathsf S=\mathsf n_{\rm c}\,\mathsf{sH},\qquad c\,\mathsf H^{33/20}\le\mathsf V\le C\,\mathsf H^{33/20},\qquad\mathsf S\le2\mathsf H^{19/20},
\]
with the areas in $M_{\mathsf H}$. For $\varsigma\in[\frac12,2]$ let $X''_\varsigma$ consist of the points of $X^\sharp$ outside the squares $\mathsf Q_\lambda$ and of the points of these squares with $F_\lambda\in\varsigma\Lambda$, let $\mathcal W'=\bigcup_\lambda\partial\mathsf Q_\lambda$, and let $Y_\varsigma$ be the set that \cref{lem:p2-patch} provides, with the numbers $\frac14q_*$, $2Q+1$ and $2Q+2$ in the place of $q$, $Q_1$, $Q$; its hypothesis holds for large $N$. As $F_\lambda$ preserves the area and maps $\partial\mathsf Q_\lambda$ to a curve of length at most $C\mathsf{sH}$, the numbers of the points with $F_\lambda\in\Lambda$ and with $F_\lambda\in\varsigma\Lambda$ in $\mathsf Q_\lambda$ differ from $|\mathsf Q_\lambda|/b_\triangle$ and from $\varsigma^{-2}|\mathsf Q_\lambda|/b_\triangle$ by at most $C\mathsf{sH}$. So with a constant $C_2$
\[
 \#Y_\varsigma=\#X^\sharp+(\varsigma^{-2}-1)\mathsf V+\mathsf e_\varsigma,\qquad|\mathsf e_\varsigma|\le C_2\mathsf S .
\]
Let $\mathsf m=N-\#X^\sharp$ and $\varsigma=\big(1+(\mathsf m+C_2\mathsf S)/\mathsf V\big)^{-1/2}$. Then $0\le\#Y_\varsigma-N\le2C_2\mathsf S$, and $|\varsigma-1|\le C\mathsf H^{13/10-33/20}=C\mathsf H^{-7/20}$ by \eqref{eq:p2-count}. Remove $\#Y_\varsigma-N$ points of $Y_\varsigma$ in the squares, with mutual distances and distances from $\mathcal W'$ at least $64Q$; this is possible for large $N$, because $\mathsf S/\mathsf V\to0$. The remaining set $X_N$ has exactly $N$ points, separation at least $q_\sharp=\frac14q_*$ and covering radius at most $Q_\sharp=4Q+5$.

\emph{The energy of $X_N$.} The sites of $X^\sharp$ in the squares had rows of at most $C(\mathsf s^4+\mathsf s/\mathsf H+\mathsf H^{-2}+(\mathsf{sH})^{2-p})$ in absolute value. A site of $X_N$ in a square at distance $D\ge8Q$ from $\mathcal W'$ and from the removed points has the label map $\varsigma^{-1}F_\lambda$ on the disc of radius $D-8Q$, and its row is at most $C((\varsigma-1)^2+\mathsf s^4+\mathsf s/\mathsf H+\mathsf H^{-2}+(1+D)^{2-p})$ by \eqref{eq:p2-labelrow}. By \cref{lem:p2-patch}(c), applied to $\mathcal W'$ and to the removed points, the sites near them and the changes of the rows of the other sites contribute at most $C\mathsf S$. Hence
\[
 \sum_iw_i(X_N)\le\sum_{x\in X^\sharp}w_x(X^\sharp)+C\mathsf V\Big((\varsigma-1)^2+\mathsf s^4+\frac{\mathsf s}{\mathsf H}+\mathsf H^{-2}\Big)+C\mathsf S\le\sum_{x\in X^\sharp}w_x(X^\sharp)+C\,\mathsf H^{19/20}.
\]
With \eqref{eq:p2-recsharp}, for $k$ large depending on $\mathfrak S$ and $\epsilon$ and then for large $N$, this proves \eqref{eq:p2-recgoal}. The numbers $q_\sharp=\frac14q_*$ and $Q_\sharp=4Q+5$ depend on $M$ and on the bounds $q_*$, $Q_*$ of \cref{lem:p2-spacingclass}, and on $\Phi$ only through them, because the constant of \cref{lem:p2-onemap}(ii), which determines $Q$, depends only on the geometry.
\end{proof}
\checked{The scheme is that of \cite[Sect.~8, Part~R]{OKP} and of \cref{sec:p3-upper}. The exponents: $\mathsf H\mathsf s^4\to0$ and $\mathsf s\to0$ for the leaves; $\mathsf V\asymp\mathsf H^{33/20}$, $\mathsf S\asymp\mathsf H^{19/20}$ and $\mathsf V(\varsigma-1)^2\le C\mathsf H^{19/20}$ for the number of points, where the window is $\mathsf H/\mathsf s^2\ll\mathsf V\ll\mathsf H^2\mathsf s$. The energy of the corrections is $\sum_{\mathsf v}\mathsf H\,\mathsf v\log(e/\mathsf v)$, summed over the dyadic scales between $\mathsf s$ and $r$; this is the logarithm of Read and Shockley for the angle $\mathsf v^2$, whose dislocations have the distance $\mathsf v^{-2}$. The number of points is obtained from the areas of the Voronoi cells, so that no degree argument is needed.}

\section{The lower bound and the identity}\label{sec:p2-lower}
This section shows that arrangements which look like a field $U$ cost at least $\int_{J_U}G_\Phi$, and it proves \cref{thm:p2-main} for $p>4$. It corresponds to \cite[Sect.~6.3, 7, App.~A, Parts~F, V]{OKP}. The architecture is that of \cref{sec:p3-flatlower,sec:p3-complements,sec:p3-lower}: a surgery reduces a planar arrangement with a flat interface to the strip problem; a density argument gives a weighted lower bound for planar arrangements; the interface energy is lower semicontinuous at a single step; and on the surface these statements are applied in boxes of side $r=\mathsf a^{2/5}$, whose limit fields are reassembled. The local energies have no sign here; the weighted positivity of \cref{prop:p2-positivity} replaces the positive rows of Part~VI, and this makes several steps shorter.

Throughout, $p>4$ and \textup{(GM)} is assumed. For an open subset $O$ of the plane, of a flat torus or of $M$, a field $V\in\cA_2(O)$ and a Borel set $B\subset O$ let
\[
 I(V;B)=\int_{J_V\cap B}G_\Phi(V^-,V^+,\nu_V)\,\dd\HH^1\in[0,\infty] .
\]
By \cref{prop:p2-lowerlaw,prop:p2-upperlaw} and since $\omega_2$ and $\omega$ are comparable, $c\,J_\omega(V;B)\le I(V;B)\le C\,J_\omega(V;B)$, and $G_\Phi\le C$. As in \cref{sec:p3-gridfield}, $\bar\omega(t)=\omega(\min\{t,\pi\})$, a concave and subadditive function; \cref{prop:p2-G} gives
\begin{equation}\label{eq:p2-Gmod}
 \big|G_\Phi(\tilde A,\tilde B,\tilde\nu)-G_\Phi(A,B,\nu)\big|\le C\Big(\bar\omega(\dG(A,\tilde A))+\bar\omega(\dG(B,\tilde B))+\bar\omega(\angle(\nu,\tilde\nu))\Big).
\end{equation}

\subsection{Matching and surgery}\label{sec:p2-surgery}
In this subsection $X$ is a set in the plane with separation at least $q$ and covering radius at most $Q$, $\mathcal T$ is a Delaunay triangulation of $X$, and constants depend on $\Phi$, $q$ and $Q$. The metric is flat, so the microscopic orientation is constant on every regular face.
\begin{lemma}[Displaced sets \stR]\label{lem:p2-displace}
Let $\mathsf M$, $\mathsf M'$ be sets in the plane with separation at least $q$ and covering radius at most $Q$, $x\in\mathsf M$ and $D\ge4Q+4$. Let $\varphi$ be an injective map of $\mathsf M\cap B(x,D)$ into $\mathsf M'$ whose image contains $\mathsf M'\cap B(x,D-1)$ and which moves every point by at most $\varsigma\le\frac12$. Then $|w_{\varphi(x)}(\mathsf M')-w_x(\mathsf M)|\le C(\varsigma+D^{2-p})$.
\end{lemma}
\begin{proof}
The distance of a pair changes by at most $2\varsigma$; as $|\Phi'(t)|\le Ct^{-p-1}$ for $t\ge c$, the pair terms of the points in the disc change by at most $C\varsigma$ in sum, and the other ones contribute at most $CD^{2-p}$ to each row. The two cells are determined by the sites within $2Q$, and the area of a cell is a Lipschitz function of the positions of these sites, as in the proof of \cref{lem:p2-novariation}.
\end{proof}
\begin{lemma}[Matching a lattice \stR]\label{lem:p2-match}
There are constants $C_{\rm m}\ge1$ and $c_{\rm m}>0$ with the following property. Let $\mathsf R\ge1$, $0<\varsigma\le1$, $\delta=c_{\rm m}\varsigma\,\mathsf R^{-2}$, $y\in\R^2$ and $A\in\SO(2)$. Suppose that $|\ell_e-1|\le\delta$ for all edges $e$ of $\mathcal T$ that meet $B(y,4\mathsf R+C_{\rm m})$ and that the microscopic orientation on some face that meets $B(y,\mathsf R)$ is within $\delta$ of the class of $A$. Then there are $\mathsf t\in\R^2$ and an injective map $p\mapsto x(p)$ of $(A\Lambda+\mathsf t)\cap B(y,\mathsf R)$ into $X$, whose image contains $X\cap B(y,\mathsf R-1)$, with $|x(p)-p|\le\varsigma$.
\end{lemma}
\begin{proof}
Let $\varrho=4\mathsf R+4Q+8$ and let $C_{\rm m}$ be so large that all faces that meet $B(y,\varrho+4Q)$ have edges with $|\ell_e-1|\le\delta\le\frac1{100}$. By \cref{lem:p2-regular}(c) the sites in $B(y,\varrho)$ have six faces, and by \cref{lem:p2-develop} and \cref{rem:p2-planar} there are a development $\zeta$ on $B(y,\varrho)$ and its inverse branch $\iota\colon B(\zeta(y),0.95\varrho)\to B(y,\varrho)$, whose image contains $B(y,0.9\varrho)$. In the plane the charts of the faces are affine; so $\iota$ is affine on the triangles of $\mathcal K$, with $\dist(D\iota,\SO(2))\le C\delta$ by \cref{lem:p2-regular}(b). On two adjacent triangles the two affine maps agree on the common edge, so $D\iota$ differs by at most $C\delta$; and any two triangles in the disc are joined by a chain of at most $C\mathsf R$ adjacent ones. Hence there is $R\in\SO(2)$ with $|D\iota-R|\le C\mathsf R\delta$ on the disc. By \eqref{eq:p2-micro} the microscopic orientation on a face is the class of the rotation in the polar decomposition of $D\iota$ there, which is within $C\mathsf R\delta$ of $R$; so $|R-A\mathsf g|\le C\mathsf R\delta$ for a rotation $\mathsf g$ by a multiple of $\frac\pi3$. Let $z_0$ be the point of $\Lambda$ nearest to $\zeta(y)$ and $\mathsf t=\iota(z_0)-A\mathsf gz_0$. For $p=A\mathsf gz+\mathsf t\in B(y,\mathsf R)$, $z\in\Lambda$, we have $|z-z_0|\le\mathsf R+|\iota(z_0)-y|\le\mathsf R+2$, so $x(p)=\iota(z)$ is defined; it is a site, because $\zeta(\iota(z))=z\in\Lambda$, and
\[
 |x(p)-p|=\big|\iota(z)-\iota(z_0)-A\mathsf g(z-z_0)\big|\le C\mathsf R\cdot\mathsf R\delta\le\varsigma
\]
if $c_{\rm m}$ is small. The map is injective, as $\iota$ is. A site in $B(y,\mathsf R-1)$ is $\iota(z)$ with $z=\zeta(x)\in\Lambda$, and $A\mathsf gz+\mathsf t$ is within $\varsigma\le1$ of it by the same estimate, so it is a point $p$ in $B(y,\mathsf R)$.
\end{proof}
\emph{The mask.} Let $\varpi$ be a fixed smooth probability density with support in $(0,1)$. For $L>0$ and $0<\mathsf h\le\frac18$ let $s_1,\dots,s_4$ be independent with density $\varpi$,
\[
 \mathsf z_+=\mathsf hL(1+s_1),\quad\mathsf z_-=-\mathsf hL(1+s_2),\quad\mathsf x_+=\tfrac L2+\mathsf hLs_3,\quad\mathsf x_-=-\tfrac L2-\mathsf hLs_4,
\]
and let $\Psi_{L,\mathsf h}(x,y)$ be the probability of $\mathsf x_-<x<\mathsf x_+$, $\mathsf z_-<y<\mathsf z_+$. This is a smooth function with values in $[0,1]$, equal to one on $[-\frac L2,\frac L2]\times[-\mathsf hL,\mathsf hL]$ and zero outside $\{|x|\le(\frac12+\mathsf h)L,\ |y|\le2\mathsf hL\}$, and its second derivatives are at most $C(\mathsf hL)^{-2}$.
\begin{lemma}[Surgery \stR, given \textup{(GM)}]\label{lem:p2-surgery}
There are constants $T_0$, $\varsigma_0>0$, $C$ and spacing bounds $q_\flat\le q_*$, $Q_\flat\ge Q_*$, depending only on $\Phi$, $q$ and $Q$, and for every integer $T\ge T_0$ and every $\varsigma\in(0,\varsigma_0]$ constants $\delta_T>0$ and $C_T$, which depend also on $T$ and $\varsigma$, such that the following holds. Let $0<\mathsf h\le\frac18$, $L\ge C_T\mathsf h^{-2}$, let $k$ be an integer with $1\le k\le1/(6\mathsf h)$, and let $c^\pm$ be classes with representatives $A^\pm$. Let $\mathsf J$ be the number of the faces of $\mathcal T$ which, for one of the signs, meet the set
\[
 \big\{|x|\le(\tfrac12+\mathsf h)L+C_T,\ \mathsf hL-C_T\le\pm y\le2\mathsf hL+C_T\big\}
\]
and have an edge with $|\ell_e-1|>\delta_T$ or a microscopic orientation farther than $\delta_T$ from $c^\pm$. Then
\begin{equation}\label{eq:p2-surgery}
 \sum_i\Psi_{L,\mathsf h}(x_i)\,w_i(X)\ \ge\ L\,G^k_{q_\flat,Q_\flat}(c^-,c^+)-CL\Big(T\varsigma+\frac1T+\mathsf h\Big)-C_T\frac{\mathsf J}{\mathsf hL}-C_T .
\end{equation}
\end{lemma}
\begin{proof}
Fix values of $s_1,\dots,s_4$. We describe the construction at the \emph{upper cut} $\{y=\mathsf z_+\}$; the one at the lower cut is its mirror image, with $c^-$, $A^-$, $\mathsf z_-$ in the place of $c^+$, $A^+$, $\mathsf z_+$. Let $\Lambda^\pm=A^\pm\Lambda$ and $\mathsf j=(\mathsf x_-,\mathsf x_+)$.

\emph{Tiles.} The tiles are the intervals $\tau=T^2[m,m+1)$, $m\in\Z$, contained in $\mathsf j$; the rest of $\mathsf j$, of length at most $2T^2$, is the margin. Let $\mathsf R_T=3T^2$ and $\delta_T=c_{\rm m}\varsigma\mathsf R_T^{-2}$, and let $y_\tau$ be the point over the centre of $\tau$ at the height $\mathsf z_+$. The tile is \emph{good} if the hypotheses of \cref{lem:p2-match} hold for $y=y_\tau$, $\mathsf R=\mathsf R_T$ and $A=A^+$, and \emph{bad} otherwise; $\beta_+$ is the union of the bad tiles and of the margin. For a good tile let $\mathsf t_\tau$ and $x_\tau$ be the translation and the map of that lemma, $\Lambda_\tau=\Lambda^++\mathsf t_\tau$, choose $\mathsf p_\tau\in\Lambda$ such that $\mathsf d_\tau=(A^+)^{-1}\mathsf t_\tau-\mathsf p_\tau$ has norm at most one, and let
\[
 G_\tau(u)=(A^+)^{-1}(u-\mathsf t_\tau)+\chi\Big(\frac{y(u)-\mathsf z_+}T\Big)\,\mathsf d_\tau,\qquad\mathcal G_\tau=\{G_\tau\in\Lambda\}.
\]
Then $\mathcal G_\tau$ coincides with $\Lambda_\tau$ on $\{y\le\mathsf z_++\frac14T\}$ and with $\Lambda^+$ on $\{y\ge\mathsf z_++\frac34T\}$, and $|DG_\tau-(A^+)^{-1}|\le C/T$, $|D^2G_\tau|\le C/T^2$; for $T\ge T_0$ it is given by a label map on the whole plane, and its rows are at most $CT^{-2}$ in absolute value, by \eqref{eq:p2-labelrow} with $D=T$. For $u\in\mathcal G_\tau$ let $\mathsf{dis}_\tau(u)=x_\tau(u)$ if $y(u)<\mathsf z_+$ and $u\in B(y_\tau,\mathsf R_T)$, and $\mathsf{dis}_\tau(u)=u$ otherwise. This map moves points by at most $\varsigma$ and is injective; let $\mathcal D_\tau$ be its image. It has separation at least $\frac9{10}-2\varsigma$ and covering radius at most $\frac7{10}+\varsigma$, and
\begin{equation}\label{eq:p2-cutlabels}
 \mathcal D_\tau=X\qquad\text{on }B(y_\tau,\mathsf R_T-2)\cap\{y<\mathsf z_+-\varsigma\} :
\end{equation}
a site of $X$ in this set is $x_\tau(u)$ with $u\in\Lambda_\tau$, $y(u)<\mathsf z_+$, and a point $\mathsf{dis}_\tau(u)$ in this set cannot be a point $u$ with $y(u)\ge\mathsf z_+$. Let $\mathsf C_\tau=\tau\times[\mathsf z_+-2T,\mathsf z_++T]$. For $T\ge T_0$ the disc $B(y_\tau,\mathsf R_T-2)$ contains the disc of radius $T$ about every point of $\mathsf C_\tau$.

\emph{The new set.} Let $X''$ be the union of the following sets and of their mirror images at the lower cut: the sites of $X$ over $\mathsf j$ with $\mathsf z_-+2<y<\mathsf z_+-2$; over every good tile the points of $\mathcal D_\tau$ with $y\ge\mathsf z_+-2$; over $\beta_+$ the sites of $X$ with $\mathsf z_+-2\le y<\mathsf z_+$ and the points of $\Lambda^+$ with $y\ge\mathsf z_+$; and over the complement of $\mathsf j$ the points of $\Lambda^+$ with $y\ge0$ and those of $\Lambda^-$ with $y<0$. The \emph{walls} $\mathcal W$ are the following segments and their mirror images:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item the segments over the two end points of $\mathsf j$ with $\mathsf z_--T\le y\le\mathsf z_++T$;
\item the segments over the end points of the tiles with $\mathsf z_+-2\le y\le\mathsf z_++T$;
\item the segments of the line $\{y=\mathsf z_+\}$ over $\beta_+$;
\item the two half-lines of $\{y=0\}$ over the complement of $\mathsf j$.
\end{enumerate}
Let $Q_1=Q+2$, $T_0\ge32Q_1$ and $L\mathsf h\ge C_T\mathsf h^{-1}\ge8T$. \emph{On every square $\mathsf D\times\mathsf I$ of side $2Q_1$ that meets no wall, $X''$ coincides with one of the sets $X$, $\Lambda^\pm$, $\mathcal D_\tau$.} If $\mathsf I$ does not meet $[\mathsf z_--T,\mathsf z_++T]$, this is $\Lambda^+$ or $\Lambda^-$. Otherwise $\mathsf D$ contains no end point of $\mathsf j$. If $\mathsf D$ lies outside $\mathsf j$, then $0\notin\mathsf I$ and the set is $\Lambda^\pm$. Let $\mathsf D\subset\mathsf j$, and by the symmetry $\mathsf I\subset(\mathsf z_-+2,\infty)$. If $\mathsf I\subset(-\infty,\mathsf z_+-\varsigma)$, the set is $X$, by \eqref{eq:p2-cutlabels}; if $\mathsf I\subset(\mathsf z_++\frac34T,\infty)$, it is $\Lambda^+$. In the remaining case $\mathsf I$ lies between the heights $\mathsf z_+-\varsigma-2Q_1$ and $\mathsf z_++T$ and meets $[\mathsf z_+-2,\mathsf z_++T]$, so $\mathsf D$ contains no end point of a tile: either $\mathsf D$ lies in a good tile, and the set is $\mathcal D_\tau$; or $\mathsf D\subset\beta_+$, then $\mathsf z_+\notin\mathsf I$, and it is $\Lambda^+$ or $X$. This proves the claim. A closed disc of radius $Q_1$ about a point at distance at least $2Q_1$ from the walls lies in such a square. So with $q'=\min\{q,\frac12\}$ and $\varsigma_0\le\frac1{16}$ the hypothesis of \cref{lem:p2-patch} holds, with $2Q_1$ in the place of $Q$; let $X^\sharp$ be the set constructed there, with separation at least $q'$ and covering radius at most $4Q_1$, and put $q_\flat=\min\{q',q_*\}$, $Q_\flat=\max\{4Q_1,Q_*\}$.

\emph{A competitor.} Let $W=4\mathsf hL+2T+16Q_1$ and $L'=\mathsf x_+-\mathsf x_-\in[L,(1+2\mathsf h)L]$. The set $X^\sharp$ coincides with $\Lambda^\pm$ on $\{\pm y\ge\frac W2\}$, and $W\le5\mathsf hL\le L/k$, $W\ge k$ for large $C_T$. So $X^\sharp$ is a competitor for $(c^-,c^+;L',W)$, and with $\mathsf K=\mathsf j\times[-W,W)$
\begin{equation}\label{eq:p2-surg1}
 w(X^\sharp;\mathsf K)\ \ge\ L'\,G^k_{q_\flat,Q_\flat}(c^-,c^+)\ \ge\ L\,G^k_{q_\flat,Q_\flat}(c^-,c^+)-C\mathsf hL ,
\end{equation}
because $G^k_{q_\flat,Q_\flat}\ge-C$. Indeed, let $u$ be the cost of a competitor for $(c^-,c^+;L_1,W_1)$ with these bounds, $L_1,W_1\ge1$ and $W_1\le L_1$. If $W_1$ is at least the constant $\mathsf W_0$ of \cref{lem:p2-doubling}, then $2uL_1\ge-CL_1$ by that lemma and \cref{lem:p2-periodic}. If $W_1<\mathsf W_0$, the window contains at most $CL_1$ sites, and their rows are bounded.

\emph{Rows.} Let $\mathsf d(x)=\dist(x,\mathcal W)$ and let $\mathsf b$ be the total length of the bad tiles of both cuts and of the margins. The walls \textup{(i)}--\textup{(iii)} are at most $C(1+L/T^2+\mathsf b/T^2)$ segments of total length at most $C(\mathsf hL+T+L/T+\mathsf b)$, and at most $CD^2$ sites of $\mathsf K$ lie within $D\ge1$ of the half-lines \textup{(iv)}; so by \cref{lem:p2-patch}(c), for $X^\sharp$ and for $X$,
\begin{equation}\label{eq:p2-surgwalls}
 \sum_{x\in\mathsf K}(1+\mathsf d(x))^{2-p}\ \le\ C\mathsf E,\qquad\mathsf E=\mathsf hL+\frac LT+\mathsf b+T^2 .
\end{equation}
In particular the rows of the sites with $\mathsf d(x)\le8Q_1$ add up to at most $C\mathsf E$ in absolute value. We divide the other sites of $X^\sharp$ in $\mathsf K$ at heights $y\ge0$ into four groups; those below are treated in the same way.

\emph{1. Inner sites:} $0\le y<\mathsf z_+-2T$. On the disc about $x$ of radius $\rho=\min\{\mathsf d(x)-4Q_1,\,\mathsf z_+-y-2,\,y-\mathsf z_--2\}$, which does not leave the column over $\mathsf j$ because of the walls \textup{(i)}, $X^\sharp=X''=X$. So the row differs from that of $x$ in $X$ by at most $C(1+\rho)^{2-p}$, and as a layer of height one contains at most $CL$ sites, the sum of these differences is at most $C\mathsf E+CLT^{3-p}$.

\emph{2. Collars of good tiles:} $x\in\mathsf C_\tau$. On the disc of radius $\min\{\mathsf d(x)-4Q_1,T\}$ we have $X^\sharp=X''=\mathcal D_\tau$: its points at heights between $\mathsf z_+-2$ and $\mathsf z_++T$ lie over $\tau$, because it does not meet the walls \textup{(ii)}; above, both sets are $\Lambda^+$; below, \eqref{eq:p2-cutlabels} applies. By \cref{lem:p2-displace} and the bound for the rows of $\mathcal G_\tau$ the row is at most $C\big((1+\mathsf d(x))^{2-p}+\varsigma+T^{-2}\big)$ in absolute value. There are at most $CLT$ such sites.

\emph{3. Collars of $\beta_+$:} the sites over $\beta_+$ at heights between $\mathsf z_+-2T$ and $\mathsf z_++T$. There are at most $CT\mathsf b+CT$ of them, and their rows are bounded.

\emph{4. Lattice sites:} $y>\mathsf z_++T$. On the disc of radius $\min\{\mathsf d(x)-4Q_1,y-\mathsf z_+-\frac34T\}$ the set is $\Lambda^+$; the rows add up to at most $C\mathsf E+CLT^{3-p}$ in absolute value.

The sites of $X$ in $\mathsf P=\mathsf j\times(\mathsf z_-,\mathsf z_+)$ that are not inner sites and have $\mathsf d(x)>8Q_1$ lie over $\beta_\pm$ within $2T$ of the cuts, or in a set $\mathsf C_\tau$. In the second case $X$ corresponds to the lattice $\Lambda_\tau$ on $B(x,T)$ with displacements of at most $\varsigma$, so the row in $X$ is at most $C(\varsigma+T^{2-p})$ in absolute value. As $T^{3-p}\le T^{-1}$, all this gives
\begin{equation}\label{eq:p2-surg2}
 w(X^\sharp;\mathsf K)\ \le\ \sum_{x_i\in X\cap\mathsf P}w_i(X)+CL\Big(T\varsigma+\frac1T+\mathsf h\Big)+CT\,\mathsf b+CT^2 .
\end{equation}

\emph{The mean.} For fixed $s_1,\dots,s_4$ we combine \eqref{eq:p2-surg1} and \eqref{eq:p2-surg2}. The set $X^\sharp$, which was chosen in some way, does not occur in the result, an inequality between $G^k_{q_\flat,Q_\flat}(c^-,c^+)$, the sum over $\mathsf P$ and $\mathsf b$; the last two are measurable functions of $s_1,\dots,s_4$, and we take the mean. The mean of the sum over $\mathsf P$ is $\sum_i\Psi_{L,\mathsf h}(x_i)w_i(X)$. If a tile is bad at the upper cut, there is a face as in the definition of $\mathsf J$ within $CT^2$ of $y_\tau$, provided that $C_T$ is large; a given face is near to at most $C$ tiles, and only if $|\mathsf z_+-y|\le CT^2$ for its points, which has a probability of at most $CT^2/(\mathsf hL)$. So the mean of $\mathsf b$ is at most $4T^2+CT^4\,\mathsf J/(\mathsf hL)$, and \eqref{eq:p2-surgery} follows.
\end{proof}

\subsection{The flat lower bound}
\begin{proposition}[Flat lower bound \stR, given \textup{(GM)}]\label{prop:p2-flat}
Let $O\subset\R^2$ be bounded and open, let $X_n\subset\R^2$ have separation at least $q\eps_n$ and covering radius at most $Q\eps_n$, $\eps_n\to0$, let their strains satisfy $\sup_n\eps_nS_n(O)<\infty$, and let their microscopic orientations $V_n$ converge in $L^1_{\rm loc}(O)$ to a field $V\in\cA_2(O)$. Then for every $f\in C^2_c(O)$ with $0\le f\le1$
\[
 \liminf_{n\to\infty}\ \eps_n\sum_if(x_i)\,w_i(X_n)\ \ge\ \int_{J_V}f\,G_\Phi(V^-,V^+,\nu_V)\,\dd\HH^1 ,
\]
the local energies being formed with lengths in units of $\eps_n$.
\end{proposition}
\begin{proof}
Pass to a subsequence along which the left-hand side converges; we may assume that the limit is finite. By \cref{cor:p2-energymeasure} with $\eta_0=f$, along a further subsequence the measures $\eps_n\sum_if(x_i)w_i\delta_{x_i}$ converge, on functions of class $C^2$, to a measure $\lambda\ge0$ whose mass is this limit. We show that for every point $x_0\in J_V$ with $f(x_0)>0$
\begin{equation}\label{eq:p2-flatdensity}
 \liminf_{\rho\to0}\frac{\lambda(\bar B(x_0,\rho))}{2\rho}\ \ge\ f(x_0)\,G_\Phi(V^-,V^+,\nu_V)(x_0).
\end{equation}
Then $\lambda(B)\ge t\,\HH^1(B)$ for every Borel set $B\subset J_V$ on which $f\,G_\Phi\ge t>0$ \cite[Thm.~2.56]{AFP}, and dividing $J_V$ into the sets where $f\,G_\Phi$ lies between consecutive powers of $1+\gamma$ and letting $\gamma\to0$ we get $\lambda\ge f\,G_\Phi\,\HH^1\res J_V$, which proves the proposition.

Use coordinates $(x,y)$ centred at $x_0$ with the second axis $\nu=\nu_V(x_0)$; let $c^\pm=V^\pm(x_0)$, let $V_0$ be equal to $c^\pm$ for $\pm y>0$, and $G=G_\Phi(c^-,c^+,\nu)$. By the definition of the jump points and \cref{lem:compare}, $\kappa(\rho)=\rho^{-2}\int_{B(x_0,\rho)}\dG(V,V_0)\to0$. Let $0<\gamma<1$. Choose $T$ and then $\varsigma$ such that the constant $C$ of \eqref{eq:p2-surgery} satisfies $C(T\varsigma+T^{-1})\le\gamma$, and then $\mathsf h\le\gamma$ with $C\mathsf h\le\gamma$ so small that $G^k_{q_\flat,Q_\flat}(c^-,c^+)\ge G-\gamma$ for $k=\lfloor1/(6\mathsf h)\rfloor$; this is possible, because the left-hand side increases to $G$ as $k\to\infty$, by \cref{lem:p2-spacingclass}. Let $\rho$ be small and $\eta_\rho=\Psi_{2\rho,\mathsf h}$, a smooth function supported in $\bar B(x_0,(1+6\mathsf h)\rho)$; let $m_\rho$ be the minimum of $f$ on $\bar B(x_0,2\rho)$. The function $(f-m_\rho)\eta_\rho$ is nonnegative and of class $C^2_c$; so by \cref{prop:p2-positivity}(a), in the units $\eps_n$,
\[
 \int\eta_\rho\,\dd\lambda=\lim_n\eps_n\sum_i(f\eta_\rho)(x_i)w_i\ \ge\ m_\rho\,\limsup_n\ \eps_n\sum_i\eta_\rho(x_i)w_i ,
\]
since a function of class $C^2_c$ with values in $[0,1]$, with second derivatives bounded by $K$ and with support in a disc of radius $\varrho_1\ge\eps_n$ contributes at least $-C\eps_n\cdot K\eps_n^2(\varrho_1/\eps_n)^2=-CK\varrho_1^2\,\eps_n$. Now apply \cref{lem:p2-surgery} to $\eps_n^{-1}X_n$ with $L=2\rho/\eps_n$:
\[
 \eps_n\sum_i\eta_\rho(x_i)w_i\ \ge\ 2\rho\,(G-3\gamma)-C_T\,\frac{\eps_n^2\,\mathsf J_n}{2\rho\,\mathsf h}-C_T\eps_n .
\]
The faces counted in $\mathsf J_n$ lie in $\bar B(x_0,2\rho)$, in the half-planes $\{\pm y>0\}$. Those with an edge for which $|\ell_e-1|>\delta_T$ number at most $C\delta_T^{-2}S_n(O)\le C'/\eps_n$. The others are regular; the area of a face is at least $c\eps_n^2$, and $V_n$ is farther than $\delta_T$ from $V_0$ on them; so there are at most
\[
 C\eps_n^{-2}\delta_T^{-1}\int_{B(x_0,2\rho)}\dG(V_n,V_0)\ \le\ C\eps_n^{-2}\delta_T^{-1}\Big(\int_{B(x_0,2\rho)}\dG(V_n,V)+4\rho^2\kappa(2\rho)\Big)
\]
of them. Letting $n\to\infty$, $\int\eta_\rho\,\dd\lambda\ge2\rho\,m_\rho\big(G-3\gamma-C_{T,\varsigma,\mathsf h}\,\kappa(2\rho)\big)$. The left-hand side is at most $\lambda(\bar B(x_0,(1+6\mathsf h)\rho))$. Dividing by $2(1+6\mathsf h)\rho$ and letting $\rho\to0$, and then $\gamma\to0$, we obtain \eqref{eq:p2-flatdensity}.
\end{proof}
\noindent No bound for the length of $J_V$ is assumed. As in dimension three all parameters are chosen for one point at a time, so that no uniformity of the limit $k\to\infty$ in the classes is needed.

\subsection{The strip estimate and steps}\label{sec:p2-steps}
Let $\mathsf q=(-\frac12,\frac12)^2$ and let $c^\pm$ be arbitrary classes with representatives $A_\pm$.
\begin{lemma}[Strip estimate \stR, given \textup{(GM)}]\label{lem:p2-stripest}
There are $C$ and spacing bounds $(q_\natural,Q_\natural)$, depending only on $\Phi$, with the following property. Let $0<\mathsf h\le\frac1{10}$, let $V\in\cA_2(\mathsf q)$ be equal to $c^\pm$ almost everywhere on $\mathsf q\cap\{\pm y>\mathsf h\}$, and let $k\ge1$ be an integer with $6\mathsf hk\le1$. Then
\[
 G^k_{q_\natural,Q_\natural}(c^-,c^+)\ \le\ I(V;\mathsf q)+C\,\mathsf h .
\]
\end{lemma}
\begin{proof}
We may assume $I(V;\mathsf q)<\infty$; then $J_\omega(V;\mathsf q)<\infty$.

\emph{A field on a torus.} Let $\frac56<\mu<1$, $\mathsf h'=\mathsf h/\mu$ and $V_\mu(x)=V(\mu x)$ on $\mu^{-1}\mathsf q$; this field is equal to $c^\pm$ for $\pm y>\mathsf h'$, and $I(V_\mu;\mathsf q)=\mu^{-1}I(V;\mu\mathsf q)$. The boundaries of the squares $\mu\mathsf q$ are disjoint for different $\mu$ and $J_V$ is $\sigma$-finite for $\HH^1$; so for all but countably many $\mu$ we have $\HH^1(J_{V_\mu}\cap\partial\mathsf q)=0$. Let $\mathsf q'\supset\overline{\mathsf q}$ be a concentric open square with closure in $\mu^{-1}\mathsf q$, $\mathbb T=\R^2/(4\Z)^2$ with the fundamental domain $[-2,2)^2$, and let $U$ be equal to $V_\mu$ on $\mathsf q'$, to $c^+$ on the rest of $\{0<y<2\}$ and to $c^-$ on the rest of $\{-2\le y\le0\}$. By \cref{lem:glue}, $U\in\cA_2(\mathbb T)$ and $J_\omega(U;\mathbb T)<\infty$.

\emph{A coarse structure.} In \cref{sec:p2-coarse} for the torus $\mathbb T$ take charts $y_\kappa$ that are Euclidean coordinates. Then the metric is constant in all charts, the parallel transport is trivial, and every tree frame is constant. Let $\epsilon>0$ be small. \Cref{lem:p2-gridfield} with $O=\mathsf q$ gives a regular coarse structure with $r\le\epsilon$, whose regions lie in $\mathsf q$ or in the complement of its closure, such that the field $U_{\mathfrak S}$ which is equal to $U(c_Z)$ on the cell of the coarse square $Z$ satisfies
\[
 \int_{\mathcal S\cap\overline{\mathsf q}}G_\Phi(\mathsf c^-,\mathsf c^+,\nu)\,\dd\HH^1\le\mu^{-1}I(V;\mathsf q)+\epsilon .
\]
We take the Borel representative of $U$ that is equal to $c^\pm$ at all points of $\mathsf q'\cap\{\pm y>\mathsf h'\}$. The coarse squares have diameter at most $2\epsilon$; so $U_{\mathfrak S}=c^\pm$ on every cell in $\mathsf q$ that contains a point with $\pm y>\mathsf h'+2\epsilon$. Choose $\mathsf h''\in(\mathsf h'+2\epsilon,\mathsf h'+3\epsilon)$ such that the lines $\{y=\pm\mathsf h''\}$ meet $\mathcal S$ in finitely many points, which is possible by Sard's theorem. Let $\mathcal S_1$ be the closure of $\mathcal S\cap\mathsf q\cap\{|y|<\mathsf h''\}$, a finite union of points and arcs.

\emph{Particles.} Let $\mathsf H$ be large, and let $X^{\rm pre}$ be the following set in the plane, in the complement of $\mathcal S_1$, of the two segments $\{|x|=\frac12,\ |y|\le\mathsf h''\}$ and of the two half-lines $\{y=0,\ |x|\ge\frac12\}$: on every cell in $\mathsf q\cap\{|y|\le\mathsf h''\}$ it is $\mathsf H^{-1}A\Lambda$, where $A$ is a representative of the class of $U_{\mathfrak S}$ on this cell, chosen equal to $A_\pm$ if the class is $c^\pm$; on the rest of $\{\pm y>0\}$ it is $\mathsf H^{-1}A_\pm\Lambda$. There is no discontinuity on $\{y=\pm\mathsf h''\}\cap\mathsf q$, because the cells that meet this line have the class $c^\pm$, by the choice of $\mathsf h''$; those cells whose closure only touches the line do so at finitely many points. In contact units, that is, multiplied by $\mathsf H$, this set is labelled along $\mathcal S_1$ in the sense of \ref{it:p2-B}, with the classes of $U_{\mathfrak S}$ on the two sides: for $\mathcal E$ take the points of $\mathcal S_1$ within a small distance of its finitely many end points and common points; the maps $F_\pm$ are affine, and there is no error. Let $j$ be a large integer, let $X''$ and the columns be those of \cref{lem:p2-boxes} for $\mathcal S_1$ with $j$ in the place of $k$, and let $\mathcal W$ consist of $\mathcal S_1^{\rm unc}$, of the lateral walls of the columns, of the two segments and of the two half-lines. The set $\mathcal S_1$ meets the two segments and the two half-lines in finitely many points, which we count among its exceptional points; so the arcs on which the boxes are placed have a positive distance from the segments and the half-lines, and for large $\mathsf H$ the columns are as far from them as \cref{lem:p2-boxes}(c) requires. As in the proof of \cref{thm:p2-recovery}, only simpler, since $X^{\rm pre}$ is a lattice on every disc that does not meet $\mathcal W\cup\mathcal S_1$, the hypothesis of \cref{lem:p2-patch} holds with $\frac12q_*$, $2Q_*$ and $4Q_*$ for large $j$; let $X^\sharp$ be the resulting set, and $q_\natural=\frac12q_*$, $Q_\natural=8Q_*$.

\emph{The cost.} The set $X^\sharp$ coincides with $A_\pm\Lambda$ on $\{\pm y\ge\mathsf h''\mathsf H+C_j\}$, where $C_j$ bounds the heights of the columns. So it is a competitor for $(c^-,c^+;\mathsf H,W)$ with $W=2(\mathsf h''\mathsf H+C_j)$, for the window $[-\frac12\mathsf H,\frac12\mathsf H)\times[-W,W)$, and $W/\mathsf H\le1/k$ for large $\mathsf H$ if $2\mathsf h''<1/k$; as $2\mathsf hk\le\frac13$, this holds if $\mu$ is near to one and $\epsilon$ is small. By \cref{lem:p2-boxes}(c) the rows in the columns add up to at most $\mathsf H\big(\int_{\mathcal S_1}G_\Phi(\mathsf c^-,\mathsf c^+,\nu)\,\dd\HH^1+C_{\mathcal S_1}/j\big)$. For the other sites of the window we argue as in the proof of \cref{thm:p2-recovery}: the rows of a lattice vanish, so the row of a site $x$ at a distance of at least a constant from $\mathcal W$ is at most $C(\dist(x,\mathcal W)^{2-p}+\dist(x,\mathcal S_1)^{2-p})$ in absolute value, where the second term occurs only if $\dist(x,\mathcal S_1)\ge j$. By \cref{lem:p2-patch}(c), and since at most $CD^2$ sites of the window lie within $D$ of the half-lines, they contribute at most $C\mathsf H\mathsf h''+C_{\mathcal S_1}\mathsf H(j^{-1}+j^{3-p})+C$. Dividing by $\mathsf H$ and letting $\mathsf H\to\infty$, $j\to\infty$, $\epsilon\to0$ and $\mu\to1$ we obtain the assertion.
\end{proof}
\begin{proposition}[Lower semicontinuity at a step \stR, given \textup{(GM)}]\label{prop:p2-steps}
Let $V_0$ be the field on $\mathsf q$ that is equal to $c^\pm$ for $\pm y>0$. There is $C$ depending only on $\Phi$ such that for every $V\in\cA_2(\mathsf q)$, every $\mathsf h\in(0,\frac1{10}]$ and every integer $k\ge1$ with $6\mathsf hk\le1$
\begin{equation}\label{eq:p2-steps}
 I(V;\mathsf q)\ \ge\ G^k_{q_\natural,Q_\natural}(c^-,c^+)-C\,\mathsf h-C\,\bar\omega\Big(\frac{2\mathsf e}{\mathsf h}\Big),\qquad\mathsf e=\int_{\mathsf q}\dG(V,V_0)\,\dd x .
\end{equation}
For a square $\mathsf q'=x_0+\ell R\mathsf q$ with a rotation $R$, $\nu=Re_2$ and a field $V\in\cA_2(\mathsf q')$, the same holds in the form $I(V;\mathsf q')\ge\ell\big[G^k_{q_\natural,Q_\natural}(R^{-1}c^-,R^{-1}c^+)-C\mathsf h-C\bar\omega(2\mathsf e/(\mathsf h\ell^2))\big]$, with $\mathsf e=\int_{\mathsf q'}\dG(V,V_0')$ for the step $V_0'$ with the values $c^\pm$ for $\pm(x-x_0)\cdot\nu>0$.
\end{proposition}
\begin{proof}
This is the proof of \cref{prop:p3-steps} with lines in the place of planes. We may assume $I(V;\mathsf q)<\infty$. For almost every $y_0$ the line $\{y=y_0\}$ meets $J_V$ in an $\HH^1$-null set, and the traces of $V$ on it from both sides are equal to $V(\cdot,y_0)$ almost everywhere. By Fubini's theorem there are such numbers $y_+\in(\frac12\mathsf h,\mathsf h)$, $y_-\in(-\mathsf h,-\frac12\mathsf h)$ with $\int\dG(V(\cdot,y_\pm),c^\pm)\,\dd x\le2\mathsf e/\mathsf h$. Let $V'$ be equal to $V$ for $y_-<y<y_+$, to $c^+$ for $y\ge y_+$ and to $c^-$ for $y\le y_-$. By \ref{bv:glue} this is a field in $\cA_2(\mathsf q)$ whose jump set consists of the part of $J_V$ between the two lines and of subsets of the lines, where the traces are $V(\cdot,y_\pm)$ and $c^\pm$. By $G_\Phi\le C\omega(\dG)$ and Jensen's inequality for the concave function $\omega$ on $[0,\pi]$, $I(V';\mathsf q)\le I(V;\mathsf q)+2C\bar\omega(2\mathsf e/\mathsf h)$, and \cref{lem:p2-stripest} applies to $V'$. The second statement follows by the change of variables $x=x_0+\ell Ry$, since $G_\Phi$ is invariant under rotations.
\end{proof}

\subsection{Local fields on the surface}\label{sec:p2-localfields}
From now on $X\subset M$ is a set with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, with the signed energy measure $\varsigma_X$ of \cref{sec:p2-local}, the strain measure $\sigma_X=\mathsf a\sum_e(\ell_e-1)^2\delta_{\mathsf c_e}$ and the microscopic orientation $U_X$, and
\[
 r=\mathsf a^{2/5},\qquad\eps=\frac{\mathsf a}r=\mathsf a^{3/5},\qquad\varrho=r^2,\qquad\text{so that}\qquad\frac{r^3}{\mathsf a}=\frac{\mathsf a}{r^2}=\frac\eps r=\mathsf a^{1/5},\qquad\frac{r^5}{\mathsf a}=\mathsf a .
\]
Constants $C$ depend on $\Phi$, $M$, $q$ and $Q$; ``for small $\mathsf a$'' means for $\mathsf a\le\mathsf a_1$ with a constant of this kind.

\paragraph{The macroscopic chart} Let $x_0\in M$ and let $u$ be normal coordinates of the metric $g$ at $x_0$ on $\{|u|<3d_1\}$, with a small constant $d_1$; $E=g^{1/2}$, $|E(u)-I|\le C|u|^2$. A \emph{Euclidean field} is a field in $\cA_2(G)$ for an open set $G$ of the chart with the Euclidean structure of the coordinates. For an orientation field $U$ on $M$ let $U^u$ be the field of the classes of the frames $E\mathsf f$, where $\mathsf f$ are the matrices of the frames of $U$ in the coordinates $u$; $\dG(U^u,V^u)=\dG(U,V)$. If $V$ is a Euclidean field on $G'$ and $\Theta\colon G\to G'$ is a diffeomorphism of class $C^1$ with $|D\Theta-I|\le a\le\frac12$, then $V\circ\Theta$ is a Euclidean field, and for Borel sets $B\subset G'$ the two energies are finite or infinite together and, if they are finite,
\begin{equation}\label{eq:p2-diffeoI}
 \big|I(V\circ\Theta;\Theta^{-1}(B))-I(V;B)\big|\le C\int_{J_V\cap B}\min\{\omega(\theta_V),\bar\omega(Ca)\}\,\dd\HH^1 .
\end{equation}
The proof of \eqref{eq:p3-diffeoI} applies: the traces are the same, the normal turns by an angle of at most $Ca$, the length element changes by a factor $1+O(a)$, and one uses \eqref{eq:p2-Gmod}. For an invertible matrix $A$ with $|A-I|\le a\le\frac14$ let $I^A(W;B)=I(W\circ A^{-1};AB)$; then
\begin{equation}\label{eq:p2-IA}
 \big|I^A(W;B)-I(W;B)\big|\le C\int_{J_W\cap B}\min\{\omega(\theta_W),\bar\omega(Ca)\}\,\dd\HH^1 .
\end{equation}

\paragraph{Boxes} Let $0<\eta\le\frac1{40}$, and let $\chi_0\in C^2_c(\R^2)$ with values in $[0,1]$ be equal to one on $[-\frac12-3\eta,\frac12+3\eta]^2$ and vanish outside $[-\frac12-4\eta,\frac12+4\eta]^2$. For $|\mathsf c|\le2d_1$ let
\[
 B^t(\mathsf c)=\mathsf c+r\big(-\tfrac12-t,\tfrac12+t\big)^2,\qquad\chi_{\mathsf c}(u)=\chi_0\Big(\frac{u-\mathsf c}r\Big),\qquad A_{\mathsf c}=E(\mathsf c).
\]
The chart of \cref{sec:p2-orientation} with centre $\mathsf c$ and radius $r$ is taken in the orthonormal frame whose vectors have the components $A_{\mathsf c}^{-1}e_j$; $v_{\mathsf c}$ are its normal coordinates, $\Psi_{\mathsf c}=v_{\mathsf c}\circ u^{-1}$ is the transition map, and $\mathsf m(\mathsf c)=\eps S(\mathsf q_{12})=r^{-1}\sigma_X(\{y\in\mathsf q_{12}\})$ in this chart. As in \cref{lem:p3-transition}, for $|u-\mathsf c|\le30r$,
\begin{equation}\label{eq:p2-transition}
 \Psi_{\mathsf c}(\mathsf c)=0,\qquad|D\Psi_{\mathsf c}(u)-A_{\mathsf c}|\le Cr ,
\end{equation}
because $\Psi_{\mathsf c}^{-1}(v)=u(\exp_{\mathsf c}(\mathsf f_{\mathsf c}v))$ depends smoothly on $(\mathsf c,v)$ and has the differential $A_{\mathsf c}^{-1}$ at $v=0$; and the class of a frame, computed in the chart of $\mathsf c$ with the square root of its metric, and the class computed in the chart $u$ with $E$ differ by at most $Cr$. If $d_1$ is small, $\Psi_{\mathsf c}/r$ maps $B^{4\eta}(\mathsf c)$ into $\mathsf q_1$.
\begin{lemma}[Local fields \stR, given \textup{(GM)}]\label{lem:p2-localfields}
Let $0<\eta\le\frac1{40}$ and $0<\xi\le\delta\le\mathsf M$. There is $\mathsf a_2>0$, depending on these numbers and on the constants of the setting, such that for $\mathsf a\le\mathsf a_2$, for every $X$ as above, every $x_0\in M$ and every $\mathsf c$ with $|\mathsf c|\le2d_1$ and $\delta\le\mathsf m(\mathsf c)\le\mathsf M$ there is a Euclidean field $W$ on $B^{2\eta}(\mathsf c)$ with
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\int_{B^{2\eta}(\mathsf c)}\dG(W,U^u_X)\,\dd u\le\xi r^2$;
\item $I^{A_{\mathsf c}}(W;B^{2\eta}(\mathsf c))\le\int\chi_{\mathsf c}\,\dd\varsigma_X+\xi r$;
\item $J_\omega(W;B^{2\eta}(\mathsf c))\le C\,\mathsf m(\mathsf c)\,r$, where $C$ does not depend on $\eta$, $\xi$, $\delta$, $\mathsf M$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose that this is false for these numbers and a constant $C$ in (iii) that is chosen below. Then there are sets $X_n$ with $\mathsf a_n\to0$ and points $x_{0,n}$, $\mathsf c_n$ for which no such field exists. We write $r_n,\eps_n,\Psi_n,A_n,\chi_n,\mathsf m_n$ for the corresponding quantities, $y_n=\Psi_n\circ u/r_n$ for the rescaled chart of $\mathsf c_n$, and pass to a subsequence with $A_n\to A$.

\emph{The limit field.} Let $X_n^\flat$ be the flattening of $X_n$ in this chart. By \cref{prop:p2-flattening}(b)
\[
 \eps_nS^\flat_n(\mathsf q_8)\le C\big(\mathsf m_n+\varrho_n^2\eps_n^{-1}\big)=C(\mathsf m_n+\mathsf a_n).
\]
So by the planar form of \cref{thm:p2-orientation} a subsequence of the microscopic orientations of $X_n^\flat$ converges in $L^1_{\rm loc}(\mathsf q_8)$ to a field $V\in\cA_2(\mathsf q_7)$ with $J_\omega(V;\mathsf q_6)\le C\liminf_n\eps_nS^\flat_n(\mathsf q_8)\le C\liminf_n\mathsf m_n$. By \cref{prop:p2-flat} on $\mathsf q_7$ and \cref{prop:p2-flattening}(a), for every $f\in C^2_c(\mathsf q_5)$ with $0\le f\le1$
\begin{equation}\label{eq:p2-lf1}
 \int_{J_V}f\,G_\Phi(V^-,V^+,\nu_V)\,\dd\HH^1\le\liminf_n\eps_n\sum_kf(y_k)w_k(X_n^\flat)=\liminf_n\frac1{r_n}\int f\circ y_n\,\dd\varsigma_{X_n},
\end{equation}
because $r_n^3/\mathsf a_n+\eps_n^{p-3}\to0$. By \cref{prop:p2-flattening}(c) the tensors of $U_{X_n}$ in the chart $y_n$ converge to that of $V$ in $L^1(\mathsf q_4)$.

\emph{The fields $W_n$.} Let $W_n=V\circ(\Psi_n/r_n)$ on $B^{2\eta}(\mathsf c_n)$. By \eqref{eq:p2-transition} this is a Euclidean field, and a change of variables with bounded Jacobian gives $\int_{B^{2\eta}(\mathsf c_n)}\dG(W_n,U^u_{X_n})\,\dd u\le o(r_n^2)+Cr_n^3$; so (i) holds for large $n$. Lengths in the chart are lengths in $u$ divided by $r_n$, up to bounded factors; hence $J_\omega(W_n;B^{2\eta}(\mathsf c_n))\le Cr_nJ_\omega(V;\mathsf q_2)\le Cr_n\liminf_n\mathsf m_n$, and as $\mathsf m_n\ge\delta>0$ this gives (iii) for infinitely many $n$, with a constant that does not depend on the parameters.

\emph{The energy.} Let $\mathsf P_n=A_n(-\frac12-2\eta,\frac12+2\eta)^2$ and $\Theta_n(\zeta)=\Psi_n(\mathsf c_n+r_nA_n^{-1}\zeta)/r_n$. Then $I^{A_n}(W_n;B^{2\eta}(\mathsf c_n))=r_n\,I(V\circ\Theta_n;\mathsf P_n)$, and $\Theta_n(0)=0$, $|D\Theta_n-I|\le Cr_n$ on $\mathsf P_n$. With $\kappa=\eta/4$ let $\mathsf P^+=A[-\frac12-2\eta-\kappa,\frac12+2\eta+\kappa]^2\subset\mathsf q_1$, which contains $\Theta_n(\mathsf P_n)$ for large $n$. By \eqref{eq:p2-diffeoI} and dominated convergence, $I(V\circ\Theta_n;\mathsf P_n)\le I(V;\mathsf P^+)+o(1)$. Let $f\in C^2_c$ with values in $[0,1]$ be equal to one on $\mathsf P^+$, with support in the interior of $A[-\frac12-3\eta+\kappa,\frac12+3\eta-\kappa]^2$. For large $n$, $\chi_n=1$ on the support of $f\circ y_n$, by \eqref{eq:p2-transition}; so $\chi_n-f\circ y_n\ge0$, a function supported in a ball of radius $Cr_n$ with second derivatives at most $C_\eta r_n^{-2}$, and by \cref{prop:p2-positivity}(b), $\int f\circ y_n\,\dd\varsigma_{X_n}\le\int\chi_n\,\dd\varsigma_{X_n}+C_\eta\mathsf a_n$. With \eqref{eq:p2-lf1} and $\mathsf a_n/r_n\to0$
\[
 I(V;\mathsf P^+)\le\int_{J_V}f\,G_\Phi\,\dd\HH^1\le\liminf_n\frac1{r_n}\int\chi_n\,\dd\varsigma_{X_n}.
\]
So (ii) holds along a subsequence, together with (i) and (iii). This contradicts the choice of the sequence.
\end{proof}

\subsection{Reassembly and the lower bound}\label{sec:p2-reassembly}
The rounding of \cref{sec:p3-rounding} is used in dimension two. For $0<\mathsf l\le1$ and $\mathsf o\in[0,\mathsf l)^2$ let $\mathsf R_{\mathsf l,\mathsf o}$ map a class to a class whose tensor, a point of $\Sph^1\subset\C$, is a chosen point in the same square of the grid $\mathsf o+\mathsf l\Z^2$. Then \eqref{eq:p3-round1} holds, and so does \cref{lem:p3-rounding}, with $\cA_2$, $T_2$ and $\HH^1$ in the place of $\cA_3$, $T_3$ and $\HH^2$; its proof uses only the coarea formula and \ref{bv:structure}. The inequality \eqref{eq:p3-log-sum} for $\mathsf l_n=\exp(-2^n)$ does not involve the dimension.
\begin{theorem}[Lower bound \stR, given \textup{(GM)}]\label{thm:p2-lower}
Let $p>4$, and let $X_N\subset M$ be sets with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, $\mathsf a\to0$, such that the strain measures $\sigma_{X_N}$ have bounded mass, the microscopic orientations converge in $L^1(M)$ to a field $U\in\cA_2(M)$, and $\int\eta\,\dd\varsigma_{X_N}\to\int\eta\,\dd\lambda$ for all $\eta\in C^2(M)$, with a measure $\lambda\ge0$. Then
\[
 \lambda\ \ge\ G_\Phi(U^-,U^+,\nu_U)\,\HH^1\res J_U .
\]
\end{theorem}
\begin{proof}
We write $X$ for $X_N$ and pass to a subsequence along which $\sigma_X$ converges weakly to a measure $\sigma$.

\emph{Step 1: reduction to a density.} Let $x_0\in J_U$, and let $u$ be normal coordinates at $x_0$ whose second axis is $\nu_U(x_0)$; let $c^\pm$ be the classes of $U^\pm(x_0)$, $V_0$ the Euclidean field with the values $c^\pm$ for $\pm u_2>0$, and $G=G_\Phi(c^-,c^+)$. Then $\kappa(d)=d^{-2}\int_{\{|u|<d\}}\dG(U^u,V_0)\,\dd u\to0$ as $d\to0$, and for $\HH^1$-almost every $x_0\in J_U$ the number $\Theta_0=\limsup_{\rho\to0}\sigma(\bar B(x_0,\rho))/(2\rho)$ is finite \cite[Thm.~2.56]{AFP}. We show for these points
\begin{equation}\label{eq:p2-lbdensity}
 \liminf_{d\to0}\frac{\lambda(\bar B(x_0,d))}{2d}\ \ge\ G ;
\end{equation}
as in Step~1 of the proof of \cref{prop:p3-lower}, in charts in which the metric is nearly Euclidean, this implies the theorem.

\emph{Step 2: parameters.} Let $C_0=4(\Theta_0+1)$ and let $d_2\le\frac12d_1$ be such that $\sigma(\bar B(x_0,2d))\le C_0d$ for $d\le d_2$. Fixed while $\mathsf a\to0$ are: $d\in(0,d_2]$; $\eta\in(0,\frac1{40}]$; $\mathsf w\in(0,\frac1{16}]$; $0<\xi\le\delta\le\mathsf M$ with $\delta\le\delta_0$, where $2\delta_0\le\mathsf b_1$ for the number of \cref{prop:p2-rigidity}; an integer $n_0\ge1$; and $\mathsf h\in(0,\frac1{10}]$ with $k=\lfloor1/(6\mathsf h)\rfloor$. Let $\Gamma=\sigma_X(\{|u|<d+30r\})$; its upper limit is at most $C_0d$. Below, $o(1)$ is a quantity that tends to zero as $\mathsf a\to0$ for fixed parameters.

\emph{Step 3: boxes and local fields.} For $o\in[0,r)^2$ let $\mathsf c_i=o+r(i+(\frac12,\frac12))$, $i\in\Z^2$, and let $\mathcal I$ be the set of the $i$ with $B^{4\eta}(\mathsf c_i)\subset\{|u|<d\}$; it has at most $Cd^2r^{-2}$ elements. Write $\chi_i$, $A_i$, $\mathsf m_i$ for $\chi_{\mathsf c_i}$, $A_{\mathsf c_i}$, $\mathsf m(\mathsf c_i)$. \emph{The offset $o$ can be chosen such that}
\begin{equation}\label{eq:p2-origin}
 \sum_{i\in\mathcal I}\int\chi_i\,\dd\varsigma_X\ \le\ (1+8\eta)^2\int\varphi_d\,\dd\varsigma_X+o(1),
\end{equation}
where $\varphi_d\in C^2_c$, $0\le\varphi_d\le1$, is equal to one on $\{|u|\le d\}$ and vanishes for $|u|\ge(1+\eta)d$. Indeed, the mean over $o$ of $\sum_{i\in\mathcal I}\chi_i(u)$ is $\mathsf g(u)=r^{-2}\int\chi_0((u-\mathsf c)/r)\,\ind\{B^{4\eta}(\mathsf c)\subset\{|u|<d\}\}\,\dd\mathsf c$, a function of class $C^2$ with second derivatives at most $C_\eta r^{-2}$, with $0\le\mathsf g\le\int\chi_0\le(1+8\eta)^2$ and with support in $\{|u|\le d\}$. The function $\varphi_d-(1+8\eta)^{-2}\mathsf g$ has values in $[0,1]$; so by \eqref{eq:p2-positivity}, whose right-hand side for it is at least $-C_{\eta,d}(\mathsf a^2r^{-2}+\mathsf a^{4/3})\mathsf a^{-2}$, the integral of $(1+8\eta)^2\varphi_d-\mathsf g$ against $\varsigma_X$ is at least $-C_{\eta,d}(\mathsf a/r^2+\mathsf a^{1/3})=o(1)$. As the mean is $\int\mathsf g\,\dd\varsigma_X$, there is an offset as claimed.

A point lies in the square $\mathsf q_{12}$ of the chart of $\mathsf c_i$ for at most $C$ indices $i$; so $\sum_{i\in\mathcal I}r\,\mathsf m_i\le C\Gamma$. Let $\mathcal I_1,\mathcal I_2,\mathcal I_3$ be the sets of the $i\in\mathcal I$ with $\mathsf m_i<\delta$, $\delta\le\mathsf m_i\le\mathsf M$ and $\mathsf m_i>\mathsf M$; then $\#\mathcal I_2\le C\Gamma/(\delta r)$, $\#\mathcal I_3\le C\Gamma/(\mathsf Mr)$. By \cref{prop:p2-positivity}(b) every integral in \eqref{eq:p2-origin} is at least $-C_\eta\mathsf a$; as $\mathsf a\,\#\mathcal I\le Cd^2\mathsf a/r^2=o(1)$, the sum over $\mathcal I_2$ alone satisfies the same bound. For $i\in\mathcal I_2$ let $W_i$ be a field on $B^{2\eta}(\mathsf c_i)$ as in \cref{lem:p2-localfields}. For $i\in\mathcal I_3$ let $W_i$ be an arbitrary constant. For $i\in\mathcal I_1$ the number $\mathsf b_i=\mathsf m_i+r+\eps$ is at most $2\delta$ for small $\mathsf a$, and \cref{prop:p2-rigidity} gives a constant class in the chart of $\mathsf c_i$; let $W_i$ be the constant Euclidean field with this tensor. With $\mathsf e_i=r^{-2}\int_{B^{2\eta}(\mathsf c_i)}\dG(W_i,U^u_X)\,\dd u$ we have $\mathsf e_i\le\xi$ on $\mathcal I_2$, $\mathsf e_i\le C$ on $\mathcal I_3$, and by \eqref{eq:p2-rigidity} and \eqref{eq:p2-transition}
\[
 \mathsf e_i\le C\Big[\frac{\mathsf b_i}{\log(e/\mathsf b_i)}+\sqrt{\eps\mathsf b_i}+r\Big]\qquad(i\in\mathcal I_1).
\]
Here $r\sum_{\mathcal I_1}\mathsf b_i\le C(\Gamma+d^2(1+\eps/r))$, and $r\sum_{\mathcal I_1}\sqrt{\eps\mathsf b_i}\le r(\#\mathcal I\cdot\eps\sum\mathsf b_i)^{1/2}\le C(d^2(\Gamma+d^2)\eps/r)^{1/2}=o(1)$. Adding up,
\begin{equation}\label{eq:p2-esum}
 r\sum_{i\in\mathcal I}\mathsf e_i\le C\,\mathsf E,\qquad\mathsf E=\Gamma\Big(\frac\xi\delta+\frac1{\mathsf M}\Big)+\frac{\Gamma+d^2}{\log(e/(2\delta))}+d^2+o(1).
\end{equation}

\emph{Step 4: cuts.} For $\mathsf s\in[-\eta r,\eta r]^2$ let $E_i=\mathsf c_i+\mathsf s+r[-\frac12,\frac12)^2$, $i\in\mathcal I$, and let $\mathsf D'$ be the interior of the union of their closures; it contains $\{|u|<d-3r\}$. Let $\tilde U$ be equal to $W_i$ on $E_i\cap\mathsf D'$. By \cref{lem:glue} this is a Euclidean field, and for almost every $\mathsf s$ its jump set consists, up to null sets, of the jump sets of the $W_i$ in the interiors $E_i^\circ$ and of subsets of the common sides of the squares, on which the traces are the values of the two fields. Let $\mathsf J$ be the sum over these sides of the integrals of $\dG(W_i,W_j)$. The mean of $\mathsf J$ over $\mathsf s$ is at most $\frac C{\eta r}\sum_ir^2\mathsf e_i$, since a side orthogonal to an axis sweeps a strip in $B^{2\eta}(\mathsf c_i)\cap B^{2\eta}(\mathsf c_j)$; so $\mathsf s$ can be fixed with $\mathsf J\le\frac C\eta\mathsf E$. By \cref{lem:p2-localfields} and \eqref{eq:p2-origin}
\begin{equation}\label{eq:p2-ufield}
\begin{gathered}
 \int_{\mathsf D'}\dG(\tilde U,U^u_X)\,\dd u\le Cr\,\mathsf E,\qquad\sum_iJ_\omega(\tilde U;E_i^\circ)\le C\,\Gamma,\\
 \sum_iI^{A_i}(\tilde U;E_i^\circ)\le(1+8\eta)^2\int\varphi_d\,\dd\varsigma_X+\frac{C\xi\Gamma}\delta+o(1).
\end{gathered}
\end{equation}

\emph{Step 5: rounding.} Let $n$ be uniformly distributed in $\{n_0,\dots,2n_0-1\}$ and, given $n$, $\mathsf o$ uniformly distributed in $[0,\mathsf l_n)^2$; let $\bar U=\mathsf R_{\mathsf l_n,\mathsf o}\tilde U$. Almost surely this is a Euclidean field whose jump set is the set of the points of $J_{\tilde U}$ whose two traces lie in different squares of the grid. Let $\ind_{\rm s}$ be the indicator of this event and $\theta=\theta_{\tilde U}$; its conditional mean at a point is at most $\min\{1,C\theta/\mathsf l_n\}$, and the traces change by at most $C\mathsf l_n$. The three estimates of Step~5 of the proof of \cref{prop:p3-lower} hold without change, with lengths for areas:
\begin{itemize}[nosep]
\item on the interior jumps the density of $I^{A_i}$ increases by at most $C\ind_{\rm s}\bar\omega(C\mathsf l_n)$, whose integral has a mean of at most $\frac C{n_0}\sum_iJ_\omega(\tilde U;E_i^\circ)\le C\Gamma/n_0$, by \eqref{eq:p3-log-sum};
\item on the cuts the density of the energy is at most $C\ind_{\rm s}\bar\omega(\theta+C\mathsf l_n)$, with a mean of at most $C\theta(1+2^n)$; so the integral has a mean of at most $C4^{n_0}\mathsf J$;
\item the length of $J_{\bar U}$ has a mean of at most $C\exp(4^{n_0})(\Gamma+\mathsf J)$.
\end{itemize}
Fix $n$ and $\mathsf o$ such that each of the three quantities is at most four times its bound. As $|A_i-I|\le Cd^2$, \eqref{eq:p2-IA} gives
\begin{equation}\label{eq:p2-r2}
\begin{aligned}
 I(\bar U;\mathsf D')\le(1+8\eta)^2\int\varphi_d\,\dd\varsigma_X&+C\Gamma\Big(\frac\xi\delta+\frac1{n_0}\Big)+\frac{C4^{n_0}}\eta\mathsf E\\
 &+C\bar\omega(Cd^2)\,e^{4^{n_0}}\Big(\Gamma+\frac{\mathsf E}\eta\Big)+o(1),
\end{aligned}
\end{equation}
and $\int_{\mathsf D'}\dG(\bar U,U^u_X)\,\dd u\le C\mathsf l_{n_0}d^2+Cr\mathsf E$.

\emph{Step 6: comparison with the step.} Let $\ell=\mathsf wd$, and consider the squares $(\ell j,0)+\ell\mathsf q$ for the integers $j$ with $\ell(|j|+\frac12)\le(1-2\mathsf w)d$. They are disjoint, they lie in $\mathsf D'$ for small $\mathsf a$, and their number $\mathsf n$ satisfies $(1-8\mathsf w)2d\le\mathsf n\ell\le2d$. By \cref{prop:p2-steps} on each of them and the concavity of $\bar\omega$
\[
 I(\bar U;\mathsf D')\ge\mathsf n\ell\Big[G^k_{q_\natural,Q_\natural}(c^-,c^+)-C\mathsf h-C\bar\omega\Big(\frac{2\mathsf e}{\mathsf h\,\mathsf n\ell^2}\Big)\Big],\qquad\mathsf e=\int_{\{|u|<d\}\cap\mathsf D'}\dG(\bar U,V_0)\,\dd u,
\]
and $\mathsf e\le C\mathsf l_{n_0}d^2+Cr\mathsf E+C\int_M\dG(U_X,U)\,\dd A+\kappa(d)d^2$, $\mathsf n\ell^2\ge\mathsf wd^2$.

\emph{Step 7: limits.} Let $\mathsf a\to0$. The integral $\int\varphi_d\,\dd\varsigma_X$ tends to $\int\varphi_d\,\dd\lambda\le\lambda(\bar B(x_0,(1+\eta)d))$, the upper limit of $\Gamma$ is at most $C_0d$, and that of $\mathsf E$ is at most
\[
 \mathsf E_0=C_0d\Big(\frac\xi\delta+\frac1{\mathsf M}\Big)+\frac{C_0d+d^2}{\log(e/(2\delta))}+d^2 .
\]
So, whenever the bracket is nonnegative,
\begin{multline*}
 (1-8\mathsf w)\,2d\,\Big[G^k_{q_\natural,Q_\natural}(c^-,c^+)-C\mathsf h-C\bar\omega\Big(\frac{C\mathsf l_{n_0}+2\kappa(d)}{\mathsf w\mathsf h}\Big)\Big]\le(1+8\eta)^2\lambda(\bar B(x_0,(1+\eta)d))\\
 +CC_0d\Big(\frac\xi\delta+\frac1{n_0}\Big)+\frac{C4^{n_0}}\eta\mathsf E_0+C\bar\omega(Cd^2)e^{4^{n_0}}\Big(C_0d+\frac{\mathsf E_0}\eta\Big).
\end{multline*}
Let $G>0$, since otherwise there is nothing to prove, and let $0<\gamma\le\frac1{40}$ with $10\gamma<G$. Choose $\mathsf w=\eta=\gamma$; then $\mathsf h$ with $C\mathsf h\le\gamma$ and $G^k_{q_\natural,Q_\natural}(c^-,c^+)\ge G-\gamma$, by \cref{lem:p2-spacingclass}; then $n_0$ with $CC_0/n_0\le\gamma$ and $C\bar\omega(C\mathsf l_{n_0}/(\mathsf{wh}))\le\frac12\gamma$; then $\mathsf M$ and $\delta$ with $C4^{n_0}\eta^{-1}(C_0/\mathsf M+(C_0+1)/\log(e/(2\delta)))\le\gamma$; and then $\xi$ with $(CC_0+C4^{n_0}\eta^{-1}C_0)\xi/\delta\le\gamma$. For all sufficiently small $d$ the remaining terms are small, too: $C4^{n_0}\eta^{-1}d\le\gamma$, $C\bar\omega(Cd^2)e^{4^{n_0}}(C_0+\mathsf E_0/(\eta d))\le\gamma$ and $C\bar\omega(2\kappa(d)/(\mathsf{wh}))\le\frac12\gamma$. The inequality becomes
\[
 (1-8\gamma)\,2d\,(G-3\gamma)\le(1+8\gamma)^2\lambda(\bar B(x_0,(1+\gamma)d))+5\gamma d ,
\]
and dividing by $2d$ and letting $d\to0$ and then $\gamma\to0$ we obtain \eqref{eq:p2-lbdensity}.
\end{proof}
\checked{The architecture is that of \cref{sec:p3-lower}. Differences: the local energies have no sign, so the masks are of class $C^2$ and every passage to a larger mask uses \cref{prop:p2-positivity}; the errors are $\mathsf a$ per box and add up to $d^2\mathsf a/r^2=d^2\mathsf a^{1/5}$. The bound (iii) of the local fields comes from the orientation theorem instead of a bound of the energy by the charges. The source works with boxes of side $\mathsf a^{3/10}$ and a second-order comparison of the energies of a box and of its flattening; with $r=\mathsf a^{2/5}$ the first-order comparison of \cref{prop:p2-flattening} is sufficient, as in Part~VI.}

\subsection{Proof of the main theorem for \texorpdfstring{$p>4$}{p>4}}\label{sec:p2-mainproof}
\begin{proof}[Proof of \cref{thm:p2-main} for $p>4$]
Let $X_N$ be minimisers of $E_N$, for one of the two distances; they exist because the energy is lower semicontinuous and finite for distinct points. By \cref{lem:p2-spacing} they have fixed spacing bounds. Let $\mathfrak c=\inf_{U\in\mathcal U}I(U;M)$, which is finite, since $\mathcal U$ is not empty (\cref{sec:local}) and $G_\Phi\le C\omega$. By \cref{thm:p2-recovery} and \eqref{eq:p2-sumw}
\[
 \limsup_{N\to\infty}\varsigma_{X_N}(M)=\limsup_{N\to\infty}\frac{E_{\min}(N)-NZ^\triangle_\Phi}{\mathsf H}\le\mathfrak c .
\]
Choose a subsequence along which $\varsigma_{X_N}(M)$ converges to its lower limit. By \cref{cor:p2-strain} the strain measures have bounded mass; so by \cref{thm:p2-orientation} a further subsequence of the microscopic orientations converges in $L^1(M)$ to a field $U\in\mathcal U$, and by \cref{cor:p2-energymeasure} the measures $\varsigma_{X_N}$ converge to a measure $\lambda\ge0$ with $\lambda(M)=\lim\varsigma_{X_N}(M)$. By \cref{thm:p2-lower}
\[
 \liminf_{N\to\infty}\varsigma_{X_N}(M)=\lambda(M)\ \ge\ I(U;M)\ \ge\ \mathfrak c .
\]
So the limit exists and equals $\mathfrak c$, and $U$ attains the infimum. The same argument along an arbitrary subsequence shows that every subsequence of the minimisers has a further one whose microscopic orientations converge in measure to a field that attains the infimum. All results used hold for the intrinsic and for the chord distance, with the same function $G_\Phi$.
\end{proof}
\begin{proof}[Proof of \cref{thm:p2-RS}, \cref{thm:p2-curv}\textup{(1)} and \cref{thm:p2-chord} for exponents above four]
The two inequalities of \cref{thm:p2-RS} are \cref{prop:p2-lowerlaw,prop:p2-upperlaw}; the first holds for all $s>3$. If $M$ is flat, it is a torus, by the theorem of Gauss and Bonnet, its holonomy is trivial, and a parallel field has no jumps; so $\mathfrak c_M(\Phi)=0$. If $M$ is not flat, let $U\in\mathcal U$ be a field that attains the infimum. By \cref{prop:p2-lowerlaw} and \cref{thm:p2-curv}(2) on a small disc on which $K$ does not vanish, $\mathfrak c_M(\Phi)=I(U;M)\ge c\int_{J_U}\omega_2(\dG(U^-,U^+))\,\dd\HH^1>0$. The third statement is \cref{thm:p2-main} for the chord distance and $\Phi(t)=t^{-s}$, with \cref{prop:p2-G}, \cref{thm:p2-RS} and \cref{thm:p2-curv}(1).
\end{proof}
\noindent With this, the input \textup{(P2)} is proved for $s>4$, given \textup{(GM)}, by \cref{prop:p2-P2}. The remaining exponents are the subject of the next section.

\section{Slow decay: a cutoff in the Gaussian parameter}\label{sec:p2-long}
The localisation of \cref{sec:p2-local,sec:p2-recovery,sec:p2-lower} needs $p>4$. This section removes this condition: it proves \cref{thm:p2-main,thm:p2-RS} for every $p>3$, and hence the input \textup{(P2)} for every $s>3$; and with other reference terms it proves the corresponding theorems for the inverse cube and, for chord distances, for the exponents $2<s<3$. It corresponds to \cite[Sect.~9, App.~B--E, Part~W]{OKP}.

The profile is split at a parameter $\eps\in(0,1]$:
\begin{equation}\label{eq:p2-split}
 \Phi=\Phi_\eps+\Psi_\eps,\qquad\Phi_\eps(t)=\int_{[\eps,\infty)}e^{-vt^2}\,\dd\mu_\Phi(v),\qquad\Psi_\eps(t)=\int_{(0,\eps)}e^{-vt^2}\,\dd\mu_\Phi(v).
\end{equation}
The \emph{cutoff} $\Phi_\eps$ has the divergent core of $\Phi$, because $\Psi_\eps(0)=\mu_\Phi((0,\eps))$ is finite, and its measure vanishes near zero; so it satisfies \eqref{eq:p2-p} with every exponent, and the preceding sections apply to it. The \emph{tail} $\Psi_\eps$ is bounded and carries the slow decay. We write $w_i^F$, $Z_F$, $P_F$, $E^F_N$, $G_F$ for the quantities formed with a function $F$ in the place of $\Phi$; all but the last one are linear in $F$. For a radial function $F$ on the plane, $F(x)=k(|x|^2)$,
\begin{equation}\label{eq:p2-ZP}
 Z_F=\sum_{z\in\Lambda\setminus\{0\}}F(z),\qquad b_\triangle P_F=-\sum_{z\in\Lambda\setminus\{0\}}|z|^2k'(|z|^2).
\end{equation}
Throughout $g_v(x)=e^{-v|x|^2}$, and $\alpha=\frac p2-1$. By \eqref{eq:p2-p}, summing over the intervals $(2^{-j-1}\eps,2^{-j}\eps]$,
\begin{equation}\label{eq:p2-moments}
 \int_{(0,\eps)}v^{-1}\dd\mu_\Phi\le C\eps^\alpha,\qquad\int_{[\mathsf H^{-2},\eps)}v^{-2}\dd\mu_\Phi\le C\mathsf r_p(\mathsf H),\qquad
 \mathsf r_p(\mathsf H)=\begin{cases}\mathsf H^{4-p}&3<p<4,\\1+\log\mathsf H&p=4,\\1&p>4,\end{cases}
\end{equation}
and $\mathsf r_p(\mathsf H)=o(\mathsf H)$ exactly because $p>3$.
\begin{theorem}[Comparison with the cutoff \stR, given \textup{(GM)}]\label{thm:p2-cutoff}
Assume \textup{(GM)}, and let $\Phi$ satisfy \eqref{eq:p2-profile} and \eqref{eq:p2-p} with $p>3$. There are $\eps_0\in(0,1]$, spacing bounds $q_*$, $Q_*$ and constants $c>0$, $C$, all depending only on $\Phi$, with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $F=\Phi$ and for $F=\Phi_\eps$ with $0<\eps\le\eps_0$, $G_F=G_{F;q,Q}$ whenever $q\le q_*$ and $Q\ge Q_*$.
\item For $0<\eps\le\eps_0$ and all orientations and normals, $G_{\Phi_\eps}\le G_\Phi\le(1+C\eps^\alpha)\,G_{\Phi_\eps}$.
\item Let $X$ be a set of exactly $N$ points of $M$ with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, and $S$ its strain. For the intrinsic and for the chord distance, and for $0<\eps\le1$,
\[
 \big|E_N^{\Psi_\eps}(X)-NZ_{\Psi_\eps}\big|\le C'\eps^\alpha(S+1)+C'\mathsf r_p(\mathsf H),
\]
with $C'$ depending on $\Phi$, $M$, $q$ and $Q$. No bound for $S$ is assumed.
\item $G_\Phi$ has all the properties that are stated in \cref{prop:p2-G}.
\item $c\,\omega_2(\dG(A,B))\le G_\Phi(A,B,\nu)\le C\,\omega_2(\dG(A,B))$ for all orientations and normals.
\end{enumerate}
\end{theorem}
Parts (2) and (5) compare two strip problems on one arrangement: a strip is made periodic, and on the periodic arrangement the rows of the tail are bounded by the strain, through a filter in Fourier space that separates the mean density from the frequencies of the lattice. Part (3) uses the same filter on the surface.

\subsection{Rows of a kernel without a sign}\label{sec:p2-kernels}
\paragraph{Uniformity in the metric} In \cref{sec:p2-below} the results of this and the next subsections are needed for metrics that vary with $N$. Let $\mathfrak R$ be a set of smooth functions $\varrho$ on $M$ with $\frac12\le\varrho\le2$, $\int_M\varrho\,\dd A=A$ and with uniformly bounded derivatives of every order. The metrics $\varrho g$ have area $A$, are uniformly equivalent to $g$, have a common lower bound for the injectivity radius, and all their curvature quantities are uniformly bounded. The constants in this subsection depend on the metric only through such bounds; so they can be chosen common to all metrics $\varrho g$, $\varrho\in\mathfrak R$. Unless other dependences are mentioned, constants in the rest of \cref{sec:p2-long} depend on $M$, $q$, $Q$ and $\mathfrak R$.

\paragraph{Labels at a site} Let $X$ be a set in the plane or in $M_{\mathsf H}$ with separation at least $q$ and covering radius at most $Q$, and $T$ a Delaunay triangulation. For a site $x_i$ and $R\ge1$ let $J_i(R)=S(B(x_i,20R))$ be the strain of the edges with midpoint within $20R$ of $x_i$, and let $\rho_i$ be the supremum of the numbers $R\ge1$, on $M$ with $R\le c_0\mathsf H$, such that all faces that meet $B(x_i,8R)$ are regular; $\rho_i=0$ if there is no such number. Here $c_0$ is a small constant. An edge is counted in $J_i(R)$ for at most $CR^2$ sites, and if $\rho_i<R$, an irregular face meets $B(x_i,8R)$; so
\begin{equation}\label{eq:p2-Jsum}
 \sum_iJ_i(R)\le CR^2S,\qquad\#\{i:\rho_i<R\}\le CR^2S,\qquad\sum_i(1+\rho_i)^{-10}\le C(S+1),
\end{equation}
where $R\le c_0\mathsf H$ on $M$. For periodic arrangements the sums and $S$ are taken over one period, all $R\ge1$ are allowed, and $S+1$ is replaced by $S$. If $\rho_i\ge1$, there are a development $\delta_i$ on $B(x_i,8\rho_i)$ with $\delta_i(x_i)=0$ and its inverse branch $\iota_i$ on $B(0,7.6\rho_i)$ (\cref{lem:p2-develop}). For $w\in\Lambda$ with $0<|w|\le\rho_i$ the point $x_{i(w)}=\iota_i(w)$ is a site. Let $e_w=w/|w|$, and let $C_{\mathsf T}$ and $\alpha_{\mathsf T}(i,w)$ be the tensor and the fractions of Steps~3 and~5 of the proof of \cref{prop:p2-L14}. In the plane the terms with $\mathsf H$ are absent in the following statements.
\begin{lemma}[Expansion of the labelled distances \stR]\label{lem:p2-labelexp}
Let $\rho_i\ge1$, and let $r$ be the intrinsic or the chord distance, in contact units.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For $w\in\Lambda$ with $0<|w|\le\rho_i$
\[
 \Big|r(x_i,x_{i(w)})^2-|w|^2\Big(1+\sum_{\mathsf T}\alpha_{\mathsf T}(i,w)\,e_w^\top C_{\mathsf T}e_w\Big)\Big|\le C|w|^8\big(J_i(|w|)+\mathsf H^{-2}\big).
\]
\item Let $y_j$ be the position of the site $x_j$ in normal coordinates at $x_i$. There is $O_i\in\SO(2)$ with $|y_{i(w)}-O_iw|\le C|w|^4\big(J_i(|w|)^{1/2}+\mathsf H^{-2}\big)$ for these $w$.
\item Every other site $x_j\ne x_i$ satisfies $\ell_{ij}\ge0.9\,\rho_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(c) By \cref{lem:p2-develop}(b) the image of $\iota_i$ contains $B(x_i,7.2\rho_i)$, and if $\ell_{ij}<0.9\rho_i$, then $w=\delta_i(x_j)\in\Lambda$ has $|w|\le1.05\cdot0.9\rho_i<\rho_i$ and $x_j=\iota_i(w)$.

(a), (b) Let $\mathsf y(\sigma)$ be the position of $\iota_i(\sigma w)$ in the normal coordinates, $0\le\sigma\le1$. At distance at most $2|w|$ from $x_i$ the metric in these coordinates is $I+O(|w|^2\mathsf H^{-2})$, and on discs of bounded radius it differs from a constant metric by $O((1+|w|)\mathsf H^{-2})$ in $C^3$. Let $\mathsf T$ be a face that meets the path, $\hat{\mathsf T}$ the triangle with straight sides and the same vertices in the coordinates, and $a_{\mathsf T}$ the affine map onto $\hat{\mathsf T}$ of the unit triangle that $\delta_i$ associates with $\mathsf T$. By \cref{prop:p2-mesh}(d) the map $\iota_i$, read in the normal coordinates, has the differential $Da_{\mathsf T}+O(|w|\mathsf H^{-2})$ on this triangle, and
\[
 Da_{\mathsf T}^\top Da_{\mathsf T}=I+C_{\mathsf T}+O(|w|^2\mathsf H^{-2}).
\]
For two adjacent triangles the maps $a_{\mathsf T}$, $a_{\mathsf T'}$ agree on the common edge; both preserve the orientation, so their rotational parts, and hence the maps $Da_{\mathsf T}$, $Da_{\mathsf T'}$ themselves, differ by at most $C(|C_{\mathsf T}|+|C_{\mathsf T'}|+|w|^2\mathsf H^{-2})$. The path runs through at most $C|w|$ faces, all of them regular, whose edges are counted in $J_i(|w|)$; adding along a chain of adjacent faces and using the Cauchy--Schwarz inequality and \cref{lem:p2-regular}(b), the matrices $Da_{\mathsf T}$ of any two faces met by the path, or having $x_i$ as a vertex, differ by at most
\[
 \mathsf o=C\big(|w|J_i(|w|)\big)^{1/2}+C|w|^3\mathsf H^{-2}.
\]
For (b) let $O_i$ be the rotational part of $Da_{\mathsf T_0}$ for a fixed face $\mathsf T_0$ at $x_i$; since $y_{i(w)}=\int_0^1\mathsf y'\,\dd\sigma$, $|y_{i(w)}-O_iw|\le C|w|(\mathsf o+|w|^2\mathsf H^{-2})$. For (a) use $\ell_{i\,i(w)}^2=|y_{i(w)}|^2=\int_0^1|\mathsf y'|^2\dd\sigma-\int_0^1|\mathsf y'-y_{i(w)}|^2\dd\sigma$. The first integral is $|w|^2(1+\sum_{\mathsf T}\alpha_{\mathsf T}e_w^\top C_{\mathsf T}e_w)+O(|w|^4\mathsf H^{-2})$, the second is at most $C|w|^2(\mathsf o+|w|\mathsf H^{-2})^2\le C|w|^3J_i(|w|)+C|w|^8\mathsf H^{-4}$. The chord distance differs from the intrinsic one by a factor $1+O(\ell^2\mathsf H^{-2})$.
\end{proof}
\begin{lemma}[Rows of a signed kernel \stR]\label{lem:p2-signed}
There is $y_0\in(0,1]$, depending on $M$ and $q$, with the following property. For $x\in M$ let $K_x(z)=k(x,|z|^2)$, $z\in\R^2\setminus\{0\}$, be a radial function with
\begin{equation}\label{eq:p2-kernelbounds}
\begin{gathered}
 |\partial_y^jk(x,y)|\le\mathsf A\,(1+y)^{-10}\quad(j=0,1,2),\\
 |\partial_y^jk(x,y)-\partial_y^jk(x',y)|\le\mathsf A_1\,d_g(x,x')\,(1+y)^{-10}\quad(j=0,1)
\end{gathered}
\end{equation}
for $y\ge y_0$, where $d_g$ is the distance in the metric $g$, and for a set $X$ of $n$ points as above let $w_i=\sum_{j\ne i}K_{x_i}(r_{ij})-Z_{K_{x_i}}+P_{K_{x_i}}(|V_i|-b_\triangle)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item On $M$, for either distance, $\big|\sum_iw_i\big|\le C\mathsf A(S+1)+C\mathsf A_1(\sqrt S+1)$. In particular, if $n=N$ and $K$ does not depend on $x$, $\big|\sum_{i\ne j}K(r_{ij})-NZ_K\big|\le C\mathsf A(S+1)$.
\item For a periodic set in the plane and a kernel that does not depend on $x$, the sum of $w_i$ over one period is at most $C\mathsf AS$ in absolute value.
\end{enumerate}
The constants depend on $q$, $Q$ and $M$, and in \textup{(b)} not on the periods.
\end{lemma}
\begin{proof}
Sums over $i$ are sums over all sites, respectively over the sites of one period, and $n\le C\mathsf H^2$. The number $y_0$ is chosen smaller than one and than the squares of all distances $r_{ij}$ that can occur; only arguments $y\ge y_0$ of $k$ are used.

\emph{Step 1: labelled pairs.} Let $\rho_i\ge1$. By \cref{lem:p2-labelexp}(c) and packing the pairs that are not labelled contribute at most $C\mathsf A(1+\rho_i)^{-18}$ to the row, and so do the vectors with $|w|>\rho_i$ to $Z_{K_{x_i}}$. For a labelled pair $r^2$ and $|w|^2$ are comparable; by Taylor's formula, \cref{lem:p2-labelexp}(a), $\big(\sum_{\mathsf T}\alpha_{\mathsf T}|C_{\mathsf T}|\big)^2\le CJ_i(|w|)$ and $|r^2-|w|^2|\le C|w|^2$,
\begin{multline*}
 K_{x_i}(r_{i\,i(w)})=k(x_i,|w|^2)+\partial_yk(x_i,|w|^2)\,|w|^2\sum_{\mathsf T}\alpha_{\mathsf T}(i,w)\,e_w^\top C_{\mathsf T}e_w\\
 +O\big(\mathsf A(1+|w|)^{-10}(J_i(|w|)+\mathsf H^{-2})\big).
\end{multline*}
By \eqref{eq:p2-Jsum} the errors add up to at most $C\mathsf A(S+1)$ over all sites and vectors; and the sites with $\rho_i=0$, at most $CS$ in number, have bounded terms, at most $C\mathsf A$. So, with the sum over the pairs with $0<|w|\le\rho_i$,
\begin{equation}\label{eq:p2-signed1}
 \sum_i\Big(\sum_{j\ne i}K_{x_i}(r_{ij})-Z_{K_{x_i}}\Big)=\sum_{(i,w)}\partial_yk(x_i,|w|^2)|w|^2\sum_{\mathsf T}\alpha_{\mathsf T}(i,w)\,e_w^\top C_{\mathsf T}e_w+O(\mathsf A(S+1)).
\end{equation}

\emph{Step 2: the first-order terms.} Let $R$ be the radius of a shell of $\Lambda$ with $m_R$ vectors, $m_R\le CR^2$. As in the proof of \eqref{eq:p2-L14f} collect the terms of a face $\mathsf T$ with a vertex $x_{\mathsf T}$. Only roots within $3R$ of $x_{\mathsf T}$ contribute, at most $CR^2m_R$ pairs; replacing $\partial_yk(x_i,R^2)$ by $\partial_yk(x_{\mathsf T},R^2)$ changes the sum over all faces by at most
\[
 C\mathsf A_1\,R\mathsf a\,(1+R^2)^{-10}R^2\cdot R^2m_R\sum_{\mathsf T}|C_{\mathsf T}|\le C\mathsf A_1R^{-10}\,\mathsf a(nS)^{1/2}\le C\mathsf A_1R^{-10}\sqrt S .
\]
If all faces that meet $B(x_{\mathsf T},20R)$ are regular, all roots in question have $\rho_i\ge R$, and by the bijection in the proof of \eqref{eq:p2-L14f} the sum of $\alpha_{\mathsf T}(i,w)e_w^\top C_{\mathsf T}e_w$ over the pairs with $|w|=R$ is exactly $\frac14m_R\tr C_{\mathsf T}$. At most $CR^2S$ faces do not have this property; they contribute at most $C\mathsf A(1+R^2)^{-10}R^2\cdot R^2m_R\cdot R^2S$. Summing over the shells, where on $M$ the shells with $R>\frac1{20}c_0\mathsf H$ are negligible,
\[
 \sum_{(i,w)}\cdots=\sum_{\mathsf T}\frac14\Big(\sum_Rm_RR^2\,\partial_yk(x_{\mathsf T},R^2)\Big)\tr C_{\mathsf T}+O=-\frac{b_\triangle}4\sum_{\mathsf T}P_{K_{x_{\mathsf T}}}\tr C_{\mathsf T}+O,
\]
with $O=O(\mathsf A(S+1)+\mathsf A_1\sqrt S)$, by \eqref{eq:p2-ZP}.

\emph{Step 3: the areas.} If all faces near $x_i$ are regular, there are six of them at $x_i$, they are nearly equilateral, and $V_i$ is contained in their union. The part $V_i\cap\mathsf T$ of a regular face has the area $\frac16b_\triangle+O(\sum_{e\subset\partial\mathsf T}|\ell_e-1|+\mathsf H^{-2})$, because for planar triangles near to the equilateral one it is a smooth function of the side lengths, equal to a third of the area in the equilateral case. As $|P_{K_x}|\le C\mathsf A$ and $|P_{K_x}-P_{K_{x'}}|\le C\mathsf A_1d_g(x,x')$,
\[
 \sum_iP_{K_{x_i}}(|V_i|-b_\triangle)=\sum_{\mathsf T}\sum_{x_i\in\mathsf T}P_{K_{x_i}}\Big(|V_i\cap\mathsf T|-\frac{b_\triangle}6\Big)+O(\mathsf AS)=\sum_{\mathsf T}P_{K_{x_{\mathsf T}}}\Big(|\mathsf T|-\frac{b_\triangle}2\Big)+O,
\]
where the replacement of $x_i$ by $x_{\mathsf T}$ costs at most $C\mathsf A_1\mathsf a\sum_{\mathsf T}(\sum_{e\subset\partial\mathsf T}|\ell_e-1|+\mathsf H^{-2})\le C\mathsf A_1(\sqrt S+1)$, and the sites near irregular faces, at most $CS$ in number, contribute at most $C\mathsf AS$. By Step~3 of the proof of \cref{prop:p2-L14}, $|\mathsf T|-\frac12b_\triangle=\frac14b_\triangle\tr C_{\mathsf T}+O(|C_{\mathsf T}|^2+\mathsf H^{-2})$. So this sum cancels the first-order terms of Step~2 up to the errors allowed. If $n=N$ and $K$ does not depend on $x$, the area terms add up to zero. In the plane all terms with $\mathsf H$ and $\mathsf A_1$ are absent.
\end{proof}
\noindent In \cite{OKP} this is Lemma~B.1; it is derived there from the redistribution of Part~M. Here the counting of the paths in the proof of \cref{prop:p2-L14} is used a second time, now in both directions.
\begin{lemma}[Cells and density \stR]\label{lem:p2-density}
Let $X\subset M$ be a set of $N$ points as above, let $\varrho\in\mathfrak R$, and form the cells $V_i$, the areas $a_i$ of the cells and the strain $S$ in the metric $\mathsf H^2\varrho g$. Then $\sum_i(a_i-b_\triangle)^2\le C(S+1)$, and for every Lipschitz function $f$ on $M$
\[
 \Big|\sum_if(x_i)-\frac{\mathsf H^2}{b_\triangle}\int_Mf\varrho\,\dd A\Big|\le C\,\mathsf H\big(\|f\|_\infty\sqrt{S+1}+\Lip(f)\big).
\]
\end{lemma}
\begin{proof}
If all faces near $x_i$ are regular, $|a_i-b_\triangle|\le C(\sum|\ell_e-1|+\mathsf H^{-2})$ with the sum over the edges near $x_i$, by the preceding proof; the other sites are at most $CS$ in number, and their cells have bounded areas. The difference in the second assertion is $\sum_if(x_i)(1-a_i/b_\triangle)+b_\triangle^{-1}\sum_i\int_{V_i}(f(x_i)-f)$, with the area of $\mathsf H^2\varrho g$; the first sum is at most $\|f\|_\infty(CN(S+1))^{1/2}$, the second at most $CN\Lip(f)\mathsf a$.
\end{proof}

\subsection{A filter between the density and the lattice}\label{sec:p2-filter}
The nonzero vectors of $\Lambda^*$ have length at least $2/\sqrt3$; so the nonzero vectors of $\sqrt\kappa\Lambda^*$, $\kappa\ge\frac12$, have length at least $\sqrt{2/3}$. Fix a real radial Schwartz function $\varkappa$ on the plane whose Fourier transform is equal to one near the origin and is supported in a disc of radius less than $\sqrt{2/3}$. For $0<v\le1$ let
\[
 g_v=K^{\rm lo}_v+K^{\rm hi}_v,\qquad K^{\rm lo}_v=\varkappa*\varkappa*g_v,\qquad\widehat{g_v}(\xi)=\frac\pi v\,e^{-\pi^2|\xi|^2/v}.
\]
\begin{lemma}[The two parts of a Gaussian \stR]\label{lem:p2-loHi}
Let $0<v\le1$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $K^{\rm hi}_v$ satisfies the first line of \eqref{eq:p2-kernelbounds} with $\mathsf A=Ce^{-c/v}$, and $\int K^{\rm hi}_v=0$.
\item For $\frac12\le\kappa\le2$, $\sum_{z\in\Lambda}K^{\rm lo}_v(\kappa^{-1/2}z)=\kappa\pi/(b_\triangle v)$. Hence $Z_{K^{\rm lo}_v}=\pi/(b_\triangle v)-K^{\rm lo}_v(0)$ and $b_\triangle P_{K^{\rm lo}_v}=\pi/(b_\triangle v)$.
\item $|K^{\rm lo}_v(x)|\le Ce^{-cv|x|^2}+C(1+|x|)^{-12}$ and $|\nabla K^{\rm lo}_v(x)|\le C\sqrt v\,e^{-cv|x|^2}+C(1+|x|)^{-12}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The Fourier transform of $K^{\rm hi}_v$ is $(1-\hat\varkappa^2)\widehat{g_v}$; it vanishes near the origin, and on the support of $1-\hat\varkappa^2$ the function $\widehat{g_v}$ and its derivatives are at most $Ce^{-c/v}e^{-c|\xi|^2}$. So every Schwartz seminorm of $K^{\rm hi}_v$ is at most $Ce^{-c/v}$. A radial Schwartz function is of the form $k(|x|^2)$, where $k$ is smooth on $[0,\infty)$ and its derivatives are bounded by seminorms of the function. (b) By the Poisson summation formula the sum is $\frac\kappa{b_\triangle}\sum_{\xi\in\Lambda^*}\widehat{K^{\rm lo}_v}(\sqrt\kappa\,\xi)$, and only $\xi=0$ contributes. For the second assertion take $\kappa=1$ and the derivative at $\kappa=1$: for $F_\kappa(x)=F(\kappa^{-1/2}x)$ the formula \eqref{eq:p2-ZP} gives
\begin{equation}\label{eq:p2-ZPkappa}
 b_\triangle P_{F_\kappa}=\kappa\,\frac{\dd}{\dd\kappa}Z_{F_\kappa}.
\end{equation}
(c) In $\int(\varkappa*\varkappa)(u)\,g_v(x-u)\,\dd u$ the Gaussian is at most $e^{-v|x|^2/4}$ for $|u|\le\frac12|x|$, and the other part is at most $C(1+|x|)^{-12}$; the same holds for the gradient, with $|\nabla g_v|\le C\sqrt vg_{v/2}$.
\end{proof}
For a set $X$ in the plane let $\nu=\sum_i\delta_{x_i}-b_\triangle^{-1}\dd x$ and $\nu_\varkappa=\varkappa*\nu$. On $M$ let $\varrho\in\mathfrak R$; the spacing bounds of $X$, its triangulation and its strain $S$ are formed in the metric $\mathsf H^2\varrho g$, whereas distances and areas in the following definitions are those of $M_{\mathsf H}$:
\begin{equation}\label{eq:p2-nu}
 \nu=\sum_i\delta_{x_i}-\frac\varrho{b_\triangle}\,\dd A_{\mathsf H},\qquad\nu_\varkappa(x)=\int\varkappa_M(x,y)\,\dd\nu(y),\qquad\varkappa_M(x,y)=\varkappa(\ell(x,y))\,\phi_0\Big(\frac{\ell(x,y)}{c_0\mathsf H}\Big),
\end{equation}
with a smooth cut-off $\phi_0$, equal to one on $[0,\frac12]$ and zero on $[1,\infty)$; $\varkappa_M$ is smooth and symmetric if $c_0$ is small.
\begin{lemma}[The filtered density \stR]\label{lem:p2-lowpass}
\textup{(a)} For a periodic set in the plane, $\int|\nu_\varkappa|^2\,\dd x\le CS$, both over one period. \textup{(b)} On $M$, $\int|\nu_\varkappa|^2\,\dd A_{\mathsf H}\le C(S+1)$.
\end{lemma}
\begin{proof}
(b) We argue in the metric $\mathsf H^2\varrho g$ for the labels, and in $M_{\mathsf H}$ for the filter. Let $x\in M$, let $x_i$ be a site nearest to $x$ and $\varrho_i=\varrho(x_i)$; the points $x$ with a given $x_i$ form a set of bounded area. Suppose first that $\rho_i\ge1$. Use normal coordinates of $M_{\mathsf H}$ at $x_i$. At distance $D$ from $x_i$ the metric $\mathsf H^2\varrho g$ is $\varrho_i(I+O(D\mathsf H^{-1}))$ there, because $\varrho$ has bounded derivatives in the metric $g$; so the position of $x_{i(w)}$ is $\varrho_i^{-1/2}O_iw$ up to an error of at most $C|w|^4(J_i(|w|)^{1/2}+\mathsf H^{-1})$, by \cref{lem:p2-labelexp}(b), with a rotation $O_i$. By the Poisson summation formula, as in \cref{lem:p2-loHi}(b), the lattice $\varrho_i^{-1/2}O_i\Lambda$ satisfies
\[
 \sum_{z\in\Lambda}\varkappa\big(y-\varrho_i^{-1/2}O_iz\big)=\frac{\varrho_i}{b_\triangle}\qquad\text{for every }y\in\R^2,
\]
and the diffuse part of $\nu_\varkappa(x)$ is $b_\triangle^{-1}\int\varkappa_M(x,\cdot)\varrho\,\dd A_{\mathsf H}=\varrho_i/b_\triangle+O(\mathsf H^{-1})$. Since $\varkappa$ and its gradient decay faster than every power, since distances between points within $D$ of $x_i$ differ from the Euclidean ones by relative errors $O(D^2\mathsf H^{-2})$, and since the sites that are not labelled have distance at least $c\rho_i$ from $x_i$, we get
\begin{equation}\label{eq:p2-lowpoint}
 |\nu_\varkappa(x)|\le C\sum_{0<|w|\le\rho_i}(1+|w|)^{-20}\big(J_i(|w|)^{1/2}+\mathsf H^{-1}\big)+C(1+\rho_i)^{-20}+C\mathsf H^{-1}.
\end{equation}
For $\rho_i=0$ this holds trivially, with a suitable constant. Square, use the Cauchy--Schwarz inequality for the sum over $w$, integrate over $x$, that is, sum over $i$, and apply \eqref{eq:p2-Jsum}; as there are at most $C\mathsf H^2$ sites, the result is at most $C(S+1)$. (a) is the same argument without the terms that contain $\mathsf H$, with $\varrho=1$.
\end{proof}
\begin{lemma}[Periodic arrangements \stR]\label{lem:p2-tailperiodic}
Let $Y$ be a periodic set in the plane with separation at least $q$ and covering radius at most $Q$, and $S$ the strain of one period. For $0<v\le1$ the sums over one period satisfy
\[
 \sum_iw_i^{K^{\rm lo}_v}(Y)=\int\nu_\varkappa\,(g_v*\nu_\varkappa)\,\dd x\in\Big[0,\ \frac\pi v\int|\nu_\varkappa|^2\,\dd x\Big],\qquad\Big|\sum_iw_i^{g_v}(Y)\Big|\le\frac Cv\,S .
\]
If \textup{(GM)} holds, $\sum_iw_i^{g_v}(Y)\ge0$ for all $v>0$; so for every measure $\sigma\ge0$ on $(0,1]$ with $\int v^{-1}\dd\sigma(v)<\infty$ and $F=\int g_v\,\dd\sigma(v)$
\begin{equation}\label{eq:p2-tailper}
 0\le\sum_iw_i^F(Y)\le C\,S\int v^{-1}\,\dd\sigma(v).
\end{equation}
\end{lemma}
\begin{proof}
Let $K=K^{\rm lo}_v$, $B=\pi/(b_\triangle v)$, $m$ the number of the sites and $A_0$ the area of one period, and let $\langle\sigma,\sigma'\rangle$ be the integral of $K(x-y)$ over $x$ in a period with respect to $\sigma$ and over all $y$ with respect to $\sigma'$. With $\mu=\nu+b_\triangle^{-1}\dd x$ and $\int K=\hat K(0)=b_\triangle B$,
\[
 \langle\mu,\mu\rangle=\langle\nu,\nu\rangle+2B\Big(m-\frac{A_0}{b_\triangle}\Big)+\frac{BA_0}{b_\triangle}=\langle\nu,\nu\rangle+2Bm-\frac{BA_0}{b_\triangle}.
\]
The pair sum of a period is $\langle\mu,\mu\rangle-mK(0)$, and by \cref{lem:p2-loHi}(b) $Z_K=B-K(0)$, $P_K=B/b_\triangle$; so $\sum_iw_i^K=\langle\mu,\mu\rangle-mK(0)-m(B-K(0))+\frac B{b_\triangle}(A_0-b_\triangle m)=\langle\nu,\nu\rangle$. As $K=\varkappa*g_v*\varkappa$ and $\varkappa$ is even, $\langle\nu,\nu\rangle=\int\nu_\varkappa(g_v*\nu_\varkappa)$, and the first assertion follows by Fourier series, because $0\le\widehat{g_v}\le\pi/v$. With \cref{lem:p2-lowpass}(a), \cref{lem:p2-signed}(b) and \cref{lem:p2-loHi}(a) we get the second assertion. The nonnegativity is \eqref{eq:p2-gauss-periodic}, which with the area terms says that $\sum_iw^{g_v}_i(Y)\ge B_v(m-A_0/b_\triangle)^2b_\triangle/A_0$.
\end{proof}

\subsection{Strips: all cutoffs at once}\label{sec:p2-cutstrips}
In this subsection $\mu_\Phi$ satisfies \eqref{eq:p2-profile} and, instead of \eqref{eq:p2-p}, only $\int_{(0,1]}v^{-1}\dd\mu_\Phi<\infty$. This includes the inverse powers $t^{-s}$ for all $s>2$. The cutoffs $\Phi_\eps$ decay faster than every power, with constants that may depend on $\eps$.
\begin{lemma}[One class for all cutoffs \stR]\label{lem:p2-cutclass}
There are $\eps_0\in(0,1]$ and spacing bounds $q_*\le\frac12$, $Q_*\ge4$ such that $G_{\Phi_\eps}=G_{\Phi_\eps;q,Q}$ for all $0<\eps\le\eps_0$, $q\le q_*$, $Q\ge Q_*$. If $\mu_\Phi$ satisfies \eqref{eq:p2-p} with $p>3$, the same holds for $\Phi$ itself.
\end{lemma}
\begin{proof}
Fix $\eps_0\in(0,1]$ with $\mu_\Phi([\eps_0,\infty))>0$. The numbers $\mathsf z_F=Z_F+b_\triangle P_F$ are integrals of the positive function $\Theta(v)-1+B_v$, which is at most $C/v$ for $v\le1$ and at most $Cve^{-v}$ for $v\ge1$; so $0<\mathsf z_*:=\mathsf z_{\Phi_{\eps_0}}\le\mathsf z_{\Phi_\eps}\le\mathsf z^*:=\mathsf z_\Phi<\infty$ for $\eps\le\eps_0$. In the proof of \cref{lem:p2-spacingclass} choose $q_*$ with $2\Phi_{\eps_0}(q_*)\ge\mathsf z^*+1$ and $Q_*$ such that $2\sum_{x\in Y}\Phi(|x|)\le\frac12\mathsf z_*$ for all $q_*$-separated sets $Y$ without a point within $Q_*$ of the origin. The second choice is possible, because this sum is at most
\[
 C\int_{Q_*/2}^\infty\Phi(t)\,t\,\dd t=C\int\frac1{2v}\,e^{-vQ_*^2/4}\,\dd\mu_\Phi(v),
\]
which tends to zero as $Q_*\to\infty$ by dominated convergence. With $\Phi_{\eps_0}\le\Phi_\eps\le\Phi$ the proof of \cref{lem:p2-spacingclass} applies to each $\Phi_\eps$, for which every exponent is allowed, and to $\Phi$ if $p>3$; only the rate at which its errors tend to zero depends on $\eps$.
\end{proof}
From now on $q_*$, $Q_*$ are these numbers; they may serve in \cref{lem:p2-spacingclass} for each of the profiles.
\begin{lemma}[Two cutoffs \stR, given \textup{(GM)}]\label{lem:p2-twocut}
There is $C$ such that for $0<\delta<\eps\le\eps_0$ and all orientations and normals
\begin{equation}\label{eq:p2-twocut}
 0\ \le\ G_{\Phi_\delta}-G_{\Phi_\eps}\ \le\ C\,G_{\Phi_\eps}\int_{[\delta,\eps)}v^{-1}\,\dd\mu_\Phi(v).
\end{equation}
If $\mu_\Phi$ satisfies \eqref{eq:p2-p} with $p>3$, this holds also for $\delta=0$, with $\Phi_0=\Phi$ and the interval $(0,\eps)$.
\end{lemma}
\begin{proof}
Let $F=\Phi_\delta-\Phi_\eps=\int_{[\delta,\eps)}g_v\,\dd\mu_\Phi$. If $\delta>0$, the profiles $\Phi_\delta$, $\Phi_\eps$ and $F$ satisfy \eqref{eq:p2-Fdecay} with every exponent. If $\delta=0$ and $p>3$, they satisfy it with the exponent $p$, since $t^j|\partial_t^jg_v(t)|\le Cg_{v/2}(t)$. Let $X$ be a competitor for $(A_-,A_+;L,W)$ in the class $(q_*,Q_*)$ with $L,W\ge k$ and $W/L\le1/k$, and let $Y$ be the periodic set of \cref{lem:p2-doubling}. Write $C_F(X)$ for the cost, and $\mathsf e_k$ for numbers that tend to zero as $k\to\infty$, for fixed $\delta$ and $\eps$. By \eqref{eq:p2-doubling} and \eqref{eq:p2-tailper}
\[
 C_{\Phi_\delta}(X)-C_{\Phi_\eps}(X)=C_F(X)=\frac1{2L}\sum_iw_i^F(Y)+O(\mathsf e_k)\in\Big[-\mathsf e_k,\ \frac{CS(Y)}{2L}\int_{[\delta,\eps)}v^{-1}\dd\mu_\Phi+\mathsf e_k\Big].
\]
The lower bound holds for every $X$ and gives $G_{\Phi_\delta}\ge G_{\Phi_\eps}$. For the upper bound choose competitors with $C_{\Phi_\eps}(X)\to G_{\Phi_\eps}$. By \cref{prop:p2-periodicstrain} and \eqref{eq:p2-doubling}, $c\,S(Y)\le\sum_iw_i^{\Phi_\eps}(Y)\le2L(C_{\Phi_\eps}(X)+\mathsf e_k)$; the constant $c$ is common to all $\eps\le1$, because in the proof of that proposition it comes from the part of $\mu_\Phi$ on an interval $[v_0,\infty)$ with $v_0\ge1$. So $C_{\Phi_\delta}(X)\le C_{\Phi_\eps}(X)\big(1+C\int_{[\delta,\eps)}v^{-1}\dd\mu_\Phi\big)+\mathsf e_k$, and $k\to\infty$ proves the claim.
\end{proof}
\begin{lemma}[Continuity, uniformly in the cutoff \stR, given \textup{(GM)}]\label{lem:p2-cutcont}
There are $0<c\le C$ such that for all $0<\delta\le\eps_0$ the function $G=G_{\Phi_\delta}$, and $G=G_\Phi$ if $p>3$, has the properties of \cref{prop:p2-G} with this constant $C$, and $c\,\omega_2(\dG(A,B))\le G(A,B,\nu)\le C\,\omega_2(\dG(A,B))$.
\end{lemma}
\begin{proof}
For $\Phi_{\eps_0}$ this is contained in \cref{prop:p2-G,prop:p2-lowerlaw,prop:p2-upperlaw}. By \eqref{eq:p2-twocut} $G_{\Phi_{\eps_0}}\le G\le C\,G_{\Phi_{\eps_0}}$, which gives the two-sided bound and the vanishing for $A=B$. The symmetries follow from the definition as before. For the modulus of continuity let $X^+$ be the competitor for two lattices of misorientation $\theta$ which is constructed in the proof of \cref{prop:p2-upperlaw}; it does not depend on the profile. Its cost for $\Phi_{\eps_0}$ is at most $C\omega_2(\theta)+o(1)$ as $W\to\infty$ and $W/L\to0$. By the preceding proof, for this single competitor, its cost for $\Phi_\delta$, respectively for $\Phi$, is at most $(1+C\int_{(0,\eps_0)}v^{-1}\dd\mu_\Phi)$ times this number, up to $o(1)$. Now the stacking argument in the proof of \cref{prop:p2-upperlaw} applies: a near-optimal competitor $X$ for $(A,B)$ and two such joins at the heights $\pm2W$ form a competitor for $(\tilde A,\tilde B)$, and by \cref{lem:p2-cut}(b) the rows of the assembled set differ from those of the pieces by at most $CW^{2-p'}$, where $p'>3$ is an exponent for the profile; so the interaction of the pieces costs at most $CW^{3-p'}\to0$ per unit length.
\end{proof}

\subsection{The tail on the surface}\label{sec:p2-tail}
\begin{lemma}[Low frequencies on the surface \stR]\label{lem:p2-lowfreq}
Let $\varrho\in\mathfrak R$, let $X\subset M$ be a set of at most $C\mathsf H^2$ points with the measure $\nu$ and the strain $S$ as in \eqref{eq:p2-nu}, and let $r$ be the intrinsic distance $\ell$ or the scaled chord distance of the metric $g$. For $\mathsf H^{-2}\le v\le1$ and $K=K^{\rm lo}_v$
\[
 \Big|\int K(r(x,y))\,\dd A_{\mathsf H}(y)-\frac\pi v\Big|\le\frac C{\mathsf H^2v^2},\qquad\Big|\iint K(r(x,y))\,\dd\nu(x)\,\dd\nu(y)\Big|\le C\Big(\frac{S+1}v+\frac1{v^2}\Big).
\]
\end{lemma}
\begin{proof}
For $\mathsf H^2v$ bounded by a constant both assertions are trivial, since $K$ is bounded and the masses of $\dd A_{\mathsf H}$ and $|\nu|$ are at most $C\mathsf H^2$. So let $\mathsf H^2v$ be large; we use $(\mathsf H^2v)^me^{-c\mathsf H^2v}\le C_m$. Let $c_1$ be a small constant.

\emph{The integral over $M$.} In normal coordinates $Y$ of $M_{\mathsf H}$ at $x$, for $|Y|\le c_1\mathsf H$, the area density is $1+O(|Y|^2\mathsf H^{-2})$ and $r=|Y|(1+O(|Y|^2\mathsf H^{-2}))$. As $\int_{\R^2}K=\pi/v$, \cref{lem:p2-loHi}(c) bounds the difference by
\[
 C\mathsf H^{-2}\int\big(|Y|^2|K|+|Y|^3|\nabla K|\big)^*\dd Y+C\mathsf H^2\big(e^{-cv\mathsf H^2}+\mathsf H^{-12}\big)\le\frac C{\mathsf H^2v^2},
\]
where the star indicates the bounds of that lemma, taken with half the exponent.

\emph{The quadratic form.} Let
\[
 \mathcal K(x,y)=\iint\varkappa_M(x,x')\,e^{-vr(x',y')^2}\,\varkappa_M(y',y)\,\dd A_{\mathsf H}(x')\,\dd A_{\mathsf H}(y').
\]
By the symmetry of $\varkappa_M$ and Schur's test, since $\int e^{-vr(x,y)^2}\dd A_{\mathsf H}(y)\le C/v$, and by \cref{lem:p2-lowpass}(b),
\[
 \Big|\iint\mathcal K\,\dd\nu\,\dd\nu\Big|=\Big|\iint\nu_\varkappa(x')\,e^{-vr(x',y')^2}\,\nu_\varkappa(y')\,\dd A_{\mathsf H}\,\dd A_{\mathsf H}\Big|\le\frac Cv\int|\nu_\varkappa|^2\,\dd A_{\mathsf H}\le\frac Cv(S+1).
\]
We claim that with $d=\ell(x,y)$
\begin{equation}\label{eq:p2-kernelcomp}
 |\mathcal K(x,y)-K(r(x,y))|\le\begin{cases}C\mathsf H^{-2}\big[(1+d)^2e^{-cvd^2}+(1+d)^{-4}\big]&d\le c_1\mathsf H,\\C\big(e^{-cv\mathsf H^2}+\mathsf H^{-8}\big)&d>c_1\mathsf H.\end{cases}
\end{equation}
A disc of radius $R\ge1$ has $|\nu|$-measure at most $CR^2$, and $|\nu|(M)\le C\mathsf H^2$. So the claim gives
\[
 \iint|\mathcal K-K(r)|\,\dd|\nu|\,\dd|\nu|\le C\mathsf H^2\cdot\mathsf H^{-2}\Big(\frac1{v^2}+1\Big)+C\mathsf H^4\big(e^{-cv\mathsf H^2}+\mathsf H^{-8}\big)\le\frac C{v^2},
\]
and the second assertion follows.

\emph{Proof of \eqref{eq:p2-kernelcomp}.} Let $d>c_1\mathsf H$. Chords and arcs are comparable, so $|K(r(x,y))|\le C(e^{-cv\mathsf H^2}+\mathsf H^{-12})$. In the integral defining $\mathcal K$, either $\ell(x,x')$ and $\ell(y,y')$ are at most $d/4$, and then $r(x',y')\ge cd$ and the Gaussian is at most $e^{-cv\mathsf H^2}$; or one of the factors $\varkappa_M$ is at most $C\mathsf H^{-12}$. Let $d\le c_1\mathsf H$. Use normal coordinates of $M_{\mathsf H}$ at $x$, let $Y$ be the position of $y$, $|Y|=d$, and let $u$ and $Y+u'$ be the positions of $x'$ and $y'$. The parts with $|u|>c_1\mathsf H$ or $|u'|>c_1\mathsf H$, here and in the planar integral
\[
 K(Y)=\iint\varkappa(u)\,g_v(Y+u'-u)\,\varkappa(u')\,\dd u\,\dd u',
\]
are at most $C\mathsf H^{-10}$. On the rest let $s=1+|Y|+|u|+|u'|$. The area densities are $1+O(s^2\mathsf H^{-2})$, $\ell(x,x')=|u|$, $\ell(y,y')=|u'|(1+O(s^2\mathsf H^{-2}))$ and $r(x',y')=|Y+u'-u|(1+O(s^2\mathsf H^{-2}))$. As $|z|^2v\,e^{-cv|z|^2}\le Ce^{-c'v|z|^2}$ and $\varkappa$ and $\nabla\varkappa$ decay rapidly, the two integrands differ by at most
\[
 Cs^2\mathsf H^{-2}(1+|u|)^{-20}(1+|u'|)^{-20}e^{-cv|Y+u'-u|^2}.
\]
Integrate over $u$ and $u'$: where $|u|+|u'|\le\frac12|Y|$ the Gaussian is at most $e^{-cvd^2/4}$, and this part gives at most $C\mathsf H^{-2}(1+d)^2e^{-c'vd^2}$; the rest gives at most $C\mathsf H^{-2}(1+d)^{-4}$. So $\mathcal K(x,y)-K(d)$ satisfies the bound. Finally $|K(r(x,y))-K(d)|\le Cd^3\mathsf H^{-2}\sup|\nabla K|$ near distances comparable to $d$, which has the same bound by \cref{lem:p2-loHi}(c).
\end{proof}
\begin{lemma}[One slow Gaussian \stR]\label{lem:p2-gausstail}
Let $X\subset M$ be a set of exactly $N$ points with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, and $\mathsf D_v=\sum_{i,j}e^{-vr_{ij}^2}-N\Theta(v)$ for the intrinsic or for the chord distance. Then
\[
 |\mathsf D_v|\le C\Big(\frac{S+1}v+\frac1{v^2}\Big)\quad(\mathsf H^{-2}\le v\le1),\qquad|\mathsf D_v|\le C\Big(\mathsf H^4+\frac{\mathsf H^2}v\Big)\quad(0<v\le\mathsf H^{-2}).
\]
\end{lemma}
\begin{proof}
The second bound is trivial. Let $v\ge\mathsf H^{-2}$. Without the diagonal, $\mathsf D_v=\sum_{i\ne j}g_v(r_{ij})-NZ_{g_v}$. By \cref{lem:p2-signed}(a) and \cref{lem:p2-loHi}(a) the part of $K^{\rm hi}_v$ is at most $Ce^{-c/v}(S+1)$. Let $K=K^{\rm lo}_v$, $\nu=\sum_i\delta_{x_i}-b_\triangle^{-1}\dd A_{\mathsf H}$ and $\mathsf I(x)=\int K(r(x,y))\,\dd A_{\mathsf H}(y)$. Since $\nu(M)=0$, $M_{\mathsf H}$ has the area $b_\triangle N$ and $NZ_K=N\pi/(b_\triangle v)-NK(0)$,
\begin{equation}\label{eq:p2-expandK}
 \sum_{i\ne j}K(r_{ij})-NZ_K=\iint K(r)\,\dd\nu\,\dd\nu+\frac2{b_\triangle}\int\Big(\mathsf I-\frac\pi v\Big)\dd\nu+\frac1{b_\triangle^2}\int\Big(\mathsf I-\frac\pi v\Big)\dd A_{\mathsf H}.
\end{equation}
By \cref{lem:p2-lowfreq} with $\varrho=1$ the three terms are at most $C(v^{-1}(S+1)+v^{-2})$ and $C\mathsf H^2\cdot(\mathsf H^2v^2)^{-1}=Cv^{-2}$.
\end{proof}
\begin{proof}[Proof of \cref{thm:p2-cutoff}]
(1) is \cref{lem:p2-cutclass}, (2) is \cref{lem:p2-twocut} for $\delta=0$ with \eqref{eq:p2-moments}, and (4), (5) are \cref{lem:p2-cutcont}. (3) By linearity $E_N^{\Psi_\eps}(X)-NZ_{\Psi_\eps}=\int_{(0,\eps)}\mathsf D_v\,\dd\mu_\Phi(v)$. By \cref{lem:p2-gausstail} and \eqref{eq:p2-moments} the part with $v\ge\mathsf H^{-2}$ is at most $C\eps^\alpha(S+1)+C\mathsf r_p(\mathsf H)$. The other part is at most $C\mathsf H^4\mu_\Phi((0,\mathsf H^{-2}))+C\mathsf H^2\int_{(0,\mathsf H^{-2})}v^{-1}\dd\mu_\Phi\le C\mathsf H^{4-p}+C\mathsf H^{2-2\alpha}\le C\mathsf r_p(\mathsf H)$.
\end{proof}

\subsection{The main theorem for every \texorpdfstring{$p>3$}{p>3}}\label{sec:p2-allp}
\begin{proof}[Proof of \cref{thm:p2-main,thm:p2-RS}]
Let $p>3$. For $p>4$ the first theorem was proved in \cref{sec:p2-mainproof}; the following argument covers all $p>3$. Let $\eps_0,q_*,Q_*$ be as in \cref{thm:p2-cutoff}, let $0<\eps\le\eps_0$, and for $U\in\mathcal U$ let
\[
 I_\eps(U)=\int_{J_U}G_{\Phi_\eps}(U^-,U^+,\nu)\,\dd\HH^1,\qquad I(U)=\int_{J_U}G_\Phi(U^-,U^+,\nu)\,\dd\HH^1 .
\]
By \cref{thm:p2-cutoff}(2),(5), $I_\eps(U)\le I(U)\le(1+C\eps^\alpha)I_\eps(U)<\infty$.

\emph{Coercivity.} For sets of exactly $N$ points with fixed spacing bounds, \cref{prop:p2-strain} gives
\begin{equation}\label{eq:p2-coercive}
 E_N^{\Phi_\eps}-NZ_{\Phi_\eps}\ge c\,S-C_\eps\mathsf H^{2/3},\qquad E_N^\Phi-NZ_\Phi\ge c\,S-o(\mathsf H),
\end{equation}
with $c>0$ independent of $\eps$: in the proof of \cref{thm:p2-L3} the constant comes from the part of $\mu_\Phi$ on a compact interval $I\subset[v_0,\infty)$ with $v_0\ge1$, which all cutoffs contain.

\emph{Upper bound.} Let $U\in\mathcal U$, and let $X_N$ be the sets of \cref{thm:p2-recovery} for the profile $\Phi_\eps$ and the field $U$. They have exactly $N$ points, their spacing bounds depend only on $M$, $q_*$ and $Q_*$, hence not on $\eps$, and $E^{\Phi_\eps}_N(X_N)-NZ_{\Phi_\eps}\le\mathsf H(I_\eps(U)+o(1))$. By \eqref{eq:p2-coercive}, $c\,S\le\mathsf H(I_\eps(U)+o(1))$. By \cref{thm:p2-cutoff}(3)
\[
 E_{\min}(N)-NZ_\Phi\le E_N^\Phi(X_N)-NZ_\Phi\le\mathsf H\,(1+C\eps^\alpha)\,I_\eps(U)+o(\mathsf H).
\]
So $\limsup_N(E_{\min}(N)-NZ_\Phi)/\mathsf H\le(1+C\eps^\alpha)I(U)$ for every $\eps$, and therefore at most $I(U)$, and at most $\mathfrak c_M(\Phi)$.

\emph{Lower bound.} Let $X_N$ be minimisers of $E^\Phi_N$. They have fixed spacing bounds (\cref{lem:p2-spacing}), and by the upper bound and \eqref{eq:p2-coercive} $S\le C_0\mathsf H$. Pass to a subsequence that realises the lower limit of $(E_{\min}(N)-NZ_\Phi)/\mathsf H$ and along which the microscopic orientations converge to a field $U\in\mathcal U$ (\cref{thm:p2-orientation}). Fix $\eps\le\eps_0$. By \cref{thm:p2-cutoff}(3), $E_N^{\Phi_\eps}(X_N)-NZ_{\Phi_\eps}\le C\mathsf H$. So along a further subsequence the energy measures of $X_N$ for the profile $\Phi_\eps$ converge by \cref{cor:p2-energymeasure}, and \cref{thm:p2-lower}, which does not assume minimality, gives $\liminf_N(E_N^{\Phi_\eps}(X_N)-NZ_{\Phi_\eps})/\mathsf H\ge I_\eps(U)$. With \cref{thm:p2-cutoff}(3) once more,
\[
 \lim_{N\to\infty}\frac{E_{\min}(N)-NZ_\Phi}{\mathsf H}\ \ge\ I_\eps(U)-CC_0\,\eps^\alpha\ \ge\ \frac{I(U)}{1+C\eps^\alpha}-CC_0\,\eps^\alpha .
\]
Let $\eps\to0$: the lower limit is at least $I(U)\ge\mathfrak c_M(\Phi)$. Together with the upper bound this proves \eqref{eq:p2-main} and shows that $U$ attains the infimum. The argument applies to every convergent subsequence of the orientations of minimisers and to both distances. \Cref{thm:p2-RS} is \cref{thm:p2-cutoff}(5).
\end{proof}
\noindent With \cref{thm:p2-main} for all $p>3$, the proofs of \cref{thm:p2-curv}(1) and of \cref{cor:p2-defects} given above apply for all $p>3$, and \cref{prop:p2-P2} gives the input \textup{(P2)} for every $s>3$, given \textup{(GM)}. In the argument the particle limit and the limit of long strips are taken for a fixed cutoff, and the cutoff is removed last. The condition $p>3$ is used where the lateral layers of a strip must interact through a convergent sum $\sum_t(1+t)^{2-p}$ and where the interaction of the parts of the crystal at macroscopic distance, of order $\mathsf H^{4-p}$, must be $o(\mathsf H)$. At $p=3$ both fail.
\checked{The scheme is that of \cite[App.~B]{OKP}. The estimate for kernels without a sign (\cref{lem:p2-signed}) is proved here by the count of paths of \cref{prop:p2-L14} instead of the redistribution of the energy on faces; the comparison on the surface is made directly for both distances, without an embedding for the intrinsic one. The identity in \cref{lem:p2-tailperiodic} was recomputed: the terms that are affine in $m$ and $A_0$ cancel at every density.}

\subsection{The inverse cube}\label{sec:p2-cube}
For $\Phi(t)=t^{-s}$ with $2<s\le3$ the local energies \eqref{eq:p2-w} still converge, but the strip problem of \cref{def:p2-G} loses its meaning.
\begin{proposition}[The strip problem without a cutoff \stR]\label{prop:p2-unscreened}
Let $\Phi(t)=t^{-s}$ with $2<s\le3$, and let $A$ be an orientation. Then $G_{q,Q}(A,A)=-\infty$ for all $q\le1$ and $Q\ge2/\sqrt3$.
\end{proposition}
\begin{proof}
Let $\Lambda'=A\Lambda$, and for $L\ge W\ge32$ let $X$ consist of the points $(x,y)$ of $\Lambda'$ with $0\le x<L$ or $|y|\ge\frac W2$ and of the points of $2\Lambda'$ with $x\notin[0,L)$ and $|y|<\frac W2$. As $2\Lambda'\subset X\subset\Lambda'$, its separation is at least one and its covering radius at most $2/\sqrt3$; so $X$ is a competitor for $(A,A;L,W)$. Its sites in the window $[0,L)\times[-W,W)$ are the points of $\Lambda'$ there. The cell of such a site is bounded, and it is equal to its cell in $\Lambda'$ unless one of the six points of $\Lambda'$ next to it is missing in $X$; this happens for at most $CW$ sites. Hence
\[
 L\,C(X;L,W)\ \le\ CW-\sum_x\ \sum_{z\in\Lambda'\setminus X}|x-z|^{-s},
\]
the first sum over the points $x\in\Lambda'$ in the window. Let $2\le t\le\frac W{16}$. There are at least $ctW$ points $x=(x_1,x_2)\in\Lambda'$ with $t\le x_1<2t$ and $|x_2|\le\frac W4$, and for each of them there are at least $ct^2$ points $z=(z_1,z_2)\in\Lambda'\setminus2\Lambda'$ with $-4t\le z_1<0$ and $|z_2-x_2|\le2t$. These are missing in $X$, because $|z_2|\le\frac W4+\frac W8<\frac W2$, and $|x-z|\le7t$. Adding the contributions of the numbers $t=2^j$, we see that the double sum is at least $cW\sum_tt\cdot t^{2-s}$, that is, for large $W$, at least $cW\log W$ if $s=3$ and at least $cW^{4-s}$ if $s<3$. So
\[
 C(X;L,W)\le\frac WL\,(C-c\log W)\quad(s=3),\qquad C(X;L,W)\le\frac WL\,(C-c\,W^{3-s})\quad(2<s<3).
\]
Let $L\to\infty$ with $W=L/\sqrt{\log L}$ in the first case and with $W=L^\beta$, $\frac1{4-s}<\beta<1$, in the second one. Then $W/L\to0$, and the right-hand sides tend to $-\infty$.
\end{proof}
\noindent The points that are missing beside the window lower the energies of the rows in the window, and the price for the sparse regions is paid outside the window. For a cutoff of the profile the effect is at most of the order $C_\eps W/L$ and disappears in the limit of long strips. So the cutoff must be removed after this limit.

\paragraph{The screened interface energy} Let $\mu_\Phi$ satisfy \eqref{eq:p2-profile} and $\int_{(0,1]}v^{-1}\dd\mu_\Phi<\infty$, as in \cref{sec:p2-cutstrips}. By \eqref{eq:p2-twocut} the interface energies of the cutoffs increase as $\eps$ decreases, the limit
\begin{equation}\label{eq:p2-Gscr}
 G_{{\rm scr},\Phi}(A,B,\nu)=\lim_{\eps\to0}G_{\Phi_\eps}(A,B,\nu)
\end{equation}
exists, and with $\kappa_\eps=\int_{(0,\eps)}v^{-1}\dd\mu_\Phi$, which tends to zero with $\eps$,
\begin{equation}\label{eq:p2-scrcomp}
 G_{\Phi_\eps}\le G_{{\rm scr},\Phi}\le(1+C\kappa_\eps)\,G_{\Phi_\eps}\qquad(0<\eps\le\eps_0).
\end{equation}
By \cref{lem:p2-cutcont}, whose constants do not depend on the cutoff, $G_{{\rm scr},\Phi}$ has all the properties stated in \cref{prop:p2-G}, where the last sentence is to be read with the limits of the numbers $G_{q,Q}$ of the cutoffs (\cref{lem:p2-cutclass}), and it lies between two positive multiples of $\omega_2(\dG(A,B))$. If \eqref{eq:p2-p} holds with $p>3$, then $G_{{\rm scr},\Phi}=G_\Phi$ by \cref{thm:p2-cutoff}(2). For $\Phi(t)=t^{-s}$ we write $G_{{\rm scr},s}$, and $G_{\rm scr}=G_{{\rm scr},3}$. For $U\in\mathcal U$ let
\[
 I_\eps(U)=\int_{J_U}G_{\Phi_\eps}(U^-,U^+,\nu)\,\dd\HH^1,\qquad I_{\rm scr}(U)=\int_{J_U}G_{{\rm scr},\Phi}(U^-,U^+,\nu)\,\dd\HH^1 ;
\]
both numbers are finite, and $I_\eps(U)\le I_{\rm scr}(U)\le(1+C\kappa_\eps)I_\eps(U)$.
\begin{lemma}[The centred tail \stR]\label{lem:p2-centred}
Let $\Phi$ satisfy \eqref{eq:p2-L1}, let $0<\eps\le1$, and let $X_N\subset M$ be sets of exactly $N$ points with separation at least $q\mathsf a$, covering radius at most $Q\mathsf a$ and strain $S(X_N)\le C_0\mathsf H$. For the intrinsic or the chord distance, and with the number $R_{\mathsf H}$ of \eqref{eq:p2-L2} for the same distance,
\[
 \limsup_{N\to\infty}\frac1{\mathsf H}\Big|E_N^{\Psi_\eps}(X_N)-NZ_{\Psi_\eps}-R_{\mathsf H}\Big|\ \le\ C\sqrt\eps\ \limsup_{N\to\infty}\frac{S(X_N)}{\mathsf H},
\]
where $C$ depends on $\Phi$, $M$, $q$ and $Q$ only.
\end{lemma}
\begin{proof}
By \eqref{eq:p2-L1}, summing over dyadic intervals, $\int_{(0,w)}v^{-1}\dd\mu_\Phi\le C\sqrt w$ and $\int_{[w,1]}v^{-2}\dd\mu_\Phi\le Cw^{-1/2}$ for $0<w\le1$. With $\mathsf D_v$ and $\mathsf B_v$ as in \cref{sec:p2-rigidity}
\[
 E_N^{\Psi_\eps}(X_N)-NZ_{\Psi_\eps}-R_{\mathsf H}=\int_{(0,\eps)}(\mathsf D_v-\mathsf B_v)\,\dd\mu_\Phi(v)-\int_{[\eps,1]}\mathsf B_v\,\dd\mu_\Phi(v).
\]
By \eqref{eq:p2-L16} $|\mathsf B_v|\le C\min\{v^{-2},\mathsf H^2v^{-1}\}$; so the last integral is bounded for fixed $\eps$. Let $u\ge1$. By \cref{lem:p2-gausstail} the part of the first integral with $v\ge u\mathsf H^{-2}$ is at most $C\sqrt\eps\,(S+1)+C\mathsf Hu^{-1/2}$, and the part with $v\le u^{-1}\mathsf H^{-2}$ is at most
\[
 C\mathsf H^4(u\mathsf H^2)^{-3/2}+C\mathsf H^2(u\mathsf H^2)^{-1/2}\le C\mathsf Hu^{-1/2}.
\]
By \cref{lem:p2-density} with $\varrho=1$ and $S\le C_0\mathsf H$ the measures $N^{-1}\sum_i\delta_{x_i}$ converge weakly to the normalised area. So, as was shown in Step~2 of the proof of \cref{thm:p2-L3}, $\mathsf D_v-\mathsf B_v=o(\mathsf H^4)$ uniformly for $u^{-1}\le\mathsf H^2v\le u$, for every fixed $u$; the measure of this range is at most $C u^{3/2}\mathsf H^{-3}$, and its contribution is $o(\mathsf H)$. Let $N\to\infty$ and then $u\to\infty$.
\end{proof}
\noindent The inequality \eqref{eq:p2-L16} and the part of Step~2 of the proof of \cref{thm:p2-L3} that was used here do not depend on \textup{(GM)}.
\begin{theorem}[The inverse cube \stR, given \textup{(GM)}]\label{thm:p2-cube}
Assume \textup{(GM)}. Let $\Phi(t)=t^{-3}$ or, more generally, let $\Phi$ satisfy \eqref{eq:p2-profile} and \eqref{eq:p2-L1}. Let $\dist$ be the intrinsic or the chord distance and $R_{\mathsf H}$ the reference term \eqref{eq:p2-L2} for this distance. Then
\[
 \lim_{N\to\infty}\frac{E_{\min}(N)-NZ^\triangle_\Phi-R_{\mathsf H}}{\mathsf H}=\min_{U\in\mathcal U}\int_{J_U}G_{{\rm scr},\Phi}(U^-,U^+,\nu)\,\dd\HH^1 .
\]
The minimum is attained; it is the same for the two distances, zero if $M$ is flat and positive otherwise. Every subsequence of the minimisers has a further one along which the microscopic orientations converge in measure to a field that attains it.
\end{theorem}
\begin{proof}
Under \eqref{eq:p2-L1} $\kappa_\eps\le C\sqrt\eps$. Let $\eps_0$, $q_*$, $Q_*$ be as in \cref{lem:p2-cutclass}, and $0<\eps\le\eps_0$.

\emph{Upper bound.} Let $U\in\mathcal U$, and let $X_N$ be the sets of \cref{thm:p2-recovery} for the profile $\Phi_\eps$ and the field $U$. They have exactly $N$ points, their spacing bounds do not depend on $\eps$, and $E_N^{\Phi_\eps}(X_N)-NZ_{\Phi_\eps}\le\mathsf H(I_\eps(U)+o(1))$. The first inequality of \eqref{eq:p2-coercive} holds here, too, because $\Phi_\eps$ satisfies \eqref{eq:p2-p} with every exponent and $c$ depends only on the part of $\mu_\Phi$ on a compact interval in $[v_0,\infty)$; so $c\,S(X_N)\le\mathsf H(I_\eps(U)+o(1))$ with $c$ independent of $\eps$, and \cref{lem:p2-centred} gives
\begin{align*}
 \limsup_{N\to\infty}\frac{E_{\min}(N)-NZ_\Phi-R_{\mathsf H}}{\mathsf H}&\le\limsup_{N\to\infty}\frac{E_N^\Phi(X_N)-NZ_\Phi-R_{\mathsf H}}{\mathsf H}\\
 &\le(1+C\sqrt\eps)\,I_\eps(U)\le(1+C\sqrt\eps)\,I_{\rm scr}(U).
\end{align*}
Let $\eps\to0$ and take the infimum over $U$.

\emph{Lower bound.} Let $X_N$ be minimisers. They have fixed spacing bounds by \cref{lem:p2-spacing}, and by the upper bound and \eqref{eq:p2-L3} $S(X_N)\le C_0\mathsf H$. Take a subsequence along which the quotient in the theorem converges to its lower limit; by \cref{thm:p2-orientation} along a further one the microscopic orientations converge to a field $U\in\mathcal U$. Fix $\eps\le\eps_0$. As $R_{\mathsf H}=O(\mathsf H)$ (\cref{thm:p2-L3}), \cref{lem:p2-centred} gives $E^{\Phi_\eps}_N(X_N)-NZ_{\Phi_\eps}\le C\mathsf H$. So \cref{cor:p2-energymeasure,thm:p2-lower} apply to these sets and the profile $\Phi_\eps$, and $\liminf_N(E^{\Phi_\eps}_N(X_N)-NZ_{\Phi_\eps})/\mathsf H\ge I_\eps(U)$. With \cref{lem:p2-centred} once more
\[
 \liminf_{N\to\infty}\frac{E_{\min}(N)-NZ_\Phi-R_{\mathsf H}}{\mathsf H}\ \ge\ I_\eps(U)-CC_0\sqrt\eps\ \ge\ \frac{I_{\rm scr}(U)}{1+C\sqrt\eps}-CC_0\sqrt\eps .
\]
Let $\eps\to0$: the lower limit is at least $I_{\rm scr}(U)$. Together with the upper bound this shows that the limit exists, that it is the infimum of $I_{\rm scr}$, and that $U$ attains it. The argument applies along every subsequence and for both distances. If $M$ is flat, a parallel field exists and the minimum is zero; otherwise it is positive, by the lower bound for $G_{{\rm scr},\Phi}$ and \cref{thm:p2-curv}(2), as in the proof of \cref{thm:p2-curv}(1).
\end{proof}
\noindent For $p>3$ this contains \cref{thm:p2-main} again, since then $R_{\mathsf H}=o(\mathsf H)$ and $G_{{\rm scr},\Phi}=G_\Phi$. For $\Phi(t)=t^{-3}$ the reference term is \eqref{eq:p2-L19}; it is at most of the order $\mathsf H$, depends on the distance and may have either sign. The strain bound $S\le C\mathsf H$ holds for the minimisers here, too; so by \cref{prop:p2-bothsigns} the statement of \cref{cor:p2-defects} is true for the inverse cube.

\subsection{Chord distances below the inverse cube}\label{sec:p2-below}
From here on $M$ is embedded in a Euclidean space, $2<s<3$, $\Phi(t)=t^{-s}$, $\dd\mu_\Phi=v^{s/2-1}\dd v/\Gamma(\frac s2)$, and
\[
 r(x,y)=\mathsf H\,|x-y|,\qquad r_{ij}=r(x_i,x_j),\qquad\vartheta=\mathsf H^{2-s}.
\]
The energy of the uniform continuum is now of order $\mathsf H^{4-s}$, larger than that of the interfaces. If the potential of the uniform density is not constant on the surface, the density of a minimiser deviates from it by $O(\vartheta)$. For $s<\frac52$ the energy that is gained in this way is larger than $\mathsf H$, and so is the strain of the minimiser in the metric $g$. We therefore compare with a density $\varrho=1+O(\vartheta)$ and apply the local theory to the metric $\varrho g$, in which this density is uniform.

\paragraph{Finite parts} For a function $\varrho$ on $M$ let $\mathsf I_v[\varrho](x)=\int e^{-vr(x,y)^2}\varrho(y)\,\dd A_{\mathsf H}(y)$.
\begin{lemma}[The potential of a density \stR]\label{lem:p2-finitepart}
Let $2<s<4$ and $\varrho\in C^\infty(M)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The limit
\[
 V_s[\varrho](x)=\lim_{\delta\to0}\Big(\int_{|x-y|>\delta}\frac{\varrho(y)}{|x-y|^s}\,\dd A(y)-\frac{2\pi}{s-2}\,\varrho(x)\,\delta^{2-s}\Big)
\]
exists uniformly in $x$. It is a smooth function of $x$, its norm in $C^k(M)$ is at most $C_k$ times the norm of $\varrho$ in $C^{k+2}(M)$, and $\int\varrho'\,V_s[\varrho]\,\dd A=\int\varrho\,V_s[\varrho']\,\dd A$.
\item For all $v>0$ and $x\in M$, with $C$ depending on $M$ and the norm of $\varrho$ in $C^2(M)$,
\[
 \Big|\mathsf I_v[\varrho](x)-\frac{\pi\varrho(x)}v\Big|\le C\min\Big\{\frac1{\mathsf H^2v^2},\frac1v\Big\},\qquad\int_0^\infty\Big(\mathsf I_v[\varrho](x)-\frac{\pi\varrho(x)}v\Big)\dd\mu_\Phi(v)=\mathsf H^{2-s}\,V_s[\varrho](x).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\varphi$ be a unit tangent vector at $x$. The function $\tau\mapsto|x-\exp_x(\tau\varphi)|^2$ is smooth in $(x,\varphi,\tau)$, invariant under $(\varphi,\tau)\mapsto(-\varphi,-\tau)$, and equal to $\tau^2+O(\tau^4)$. So for small $|\tau|$ its square root with the sign of $\tau$ is a smooth function $t(x,\varphi,\tau)$, odd under this reflection, with $\partial_\tau t=1$ at $\tau=0$. Hence there is $t_0>0$ such that the points $y$ with $0<|x-y|<t_0$ are described by $t=|x-y|$ and $\varphi$, and $\dd A(y)=t\,\mathsf J(x,\varphi,t)\,\dd t\,\dd\varphi$, with a function $\mathsf J$ that is smooth for $|t|<t_0$, $\mathsf J(x,\varphi,0)=1$ and $\mathsf J(x,-\varphi,-t)=\mathsf J(x,\varphi,t)$. The function
\[
 \mathsf m(x,t)=\int\varrho\big(y(x,\varphi,t)\big)\,\mathsf J(x,\varphi,t)\,\dd\varphi,
\]
the integral over the unit circle of $T_xM$, is smooth in $(x,t)$ and even in $t$, and $\mathsf m(x,0)=2\pi\varrho(x)$; so $\mathsf m(x,t)=2\pi\varrho(x)+t^2\mathsf n(x,t)$ with a smooth function $\mathsf n$ whose norm in $C^k$ is bounded by that of $\varrho$ in $C^{k+2}$.

(a) Let $\chi_1$ be a smooth function on $[0,\infty)$ which is equal to one near zero and vanishes on $[\frac12t_0,\infty)$. For small $\delta$
\begin{multline*}
 \int_{|x-y|>\delta}\frac{\varrho(y)}{|x-y|^s}\,\dd A(y)=\int\frac{1-\chi_1(|x-y|)}{|x-y|^s}\,\varrho(y)\,\dd A(y)\\
 +2\pi\varrho(x)\int_\delta^{t_0}\chi_1(t)\,t^{1-s}\,\dd t+\int_\delta^{t_0}\chi_1(t)\,t^{3-s}\,\mathsf n(x,t)\,\dd t .
\end{multline*}
The first term is a smooth function of $x$; the integral in the second one is $\delta^{2-s}/(s-2)$ plus a constant; and the last integral converges as $\delta\to0$, because $s<4$, together with all its derivatives in $x$. This proves the first two assertions. The double integral over $\{|x-y|>\delta\}$ and the subtracted term are symmetric in $\varrho$ and $\varrho'$, and so is the limit.

(b) Let $\varsigma_x$ be the image of the measure $\varrho\,\dd A$ under $y\mapsto|x-y|$ minus the measure $2\pi\varrho(x)\,t\,\dd t$ on $(0,\infty)$. On $(0,t_0)$ it has the density $t^3\mathsf n(x,t)$. Since $\int_0^\infty2\pi te^{-ut^2}\dd t=\pi/u$, with $u=\mathsf H^2v$
\[
 \mathsf I_v[\varrho](x)-\frac{\pi\varrho(x)}v=\mathsf H^2\int e^{-ut^2}\,\dd\varsigma_x(t),
\]
whose absolute value is at most $C\mathsf H^2\big(\int_0^{t_0}t^3e^{-ut^2}\dd t+(1+u^{-1})e^{-ut_0^2}\big)\le C\mathsf H^2\min\{u^{-2},u^{-1}\}$. This is the first assertion. As $\int t^{-s}\,\dd|\varsigma_x|(t)<\infty$ for $2<s<4$ and $\int_0^\infty e^{-v\mathsf H^2t^2}\dd\mu_\Phi(v)=(\mathsf Ht)^{-s}$, Fubini's theorem gives $\mathsf H^{2-s}\int t^{-s}\,\dd\varsigma_x(t)$ for the integral in the second assertion; and this is $\mathsf H^{2-s}V_s[\varrho](x)$, because $\int_\delta^\infty2\pi t^{1-s}\dd t=\frac{2\pi}{s-2}\delta^{2-s}$.
\end{proof}

\paragraph{The bulk energy of a density} For a density $\varrho\in\mathfrak R$ (\cref{sec:p2-kernels}) let
\begin{equation}\label{eq:p2-bulk}
\begin{aligned}
 \mathcal B_{\mathsf H}[\varrho]&=\frac{\mathsf H^2Z^\triangle_s}{b_\triangle}\int_M\varrho^{1+s/2}\,\dd A+\frac{\mathsf H^{4-s}}{b_\triangle^2}\int_M\varrho\,V_s[\varrho]\,\dd A,\\
 \lambda_{\mathsf H}[\varrho]&=\Big(1+\frac s2\Big)Z^\triangle_s\,\varrho^{s/2}+\frac2{b_\triangle}\,\mathsf H^{2-s}\,V_s[\varrho].
\end{aligned}
\end{equation}
The first integral is the lattice energy of particles with the density $\mathsf H^2\varrho/b_\triangle$ per unit area, which are locally arranged in triangular lattices of the spacing $\varrho^{-1/2}$ in contact units; the second is the finite part of the energy of this density. By the symmetry of $V_s$, $\frac{\dd}{\dd t}\mathcal B_{\mathsf H}[\varrho+tf]=\frac{\mathsf H^2}{b_\triangle}\int\lambda_{\mathsf H}[\varrho]f\,\dd A$ at $t=0$. For the uniform density
\[
 \mathcal B_{\mathsf H}[1]=NZ^\triangle_s+\frac{\mathsf H^{4-s}}{b_\triangle^2}\int_MV_s[1]\,\dd A .
\]
\begin{lemma}[The reference density \stR]\label{lem:p2-refdensity}
Let $\mathsf c_s=\frac s2(1+\frac s2)Z^\triangle_s$, $\bar V=\frac1A\int V_s[1]\,\dd A$, and let $m$ be an integer with $(m+1)(s-2)>1$. There are smooth functions $f_1,\dots,f_m$ on $M$ with mean zero, which depend on the embedded surface and on $s$ only, such that for large $\mathsf H$ the density
\[
 \varrho_{\mathsf H}=1+\sum_{j=1}^m\vartheta^jf_j,\qquad\vartheta=\mathsf H^{2-s},\qquad f_1=-\frac2{b_\triangle\mathsf c_s}\,\big(V_s[1]-\bar V\big),
\]
has the property that $\lambda_{\mathsf H}[\varrho_{\mathsf H}]$ differs from a constant by at most $C\vartheta^{m+1}$ on $M$. Moreover
\begin{equation}\label{eq:p2-gain}
 \mathcal B_{\mathsf H}[\varrho_{\mathsf H}]=\mathcal B_{\mathsf H}[1]-\frac{2\,\mathsf H^{6-2s}}{b_\triangle^3\,\mathsf c_s}\int_M\big(V_s[1]-\bar V\big)^2\dd A+O(\mathsf H^{8-3s}).
\end{equation}
If $V_s[1]$ is constant, then $\varrho_{\mathsf H}=1$. The density depends on the choice of $m$, but another admissible choice changes $\mathcal B_{\mathsf H}[\varrho_{\mathsf H}]$ only by $o(1)$.
\end{lemma}
\begin{proof}
Let $f_0=1$ and let $f_1,\dots,f_m$ be smooth. By Taylor's formula and the linearity of $V_s$, $\lambda_{\mathsf H}[\varrho_{\mathsf H}]=\sum_{j=0}^m\vartheta^j\lambda_j+O(\vartheta^{m+1})$, where $\lambda_0$ is constant and
\[
 \lambda_j=\mathsf c_sf_j+\mathsf g_j,\qquad\mathsf g_j=\mathsf p_j(f_1,\dots,f_{j-1})+\frac2{b_\triangle}V_s[f_{j-1}]\qquad(1\le j\le m),
\]
with polynomials $\mathsf p_j$ without constant term, $\mathsf p_1=0$. Define $f_j$ successively as $-\mathsf c_s^{-1}$ times $\mathsf g_j$ minus its mean; by \cref{lem:p2-finitepart}(a) these functions are smooth, and all $\lambda_j$ are constant. If $V_s[1]$ is constant, then $f_1=0$, and by induction all $\mathsf g_j$, $j\ge2$, and all $f_j$ vanish.

Let $f=\varrho_{\mathsf H}-1=\vartheta f_1+O(\vartheta^2)$, a function of mean zero. Expanding to the second order,
\[
 \mathcal B_{\mathsf H}[1+f]=\mathcal B_{\mathsf H}[1]+\frac{\mathsf H^2}{b_\triangle}\Big(\int\lambda_{\mathsf H}[1]\,f\,\dd A+\frac{\mathsf c_s}2\int f^2\,\dd A\Big)+O(\mathsf H^2\vartheta^3),
\]
because the quadratic term of the second part of $\mathcal B_{\mathsf H}$ is $O(\mathsf H^2\vartheta\cdot\vartheta^2)$. As $f$ has mean zero, the first integral is $\frac2{b_\triangle}\vartheta^2\int(V_s[1]-\bar V)f_1+O(\vartheta^3)=-\frac4{b_\triangle^2\mathsf c_s}\vartheta^2\int(V_s[1]-\bar V)^2+O(\vartheta^3)$, and the second term is $\frac2{b_\triangle^2\mathsf c_s}\vartheta^2\int(V_s[1]-\bar V)^2+O(\vartheta^3)$. This gives \eqref{eq:p2-gain}, since $\mathsf H^2\vartheta^2=\mathsf H^{6-2s}$ and $\mathsf H^2\vartheta^3=\mathsf H^{8-3s}$. Finally let $m'>m$ be another choice; as the functions $f_j$ are determined successively, the two densities differ by a function $f'$ of mean zero and of the order $\vartheta^{m+1}$. Since $\lambda_{\mathsf H}[\varrho_{\mathsf H}]$ is constant up to $O(\vartheta^{m+1})$, the numbers $\mathcal B_{\mathsf H}$ differ by at most $C\mathsf H^2\vartheta^{2(m+1)}=C\mathsf H^{2-2(m+1)(s-2)}=o(1)$.
\end{proof}
\noindent For $s=\frac52$ the term with the integral of $(V_s[1]-\bar V)^2$ in \eqref{eq:p2-gain} is of the order $\mathsf H$, exactly that of the interfaces; for smaller $s$ it is larger.

\paragraph{The energy against a density} Let $\varrho\in\mathfrak R$, and let $X\subset M$ be a set of exactly $N$ points whose spacing bounds, cells and strain $S$ are formed in the metric $\mathsf H^2\varrho g$; $\nu=\sum_i\delta_{x_i}-b_\triangle^{-1}\varrho\,\dd A_{\mathsf H}$ is the measure \eqref{eq:p2-nu}, with $\nu(M)=0$.
\begin{lemma}[Flat Gaussians \stR]\label{lem:p2-flatgauss}
For these sets
\[
 \Big|\iint e^{-vr(x,y)^2}\dd\nu(x)\,\dd\nu(y)\Big|\le\begin{cases}C\big(v^{-1}(S+1)+\mathsf H^2\big)&\mathsf H^{-2}\le v\le1,\\C\,\mathsf H^2(S+1)&0<v\le\mathsf H^{-2}.\end{cases}
\]
\end{lemma}
\begin{proof}
Let $V_i$ be the cells and $a_i=\int_{V_i}\varrho\,\dd A_{\mathsf H}$ their areas in the metric $\mathsf H^2\varrho g$. Write $\nu=\nu_1+\nu_2$ with
\[
 \nu_1=\sum_i\Big(1-\frac{a_i}{b_\triangle}\Big)\delta_{x_i},\qquad\nu_2=\sum_i\nu_2^i,\qquad\nu_2^i=\frac{a_i}{b_\triangle}\,\delta_{x_i}-\frac1{b_\triangle}\,\varrho\,\dd A_{\mathsf H}\res V_i .
\]
The Gaussian of the chord distance is a positive semidefinite kernel; so the double integral is nonnegative and at most twice the sum of the double integrals formed with $\nu_1$ and with $\nu_2$. The rows $\sum_je^{-vr_{ij}^2}$ are at most $C/v$ for $\mathsf H^{-2}\le v\le1$ and at most $N$ for all $v$. By Schur's test and \cref{lem:p2-density} the integral for $\nu_1$ is at most the maximum of the rows times $b_\triangle^{-2}\sum_i(a_i-b_\triangle)^2\le C(S+1)$. The measures $\nu_2^i$ have total mass zero and bounded variation, and they are supported in sets of bounded diameter in contact units. In the ambient space the mixed second derivatives of $e^{-v|x-y|^2}$ are at most $Cv\,e^{-v|x-y|^2/2}$; so
\[
 \Big|\iint e^{-vr(x,y)^2}\dd\nu_2^i(x)\,\dd\nu_2^j(y)\Big|\le Cv\,e^{-cvr_{ij}^2}\qquad(v\le1),
\]
and the sum over $j$ is at most $Cv\min\{v^{-1},N\}\le C$. So the integral for $\nu_2$ is at most $CN\le C\mathsf H^2$.
\end{proof}
\begin{proposition}[Energy against a density \stR]\label{prop:p2-identity}
Let $\varrho_N\in\mathfrak R$ with $\|\varrho_N-1\|_{C^2(M)}\le C_1\vartheta$, let $h_N=\varrho_Ng$, let $X$, $S$ and $\nu$ be as above for $\varrho=\varrho_N$, let $0<\eps\le1$, and let
\[
 \mathsf W_\eps(X)=\sum_{i\ne j}\Phi_\eps(\ell_{ij})-NZ_{\Phi_\eps}
\]
with the intrinsic distances $\ell_{ij}$ of the metric $\mathsf H^2h_N$. For $\mathsf H\ge\mathsf H_\eps$
\begin{equation}\label{eq:p2-identity}
\begin{gathered}
 \sum_{i\ne j}r_{ij}^{-s}=\mathcal B_{\mathsf H}[\varrho_N]+\mathsf W_\eps(X)+\int_M\lambda_{\mathsf H}[\varrho_N]\,\dd\nu+\mathsf R,\\
 |\mathsf R|\le\big(C\,\eps^{s/2-1}+C_\eps\,\vartheta\big)(S+1)+C\,\mathsf H^{2-s/2}+C_\eps ,
\end{gathered}
\end{equation}
where $C$ does not depend on $\eps$.
\end{proposition}
\begin{proof}
We write $\varrho=\varrho_N$, $\kappa_i=\varrho(x_i)$ and $\mu=\mu_\Phi$; $a_i$ is the area of the cell of $x_i$ in the metric $\mathsf H^2h_N$, so $\sum_ia_i=b_\triangle N$; and $O_\eps(\cdot)$ marks bounds with constants that may depend on $\eps$. For functions $\mathsf f$ on $M$
\begin{equation}\label{eq:p2-sumnu}
 \sum_i\mathsf f(x_i)=\int\mathsf f\,\dd\nu+\frac1{b_\triangle}\int\mathsf f\varrho\,\dd A_{\mathsf H}.
\end{equation}

\emph{Step 1: splitting.} With the two parts of a Gaussian of \cref{sec:p2-filter}
\[
 t^{-s}=F(t)+\int_{(0,\eps)}K^{\rm lo}_v(t)\,\dd\mu(v),\qquad F=\Phi_\eps+\int_{(0,\eps)}K^{\rm hi}_v\,\dd\mu(v).
\]
As a function of $t^2$, $F$ and its first three derivatives are $O_\eps((1+t^2)^{-12})$ for $t$ bounded below, by \cref{lem:p2-loHi}(a) and because $\Phi_\eps$ decays exponentially in $t^2$. For $\kappa>0$ let $F_\kappa(t)=F(\kappa^{-1/2}t)$.

\emph{Step 2: the local part in the metric $h_N$.} We claim
\begin{equation}\label{eq:p2-id1}
 \sum_{i\ne j}F(r_{ij})=\sum_{i\ne j}F_{\kappa_i}(\ell_{ij})+O_\eps(1).
\end{equation}
Let $x,y\in M$ be near to each other, $m$ the midpoint of the shortest geodesic of $g$ between them, and $x=\exp_m(z/2)$, $y=\exp_m(-z/2)$ with $z\in T_mM$. As functions of $z$, $|x-y|^2$ and $\dist_{h_N}(x,y)^2$ are smooth and even near $z=0$, and their quadratic parts are $|z|^2$ and $\varrho(m)|z|^2$; so they are equal to $|z|^2+O(|z|^4)$ and $\varrho(m)|z|^2+O(|z|^4)$. In the same way $\varrho(m)=\frac12(\varrho(x)+\varrho(y))+O(|z|^2)$. Hence, with $\bar\kappa_{ij}=\frac12(\kappa_i+\kappa_j)$,
\[
 r_{ij}^2=\bar\kappa_{ij}^{-1}\,\ell_{ij}^2\,\big(1+O(\mathsf H^{-2}\ell_{ij}^2)\big),\qquad|\kappa_i-\kappa_j|\le C\mathsf H^{-1}\ell_{ij}
\]
for the pairs at distance at most a small constant in the metric $g$. By Taylor's formula, first in the argument and then in $\kappa$, the difference between $F(r_{ij})$ and $\frac12\big(F_{\kappa_i}(\ell_{ij})+F_{\kappa_j}(\ell_{ij})\big)$ is $O_\eps(\mathsf H^{-2}(1+\ell_{ij})^{-10})$ for these pairs, and for the others both terms are $O_\eps(\mathsf H^{-20})$. The sum over all pairs is $O_\eps(1)$, and \eqref{eq:p2-id1} follows by symmetry.

\emph{Step 3: the rows.} Let $K_x=F_{\varrho(x)}-\Phi_\eps=(F_{\varrho(x)}-F)+\int_{(0,\eps)}K^{\rm hi}_v\,\dd\mu$. By Step~1 these kernels satisfy \eqref{eq:p2-kernelbounds} for $y\ge y_0$ with
\[
 \mathsf A\le C\int_{(0,\eps)}e^{-c/v}\dd\mu+C_\eps\vartheta\le C\eps^{s/2-1}+C_\eps\vartheta,\qquad\mathsf A_1\le C_\eps\vartheta ,
\]
by the bound for $\varrho-1$. So \cref{lem:p2-signed}(a) in the metric $\mathsf H^2h_N$, with $\sum_i(a_i-b_\triangle)=0$, gives
\begin{equation}\label{eq:p2-id2}
 \sum_{i\ne j}F_{\kappa_i}(\ell_{ij})=\mathsf W_\eps(X)+\sum_i\big[Z_{F_{\kappa_i}}-P_{F_{\kappa_i}}(a_i-b_\triangle)\big]+O\big((C\eps^{s/2-1}+C_\eps\vartheta)(S+1)\big).
\end{equation}
Let $\zeta(\kappa)=Z_{F_\kappa}$; by \eqref{eq:p2-ZPkappa}, $b_\triangle P_{F_\kappa}=\kappa\zeta'(\kappa)$. In the metric $\mathsf H^2h_N$ the second derivatives of $\varrho\zeta'(\varrho)$ are $O_\eps(\mathsf H^{-2})$ and the first ones $O_\eps(\mathsf H^{-1})$; so by \cref{lem:p2-quad}
\[
 \sum_iP_{F_{\kappa_i}}a_i=\frac1{b_\triangle}\int\varrho\,\zeta'(\varrho)\,\varrho\,\dd A_{\mathsf H}+O_\eps(1).
\]
With \eqref{eq:p2-sumnu} for $\mathsf f=\zeta(\varrho)+\varrho\zeta'(\varrho)$ the sum over $i$ in \eqref{eq:p2-id2} is therefore
\begin{equation}\label{eq:p2-id3}
 \int\big(\zeta(\varrho)+\varrho\,\zeta'(\varrho)\big)\,\dd\nu+\frac1{b_\triangle}\int\zeta(\varrho)\,\varrho\,\dd A_{\mathsf H}+O_\eps(1).
\end{equation}

\emph{Step 4: the lattice constant.} By \cref{lem:p2-loHi}(b), for $\frac12\le\kappa\le2$,
\[
 \zeta(\kappa)=\kappa^{s/2}Z^\triangle_s-\int_{(0,\eps)}\Big(\frac{\pi\kappa}{b_\triangle v}-K^{\rm lo}_v(0)\Big)\dd\mu(v).
\]
Insert this in \eqref{eq:p2-id3}. As $\nu(M)=0$ and $b_\triangle^{-1}\int\varrho\,\dd A_{\mathsf H}=N$, we obtain
\begin{multline*}
 \int\Big[\Big(1+\frac s2\Big)Z^\triangle_s\varrho^{s/2}-\frac2{b_\triangle}\int_{(0,\eps)}\frac{\pi\varrho}v\,\dd\mu\Big]\dd\nu+\frac{\mathsf H^2Z^\triangle_s}{b_\triangle}\int\varrho^{1+s/2}\,\dd A\\
 -\frac1{b_\triangle^2}\int\varrho\int_{(0,\eps)}\frac{\pi\varrho}v\,\dd\mu\,\dd A_{\mathsf H}+N\int_{(0,\eps)}K^{\rm lo}_v(0)\,\dd\mu+O_\eps(1).
\end{multline*}

\emph{Step 5: the low frequencies.} Let $\mathsf J_v(x)=\int K^{\rm lo}_v(r(x,y))\,\varrho(y)\,\dd A_{\mathsf H}(y)$. Since $\sum_i\delta_{x_i}=\nu+b_\triangle^{-1}\varrho\,\dd A_{\mathsf H}$,
\[
 \sum_{i\ne j}K^{\rm lo}_v(r_{ij})=\iint K^{\rm lo}_v(r)\,\dd\nu\,\dd\nu+\frac2{b_\triangle}\int\mathsf J_v\,\dd\nu+\frac1{b_\triangle^2}\int\mathsf J_v\,\varrho\,\dd A_{\mathsf H}-NK^{\rm lo}_v(0).
\]
Integrate over $(0,\eps)$ and add the result of Step~4. The terms with $K^{\rm lo}_v(0)$ cancel, and the function $\int_{(0,\eps)}(\mathsf J_v-\pi\varrho/v)\,\dd\mu$ appears, integrated against $\frac2{b_\triangle}\nu$ and against $b_\triangle^{-2}\varrho\,\dd A_{\mathsf H}$. We claim that uniformly on $M$
\[
 \int_{(0,\eps)}\Big(\mathsf J_v-\frac{\pi\varrho}v\Big)\dd\mu(v)=\mathsf H^{2-s}\,V_s[\varrho]+O_\eps(\mathsf H^{-2}).
\]
By \cref{lem:p2-finitepart}(b) the left-hand side with $\mathsf I_v[\varrho]$ in the place of $\mathsf J_v$ is equal to $\mathsf H^{2-s}V_s[\varrho]$ up to an error of at most $C\mathsf H^{-2}\int_\eps^\infty v^{s/2-3}\dd v$. The difference $\mathsf I_v[\varrho](x)-\mathsf J_v(x)$ is the integral of $K^{\rm hi}_v(r(x,y))\,\varrho(y)$. In normal coordinates $Y$ of $M_{\mathsf H}$ at $x$ the density of the area and the quotient $r/|Y|$ are $1+O(|Y|^2\mathsf H^{-2})$, and $\varrho(y)$ is $\varrho(x)$ plus a linear function of $Y$ plus $O(|Y|^2\mathsf H^{-2})$. As $K^{\rm hi}_v$ is radial with integral zero, \cref{lem:p2-loHi}(a) bounds the integral by $Ce^{-c/v}\mathsf H^{-2}$. This proves the claim. Since the masses of $|\nu|$ and of $\varrho\,\dd A_{\mathsf H}$ are at most $C\mathsf H^2$, the errors contribute $O_\eps(1)$, and by \eqref{eq:p2-bulk} we arrive at \eqref{eq:p2-identity} with
\[
 \mathsf R=\int_{(0,\eps)}\iint K^{\rm lo}_v(r(x,y))\,\dd\nu(x)\,\dd\nu(y)\,\dd\mu(v)+O\big((C\eps^{s/2-1}+C_\eps\vartheta)(S+1)\big)+O_\eps(1).
\]

\emph{Step 6: the quadratic term.} Let $\mathsf H\ge1/\eps$. On $[\mathsf H^{-1},\eps)$ \cref{lem:p2-lowfreq} bounds its contribution by
\[
 C(S+1)\int_{(0,\eps)}v^{-1}\dd\mu+C\int_{[\mathsf H^{-1},\eps)}v^{-2}\dd\mu\le C\eps^{s/2-1}(S+1)+C\mathsf H^{2-s/2}.
\]
On $(0,\mathsf H^{-1})$ replace $K^{\rm lo}_v$ by the Gaussian; since discs of radius $R\ge1$ have $|\nu|$-measure at most $CR^2$, the error is at most $Ce^{-c\mathsf H}\mathsf H^2$. By \cref{lem:p2-flatgauss} the range $[\mathsf H^{-2},\mathsf H^{-1})$ contributes at most $C\mathsf H^{1-s/2}(S+1)+C\mathsf H^2\cdot\mathsf H^{-s/2}$, and the range $(0,\mathsf H^{-2})$ at most $C\mathsf H^2(S+1)\,\mathsf H^{-s}$. As $\mathsf H^{1-s/2}\le\eps^{s/2-1}$ and $\mathsf H^{2-s}\le\mathsf H^{1-s/2}$, this proves the bound for $\mathsf R$.
\end{proof}
\noindent The exponent $2-\frac s2$ is less than one exactly because $s>2$. So for a density for which $\lambda_{\mathsf H}[\varrho_N]$ is nearly constant the energy is the sum of a number that does not depend on the arrangement and of the energy of the cutoff in the metric $h_N$, up to a small multiple of the strain and $o(\mathsf H)$.

\paragraph{Converging metrics} The metrics $\varrho_{\mathsf H}g$ vary with $N$. The results of the preceding sections were stated for a fixed metric; we check that they hold along such a sequence.
\begin{proposition}[Converging metrics \stR, given \textup{(GM)}]\label{prop:p2-metrics}
Assume \textup{(GM)}, and let $\Phi$ satisfy \eqref{eq:p2-profile} and \eqref{eq:p2-p} with $p>4$. Let $\varrho_N\in\mathfrak R$ converge to one in $C^k(M)$ for every $k$, and $h_N=\varrho_Ng$. For sets $X\subset M$ of exactly $N$ points let the spacing bounds, the strain $S$ and
\[
 \mathsf W(X)=\sum_{i\ne j}\Phi(\ell_{ij})-NZ^\triangle_\Phi
\]
be formed with the intrinsic distance of the metric $\mathsf H^2h_N$. For $U\in\mathcal U$ let $I(U)=\int_{J_U}G_\Phi(U^-,U^+,\nu)\,\dd\HH^1$ in the metric $g$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For fixed spacing bounds there are $c>0$ and $C$ with $\mathsf W(X)\ge cS-C\mathsf H^{2/3}$ for all large $N$ and all $X$ with these bounds. The number $c$ depends on $\Phi$ only through the restriction of $\mu_\Phi$ to a compact interval of positive measure in $[v_0,\infty)$; here $v_0\ge1$ depends on the spacing bounds and the geometry.
\item For every $U\in\mathcal U$ and all large $N$ there are sets $X_N$ of exactly $N$ points, with spacing bounds that depend on $\Phi$ only through $q_*$ and $Q_*$, such that $\limsup_N\mathsf H^{-1}\mathsf W(X_N)\le I(U)$.
\item Let $X_N$ be sets of exactly $N$ points with fixed spacing bounds and $\mathsf W(X_N)\le C_0\mathsf H$. Then $S(X_N)\le C\mathsf H$, a subsequence of the microscopic orientations converges in $L^1(M)$ to a field $U\in\mathcal U$, and $\liminf_N\mathsf H^{-1}\mathsf W(X_N)\ge I(U)$ along it.
\end{enumerate}
\end{proposition}
\begin{proof}
The metrics $h_N$ and $g$ have the area $A$, form a compact set in $C^\infty$ and have a common lower bound for the injectivity radius. They are conformal to each other; so angles, unit normals of curves and orientations, which are directions modulo $\frac\pi3$, mean the same for all of them. An orthonormal frame for $h_N$ is $\varrho_N^{-1/2}$ times one for $g$.

\emph{Quantitative statements.} The proofs of \cref{lem:p2-novariation,lem:p2-cut}, of \cref{prop:p2-mesh,lem:p2-regular,lem:p2-develop,lem:p2-charge}, of \cref{prop:p2-L7,prop:p2-L14,lem:p2-L16}, of \cref{prop:p2-measured,prop:p2-rigidity}, of \cref{lem:p2-quad,prop:p2-positivity,prop:p2-flattening} and of \cref{lem:p2-leafmap} use the metric only through the exponential map on balls of a fixed radius, bounds for finitely many derivatives of the metric in normal coordinates, the total area and the lower bound for the injectivity radius. So their constants, and the threshold for $\mathsf H$ beyond which they hold, are common to all $h_N$. (a) follows, because for $p>\frac{10}3$ the bound was obtained in Step~1 of the proof of \cref{thm:p2-L3} from these statements alone, and $c$ came from \eqref{eq:p2-L14} on a compact interval.

\emph{Orientations.} We show that \cref{thm:p2-orientation} holds for the metrics $h_N$, with limits in $\mathcal U$ for the metric $g$. In \cref{thm:p3-coframe} the coframe $E$ may depend on $\eps$: \emph{if $B_\eps=R_\eps E_\eps$ and $E_\eps\to E$ in $C^2$ on compact sets, then \textup{(i)}, \textup{(ii)} and \textup{(iii)} hold with the limit $E$ and its metric.} In the proof of (i), $B_\eps\to B$ and $BE^{-1}$ is a rotation almost everywhere. The affine comparison fields are formed with $E_\eps$ and the Christoffel symbols of $g_\eps=E_\eps^\top E_\eps$; the hypotheses of \cref{prop:p3-localA} hold with uniform constants, and as $\eps\to0$ for a fixed cube the comparison fields converge uniformly to the one formed with $E$; so \eqref{eq:p3-B} holds for the limit field with this comparison field. The proofs of (ii) and (iii) use only \eqref{eq:p3-B} and concern only the limit. Now let $x_0\in M$, and let $u_N$ be normal coordinates of $h_N$ at $x_0$ in orthonormal frames that converge to an orthonormal frame of $g$. They converge, with all derivatives, to normal coordinates $u$ of $g$ on a fixed ball, and the coframes $E_N=h_N^{1/2}$ in these coordinates converge to that of $g$. By \cref{prop:p2-measured} in the coordinates $u_N/r$ and \cref{lem:p2-product} the microscopic orientations define pairs with bounded measures, and the proof of \cref{thm:p2-orientation} applies, with the extended form of \cref{thm:p3-coframe}.

\emph{Proof of} (c). By (a), $S(X_N)\le C\mathsf H$; so the preceding paragraph gives a subsequence whose orientations converge to $U\in\mathcal U$. By \cref{prop:p2-positivity} with common constants \cref{cor:p2-energymeasure} holds: along a further subsequence the measures $\mathsf a\sum_iw_i\delta_{x_i}$, with the local energies for $h_N$, converge on functions of class $C^2$ to a measure $\lambda\ge0$ with $\lambda(M)=\lim_N\mathsf H^{-1}\mathsf W(X_N)$. It remains to show $\lambda\ge G_\Phi(U^-,U^+,\nu)\,\HH^1\res J_U$ by the proof of \cref{thm:p2-lower}. Let $u$ be normal coordinates of $g$ at $x_0$ as there, and use $E_N=h_N^{1/2}$ in these coordinates in the place of $E$, for the matrices $A_{\mathsf c}=E_N(\mathsf c)$ and for the fields $U^u$. The charts $v_{\mathsf c}$ are normal coordinates of $h_N$ at $\mathsf c$, and \eqref{eq:p2-transition} holds with common constants, since $\Psi_{\mathsf c}^{-1}$ depends smoothly on $\mathsf c$ and $v$, uniformly in $N$. \Cref{lem:p2-localfields} is proved by contradiction along a sequence with $\mathsf a_n\to0$, that is, $N_n\to\infty$; its limit objects are planar, and the statements that it uses have common constants. So it holds for all $h_N$ with one number $\mathsf a_2$. In the proof of \cref{thm:p2-lower} the masks and the squares are fixed in the coordinates $u$; the only change is $|A_i-I|\le C(d^2+\mathsf k_N)$ with $\mathsf k_N\to0$, which is at most $2Cd^2$ for fixed $d$ and large $N$. So \eqref{eq:p2-lbdensity} follows, and with it (c).

\emph{Proof of} (b). Let $\mathfrak S$ be a regular coarse structure for the metric $g$, with the classes $\mathsf b_Z$. We repeat the constructions of \cref{sec:p2-leaves,sec:p2-config} with the same regions, coordinates, coarse squares and leaves, but with the metric $h_N$: the tree frames are formed with its parallel transport and start with $h_N$-orthonormal representatives of the classes $\mathsf b_Z$, and the maps $\Psi_{c,\mathsf f}$ are those of $h_N$. For large $N$ the metric lies between $\frac13$ and $3$ times the Euclidean one in all charts, and all constants are common. Let $\mathsf f^j$ and $\mathsf f_N^j$ be the tree frames of generation $j$ for the metrics $g$ and $h_N$. For fixed $j$ they arise from $j+1$ parallel transports along coordinate segments; so $\mathsf f_N^j\to\mathsf f^j$ uniformly as $N\to\infty$. By \eqref{eq:p2-tree} for both metrics
\[
 |\mathsf f^m_N-\mathsf f^\infty|\le|\mathsf f^m_N-\mathsf f_N^j|+|\mathsf f_N^j-\mathsf f^j|+|\mathsf f^j-\mathsf f^\infty|\le CK(r2^{-j})^2+o(1)\qquad(j\le m)
\]
away from the dyadic lines; hence for $m=m(N)\to\infty$ the classes of $\mathsf f_N^m$ converge uniformly to the classes $\mathsf c^\infty_Z$ of the structure for $g$. Lengths and distances for $h_N$ and $g$ differ by factors $1+o(1)$; so the condition \textup{(R2)} for $g$ controls the exceptional set $\mathcal E$ for $h_N$, and $X^{\rm pre}$ is labelled along $\mathcal S$ in the sense of \ref{it:p2-B}, with the classes $\mathsf c^\pm$ of the structure for $g$. All further steps, the boxes, the corrections, the count of the points by the areas of the cells, whose sum is $\mathsf H^2A=b_\triangle N$, and the dilations, are unchanged. We obtain \eqref{eq:p2-recgoal}, with the integral over $\mathcal S$ in the metric $h_N$, which converges to that in the metric $g$. With \cref{lem:p2-gridfield} for the metric $g$ this proves (b). The spacing bounds are $q_\sharp=\frac14q_*$ and $Q_\sharp=4Q+5$ as before.
\end{proof}
\noindent In \cref{prop:p2-metrics} the triangulations and the orientations are formed in the metrics $h_N$. The next lemma compares them with those of the metric $g$.
\begin{lemma}[Two triangulations \stR]\label{lem:p2-twotri}
Let $\varrho_N$ and $h_N$ be as in \cref{prop:p2-metrics}, and let $X_N\subset M$ be sets of exactly $N$ points with fixed spacing bounds. Let $T_N'$ be Delaunay triangulations of $X_N$ in the metric $\mathsf H^2h_N$, $\ell'$ the distance of this metric and $S'$ the strain of $T_N'$, and let $T_N$ be Delaunay triangulations in the metric $\mathsf H^2g$. For large $N$
\[
 \hat S:=\sum_{e\in T_N}(\ell'_e-1)^2\le CS',
\]
and the same holds for the edges of $T_N$ with midpoint in a set $B$ and the strain of $T_N'$ in the neighbourhood of radius $C\mathsf a$ of $B$. The microscopic orientations of $X_N$ that are formed with $T_N$ in the metric $g$ and with $T_N'$ in the metric $h_N$ differ by at most $C\mathsf H^{-1}$ outside a set of area at most $C(\mathsf a^2S'+\mathsf a)$ in $M$.
\end{lemma}
\begin{proof}
Let $\eps_*$ be a small constant, and call a site \emph{fit} if $|\ell'_e-1|\le\eps_*$ for all edges $e$ of $T'_N$ with midpoint within $16Q$ of it. All but $CS'$ sites are fit. As in the proof of \cref{prop:p2-flattening}(b), in normal coordinates of $\mathsf H^2h_N$ at a fit site $x_i$ the sites within $10Q$ are within $C(\eps_*+\mathsf H^{-2})$ of a triangular lattice, and the faces at $x_i$ are given by the six neighbours in cyclic order. On this disc the metric $\mathsf H^2g$ is $\varrho_N(x_i)^{-1}$ times $\mathsf H^2h_N$ up to a relative error of $O(\mathsf H^{-1})$, and a constant factor does not change the Voronoi cells; so for small $\eps_*$ and large $N$ the faces of $T_N$ and of $T_N'$ at $x_i$ have the same vertices. The edges of $T_N$ have bounded lengths, and boundedly many of them end at each site. This gives the bound for $\hat S$ and its local form.

Let $\mathsf T\in T_N$ be a face with fit vertices and $\mathsf T'\in T_N'$ the face with the same vertices. The charts of the two faces that take the vertices to the same points of $\Lambda$ are, in normal coordinates of $\mathsf H^2h_N$ at a vertex, within $C\mathsf H^{-1}$ in $C^1$ of one affine map, by \cref{prop:p2-mesh}(d) for the two metrics; and the metrics are proportional up to a relative error of $O(\mathsf H^{-1})$, so that the rotations in the polar decompositions of the differentials differ by at most $C\mathsf H^{-1}$. The two faces themselves differ by a set that lies within $C\mathsf H^{-1}$ of the boundary of $\mathsf T$ in contact units. These sets have an area of at most $CN\mathsf a^2\mathsf H^{-1}\le C\mathsf a$ in $M$, and the faces with a vertex that is not fit an area of at most $C\mathsf a^2S'$.
\end{proof}

\paragraph{The theorem} Let $\bar V$, $\mathsf c_s$, $f_1$ and $\varrho_{\mathsf H}$ be as in \cref{lem:p2-refdensity}.
\begin{theorem}[Chord distances below the inverse cube \stR, given \textup{(GM)}]\label{thm:p2-below}
Assume \textup{(GM)}. Let $M$ be embedded in a Euclidean space, $2<s<3$, and let $E_N$ be the energy of $\Phi(t)=t^{-s}$ for the chord distance.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item As $N\to\infty$
\[
 \min E_N=\mathcal B_{\mathsf H}[\varrho_{\mathsf H}]+\mathsf H\,\min_{U\in\mathcal U}\int_{J_U}G_{{\rm scr},s}(U^-,U^+,\nu)\,\dd\HH^1+o(\mathsf H).
\]
The minimum on the right is attained; it is zero if $M$ is flat and positive otherwise. Every subsequence of the minimisers has a further one along which the microscopic orientations converge in measure to a field that attains it.
\item If $\frac52<s<3$, or if $V_s[1]$ is constant on $M$, then $\mathcal B_{\mathsf H}[\varrho_{\mathsf H}]$ may be replaced by $\mathcal B_{\mathsf H}[1]$.
\item If $2<s<\frac52$, the empirical measures of minimisers satisfy for every smooth function $f$
\[
 \mathsf H^{s-2}\Big(\frac1N\sum_{i=1}^Nf(x_i)-\frac1A\int_Mf\,\dd A\Big)\ \longrightarrow\ \frac1A\int_Mf\,f_1\,\dd A .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
For large $\mathsf H$, $\varrho_{\mathsf H}$ belongs to a set $\mathfrak R$ as in \cref{sec:p2-kernels}, it converges to one in every $C^k$, and $\|\varrho_{\mathsf H}-1\|_{C^2}\le C\vartheta$. Let $h_N=\varrho_{\mathsf H}g$, and let strain and spacing bounds be formed in the metric $\mathsf H^2h_N$. As $|\nu|(M)\le C\mathsf H^2$ and $\nu(M)=0$, the property of $\lambda_{\mathsf H}[\varrho_{\mathsf H}]$ gives
\[
 \Big|\int\lambda_{\mathsf H}[\varrho_{\mathsf H}]\,\dd\nu\Big|\le C\,\mathsf H^2\,\vartheta^{m+1}=C\,\mathsf H^{2-(m+1)(s-2)}=o(\mathsf H).
\]
So \cref{prop:p2-identity} says for every set $X$ of exactly $N$ points with fixed spacing bounds and every $0<\eps\le1$
\begin{equation}\label{eq:p2-reduced}
 \big|E_N(X)-\mathcal B_{\mathsf H}[\varrho_{\mathsf H}]-\mathsf W_\eps(X)\big|\le\big(C\eps^{s/2-1}+o_\eps(1)\big)(S+1)+o_\eps(\mathsf H),
\end{equation}
with $C$ independent of $\eps$. The profile $\Phi_\eps$ satisfies \eqref{eq:p2-p} with every exponent, so \cref{prop:p2-metrics} applies to it; and for $\eps\le\eps_0$ the number $c$ in part (a) and the spacing bounds in part (b) do not depend on $\eps$. By \eqref{eq:p2-scrcomp}, with $\kappa_\eps\le C\eps^{s/2-1}$, $I_\eps(U)\le I_{\rm scr}(U)\le(1+C\eps^{s/2-1})I_\eps(U)$.

\emph{Upper bound.} Let $U\in\mathcal U$ and $\eps\le\eps_0$, and let $X_N$ be the sets of \cref{prop:p2-metrics}(b) for the profile $\Phi_\eps$. By part (a) $cS(X_N)\le\mathsf H(I_\eps(U)+o(1))$, and \eqref{eq:p2-reduced} gives
\[
 \limsup_{N\to\infty}\frac{\min E_N-\mathcal B_{\mathsf H}[\varrho_{\mathsf H}]}{\mathsf H}\le(1+C\eps^{s/2-1})\,I_\eps(U)\le(1+C\eps^{s/2-1})\,I_{\rm scr}(U).
\]
Let $\eps\to0$.

\emph{Lower bound.} Let $X_N$ be minimisers. By \cref{lem:p2-spacing} they have fixed spacing bounds in the metric $\mathsf H^2g$ and hence in $\mathsf H^2h_N$. Choose $\eps_1\le\eps_0$ such that $C\eps_1^{s/2-1}\le\frac c4$ for the constant $C$ of \eqref{eq:p2-reduced}. By the upper bound, \eqref{eq:p2-reduced} for $\eps_1$ and \cref{prop:p2-metrics}(a)
\[
 c\,S-C\mathsf H^{2/3}\le\mathsf W_{\eps_1}(X_N)\le C\mathsf H+\Big(\frac c4+o(1)\Big)(S+1)+o(\mathsf H),
\]
so $S(X_N)\le C_0\mathsf H$. For every $\eps\le\eps_0$, by \eqref{eq:p2-reduced}, $\mathsf W_\eps(X_N)\le C\mathsf H$. Pass to a subsequence along which $(\min E_N-\mathcal B_{\mathsf H}[\varrho_{\mathsf H}])/\mathsf H$ converges to its lower limit and the orientations, formed in the metrics $h_N$, converge to a field $U\in\mathcal U$. By \cref{lem:p2-twotri} the orientations formed in the metric $g$ converge in measure to the same field. By \cref{prop:p2-metrics}(c) and \eqref{eq:p2-reduced} the lower limit is at least
\[
 I_\eps(U)-CC_0\,\eps^{s/2-1}\ \ge\ \frac{I_{\rm scr}(U)}{1+C\eps^{s/2-1}}-CC_0\,\eps^{s/2-1}
\]
for every $\eps\le\eps_0$, hence at least $I_{\rm scr}(U)$. With the upper bound this proves the expansion and shows that $U$ attains the minimum. The sign of the minimum is found as in the proof of \cref{thm:p2-cube}.

(2) By \eqref{eq:p2-gain} the difference of the two numbers is $O(\mathsf H^{6-2s}+\mathsf H^{8-3s})=o(\mathsf H)$ if $s>\frac52$, and $\varrho_{\mathsf H}=1$ if $V_s[1]$ is constant.

(3) By \cref{lem:p2-density} with $\varrho=\varrho_{\mathsf H}$ and $S\le C_0\mathsf H$, $\big|\sum_if(x_i)-\frac{\mathsf H^2}{b_\triangle}\int f\varrho_{\mathsf H}\,\dd A\big|\le C_f\mathsf H^{3/2}$. Divide by $N=\mathsf H^2A/b_\triangle$ and multiply by $\mathsf H^{s-2}$: the error is at most $C_f\mathsf H^{s-5/2}\to0$, and $\mathsf H^{s-2}\frac1A\int f(\varrho_{\mathsf H}-1)\,\dd A\to\frac1A\int ff_1\,\dd A$.
\end{proof}
\begin{corollary}[Bulk terms, and the sphere \stR, given \textup{(GM)}]\label{cor:p2-bulk}
Let $\cE_s(N)=\min\sum_{i\ne j}|x_i-x_j|^{-s}$, the minimum over $N$ points of the embedded surface.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $2<s<3$
\begin{align*}
 \min E_N&=NZ^\triangle_s+\frac{\mathsf H^{4-s}}{b_\triangle^2}\int V_s[1]\,\dd A-\frac{2\,\mathsf H^{6-2s}}{b_\triangle^3\mathsf c_s}\int\big(V_s[1]-\bar V\big)^2\dd A+O\big(\mathsf H^{8-3s}+\mathsf H\big),\\
 \cE_s(N)&=Z^\triangle_s\Big(\frac{b_\triangle}A\Big)^{s/2}N^{1+s/2}+\frac{N^2}{A^2}\int V_s[1]\,\dd A+O(N^\kappa),
\end{align*}
with $\kappa=\max\{\frac{s+1}2,\,3-\frac s2\}<2$.
\item On the unit sphere in $\R^3$, for $2<s\le3$, with $\mathsf V_s=2^{1-s}/(2-s)$,
\[
 \cE_s(N)=Z^\triangle_s\Big(\frac{b_\triangle}{4\pi}\Big)^{s/2}N^{1+s/2}+\mathsf V_sN^2+\Big(\frac{b_\triangle}{4\pi}\Big)^{(s+1)/2}\mathfrak c_{\rm scr}\,N^{(s+1)/2}+o\big(N^{(s+1)/2}\big),
\]
where $\mathfrak c_{\rm scr}=\min_{U\in\mathcal U}\int_{J_U}G_{{\rm scr},s}\,\dd\HH^1>0$. In particular
\[
 \lim_{N\to\infty}\frac{\cE_3(N)-Z^\triangle_3(b_\triangle/4\pi)^{3/2}N^{5/2}}{N^2}=-\frac14+\Big(\frac{b_\triangle}{4\pi}\Big)^2\mathfrak c_{\rm scr}\ >\ -\frac14 .
\]
\end{enumerate}
\end{corollary}
\begin{proof}
We use $\cE_s(N)=\mathsf H^s\min E_N$ and $\mathsf H^2=b_\triangle N/A$. (a) The first formula is \cref{thm:p2-below}(1) with \eqref{eq:p2-gain}. Multiply by $\mathsf H^s$: the second term becomes $\mathsf H^4b_\triangle^{-2}\int V_s[1]=N^2A^{-2}\int V_s[1]$, and the terms $\mathsf H^{6-s}$, $\mathsf H^{8-2s}$ and $\mathsf H^{s+1}$ are $O(N^{3-s/2}+N^{(s+1)/2})$. (b) On the unit sphere the points at chord distance less than $t\le2$ from a given point form a cap of area $\pi t^2$. So
\[
 V_s[1]=\lim_{\delta\to0}\Big(\int_\delta^22\pi t^{1-s}\,\dd t-\frac{2\pi}{s-2}\,\delta^{2-s}\Big)=-\frac{2\pi}{s-2}\,2^{2-s}
\]
is constant, and $A^{-2}\int V_s[1]\,\dd A=V_s[1]/(4\pi)=\mathsf V_s$. For $s<3$ apply \cref{thm:p2-below}(2). For $s=3$ apply \cref{thm:p2-cube}: by \eqref{eq:p2-L19}, $R_{\mathsf H}=\frac{\mathsf H}{b_\triangle^2}\int V_3[1]\,\dd A+O(1)$, so $\mathsf H^3R_{\mathsf H}=\mathsf V_3N^2+O(N^{3/2})$ with $\mathsf V_3=-\frac14$. In both cases $\mathsf H^{s+1}=(b_\triangle/4\pi)^{(s+1)/2}N^{(s+1)/2}$. The sphere is not flat, so $\mathfrak c_{\rm scr}>0$.
\end{proof}
\noindent The source compares the last formula with a conjecture of Brauchart, Hardin and Saff for the unit sphere, in whose discussion the terms with $N^{1+s/2}$ and $N^2$, the second with the coefficient $\mathsf V_s$, are described as the two leading ones \cite[Sect.~9.4]{OKP}. For $2<s<3$ this agrees with \cref{cor:p2-bulk}. At $s=3$ the interfaces contribute to the same power $N^2$, and the limit of the quotient is strictly larger than $\mathsf V_3$; for $3<s<4$ the term of the interfaces, of order $N^{(s+1)/2}$, is larger than $N^2$. For the intrinsic distance and $s<3$ no expansion is claimed: this distance is not smooth at the cut locus, and the regularity of the corresponding potential, on which the construction of the reference density in \cref{lem:p2-refdensity} rests, has not been examined.
\begin{proof}[Proof of \cref{thm:p2-chord}]
For $s>3$ the statement is \cref{thm:p2-main} for the chord distance and $\Phi(t)=t^{-s}$, with \cref{thm:p2-cutoff}(4),(5) and \cref{thm:p2-curv}(1). For $s=3$ it is \cref{thm:p2-cube}, which covers the intrinsic distance, and for $2<s<3$ it is \cref{thm:p2-below}; the properties of the screened energies were stated after \eqref{eq:p2-scrcomp}.
\end{proof}
\checked{The statements are those of \cite[Prop.~9.3, Thm.~9.5, 9.7, Cor.~9.6, 9.8, Prop.~9.9, Thm.~E.1]{OKP}. The constants of the reference density and of \eqref{eq:p2-gain}, the cancellation of the terms with $K^{\rm lo}_v(0)$ and of the terms $\pi\varrho/v$ in \cref{prop:p2-identity}, and the powers of $N$ in \cref{cor:p2-bulk} were recomputed. For $s\to3$ the identity is consistent with \cref{thm:p2-cube}: $\mathcal B_{\mathsf H}[1]=NZ^\triangle_3+R_{\mathsf H}+O(1)$, and $\int\lambda_{\mathsf H}[1]\,\dd\nu=\frac2{b_\triangle\mathsf H}\int V_3[1]\,\dd\nu=O(\sqrt{S+1})$ by \cref{lem:p2-density}.}

\section{Complements}\label{sec:p2-complements}
This section contains results of the planar paper that its main theorems do not use: the energy of a prescribed orientation, the place where the energy sits, the linear densities of strain and defects along the interfaces, the number of sites that fail a test of local shape, and the defects of arrangements without spacing bounds. They correspond to \cite[Sect.~F.5, G.1, G.7, G.8, M.1, O.1]{OKP}. The existence of minimisers for the model problem, which is \cite[Sect.~O.8]{OKP}, is contained in \cref{prop:existence}. The gauge of that section is $\mathsf j\log(2e/\mathsf j)$ for the jump $\mathsf j=2\sin3\theta$ of the sixth power; as a function of $\theta\in[0,\frac\pi6]$ it is concave and nondecreasing, with infinite slope at zero and the value $2$ at the right end, and it is extended to $[0,\pi]$ by the constant $2$. The gauge $\omega_2$, extended by the constant one to $[1,\pi]$, has the same properties.

\subsection{Prescribed orientations}
In this subsection $\Phi$ satisfies \eqref{eq:p2-profile} and \eqref{eq:p2-p} with $p>3$. Let $I(U)=\int_{J_U}G_\Phi(U^-,U^+,\nu)\,\dd\HH^1$ for $U\in\mathcal U$, and $I(U)=+\infty$ for all other measurable orientation fields on $M$.
\begin{proposition}[The energy of a prescribed orientation \stR, given \textup{(GM)}]\label{prop:p2-gamma}
Assume \textup{(GM)}. There are $0<q_\sharp<Q_\sharp$, depending only on $\Phi$ and $M$, such that the following holds for $q\le q_\sharp$ and $Q\ge Q_\sharp$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $X_N$ be sets of exactly $N$ points with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, for a sequence $N\to\infty$, whose microscopic orientations converge in measure to a field $U$. Then
\[
 \liminf_{N\to\infty}\frac{E_N(X_N)-NZ^\triangle_\Phi}{\mathsf H}\ \ge\ I(U).
\]
\item For every $U\in\mathcal U$ there are such sets, for all large $N$, for which the quotient converges to $I(U)$.
\end{enumerate}
\end{proposition}
\noindent So the functionals on the left $\Gamma$-converge to $I$ with respect to the convergence of the orientations in measure. For example, let $M$ be the flat torus $\R^2/\Z^2$, and let $U$ be equal to $A$ for $0<y<\frac12$ and to $B$ for $\frac12<y<1$. Among the arrangements with these spacing bounds and with this limiting orientation the least energy is $NZ^\triangle_\Phi+2\,\mathsf H\,G_\Phi(A,B,e_2)+o(\mathsf H)$, by the symmetry $G_\Phi(A,B,\nu)=G_\Phi(B,A,\nu)$.
\begin{proof}
(a) Let the lower limit be finite, and pass to a subsequence along which it is the limit. By \cref{prop:p2-strain} $S(X_N)\le C\mathsf H$, and by \cref{thm:p2-orientation} a further subsequence of the orientations converges to a field of the class $\mathcal U$, which is $U$. The paragraph \emph{Lower bound} in \cref{sec:p2-allp} uses only these facts, and it gives the assertion.

(b) \emph{The case $p>4$.} Let $\mathfrak S$ be a regular coarse structure, and let $U_{\mathfrak S}$ be the field that is equal to $\mathsf c^\infty_Z$ on the cell of every coarse square $Z$. Step~7 of the proof of \cref{lem:p3-gridfield} and its conclusion hold in dimension two; so for $O=M$ the structure in \cref{lem:p2-gridfield} can be chosen such that also $\int_M\dG(U_{\mathfrak S},U)\,\dd A\le\epsilon$. We claim that for a fixed structure $\mathfrak S$ and a fixed number $k$ the sets $X_N$ constructed in \cref{sec:p2-config} satisfy
\begin{equation}\label{eq:p2-recfields}
 \int_M\dG(U_{X_N},U_{\mathfrak S})\,\dd A\longrightarrow0\qquad(N\to\infty).
\end{equation}
Then the structures for $\epsilon=1/j$ and a sequence $j=j(N)$ that tends to infinity sufficiently slowly give sets whose orientations converge to $U$ and for which the upper limit of the quotient is at most $I(U)$, as in the proof of \cref{thm:p2-recovery}; by (a) it is the limit.

To prove \eqref{eq:p2-recfields} let $D\ge64Q$ be a large number, and consider the points $y$ of a cell, in the leaf $\lambda$ of its coarse square, for which, in contact units, $\mathsf D_{\rm f}(y)\ge D$, $\mathsf d_{\rm c}(y)\ge D+4C_k$, and $y$ has distance at least $D$ from the squares $\mathsf Q_\lambda$. The other points lie within $CD\mathsf a$ of the cores, of which there are at most $Cr\mathsf H$, within $(D+4C_k)\mathsf a$ of $\mathcal S$, or within $D\mathsf a$ of $\mathsf n_{\rm c}\le\mathsf H^{1/4}$ squares of side at most $\mathsf s$; so they form a set whose area tends to zero. On the disc of radius $\frac D{32}$ about $y$ we have $X_N=X^\sharp=X^{\rm pre}=\{\mathsf G\in\Lambda\}$ with the map $\mathsf G$ of \cref{lem:p2-onemap}, whose differential is within $C(\mathsf s^2+D^{-1})$ of the matrix $(\mathsf f^m_\lambda(y))^{-1}\mathsf e$ on this disc, by \eqref{eq:p2-leafbounds} and the proof of that lemma. So for large $D$ and $N$ the set is near to a triangular lattice there, the faces of its Delaunay triangulation at the sites near $y$ are given by the six neighbours in cyclic order, as in the proof of \cref{prop:p2-flattening}, and the microscopic orientation at $y$ is within $C(\mathsf s^2+D^{-1}+\mathsf H^{-2})$ of the class of the frame $\mathsf f^m_\lambda(y)$. This class is $\mathsf c^m_Z(y)$, which is within $C\mathsf s^2$ of $\mathsf c^\infty_Z(y)$ by \eqref{eq:p2-tree}. Hence the upper limit of the integral in \eqref{eq:p2-recfields} is at most $C/D$, for every large $D$.

\emph{The case $3<p\le4$.} Apply the first case to the cutoffs $\Phi_\eps$. By the paragraph \emph{Upper bound} in \cref{sec:p2-allp} the upper limit of the quotient formed with $\Phi$ is at most $(1+C\eps^\alpha)I_\eps(U)\le(1+C\eps^\alpha)I(U)$ for the sets obtained in this way, and their spacing bounds do not depend on $\eps$. Let $\eps\to0$ slowly.
\end{proof}
\begin{corollary}[Lower semicontinuity \stR, given \textup{(GM)}]\label{cor:p2-lsc}
Assume \textup{(GM)}. The functional $I$ is lower semicontinuous with respect to convergence in measure, and its sublevel sets are compact. The same holds for the functionals $\int_{J_U}G_{{\rm scr},\Phi}(U^-,U^+,\nu)\,\dd\HH^1$ of \cref{thm:p2-cube,thm:p2-below}.
\end{corollary}
\begin{proof}
Let $I(U_j)\le C$. By \cref{prop:p2-gamma}(b) there are $N_j\to\infty$ and sets $X_j$ of exactly $N_j$ points with the spacing bounds $q_\sharp$, $Q_\sharp$, such that $\int_M\dG(U_{X_j},U_j)\,\dd A\le\frac1j$ and the quotient for $X_j$ is at most $I(U_j)+\frac1j$. As in the proof of part (a), a subsequence of the orientations $U_{X_j}$, and hence of the fields $U_j$, converges to a field $U\in\mathcal U$, and $I(U)\le\liminf_jI(U_j)$ along it. This proves the first assertion. The second one follows from the first for the profiles $\Phi_\eps$, since $I_\eps\le I_{\rm scr}\le(1+C\kappa_\eps)I_\eps$ with $\kappa_\eps\to0$.
\end{proof}
\noindent In \cite[Sect.~11, Problem~2]{OKP} this statement is mentioned as a question; the diagonal argument through the particles is indicated there and not carried out. No proof that avoids the particles is known to us, except for the model gauges of \cref{prop:existence}.

\subsection{Where the energy sits}
Recall the energy measure $\varsigma_X=\mathsf a\sum_iw_i\,\delta_{x_i}$ of \cref{sec:p2-local} and the strain measure $\sigma_X$ of \cref{sec:p2-orientation}.
\begin{corollary}[The energy is carried by the interfaces \stR, given \textup{(GM)}]\label{cor:p2-concentration}
Assume \textup{(GM)}, and let $p>4$. Let $X_N$ be sets as in \cref{prop:p2-gamma}\textup{(a)} for which the quotient converges to $I(U)<\infty$; for example minimisers, along a subsequence for which their orientations converge. Then for every $\eta\in C^2(M)$
\[
 \lim_{N\to\infty}\int\eta\,\dd\varsigma_{X_N}=\int_{J_U}\eta\;G_\Phi(U^-,U^+,\nu_U)\,\dd\HH^1 .
\]
\end{corollary}
\begin{proof}
The total mass $\varsigma_{X_N}(M)$ is the quotient. By \cref{cor:p2-energymeasure} every subsequence has a further one along which the energy measures converge to a measure $\lambda\ge0$ with $\lambda(M)=I(U)$. By \cref{prop:p2-strain} the strain measures have bounded mass, so $\lambda\ge G_\Phi(U^-,U^+,\nu_U)\,\HH^1\res J_U$ by \cref{thm:p2-lower}. The measure on the right has the mass $I(U)$ as well; hence the two measures are equal.
\end{proof}
\begin{corollary}[The strain bounds the energy \stR, given \textup{(GM)}]\label{cor:p2-energystrain}
Assume \textup{(GM)}, and let $p>6$. Let $X_N\subset M$ be sets with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, $\mathsf a\to0$ and $\mathsf aS\le C_0$, whose energy measures converge to a measure $\lambda$ in the sense of \cref{cor:p2-energymeasure} and whose strain measures converge weakly to $\sigma$. Then $0\le\lambda\le C\sigma$, with a constant that depends only on $\Phi$, $M$, $q$ and $Q$.
\end{corollary}
\begin{proof}
The first inequality is part of \cref{cor:p2-energymeasure}. Let $k(y)=\Phi(\sqrt y)$. As after \eqref{eq:p2-p}, $|k^{(j)}(y)|\le C(1+y)^{-p/2-j}$ for $j=0,1,2$ and $y$ bounded below. Let $\eta\in C^2(M)$, $0\le\eta\le1$, and for $m\ge1$ let $S_m$ be the strain of the edges whose midpoint is within $C_1m$ contact units of $\supp\eta$, with a large constant $C_1$. We claim that
\begin{equation}\label{eq:p2-energystrain}
 \Big|\sum_i\eta(x_i)\,w_i\Big|\ \le\ C\sum_{m\ge1}m^{5-p}\,S_m+C_\eta\big(\sqrt S+1\big),
\end{equation}
where $C$ does not depend on $\eta$. This is the proof of \cref{lem:p2-signed}(a) for the kernels $K_x(z)=\eta(x)\,\Phi(|z|)$. Only roots in $\supp\eta$ contribute, so in the estimates for a shell of radius $R\in[m,m+1)$ the strain $S$ may be replaced by $S_m$; and we insert the decay of $k$. The shells with $m\le R<m+1$ have together at most $Cm$ vectors. We go through the errors. By the last lines of its proof, the error in \cref{lem:p2-labelexp}(a) is at most $C(|w|^3J_i(|w|)+|w|^4\mathsf H^{-2}+|w|^8\mathsf H^{-4})$. So the errors of Taylor's formula for the labelled pairs add up to at most
\[
 C\sum_mm\cdot\big(m^{-p}+m^{1-p}\big)\cdot m^2S_m+C\,\mathsf H^2\sum_{m\le c_0\mathsf H}m\big(m^{2-p}\mathsf H^{-2}+m^{6-p}\mathsf H^{-4}\big)\ \le\ C\sum_mm^{4-p}S_m+C .
\]
The rows beyond the radii $\rho_i$ contribute at most $C\sum_{x_i\in\supp\eta}(1+\rho_i)^{2-p}\le C\sum_mm^{1-p}\cdot m^2S_m+C\mathsf H^{4-p}$, by the second inequality of \eqref{eq:p2-Jsum}, which holds with $S_m$ for the roots in $\supp\eta$. The replacement of $x_i$ by $x_{\mathsf T}$ in $\eta$ costs at most $C_\eta\,\mathsf a\sum_mm\cdot m\cdot m^{-p}\cdot m^2\,(NS)^{1/2}\le C_\eta\sqrt S$. The faces that are not deep for a shell number at most $Cm^2S_m$, and each contributes at most $Cm^{-p-2}\,m^2\cdot m^2\cdot m$, for all the shells with $m\le R<m+1$ together; the sum is at most $C\sum_mm^{5-p}S_m$, and this is the term that requires $p>6$. The shells of radius larger than $c\,\mathsf H$ contribute at most $C\mathsf H^{4-p}(NS)^{1/2}+C\mathsf H^{4-p}\le C\sqrt S+C$. Step~3 of the proof of \cref{lem:p2-signed} involves bounded distances only. This proves \eqref{eq:p2-energystrain}.

Let $\delta>0$. In \eqref{eq:p2-energystrain} the terms with $m\le\delta\mathsf H$ add up to at most $C$ times the strain of the edges with midpoint within the distance $C_1\delta$ of $\supp\eta$ in the metric $g$, and the others to at most $C(\delta\mathsf H)^{6-p}S$. Multiply by $\mathsf a$ and let $N\to\infty$, then $\delta\to0$: we get $\int\eta\,\dd\lambda\le C\,\sigma(\supp\eta)$. For a compact set $K$ take functions $\eta$ that are equal to one on $K$ and whose supports shrink to $K$; so $\lambda(K)\le C\sigma(K)$, and this extends to Borel sets.
\end{proof}

\subsection{Densities along the interfaces, and the Voronoi cells}
\begin{corollary}[Linear densities \stR]\label{cor:p2-densities}
In the situation of \cref{prop:p2-straindefect} let
\[
 \mathsf v(x)=\limsup_{\rho\to0}\frac{\sigma(\overline B(x,\rho))}{2\rho},\qquad\mathsf w(x)=\limsup_{\rho\to0}\frac{\kappa(\overline B(x,\rho))}{2\rho}
\]
with the balls of the metric $g$. At $\HH^1$-almost every point $x$ of $J_U$ these numbers are finite, and with $\theta=\dG(U^-(x),U^+(x))$
\[
 \omega_2(\theta)\le C\,\mathsf v(x),\qquad\theta^2\le C\,\mathsf v(x)\,\mathsf w(x).
\]
In particular $\sigma$ and $\kappa$ are positive on every Borel subset of $J_U$ of positive length.
\end{corollary}
\begin{proof}
A finite measure has a finite upper linear density at $\HH^1$-almost every point \cite[Thm.~2.56]{AFP}. The measures $\theta_U\,\HH^1\res J_U$ and $\omega_2(\theta_U)\,\HH^1\res J_U$ are finite and concentrated on a countably rectifiable set; so at $\HH^1$-almost every $x\in J_U$ their linear densities exist and are equal to $\theta_U(x)$ and $\omega_2(\theta_U(x))$ \cite[Thm.~2.83]{AFP}. Apply \eqref{eq:p2-jumpcost} to $\overline B(x,\rho)$ and \cref{prop:p2-straindefect} to $V=B(x,\rho)$, divide by $2\rho$, and let $\rho\to0$. If a Borel set $B\subset J_U$ has positive length, $\mathsf w\ge t$ on a subset $B'$ of positive length for some $t>0$, because $\theta_U>0$ on $J_U$; and $\kappa(B)\ge\kappa(B')\ge t\,\HH^1(B')$ by \cite[Thm.~2.56]{AFP}. The same holds for $\sigma$.
\end{proof}
\begin{corollary}[Voronoi cells \stR]\label{cor:p2-cells}
Let $X_N$ and $V$ be as in \cref{prop:p2-bothsigns}. For large $N$ the number of the sites in $V$ whose Voronoi cell has fewer than six sides lies between $c\,\mathsf H$ and $C\mathsf H$, and at most $C\mathsf H$ cells of $X_N$ have a number of sides different from six.
\end{corollary}
\begin{proof}
By \cref{prop:p2-mesh}(b),(c) the site $x_i$ is joined by edges of $T_N$ to all sites whose cells have an arc in common with $V_i$, and perhaps to others by diagonals; so the number of the sides of $V_i$ is at most the number of the neighbours of $x_i$, and the lower bound follows from \cref{prop:p2-bothsigns}. If $|\ell_e-1|$ is smaller than a certain constant for all edges $e$ with midpoint within $16Q$ of $x_i$, the sites near $x_i$ are close to a triangular lattice, as in the proof of \cref{prop:p2-flattening}, and $V_i$ has six sides, because every vertex of a cell of the lattice has exactly three nearest lattice points and the others are farther away by a fixed amount. The other sites number at most $CS\le C\mathsf H$.
\end{proof}

\subsection{A test of the local shape}\label{sec:p2-shape}
Let $0<\eta\le\eta_0$, where $\eta_0$ is a small constant that depends on $q$ and $Q$. Distances are geodesic distances in contact units. A site \emph{passes the shape test} with the tolerance $\eta$ if exactly six other sites have a distance less than $1.1$ from it, and if in a suitable cyclic order each of the six has a distance in $[1-\eta,1+\eta]$ from the site and from the next one. This is Gruber's criterion for a nearly regular hexagonal neighbourhood, as it is used in \cite[Sect.~G.1]{OKP}. For an open set $V$ let $\mathsf B_\eta(V)$ be the number of the sites in $V$ that fail the test. The strain bound alone gives $\mathsf B_\eta(V)\le C\eta^{-2}\mathsf H$. The next proposition is a lower bound; it shows that the number of the distorted sites of a crystal on a curved surface grows as the test becomes more exact.
\begin{proposition}[Sites that fail the shape test \stR]\label{prop:p2-shape}
Let $X_N$ be as in \cref{prop:p2-bothsigns}, and let $V$ be an open set that meets $\{K\ne0\}$. There are $\eta_0,c>0$ and $C$, depending on $M$, $V$, $q$, $Q$ and $C_0$, such that for all large $N$ and all $0<\eta\le\eta_0$
\begin{equation}\label{eq:p2-shape}
 c\,\min\Big\{N,\ \mathsf H\max\big\{\eta^{-2/7},\,\mathsf a^{1/7}\eta^{-4/7}\big\}\Big\}\ \le\ \mathsf B_\eta(V)\ \le\ C\min\big\{N,\,\eta^{-2}\mathsf H\big\} .
\end{equation}
\end{proposition}
\noindent So $\mathsf B_\eta(V)$ is of the order $\mathsf H$ for a fixed small tolerance, $\mathsf B_{\eta_N}(V)/\mathsf H\to\infty$ whenever $\eta_N\to0$, and $\mathsf B_\eta(V)$ is of the order $N$ when $\eta$ is at most of the order $\mathsf a^2$. The proof uses the powers $U^m$ of the orientation with large exponents $m$: a small jump of $U$ is a jump of order one of $U^m$, and on discs of radius $m^{-1/2}$ the holonomy of $U^m$ is of order one. We begin with a compactness statement on such discs.
\begin{lemma}[Twisted sections \stR]\label{lem:p2-twisted}
For $0<k\le1$ there is $c_k>0$ with the following property. Let $k\le|\kappa|\le\frac1k$, let $\mathcal A$ be a one-form on $\mathsf q_1$ with $|\mathcal A-\frac\kappa2(y_2\,\dd y_1-y_1\,\dd y_2)|\le c_k$, let $s\colon\mathsf q_1\to\C$ be measurable with $|s|\le1$, $V\in L^2(\mathsf q_1;\C^{2\times2})$, and let $\mu$ be a $\C^2$-valued measure on $\mathsf q_1$ of finite variation, such that
\[
 \partial_as-i\mathcal A_as=\sum_b\partial_bV_{ab}+\mu_a\qquad(a=1,2)
\]
in the sense of distributions. Then $\int_{\mathsf q_1}(1-|s|)\,\dd y+\|V\|_{L^2(\mathsf q_1)}+|\mu|(\mathsf q_1)\ge c_k$.
\end{lemma}
\begin{proof}
Otherwise there are data with $\kappa_n\to\kappa$, $|\kappa|\ge k$, for which $\mathcal A_n-\frac{\kappa_n}2(y_2\,\dd y_1-y_1\,\dd y_2)$ tends to zero uniformly and the sum on the left tends to zero. Regard $s_n$ as a function on $\mathsf q_1\times(-1,1)$ that does not depend on the third variable. Its gradient is the sum of a measure of bounded variation, given by $i\mathcal A_ns_n\,\dd y+\mu_n$, and of the divergence of a field that tends to zero in $L^2$. By \cref{lem:p3-splitting}(b), applied to the real and to the imaginary part, $s_n$ is on the cube of half the size a constant plus a function of bounded variation, uniformly in $n$, plus a function that tends to zero in $L^2$. So a subsequence of $s_n$ converges in $L^1(\mathsf q_{1/2})$ to a function $s$ with $|s|=1$ almost everywhere and $\partial_as=i\mathcal A_as$, $\mathcal A=\frac\kappa2(y_2\,\dd y_1-y_1\,\dd y_2)$. Hence $s$ is smooth, and $0=\partial_1\partial_2s-\partial_2\partial_1s=i(\partial_1\mathcal A_2-\partial_2\mathcal A_1)s=-i\kappa s$, a contradiction.
\end{proof}
\begin{proof}[Proof of \cref{prop:p2-shape}]
\emph{Upper bound.} If $|\ell_e-1|\le\eta$ for all edges with midpoint within $16Q$ of $x_i$ and $\eta_0$ is small, the sites near $x_i$ are close to a triangular lattice; the six neighbours of $x_i$ in the triangulation have the distances $\ell_e$ from it and from each other, all other sites are farther than $1.1$ from it, and it passes the test. So every site that fails has an edge with $|\ell_e-1|>\eta$ within $16Q$, and there are at most $C\eta^{-2}S\le C\eta^{-2}\mathsf H$ of them. Trivially there are at most $CN$.

\emph{Good sites.} Let $x_j$ and all sites within $1.1$ of it pass the test. The directions at $x_j$ of its six partners make consecutive angles of $\pm\frac\pi3+O(\eta+\mathsf H^{-2})$; as different sites have distance at least $q$, all signs are equal, and the partners form a nearly regular hexagon. Any other site $y$ has distance at least $1.1$ from $x_j$. If this distance were at most $1.16$, then $y$ would have a distance of at most $0.6$ from the partner whose direction is nearest, since $1+d^2-2d\cos30^\circ\le0.34$ for $1.1\le d\le1.16$; this is impossible, because the partner passes the test. So the cell of $x_j$ is determined by its six partners, its vertices have exactly three nearest sites, and $x_j$ has six faces, with edges of lengths in $[1-\eta,1+\eta]$. We call such a site $x_j$ \emph{good}. Let $\mathsf R_0=4Q+4$.

\emph{The chart.} We may assume $\eta\ge\mathsf a^2$; for smaller $\eta$ use $\mathsf B_\eta(V)\ge\mathsf B_{\mathsf a^2}(V)$ and $\mathsf H\,\mathsf a^{1/7}\,\mathsf a^{-8/7}=\mathsf H^2$. Choose a closed disc $D\subset V$ and $k\in(0,1]$ such that $K$ has one sign and $k\le|K|\le\frac1k$ on it. Let $m\ge m_0$ be a multiple of six, with a large constant $m_0$, and $r=m^{-1/2}$. For points $x$ in a smaller disc we use the chart of \cref{sec:p2-orientation} with the centre $x$ and the radius $r$; so $\varrho=r^2=\frac1m$, $\eps=\mathsf a/r=\mathsf a\sqrt m$, and we require that $\eps$ is small. Let $\mathsf F$ be the set of the positions in $\mathsf q_{12}$ of the sites that fail the test, $\mathsf b$ the number of those in $\mathsf q_3$, $\mathsf d$ the function in \eqref{eq:p2-dint}, and $\mathsf D=\int_{\mathsf q_3}\mathsf d^2\,\dd y$. We shall show that there is a constant $C_1$ such that for every number $\mathsf t\in(0,\frac1{100}]$
\begin{equation}\label{eq:p2-shape1}
 \frac1{C_1}\ \le\ m\eta+\mathsf t+\eps\,\mathsf b+\frac{m^2}{\mathsf t}\min\{\eta^2,\mathsf D\}+m^2\eta^2\min\big\{\mathsf t\,\mathsf b,\sqrt{\mathsf b}\big\},
\end{equation}
provided that $m\eta\le1$.

\emph{Smoothing at a variable scale.} Let $\delta(y)=\min\{\dist(y,\mathsf F),\mathsf t\}$. There is a smooth function $\tau$ on $\{\delta>0\}\cap\mathsf q_2$ with
\[
 c_1\delta\le\tau\le\tfrac1{16}\delta,\qquad|D\tau|\le C,\qquad|D^2\tau|\le\frac C\tau :
\]
mollify the indicator function of each layer $\{2^{-j}\mathsf t<\delta\le2^{1-j}\mathsf t\}$, $j\ge1$, at the scale $2^{-j-4}\mathsf t$, with a radial mollifier that is positive in the interior of its support, and take a small multiple of the sum of these functions with the factors $2^{-j}\mathsf t$. Since $\delta$ is Lipschitz with constant one, at a point of the $i$-th layer only the terms with $|j-i|\le1$ can be different from zero. If the $i$-th term is small there, most of the smaller disc of radius $2^{-i-5}\mathsf t$ about the point lies in one of the adjacent layers, and the term of this layer is not small. So the sum is bounded below by a constant times $\delta$. Let $\mathsf W$ be the set of the points $y\in\mathsf q_1$ with $\dist(y,\mathsf F)>2\mathsf R_0\eps$. Let $y\in\mathsf W$ and $\mathsf l=\min\{\dist(y,\mathsf F),1\}$. As $4\tau(y)\le\frac14\mathsf l$ and $(2Q+2)\eps\le\frac14\mathsf l$, all sites within $\frac12\mathsf l$ of $y$, and among them all vertices of the faces that meet $B(y,4\tau(y))$, are good. So there is a development on $B(y,4\tau(y))$ by \cref{lem:p2-develop}(a); let $\zeta_y$ be $\eps$ times this map. As in the proof of \cref{prop:p2-straindefect}, $\dist(D\zeta_yE^{-1},\SO(2))\le\mathsf d$, and $\mathsf d\le C\eta$ on $B(y,4\tau(y))$, because the edges in question have $|\ell_e-1|\le\eta$ and $\mathsf H^{-2}=\mathsf a^2\le\eta$. Put
\[
 \mathsf d_y^2=\tau(y)^{-2}\int_{B(y,4\tau(y))}\mathsf d^2\le C\eta^2,\qquad\zeta^\tau(y')=\int\varphi(z)\,\zeta_y\big(y'+\tau(y')z\big)\,\dd z\quad\text{for }y'\text{ near }y,
\]
with an even smooth probability density $\varphi$ supported in the unit disc. This map is smooth, and another choice of the development changes it by an element of $\eps\Gamma$ only; an affine map is not changed by this mean. By the rigidity theorem \cite[Thm.~3.1]{FJM} there is $R_y\in\SO(2)$ for which the mean of $|D\zeta_y-R_yE(y)|^2$ over $B(y,2\tau(y))$ is at most $C(\mathsf d_y+\varrho\,\tau(y))^2$. Subtracting the affine map with the gradient $R_yE(y)$, differentiating under the integral, once in the form above and twice after the substitution $x=y'+\tau(y')z$, and using the Poincar\'e inequality, we get
\begin{equation}\label{eq:p2-shape2}
 |D\zeta^\tau(y)-R_yE(y)|\le C(\mathsf d_y+\varrho\,\tau),\qquad|D^2\zeta^\tau(y)|\le C\tau^{-1}(\mathsf d_y+\varrho\,\tau),\qquad\tau=\tau(y).
\end{equation}
So for small $\eta_0$ and large $m_0$ the polar decomposition $D\zeta^\tau E^{-1}=R(I+\mathsf S)$ is defined on $\mathsf W$, $R$ is smooth up to multiplications from the left by rotations by multiples of $\frac\pi3$, $\mathsf S$ is smooth, and as in \eqref{eq:p2-Sest}
\begin{equation}\label{eq:p2-shape3}
 |\mathsf S|\le C(\mathsf d_y+\varrho\,\tau),\qquad|DR|+|D\mathsf S|\le C\tau^{-1}(\mathsf d_y+\varrho\,\tau).
\end{equation}

\emph{The equation for the power.} Let $e^1,e^2$ be the rows of $E$, an orthonormal coframe, and let $\alpha$ be the one-form with $\dd e^1=\alpha\wedge e^2$, $\dd e^2=-\alpha\wedge e^1$. In normal coordinates $E=I+O(|y|^2)\varrho$, and computing the derivatives at the centre to the first order one finds
\[
 \alpha=\tfrac12\varrho\,K(x)\,(y_2\,\dd y_1-y_1\,\dd y_2)+O(r^3),\qquad|DE|\le C\varrho .
\]
Let $R=e^{\phi J}$ be the rotation by the angle $\phi$, $J=\big(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\big)$. With $e=(e^1,e^2)^\top$ we have $\dd e=-\alpha\wedge Je$ and $\dd\zeta^\tau=R(I+\mathsf S)e$. The exterior derivative of the last form vanishes; multiplying it by $R^{-1}$,
\[
 (\dd\phi-\alpha)\wedge Je=-\dd\mathsf S\wedge e-\dd\phi\wedge J\mathsf Se+\alpha\wedge\mathsf SJe .
\]
Comparing the coefficients of $e^1\wedge e^2$ in the two rows one obtains $\dd\phi=\alpha+\beta_1e^1+\beta_2e^2$, where, up to errors of at most $C|\mathsf S|(|D\phi|+\varrho)$, $\beta_i$ is the derivative of $\mathsf S_{i2}$ along $e_1$ minus that of $\mathsf S_{i1}$ along $e_2$. So there are functions $H_{ab}$, linear in $\mathsf S$ with smooth coefficients, such that $\partial_a\phi=\alpha_a+\sum_b\partial_bH_{ab}$ up to errors of this kind. As $m$ is a multiple of six, $s=e^{im\phi}$ is a well-defined smooth function on $\mathsf W$, $|\partial_bs|\le m|D\phi|$, and
\[
 \partial_as-im\alpha_as=\sum_b\partial_b\big(im\,s\,H_{ab}\big)+\mathsf r_a,\qquad|\mathsf r_a|\le Cm^2|\mathsf S|\big(|D\phi|+\varrho\big)\le\frac{Cm^2}\tau\big(\mathsf d_y^2+\varrho^2\tau^2\big),
\]
by \eqref{eq:p2-shape3}. Extend $s$ and $V_{ab}=im\,s\,H_{ab}$ by zero to $\mathsf q_1\setminus\mathsf W$. Then the equation of \cref{lem:p2-twisted} holds on $\mathsf q_1$ with $\mathcal A=m\alpha$, $\kappa=m\varrho K(x)=K(x)$, and with a measure $\mu$ that consists of $\mathsf r\,\dd y$ on $\mathsf W$ and of a part on $\partial\mathsf W$, whose density is at most $1+\sup|V|\le C$, since $m\eta\le1$ and $m\varrho=1$. The set $\mathsf q_1\setminus\mathsf W$ is a union of at most $\mathsf b$ discs of radius $2\mathsf R_0\eps$; its area and the length of its boundary are at most $C\eps\,\mathsf b$. For large $m_0$ the lemma applies, with a constant $c_k$, and as $m\varrho\,\tau\le\mathsf t$ and $m^2\varrho^2\tau\le\mathsf t$
\[
 c_k\le C\eps\,\mathsf b+C(m\eta+\mathsf t)+C\mathsf t+Cm^2\int_{\mathsf W}\frac{\mathsf d_y^2}{\tau(y)}\,\dd y .
\]
Where $\dist(y,\mathsf F)\ge\mathsf t$ we have $\tau\ge c_1\mathsf t$, and the integral over this set is at most $C\mathsf t^{-1}\min\{\eta^2,\mathsf D\}$, by $\mathsf d_y\le C\eta$ and Fubini's theorem. The layer $2^{-j-1}\mathsf t\le\dist(y,\mathsf F)<2^{-j}\mathsf t$ has an area of at most $C\min\{1,(2^{-j}\mathsf t)^2\mathsf b\}$; so with $t_j=2^{-j}\mathsf t$ the layers contribute at most
\[
 C\eta^2\sum_{j\ge0}\min\Big\{\frac1{t_j},\,t_j\,\mathsf b\Big\}\le C\eta^2\min\big\{\mathsf t\,\mathsf b,\sqrt{\mathsf b}\big\}.
\]
This proves \eqref{eq:p2-shape1}.

\emph{A good chart.} There are at least $cm$ points $x$ in the smaller disc for which the sets $\mathsf q_{12}$ of the charts with the radius $r$ are pairwise disjoint and contained in $V$. The numbers $\mathsf b$ of these charts add up to at most $\mathsf B:=\mathsf B_\eta(V)$. As the integral of $\mathsf d^2$ over $M$ is at most $C\mathsf a^2(S+N\mathsf H^{-4})\le C\mathsf a$, the numbers $\mathsf D$ add up to at most $Cr^{-2}\mathsf a=Cm\mathsf a$. Hence one of the charts has $\mathsf b\le C\mathsf B/m$ and $\mathsf D\le C\mathsf a$. Let $\mathsf Z=\mathsf a\,m^{-1/2}\,\mathsf B$; then $\eps\,\mathsf b\le C\mathsf Z$, and \eqref{eq:p2-shape1} becomes, with a new constant,
\begin{equation}\label{eq:p2-shape4}
 \frac1{C_2}\le m\eta+\mathsf t+\mathsf Z+\frac{m^2}{\mathsf t}\min\{\eta^2,\mathsf a\}+m^2\eta^2\min\Big\{\frac{\mathsf t\,\mathsf B}m,\Big(\frac{\mathsf B}m\Big)^{1/2}\Big\}.
\end{equation}

\emph{Small tolerances: $\mathsf a^2\le\eta\le\mathsf a^{1/2}$.} Let $\mathsf t=\mathsf t_0$ be a constant with $C_2\mathsf t_0\le\frac1{16}$, and let $m$ be the largest multiple of six with $m\le c_2\,\mathsf a^{2/7}\eta^{-8/7}$, with a small constant $c_2$. For small $\mathsf a$ this number is larger than $m_0$, since $\mathsf a^{2/7}\eta^{-8/7}\ge\mathsf a^{-2/7}$; moreover $m\eta\le c_2(\mathsf a^2/\eta)^{1/7}\le c_2$ and $\eps=\mathsf a\sqrt m\le\sqrt{c_2}\,(\mathsf a^2/\eta)^{4/7}\le\sqrt{c_2}$. So if $c_2$ is small, the first, second and fourth term in \eqref{eq:p2-shape4} add up to at most $\frac1{4C_2}$. The last term is at most
\[
 m^2\eta^2\Big(\frac{\mathsf Z}{\mathsf a\,m^{1/2}}\Big)^{1/2}=m^{7/4}\eta^2\,\mathsf a^{-1/2}\,\mathsf Z^{1/2}\le c_2^{7/4}\,\mathsf Z^{1/2}.
\]
Hence $\mathsf Z\ge c$, that is, $\mathsf B\ge c\,\mathsf H\sqrt m\ge c'\,\mathsf H\,\mathsf a^{1/7}\eta^{-4/7}$.

\emph{Larger tolerances: $\mathsf a^{1/2}\le\eta\le\eta_0$.} Let $m$ be the largest multiple of six with $m\le c_2\,\eta^{-4/7}$, which is at least $m_0$ if $\eta_0$ is small, and let $\mathsf t=C_3m^2\mathsf a$ with a large constant $C_3$. Then $\mathsf t\le C_3\,\eta^{-8/7}\mathsf a\le C_3\,\mathsf a^{3/7}$ and $\eps=\mathsf a\sqrt m$ are small for large $N$, $m\eta\le\eta_0^{3/7}$ is small, and the fourth term in \eqref{eq:p2-shape4} is at most $1/C_3$. The last term is at most $m\eta^2\,\mathsf t\,\mathsf B=C_3m^3\eta^2\mathsf a\,\mathsf B=C_3m^{7/2}\eta^2\,\mathsf Z\le C_3\mathsf Z$. Hence $\mathsf Z\ge c$, and $\mathsf B\ge c\,\mathsf H\sqrt m\ge c'\,\mathsf H\,\eta^{-2/7}$. At $\eta=\mathsf a^{1/2}$ the two bounds agree, and for each of the two ranges the bound obtained is the larger one. This proves \eqref{eq:p2-shape}.
\end{proof}
\checked{The exponents are those of \cite[(G3)]{OKP}. The proof there approximates by holomorphic functions on discs and patches the local fields of all scales with partitions of unity; here a mollification at a variable scale keeps the field closed, and the identity for $\dd\phi$ and a compactness argument replace the approximation. The division of the tolerances at $\mathsf a^{1/2}$ is that of the source.}

\subsection{Arrangements without spacing bounds}\label{sec:p2-nobounds}
An arrangement whose energy is close to the minimum need not have spacing bounds: it may contain a few very close pairs and a few holes. We show that curvature forces defects and distorted neighbourhoods in such arrangements as well. First, the Delaunay triangulation has to be defined for them.
\begin{lemma}[Sets without separation \stR]\label{lem:p2-mesh2}
There is $r_1>0$, depending only on $M$, such that for every finite set $X\subset M$ of $n$ points with covering radius at most $r_1$ in the metric $g$ the assertions \textup{(a)} and \textup{(b)} of \cref{prop:p2-mesh} hold for the intrinsic Voronoi cells, and the Delaunay polygons, cut into triangles by geodesic diagonals that do not cross, form a triangulation $T$ of $M$ with vertex set $X$, $3(n-\chi)$ edges and $2(n-\chi)$ faces. Its edges are shortest geodesics, and every face $\mathsf T$ lies in a closed disc $\overline B(c_{\mathsf T},r_{\mathsf T})$, $r_{\mathsf T}\le r_1$, which has the vertices of $\mathsf T$ on its boundary and no point of $X$ in its interior.
\end{lemma}
\begin{proof}
We use the metric $g$ and choose $r_1$ so small that all discs of radius at most $8r_1$ are strictly convex and any two points in such a disc are joined by one shortest geodesic, which depends smoothly on them. The proof of \cref{prop:p2-mesh} uses the separation only for bounds that are uniform; we indicate what replaces them.

\emph{Bisectors and star shape.} In normal coordinates at $x_i$ the function $\ell(y,x)^2-|y-x|^2$ vanishes together with its first derivatives in $x$ at $x=0$ and together with its first derivatives in $y$ at $y=0$; so it is $O(|x|^2|y|^2)$, and its gradient in $y$ is $O(|x|^2|y|)$. Hence
\[
 F_{ij}(y)=\frac{\ell(y,x_i)^2-\ell(y,x_j)^2}{2|x_j|}=y\cdot e_j-\tfrac12|x_j|+O\big(|x_j|\,|y|^2\big),\qquad\nabla F_{ij}(y)=e_j+O\big(|x_j|\,|y|\big),
\]
for $|x_j|\le2r_1$ and $|y|\le3r_1$, without a lower bound for $|x_j|$. If $F_{ij}(t\theta)=0$ for a unit vector $\theta$ and $0<t\le3r_1$, then $t\,\theta\cdot e_j\ge\frac13|x_j|$, and $\frac{\dd}{\dd t}F_{ij}(t\theta)\ge|x_j|\big(\frac1{3t}-Ct\big)>0$ if $r_1$ is small. So the cells are star-shaped discs, as there; and the direction of a point of $V_i\cap V_j$ makes an angle less than $\frac\pi2$ with $e_j$.

\emph{Common boundaries.} Let $y$ be a point with $\ell(y,x_i)=\ell(y,x_j)=\ell(y,x_k)$ for three different sites, and let $\xi_i,\xi_j,\xi_k\in T_yM$ be their images under the inverse exponential map at $y$. They lie on a circle about $0$, so they are not collinear. The gradient of $\ell(\cdot,x_i)^2-\ell(\cdot,x_j)^2$ at $y$ is $2(\xi_j-\xi_i)$; so the derivative of $F_{ik}$ along the curve $\{F_{ij}=0\}$, in the direction obtained from $\nabla F_{ij}$ by a rotation by $\frac\pi2$, has the sign of the orientation of the triple $(\xi_i,\xi_j,\xi_k)$. This is the cyclic order of the three sites on the boundary of the strictly convex disc about $y$; it is determined by the side of the geodesic through $x_i$ and $x_j$ on which $x_k$ lies, and therefore it is the same at all such points $y$. Hence $F_{ik}$ has at most one zero on the curve and changes its sign there in a fixed direction. This is what the proof of (a) uses.

\emph{The polygons and the tiling.} Consecutive nearest sites of a vertex $p$ are different points of the boundary of a strictly convex disc. So the polygon with these corners is embedded, it meets the boundary of the disc only at its corners, and its angles lie in $(0,\pi)$. In the proof of \eqref{eq:p2-winding} only this and the bound $\frac\pi2$ of the first step are used. The remaining arguments do not involve the separation.
\end{proof}
Now assume \textup{(GM)}, let $\Phi$ be as in \cref{thm:p2-main}, and let $X_N\subset M$ be arbitrary sets of $N$ points with
\begin{equation}\label{eq:p2-nb0}
 E_N(X_N)-NZ^\triangle_\Phi\le C_0\,\mathsf H .
\end{equation}
Let $X'$, $X_{\rm del}$ and $X_{\rm ins}$ be formed from $X_N$ as in \cref{cor:p2-L15}; $X'$ has separation at least $\frac15$ and covering radius at most $4$ in contact units, and we denote by $S'$ its strain. In this subsection a \emph{modified point} is a point of $X_{\rm del}\cup X_{\rm ins}$, a \emph{close pair} is a pair of points of $X_N$ at intrinsic distance less than $\frac15$, and constants depend on $\Phi$, $M$ and $C_0$. Lengths and areas are in contact units.
\begin{proposition}[Defects without spacing bounds \stR, given \textup{(GM)}]\label{prop:p2-nobounds}
Assume \textup{(GM)} and \eqref{eq:p2-nb0}, and let $V$ be an open set that meets $\{K\ne0\}$. For large $N$ the covering radius of $X_N$ in the metric $g$ is at most $C\mathsf H^{-1/2}$. Let $T_N$ be a Delaunay triangulation of $X_N$ in the sense of \cref{lem:p2-mesh2}. There are constants $c,\eta_1>0$ and $C$, depending also on $V$, such that for all large $N$
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item the number of the vertices of $T_N$ in $V$ with fewer than six neighbours, the number of those with more than six, and the number of the sites in $V$ whose Voronoi cell has fewer than six sides lie between $c\,\mathsf H$ and $C\mathsf H$;
\item all but $C\mathsf H$ sites have exactly six neighbours in $T_N$ and a Voronoi cell with exactly six sides;
\item the lower bound in \eqref{eq:p2-shape} holds for $0<\eta\le\eta_1$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Step 1: the modified points.} There are at most $C\mathsf H$ modified points and at most $C\mathsf H$ close pairs, and $S'\le C\mathsf H$. For let $I$ be a compact interval above the threshold of \cref{cor:p2-L15} with $\mu_\Phi(I)>0$. By \eqref{eq:p2-L15}, $\int_I\mathsf D_v\,\dd\mu_\Phi$ is at least a positive multiple of the sum of these numbers minus $C$; and $\int(-\mathsf D_v)_+\dd\mu_\Phi\le C\mathsf H$ by \cref{lem:p2-L16}, which rests on \cref{prop:p2-L7} and applies to arbitrary sets of $N$ points.

\emph{Step 2: empty discs.} A point at distance larger than $4$ from $X_N$ lies within $4$ of an inserted point. So
\begin{equation}\label{eq:p2-nb1}
 |\{x:\ell(x,X_N)>4\}|\le C\mathsf H .
\end{equation}
If an open disc of radius $\rho>8$ contains no site, the concentric disc of radius $\frac\rho2$ is contained in this set; hence $\rho\le C\sqrt{\mathsf H}$. This proves the statement on the covering radius, and \cref{lem:p2-mesh2} applies for large $N$. For $t\in\{8,16,32,\dots\}$ let $\mathcal T_t$ be the set of the faces $\mathsf T$ of $T_N$ with $t\le r_{\mathsf T}<2t$, and let $\mathcal C_t$ be a maximal set of centres $c_{\mathsf T}$, $\mathsf T\in\mathcal T_t$, with mutual distances at least $t$. On $B(c,\frac t2)$, $c\in\mathcal C_t$, the distance to $X_N$ lies between $\frac t2$ and $\frac{5t}2$. So for a fixed $t$ these discs are disjoint, a point belongs to such discs for at most three values of $t$, and they lie in the set of \eqref{eq:p2-nb1}. Their radii are small compared with $\mathsf H$, and therefore
\begin{equation}\label{eq:p2-nb2}
 \sum_tt^2\,\#\mathcal C_t\le C\mathsf H ;
\end{equation}
every face $\mathsf T\in\mathcal T_t$ lies in the disc $B(c,3t)$ for a $c\in\mathcal C_t$ with $\ell(c,c_{\mathsf T})<t$.

\emph{Step 3: the number of the faces with large discs.} We claim that
\begin{equation}\label{eq:p2-nb3}
 \#\mathcal T_t\le C\,\frac{\mathsf H}{\sqrt t}+C .
\end{equation}
Let $c\in\mathcal C_t$ and let $\mathsf P_c$ be the set of the vertices of the faces $\mathsf T\in\mathcal T_t$ with $\ell(c,c_{\mathsf T})<t$. For $p\in\mathsf P_c$ choose such a face with the vertex $p$, and let $\mathsf n_p$ be the unit vector at $p$ in the direction of $c_{\mathsf T}$. Let $p'\in\mathsf P_c$ be another point and $\upsilon=\exp_p^{-1}(p')$. The function $\ell(\cdot,c_{\mathsf T})^2$ is not smaller at $p'$ than at $p$; along the geodesic from $p$ to $p'$ its derivative at $p$ is $-2r_{\mathsf T}\,\mathsf n_p\cdot\upsilon$ and its second derivative is at most $C|\upsilon|^2$. So $\mathsf n_p\cdot\upsilon\le C|\upsilon|^2/t$. In normal coordinates $u$ at $c$ the metric is $I+O(t^2\mathsf H^{-2})$ on $B(c,8t)$, and $\upsilon=(1+O(t^2\mathsf H^{-2}))(u(p')-u(p))$; here $t^2\mathsf H^{-2}\le C\mathsf H^{-1}$. Divide $\mathsf P_c$ into at most $C_\delta$ classes such that within a class the positions differ by at most $\delta t$ and the vectors $\mathsf n_p$ by at most $\delta$. If $\mathsf n$ is one of the vectors of a class, then for two points $p,p'$ of the class, by the inequality for $p$ and for $p'$,
\[
 |\mathsf n\cdot(u(p')-u(p))|\le(C\delta+o(1))\,|u(p')-u(p)|\le\tfrac12|u(p')-u(p)|
\]
for a suitable constant $\delta$ and large $N$. So the projection to the line $\mathsf n^\perp$ multiplies the distances in the class by at least $\frac{\sqrt3}2$. The image of the class has length at most $\delta t$; divide it into intervals of length at most $\frac1{10}$. This divides $\mathsf P_c$ into at most $Ct$ parts of diameter less than $\frac15$. By \eqref{eq:p2-nb2} all sets $\mathsf P_c$, $c\in\mathcal C_t$, together are divided into at most $C\mathsf H/t$ parts. Let $\mathsf N_t$ be the number of the vertices of the faces in $\mathcal T_t$, assign each of them to one part that contains it, and let $m_{\mathsf b}$ be the numbers of the points assigned to the parts. Then $\sum_{\mathsf b}m_{\mathsf b}(m_{\mathsf b}-1)\le C\mathsf H$ by Step~1, and
\[
 \mathsf N_t^2=\Big(\sum_{\mathsf b}m_{\mathsf b}\Big)^2\le C\frac{\mathsf H}t\sum_{\mathsf b}m_{\mathsf b}^2\le C\frac{\mathsf H}t(\mathsf N_t+C\mathsf H),\qquad\text{so that}\quad\mathsf N_t\le C\frac{\mathsf H}{\sqrt t}.
\]
The vertices and edges of the faces in $\mathcal T_t$ form a simple graph in $M$, which by Euler's formula has at most $3\mathsf N_t+C$ edges; every face has three of them, and an edge belongs to two faces. This is \eqref{eq:p2-nb3}.

\emph{Step 4: the other faces.} Let $\mathsf Z\subset X_N$ consist of the deleted points and of the sites within $20$ of a modified point. As $X'$ is separated, $\#\mathsf Z\le C\mathsf H$; so by Euler's formula at most $C\mathsf H$ faces have all their vertices in $\mathsf Z$. Let $\mathsf T$ be a face with $r_{\mathsf T}<8$ that has a vertex $x\notin\mathsf Z$. In $B(x,20)$ the sets $X_N$ and $X'$ coincide, and $\overline B(c_{\mathsf T},r_{\mathsf T})\subset B(x,20)$. So $c_{\mathsf T}$ is a vertex of the Voronoi diagram of $X'$, and $\mathsf T$ is one of the triangles into which the Delaunay polygon of $X'$ with the centre $c_{\mathsf T}$ can be cut. If this polygon has more than three corners, every Delaunay triangulation $T'$ of $X'$ has an irregular face in it, because the circumcentres of two regular faces on different sides of a common edge have a distance larger than $\frac12$; by \cref{lem:p2-regular}(a) there are at most $CS'$ such polygons, with a bounded number of corners. Otherwise $\mathsf T$ is a face of $T'$. Altogether, again with \cref{lem:p2-regular}(a),
\begin{equation}\label{eq:p2-nb4}
 \sum_{\mathsf T\text{ regular}}\ \sum_{e\subset\partial\mathsf T}(\ell_e-1)^2+\#\{\mathsf T\text{ irregular}:r_{\mathsf T}<8\}\ \le\ C\mathsf H ,
\end{equation}
where $\mathsf T$ runs through the faces of $T_N$, and all but $C\mathsf H$ of the regular faces of $T_N$ are faces of $T'$. From \eqref{eq:p2-nb2}, \eqref{eq:p2-nb3} and \eqref{eq:p2-nb4} we obtain, for every $L\ge8$ and all large $N$, with a constant $C$ that does not depend on $L$,
\begin{equation}\label{eq:p2-nb5}
\begin{gathered}
 \sum_{\substack{\mathsf T\text{ irregular}\\r_{\mathsf T}<L}}\big(1+|\mathsf T|\big)+\frac1{\sqrt L}\sum_{\substack{\mathsf T\text{ irregular}\\r_{\mathsf T}<L}}r_{\mathsf T}\ \le\ C\mathsf H,\\
 \big|\big\{x:\ell(x,\mathsf T)\le20L\text{ for a face $\mathsf T$ with }r_{\mathsf T}\ge L\big\}\big|\ \le\ C\mathsf H .
\end{gathered}
\end{equation}
Indeed the faces have disjoint interiors, and those of $\mathcal T_t$ lie in discs with total area at most $Ct^2\#\mathcal C_t$; the sum of $r_{\mathsf T}$ over $\mathcal T_t$ is at most $2t\,(C\mathsf Ht^{-1/2}+C)$; and the points in the last set lie within $43t$ of a point of $\mathcal C_t$ for some $t>\frac L2$.

\emph{Step 5: charts of irregular faces.} On an irregular face with the vertices $x_1,x_2,x_3$ we use, instead of the charts of \cref{sec:p2-develop}, the following maps onto the triangles of $\mathcal K$. On the edges the map is affine in arc length; the point that divides the geodesic from $x_1$ to a point $z$ of the opposite edge in a certain ratio is mapped to the point that divides the segment between the images of $x_1$ and $z$ in the same ratio. This is an orientation preserving homeomorphism, Lipschitz on the given face, and it fits to the charts of the adjacent faces. In polar coordinates $(\rho,\theta)$ at $x_1$ let $\varrho(\theta)$ describe the opposite edge and let $\tau(\theta)\in[0,1]$ be the normalised arc length on it. The derivatives of the map in the radial and in the angular direction are at most $C/\varrho$ and $C(|\varrho'|/\varrho^2+\tau'/\varrho)$. Hence
\begin{equation}\label{eq:p2-nb6}
 \int_{\mathsf T}|D\delta|\,\dd A_{\mathsf H}\le C\int\big(\varrho+|\varrho'|+\varrho\,\tau'\big)\,\dd\theta\le C\,r_{\mathsf T},
\end{equation}
because $\varrho$ is a convex function of the arc length on the edge, so that its variation is at most twice its maximum, and $\varrho\le2r_{\mathsf T}$. On the regular faces of $T_N$ we use the charts of \cref{sec:p2-develop}; \cref{prop:p2-mesh}(d) and \cref{lem:p2-regular}(b) hold for each of them, because their proofs concern a single geodesic triangle, whose sides here have lengths in $[\frac{99}{100},\frac{101}{100}]$. With these charts developments are defined as in \cref{def:p2-develop}, and the proof of the first assertions of \cref{lem:p2-develop}(a) applies: on a ball in which every site has exactly six faces there is a development, unique up to $\Gamma$.

\emph{Step 6: no interfaces without defects.} Let $D'\subset M$ be open, and suppose that along a sequence $N\to\infty$ the microscopic orientations of the sets $X'$ converge to a field $U\in\mathcal U$ and the number of the vertices of $T_N$ in $D'$ that do not have exactly six faces is $o(\mathsf H)$. We claim that $\HH^1(J_U\cap D')=0$. To prove this we repeat Steps~1 to~4 of the proof of \cref{prop:p2-straindefect} for $T_N$, with charts whose domain lies in $D'$. Fix $L\ge8$, let $\mathsf t=L\eps$, and call $y\in\mathsf q_7$ clean if $B(y,8\mathsf t)$ contains no defect of $T_N$ and meets no face with $r_{\mathsf T}\ge L$. Let $\mathsf m_L$ be $\eps$ times the sum of all quantities bounded in \eqref{eq:p2-nb4} and \eqref{eq:p2-nb5}, taken over the faces that meet $\mathsf q_{11}$ and the points in $\mathsf q_{11}$. So $\mathsf m_L\le r^{-1}m_L(\overline B(x_0,Cr))$ for a measure $m_L$ on $M$, to which every face contributes at one of its points, and whose mass is at most a constant $C_2$ that does not depend on $L$ and $N$. For a clean point $y$ let $\zeta_y$ be $\eps$ times a development on $B(y,4\mathsf t)$, and
\[
 \mathsf d_y^2=\mathsf t^{-2}\Big(\int_{B(y,4\mathsf t)\cap\{\text{regular}\}}\mathsf d^2+\int_{B(y,4\mathsf t)\cap\{\text{irregular}\}}\big(1+|D\zeta_y|\big)\Big),
\]
where the sets are the unions of the regular and of the irregular faces. By \eqref{eq:p2-nb6}, since $\eps^2$ is the factor between areas in the chart and in contact units,
\begin{equation}\label{eq:p2-nb7}
 \int_{\{y\in\mathsf q_5\text{ clean}\}}\mathsf d_y^2\,\dd y\le C\big(\eps\sqrt L\,\mathsf m_L+\eps^4\varrho^2\big).
\end{equation}
Let $\mathsf d_y\le1$. On regular faces $|D\zeta_y|\le\lambda_0$ with a constant $\lambda_0$. By the truncation of Sobolev functions \cite[App.~A]{FJM} there is a map $\mathsf v$ on $B(y,4\mathsf t)$ with $|D\mathsf v|\le C$ which differs from $\zeta_y$ only on a set of area at most $C\int_{\{|D\zeta_y|>\lambda_0\}}|D\zeta_y|\le C\mathsf t^2\mathsf d_y^2$. Hence $\int\dist(D\mathsf vE(y)^{-1},\SO(2))^2\le C\mathsf t^2(\mathsf d_y^2+\varrho^2\mathsf t^2)$ over this disc, and the rigidity theorem gives $R_y\in\SO(2)$ with
\[
 \mathsf t^{-2}\int_{B(y,2\mathsf t)}|D\mathsf v-R_yE(y)|^2\le C(\mathsf d_y^2+\varrho^2\mathsf t^2),\qquad\mathsf t^{-2}\int_{B(y,2\mathsf t)}|D\zeta_y-D\mathsf v|\le C\mathsf d_y^2 .
\]
So the mollified field $\mathsf F=\varphi_{\mathsf t}*D\zeta_y$ satisfies \eqref{eq:p2-Fest}, because $\mathsf d_y^2\le\mathsf d_y$. Define $\mathsf N$, $\mathsf W$, $R$, $\mathsf S$, $\mathsf Y_L$ and $V$ as in that proof. A square of $\mathsf N$ has a defect of $T_N$ within $C\mathsf t$, or it lies within $20\mathsf t$ of a face with $r_{\mathsf T}\ge L$, or it contains a clean point with $\mathsf d_y>c_1$. By \eqref{eq:p2-nb5} and \eqref{eq:p2-nb7} the number of these squares is at most
\[
 C\Big(\frac{\hat\kappa}\eps+\frac{\eps\,\mathsf m_L}{\mathsf t^2}+\frac{\eps\sqrt L\,\mathsf m_L+\eps^4\varrho^2}{\mathsf t^2}\Big),\qquad\hat\kappa=\eps\,\#\{\text{defects of $T_N$ in }\mathsf q_7\}\to0 .
\]
The flux identity holds on $\mathsf W$ as before, so that in the place of \eqref{eq:p2-muL}
\[
 |\mu|(\mathsf q_5)\le C\Big(\mathsf t^{-1}\int\mathsf d_y^2\,\dd y+\varrho+\mathsf t\,\#\{\text{squares of }\mathsf N\}\Big)\le C\Big(\frac{\mathsf m_L}{\sqrt L}+L\hat\kappa+\varrho\Big)
\]
for small $\eps$. For fixed $r$ and $L$ and $N\to\infty$ again $V\to0$ in $L^2(\mathsf q_5)$ and $|\mathsf N|\to0$. Moreover $\mathsf Y_L-\mathsf Y_{\rm obs}\to0$ in measure, where $\mathsf Y_{\rm obs}$ belongs to $X'$: by \eqref{eq:p2-Fest} and the two integral bounds, $D\zeta_y$ is within any fixed distance of $\mathsf F$ outside a set whose area is at most a constant times \eqref{eq:p2-nb7} plus $\varrho^2\mathsf t^2$, and by Step~4 all points outside a set of area $O(\mathsf a)$ in $M$ belong to regular faces that $T_N$ and $T'$ have in common. So, along a subsequence for which $m_L$ converges weakly to a measure $\bar m_L$ for every integer $L$,
\[
 \int_{J_U\cap B(x_0,r)}\dG(U^-,U^+)\,\dd\HH^1\le C\Big(\frac{\bar m_L(\overline B(x_0,Cr))}{\sqrt L}+r^3\Big)
\]
for $\overline B(x_0,Cr)\subset D'$. Covering a compact subset $K$ of $D'$ by such balls with bounded overlap we get $\int_{J_U\cap K}\dG\,\dd\HH^1\le C(C_2L^{-1/2}+r)$. Let $r\to0$ and then $L\to\infty$.

\emph{Step 7: the number of defects.} There is $c_2>0$ such that for large $N$ at least $4c_2\mathsf H$ vertices of $T_N$ in a certain open set $D''$ with compact closure in $V$ do not have six neighbours. For otherwise there would be a sequence as in Step~6, by \cref{thm:p2-orientation} for the sets $X'$, for which $J_U\cap D''$ has length zero, in contradiction to \cref{lem:p2-loop} on a disc in $D''\cap\{K\ne0\}$, as in the proof of \cref{prop:p2-bothsigns}. Let $\psi$ be a Lipschitz function with $0\le\psi\le1$, $\psi=1$ on $D''$ and support in $V$, and let $k_i$ be the number of the faces of $T_N$ at $x_i$. The identity of \cref{lem:p2-charge} holds for $T_N$. In its first sum the regular faces contribute at most $C\sqrt{\mathsf H}$, as there, by \eqref{eq:p2-nb4}; for an irregular face $|\psi_i-\psi_{\mathsf T}|\le C\mathsf a\,r_{\mathsf T}$, and by \eqref{eq:p2-nb3} and \eqref{eq:p2-nb4} these faces contribute at most $C\mathsf a\big(\mathsf H+\sum_{t\le C\sqrt{\mathsf H}}t(\mathsf Ht^{-1/2}+1)\big)\le C\mathsf H^{1/4}$. Hence
\begin{equation}\label{eq:p2-nb8}
 \Big|\sum_i(6-k_i)\,\psi(x_i)\Big|\le C\sqrt{\mathsf H} .
\end{equation}
Let $A_-$ and $A_+$ be the sets of the sites in $V$ with $k_i<6$ and with $k_i>6$. Always $k_i\ge3$. So the defects in $D''$ number at most
\[
 \#A_-+\sum_{A_+}(k_i-6)\psi(x_i)\le\#A_-+\sum_{A_-}(6-k_i)\psi(x_i)+C\sqrt{\mathsf H}\le4\,\#A_-+C\sqrt{\mathsf H},
\]
and $\#A_-\ge\frac12c_2\mathsf H$. In the same way they number at most $\#A_++\sum_{A_-}(6-k_i)\psi(x_i)\le\sum_{A_+}k_i+C\sqrt{\mathsf H}$. To conclude that $\#A_+\ge c\mathsf H$ we show that for every set $A$ of sites and every $t_1\ge8$
\begin{equation}\label{eq:p2-nb9}
 \sum_{x_i\in A}k_i\ \le\ C_{t_1}\Big(\#A+\sqrt{\mathsf H\,\#A}\Big)+C\,\frac{\mathsf H}{\sqrt{t_1}}+C\log\mathsf H .
\end{equation}
The edges that belong to a face with $r_{\mathsf T}\ge t_1$ are taken into account by the last two terms, by \eqref{eq:p2-nb3}. The other edges are not longer than $2t_1$. Divide $M_{\mathsf H}$ into sets of diameter less than $\frac15$ such that at most $C_{t_1}$ of them meet a disc of radius $3t_1$. Let $a_{\mathsf b}$ and $m_{\mathsf b}$ be the numbers of the points of $A$ and of $X_N$ in the set $\mathsf b$. For two sets $\mathsf b$, $\mathsf b'$ within the distance $2t_1$ the edges between $A\cap\mathsf b$ and $X_N\cap\mathsf b'$ belong to a planar graph with at most $a_{\mathsf b}+m_{\mathsf b'}$ vertices; so there are at most $3(a_{\mathsf b}+m_{\mathsf b'})$ of them. Let $\mathcal B$ be the family of the sets $\mathsf b'$ within the distance $2t_1$ of a set $\mathsf b$ with $a_{\mathsf b}\ge1$; it has at most $C_{t_1}\#A$ members. The edges in question number at most $C_{t_1}(\#A+\sum_{\mathcal B}m_{\mathsf b'})$, and by the inequality of Cauchy and Schwarz and Step~1
\[
 \Big(\sum_{\mathcal B}m_{\mathsf b'}\Big)^2\le\#\mathcal B\,\Big(\sum_{\mathcal B}m_{\mathsf b'}+C\mathsf H\Big),\qquad\sum_{\mathcal B}m_{\mathsf b'}\le\#\mathcal B+\sqrt{C\mathsf H\,\#\mathcal B}.
\]
This proves \eqref{eq:p2-nb9}. Choose $t_1$ with $C\,t_1^{-1/2}\le c_2$. Since $\sum_{A_+}k_i\ge4c_2\mathsf H-C\sqrt{\mathsf H}$, it follows that $\#A_+\ge c\mathsf H$ for large $N$.

\emph{Step 8: conclusion.} Let $x\in X_N\setminus\mathsf Z$. The points of the Voronoi cell of $x$ for $X_N$ have a distance of at most $4$ from $x$: otherwise the cell, being star-shaped, would contain a point with a distance slightly larger than $4$ from $x$, and this point has a point of $X'$ within $4$, which belongs to $X_N$. So this cell is also the cell of $x$ for $X'$, and the Delaunay polygons at $x$ are the same for both sets. If all of them are triangles and all faces of $T'$ at $x$ are regular, $x$ has six neighbours in $T_N$ and its cell has six sides, by \cref{lem:p2-regular}(c). As in Step~4 this fails for at most $CS'\le C\mathsf H$ of these sites. With $\#\mathsf Z\le C\mathsf H$ we get (b) and the upper bounds in (a). The lower bounds in (a) for the vertices of $T_N$ are proved in Step~7. The number of the sides of a cell is at most the number of the neighbours of the site, since sites whose cells have an arc in common are joined by an edge; so the lower bound for the cells follows from $\#A_-\ge\frac12c_2\mathsf H$.

(c) \Cref{prop:p2-shape} applies to $X'$. The outcome of the test at a site of $X_N\cap X'$ can be different for the two sets only if a modified point lies within $1.1$ of the site. As $X'$ is separated, this concerns at most $C\mathsf H$ sites. So the number of the sites of $X_N$ in $V$ that fail the test is at least the lower bound for $X'$ minus $C\mathsf H$. If $\eta_1$ is small, the lower bound is at least $2C\mathsf H$ for $\eta\le\eta_1$ and large $N$.
\end{proof}
\noindent So already an energy of the order of the ground states forces defects of both signs and distorted neighbourhoods in every curved region, whatever the arrangement. The energy enters the proof in Step~1 only, and the metric only through bounds for finitely many derivatives and through the curvature of its limit. So the three assertions hold more generally, with lengths, cells, triangulations and the shape test formed in metrics $h_N=\varrho_Ng$ as in \cref{prop:p2-metrics}, for all sets of $N$ points that can be changed into sets with fixed spacing bounds and with strain at most $C_0\mathsf H$ by deleting and inserting at most $C_0\mathsf H$ points, and that have at most $C_0\mathsf H$ pairs at a distance below a fixed multiple of the contact length.
\checked{In \cite[Sect.~G.8]{OKP} the statement is made for a set that differs by $O(\mathsf H)$ points from a net with strain $O(\mathsf H)$ and that has $O(\mathsf H)$ close pairs; the proof above uses only this. The estimate \eqref{eq:p2-nb3} and its derivation are those of the source. Supplied here are the elementary charts of irregular faces, which avoid the barycentric interpolation of thin triangles, the quantitative form \eqref{eq:p2-nb9} of the remark in the source that few sites have few edges, and the reduction of Step~6 to the proof of \cref{prop:p2-straindefect}.}

\section{Consequences and register of this part}\label{sec:p2-register}
\subsection{Scaling and nearly flat surfaces}
For $\mu>0$ let $\mu M$ be the surface $M$ with the metric $\mu^2g$. It has the same connection, the same class $\mathcal U$ and the same angles of the jumps as $M$, lengths are multiplied by $\mu$, and $G_\Phi$ is the same function. So
\begin{equation}\label{eq:p2-scaling}
 \mathfrak c_{\mu M}(\Phi)=\mu\,\mathfrak c_M(\Phi):
\end{equation}
the coefficient is a length. In contact units the excess energy of a ground state is that of an interface of the length $\mathfrak c_M(\Phi)$ with unit tension, although the interfaces that carry it have infinite total length if $M$ is not flat (\cref{thm:p2-curv}(3)).
\begin{corollary}[Nearly flat tori \stR, given \textup{(GM)}]\label{cor:p2-nearflat}
Assume \textup{(GM)}, and let $\Phi$ satisfy \eqref{eq:p2-profile} and \eqref{eq:p2-p} with $p>3$. Let $g_0$ be a flat metric on the torus, $u$ a smooth function that is not constant, and $M_\delta$ the torus with the metric $e^{2\delta u}g_0$. There are constants $0<c\le C$ and $\delta_0>0$, depending on $\Phi$, $g_0$ and $u$, such that
\[
 c\,\delta\log\frac1\delta\ \le\ \mathfrak c_{M_\delta}(\Phi)\ \le\ C\,\delta\log\frac1\delta\qquad(0<\delta\le\delta_0).
\]
\end{corollary}
\begin{proof}
By \cref{thm:p2-main} and \cref{thm:p2-cutoff}(5), $\mathfrak c_{M_\delta}(\Phi)$ lies between two positive multiples, which depend on $\Phi$ only, of the infimum over $U\in\mathcal U(M_\delta)$ of $\int_{J_U}\omega_2(\dG(U^-,U^+))\,\dd\HH^1$. The curvature of $M_\delta$ is $K_\delta=-\delta e^{-2\delta u}\Delta_0u$.

\emph{Lower bound.} A harmonic function on a closed surface is constant; so there are a point and a radius $r>0$ such that $\Delta_0u$ has one sign and $|\Delta_0u|\ge2k_0>0$ on the disc of radius $3r$ about it, and we may take $3r$ below the injectivity radii of all $M_\delta$, $\delta\le1$. For small $\delta$ the geodesic disc $D$ of $M_\delta$ with this centre and the radius $r$ satisfies the hypotheses of \cref{prop:p2-locallaw} with $k_-=k_0\delta$ and $k_+=C\delta$. Its constants are absolute, and the infimum is at least $c\,k_0\delta r^3\log(1/(k_0\delta r^2))$.

\emph{Upper bound.} Cut the torus along finitely many straight segments into sets $E_i$, each contained in an open square $Q_i$ in orthonormal coordinates of $g_0$, of a side so small that \cref{lem:dyadic} applies on $Q_i$ for all $\delta\le\delta_0$. The curvature matrix is $O(\delta)$. Start the construction of that lemma on every $Q_i$ with the same class $\mathsf b$, expressed in the frame $e^{-\delta u}\partial_j$. The field obtained on $Q_i$ costs at most $C\sum_k2^k\omega_2(C\delta4^{-k})\le C\omega_2(\delta)$. In this frame the connection form is $O(\delta)$, and the values and traces of the field arise from $\mathsf b$ by parallel transport along paths of bounded length; so they are within $C\delta$ of $\mathsf b$. Glue the restrictions to the sets $E_i$ by \cref{lem:glue}. On the segments the jumps are at most $C\delta$, and they cost at most $C\omega_2(C\delta)$.
\end{proof}
\noindent This is \cite[Cor.~10.2]{OKP}, stated there for the inverse powers. The coefficient is not differentiable in the amplitude of the curvature at the flat torus. The same holds for the screened energies of \cref{sec:p2-cube,sec:p2-below}, with the same proof.

\subsection{Defects}
\begin{proposition}[Few defects are expensive \stR, given \textup{(GM)}]\label{prop:p2-fewdefects}
Assume \textup{(GM)} and let $\Phi$ be as in \cref{thm:p2-main}. Let $X_N$ be sets of exactly $N$ points with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, and let $V$ be an open set that meets $\{K\ne0\}$. If the number of the defects of $X_N$ in $V$ is $o(\sqrt N)$, then $(E_N(X_N)-NZ^\triangle_\Phi)/\mathsf H\to\infty$.
\end{proposition}
\begin{proof}
If $S(X_N)\le C_0\mathsf H$ along a subsequence, \cref{prop:p2-bothsigns} gives at least $c\mathsf H$ defects in $V$ along it, a contradiction. So $S(X_N)/\mathsf H\to\infty$, and \cref{prop:p2-strain} applies.
\end{proof}
\begin{proposition}[Crystals without defects \stR; the second assertion given \textup{(GM)}]\label{prop:p2-nodefects}
Let $V$ be an open set that meets $\{K\ne0\}$. There are $c>0$ and $N_0$, depending on $M$, $V$, $q$ and $Q$, with the following property. If a set $X$ of exactly $N\ge N_0$ points, with separation at least $q\mathsf a$ and covering radius at most $Q\mathsf a$, has a Delaunay triangulation without defects in $V$, then the strain of this triangulation is at least $cN$. If \textup{(GM)} holds and $\Phi$ is as in \cref{thm:p2-main}, there is $c'>0$, depending also on $\Phi$, with $E_N(X)-NZ^\triangle_\Phi\ge c'N$ for all such sets with large $N$.
\end{proposition}
\begin{proof}
The second assertion follows from the first and \cref{prop:p2-strain}. Suppose that the first is false: there are such sets $X_n$ with $N_n\to\infty$ and $S(X_n)/N_n\to0$. Let $B$ be a small geodesic ball with $\overline B\subset V$ and $K\ne0$ on $\overline B$, with normal coordinates and $E=g^{1/2}$. By \cref{lem:p2-develop}(a) there are developments $\delta_n$ of the triangulations on $B$. Let $\zeta_n=\mathsf a_n\delta_n+\mathrm{const}$, with $\zeta_n=0$ at the centre, and $A_n=D\zeta_n\,E^{-1}$. As the faces are uniformly shape regular, these matrices are bounded; and by the last statement of that lemma, since each edge belongs to two faces of area at most $C\mathsf a_n^2$,
\[
 \int_B\dist(A_n,\SO(2))^2\,\dd A\le C\mathsf a_n^2\big(S(X_n)+N_n\mathsf H_n^{-4}\big)\longrightarrow0 .
\]
Along a subsequence $\zeta_n\to\zeta$ uniformly, with a Lipschitz map $\zeta$, and $A_n\rightharpoonup\mathsf A=D\zeta\,E^{-1}$ weakly in $L^2(B)$. Now $|A_n|^2\to2$ and $\det A_n\to1$ in $L^1(B)$. By the lower semicontinuity of the norm on every measurable subset of $B$, $|\mathsf A|^2\le2$ almost everywhere. The determinants of $D\zeta_n$ converge to $\det D\zeta$ in the sense of distributions, because $\det D\zeta=\partial_1(\zeta^1\partial_2\zeta^2)-\partial_2(\zeta^1\partial_1\zeta^2)$; so $\det\mathsf A=1$ almost everywhere. Hence
\[
 0\le(\mathsf A_{11}-\mathsf A_{22})^2+(\mathsf A_{12}+\mathsf A_{21})^2=|\mathsf A|^2-2\det\mathsf A\le0 ,
\]
and $\mathsf A(y)\in\SO(2)$ for almost every $y$. Let $w$ be a complex isothermal coordinate near the centre, with the orientation of $M$ and $g=e^{2\varphi}|\dd w|^2$. The Lipschitz map $\zeta$ satisfies the Cauchy--Riemann equations almost everywhere; so it is a holomorphic function of $w$, and $|\zeta'(w)|=e^{\varphi}$. Thus $\varphi=\log|\zeta'|$ is harmonic, and $K=-e^{-2\varphi}\Delta\varphi=0$, which contradicts the choice of $B$.
\end{proof}
\noindent So on a curved surface a crystal cannot avoid the defects. With fewer than order $\sqrt N$ of them in some curved region it pays more than the order of energy of the ground states, and without defects there it pays an energy of the order $N$. The next statement extends \cref{cor:p2-defects} to all the energies of \cref{thm:p2-chord}. For $2<s<\frac52$ the strain of the minimisers is of order $\mathsf H$ in the metric $\varrho_{\mathsf H}g$ and, in general, not in $g$; but the defects may be counted in the triangulations of either metric.
\begin{proposition}[Defects seen from a conformal metric \stR]\label{prop:p2-confdefects}
Let $\varrho_N\in\mathfrak R$ converge to one in $C^k(M)$ for every $k$, and $h_N=\varrho_Ng$. Let $X_N\subset M$ be sets of exactly $N$ points with fixed spacing bounds whose strain in the metric $\mathsf H^2h_N$ is at most $C_0\mathsf H$, and let $T_N$ be Delaunay triangulations of $X_N$ in the metric $g$. In every open set $V$ that meets $\{K\ne0\}$ the number of the vertices of $T_N$ with fewer than six neighbours and the number of those with more than six lie between $c\mathsf H$ and $C\mathsf H$ for large $N$. The same holds for Delaunay triangulations of $X_N$ in the metrics $h_N$.
\end{proposition}
\begin{proof}
Let $T_N'$ be Delaunay triangulations in the metric $\mathsf H^2h_N$, let $\ell'$ be the distance of this metric, $S'\le C_0\mathsf H$ the strain of $T'_N$, and $\hat S=\sum_{e\in T_N}(\ell'_e-1)^2$. By \cref{lem:p2-twotri} $\hat S\le CS'\le C\mathsf H$, and the corresponding local bounds hold.

\emph{Number of the defects.} By \cref{prop:p2-mesh}(c),(d) for the metric $g$ and since $\ell'_e=\varrho_N(x)^{1/2}\ell_e(1+O(\mathsf H^{-1}))$ for an edge $e$ of a face and a point $x$ of this face, the angles of a face of $T_N$ differ from $\frac\pi3$ by at most $C(\sum_{e\subset\partial\mathsf T}|\ell'_e-1|+\mathsf H^{-1})$. So a site all of whose faces have edges with $|\ell_e'-1|\le\frac1{100}$ has six faces, and as in \cref{lem:p2-regular} the number of the defects of $T_N$ in a set $B$ is at most $C$ times the part of $\hat S$ in a neighbourhood of radius $C\mathsf a$ of $B$.

\emph{Orientation and defects.} By the paragraph \emph{Orientations} of the proof of \cref{prop:p2-metrics}, which does not use \textup{(GM)}, along a subsequence the microscopic orientations of $X_N$ for $h_N$ converge in $L^1(M)$ to a field $U\in\mathcal U$. The proof of \cref{prop:p2-straindefect} applies to the triangulations $T_N$ and the metrics $h_N$, as follows. The developments are those of $T_N$ for the metric $g$ (\cref{def:p2-develop}). The charts are normal coordinates of $h_N$ with the coframe $E_N=h_N^{1/2}$. On a face $\mathsf T$ the differential of a development is within
\[
 \mathsf d=C_0\Big(\sum_{e\subset\partial\mathsf T}|\ell'_e-1|+\mathsf H^{-1}\Big)
\]
of the isometries for the metric $\mathsf H^2h_N$, by \cref{prop:p2-mesh}(d) and the relation between $\ell_e$ and $\ell_e'$. With $\mathsf H^{-1}=\eps r$ the bound \eqref{eq:p2-dint} becomes $\int_{\mathsf q_9}\mathsf d^2\le C(\eps\mathsf m+\eps^2r^2)$, where $\mathsf m$ is formed with $\hat S$; the additional term contributes at most $C\eps r^2/L$ to \eqref{eq:p2-muL}, and nothing else changes. The microscopic orientations computed from $T_N$ and from $T_N'$ have the same limit by \cref{lem:p2-twotri}. So for the weak limits $\hat\sigma$ of $\mathsf a\sum_{e\in T_N}(\ell'_e-1)^2\delta_{\mathsf c_e}$ and $\kappa$ of the defect measures of $T_N$
\[
 \int_{J_U\cap V}\dG(U^-,U^+)\,\dd\HH^1\le C\sqrt{\hat\sigma(\overline V)\,\kappa(\overline V)} .
\]

\emph{Conclusion.} As in the proof of \cref{prop:p2-bothsigns}, with \cref{lem:p2-loop} on a disc $\overline D\subset V$, the number of the defects of $T_N$ in $V$, and in smaller open sets that contain $\overline D$, is at least a multiple of $\mathsf H$ for large $N$. \Cref{lem:p2-charge} holds for $T_N$ and the metric $g$, with the strain $S_N$ of $T_N$ in the metric $\mathsf H^2g$, and
\[
 S_N\le2\hat S+CN\sup_M|\varrho_N-1|^2+C,\qquad\text{so that}\qquad\sqrt{S_N+1}=o(\mathsf H).
\]
So the weighted sums of the positive and of the negative charges in $V$ differ by $o(\mathsf H)$, and the proof of \cref{prop:p2-bothsigns} ends as before.

\emph{The triangulations $T_N'$.} For these the proofs of \cref{prop:p2-straindefect}, \cref{lem:p2-charge} and \cref{prop:p2-bothsigns} apply with the metrics $h_N$, for which all constants are common (see the paragraph \emph{Quantitative statements} of the proof of \cref{prop:p2-metrics}), and with the limits of the orientations just used; no comparison of two triangulations is needed.
\end{proof}
\begin{corollary}[Defects for every exponent above two \stR, given \textup{(GM)}]\label{cor:p2-defectsall}
Assume \textup{(GM)}. Let $X_N$ be minimisers for $\Phi(t)=t^{-s}$, with the chord distance and $s>2$, or with the intrinsic distance and $s\ge3$. The conclusion of \cref{cor:p2-defects} holds: in every open set that meets $\{K\ne0\}$ each of the two kinds of defects has a number between two positive multiples of $\sqrt N$.
\end{corollary}
\begin{proof}
For $s>3$ this is \cref{cor:p2-defects}. For $s=3$ the minimisers satisfy $S\le C\mathsf H$ by the proof of \cref{thm:p2-cube}; apply \cref{prop:p2-bothsigns}. For $2<s<3$ their strain in the metric $\mathsf H^2\varrho_{\mathsf H}g$ is at most $C\mathsf H$ by the proof of \cref{thm:p2-below}; apply \cref{prop:p2-confdefects} with $\varrho_N=\varrho_{\mathsf H}$.
\end{proof}

\subsection{What the formula says and what it does not say}
\emph{Screening.} The functional $\int_{J_U}G_\Phi\,\dd\HH^1$ is local: it contains no elastic term and no interaction between interfaces at a distance. A crystal without defects in a curved region has a strain and an excess of order $N$ (\cref{prop:p2-nodefects}). The interfaces remove this energy to leading order, and what remains is their own energy, of order $\sqrt N$. \emph{Density of the interfaces.} By \cref{thm:p2-curv}(3) the jump set of every field in $\mathcal U$ meets every open set in which $K$ does not vanish identically, has infinite length there, and the length $\ell(t)$ of its part with jumps above $t$ satisfies $\limsup_{t\to0}\sqrt t\,\ell(t)>0$; for the hierarchical field of \cref{lem:dyadic} $\ell(t)\le Ct^{-1/2}$. In particular the limit of the ground states of a sphere is not a finite network of grain boundaries.

\emph{Finite numbers of particles.} In the construction of \cref{sec:p2-recovery} an interface of angle $\theta$ is a row of dislocations at the distance $\mathsf a/\theta$, and squares of side $\mathsf v$ on a surface of curvature $K$ have a misorientation of order $|K|\mathsf v^2$; so a side holds at least one dislocation only if $\mathsf v$ is larger than about $(\mathsf a/|K|)^{1/3}$. The source draws from this the heuristic conclusion that the hierarchy of a ground state stops at grains of this size \cite[Sect.~10.1]{OKP}. This is not proved there or here.

\emph{Not claimed.} The theorems determine the coefficient of the excess by two minimisations, the strip problem and the orientation problem. They give neither of the two values. Nothing is asserted on the limit of $G_\Phi(A,B,\nu)/\omega_2(\dG(A,B))$ for small angles, on the uniqueness or the symmetry of the minimising field, on the size of the error $o(\mathsf H)$, on the inverse square and slower interactions, on the intrinsic distance for $s<3$, and on surfaces with boundary. The numbers that the source quotes for the sphere at $s=3$ from numerical searches of other authors, about $-0.22$ and $-0.2349$ for the coefficient of $N^2$, are compatible with \cref{cor:p2-bulk}(b), which says that the coefficient is larger than $-\frac14$; they enter no proof.

\subsection{Register}\label{sec:p2-table}
\emph{The external hypothesis.} \textup{(GM)} is used in \cref{lem:p2-periodic}, in \cref{lem:p2-moments,prop:p2-L7,lem:p2-equi} and in \cref{prop:p2-positivity}, and nowhere else directly. Every statement that depends on it says so in its heading, except the last assertion of \cref{lem:p2-tailperiodic}, which contains the hypothesis. Independent of it are the geometry of the triangulations and the orientation theorem (\cref{sec:p2-geometry,sec:p2-orientation}), hence \cref{thm:p2-curv}(2),(3); the strict estimate for steep Gaussians (\cref{prop:p2-L14}); the construction of small-angle joins and the upper bound $G_\Phi\le C\omega_2$ (\cref{lem:p2-join,prop:p2-upperlaw}); the estimates for kernels without a sign, for the filtered density and for the tail (\cref{lem:p2-signed,lem:p2-lowpass,lem:p2-gausstail}), hence part (3) of \cref{thm:p2-cutoff}; and the identity \eqref{eq:p2-identity}.

\emph{What is used from Part~VI.} Besides \textup{(GM)} the part uses textbook theorems, the rigidity theorem of \cite{FJM}, and the following results and arguments of Part~VI: \cref{thm:p3-coframe}, with \cref{prop:p3-localA} for its extension in the proof of \cref{prop:p2-metrics}; \cref{lem:p3-splitting}(b) and Steps~2 and~3 of the proof of \cref{prop:p3-measured}, in the proof of \cref{prop:p2-measured}; the proof of \cref{lem:p3-gridfield}, in the proof of \cref{lem:p2-gridfield}; the proof of \eqref{eq:p3-diffeoI}, for \eqref{eq:p2-diffeoI}; and \cref{lem:p3-rounding}, the inequality \eqref{eq:p3-log-sum}, and Steps~1 and~5 of the proof of \cref{prop:p3-lower}, in \cref{sec:p2-lower}. Two of these statements are given \cref{thm:p3-W}, but the steps that are used here are not: they concern functions of bounded variation, the coarea formula and a gauge with the properties of \cref{prop:p2-G}. So no result of this part depends on the statements \textup{(K1)--(K6)} on sphere packings or on \cref{thm:p3-W}.

\emph{Concordance.} The following table lists the numbered statements of the main text of the planar paper and of its appendices, and their counterparts. The lettered parts of that paper contain the detailed proofs; the table in \cref{sec:p2-plan} says where they are treated, and the last rows below list the results of these parts that have no counterpart in the main text of the paper.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.35\linewidth}>{\raggedright\arraybackslash}p{.61\linewidth}@{}}
\toprule
in \cite{OKP} & here\\\midrule
Thm.~1, Thm.~2, Thm.~3, Cor.~4, Thm.~5 & \cref{thm:p2-main}, \cref{thm:p2-RS}, \cref{thm:p2-curv}, \cref{cor:p2-defects}, \cref{thm:p2-chord}\\
Prop.~2.3 & \cref{prop:p2-G}\\
Lemma~4.1, 4.2; Prop.~4.3, Cor.~4.4 & \cref{lem:p2-periodic}, \cref{lem:p2-novariation}; \cref{prop:p2-strain}, \cref{cor:p2-strain}\\
Thm.~5.1, Prop.~5.2 & \cref{thm:p2-orientation}, \cref{prop:p2-rigidity}\\
Lemma~5.3, Prop.~5.4, 5.5 & \cref{lem:p2-loop}, \cref{prop:p2-locallaw}, \cref{prop:p2-scales}\\
Prop.~6.1, 6.2, Cor.~6.3 & \cref{prop:p2-positivity}, \cref{prop:p2-flattening}, \cref{cor:p2-energymeasure}\\
Prop.~6.4, Lemma~A.2 & \cref{lem:p2-surgery}, \cref{prop:p2-flat}\\
Thm.~7.1, Lemma~A.1 & \cref{thm:p2-lower}, Step~1 of its proof\\
Prop.~7.2; Prop.~7.3, Lemma~7.4, A.4 & \cref{lem:p2-localfields}; Steps~3--5 of the proof of \cref{thm:p2-lower}, with \cref{lem:p3-rounding}\\
Lemma~7.5 & \cref{lem:p2-stripest}, \cref{prop:p2-steps}\\
Thm.~8.1, Lemma~8.2, A.5, A.6 & \cref{thm:p2-recovery} with its spacing bounds, \cref{lem:p2-join}, \eqref{eq:p2-labelrow}\\
Prop.~9.1 & contained in \cref{thm:p2-main} and \cref{thm:p2-cube}\\
Thm.~9.2, Lemmas~B.1--B.8 & \cref{thm:p2-cutoff} and \cref{sec:p2-kernels,sec:p2-filter,sec:p2-cutstrips,sec:p2-tail}\\
Lemma~B.9 & not used in the source; contained in \cref{thm:p2-lower} and \cref{cor:p2-strain}\\
Prop.~9.3, Thm.~9.5, Lemma~C.2 & \cref{prop:p2-unscreened}, \cref{thm:p2-cube}, \cref{lem:p2-centred}\\
Thm.~9.7, Prop.~9.9, Cor.~9.6, 9.8 & \cref{thm:p2-below}, \cref{cor:p2-bulk}\\
Lemma~D.1, D.3, D.4 & \cref{lem:p2-finitepart}, \cref{prop:p2-identity}\\
Prop.~10.1, Cor.~10.2 & \cref{prop:p2-straindefect}, \cref{cor:p2-nearflat}\\
Sect.~10.2 to~10.4 (in the text) & \eqref{eq:p2-scaling}, \cref{prop:p2-fewdefects}, \cref{prop:p2-nodefects}, \cref{prop:p2-confdefects}, \cref{cor:p2-defectsall}\\
Thm.~E.1, Lemma~E.2, E.3 & \cref{prop:p2-metrics}, \cref{thm:p2-below}\\
Sect.~F.5, (F7) & \cref{prop:p2-gamma}, \cref{cor:p2-concentration}\\
Sect.~G.1: counts, (G1)--(G3) & \cref{prop:p2-bothsigns}, \cref{cor:p2-cells}; \cref{prop:p2-straindefect}, \cref{lem:p2-loop}; \cref{prop:p2-shape}\\
Sect.~G.8 & \cref{lem:p2-mesh2}, \cref{prop:p2-nobounds}\\
(M3) & \cref{cor:p2-energymeasure}, \cref{cor:p2-energystrain}\\
Sect.~O.1, O.8, O.9 & \cref{cor:p2-densities}; \cref{prop:existence}, \cref{prop:p2-locallaw}; \cref{prop:p2-scales}\\
\bottomrule
\end{tabular}
\end{center}

\emph{Where the proofs differ from the source.} The statements are those of the source. Several proofs are not, and we list the changes, because they are the places at which a reader who compares the two texts will find different arguments.
\begin{itemize}[nosep]
\item The orientation theorem and the quantitative rigidity are obtained from the theorem in space of Part~VI, applied to fields that do not depend on the third coordinate (\cref{lem:p2-product}). The source has a direct planar proof with holomorphic functions and a matching argument for the rotational cuts.
\item The weighted positivity is proved on the surface, by the charts of \cref{prop:p2-L7}, and not by comparison with the tangent plane; the comparison with the plane is needed only to first order (\cref{prop:p2-flattening}), on boxes of side $\mathsf a^{2/5}$ instead of $\mathsf a^{3/10}$. The redistribution of the energy on faces (Part~M of the source, Sections~M.4 to~M.7) is not used at all; the count of paths in the proof of \cref{prop:p2-L14} replaces it.
\item The lower semicontinuity at a step is reduced to the strip problem by a construction in the plane (\cref{lem:p2-stripest}), and not through a diagonal sequence on a torus.
\item In the recovery the number of the points is determined from the areas of the Voronoi cells and corrected in many leaves; the source uses a flux argument and one disc.
\item In \cref{sec:p2-long} the comparison of the tail on the surface is made directly for both distances.
\end{itemize}
The redistributed measure of Part~M of the source, with its formulas (M2), (M4) and (M12) to~(M18), is a device for the tail of the interaction and for the inequality (M3); it is not introduced here, because both are proved without it. With this exception all results of the planar paper have a counterpart in the table. All 151 pages of the paper were read for this edition, some of them in the extracted text only. How the proofs of this part were checked, and by whom, is said in \cref{sec:audit}.

\clearpage
\appendix
\part*{Appendices}

\section{Computations and reproducibility}\label{app:comp}
The proofs of Parts~I--III use a computer in three places only: the enumeration in \cref{prop:census}, and the two counts quoted in \cref{prop:valence,prop:five}, which merely confirm arguments given in the text. The proof of \cref{thm:closure} uses no computation. All other computations reported here are checks. They can fail and thereby expose an error; when they pass they prove nothing.

\subsection{Programs of this edition}
Seven programs accompany the manuscript, in the folder \texttt{verification}. The outputs are in the same folder: \texttt{verification\_log.txt} for the first four, \texttt{verification\_log\_closure.txt}, \texttt{verification\_log\_particle.txt} and \texttt{verification\_log\_planar.txt} for the others. They were written for this edition, independently of the programs of the source.
\begin{description}[leftmargin=1.5em,font=\normalfont\ttfamily]
\item[census.py] Exact integer arithmetic, no libraries. It reproduces the enumerations of \cref{sec:classification}:
\begin{itemize}
\item the $26$ vectors of $\cV$ give $240$ Gram matrices of linearly independent ordered triples;
\item there are $55\,341$ symmetric integer matrices with nondecreasing diagonal in $\{1,2,3\}$ and $|M_{ij}|\le\lfloor(d_id_j-1)^{1/2}\rfloor$. The number can be checked by hand: for the fifteen diagonals it is the product over the six pairs of $1,3,3,3,5,5$ for the pairs of types $(1,1),(1,2),(1,3),(2,2),(2,3),(3,3)$, and the sum of these products is $55\,341$;
\item $105$ of them satisfy (N1) and (N2): by diagonal, $1111{:}\,1$, $1222{:}\,8$, $1233{:}\,4$, $2222{:}\,80$, $2223{:}\,4$, $2233{:}\,4$, $2333{:}\,4$; the log lists these matrices with the total angles at their four rays;
\item exactly three satisfy (N3) as well: $M_{\mathsf a}$, $M_{\mathsf b}$, $M_{\mathsf c}$, with determinants $1,1,8$ and deficits $(3,3,3,3)$, $(3,6,6,6)$, $(3,6,4,4)$ in units of $\pi/6$. Condition (N3) is tested exactly: the three dihedral angles at a ray of type $d$ are the arguments of numbers $X+\sqrt{-d}\,Y$ with integers $X,Y$, their product is computed in $\Z[\sqrt{-d}]$, and the required total angle is a condition on the signs and the ratio of its two coordinates; floating point is used only to select the branch;
\item among all lists of five to eight rays of the six possible kinds (type, deficit), the conditions $\deg_v\ge1$ and \emph{fibre sum at most $\deg_v$} over each cone point leave only the list with deficits $(3,3,4,4,4)$, types $(1,1,3,3,3)$ and $\deg_v=6$;
\item $S_6$ has $15$ fixed-point-free involutions; $120$ ordered pairs of them have a product of cycle type $(3,3)$; these pairs generate transitive groups and form one class under simultaneous conjugation.
\end{itemize}
\item[holonomy.py] Floating point, with \textsf{numpy} and \textsf{scipy}. For a convex polytope in $\R^4$ given by its vertices it computes the facets and ridges, unfolds along a spanning tree of the facet adjacency graph, and generates the holonomy group of the regular part of the boundary from the remaining adjacencies. The polytope is declared compatible if the group is finite with all element orders in $\{1,2,3,4\}$; a finite subgroup of $\SO(3)$ with this property is cyclic of order at most four, dihedral of order $4$, $6$ or $8$, tetrahedral or octahedral, hence conjugate into $G_3$. It also computes all edge deficits. Results:
\begin{itemize}
\item \emph{Models.} The four-cube, the box $1\times2\times3\times5$, the right simplex and the prisms $T\times[0,L]$ for $L=0.37$ and $L=1/(2\sqrt2)$: the holonomy group has order $24$ with $9$, $8$ and $6$ elements of orders $2$, $3$ and $4$, that is, the full group $G_3$; the face numbers and deficits are those of \cref{prop:models}.
\item \emph{Controls}, none compatible (in each case the generated group has more than $200$ elements): the products of an equilateral triangle with an equilateral triangle, where every deficit is $2\pi/3$, and with a square; the product of a right isosceles triangle with a square; the regular simplex, the $16$-cell and the $24$-cell; the orthoscheme $\conv\{0,e_1,e_1+e_2,\dots\}$; the fundamental simplices of the affine Weyl groups of types $B_4$ and $A_4$, the latter with all deficits in $\{2\pi/3,\pi\}$; a sheared cube; $\conv\{\pm e_1,e_2,e_3,e_4\}$; the cube cut by $\sum x_i\le2$; prisms over a regular, a trirectangular and an orthoscheme tetrahedron, and over a stretched copy of $T$; a pyramid over a three-cube. The fundamental simplex of type $D_4$ is compatible; it is a right simplex.
\item \emph{All subpolytopes of the cube.} Under the $384$ symmetries of the four-cube its vertex set has $371$ orbits of subsets with at least five elements, of which $347$ span $\R^4$. Exactly two of the corresponding polytopes are compatible: a simplex with five vertices, which is the right simplex, and the cube.
\end{itemize}
\item[constants.py] Floating point. It checks: $\gamma=\pi-2\alpha$; the lengths, dihedral angles, volume $1/12$ and area $\sqrt2$ of $T$; the three volume ratios of \cref{prop:ratios}, with the maximum of the prism ratio at $L=0.353553$, value $0.0505897$; the constants $2.955987$ and $24.3242$ of \cref{ex:sphere}; the identity $\sum_k2^k\omega(q4^{-k})=q(2\log(e\pi/q)+2\log4)$; the first six shells $12,6,24,12,24,8$ of the face-centred cubic lattice; the pressure identity of \cref{lem:pressure} by finite differences; positivity of the second variation of the lattice energy under trace-free strains for $s=12,19,30,60$; the excess of the hexagonal close-packed row over the cubic one at equal density, $4.1\cdot10^{-4}$, $2.9\cdot10^{-5}$ and $4.3\cdot10^{-7}$ contact units for $s=12,20,30$; the equality of the numerical minimum of the six-point energy in the unit ball with $6t(4+t)$ for $s=1,4,12$ (\cref{thm:octa}); the coefficient $6\alpha_s$ on the unit three-sphere for $s=4,12$ (\cref{thm:probe}); the value $0.021523$ of the divergence in \cref{prop:shear}(c) for the lapse $1+0.05\,B'$ of the source; and, for the body $\conv\{(\cos t,\sin t,\lambda\cos2t,\lambda\sin2t)\}$ discussed in the source, the spherical area of the normal cone at a point of the curve: it tends to $2\pi$ as $\lambda\to0$ and to $\pi$ as $\lambda\to\infty$, it equals $3\pi/2$ at $\lambda=0.1385$ and $\pi$ at $\lambda=0.477$, and it is not monotone, with the minimum $2.761$ near $\lambda=1.38$.
\item[transport.py] Floating point, with \textsf{numpy}. It tests the statements of \cref{sec:closure}.
\begin{itemize}
\item \emph{\Cref{lem:spherical}(b).} For $395$ random pairs of closed curves on $\Sph^3$, with distances between $10^{-4}$ and $\frac14$ and perturbations oscillating up to forty times, the largest observed value of $|R_{n_1}(T)-R_{n_2}(T)|/(\eps(L_1+L_2))$ is $0.34$; the lemma asserts the bound $32$.
\item \emph{\Cref{lem:spherical}(a).} On the ellipsoid with semi-axes $1$, $1.3$, $1.7$, $0.8$ the holonomy angle of coordinate circles of radius $u$ was computed twice, from the Gauss image by \eqref{eq:spherical} and from the Christoffel symbols of the induced metric. The two values agree to eight digits, and their ratio to $\pi u^2k_1k_2$ is $1.0193$, $1.0047$, $1.0012$, $1.0003$ for $u=0.2$, $0.1$, $0.05$, $0.025$.
\item \emph{\Cref{cor:smoothpositive}(c).} For $\lambda=0.138$, $0.5$ and $2$ and a grid of chords: the vector $v(s,t)$ supports $K_\lambda$ exactly along the chord and is orthogonal to the chord and to both tangents; the Gram determinant of $X'(s)$, $X'(t)$, $X(t)-X(s)$ equals $16\lambda^2\sin^6\delta\,(4\sin^2\delta+16\lambda^2\sin^22\delta)$; the differential of the Gauss map has two nonzero singular values; and the shape operator of the ruled hypersurface, computed by finite differences, has one eigenvalue of size at most $10^{-6}$ and two positive ones.
\item \emph{\Cref{cor:smoothpositive}(d).} For $u=0.1$, $0.3$, $0.5$ the crossing values are $b_u=0.099937$, $0.298268$, $0.491587$, and the transport around the three great arcs is the rotation by $2\arcsin b_u=0.200209$, $0.605756$, $1.027822$. For $u=0.3$ the loops were also followed on smooth convex approximants of the product, the bodies $\{\eps\log\sum_i\exp(g_i/\eps)\le0\}$ with $g_0=\frac12(x_1^2+x_2^2-1)$ and the four linear functions of the square: for $\eps=0.02$, $0.01$, $0.005$, $0.0025$ the holonomy angle is $0.61343$, $0.60993$, $0.60792$, $0.60686$, approaching $0.605756$.
\end{itemize}
\item[closure.py] Floating point, with \textsf{numpy}. It tests the ingredients of the proof of \cref{thm:closure}, in twenty tests.
\begin{itemize}
\item \emph{\Cref{lem:p3-gauge}.} For $400$ random lines of slopes and random slopes at distance less than $0.95$ from them: the identities for the coframe, \eqref{eq:p3-gaugeid} with derivatives by finite differences, and \eqref{eq:p3-unfold}, all to rounding or to the accuracy of the differences; the connection of a line gauge vanishes on the line, and $|\Omega_l(q)|/\dist(q,l)$ is at most $1.408$ on the sample.
\item \emph{\Cref{thm:p3-flatchart}, Step~2, and \eqref{eq:weingarten}.} The function $f(y)=\max_t(q(t)\cdot y-3t^2)$, with a curve $q(t)$ of slopes that is not a line, has a Hessian of rank one. The frame transported along the slopes, $R'=R\,\Omega(q)[q']$, gives a coframe $R\,E(p)$ whose curl is at most $3.3\cdot10^{-9}$, and the second derivatives of the development are $c\,D^2f$ with $|c|^2=|p|^2/(1+|p|^2)$. At $2000$ random ridges the jump of the coframe is $c'\otimes\xi$, the quotient $|c'|/|\mathsf j|$ agrees with the formula in the proof of \cref{prop:flatsigma}, and it does not exceed the largest value of $|q|(1+|q|^2)^{-1/2}$ on the ridge; with the wrong side of the ridge it would be unbounded.
\item \emph{\Cref{prop:flatsigma}, Step~1.} On a cone over a circle and on a flat disc with a conical wall the function \eqref{eq:semiconcave} is convex; in the second example it is not convex without the term $D_1f$.
\item \emph{A line of rank three.} For the product of a line and a smoothed cone of slope $a=1.3$ the integral of $\sigma_2(D^2f)$ over a cross-section is $5.3092916=\pi a^2$, and that of $\sigma_2$ of the graph is $2.4522596$, the area $2\pi(1-(1+a^2)^{-1/2})$ of the normal region. Here the hypothesis of \cref{prop:flatsigma} fails, and so does its conclusion.
\end{itemize}
\item[particle.py] Floating point with \textsf{numpy}, and exact rational arithmetic for the lattice sum. It tests statements of Part~VI.
\begin{itemize}
\item \emph{\Cref{lem:p3-credit}.} The constants $\delta_{\rm oct}=0.7209029495$ and $\mathrm{pt}=0.0553736457$ and the three identities \eqref{eq:p3-ids}, to rounding. For the regular tetrahedron of edge $2$: volume, solid angle and $\frac14\mathsf G=\mathrm{pt}$. For the ideal quarter: $\mathsf G=0$, and at each vertex the solid angle divided by $3\delta_{\rm oct}$ equals the volume of the points nearest to that vertex, the latter also by sampling. The derivative of the compression in an edge length at the regular tetrahedron is $-0.33983691=-\frac{\sqrt2}3\delta_{\rm oct}$; on the box $1\le x_e\le1.05$ the largest derivative found is $-0.2949$, at a corner of the box (the largest value on $4000$ sampled points is $-0.3026$); it is below $-\frac{\sqrt2}6\delta_{\rm oct}=-0.1699$, and the bound of Step~4 of the proof holds with the factor $1.93$ to spare. For the two ideal stars: on $400\,000$ sampled directions the largest scalar product with a spoke is at least $0.7079$ and $0.7072$, the bound being $1/\sqrt2=0.7071$; the squared distances of the spokes are $1,2,3,4$ and $1,2,\frac83,3,\frac{11}3,4$; there are $24$ pairs at distance one and eight triangles, two at each spoke; the graph of these $24$ pairs stays connected when any two of its twelve vertices are removed, so it is $3$-connected, and no spoke lies in the closed cone over a triangle formed by three others. For a Barlow packing with a random stacking of nine layers: the squared distances below $3$ are $1,2,\frac83,3$; each inner site has twelve contacts and lies in eight unit tetrahedra; a pair at distance $\sqrt2$ has four common neighbours, which lie with the pair on a sphere of radius $1/\sqrt2$ containing no further site.
\item \emph{The weighted comparison} (\cref{sec:p3-W,sec:p3-W2,sec:p3-W3}). \Cref{lem:p3-stars}: two adjacent spokes of the cubic star have one common adjacent spoke; in the hexagonal star the three pairs $e_{2m},e_{2m+1}$ have two, namely $u_m^\pm$, the three pairs $e_{2m+1},e_{2m+2}$ none, and all others one; the cubic star has four hexagonal planes, which contain every adjacent pair, and the hexagonal star one; $\sum u\otimes u=4I$ for both; the four spokes adjacent to a spoke form a rectangle with the sides $1$ and $\sqrt2$, and the $48$ orthogonal maps that carry a spoke with its four neighbours onto such a set are signed permutations. \Cref{lem:p3-stargraph}: an exhaustive search finds exactly $48$ automorphisms of the graph of the cubic star, all induced by signed permutations. \Cref{lem:p3-model}: the rigidity matrices of the two model cells have the ranks $6$ and $12$; for $400$ random displacements of size $10^{-5}$ the volume differs from $V^0+\frac{3V^0}{\#\mathsf I}\sum_ed_e$ by at most $3.6\,\eps^2$ (tetrahedron) and $9.7\,\eps^2$ (octahedron, with the eight simplices through the mean), and the sum of the three diagonals from $3\sqrt2+\frac{\sqrt2}4\sum_ed_e$ by at most $18.3\,\eps^2$; the ideal shares add up to $v$ and the coefficient of a contact is $\frac v2$. \Cref{sec:p3-split}: $0\le p'\le1.875$ and $|p''|\le5.78$; for $s=19,30,60$ and $D\le64$ the bands are nonnegative up to rounding, have the stated supports, add up to $\chi W$, and $|W_D|+|W_D'|+|W_D''|\le1.5\cdot10^{-5}A_D$; \eqref{eq:p3-bandsum} holds for six exponents from $19$ to $160$. \Cref{lem:p3-cancel}: with the band functions and the lattice sum through radius $13$, $6k+6\sum_D\bar\alpha_D=2.2\cdot10^{-13}$ at $s=19$ and $3.7\cdot10^{-13}$ at $s=24$, against $s\,e_s=114.09$ and $144.02$. \Cref{lem:p3-patch}: the inequality of the greedy step for $\rho\ge2$; the basis of three spokes has the determinant $\frac1{\sqrt2}$, its inverse has the norm $\sqrt2$, and the coefficients of a unit vector have absolute sum at most $2.3453\le\sqrt6$; every nonzero $z\in L$ with $|z|\le13$ has a spoke $w$ with $|z-w|^2\le|z|^2-\sqrt2|z|+1$; the squared distances in $L$ are integers. \Cref{lem:p3-cells}: in a Barlow packing with random stacking the squared distances below $\frac{11}3$ are $1,2,\frac83,3$, the value $\frac83$ occurring only between aligned points two layers apart. \Cref{lem:p3-contact-remainder} on a grid of $s$, $\delta_0$ and $d$, with the smallest ratio $1.0557$.
\item \emph{\Cref{prop:p3-affine}.} The numerical constants of the proof: $e_{12}-6=0.065940$, $(100/99)^{14}(e_{12}-6)=0.075903<\frac7{36}$, and the sum $2.145379$ of the adverse coefficients. On $3276$ affine deformations with $\mathsf H\in\{10^{-2},5\cdot10^{-3},10^{-3}\}$ and seven exponents from $12$ to $30$: the pressure-corrected excess divided by $\frac s5\sum_ud_u^2$ is at least $15.56$, the upper bound holds, the excess divided by $s\mathsf H^2$ is at least $1.5468$ (the proposition asserts $\frac{17}{42}$), and $\sum_ud_u^2/\mathsf H^2$ ranges over $[0.4969,2]$, the proposition asserting $[\frac{12}{25},2]$.
\item \emph{Lattice sums} (\cref{sec:p3-finite}). The shells $12,6,24$ of $D_3$; the enclosure
\[
 1.19117384798913958797\le Z_{3,20}\le1.19117384798914114175
\]
by exact rational summation over $\|k\|_\infty\le10$ with the tail bound, the factor $2^{20/3}$ being evaluated to sixty digits; the hexagonal close packing has twelve contacts at unit density and its row exceeds the cubic one by $2.8888\cdot10^{-6}$ at $s=20$ and radius six.
\item \emph{The flux relation} in the proof of \cref{prop:p3-measured}. The largest coefficient of the residual quartic form divided by $\mathsf h^2$ is $0.5244$, $0.5122$, $0.5061$, $0.5031$ for $\mathsf h=0.1$, $0.05$, $0.025$, $0.0125$; the four values reported in the source are these multiplied by $0.8664$, $0.8662$, $0.8660$, $0.8661$, that is, by $\frac{\sqrt3}2$ to the digits given.
\item \emph{\Cref{cor:p3-vertex}.} At a vertex of the four-cube both sides equal $\frac\pi2(1,1,1,1)$; at the vertex $e_1$ of the right simplex the edge angles are $\frac\pi2,\pi,\pi,\pi$ and the two sides agree to $1.4\cdot10^{-11}$; for the product of two equilateral triangles, which is not compatible, they agree to $8.3\cdot10^{-14}$. The right-hand side is computed by quadrature over the spherical region of normals.
\item \emph{\Cref{lem:p3-link}(c).} At a vertex of the cube, $\sum\beta=2\pi$, $d=12$ and the link has area $2\pi$; at the vertex $e_1$ of the right simplex, $\sum\beta=\frac{7\pi}2$, $d=3$ and the link has area $1.570796326795$.
\item \emph{\Cref{ex:p3-torus-cancel}}, with $s=6$, $\gamma=\frac34$ and the displacement multiplied by $\eta=\frac1{10}$. The scaled excess of the undisplaced array is $-2.495$, $-1.341$, $-0.5750$, $-0.3192$ for $n=3,4,6,8$, of order $a^{s-4}$; the increase caused by the displacement, divided by $\eta^2a^{2\gamma-1}$, is $106.8$, $103.9$, $102.8$, $102.5$. The gradient of the interpolated displacement on the eight pieces of an octahedron is the matrix stated in the example.
\item \emph{\Cref{lem:p3-explicit}.} On $4000$ random directions the absolute sums of the coefficients that express $n^\top(\operatorname{sym}\nabla u)n$ through the edge variations are at most $2.9995$ on a tetrahedron and $3.0568$ on a piece of an octahedron, the lemma asserting $3$ and $\frac{31}3$; the formulas for the gradient on a piece of an octahedron hold on random displacements to rounding; and the arithmetic of the lemma, of the threshold \eqref{eq:p3-explicit-exponent} and of \cref{rem:p3-effective} was recomputed.
\item \emph{Constants.} $2\pi-5\arccos\frac13=7.35610^\circ$; $(4\pi^2/\sqrt{15})\log(4e)=24.32418$; the length $\pi\sqrt{15}/4$ and the holonomy angle $\frac\pi4$ of the circle of \cref{prop:p3-sphere}, and the normalisation of the Poincar\'e formula; the exponents of \cref{prop:p3-recovery} and of \cref{rem:p3-powers}; the coefficients $8$, $12\pi$, $16\pi$, $2\pi^2$ of \cref{lem:p3-steiner} for the unit four-cube.
\end{itemize}
\item[planar.py] Floating point with \textsf{numpy} and \textsf{scipy}. It tests statements of Part~VII. Periodic sums are computed by Ewald summation.
\begin{itemize}
\item \emph{Constants.} $Z^\triangle_s=6\,\zeta(\frac s2)L_{-3}(\frac s2)$ against direct and periodic summation; the first variation of the lattice sum (\cref{lem:p2-firstvar}); the Poisson formula for $\Theta(v)$; and $B_v=6ve^{-v}+O(ve^{-3v})$.
\item \emph{\Cref{prop:p2-L14}.} The two identities for the area $\mathsf h(t)$ of the lens, and the inequality \eqref{eq:p2-L14b} on $0.3\le t\le3$: it holds for $v=5,6,10,20$, and it fails for $v=4$, so the condition that $v$ be large is needed.
\item \emph{Strain coercivity} (\cref{prop:p2-periodicstrain}, \cref{prop:p2-L14}). On $44$ periodic arrangements of $60$ to $68$ sites, with thermal noise, vacancies, interstitials and quenched polycrystals, the sum of the local energies divided by the strain is at least $3.06$, $3.79$, $6.47$ and $13.55$ for $s=3$, $3.5$, $5$ and $8$; the strict estimate for steep Gaussians holds with the constants $3.95$, $4.71$ and $6.30$ at $v=6,8,12$.
\item \emph{\Cref{prop:p2-unscreened}.} For $s=3$ and bands of $9$, $17$, $33$ and $65$ rows the interactions of the window with the missing points, divided by the width $\mathsf W$ of the band, increase by $2.19$, $2.14$ and $2.08$ per unit of $\log\mathsf W$; the continuum value of this coefficient is $3/(2b_\triangle^2)=2$.
\item \emph{The sphere.} The finite-part potential $V_s[1]=-2\pi2^{2-s}/(s-2)$ and the reference correction $R_{\mathsf H}=-4\pi^2\mathsf H/b_\triangle^2$ at $s=3$ (\cref{lem:p2-finitepart}, \eqref{eq:p2-L2}), which is $-\frac14N^2$ in the unscaled energy. Energies found by numerical minimisation from five starting points for $N=32,72,132,212$ exceed the bulk terms of \cref{thm:p2-chord}: at $s=3$ the coefficient of $N^2$ beyond the lattice term is $-0.2388$, $-0.2379$, $-0.2366$, $-0.2334$, larger than $-\frac14$ as \cref{cor:p2-bulk} requires; and the excess divided by $\mathsf H^{s+1}$ is positive for $s=2.5$, $3$ and $5$. The minimisation is local, so these values are upper bounds for the minimal energies.
\end{itemize}
\end{description}
All checks pass. The programs ran under Python 3.13 with \textsf{numpy} 2.5 and \textsf{scipy} 1.18. The last test of \texttt{transport.py} illustrates \cref{thm:limitloop}: the surfaces have no uniform curvature bound, yet the holonomy of the loops converges to the angle of the completed Gauss image of the limit.

\subsection{Programs of the source}
The programs shipped with the source were run unchanged: \texttt{proofchecks.py}, \texttt{cells.py}, \texttt{independent.py}, \texttt{grams.py}, \texttt{printed\_grams.py} and \texttt{bridges.py} for the Unified edition, and \texttt{change.py}, \texttt{vi.py}, \texttt{vii.py} for the gravitational notes. All terminated without error and reproduced the outputs recorded with them; in particular two of them repeat the census above by different methods, with the same counts $240$, $55\,341$, $105$ and $3$.

\subsection{What was read}
\emph{The Unified edition} was read in full in its machine-readable form, the complete \TeX\ source of its front matter and technical chapters, together with the first thirteen pages of its typeset version. Its Sections~1--7 and 10--15 were worked through line by line for Part~VI. \emph{The planar paper} \cite{OKP}, its bundled supplement, was read in full, 151 pages: 86 pages in images of the typeset text, and pages 21--27, 44--51, 100--123 and 126--151 in the extracted text only, in which formulas are less reliable. Part~VII does not depend on the reading of a particular formula of these pages, because its proofs are written out independently. \emph{The three gravitational notes} were read in full. \emph{The external statements} \textup{(K1)--(K6)} and \textup{(GM)} were read at the places described in \cref{sec:p3-hales} and in \cref{sec:p2-GM}; their proofs were not examined. The statement \cite[Claim~4.9]{LP}, which the source uses, was read as well; it is not used here. Of the preprint \cite{Goel} a summary was read, made by machine from its first version, which gives its theorems, its Lemmas~2.1--2.4 and the construction of its Section~5; the other works named in \cref{sec:credits} are cited after the source documents.

The earlier editions and drafts contained in the source archive are superseded by the Unified edition. Their lists of numbered statements were compared with those of the Unified edition: the Integrated edition has the same statements, and one working draft is organised differently, with fifty-three numbered statements against thirty-four; the additional ones belong to the particle argument and to an earlier form of the closure argument. Of that draft the first part of the closure argument was read (\cref{rem:closure}(d)); otherwise these documents were not read. The archive refers to further documents of the programme (a synthesis edition, a physics edition, the notes \emph{Relativity I--V}, the manuscript \emph{From particles to convex polytopes}, and a research archive) which were not among the files supplied for this edition.

\section{Concordance with the Unified edition}\label{app:concordance}
\begin{center}\small
\begin{tabular}{@{}p{.36\linewidth}p{.58\linewidth}@{}}
\toprule
\textbf{Unified edition \cite{OKU}}&\textbf{This edition}\\
\midrule
(A.1) common frame property & \eqref{eq:PG}\\
(A.2) scaled excess $D_{d,s,N}$ & \eqref{eq:D}\\
(A.3) $\omega$, $J_\omega$, $\mathfrak F_d$ & \eqref{eq:omega}, \eqref{eq:F}, \cref{def:admissible}\\
(A.4) limit and comparison & Theorem B (B1); inputs \textup{(P$d$)}\\
(A.5) zeros on a fixed space & Theorem A(i) $=$ \cref{thm:criterion}; Theorem B (B1)\\
(A.6) local scale & Theorem A(iii) $=$ \cref{thm:local}; Theorem B (B2)\\
(A.7) four relaxed costs & \eqref{eq:Fbar}, \eqref{eq:relax}\\
(A.8) chain and comparison & Theorem B (B3)\\
(A.9) common zero set & Theorem A(iv),(v): polytopes, and necessary conditions for general bodies; Theorem B (B3) in general\\
(A.10) loop law & \eqref{eq:looplaw}, \cref{thm:loop}\\
(A.11) volume floor under smoothing & \cref{lem:areavol}, \cref{prop:recovery}\\
Theorem 1.1 & inputs \textup{(P3)}, \textup{(P3$'$)}; Theorem B; \cref{prop:p3-P3,prop:p3-P3prime}\\
Proposition 2.1; Theorem 3.1, Lemma 3.2, Proposition 3.3 & \cref{prop:p3-leading}; \cref{thm:p3-W,lem:p3-credit,prop:p3-window}\\
Theorems 4.1, 5.1; Proposition 5.2, Corollaries 5.3, 5.4 & \cref{thm:p3-coframe,thm:p3-plate}; \cref{prop:p3-gamma,cor:p3-lsc,cor:p3-allarrays}\\
Theorem 6.1, Proposition 6.2; Corollaries 7.1--7.3 & \cref{thm:p3-closure,thm:p3-polytope,prop:p3-recovery}; \cref{cor:p3-box,cor:p3-gap,cor:p3-unconstrained}\\
Theorem 8.1, Corollary 8.2 & \cref{thm:families}, \cref{prop:ratios}, \cref{cor:zeroset}\\
Lemma 9.1; Propositions 9.2, 9.5 & \cref{thm:loop}; \cref{prop:concave}; \cref{thm:criterion,thm:facet3}\\
Proposition 10.1, Corollary 10.2, Theorem 10.3, Corollary 10.4 & \cref{prop:p3-chord,cor:p3-c1,thm:p3-finite,cor:p3-round}\\
Theorem 11.1, Corollary 11.2, Proposition 11.3 & \cref{thm:p3-effective,cor:p3-periodic,prop:p3-affine}\\
Theorem 12.1, Lemma 12.2 & \cref{prop:p2-P2} (input \textup{(P2)}), \cref{lem:p2-GM}; Part~VII\\
Theorem 12.3 & \cref{thm:facet2}, \cref{cor:planar}, \cref{thm:p3-exactvol}\\
the planar paper (supplement) & Part~VII; concordance in \cref{sec:p2-table}\\
Theorem 13.1; Proposition 14.1 & Theorems A and B; \cref{prop:p3-twin}\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Notation}
The spacing is $h$ here and $a$ in the technical chapters of \cite{OKU}; the minimal energy is $\cM_{d,s}(M,N)$ here and $m_N$ there, in spacing units. The tension $\tau_{3,s}$ is the plate tension $\sigma_s$ there, and $\tau_{2,s}=b_\triangle^{(s+1)/2}G_s$ for the line tension $G_s$ of \cite{OKP}. The relaxed cost of Proposition~9.5 there is defined without a bound on the volume; $\Fbar_d$ here includes the floor $v_0$, as in (A.7). The planar gauge $t\log(e/t)$ of \cite{OKP} and $\omega$ are comparable on $(0,\pi/6]$, the range of misorientations for $d=2$.
\paragraph{Differences in content}
Theorem~A of \cite{OKU} is the conjunction of Theorem~A(i), (iii) and Theorem~B here, together with the classification. Theorem~A here is unconditional and contains, in addition, the loop law and the faceting theorems, for all convex bodies in $\R^3$ and in $\R^4$, as statements about the geometric cost alone; in \cite{OKU} the zero set on arbitrary convex bodies in $\R^4$ is part of the conditional statement (A.9). The loop law in the limit (\cref{sec:closure}) has no counterpart there. Parts~I--V do not use the following items of \cite{OKU}, which are treated in Part~VI: the variant of Theorem~12.3 with prescribed exact volume (\cref{thm:p3-exactvol}), the recovery by parallel bodies (Proposition~6.2 there, \cref{prop:p3-recovery}), the comparison of chord budgets (Proposition~10.1, \cref{prop:p3-chord}), the closure theorem for general finite groups (Theorem~10.3, \cref{thm:p3-finite}) and the sections on tests and experiments (\cref{sec:p3-tests,sec:p3-finite}). Concordances of the particle chapters with Part~VI and of the planar paper with Part~VII are contained in \cref{sec:p3-register,sec:p2-table}.

\section{Index of notation}\label{app:notation}
The first list contains the notation that is used throughout. The other two concern Parts~VI and~VII, which use their own units; a letter may have a different meaning in the two lists, and it keeps its meaning within a part unless the text says otherwise. Symbols that occur in one proof only are not listed.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.53\linewidth}>{\raggedright\arraybackslash}p{.16\linewidth}@{}}
\toprule
\textbf{Symbol}&\textbf{Meaning}&\textbf{Defined in}\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Throughout}}\\[2pt]
$L_2$, $L_3$; $D_3$; $b_\triangle=\frac{\sqrt3}2$ & reference lattices of covolume one; integer triples with even sum; cell area of the triangular lattice with unit spacing & \cref{sec:intro-def}\\
$G_2$, $G_3$; $\dG$ & proper point groups, of orders $6$ and $24$; distance of two orientation classes & \cref{sec:intro-def,sec:classes}\\
$T_d(Q)$, $\cO_d$ & tensor of a class; orbit of the tensors & \cref{sec:classes}\\
$\cA_d(O)$; $J_U$, $U^\pm$, $\theta_U$ & admissible fields; jump set, traces, misorientation & \cref{def:admissible}\\
$\omega(t)=t\log(e\pi/t)$; $J_\omega(U;O)$, $\FF_d(O)$ & gauge; geometric cost of a field and of a region & \eqref{eq:omega}, \eqref{eq:F}\\
$\PG_G(M)$ & common frame property & \eqref{eq:PG}\\
$\cK_{A,v_0}$, $\cK^\infty_{A,v_0}$; $\Fbar_d(K)$ & convex bodies of area $A$ and volume at least $v_0$, those with smooth boundary; relaxed geometric cost & \cref{sec:intro-def}, \eqref{eq:Fbar}\\
$h=(A/N)^{1/d}$; $\cM_{d,s}$, $D_{d,s,N}$, $D_N(K)$; $Z_{d,s}$ & spacing; minimal energy, scaled excess; lattice sum & \eqref{eq:D}\\
$\cI_{d,s}$; $\cR_s$, $\cR^{\infty,+}_s$, $\overline\cI_s$ & limit of the scaled excess; relaxed quantities & \eqref{eq:relax}\\
$p_{d,s}=sZ_{d,s}/d$ & pressure & \cref{lem:pressure}\\
$\tau_{d,s}$; \textup{(P2)}, \textup{(P3)}, \textup{(P3$'$)} & tensions; particle inputs & \cref{sec:particles}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Part~III from \cref{sec:zeroset} on, and \cref{sec:p3-moving}}}\\[2pt]
$f$, $p=\nabla f$, $\lambda=\Delta f$; $\Phi$, $X(q)$, $\nu(q)$; $\Lambda_M$ & convex graph function, its slope and its Laplacian; graph map, its differential and the unit normal for the slope $q$; $\sqrt{1+M^2}$ & \cref{sec:p3-gauges}\\
$J$, $E$, $\Omega$; $Q(q^-,q^+)$; $J_l$ & gauge, its coframe and connection; unfolding; line gauge & \cref{sec:p3-gauges}, \cref{lem:p3-gauge}\\
$\mathsf Q_0$, $\mathcal P$, $P(R)$ & cubic quartic form; cubic tensor field on a graph; tensor of the class of a rotation & \cref{sec:p3-gauges}, \cref{def:p3-parallel}\\
$d_C$, $\mathsf T_xC$; $\partial_{\le2}C$, $S_3(C)$, $S_4(C)$; $\ell_x$, $\beta(x)$ & intrinsic distance and tangent cone of a convex set; boundary points of rank at most two, three, four; axis and area of the normal region at a point of rank three & \cref{sec:atlas}\\
$\sigma_C$; $\Gamma_K$, $\vec\Gamma_K$ & second curvature measure; Gauss measure and its vector-valued companion & \cref{sec:p3-singular,sec:p3-straight}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Part~VI}}\\[2pt]
$v=\frac1{\sqrt2}$, $b=hv^{-1/3}$, $L=2^{-1/2}D_3$ & cell volume and contact length; reference lattice with unit contacts & \cref{sec:p3-units}\\
$W(t)=t^{-s}$, $e_s$, $P_s$ & interaction, half of the lattice row, pressure in contact units & \eqref{eq:p3-halfrow}\\
$\ell_{ij}$, $u_i$; $r_i$, $w_i$ & distances and cell volumes in contact units; excess row in contact and in spacing units & \eqref{eq:p3-row}\\
$\mathsf U_\circ$, $\mathsf K_\circ$, $\mathsf R_\circ$; \textup{(G1)}, \textup{(G2)} & constants of the volume and counting conditions; comparison spaces & \cref{sec:p3-counting}, \cref{sec:p3-W}\\
$\eta_i(D)$; $\flux(f)$, $\cE$; $q_i$ & window error; flux of a weight, total window error; charges & \cref{sec:p3-W}, \eqref{eq:p3-W}, \eqref{eq:p3-charges}\\
\textup{(K1)--(K6)} & statements quoted from \cite{Hal} & \cref{sec:p3-hales}\\
$\mathsf S_{\rm c}$, $\mathsf S_{\rm h}$ & ideal stars of cubic and of hexagonal type & \cref{sec:p3-stars}\\
$\delta$, $\zeta$, $R_*$, $L_0$; \textup{(C1)--(C7)} & contact and pruning parameters, inference radius, scale of the partition; order of the constants & \cref{sec:p3-marks}\\
$\varrho_i$, $z_i$, $\lambda_i$, $g_i$; $K$, $M$; $B$, $H$, $Q$, $\mathcal R$ & distance to the bad set, deficiency, cut-off and remaining weight; the sums that are balanced in the comparison & \eqref{eq:p3-z}, \eqref{eq:p3-lambda}, \eqref{eq:p3-charges}\\
$W_D$, $A_D$, $\bar\alpha_D$ & dyadic bands of the interaction, their size, their linear coefficient & \cref{sec:p3-split}\\
$P(R)$; $\lambda_\delta$; $\Phi(D)=D/\log(e/D)$ & tensor of the class of $R$; measure of a pair of fields; gain in the coframe theorem & \cref{sec:p3-coframe}\\
$S^k_{q,Q}$, $\tau_{3,s}$ & cell problem and plate tension & \eqref{eq:p3-plate-inf}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Part~VII}}\\[2pt]
$\mathsf a$, $\mathsf H=1/\mathsf a$; $\Lambda$; $M_{\mathsf H}$, $\dd A_{\mathsf H}$ & contact length and its inverse; triangular lattice with unit spacing; the surface with the metric $\mathsf H^2g$ and its area & \cref{sec:p2-units,sec:p2-rigidity}\\
$\Phi$, $\mu_\Phi$, $p$ & profile, its Gaussian measure, its decay & \eqref{eq:p2-profile}, \eqref{eq:p2-p}\\
$E_N$, $E_{\min}(N)$; $Z^\triangle_\Phi$, $P^\triangle_\Phi$ & energy and minimal energy in contact units; lattice sum and pressure & \eqref{eq:p2-energy}\\
$w_i$; $S$ & local energy; strain of a triangulation & \eqref{eq:p2-w}, \eqref{eq:p2-S}\\
$\omega_2(t)=t\log(e/t)$; $\mathcal U$ & gauge; admissible fields of finite cost & \eqref{eq:p2-omega2}, \eqref{eq:p2-U}\\
$G_{q,Q}$, $G_\Phi$, $G_s$; $\mathfrak c_M(\Phi)$ & strip problem and interface energy; coefficient of the excess & \cref{def:p2-G}, \eqref{eq:p2-main}\\
\textup{(GM)}; $f_v$, $\Theta(v)$ & Gaussian minorants; lattice theta function & \cref{sec:p2-GM}\\
$\mathsf G_v$, $\mathsf D_v$, $\mathsf B_v$, $R_{\mathsf H}$ & Gaussian energy, its excess, reference corrections & \eqref{eq:p2-L2}\\
$\Phi_\eps$, $\Psi_\eps$; $K^{\rm lo}_v$, $K^{\rm hi}_v$, $\varkappa$ & cut-off profile and tail; low and high parts of a Gaussian, filter & \eqref{eq:p2-split}, \cref{sec:p2-filter}\\
$\mathfrak R$; $\nu$ & reference densities; difference of the particles and the density & \cref{sec:p2-kernels}, \eqref{eq:p2-nu}\\
$V_s[\varrho]$; $\mathcal B_{\mathsf H}[\varrho]$, $\lambda_{\mathsf H}[\varrho]$; $\varrho_{\mathsf H}$, $\vartheta$, $\mathsf c_s$ & finite-part potential; bulk energy and its first variation; adjusted density, its parameter, stiffness & \cref{lem:p2-finitepart}, \eqref{eq:p2-bulk}, \cref{lem:p2-refdensity}\\
$G_{\rm scr}$, $G_{{\rm scr},s}$ & screened interface energies & \eqref{eq:p2-Gscr}, \cref{thm:p2-below}\\
\end{longtable}}



\begin{thebibliography}{CKMRV}\small
\setlength{\itemsep}{3.5pt plus 1pt minus 1pt}\setlength{\parskip}{0pt}
\bibitem[Ale]{Ale} A. D. Alexandrov, \emph{Convex Polyhedra}, Springer, 2005. \doi{10.1007/b137434}
\bibitem[AFP]{AFP} L. Ambrosio, N. Fusco and D. Pallara, \emph{Functions of Bounded Variation and Free Discontinuity Problems}, Oxford University Press, 2000. \doi{10.1093/oso/9780198502456.001.0001}
\bibitem[AzG]{AzG} A. Azadi and G. M. Grason, Emergent structure of multidislocation ground states in curved crystals, \emph{Phys. Rev. Lett.} 112 (2014), 225502. \doi{10.1103/PhysRevLett.112.225502}
\bibitem[BaC]{BaC} R. Badal and M. Cicalese, Renormalized energy between fractional vortices with topologically induced free discontinuities on 2-dimensional Riemannian manifolds, \emph{Calc. Var. Partial Differential Equations} 64 (2025), 83. \doi{10.1007/s00526-024-02886-3}
\bibitem[Bau]{Bau} A. R. Bausch, M. J. Bowick, A. Cacciuto, A. D. Dinsmore, M. F. Hsu, D. R. Nelson, M. G. Nikolaides, A. Travesset and D. A. Weitz, Grain boundary scars and spherical crystallography, \emph{Science} 299 (2003), 1716--1718. \doi{10.1126/science.1081160}
\bibitem[BGHM]{BGHM} C. Beltr\'an, C. Giannitsi, D. P. Hardin and R. W. Matzke, Asymptotics for Riesz and logarithmic energy on compact submanifolds, \href{https://arxiv.org/abs/2612.00172}{arXiv:2612.00172}, 2026.
\bibitem[BeS]{BeS} L. B\'etermin and E. Sandier, Renormalized energy and asymptotic expansion of optimal logarithmic energy on the sphere, \emph{Constr. Approx.} 47 (2018), 39--74. \doi{10.1007/s00365-016-9357-z}
\bibitem[BlL]{BlL} X. Blanc and M. Lewin, The crystallization conjecture: a review, \emph{EMS Surv. Math. Sci.} 2 (2015), 255--306. \doi{10.4171/emss/13}
\bibitem[BCR]{BCR} J. Bochnak, M. Coste and M.-F. Roy, \emph{Real Algebraic Geometry}, Ergebnisse der Mathematik und ihrer Grenzgebiete (3) 36, Springer, 1998. \doi{10.1007/978-3-662-03718-8}
\bibitem[BCNT]{BCNT} M. Bowick, A. Cacciuto, D. R. Nelson and A. Travesset, Crystalline order on a sphere and the generalized Thomson problem, \emph{Phys. Rev. Lett.} 89 (2002), 185502. \doi{10.1103/PhysRevLett.89.185502}
\bibitem[BNT]{BNT} M. J. Bowick, D. R. Nelson and A. Travesset, Interacting topological defects on frozen topographies, \emph{Phys. Rev. B} 62 (2000), 8738--8751. \doi{10.1103/PhysRevB.62.8738}
\bibitem[BrHS]{BrHS} J. S. Brauchart, D. P. Hardin and E. B. Saff, The next-order term for optimal Riesz and logarithmic energy asymptotics on the sphere, \emph{Contemp. Math.} 578 (2012), 31--61. \doi{10.1090/conm/578/11483}
\bibitem[BBI]{BBI} D. Burago, Yu. Burago and S. Ivanov, \emph{A Course in Metric Geometry}, Graduate Studies in Mathematics 33, American Mathematical Society, 2001. \doi{10.1090/gsm/033}
\bibitem[Cal]{Cal} M. Calef, W. Griffiths, A. Schulz, C. Fichtl and D. Hardin, Observed asymptotic differences in energies of stable and minimal point configurations on $\mathbb S^2$ and the role of defects, \emph{J. Math. Phys.} 54 (2013), 101901. \doi{10.1063/1.4826345}
\bibitem[CK]{CK} H. Cohn and A. Kumar, Universally optimal distribution of points on spheres, \emph{J. Amer. Math. Soc.} 20 (2007), 99--148. \doi{10.1090/S0894-0347-06-00546-7}
\bibitem[CKMRV]{CKMRV} H. Cohn, A. Kumar, S. D. Miller, D. Radchenko and M. Viazovska, Universal optimality of the $E_8$ and Leech lattices and interpolation formulas, \emph{Ann. of Math.} 196 (2022), 983--1082. \doi{10.4007/annals.2022.196.3.3}
\bibitem[CoS]{CoS} V. Corica and E. Spadaro, On the energy of semi-coherent intercrystalline interfaces, \href{https://arxiv.org/abs/2611.35951}{arXiv:2611.35951}, 2026.
\bibitem[dLF]{dLF} L. De Luca and G. Friesecke, Crystallization in two dimensions and a discrete Gauss--Bonnet theorem, \emph{J. Nonlinear Sci.} 28 (2018), 69--90. \doi{10.1007/s00332-017-9401-6}
\bibitem[Die]{Die} R. Diestel, \emph{Graph Theory}, fifth edition, Graduate Texts in Mathematics 173, Springer, 2017. \doi{10.1007/978-3-662-53622-3}
\bibitem[dC]{dC} M. P. do Carmo, \emph{Riemannian Geometry}, Birkh\"auser, 1992. \doi{10.1007/978-1-4757-2201-7}
\bibitem[EG]{EG} L. C. Evans and R. F. Gariepy, \emph{Measure Theory and Fine Properties of Functions}, CRC Press, 1992.
\bibitem[Fed]{Fed} H. Federer, \emph{Geometric Measure Theory}, Springer, 1969. \doi{10.1007/978-3-642-62010-2}
\bibitem[FlT]{FlT} L. Flatley and F. Theil, Face-centered cubic crystallization of atomistic configurations, \emph{Arch. Ration. Mech. Anal.} 218 (2015), 363--416. \doi{10.1007/s00205-015-0862-1}
\bibitem[For]{For} O. Forster, \emph{Lectures on Riemann Surfaces}, Graduate Texts in Mathematics 81, Springer, 1981. \doi{10.1007/978-1-4612-5961-9}
\bibitem[FGS]{FGS} M. Fortuna, A. Garroni and E. Spadaro, On the Read--Shockley energy for grain boundaries in 2D polycrystals, \emph{Comm. Pure Appl. Math.} 78 (2025), 1411--1459. \doi{10.1002/cpa.22245}
\bibitem[FKS]{FKS} M. Friedrich, L. Kreutz and B. Schmidt, Emergence of rigid polycrystals from atomistic systems with Heitmann--Radin sticky disk energy, \emph{Arch. Ration. Mech. Anal.} 240 (2021), 627--698. \doi{10.1007/s00205-021-01615-w}
\bibitem[FJM]{FJM} G. Friesecke, R. D. James and S. M\"uller, A theorem on geometric rigidity and the derivation of nonlinear plate theory from three-dimensional elasticity, \emph{Comm. Pure Appl. Math.} 55 (2002), 1461--1506. \doi{10.1002/cpa.10048}
\bibitem[Gal]{Gal} G. P. Galdi, \emph{An Introduction to the Mathematical Theory of the Navier--Stokes Equations}, second edition, Springer, 2011. \doi{10.1007/978-0-387-09620-9}
\bibitem[GiT]{GiT} A. Giuliani and F. Theil, Long range order in atomistic models for solids, \emph{J. Eur. Math. Soc.} 24 (2022), 3505--3555. \doi{10.4171/JEMS/1169}
\bibitem[Goe1]{Goel} D. Goel, 3D crystallization proved for steep Lennard-Jones potentials; pressure flips hexagonal crystals to cubic, preprint, first posted on 20 December 2026. Not peer reviewed. \doi{10.5281/zenodo.25432981}
\bibitem[Goe2]{Goe2} D. Goel, Gruber's hexagonal conjecture holds on spheres and fails on disks, preprint, 16 December 2026. Not peer reviewed. \doi{10.5281/zenodo.25290764}
\bibitem[Goe3]{Goe3} D. Goel, Repelling points' energy correction solved beyond spheres in dimensions 2, 8 and 24, preprint, 16 December 2026. Not peer reviewed. \href{https://hexagonmath.org/pdf/2612.02884v1}{hexagon:2612.02884v1}
\bibitem[Gou]{Gou} \'E. Gourgoulhon, \emph{3+1 Formalism in General Relativity}, Lecture Notes in Physics 846, Springer, 2012. \doi{10.1007/978-3-642-24525-1}
\bibitem[GrT]{GrT} P. J. Grabner and F. Theil, Leading order asymptotics for non-local energies and the Read--Shockley law, \href{https://arxiv.org/abs/2509.12041}{arXiv:2509.12041}, 2025.
\bibitem[Gru]{Gru} P. M. Gruber, Optimal configurations of finite sets in Riemannian 2-manifolds, \emph{Geom. Dedicata} 84 (2001), 271--320. \doi{10.1023/A:1010358407868}
\bibitem[Hal]{Hal} T. C. Hales, A proof of the Kepler conjecture, \emph{Ann. of Math.} 162 (2005), 1065--1185. \doi{10.4007/annals.2005.162.1065}
\bibitem[HHM]{HalRev} T. C. Hales, J. Harrison, S. McLaughlin, T. Nipkow, S. Obua and R. Zumkeller, A revision of the proof of the Kepler conjecture, \emph{Discrete Comput. Geom.} 44 (2010), 1--34. \doi{10.1007/s00454-009-9148-4}
\bibitem[HAB]{HalF} T. Hales, M. Adams, G. Bauer, T. D. Dang, J. Harrison, L. T. Hoang, C. Kaliszyk, V. Magron, S. McLaughlin, T. T. Nguyen, Q. T. Nguyen, T. Nipkow, S. Obua, J. Pleso, J. Rute, A. Solovyev, T. H. A. Ta, N. T. Tran, T. D. Trieu, J. Urban, K. Vu and R. Zumkeller, A formal proof of the Kepler conjecture, \emph{Forum Math. Pi} 5 (2017), e2. \doi{10.1017/fmp.2017.1}
\bibitem[HFT]{HalFT} T. C. Hales, A proof of Fejes T\'oth's conjecture on sphere packings with kissing number twelve, \href{https://arxiv.org/abs/1209.6043}{arXiv:1209.6043}, 2012.
\bibitem[HS]{HS} D. P. Hardin and E. B. Saff, Minimal Riesz energy point configurations for rectifiable $d$-dimensional manifolds, \emph{Adv. Math.} 193 (2005), 174--204. \doi{10.1016/j.aim.2004.05.006}
\bibitem[HaT]{HaT} D. P. Hardin and N. J. Tenpas, Universally optimal periodic configurations in the plane, \emph{Discrete Anal.} 2025:26. \doi{10.19086/da.44978}
\bibitem[HeR]{HeR} R. C. Heitmann and C. Radin, The ground state for sticky disks, \emph{J. Stat. Phys.} 22 (1980), 281--287. \doi{10.1007/BF01014644}
\bibitem[IVC]{IVC} W. T. M. Irvine, V. Vitelli and P. M. Chaikin, Pleats in crystals on curved surfaces, \emph{Nature} 468 (2010), 947--951. \doi{10.1038/nature09620}
\bibitem[Jer]{Jer} R. L. Jerrard, Lower bounds for generalized Ginzburg--Landau functionals, \emph{SIAM J. Math. Anal.} 30 (1999), 721--746. \doi{10.1137/S0036141097300581}
\bibitem[KrZ]{KrZ} L. Kreutz and T. Ziereis, Emergence of rigid polycrystals from atomistic systems with general interactions, \href{https://arxiv.org/abs/2604.19239}{arXiv:2604.19239}, 2026.
\bibitem[Kri]{Kri} A. Kriebel, Hypersingular Riesz-energy constants on surfaces from triangular-lattice universal optimality, preprint, 6 October 2026. Not peer reviewed. \doi{10.5281/zenodo.23202994}
\bibitem[KuS]{KuS} A. B. J. Kuijlaars and E. B. Saff, Asymptotics for minimal discrete energy on the sphere, \emph{Trans. Amer. Math. Soc.} 350 (1998), 523--538. \doi{10.1090/S0002-9947-98-02119-9}
\bibitem[LaL]{LaL} G. Lauteri and S. Luckhaus, An energy estimate for dislocation configurations and the emergence of Cosserat-type structures in metal plasticity, \href{https://arxiv.org/abs/1608.06155}{arXiv:1608.06155}, 2016.
\bibitem[LP]{LP} N. Lebedeva and A. Petrunin, Curvature tensor of smoothable Alexandrov spaces, \emph{Geom. Topol.} 28 (2024), 3869--3907. \doi{10.2140/gt.2024.28.3869}
\bibitem[Leb]{Leb} T. Lebl\'e, The hexagonal lattice is universally locally optimal, \href{https://arxiv.org/abs/2511.03353}{arXiv:2511.03353}, 2025.
\bibitem[LMN]{LMN} J. Lidmar, L. Mirny and D. R. Nelson, Virus shapes and buckling transitions in spherical shells, \emph{Phys. Rev. E} 68 (2003), 051910. \doi{10.1103/PhysRevE.68.051910}
\bibitem[Mon]{Mon} H. L. Montgomery, Minimal theta functions, \emph{Glasgow Math. J.} 30 (1988), 75--85. \doi{10.1017/S0017089500007047}
\bibitem[OAI]{OAI} OpenAI, An atomic certificate for triangular-lattice universal optimality, preprint with a formalisation in Lean, 26 September 2026. Not peer reviewed. \href{https://github.com/openai/math}{github.com/openai/math}
\bibitem[OKG]{OKG} D. O'Keeffe, \emph{The Full 3D Theory}: Compatibility of Change; Relativity VI; Relativity VII, research notes, December 2026.
\bibitem[OKP]{OKP} D. O'Keeffe, The energetic cost of curvature in crystals, manuscript, 2026; reproduced as the supplement of \cite{OKU}.
\bibitem[OKU]{OKU} D. O'Keeffe, \emph{The Full 3D Theory: the common frame principle}, Unified edition, 26 December 2026.
\bibitem[PeS]{PeS} M. Petrache and S. Serfaty, Next order asymptotics and renormalized energy for Riesz interactions, \emph{J. Inst. Math. Jussieu} 16 (2017), 501--569. \doi{10.1017/S1474748015000201}
\bibitem[RS]{RS} W. T. Read and W. Shockley, Dislocation models of crystal grain boundaries, \emph{Phys. Rev.} 78 (1950), 275--289. \doi{10.1103/PhysRev.78.275}
\bibitem[San]{San} E. Sandier, Lower bounds for the energy of unit vector fields and applications, \emph{J. Funct. Anal.} 152 (1998), 379--403. \doi{10.1006/jfan.1997.3170}
\bibitem[SaS]{SaS} E. Sandier and S. Serfaty, 2D Coulomb gases and the renormalized energy, \emph{Ann. Probab.} 43 (2015), 2026--2083. \doi{10.1214/14-AOP927}
\bibitem[Sch]{Sch} R. Schneider, \emph{Convex Bodies: the Brunn--Minkowski Theory}, second edition, Cambridge University Press, 2014. \doi{10.1017/CBO9781139003858}
\bibitem[SvW]{SvW} K. Sch\"utte and B. L. van der Waerden, Das Problem der dreizehn Kugeln, \emph{Math. Ann.} 125 (1953), 325--334. \doi{10.1007/BF01343127}
\bibitem[Sha]{Sha} T. Sharpe, Singular vertices of nonnegatively curved integral polyhedral 3-manifolds, \href{https://arxiv.org/abs/2111.02301}{arXiv:2111.02301}, 2021.
\bibitem[Str]{Str} J. P. Straley, Crystallization in curved three-dimensional space, \emph{Phys. Rev. B} 30 (1984), 6592--6595. \doi{10.1103/PhysRevB.30.6592}
\bibitem[Tar]{Tar} A. Tarski, \emph{A Decision Method for Elementary Algebra and Geometry}, second edition, University of California Press, 1951. \doi{10.1525/9780520348097}
\bibitem[The]{The} F. Theil, A proof of crystallization in two dimensions, \emph{Comm. Math. Phys.} 262 (2006), 209--236. \doi{10.1007/s00220-005-1458-7}
\bibitem[Thu]{Thu} W. P. Thurston, Shapes of polyhedra and triangulations of the sphere, \emph{Geom. Topol. Monogr.} 1 (1998), 511--549. \doi{10.2140/gtm.1998.1.511}
\bibitem[Tra1]{Tra1} A. Travesset, Ground state of a large number of particles on a frozen topography, \emph{Phys. Rev. E} 72 (2005), 036110. \doi{10.1103/PhysRevE.72.036110}
\bibitem[Tra2]{Tra2} A. Travesset, Structure of curved crystals in the thermodynamic limit and the perfect screening condition, \emph{Phys. Rev. E} 94 (2016), 063001. \doi{10.1103/PhysRevE.94.063001}
\bibitem[Wal]{Wald} R. M. Wald, \emph{General Relativity}, University of Chicago Press, 1984. \doi{10.7208/chicago/9780226870373.001.0001}
\bibitem[ZBB]{ZBB} J. Zaanen, F. Balm and A. J. Beekman, Crystal gravity, \emph{SciPost Phys.} 13 (2022), 039. \doi{10.21468/SciPostPhys.13.2.039}
\end{thebibliography}
\end{document}